\documentclass[11pt,twoside,letterpaper]{article}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage[letterpaper,hcentering,textwidth=450bp,textheight=627bp,top=76bp,headheight=12pt,headsep=14pt,footskip=28pt]{geometry}
\usepackage[hidelinks,bookmarksnumbered,bookmarksopen=false,pdfstartview=FitH]{hyperref}
\newcommand{\papertitle}{The arithmetic rigidity of monstrous moonshine}
\hypersetup{pdftitle={The arithmetic rigidity of monstrous moonshine},pdfauthor={Tomi Blanchard and Selim Chehimi},pdfsubject={Integral representations of the Monster and genus zero},pdfdisplaydoctitle=true}

\makeatletter
\g@addto@macro\normalsize{%
 \setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}%
 \setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}%
 \setlength{\abovedisplayshortskip}{2pt plus 2pt}%
 \setlength{\belowdisplayshortskip}{4pt plus 2pt minus 2pt}}
\renewcommand\section{\@startsection{section}{1}{\z@}{2.2ex plus .8ex minus .4ex}{1.25ex plus .3ex}{\centering\normalfont\normalsize\scshape}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{1.8ex plus .5ex minus .3ex}{-.5em}{\normalfont\normalsize\bfseries}}
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}{1.5ex plus .45ex minus .3ex}{-.5em}{\normalfont\normalsize\bfseries}}
\renewcommand\@seccntformat[1]{{\normalfont\csname the#1\endcsname.}\enspace}
\def\ps@article{\let\@oddfoot\@empty\let\@evenfoot\@empty
 \def\@oddhead{\normalfont\fontsize{8}{10}\selectfont\hfil\papertitle\hfil\llap{\thepage}}
 \def\@evenhead{\normalfont\fontsize{8}{10}\selectfont\rlap{\thepage}\hfil\papertitle\hfil}}
\def\ps@first{\let\@oddhead\@empty\let\@evenhead\@empty
 \def\@oddfoot{\normalfont\fontsize{8}{10}\selectfont\hfil\thepage\hfil}\let\@evenfoot\@oddfoot}
\makeatother
\newcommand{\roomforstatement}{%
  \par\ifdim\dimexpr\pagegoal-\pagetotal\relax<3.7\baselineskip
      \newpage\fi}

\allowdisplaybreaks[2]
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{rmk}[thm]{Remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\HH}{\mathfrak H}
\newcommand{\M}{\mathbb M}
\newcommand{\F}{\mathbb F}
\newcommand{\La}{\Lambda}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\Rep}{\operatorname{Rep}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\vac}{\mathbf1}
\newcommand{\T}{\mathcal T}
\newcommand{\cl}[1]{\mathrm{#1}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace\ignorespaces}
\newcommand{\contentslinepart}[3]{%
  \par\noindent\hbox to\linewidth{\hbox to 34bp{\hfil #1\hskip1em}%
  \hyperref[#2]{#3}\leaders\hbox to .55em{\hss.\hss}\hfill
  \hbox to 2em{\hss\pageref{#2}}}}
\newcommand{\parttop}[4]{\clearpage
  \phantomsection\label{part:#1}\pdfbookmark[0]{#1. #3}{bk#1}
  \begin{center}\normalfont\large\bfseries #1.\quad #3\end{center}
  \noindent #4\par}
\newcommand{\firstpage}[3]{\clearpage\phantomsection\label{#2}}
\begin{document}
\thispagestyle{first}
\vspace*{-4pt}
{\centering\large\bfseries\papertitle\par}
\vspace{3pt}
{\centering\textsc{Tomi Blanchard and Selim Chehimi}\par}
\vspace{4pt}
{\centering\small December 2026\par}
\vskip17pt
\begin{list}{}{\leftmargin=36bp\rightmargin=36bp\parsep=0pt\listparindent=12pt\topsep=0pt\partopsep=0pt}
\item\relax\fontsize{9}{11.5}\selectfont
\textsc{Abstract.}\enspace Let $L$ be a self-dual integral form of the Moonshine module stable under the Monster. We study which subgroups give finite-level Hauptmoduln for every complex species of the integral Moonshine ring. We obtain a list of $118$ conjugacy classes of minimal obstructions. We also show that the answer is determined by the action on $L_2$ modulo $2730$. No smaller modulus suffices, even if one uses every weight. In the cyclic case the only forbidden element classes are $\cl{8E}$, $\cl{9B}$ and $\cl{25A}$.

The proportion of $L_n$ left after splitting off regular lattices for the Monster is $O(n^{-1/4})$. For the two elementary abelian groups of Blanchard and Chehimi we determine the optimal ranks simultaneously. All the failures on their subgroups are supported on a common summand of exponentially small relative rank.
\end{list}\vspace{12pt}


\section{Introduction}\label{sec:intro}

The character of the regular representation is zero away from the identity. This elementary observation raises a question about monstrous moonshine. If almost all of a large homogeneous piece of the Moonshine module is regular, how much room is left for arithmetic to change the genus of a modular curve?

The answer depends on what one remembers about the remaining summands. For example, one of the actions studied below leaves just two states in weight two after successive cohomology operations. Their product is identically zero. Their pairing is perfect. In all weights the dimensions give the function
\begin{equation}\label{eq:fronteta}
           \frac{\eta(4\tau)\eta(8\tau)^3}
                 {\eta(2\tau)^2\eta(16\tau)\eta(32\tau)}.
\end{equation}
Blanchard and Chehimi \cite{BC} proved that this function cannot be a finite-level Hauptmodul. We locate the obstruction in a common direct summand for two subgroups, determine the minimum possible rank of that summand and ask for which subgroups such failures can occur.

\subsection{The integral question.}
Let $\M$ denote the Monster and fix a graded, Monster-stable integral form $M_\Z$ of the Moonshine vertex operator algebra $M=V^\natural$, self-dual for the invariant form normalized by $(\vac,\vac)=1$ \cite{FLM,C}. Write $L_n=(M_\Z)_n$, $d_n=\rk_\Z L_n$ and $q=e^{2\pi i\tau}$. Our weight convention gives
\[
                 \sum_{n\ge0} d_nq^{n-1}
           =j(\tau)-744=q^{-1}+196884q+21493760q^2+\cdots .
\]
All assertions concern this integral form, or its indicated base changes, and apply to every such choice.

For $G\le\M$ let $\Rep_\Z(G)$ be the split Green ring of finite-rank integral $G$-lattices. Addition comes from direct sum, multiplication from tensor product with diagonal action. Following \cite[Definition 2.1]{CU}, take $\Rep^\natural_\Z(G)$ to be the smallest subring containing the classes of the indecomposable summands of the $L_n$ and closed under the Adams operations defined by exterior powers. A \emph{species} is a unital ring homomorphism to $\C$. To a species $\phi$ associate
\begin{equation}\label{eq:species}
                f_\phi(\tau)=\sum_{n\ge0}\phi([L_n])q^{n-1}.
\end{equation}
An ordinary trace at $g$ gives the McKay--Thompson series $T_g$. By the Moonshine theorem \cite{CN,Bor} it generates the function field of a genus-zero quotient for a discrete subgroup of $\SL_2(\R)$ containing $\Gamma_0(N)$ for some positive integer $N$. We call such a generator a \emph{finite-level Hauptmodul}. The normalization in \eqref{eq:species} fixes the principal part and constant term.

We call $G$ \emph{good} over $\Z$ if every species of $\Rep^\natural_\Z(G)$ gives a finite-level Hauptmodul. Goodness is a property of the embedding. Carnahan and Urano \cite[Conjecture 1.1]{CU} asked for this conclusion more generally over coefficient rings inside $\C$. We first work over $\Z$, then give the coefficient criterion with the two conventions of Section~\ref{sec:base}. We do not assume that arbitrary species on a subring extend.

\subsection{How much of the lattice carries a failure?}
Write $D_G(n)$ for the minimum rank of a complement $R$ in a decomposition
\[
                   L_n\simeq\Z[G]^a\oplus R
\]
as $G$-lattices. The minimum is taken over actual splittings. A regular constituent after rationalization need not split integrally. Let $P_3=\langle j,x,y\rangle<P_4=\langle j,z,x,y\rangle$ be the elementary abelian groups of orders eight and sixteen from \cite{BC}, specified in Section~\ref{sec:comparison}. For an involution $s$ on a space in characteristic two set $\T_s=\ker(1+s)/\im(1+s)$. Operators on successive quotients are induced by the original action, starting on the right.

\begin{thm}[The exceptional summand]\label{thm:first}
In every weight $L_n$ has a single integral basis on which $P_3$ and $P_4$ act by permutations with signs. For $i=3,4$ and $m=n-1\to\infty$ one has
\[
 \frac{D_{P_i}(n)}{d_n}
 =\frac{3}{2^{1/4}}\exp\!\left(-4\pi(1-1/\sqrt2)\sqrt m\right)
           \big(1+O(m^{-1/2})\big).
\]
One can attain both minima successively, starting with $P_4$. On reduction modulo two, any complement at $P_4$ computes both
\[
             \dim\T_y\T_x\T_j,\qquad \dim\T_y\T_x\T_z\T_j
\]
on the graded pieces, with restriction for the first. Neither dimension series is a finite-level Hauptmodul. The second is \eqref{eq:fronteta}. Its weight-two quotient has dimension two, zero weight-two multiplication and a perfect vacuum pairing.
\end{thm}

Here is the first nontrivial weight. The ranks in the third column are over $\Z$. Each quotient in the fourth column is over $\F_2$.
\[
\begin{array}{lrrrc}
\toprule
 G & d_2 & D_G(2) &\dim\text{ quotient} &1/\alpha\\
\midrule
 P_3 &196884&12580&12&64/5\\
 P_4 &196884&13988& 2&256/5\\
\bottomrule
\end{array}
\]
The last column measures growth at the other cusp. For these series $\log|f(i/u)|\sim2\pi\alpha u$ as $u\to\infty$. A positive rational $\alpha$ must have integral reciprocal for a finite-level Hauptmodul with this principal part. Section~\ref{sec:joint} gives the proof, the two evaluations of \cite{BC} and the product computation. Theorem~\ref{thm:plane} gives exponential decay for a larger family. Section~\ref{sec:sharp} gives the integral basis and the asymptotics for every stabilizer. In Theorem~\ref{thm:support} we find the smallest summand retaining all the failing evaluations, even upon restriction to every subgroup of $P_4$.

\subsection{Where genus zero fails.}
A minimal failure is an embedded group which fails while every proper subgroup is good. Groups are counted up to conjugacy in $\M$, forgetting choices of generators.

\begin{thm}[Boundary of genus zero]\label{thm:second}
A subgroup $G\le\M$ is good over $\Z$ if and only if it contains no conjugate of any of the $118$ minimal failures of Theorem~\ref{thm:118}. Every minimal failure is generated by at most three elements and has order at most $280$. Both bounds are sharp.
\begin{enumerate}
\item A cyclic subgroup is good exactly when it contains no element of class $\cl{8E}$, $\cl{9B}$ or $\cl{25A}$. Of the $172$ classes of cyclic subgroups, $155$ are good.
\item Exactly two of the six classes of Klein four groups are good. They have respectively one involution of class $\cl{2A}$, or three of class $\cl{2B}$ and pointwise centralizer of order $1594506608640$.
\item The least order of a failure is four. Among elementary abelian two-groups the least rank of a failure is two. The least order of a cyclic failure is eight.
\item A good subgroup has Sylow two-subgroups of order at most $64$. A good $Q_8\times D_8$ attains this bound (Theorem~\ref{thm:sixtyfour}).
\end{enumerate}
\end{thm}

The first two tests are proved in Theorems~\ref{thm:allcyc} and~\ref{thm:v4}. In particular every group of order less than four is good. The order-eight calculation explains how one of the earlier counterexamples arises from a single generator. If $g$ has class $\cl{8E}$ there is an isomorphism
\[
        \T_g\T_{g^2}\T_{g^4}(M_\Z/2M_\Z)
             \simeq \T_y\T_x\T_j(M_\Z/2M_\Z)
\]
preserving every mode and the vacuum pairing (Theorem~\ref{thm:8E}).

For general $G$, Theorems~\ref{thm:oddcriterion} and~\ref{thm:smallwitness} give a local test. Theorems~\ref{thm:sharp280}, \ref{thm:99} and~\ref{thm:118} give the sharp bounds, the count and the equivalence. One can use the local test without identifying an input subgroup among the conjugacy classes of the Monster. At the opposite extreme the largest minimal failure is a single class of groups $C_5\rtimes C_{56}$ in which the action on $C_5$ has order four.

\subsection{One grade decides the universal question.}
There are two roles for a prime. A prime dividing the order of $G$ may support a species obstructing genus zero. A prime used to distinguish two actions on a lattice need not be the prime supporting the obstruction.

\begin{thm}[Coefficients and recognition]\label{thm:frontmodulus}
There is a square-free divisor $d(G)$ of $9699690=2\cdot3\cdot5\cdot7\cdot11\cdot13\cdot17\cdot19$ with the following properties.
\begin{enumerate}
\item For a unital subring $R\subset\C$, all species over $R$ give finite-level Hauptmoduln if and only if $d(G)$ is a unit in $R$.
\item The abstract group and the isomorphism class of the $G$-module
\[
                           L_2/2730L_2
\]
determine $d(G)$. Neither a multiplication nor a pairing is required.
\item If all the graded $G$-modules modulo $N$ suffice even to decide goodness over $\Z$ for every embedding, then $2730\mid N$.
\end{enumerate}
\end{thm}

The local list in Theorem~\ref{thm:121} has $121$ entries before one passes to inclusion-minimal failures over $\Z$. Each has one prime label. Multiply the distinct labels occurring inside $G$ to obtain $d(G)$. The three extra entries can matter after changing coefficients. The recognition assertions are Theorems~\ref{thm:onemodule} and~\ref{thm:2730}. For instance, $11$ may divide $d(G)$ although $11\nmid2730$. Corollary~\ref{cor:localizedmodulus} determines the exact modulus condition for each fixed $R$.

\subsection{Freeness holds even for the full Monster.}
We obtain a general form of the regularity phenomenon in Theorem~\ref{thm:first}.

\begin{thm}[Asymptotic integral regularity]\label{thm:splitall}
One has a decomposition $L_n\simeq\Z[\M]^{a_n}\oplus R_n$ with
\[
                \rk_\Z R_n/d_n=O(n^{-1/4}).
\]
In odd weights the bound is $O_A(n^{-A})$ for every fixed $A>0$. For each group $G$ of odd order one has $D_G(n)/d_n=O_G(e^{-c_G\sqrt n})$ for some $c_G>0$.
\end{thm}

The first decomposition restricts simultaneously to every subgroup. The last estimate concerns a splitting over $G$ itself. Theorems~\ref{thm:oddregular} and~\ref{thm:global} prove these assertions. This answers the asymptotic question in \cite[\S7(5)]{CU} for the indicated integral forms and their base changes. The comparison with ordinary multiplicity asymptotics \cite{Larson,AB} is particularly important here. To count free integral summands one must control the extension data in every residue characteristic dividing the order.

For every good group, Theorem~\ref{thm:primerate} determines the order of magnitude of $D_G(n)$ from the prime-order subgroups alone. The distinction with ordinary multiplicities can already be exponential on a cyclic group. For instance, in class $\cl{5B}$ the leading exponent for the integral remainder is $4\pi\sqrt{(n-1)/10}$. The ordinary trace has the smaller scale $4\pi\sqrt{(n-1)/25}$. The extra contribution comes from cyclotomic summands, whose rank is four and whose trace is $-1$.
\subsection{Why the two arguments fit together.}
A regular summand has nonzero rank, but it vanishes in Tate cohomology at a nonidentity element of prime order. This is true before any asymptotics enter the problem. It explains why making the regular fraction arbitrarily close to one gives little information about the shape of the remaining series. A coefficient exponentially small relative to $d_n$ can still contribute exponential growth at a cusp.

The proofs use three features of the same operation.

\lead{Counting.}
For a $p$-group $P$ over a field of characteristic $p$, the rank of the group norm $\sum_{g\in P}g$ counts free copies. It is a useful test precisely because ordinary traces forget the extension data. To pass from estimates in the residue fields to actual integral splittings we use Lemma~\ref{lem:crt}. In the first examples a plane of order-three rotations supplies four fixed spaces with known lattice models. Counting the short orbits on their labels bounds the part the norm misses. Counting stabilizers exactly gives Theorem~\ref{thm:sharp}. For the full group a different argument is needed. The Lie algebra identities first control averages. A change of oscillator indices in characteristic two gives the pointwise estimate needed to pass from averages to individual grades in Section~\ref{sec:parity}.

\lead{Separating.}
For an involution in characteristic two the operation $\T$ commutes with tensor product and kills free summands. Its dimension is therefore a species on a full split ring after reduction. A failure obtained that way propagates to every overgroup by restriction. There are other species. For instance a four-group can detect the integer indexing a syzygy, and a cyclic group of order $p^2$ can detect the sizes of the residual Jordan blocks. In the opposite direction the main issue is to prove that the measurements used exhaust the possibilities on the grades. The interpolation in Lemma~\ref{lem:Reiner} is essential. It produces \emph{one} measurement that works for all the coefficients simultaneously.

\lead{Restricting.}
Proposition~\ref{prop:induction} reduces the positive assertion to groups generated by a normal $p$-group and one element of order prime to $p$. The element may act nontrivially even when it contributes no new obstruction on its own cyclic subgroup. Conversely, many of the larger test groups give no new measurements once the action on their smaller subgroups is known. At two, this last step requires ruling out extra measurements on groups of orders $32$ and $64$. The proof uses the residual actions on two spaces of dimension four. It is this step that permits the sharp cutoff at order sixteen for two-groups. At odd primes the normalizers of lines and planes supply genuine mixed-order obstructions.

\subsection{Tests that distinguish the phenomena.}
A useful comparison is supplied by first cohomology. For a cyclic group $C$, vanishing of $H^1(C,L_n)$ for every $n$ is equivalent to vanishing at $n=3$. Requiring the same for all subgroups of $C$ gives a stricter test. Theorems~\ref{thm:inherited}, \ref{thm:detect3} and~\ref{thm:allcyc} give the following figures.
\[
\begin{array}{lr}
\toprule
 \text{Condition on a cyclic group}&\text{Classes out of 172}\\
\midrule
 H^1(D,L_n)=0\text{ for every }D\le C\text{ and every }n &60\\
 H^1(C,L_n)=0\text{ for every }n &74\\
 \text{Every species gives a finite-level Hauptmodul}&155\\
\bottomrule
\end{array}
\]
There is also a distinction between how large the ring is and how many functions it gives. A mixed $C_4\times C_2$ and a quaternion group of order eight are good while their Moonshine rings are not finitely generated, even as rings. For the latter example the Adams operations on the grades are periodic. In the other direction, the group generated by an element of class $\cl{8E}$ admits a failure although its ring has finite additive rank. These results are proved in Theorems~\ref{thm:c8finite}, \ref{thm:8E} and~\ref{thm:smallest} and their supporting calculations.

\lead{An example of a sign.}
For $g$ of order three the local list consists of rank, trace and total Tate dimension. Indeed a nonzero evaluation on the regular lattice forces rank, and modulo that lattice the augmentation ideal squares to one. For $\cl{3A},\cl{3C}$ first cohomology vanishes \cite{BR,B3,C}. For $\cl{3B}$ take an involution $\sigma$ lifting the central involution of the quotient by the normal $3$-subgroup of the centralizer. Such a lift exists by Sylow theory. By \cite[Theorem 6.1]{B3} applied as in \cite[Corollary 3.25]{C}, it acts by $(-1)^i$ on $\widehat H^i$. The difference of Tate dimensions on a lattice is the ordinary trace of $g$, as is seen on the three local indecomposables. Apply this also on each of the two $\sigma$-eigenspaces. Writing $a_i$ for the dimension series of $\widehat H^i$ gives
\[
               a_0-a_1=T_g,\qquad a_0+a_1=T_{g\sigma}.
\]
The possible order-six elements squaring into $\cl{3B}$ give weight-two traces $78,-2,6$ \cite{CT}. Since $[q]T_g=54$ and $a_1$ has nonnegative coefficients, only $78$, the value for $\cl{6B}$, is possible. Hence $[q]a_1=12$. This fixes the order of subtraction in the odd $\cl{pB}$ formula for $a_1$ in \cite[Corollary 3.25]{C}. At $\cl{2B}$ one must likewise distinguish the weight from the exponent of $q$. The vacuum already distinguishes the signs. We use Lemma~\ref{lem:sign} throughout.

\subsection{Relation to earlier work.}
We use the integral form and modular results of \cite{BR,B3,C} and the classical Moonshine theorem. The nested examples, their lattice construction and the cusp obstruction in Theorem~\ref{thm:first} are from Blanchard and Chehimi \cite{BC}. We include the comparisons on which our arguments depend. The square-free cyclic case was announced in \cite[\S6]{Proc}. The principal new issue for cyclic groups is the passage to prime powers with their commuting twists. The order-six relation discussed in Section~\ref{sec:six} has a predecessor after localization in Urano's dissertation \cite{UranoD}. Our assertions there concern integral decompositions and their multiplicities.

We use the numbering in the second arXiv version of Carnahan and Urano \cite{CU}. Their question about the genus concerns all species simultaneously. Our criterion decides this universal assertion for an embedded group. It does not enumerate the individual species for every failing group. The earlier formal verification of an eta-quotient obstruction concerns one analytic assertion. No proof-assistant verification of the present classification is claimed.

\lead{How to read the paper.}
Parts~\hyperref[part:I]{I} and~\hyperref[part:II]{II} give the examples. For regularity follow the integral comparisons to Part~\hyperref[part:IV]{IV}. For the classification read Proposition~\ref{prop:induction}, Theorems~\ref{thm:oddcriterion} and~\ref{thm:through16}, then Theorem~\ref{thm:smallwitness} and the census in Part~\hyperref[part:XII]{XII}. One may pass from Section~29 directly to Section~31. Section~30 returns to the products of Section~27. Two dependencies deserve care. Section~19 uses only the local test of Section~97 before the subgroup counts. Section~96 uses the two flag counts of Section~109 independently of the Adams argument.
\subsection{A calculation in weight two.}
Each of the $11431$ free copies over $P_4$ gives two over $P_3$. Restricting the complement gives $176$ more. Thus the successive optima of Theorem~\ref{thm:first} read
\[
\begin{aligned}
196884 &= 11431\cdot16 + \overbrace{13988}^{\text{common complement}}\\
       &= 22862\cdot 8 + \underbrace{176\cdot 8+12580}_{\text{after restriction}}\\
       &= 23038\cdot 8 + 12580.
\end{aligned}
\]
Corollary~\ref{cor:gain} estimates this gain in large weight. How much of the rank $13988$ is needed to retain all failing evaluations? They occur on the five subgroups containing $\langle x,y\rangle$. A summand of rank $652$ is necessary and sufficient. For just the two original tests the answer is $12$, and for the last alone it is $2$. Theorems~\ref{thm:markrates} and~\ref{thm:support} give the answer in every weight.

\section*{Using the classification}\phantomsection\label{sec:guide}

\noindent The input is an embedding of a finite group $G$ in $\M$. The output is a yes or no answer to the question whether \emph{every} species gives a finite-level Hauptmodul. The table gives shortcuts when the group has a special form.

\begingroup\small
\begin{center}
\renewcommand\arraystretch{1.16}\setlength{\tabcolsep}{3bp}
\begin{tabular}{@{}p{114bp}p{253bp}p{67bp}@{}}
\toprule
Input & Test & Result\\\midrule
Cyclic & Inspect the power classes at orders $8,9,25$. & \ref{thm:allcyc}\\
Klein four & Inspect the three involutions and, in the pure $B$ case, their common centralizer. & \ref{thm:v4}\\
Two-group & Test all subgroups through order $16$. Use dimensions along all binary flags of length at most four. & \ref{thm:smallwitness}, \ref{thm:binarytest}\\
Odd order & Check the Sylow types, the actions on prime lines and the extra conditions at three. & \ref{thm:oddcriterion}\\
Arbitrary, over $\Z$ & Use the local tests on subgroups of order at most $280$ generated by at most three elements. & \ref{thm:sharp280}\\
Arbitrary, over $R$ & Keep the prime labels for the nonunits of $R$. The order bound becomes $342$. & \ref{thm:121}\\
\bottomrule
\end{tabular}
\end{center}\endgroup

\lead{An example invisible to ordinary traces.}
Take a four-group all three of whose involutions have class $2B$. Every ordinary trace on every grade is the same for the three embeddings. The common centralizer resolves the question.
\[
\begin{array}{c|r|c}
\text{Type}&|C_\M(G)|&\text{Every integral species succeeds}\\\hline
 BBB_4&8\,412\,055\,600\,858\,398\,720&\text{no}\\
 BBB_9&43\,293\,270\,343\,680&\text{no}\\
 BBB_{16}&1\,594\,506\,608\,640&\text{yes}
\end{array}
\]
For $BBB_{16}$ and $BBB_4$ the graded modules even agree in every odd residue characteristic. This proves that two must divide any universal modulus. Four more comparisons in Section~\ref{sec:2730} account for the other prime factors of $2730$.

\lead{Why the counts differ.}
Over $\Z$ the minimal classes consist of $19$ two-groups, $28$ odd prime-power groups and $71$ groups of mixed order. Retaining prime labels adds two classes at $17$ and one at $19$. For example a cyclic complement which already fails at two can mask a failure at $17$. Once two is inverted that complement can pass, making the larger configuration essential.

\lead{Two distinct inputs.}
If the embedding is given, the group tests above apply directly. If one knows only the abstract group and its module in weight two, Sections~\ref{sec:weighttwo}, \ref{sec:onemodule} and~\ref{sec:2730} show how to recover the decisions from the reduced action. The modulus concerns sufficiency of information. It does not bound the cost of finding all relevant subgroups.

\section*{Contents}
\begingroup\small
\contentslinepart{}{sec:intro}{Introduction}
\contentslinepart{I}{part:I}{The common complement}
\contentslinepart{II}{part:II}{Small groups at two}
\contentslinepart{III}{part:III}{Cyclic subgroups and the field of definition}
\contentslinepart{IV}{part:IV}{Integral freeness for the full Monster}
\contentslinepart{V}{part:V}{Local tests and multiplication}
\contentslinepart{VI}{part:VI}{Normalizers of lines and cyclic groups}
\contentslinepart{VII}{part:VII}{Families of species and the integral grading}
\contentslinepart{VIII}{part:VIII}{Odd Sylow subgroups}
\contentslinepart{IX}{part:IX}{Abelian two-groups}
\contentslinepart{X}{part:X}{Nonabelian two-groups through order sixteen}
\contentslinepart{XI}{part:XI}{Why testing through order sixteen suffices at two}
\contentslinepart{XII}{part:XII}{The obstruction list and its least modulus}
\contentslinepart{XIII}{part:XIII}{Adams operations and generation}
\contentslinepart{}{sec:outlook}{Scope, checks and open questions}
\contentslinepart{}{sec:counts}{Finite checks and table conventions}
\contentslinepart{}{endrefs}{References}
\par\endgroup
\parttop{I}{The common complement}{The common complement}{An elementary abelian group of order nine contains four subgroups of order three. We compare their fixed spaces on two integral forms. A norm calculation produces free summands. A different operation on the same spaces recovers both of the series in Theorem~\ref{thm:first}.}

\section{A comparison at two}\label{sec:comparison}
We need two different uses of the order-three orbifold. An element reversing the rotation gives an exact calculation modulo induction. A plane of rotations gives actual direct summands, even for groups centralizing a rotation. We give the details at the prime two, following Blanchard--Chehimi \cite[\S\S3--6, Appendix A]{BC} for the underlying lattice, integral comparison and plane. This also specifies which part of the modular Moonshine input we require.

\subsection{Coordinates and lifts.}
Use simple roots $a_i,b_i$ of twelve orthogonal copies of $A_2$, indexed by $\F_{11}\cup\{\infty\}$. Put $A=A_2^{12}$, $w_i=(2a_i+b_i)/3$, $H=\sum_i(a_i+b_i)$. Let $\mathcal C$ be the ternary code generated by the indicators of
\[
          B_s=\{\infty\}\cup\bigl(s+\{1,3,4,5,9\}\bigr)
          \qquad(s\in\F_{11}).
\]
Our Leech lattice is
\[
 N=A+\sum_{c\in\mathcal C}\Z\Big(\sum_i c_iw_i\Big),\quad
 N_0=\{v\in N:(v,H)\in3\Z\},\quad
 \La=N_0+\Z(H/3-a_0).
\]
For clarity, $\mathcal C$ is self-dual of minimum six, as is also checked by the $729$-word enumeration in the companion calculations. Thus $N$ is even unimodular with roots on single sites. None is in $N_0$. Both extensions of $N_0$ have index three. The new generator has squared norm four and pairs integrally with $N_0$. Outside $N_0$ in $\La$, each tripled component is a nonzero vector of $A_2$, so the squared norm is at least $24/9>2$. This gives the rootless even unimodular lattice of rank 24. Its norm-four vectors, called short, generate it. Indeed differences of simple roots at different sites identify all simple roots in the quotient, and $a_i+b_i+a_j$, $i\ne j$, kills three times the resulting class. This generates $A\cap N_0$. The block sums of $w_i$ and the new generator finish.

On each site $r$ sends $(a_i,b_i)$ to $(b_i,-a_i-b_i)$ and $j$ interchanges $a_i,b_i$. Put $z=-1$ and take the site permutations
\[
 x=(2\,8)(3\,4)(5\,9)(6\,10),\qquad
 y=(1\,7)(2\,3)(4\,8)(5\,9).
\]
They preserve $\mathcal C$. The maps $r,j$ act on glue by $1,-1$ respectively. The identity $(rH-H)/3=-\sum_i w_i\in N_0$ and $jH=H$ verify preservation of the neighbour (also $a_i-b_i\in N_0$). Use the lattice cocycle $(-1)^{(s,rt)}$ on $(s,t)$. It has the required commutator because $r+r^{-1}=-1$. Lift $r,z$ and site permutations without signs, and let $j$ multiply each momentum vector $e^s$ by $(-1)^{(s,s)/2}$ on sending it to $e^{js}$. Indeed $j$ transposes the cocycle. Write $\rho$ for the lift of $r$.

The orbifold identification \cite[Lemma 2.2 and Theorem 4.4]{ALY} gives
\[
                       U=V_\La^\rho=M^b,\qquad |b|=3.
\]
The normalizers on the two sides map onto $\Aut U$ with respective kernels $\langle\rho\rangle,\langle b\rangle$ \cite[Proposition 3.3, pp.~14--15]{CLS}. Inverting one rotation means inverting the other. Indeed the fixed algebra has the split fusion plane with quadratic form $st/3\bmod 1$ by \cite[Theorems 5.13 and 5.16]{EMS}, the twist having lowest weight $4/3$. The two extensions occupy distinct isotropic lines, distinguished by weight one. An automorphism therefore acts on them by signs of product one. A two-subgroup on either side maps injectively and lifts isomorphically on the other side by taking a Sylow two-subgroup of the preimage. We use the same letters for such simultaneous lifts. In particular
\[
          P_3=\langle j,x,y\rangle < P_4=\langle j,z,x,y\rangle
\]
are elementary abelian of ranks three and four, respectively.

\subsection{The lattice comparison.}
Let $R=\Z_{(2)}[\omega]$ with $\omega$ a primitive cubic root of unity. This is a discrete valuation ring with residue field $k_0=\F_4$. The following local form of the comparison in \cite{BC} is essential. It rules out dependence on a hidden change of integral basis.

\begin{lem}\label{lem:comp}
Under the complex identification above, $(V_{\La,\Z}\otimes R)^\rho=(M_\Z\otimes R)^b$, equivariantly for $\Aut U$.
\end{lem}
\begin{proof}
Denote the two sides by $B,D$. Projection by averaging is self-adjoint, so these forms are perfect for the same normalized pairing, by \cite[Lemma 2.43]{C} and uniqueness of the normalized form on $U$. Each is $\Aut U$-stable. On the lattice side a normalizing isometry has a signed lift normalizing $\rho$ because $1-r$ is invertible on sign characters. The remaining torus factors lie in
\[
                    A_3=\Hom(\La/(1-r)\La,\mu_3)
\]
since $(1-r)(1-r^2)=3$. Thus the lifts preserve the standard form over $R$.

For short $s$ put $X_s=(1+\rho+\rho^2)e^s$. In weight two its $A_3$-character occurs on this one line. Indeed $(1-r)\La$ has minimum twelve, and for short $s,t$ the three squared distances $(s-r^it)^2$ sum to 24. Equal characters force one of the distances to be zero. Oscillators at momentum zero have trivial character. Character projection is integral here, so the intersection of $D$ with the line is $R c X_s$ for a complex scalar $c\ne0$. Negation gives the same scale on the opposite line. The perfect pairing there gives $c^2\in R^\times$ since $(X_s,X_{-s})=\pm3$. Also $(X_s)_1X_s=2X_{-s}$ by the lattice field formula, so $2c\in R$. Hence $c\in R^\times$.

We recall why short orbit sums generate $B/2B$, spelling out the separation argument in this characteristic. The basis $a_i,b_i$ is available locally since $3A\subset\La$ has odd index. Write $a_i=u_i+v_i$, $b_i=\omega u_i+\omega^2v_i$ in dual isotropic eigenbases. The coordinates $(t,t')$ of a reduced momentum are related by Frobenius. For short vectors both are nonzero. With $Y(v,z)=\sum v_n z^{-n-1}$ one has
\[
 (X_s)_1X_{-s}=3\sum_{i,j}t_i t'_j u_i(-1)v_j(-1)\vac.
\]
To see this, sum the opposite-pair terms $(s(-1)^2+s(-2))/2$ over the three rotations before reducing. The linear term and the two pure squares cancel. The choices $s=a_i-r^da_j$, $i\ne j$, give both off-diagonal units and the diagonal sum by Fourier inversion in $d$. Thus all traceless matrices are available.

For traceless $F$ write
\[
       D_m(F)=\sum_{i,j,n} F_{ij} n^m {:}u_i(-n)v_j(n){:},
       \qquad 0^0=1.
\]
Mode one gives $D_0(F)$. The Heisenberg relations give $[D_0(F),D_0(G)]=D_1([F,G])$, the normal-ordering constants cancelling. Traceless matrices are spanned by such brackets, using a third index. Hence $D_0(F)-D_1(F)$ preserves the generated algebra. This operator retains the even frequencies, whose terms commute. On a fixed weight take its $4^d$-th power with $4^d$ larger than the weight. All nonzero frequencies disappear by moving the positive modes to the right. The surviving scalar at momentum $(t,t')$ is $(t')^tFt$. These scalars distinguish the matrices $t(t')^t$, since a difference orthogonal to all traceless matrices is scalar and has rank at most two. Interpolation gives projection onto each such label within a weight. Over $\F_4$ this label even determines the reduced momentum up to rotation.

Apply $Y(X_s,z)$ to the orbit sum of a state at momentum $m$. Of the three resulting orbit sums at $m+r^i s$, the aligned one at $m+s$ can be isolated whenever the first coordinates $\bar m,\bar s$ are independent, or $\overline{m+s}=0$. This follows immediately by comparing first coordinates up to nonzero scalar. One can follow a sequence of such isolated steps to any momentum. For a target with nonzero first coordinate, induct on its length as a sum of shorts. A single step suffices at length one. For a sum $m+a+t$ with $a,t$ short, choose a short $c$ whose first coordinate lies outside the span of $\bar m,\bar a,\bar t$. First reach $m+c$, then append $a,t,-c$. Directions $a_i-a_\infty$ for $0\le i<4$ suffice. For a zero first coordinate reserve any final short step and apply the preceding construction to the penultimate point.

At a point of nonzero first coordinate one may insert loops $c,-c$ for every short direction outside its line. These span modulo two. Indeed the line excludes two-site differences on at most one support pair, and varying the first root among $a_i,b_i,-a_i-b_i$ against an allowed partner gives differences of determinant three on that site. For a zero target coordinate insert the loops at the penultimate point. For each aligned path, the ordered lattice product after projection gives the orbit sum of
\[
      \pm\prod_{i>j}(z_i-z_j)^{(s_i,s_j)}
      \prod_i H_{s_i}(z_i)e^{\sum s_i},
      \qquad H_s(T)=\exp\left(\sum_{d>0}s(-d)T^d/d\right).
\]
Use the integral coefficients before reduction. Divide by the scalar factor in iterated Laurent series, a finite operation per coefficient in the indicated expansion order. Taking all non-loop and return degrees zero gives arbitrary products of the oscillator generators at the target. These span by \cite[Proposition 4.7]{McR}, since $H_{s+t}=H_sH_t$ makes a local basis change triangular in degree. Orbit sums span by averaging. Nakayama weight by weight now gives $B\subset D$, and perfectness gives equality.
\end{proof}

\subsection{A plane and four projections.}
Call $A'\simeq C_3^2$ pure if all eight nonidentity elements are in $\cl{3B}$. We review the plane of \cite[Appendix A]{BC}. The trace of $b$ on $M_2$ is $54$, since the dimension of $U_2$ is $144+196560/3=65664$ and the opposite eigenspaces pair. The traces in classes $\cl{3A},\cl{3B},\cl{3C}$ are $783,54,0$ \cite{CT}. Thus $b$ is in $\cl{3B}$.
Identify $A_3$ with $\La/(1-r)\La$ by
\[
           s\longmapsto t_s,\qquad t_s(e^\lambda)=
           \omega^{(s,(1-r)\lambda)}e^\lambda.
\]
The resulting alternating pairing modulo three is perfect by unimodularity and $(1-r)(1-r^2)=3$. For $p=2a_0+b_0$ we have $(1-r)p=3a_0$, so $t_p$ has kernel $N_0$ on momenta. The preimage of $A_3$ in the Monster normalizer is extraspecial of order $3^{13}$ with centre $\langle b\rangle$ \cite[Proposition 3.3]{CLS}. The preimage $A'$ of the line of $t_p$ is elementary abelian. Indeed $z$ inverts the line and centralizes $b$, so we can adjust a lift $h$ of $t_p$ by a power of $b$ to be inverted by $z$. Its cube is then simultaneously fixed and inverted. All three $hb^i$ are conjugate by the extraspecial commutator.

There are $65340$ short vectors in $N_0$. Of these $18\binom{12}2$ come from the root lattice, and $264\cdot 3^5$ from the weight-six words, with three choices of distinct $H$-residue per occupied site. Thus the trace of $h$ on $U_2$ is $144+21780-(65520-21780)/2=54$. On the other two $b$-eigenspaces the trace vanishes by conjugacy inside the extraspecial group. This proves purity. Moreover $P_4$ normalizes $A'$. The site operators fix $p$, $z$ negates it and
\[
       jp=-p+3(a_0+b_0),\qquad 3(a_0+b_0)=(1-r)(a_0+2b_0),
       \qquad a_0+2b_0\in N_0.
\]
Inverting $r$ negates the pairing modulo three. In particular $x,y$ centralize the plane, since they fix $b$ and the label $t_p$ and have order two.

\begin{lem}\label{lem:plane}
Let $P$ be a two-group normalizing a pure plane $A'$ and fixing at least one line of it as a set. Over a field of characteristic two or a ring in which three is invertible, the degree $n$ module $W$ is a $P$-summand of
\[
              \bigoplus_{[L]}\Ind_{P_L}^P W^L,
\]
over the orbits of lines $L$ with stabilizers $P_L$. The fixed-line condition holds for elementary abelian $P$.
\end{lem}
\begin{proof}
Write $e_S$ for averaging over $S$. The idempotents $e_{A'}$ and $e_L-e_{A'}$ are pairwise orthogonal and sum to one, by counting the lines through each element. The latter pieces embed split in the indicated induced spaces, and the fixed line supplies a split copy of $e_{A'}W$. Commuting involutions on $\F_3^2$ are simultaneously diagonalizable.
\end{proof}

\subsection{Two involution signs.}
\begin{lem}\label{lem:sign}
In each weight $n$, at an involution $s$, the lattice over $\Z_2$ splits into regular modules and lines of sign
\[
       \epsilon_s(n)=
         \begin{cases}1&s\in\cl{2A},\\(-1)^n&s\in\cl{2B}.\end{cases}
\]
The conclusion holds integrally as well.
\end{lem}
\begin{proof}
Recall the elementary integral classification. The two eigenlattices have sum of index a power of two with quotient killed by two. In their half-lattices the glue is the graph of an isomorphism of binary subspaces, since neither projection has a kernel. Choose bases lifting matched binary bases (elementary matrices lift). Each matched pair yields a regular summand and all unmated vectors give lines. The multiplicities follow from rank, trace and rank of $1+s$ modulo two. In particular the multiplicities add under direct sum and can be read after unramified scalar extension.

For $j$, the two nontrivial eigenspaces of either rotation are interchanged. Over $R$ their sum is regular for $j$, so Lemma~\ref{lem:comp} lets us compute nonregular summands in $V_{\La,\Z}\otimes R$. The local basis $3a_i,3b_i$ gives one partition per oscillator alphabet and a momentum label. Fixed labels have even oscillator degree and sign $(-1)^n$. In weight two there are twelve oscillator labels and $264$ fixed short momenta, giving trace $276$. Thus $j$ is in $\cl{2B}$, since the other involution trace is $4372$.

For $x$, the trace on $U_2$ is $4^2+4320/3=1456$. Here the first term is the trace on the two opposite oscillator factors. A short rotation orbit fixed by $x$ is fixed pointwise, since $x$ commutes with $r$. The short counts used here and below can be checked by the elementary enumeration in Section~\ref{sec:counts}. The trace is $(\Tr(x)+2\Tr(xb))/3$ on $M_2$ with the traces on the right taken in $M_2$. Among the order-six classes squaring into $\cl{3B}$, the only one cubing into $\cl{2A}$ is $\cl{6D}$, of trace $-2$, while the other two have traces $78,6$ and cube into $\cl{2B}$ \cite{CT}. Thus $x$ is in $\cl{2A}$. Moreover for every nonidentity $b'\in A'$ the pair $(x,b')$ is conjugate to $(x,b)$, since the product determines the ordered pair by powering. In $V_{\La,\Z}\otimes R$ the action of $x$ permutes an actual basis without signs. The rotation-fixed summand therefore has no negative lines. By Lemma~\ref{lem:plane} the same holds on the entire Moonshine module. This proves the assertion, including descent by the multiplicity description.
\end{proof}

For a cyclic group of order two the representation subring generated by the grades admits only the three evaluation rules rank, ordinary trace and total dimension of the mod-two Tate quotient. Indeed the regular class $D$ satisfies $D^2=2D$ and tensoring it with a line leaves it unchanged. The sign class squares to one. The three evaluations separate the three additive basis classes. Over $\C$ a subalgebra of this product has only the restrictions of the coordinate characters, since any unital subalgebra of $\C^s$ is constant on the blocks of a partition and contains their indicators by interpolation. This argument applies even when the species was initially defined only on the Moonshine subring. The Tate series is $T_{\cl{2A}}$ or $-T_{\cl{2B}}(\tau+1/2)$ by Lemma~\ref{lem:sign}. A half-translation of a finite-level Hauptmodul is again of finite level, since conjugation carries $\Gamma_0(4N)$ into $\Gamma_0(N)$. This settles rank one.

\section{Exponential decay of the nonfree fraction}\label{sec:free}

\subsection{Detecting integral copies.}
For a finite $p$-group $P$ in characteristic $p$, put
\[
        \delta_P(W)=\dim W-|P|\rk\left(\sum_{s\in P}s:W\longrightarrow W\right).
\]
This is the dimension left after removing all free summands. Indeed the norm spans the socle of the local algebra $kP$, so any vector with nonzero norm generates a regular copy. This copy splits by self-injectivity. Repetition proves the formula. In particular $\delta$ is additive, unchanged by extension of fields and monotone on summands. Induction from $H$ increases it by at most $[P:H]$.

\begin{lem}\label{lem:crt}
Let $G$ be a nontrivial finite group and $L$ a $\Z[G]$-lattice. If $L/pL$ has at least $t$ regular direct summands for every prime $p\mid |G|$, then $L$ has at least $\max(0,t-1)$ regular direct summands. It has at least $t$ if its rationalization contains at least $t+1$ regular summands.
\end{lem}
\begin{proof}
The case $t=0$ is immediate, as is $t=1$ without the extra rational copy. For the other cases we have at least two rational regular copies. Indeed, lifting the generators at a divisor of $|G|$ gives a rational embedding of $\Q[G]^t$, which splits, and in the remaining case $t=1$ we have the extra copy. Fix projections onto two rational regular summands. Outside a finite set of primes $S$ containing the divisors of $|G|$ the decomposition with these two factors is integral locally, by clearing denominators in the maps and their inverses.

Choose $v\in L$ generating a split regular copy modulo every prime in $S$ by Chinese remaindering, using semisimplicity away from $|G|$. Indeed at any such extra prime a full lattice in a rational regular summand reduces to a regular module by its Brauer character. Take the saturated lattice obtained by intersecting the rational summand with $L$.

Make the first projection of $v$ generate rationally by adding a multiple of a fixed integral vector projecting to a nonzero scalar times the identity of the first factor. The determinant in the multiple is a nonzero polynomial and we use multiples vanishing modulo all primes of $S$. Outside $S$ the first projection now works except at finitely many primes. At each of those primes prescribe the \emph{second} projection to be the group-ring identity modulo that prime. Make these changes simultaneously by adding a vector of $L\cap\ker(\text{first projection})$ vanishing modulo the primes in $S$. This is possible by Chinese remaindering since locally outside $S$ this kernel maps onto the second factor.

Thus the orbit of the adjusted vector is independent modulo every prime and spans a primitive abelian sublattice. Extend the identity-coordinate functional on it to a $\Z$-linear functional $\lambda$ on $L$. Then
\[
                         v'\longmapsto \sum_{g\in G}\lambda(g^{-1}v')g
\]
is a retraction. At each bad prime the complement has at least $t-1$ regular summands by Krull--Schmidt. The rational count has dropped by one as well. Induct, retaining any extra rational copy at each step.
\end{proof}

\begin{lem}\label{lem:serre}
For each finite $p$-group $P$ there is a constant $C_P$ with
\[
           \delta_P(W)\le C_P\max_{E\le P\ \mathrm{elementary\ abelian}}\delta_E(W).
\]
\end{lem}
\begin{proof}
Split off the free part. The socle of the remainder has dimension $\dim\widehat H^0(P,W)$ since its norm is zero. Its injective envelope is a sum of this many regular copies, so it suffices to bound this Tate dimension. If $P$ is not elementary abelian, Serre's Bockstein theorem \cite{Serre} gives a zero product of Bocksteins of nonzero maps $P\to C_p$. Each factor is represented up to a unit by the inflated two-step periodic sequence for $C_p$ with both middle terms $k[P/H]$, $H$ the kernel. Tensoring with $W$ and breaking the sequences at their middle images, the composite of the connecting maps starting in $\widehat H^0(P,W)$ is zero by the Yoneda description of cup product. The initial dimension is at most the sum of the dimensions of the kernels of the successive maps. By exactness and Shapiro each is bounded by $\dim\widehat H^i(H,W)$ for one of the proper subgroups and one of finitely many degrees $i\ge0$. These dimensions are $O_P(\delta_H(W))$ by splitting off free modules and using the ordinary cochains in positive degree. Induction proves the lemma.
\end{proof}

\subsection{Independent pieces of the oscillator algebra.}
Suppose that a finite $p$-group $Q$ acts faithfully by integral isometries on an even positive definite lattice $J$ of rank $d>0$. Allow any compatible action on the associated lattice space which acts on the oscillators in the natural way and permutes the momentum lines up to scalars. Work in characteristic $p$ using the standard integral oscillator form. The action on $J/pJ$ need not be faithful.

\begin{prop}\label{prop:fock}
For some $\epsilon>0$ the degree-$n$ defect of the lattice space is
\[
                    O\!\left(\exp\bigl((2\pi\sqrt{d/6}-\epsilon)\sqrt n\bigr)\right).
\]
\end{prop}
\begin{proof}
Use the basis of oscillator variables given by coefficients of $H_s$ for a basis of $J$. A change of coordinates splits this algebra as a tensor product of graded $Q$-algebras
\[
                      \bigotimes_{\substack{m\ge1\\p\nmid m}} W[m],
\]
where $[m]$ multiplies all degrees by $m$ and $W$ is independent of $m$. We give the construction to keep track of the integral group action. Put
\[
 E_p(T)=\exp\Big(\sum_{j\ge0}T^{p^j}/p^j\Big)
        =\prod_{(a,p)=1}(1-T^a)^{-\mu(a)/a}.
\]
The product follows by taking logarithms and proves $p$-integrality using the binomial coefficients of $p$-integral exponents. Write
\[
             H_s(T)=\prod_{\ell\ge1} E_p(Y_{s,\ell}T^\ell).
\]
The change is triangular with unit diagonal. In the transformation law $H_{s+t}=H_sH_t$, taking logarithms in characteristic zero shows that the variables with indices $mp^j$ transform among themselves, with rules identical for each $m$. The original change and its inverse are integral at $p$, so these rules survive reduction. This is the usual $p$-typical splitting.

The $m=1$ factor is faithful. Indeed, for any nonzero entry $c$ in a column of $g-1$ set just the corresponding first variable equal to an indeterminate $u$ and all other variables to zero. If $g$ acted trivially on this factor we would have $E_p(uT)^c=1$ in characteristic $p$. Its first nonconstant term is in degree $p^{v_p(c)}$, a contradiction. This argument sees even an isometry reducing to the identity on $J/pJ$.

Take a finite faithful graded truncation $B$ of $W$ including degree zero. Matrix coefficients of $B$ separate the elements of $Q$ and contain the constants. Their products of bounded length span all functions on $Q$, by multiplying separating affine functions to make each point indicator. Consequently for a fixed $l$ the coefficients of $B^{\otimes l}$ span $k^Q$, padding by constants. Some coefficient has nonzero sum over $Q$, so $B^{\otimes l}$ contains a free copy by the norm criterion. Decomposing by the $l$ individual degrees shows that a single tuple $(j_1,\ldots,j_l)$ already works.

Let $r=e^{-\beta/\sqrt n}$ with $\beta=\pi\sqrt{d/6}$. Group indices $m$ prime to $p$ in $[\sqrt n,2\sqrt n]$ into disjoint blocks of length $l$, discarding an incomplete block. In the dimension series evaluated at $r$, the free copy just found contributes at least $|Q|e^{-2\beta\sum j_i}$ per block, while the entire block contributes at most
\[
              \left(\prod_{i\ge0}(1-e^{-\beta p^i})^{-d}\right)^l .
\]
Thus a fixed positive fraction can be removed in each block. The diagonal tensor of a free module with any module is free. Only the tensor of the remaining parts can contribute defect, even after tensoring with the momentum space and the unused factors. The weighted sum of defects is therefore at most
\[
           e^{-c\sqrt n}\sum_{\lambda\in J}r^{(\lambda,\lambda)/2}
                         \prod_{i\ge1}(1-r^i)^{-d}
\]
for some $c>0$ and all large $n$. The theta sum is $O(n^{d/4})$ by a Gaussian estimate. The logarithm of the product is at most $d\pi^2\sqrt n/(6\beta)$ by comparison with the integral of $-\log(1-e^{-x})$. Divide by $r^n$ and absorb the polynomial loss into the exponential.
\end{proof}

\begin{thm}\label{thm:plane}
Let $P$ be a Monster two-group each of whose elementary abelian subgroups normalizes some pure $\cl{3B}$ plane. Then there are $\epsilon_P>0$ and split decompositions
\[
            L_n\simeq\Z[P]^{a_n}\oplus R_n,\qquad
            \rk R_n/d_n=O_P(e^{-\epsilon_P\sqrt n}).
\]
In particular the conclusion holds for every two-subgroup of the normalizer of one such plane.
\end{thm}
\begin{proof}
Work first over $\F_4$. For each elementary subgroup apply Lemma~\ref{lem:plane}. A stabilizer $Q$ of a line $L$ acts on the fixed summand $W^L$ through the rotation-fixed Leech algebra by Lemma~\ref{lem:comp} and conjugacy. Lift $Q$ through the order-three kernel in the lattice normalizer. Its projection to $O(\La)$ is faithful, since torus elements in the normalizer must commute with the rotation and form the three-group $A_3$. The lifted action on the lattice space is precisely of the kind used in Proposition~\ref{prop:fock}. Averaging over $\rho$ commutes with $Q$, including elements inverting $\rho$. Thus the defect on the fixed summand is bounded by that on the entire lattice space. Induction and Lemma~\ref{lem:serre} give the desired exponential saving from $\exp(4\pi\sqrt n)$ modulo two. The modular rank is unchanged over $\F_2$, and Lemma~\ref{lem:crt} loses at most $|P|$ further dimensions. Finally $d_n=\exp(4\pi\sqrt n+O(\log n))$ by the classical coefficient estimate for $j$, or by the upper bound from its product expression and a lower bound from $24$ partitions of nearly equal sizes in $1/\Delta$. This proves the claim.
\end{proof}

\section{A common complement}\label{sec:joint}
In characteristic two let $\T_s W=\ker(1+s)/\im(1+s)$ for an involution $s$. The map induced by tensoring fixed representatives is a natural isomorphism
$\T_s W\otimes\T_s W'\to\T_s(W\otimes W')$. Indeed it is well-defined since a boundary times a fixed vector is a boundary, and it is an isomorphism by decomposition into trivial and regular blocks. This argument also proves compatibility with commuting operators. On a permuted basis $\T_s$ retains the individually fixed labels. In particular iteration and dimension after reduction give unital maps on the full integral Green ring.

\subsection{The series.}
Use the two maps of \cite[\S2]{BC} in the indicated order, applying the rightmost operation first,
\[
 \phi_3=\dim\T_y\T_x\T_j,\qquad
 \phi_4=\dim\T_y\T_x\T_z\T_j .
\]
Here the argument is reduced modulo two. Computations over $k_0$ do not change the dimensions. For either rotation $c=b,\rho$, the inclusion of the fixed space induces an isomorphism at $\T_j$ since the other two eigenspaces are exchanged. This respects all the remaining involutions. Hence the calculation can be made directly on $V_\La$ by Lemma~\ref{lem:comp}. Inverting a complete symmetric function series transposes the Schur labels up to sign, so $z$ transposes the partition in every alphabet and negates the momentum. See also \cite[proof of Theorem 5.3]{BR}. The site orbits of $\langle x,y\rangle$ have lengths $1,1,2,2,2,4$, doubled on the alphabets by $j$. With
\[
 \mathcal D=(2,2,4,4,4,8),\qquad J_0=\La^{j,x,y}
\]
the two series are
\begin{align*}
 f_{\phi_3}&=\frac{\sum_{\lambda\in J_0}q^{(\lambda,\lambda)/2}}
                   {\prod_{d\in\mathcal D}\eta(d\tau)},\\
 f_{\phi_4}&=q^{-1}\prod_{d\in\mathcal D}\prod_{m\text{ odd},\,m\ge1}(1+q^{dm})
     =\frac{\eta(4\tau)\eta(8\tau)^3}{\eta(2\tau)^2\eta(16\tau)\eta(32\tau)} .
\end{align*}
Indeed $z$ leaves only zero momentum and self-conjugate partitions, counted by their distinct odd diagonal hook lengths.

For a finite-level Hauptmodul with a simple pole at infinity, a positive rational value of $\alpha=\lim_{u\to\infty}\log|f(i/u)|/(2\pi u)$ must have integral reciprocal \cite[\S2]{BC}. The cusp zero must be equivalent to infinity by some $\gamma$ with bottom row $(c,0)$, giving $\alpha=c^{-2}$. With $T$ the unit translation, $T\gamma T\gamma^{-1}$ has rational trace $2-c^2$. A positive power lies in $\Gamma_0(N)$ by finite index. Its trace is a monic integral polynomial in $2-c^2$, proving integrality. Eta inversion and polynomial growth of the theta sum give respectively
\[
         \alpha_3=\frac1{24}\sum_{d\in\mathcal D}d^{-1}=\frac5{64},
          \qquad \alpha_4=\frac5{256}.
\]
The two reciprocals exclude the Hauptmodul property.

Apply Theorem~\ref{thm:plane} once to $P_4$. The free part restricts to a free module over $P_3$, and in both cases it is killed already by $\T_j$. Hence
\[
         \phi_4(L_n)=\phi_4(R_n),\qquad
         \phi_3(\Res L_n)=\phi_3(\Res R_n)
\]
for this very same $R_n$. These are full-ring identities. No choice of decomposition has been made inside the vertex algebra. Scalar extension preserves the split free estimate.

\subsection{Two surviving states.}
All modes descend through each Tate operation since the product of an invariant with a boundary in either order is a boundary. The two inclusions used above preserve modes. This is why it is legitimate to compute products in the ambient lattice model, although averaging on that model need not preserve products.

In weight two, after all four operations, the two length-two alphabet orbits give the only labels. For $i=0,\infty$ put $A_i=3a_i$, $B_i=3b_i$. The two surviving classes $w_i$ have representatives $A_i(-1)B_i(-1)\vac$ in the ambient lattice model. Writing $A=A_i,B=B_i$, the single and double contractions, computed integrally, give
\begin{align*}
      (w_i)_1w_i&=18\big(B(-1)^2+A(-1)^2-A(-1)B(-1)\big)\vac,\\
      (w_i)_3w_i&=(18^2+9^2)\vac=405\vac.
\end{align*}
The mixed terms vanish by orthogonality. Thus the reduced product is zero and the vacuum pairing is the identity matrix, with the vacuum surviving in every step. In particular these assertions hold over $k_0$. The computations also determine the zero product and nonsingularity over the prime field by faithful scalar extension.

\subsection{One test for all the eta products.}\label{sec:returns}
Write $\eta_j=\eta(j\tau)$, $f=\prod\eta_j^{e_j}$, $\sum e_j=0$. Take $L$ a multiple of all indices, with $\sum je_j,\sum(L/j)e_j$ divisible by $24$. By \cite{Eta}, $f$ is modular on $\Gamma_0(L)$ with the quadratic character of $\prod j^{e_j}$. Thus we require this product to be a square. A nontrivial character persists at every higher level since its nontrivial residue classes contain integers prime to the new level. At denominator $c\mid L$ there are $\varphi((c,L/c))$ cusps indexed by unit numerators modulo $(c,L/c)$, of order
\[
               -L\rho_c/(c^2,L),\qquad
       \rho_c=-\tfrac1{24}\sum_j e_j(c,j)^2/j.
\]
For identities bound poles by the worst order at each cusp. An ordinary $T_g$ at a valid level \cite[Appendix A]{DGO} adds at most $\psi(L)=[\SL_2(\Z):\Gamma_0(L)]$ in total by the covering degree, since any cofinite noncompact hyperbolic orbifold has area at least $\pi/3$ by the signature formula. Agreement past the total pole bound proves equality. We compute the coefficients of $T_g$ from $q,q^2,q^3,q^5$ by \cite[(9.1)]{Bor}.

\begin{prop}\label{prop:returns}
Suppose $f$ has trivial character and starts with $q^{-1}$. For every polar cusp choose $\sigma=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\in\SL_2(\Z)$ taking infinity to it, with $c>0$. Write $f(\sigma\tau)\sim A e^{2\pi i(\theta-\rho_c\tau)}$ with $A>0$. Then $f$ is a finite-level Hauptmodul if and only if at each pole $A=1$ and the matrix
\[
             M=\sigma\begin{pmatrix}1&\theta\\0&\rho_c\end{pmatrix}
\]
preserves the following function of nonzero rational columns, where $\gcd$ is extended by homogeneity:
\[
          D(v)=\sum_j (e_j/j)\gcd(jv_1,v_2)^2,\qquad
               D(Mv)=\det(M)D(v).
\]
\end{prop}
\begin{proof}
An equivalence carrying infinity to the pole must be $M$ up to translation of the input by an integer, by comparing leading terms. With $g_j=(c,j)$ the eta law \cite{DLMF} gives
\[
 A^2=\prod_j(g_j/j)^{e_j},\qquad
 \theta=-\frac{a+d\rho_c}{c}-\frac12\sum_j e_j\,s(aj/g_j,c/g_j)
\]
with Dedekind sum $s$. Indeed factor $\operatorname{diag}(j,1)\sigma$ as a unimodular matrix with first column $(aj,c)^t/g_j$ times an upper triangular matrix of diagonal $g_j,j/g_j$. The common weight cancels. The same factorization for integral matrices of positive determinant shows that on the cusp with primitive column $v$, the initial exponent of $f\circ M$ in the unscaled coordinate $q$ is $D(Mv)/(24\det M)$.

Thus the condition says that $f\circ M$ and $f$ have identical divisors on a common congruence cover. Neither has interior zeros or poles. Their quotient is constant and its limit at infinity gives one. The stabilizer is discrete by local injectivity at a regular point. It has one pole orbit, simple since the width at infinity is one. This proves sufficiency.

For an exact finite test clear denominators. For each $j$ and $U=I,M$ divide $\operatorname{diag}(j,1)U$ by the gcd of its entries. The gcd of the coordinates of its value on a primitive column divides the resulting determinant by adjugation. Hence it suffices to test the projective line modulo the lcm of these determinants. This is the calculation in \texttt{returnmap}, using the least admissible $L$ above.
\end{proof}
\parttop{II}{Small groups at two}{Small groups at two}{Two questions can already be decided in small order. Can the obstruction occur in a cyclic group? How small can the elementary abelian rank be? The last section computes the exceptional rank on the original pair in every weight.}

\section{Local calculations and the choice of a species}\label{sec:local}

We record a convention concerning negative examples. Even if the ambient ring is taken to include non-finitely generated torsion-free modules $D$ of finite rational rank, reduction modulo $p$ and $p$-adic completion give homomorphisms of split rings to the corresponding finite-dimensional and lattice rings. Indeed the dimension of $D/pD$ is bounded by the rank, since any dependence over $\Q$ among lifts can be made primitive integral. Lift a basis. It is a basis modulo $p^j$ for every $j$, by successive division and torsion-freeness. Those reductions commute with tensor products, so their inverse limits do also, by finite freeness. Thus negative witnesses constructed in either ring can be evaluated on the full ambient ring whenever defined there. They need not be extended from a subring by a choice of a character.

\begin{lem}\label{lem:Reiner}
Suppose the images of the grades in the split rings of $\Z_p[G]$-lattices for $p\mid |G|$ lie in specified local subalgebras after complexification. Suppose further that, on each such subalgebra, a finite list of complex characters separates elements modulo nilpotents. Then every Moonshine species agrees on \emph{all grades at once} with a character on one of these lists, provided $|G|>1$.
\end{lem}
\begin{proof}
Work with the split ring of finitely generated integral lattices, which maps to the ring in Definition~2.1 of \cite{CU}. Pull the given species back to the subring generated by the actual grades. The map from the lattice ring to the product of the local lattice rings has torsion kernel by Reiner's genus theorem \cite{Reiner}. Here is the argument needed for this assertion.

A difference in the kernel is $[L]-[L']$ with local isomorphisms at $p\mid |G|$ by Krull--Schmidt over complete discrete valuation rings. Choose an equivariant map $L\to L'$ inducing isomorphisms modulo these primes, by Chinese remaindering in the lattice of homomorphisms (linear equations commute with flat base change). This is injective with cokernel $T$ of order prime to $|G|$. Choose a free $\Z[G]$-module $F$ of finite rank mapping onto $T$, with kernel $K$. The fiber product of $L'$ and $F$ over $T$ splits as both $L\oplus F$ and $L'\oplus K$. Indeed the latter extension is killed by $|T|$ by lifting multiplication by $|T|$ on $L'$, and by $|G|$ by summing translates of an abelian section. Hence the difference is $[K]-[F]$. At the bad primes $K$ equals $F$ locally. By Lemma~\ref{lem:crt} all but one regular copy can be split off $K$. Thus this difference belongs to a finite list by Jordan--Zassenhaus finiteness in bounded rank. The kernel is a finite group.

After complexification there is therefore an injection into the product of local rings. The kernel of the indicated character evaluations consists of nilpotents, which every complex character kills. The interpolation argument for a finite product of copies of $\C$ now applies. In particular the list can be used on a smaller algebra than the full Adams closure.
\end{proof}

The following observation often removes a finiteness check on indecomposable summands. By a list on the grades we mean a list of simultaneous value sequences, one entry for each weight.
\begin{lem}\label{lem:lists}
For a finite group over a finite extension of $\Z_p$, or a countable field, suppose the characters of the full complexified split ring give only finitely many lists on the grades. They separate the grade algebra modulo nilpotents. To prove this finiteness inductively it suffices, after the proper subgroup checks, to consider characters vanishing on all proper inductions.
\end{lem}
\begin{proof}
The algebra has countable dimension. For lattices over the ring of integers $R$ with maximal ideal $\mathfrak m$, reduction modulo $|G|\mathfrak m$ suffices in each rank. Averaging a lift of an isomorphism gives an integral intertwiner unchanged modulo $\mathfrak m$. A non-nilpotent element can be inverted and a field quotient taken. It still has countable dimension over $\C$, hence equals $\C$: the inverses of $u-c$, $c\in\C$, would be independent for transcendental $u$. This proves separation by full characters and thus by one representative of each list on the grades.

If a character detects $\Ind_H^G X$ and an element $a$ of the grade algebra vanishes under all the restricted lists for $H$, then $\Res_H a$ is nilpotent. Thus $a^m\Ind_H^G X=0$ for some $m$, by the tensor identity. The character kills $a$. Interpolation on the finite set of restricted lists shows that it agrees with one of them throughout the grade algebra.
\end{proof}

\subsection{Induction and the multiplicity at full support.}
Fix $D=P\rtimes A$, where $P$ is a $p$-group and $A$ cyclic of order prime to $p$. Use the direct limit of the complexified split lattice rings over finite unramified extensions of $\Z_p$. Each inclusion is injective by restriction of scalars and the limit still has countable dimension. An indecomposable on $P$ is called relative if it is a summand of induction from a proper subgroup.

\begin{lem}\label{lem:cliff}
Factor the ring on $D$ by the span of all proper inductions. As a vector space the quotient has one coordinate for each pair $(X,h)$ of an $A$-invariant nonrelative indecomposable type on $P$ and a generator of $A$. Choose an extension of $X$ to $D$. The coordinate is the Brauer trace of $h$ on the multiplicity space of $X$ relative to this choice. In particular every lattice relative on $P$ vanishes there.
\end{lem}
\begin{proof}
In each finite calculation we can split all residue division rings. Indeed endomorphisms commute with flat extension and the division rings are finite fields. After unramified splitting, lift idempotents by completeness. The radical modulo $p$ stays nilpotent, so the new types persist. Multiplicities on restriction to $P$ are read by $\operatorname{Hom}_P(X,-)$ modulo radical maps, that is, modulo maps whose every composite back to $X$ is a nonunit.

Induction within $P$ preserves indecomposability. At a normal step of index $p$, restriction gives $p$ conjugates. Commuting endomorphisms modulo the radical on restriction give equal scalars on unlike types. On repeated types they centralize a weighted cyclic shift with scalar $p$th power, a single Jordan block in the residue field. Either algebra is local, so no proper idempotent occurs.

Consequently every type $X$ on $P$ is $\Ind_B^P U$ for a smallest $B$, unique as a pair with $U$ up to conjugacy. Restrict another minimal induction to $B$. Some double-coset summand contains $U$, hence comes from all of $B$ by minimality and transitivity of induction. The stabilizer $A_0$ of $X$ fixes some such pair. In fact a pair stabilizer in $P\rtimes A_0$ surjects onto $A_0$, so use conjugacy of complements by Schur--Zassenhaus.

Extend $U$ to $B\rtimes A_0$ by an intertwiner lifting a generator. Scale it after finite extension so its $|A_0|$th power has residue one. Multiply by the inverse $|A_0|$th root of this power by Hensel lifting in the complete commutative algebra generated by the power. The root exists by the prime-to-$p$ order. Induce to $P\rtimes A_0$ to extend $X$. Its character twists induced on to $D$ sum to $\Ind_P^D X$ and are indecomposable by transitivity on distinct restricted types. These exhaust the possibilities by splitting from induction of restriction and Krull--Schmidt. Thus only $B=P$, $A_0=A$ can contribute. The extensions for fixed $X$ differ by line twists, distinguished on the multiplicity space.

If a proper subgroup projects onto $A$, its induction restricts to relative terms by Mackey. Otherwise induction factors through $P\rtimes A'$ with $A'<A$, and a generator of $A$ has trace zero on the induced multiplicity space. Conversely, among twists of a fixed extension the span of inductions from all such $P\rtimes A'$ contains every class function on $A$ vanishing on generators by ordinary Fourier inversion. This proves the assertion.
\end{proof}

The span is an ideal by the tensor identity. Equivalently we have multiplied by the Burnside idempotent with mark one only at $D$. It exists by triangularity, restricts to zero on proper subgroups and differs from the unit by a sum of proper inductions. By Lemma~\ref{lem:lists}, once the proper lists are finite only this quotient needs to be calculated. Every character of a finite-dimensional unital subalgebra of the quotient extends to the quotient: isolate its nonzero local idempotent and take a field quotient there as in Lemma~\ref{lem:lists}.

\begin{lem}\label{lem:fullmark}
Suppose the only nonrelative types required on restriction of the grades to $P$ are the unit and possibly a second type $B$ with a chosen extension squaring, modulo relative terms, to a line $\nu$ inflated from $A$. For each generator $h$ use the two traces of Lemma~\ref{lem:cliff}, adding the second with factor either square root of $\nu(h)$ consistently across the grades. This gives all additional tests and each is necessary. With only the unit take the first trace alone.
\end{lem}
\begin{proof}
In the quotient the twists of the two types span exactly the algebra of functions on the generators with a square root of $\nu$ adjoined, by the coordinate description and multiplication by lines. Apply the preceding extension argument, and restrict the resulting characters to the integral grades.
\end{proof}

We may equally exhibit $B'$ with square the unit on $P$ modulo relative terms. Relative terms have rank divisible by $p$ by induction. A prime-to-$p$ rank summand $B$ of $B'$ has the unit split off $B\otimes B^*$ by trace. Thus tensoring with $B$ reflects relativity. Every other summand must be relative since only one nonrelative summand occurs in the square. For $B'$ extended to $D$, this picks out a unique extension on its contributing summand.

\subsection{Positive and negative restrictions.}
For a cyclic two-group $G=\langle g\rangle$ with central involution $t$, say an integral lattice is positive at $t$ if its restriction is regular plus trivial lines. Define negative similarly with sign lines. Write $\bar G=G/\langle t\rangle$. All lattices in the next lemma are over $\Z_2$. Write $D_G$ for the regular class and $I_G$ for the augmentation ideal.

\begin{lem}\label{lem:inflate}
A positive lattice splits as free plus an inflation from $\bar G$. A negative lattice is stably $I_G\otimes X$ with $X$ inflated from $\bar G$. Moreover $I_G^2=1$ modulo the additive span of $D_G$ in the split ring, and for $W$ of either type the corresponding inflated part $X$ satisfies
\[
                    \T_t(W/2W)\cong X/2X
\]
as $\F_2[\bar G]$-modules.
\end{lem}
\begin{proof}
In a positive lattice the full negative eigenlattice is $(1-t)W$. It is free over $\Z_2[g]/(g^{|G|/2}+1)$, a discrete valuation ring by the Eisenstein criterion after translation. Lift its basis under $1-t$. The images of this basis modulo two are independent over the reduced cyclotomic ring in $W/2W$, since the eigenlattice is primitive. Thus the translates of the chosen lifts generate a free summand modulo two. Indeed applying $1-t$ to a relation forces its coefficients into $(1-t)\F_2[G]$, and then independence forces the relation to be zero. An integral retraction follows by the identity-coordinate argument. The remaining lattice has $t=1$.

Tensoring the augmentation sequence with a lattice gives a free presentation. Restricting to $\langle t\rangle$ interchanges the line signs up to free terms. Also $I_G\otimes I_G$ is stably trivial by comparison with the two-periodic cyclic resolution, using Schanuel's lemma. Apply the positive case to $I_G\otimes W$ for negative $W$. Finally $\T_t$ vanishes on the free part, and $\T_t(I_G/2I_G)$ is a one-dimensional trivial module, giving the last assertion.
\end{proof}

For a species on such a local ring the regular class either takes its rank, forcing the rank character, or vanishes. In the second case stable equality suffices and the value on $I_G$ is $\pm1$. This observation will be used even in situations where only a subalgebra is needed, by adjoining the regular class, the inflation algebra and $I_G$ first.

\section{An obstruction in weight three}\label{sec:klein}
Let $P=\langle a,b\rangle\simeq C_2^2$ and $k=\overline{\F}_2$.
Write $D=kP=k[X,Y]/(X^2,Y^2)$ with $X=a-1$ and $Y=b-1$.
Write $\Omega U$ for the kernel of a minimal free cover, and take inverse syzygies by duality.
\begin{lem}\label{lem:syz}
Up to isomorphism the odd-dimensional indecomposables are exactly $\Omega^i k$, $i\in\Z$, of dimensions $2|i|+1$. Sending these to $Z^i$ and the even-dimensional indecomposables to zero defines a ring map
\[
                  \Rep_k(P)\longrightarrow\Z[Z,Z^{-1}].
\]
Duality acts by $Z\mapsto Z^{-1}$.
\end{lem}
\begin{proof}
The socle $kXY$ detects free summands by self-injectivity. Thus $XY$ kills every indecomposable nonprojective. Except for $k$, its socle equals its radical since surplus lines split. Write $u,v$ for top and socle dimensions. Its syzygy has dimension $3u-v$ and is indecomposable since the free cover is also the injective envelope of the kernel. Dually the inverse syzygy has dimension $3v-u$. If $u\ne v$ one step decreases dimension, so odd indecomposables are syzygies of $k$. Conversely positive syzygies have $(u,v)=(i+1,i)$ by the same recursion from $(2,1)$.

Tensor the augmentation sequence to get the shift by one up to free modules. Every endomorphism of an even-dimensional indecomposable has trace zero, being scalar plus nilpotent. Taking partial traces of equivariant projections therefore excludes odd summands from its tensor products.
\end{proof}
Reduce any integral module modulo two, extend scalars to $k$ and apply Lemma~\ref{lem:syz}. The composite $\Phi$ is defined even in the finite-rank convention, since a dependence of lifts over $\Q$ can be cleared and divided through by powers of two to give a nonzero relation modulo two. Put $B_n(Z)=\Phi(L_n)$. These Laurent polynomials have nonnegative integral coefficients and are symmetric under $Z\leftrightarrow Z^{-1}$ by self-duality.

\subsection{Incompatible signs.}
Suppose a $\Z_2[P]$-lattice $L$ restricts at each nonidentity $s$ to a direct sum of regular modules and lines of just one sign $\epsilon_s$. Suppose also that $\epsilon_a\epsilon_b\epsilon_{ab}=-1$.
Then $k\otimes L$ has no trivial direct summand. In fact, if it did, there would be fixed vectors $\bar v,\bar u$ in the reduction and its dual pairing to one, already over $\F_2$ by scalar extension of fixed spaces. Lift $\bar v$ to $v$. Then
\[
              A_s=\tfrac12(1-\epsilon_s s)v\ \in L.
\]
This is in the $-\epsilon_s$ eigenspace, which equals $(1-\epsilon_s s)L$ by the hypothesis. Thus $\bar u$ kills every $A_s$ modulo two. But $A_a+\epsilon_a a A_b+A_{ab}=v$, a contradiction.

\begin{prop}\label{prop:odd}
Let $P$ be a Monster four-group with an odd number of $\cl{2B}$ involutions and with $23\mid |C_\M(P)|$. Then $B_3$ is nonconstant. The conclusion holds for both of the following choices with $t$ in $\cl{2B}$. Take $P=\langle t,h\rangle$ with $h$ a noncentral involution in $Q=O_2(C_\M(t))$ of Monster type $\cl{2A}$ or $\cl{2B}$.
\end{prop}
\begin{proof}
The product of the three signs is negative by Lemma~\ref{lem:sign}. Hence the constant coefficient of $B_3$ is zero. Every nonidentity power of a centralizing element of order $23$ has weight-three trace $1+3+3=7$ by \cite[p.~14, (3)]{Bor}, \cite{CT,BMW}. Thus every nontrivial eigenvalue has multiplicity $(21493760-7)/23=934511$, unchanged at two by the character idempotent. Odd dimension forces a nonzero power of $Z$. The two stated involutions and their products with $t$ are in positions $3,4$, respectively, of \texttt{2\^{}1+24.Co1} over the Conway identity. They fuse to Monster positions $2,3$ with both pair centralizers divisible by $23$ \cite{CT}.
\end{proof}

\subsection{Coefficients and the level.}
\begin{lem}\label{lem:squares}
Let $f=q^{-1}+\sum_{m>0}a_m q^m$ be a finite-level Hauptmodul at level $N$. Every coefficientwise conjugate is again such a Hauptmodul. Put $N_*=\prod_{\ell^e\parallel N,\ e\ge2}\ell^e$. All coefficients lie in the maximal multiquadratic subfield of $\Q(\zeta_{N_*})$.
\end{lem}
\begin{proof}
Write $H=\Gamma_0(N)$, $\Gamma$ the full group of $f$. As a discrete overgroup of a lattice, $\Gamma$ contains $H$ with finite index, hence permutes the rational cusps. Thus its transformations have primitive integral representatives $A$ by their action on $0,1,\infty$. Let $\sigma$ act on roots of unity by $s\in\widehat{\Z}^{\times}$ and put $\Delta=\operatorname{diag}(s,1)$. Set $D=\det A$. Take a primitive $A'$ with determinant $D$ satisfying
\[
                         A'\equiv\Delta A\Delta^{-1}\pmod{ND}.
\]
Indeed in Smith form conjugate both unimodular factors and lift from $\SL_2(\Z/ND)$.

On $X_0(N)$ use the generators $j,j_N=j(N\tau)$ with rational modular equation and expansions. For $B=A,\operatorname{diag}(N,1)A$ take the corresponding $B'$ and triangularize $B$ by left unimodular operations to $(\begin{smallmatrix}a&b\\0&d\end{smallmatrix})$ with positive diagonal. Then $B'$ is left equivalent to the same triangle with $b$ replaced by any $b'\equiv sb\bmod d$. Indeed this equivalence holds modulo $\det B$ with the conjugated row operations and $b'\equiv sb\bmod\det B$, so right division gives an integral unimodular matrix. This is precisely conjugation of the expansion of $j(B\tau)$. Hence $F=f^\sigma$ satisfies $F(A'\tau)=F(\tau)$.

Distinct cosets $HA$ give distinct $HA'$. Equality requires equal determinants by primitivity and is then tested by divisibility of $A_1\operatorname{adj}A_2$ by $D$, with its lower left entry divisible by $ND$. The degree of $F$ on $X_0(N)$ is unchanged, so these cosets already exhaust its group and $F$ has degree one on the quotient.

If $s$ is square modulo $N_*$ then $A'\in HAH$. Indeed on repeated prime factors of $N$ choose a determinant-one diagonal $\delta$ inducing the same conjugation modulo the level. With $A=U S V$ in Smith form and $A'=U'SV'$ as constructed, the multipliers $U'\delta U^{-1}$ and $V^{-1}\delta^{-1}V'$ are diagonal modulo this level and carry $A$ to $A'$. At $\ell\parallel N$, locally reduce $A$ to a monomial matrix by determinant-one operations upper triangular modulo $\ell$. Pivot on a unit lower left entry if possible, then on a diagonal unit, otherwise on the upper right unit. Every lower operation then uses a multiple of $\ell$. On a monomial matrix conjugation only scales by a determinant-one diagonal. Hence at all primes we have the claimed double equivalence modulo $ND$, using Smith form away from $N$. Lift both operations simultaneously, then absorb the residual left quotient in $H$ by adjugation. Thus $F=f$ by normalization. This proves the field bound.
\end{proof}

\begin{lem}\label{lem:area}
Suppose $f=q^{-1}+\sum_{m\ge1}a_m q^m$ is a finite-level Hauptmodul. For every automorphism $\sigma$ of $\C$,
\[
                 |\sigma(a_m)|\le e^{2\pi(m+1)}/\sqrt m.
\]
\end{lem}
\begin{proof}
By Lemma~\ref{lem:squares} work with $f$ itself. In determinant-one coordinates every group element $g$ has integral trace square by projective rationality and a power in $\Gamma_0(N)$. For unit translation $T$ and lower left entry $c$, the trace $2-c^2$ of $TgTg^{-1}$ is rational, hence integral. Thus points of height greater than one are equivalent only by translations since $\Im(g\tau)\le1/(c^2\Im\tau)$ for $c\ne0$. Translations are integral by normalization. Hence on $0<|q|<e^{-2\pi}$ the function is univalent. On circles of radius $r$ there the enclosed area, by integration, is $\pi(r^{-2}-\sum m |a_m|^2 r^{2m})$. Let $r$ increase to the boundary.
\end{proof}
\begin{thm}\label{thm:bounded}
For each $P$ in Proposition~\ref{prop:odd} there is a species whose value on every actual lattice is bounded in absolute value by its rank, whose values on the $L_n$ are algebraic integers, and whose series is not a finite-level Hauptmodul. There is also a species with nonnegative integer coefficients on this series and the same failure. Both conclusions hold on every subgroup of the Monster containing $P$.
\end{thm}
\begin{proof}
Take $N=10^{12}$ and let $s$ be the smaller root of $X^2-NX+1$. Specialize $Z+Z^{-1}=s$ using either root $Z$. Since $0<s<2$, $|Z|=1$. Both $Z$ and $Z^{-1}$ are algebraic integers. Lemma~\ref{lem:syz} gives the bound and absolute convergence on $\HH$ follows by comparison with the graded dimension series. Each $B_n$ belongs to $\Z[Z+Z^{-1}]$. Under an embedding taking $s$ to the larger root $s'$, $B_3$ takes a value at least $s'>N-1$, since a nonzero pair $Z^i+Z^{-i}$ at $Z+Z^{-1}=s'$ is at least $s'$ and all multiplicities are nonnegative. This violates Lemma~\ref{lem:area} at $m=2$. For the integer example specialize $Z+Z^{-1}=N$ instead. The same argument applies without conjugation. In this second case it is enough to consider formal expansions since any Hauptmodul realizing the expansion would satisfy the bound. For overgroups precompose with restriction on the full ring and only then restrict to the Moonshine subring.
\end{proof}

\begin{cor}\label{cor:CU}
For these groups, including $\M$, the answers to the universal integrality and periodicity questions in \cite[\S7(2)--(3)]{CU} are negative. Even the subring generated by $[L_3]$ has infinite additive rank.
\end{cor}
\begin{proof}
At a transcendental value of $Z$ the image of $[L_3]$ is transcendental. This also proves additive independence of its nonnegative powers. For periodicity, apply this specialization to the exterior-power polynomial $P(t)=\sum_i\phi([\bigwedge^i L_3])t^i$, using the full-ring species. Write $P(t)=\prod_j(1+\alpha_jt)$ with nonzero $\alpha_j$. By logarithmic differentiation the Adams values are the power sums of the $\alpha_j$. A period $D$ even on a tail gives $\sum_j\alpha_j^k(\alpha_j^D-1)=0$ there. Grouping distinct roots and using a Vandermonde matrix forces $\alpha_j^D=1$ for all $j$, contrary to the transcendental first sum.
\end{proof}

Infinite additive rank alone does not settle finite generation as a ring. The elementary abelian rank bound, on the other hand, is sharp. The trivial group gives the graded dimension series. The involution calculation in Section~\ref{sec:comparison} proves the positive assertion for rank one.

\section{The four classes of cyclic groups of order four}\label{sec:four}

For $G=\langle g\rangle$ of order four put $t=g^2$. Besides the three ordinary traces we use
\[
             U_g=\sum_n \dim\T_g\T_t(L_n/2L_n)\,q^{n-1}.
\]
The second involution is the image of $g$ after taking $\T_t$. This is a ring evaluation on the full ring. Define
\[
             H_8=\left(\frac{\eta(2\tau)\eta(4\tau)}
                                {\eta(\tau)\eta(8\tau)}\right)^8-8,
             \qquad K_8=q^{-1}\prod_{m\text{ odd},\,m>0}(1+q^{2m})^{12}.
\]

\begin{thm}\label{thm:four}
For every cyclic $G$ of order four, every species gives a finite-level Hauptmodul. In the order $\cl{4A},\cl{4B},\cl{4C},\cl{4D}$ the additional measurement $U_g$ is
\[
                         T_{\cl{4A}},\quad T_{\cl{4B}},\quad H_8,\quad K_8 .
\]
Together with the ordinary traces this determines the integral multiplicities in every grade.
\end{thm}

\subsection{How the measurement resolves the ambiguity.}
Use the notation of \cite[Definition 6.1 and Lemma 6.4]{CU}. The regular module is $D$, the positive and negative lines are $A,B$, the inflation of the regular module of $C_2$ is $E$, and $C$ is the rank-two Gaussian lattice. The rank-three modules $C_A,C_B$ are the nonsplit extensions of $C$ by $A,B$, respectively. These are the augmentation ideal tensored with $B,A$, respectively, by the cyclic presentation. By Lemmas~\ref{lem:sign} and \ref{lem:inflate} the free part aside, the list is $A,B,E$ in a positive weight for $t$, and $C_A,C_B,C$ in a negative weight. For example, $I_G\otimes E$ is stably $C$ by the presentation $D\to E$. These decompositions also hold over $\Z$ by the order-four integral classification and restrictions in \cite[\S6.1]{CU}. In each list the three entries are distinguished by the rank, the trace at $g$ and the additional measurement after subtracting the regular part.

Write $r,s,u$ for the coefficients of $T_t,T_g,U_g$ in the grade under consideration. The multiplicities, in the orders just given, and the free multiplicity are
\[
\begin{array}{c|ccc|c}
 &1&2&3&D\\\hline
 +&(u+s)/2&(u-s)/2&(r-u)/2&(d_n-r)/4\\
 -&(u+s)/2&(u-s)/2&(-r-u)/2&(d_n+r-2u)/4 .
\end{array}
\]
Indeed the second Tate dimension is one on each of the first two entries, zero on the third, by Lemma~\ref{lem:inflate}. Their traces at $g$ are $1,-1,0$.

Any evaluation on the grades gives one of the series $T_1,T_t,T_g,U_g$ or their normalized half-translates $-f(\tau+1/2)$. One way to see this is to take the rank character if $D$ survives, and otherwise use the character on inflations from $C_2$ and the sign on $I_G$. The three possible characters on inflations are rank, trace and total Tate dimension. In negative weights tensoring with $I_G$ may change a sign. Negative weights occur only for $t$ of class $\cl{2B}$, and then exactly in odd degrees. The local algebra so generated is finite dimensional, so Lemma~\ref{lem:Reiner} applies. This also explains why checking the two new functions will suffice.

\subsection{The extraspecial kernel.}
For $\cl{4A}$, Carnahan--Urano \cite[Theorem 6.5]{CU} use the equality $T_{\cl{4A}}=-T_{\cl{2B}}(\tau+1/2)$. By the preceding table $|s|\le u\le |r|$, so $u=|r|=s$. In particular $\bar g$ acts trivially on $\T_t(L_n/2L_n)$ in every weight.

\begin{cor}\label{cor:coone}
For any $t$ of class $\cl{2B}$ the action of $C_\M(t)$ on $\T_t(M_\Z/2M_\Z)$ factors through $\mathrm{Co}_1$.
\end{cor}
\begin{proof}
In $Q=O_2(C_\M(t))$ the elements of order four are of Monster class $\cl{4A}$, by the fusion at position $5$ of the centralizer table in \cite{CT}. They generate $Q$. Indeed their images are all nonsingular vectors of the extraspecial quadratic space $Q/\langle t\rangle$. If these were in a hyperplane, its other coset would consist of zeros of the quadratic form. Taking second differences would force the hyperplane to be totally isotropic for the nondegenerate alternating polar form in dimension 24. This is impossible. The squares already contain $t$, proving the assertion.
\end{proof}

This supplies the trivial action contemplated in \cite[pp.~12--13 of the author's version]{BR} and \cite[\S6]{B3}. It gives a way to compute a fourth-root action by changing the lift to an involution.

\subsection{Reversing two rotations.}
If $g$ reverses $b$ and $\rho$, the nontrivial eigenspaces on either side contribute nothing to $U_g$. Their sum is induced from $\langle g^2\rangle$ and the two parts are still exchanged after the first Tate operation. By Lemma~\ref{lem:comp} we can compute $U_g$ on the lattice side. The ordinary trace of $g$ also agrees there. A signed permutation basis on the lattice side contributes precisely its individually fixed labels to $U_g$, with the corresponding signs for the ordinary trace.

For $\cl{4B}$ put
\[
           \pi=(0\,\infty)(1\,7)(2\,4\,8\,3)(5\,6\,9\,10).
\]
This permutation preserves the ternary code and the neighbour, and $\pi^2=x$. Thus $g=j\pi$ reverses the rotation and has square in $\cl{2A}$, giving $\cl{4B}$ by the Monster power map. Every fixed oscillator label has even degree since the alphabet cycles are even. Every fixed momentum has even degree as well. In fact after tripling, the single-site half norms are integers constant on the even site cycles. Hence the lift sign is positive. This proves $U_g=T_g$, giving in particular zero multiplicity of $B$ in the alternative of \cite[Proposition 6.9]{CU}.

For $\cl{4D}$ choose a lattice isometry reversing $r$ with square $-1$. Here are precise finite group data for its existence. The normalizer of the fixed-point-free three in $\mathrm{Co}_0$ is $6.\mathrm{Suz}.2$ \cite{CLS,CT}. In the library table \texttt{6.Suz.2}, position 129 is outside \texttt{6.Suz}, squares to position 4 and the latter maps to the central negative identity in \texttt{2.Co1}. Its signed lift normalizing $\rho$ has the indicated square, by uniqueness on sign characters. Its Monster lift has order four. On the lattice over $\Z_2$ choose a basis in pairs $a\mapsto b\mapsto-a$ using freeness over $\Z_2[i]$. Such a basis is also valid for the oscillators by triangular change of coordinates. A fixed label has momentum zero and one common self-conjugate partition per pair, with sign $(-1)^{|\lambda|}$ per partition. Thus the trace at weight two is $-12$, identifying $\cl{4D}$. Forgetting signs gives $U_g=K_8$. In particular the multiplicities of $C_A,C_B$ are zero here.

\subsection{Changing the lift for \texorpdfstring{$\cl{4C}$}{4C}.}
For $g$ in $\cl{4C}$ with $g^2=t$ the image of $g$ in $\mathrm{Co}_1$ is at position 2. Conjugate $t$ to $j$. The involution $x$ in its centralizer has this same image class. Indeed $x$ has class $\cl{2A}$ and $jx$ has class $\cl{2B}$, the latter by the reversing trace calculation with $264$ fixed short vectors and twelve oscillator labels. In the centralizer table the positions over $\cl{2A}$ which are involutions are 3 and 6. Position 3 lies in $Q$ and has both lifts of type $\cl{2A}$. Position 6 and the fourth-root position 8 both project to position 2 in $\mathrm{Co}_1$ \cite{CT}. By Corollary~\ref{cor:coone} it therefore suffices to compute $\dim\T_x\T_j$.

The alphabet lengths give denominator $\eta(2\tau)^4\eta(4\tau)^4$. For the numerator use the momenta fixed by $j$. In coordinates on $a_i+b_i$ they are
\[
       v_i=n_i+k/3,\qquad n_i\in\Z,\quad \sum_i n_i\equiv k\pmod 3,
       \qquad (\lambda,\lambda)/2=\sum_i v_i^2.
\]
Indeed equal simple-root coordinates force the glue word to vanish. Reflect $v$ to $v-(\sum_i v_i)\mathbf1/6$. The image consists of integer vectors of even sum and half-integer vectors of odd sum. The inclusion follows by substitution and equality by covolume one. This reflection commutes with $x$. With $\theta_3(q)=\sum q^{m^2}$, $\theta_4(q)=\sum(-1)^m q^{m^2}$, $\theta_2(q)=\sum q^{(m+1/2)^2}$, the fixed theta series is
\[
 \tfrac12\big((\theta_3(q)^4+\theta_4(q)^4)\theta_3(q^2)^4+
                         \theta_2(q)^4\theta_2(q^2)^4\big).
\]
The parity-signed half-integral sum cancels on any of the four single sites. Write $A=\theta_3(q^2)^2$, $B=\theta_2(q^2)^2$, $\eta_d=\eta(d\tau)$. Duplication gives
\[
 A^4+A^2B^2+2AB^3=A^2(A+B)^2-2AB(A^2-B^2).
\]
By the theta products the two terms on the right are $\eta_2^{12}\eta_4^{12}/(\eta_1^8\eta_8^8)$ and $8\eta_2^4\eta_4^4$. This proves $U_g=H_8$.

\subsection{Checking the two functions.}
Use the eta-quotient transformation and cusp-order criteria \cite{Eta}. For $H_8+8$ the exponents at $1,2,4,8$ are $-8,8,8,-8$. On $\Gamma_0(8)$ this gives trivial character, simple poles at zero and infinity, and no other poles. Inversion of eta shows invariance under $\tau\mapsto-1/(8\tau)$, interchanging the poles. Thus $H_8$ has a single simple pole on the quotient by the Fricke involution. Also
\[
                       K_8=i\,(\eta_2/\eta_4)^{12}(\tau+1/4),
\]
where the shift acts on the entire quotient. Put $U=(\eta_2/\eta_4)^{12}$ and $W=(\eta_1/\eta_2)^{24}$. On $\Gamma_0(2)$, $W$ has a simple zero at zero and a single simple pole at infinity. Since $U^2=W(2\tau)$, the function $U$ transforms by a sign on the conjugate of $\Gamma_0(2)$ acting on $\tau$ through $2\tau$. The kernel contains $\Gamma_0(8)$ by the eta criterion. Translation by $1/2$ fixes infinity and gives the negative sign. Thus the pole orbit of the square remains a single orbit on passing to the kernel, and $U$ has a simple pole there since the cusp width doubles. For comparison the smaller group $\Gamma_0(16)$ alone has four poles counted with multiplicity. Conjugating by the quarter-translation sends $\Gamma_0(16)$ into $\Gamma_0(8)$, since the diagonal entries agree modulo four. This proves Theorem~\ref{thm:four}.

\section{An order-eight cyclic counterexample}\label{sec:eight}

There is a second use for the equality of an ordinary trace with an unsigned Tate dimension. In the centralizer of $\bar x$ in $\mathrm{Co}_1$ it removes another extraspecial group. The resulting quotient makes the action of an element of order eight indistinguishable from the final involution of $P_3$.

\begin{thm}\label{thm:8E}
Take $g$ in Monster class $\cl{8E}$. On the full integral representation ring of $\langle g\rangle$ the rule
\[
                  \phi_{8E}=\dim\T_g\T_{g^2}\T_{g^4}
\]
after reduction modulo two is a species. On the Moonshine module it gives precisely $f_{\phi_3}$, in every weight. In fact the final Tate quotients are isomorphic with their modes and vacuum pairings over $\F_2$. In particular the cyclic case of the integral conjecture fails.
\end{thm}

\subsection{An elementary trace bound.}

\begin{lem}\label{lem:trace8}
For a $\Z_2[C_4]$-lattice $X$ with generator $a$ and $b=a^2$,
\[
             |\Tr(a\mid X)|\le\dim\T_a\T_b(X/2X).
\]
\end{lem}
\begin{proof}
Write $U,V$ for the $+,-$ eigenlattices of $b$. The gluing group $W=X/(U+V)$ injects into both $U/2U$ and $V/2V$ by $1+b$ and $1-b$. There is an equivariant isomorphism
\[
        \T_b(X/2X) \simeq (U/2U)/W \ \oplus\ (V/2V)/W.
\]
Indeed a fixed vector modulo two lifts to a sum of its two eigenparts in $X$ since $(1-b)x$ is divisible by two. The relations are the sums of the two norm sublattices since $2x=(1+b)x+(1-b)x$.

On $V$ the trace is zero and $V/2V$ is free for the involution $a$ since $V$ is free over $\Z_2[i]$. Thus the Tate dimension at $a$ on $(V/2V)/W$ equals that on $W$. The Tate dimension on $U/2U$ is at most the sum of those on $W$ and $(U/2U)/W$, by the exact sequence of the one-periodic complexes with differential $1+a$. The integral involution description of Lemma~\ref{lem:sign} bounds $|\Tr(a\mid U)|$ by this last dimension on $U/2U$.
\end{proof}

Now let $g$ belong to any of $\cl{8A},\cl{8D},\cl{8E}$. Then $g^2$ belongs to $\cl{4C}$ and $g^4$ to $\cl{2B}$. On writing $R_n'=\T_{g^4}(L_n/2L_n)$ and $S_n=\T_{g^2}R_n'$, Lemmas~\ref{lem:sign}, \ref{lem:inflate} and \ref{lem:trace8} give
\[
 |\Tr(g\mid L_n)|\ \le\ \dim\T_g S_n\ \le\ \dim S_n=[q^{n-1}]H_8 .
\]
Indeed up to sign the trace is the trace on the inflated lattice in Lemma~\ref{lem:inflate}, since $\Tr(g\mid I_G)=-1$. Its reduction is $R_n'$.

\subsection{The second kernel.}
Fix $g^4=j$. From now on an overbar denotes projection from $C_\M(j)$ to $\mathrm{Co}_1$. We may conjugate further to arrange $\overline{g^2}=u=\bar x$ by Section~\ref{sec:four}. Thus $S_n=\T_u R_n'$ is independent of the choice of root. It is acted on by
\[
   D=C_{\mathrm{Co}_1}(u)=2^{1+8}_{+}.\Omega_8^+(2),
       \qquad J=O_2(D).
\]
We use the simple group convention for the quotient, of order $174182400$. The following are the relevant class positions in \cite{CT}. In the first table $B=C_\M(j)$ and the middle two columns give positions of $g$ and $\bar g$. In the second table the square column uses positions in $D$.
\[
\begin{array}{c|rrr}
 \M&B&\mathrm{Co}_1&D\\\hline
 \cl{8A}&38&9&4\\
 \cl{8D}&50&11&13\\
 \cl{8E}&42&10&21
\end{array}
\qquad
\begin{array}{r|rrr|r}
 D&\text{square}&\mathrm{Co}_1&D/J&|C_D|\\\hline
 3&1&2&1&330301440\\
 4&2&9&1&371589120\\
 10&1&2&4&1474560\\
 13&2&11&5&737280\\
 21&2&10&2&1179648\\
 22&1&2&2&7077888
\end{array}
\]
The second position in $D$ is $u$. For clarity, specifying the square $u$ leaves only one $D$-class inside any given $\mathrm{Co}_1$-class of roots, since conjugating two such elements also conjugates their squares. The analogous observation applies to fourth powers in $\M$.

For $\cl{8A}$ there is equality throughout the trace bound. Indeed $T_{\cl{8A}}=H_8$ by \cite[Theorem 1.1]{Bor}, \cite[Table 2]{CN}, also \cite[Appendix A]{DGO}. The group is $\Gamma_0(8)$ extended by its Fricke involution and Section~\ref{sec:four} identifies its normalized generator. Equality of Tate dimension and dimension means that $g$ acts trivially on $S_n$. Its $D$-class consists of all elements of order four in $J$, by the quotient fusion (kernel positions $1,2,3,4$). These elements generate $J$ by the same quadratic-space argument as in Corollary~\ref{cor:coone}. Hence $D$ acts on every $S_n$ through $D/J$.

\subsection{Where the site involution goes.}

We must distinguish three possible positions for $v=\bar y$ in $D$. For $y,xy$ the short counts in Section~\ref{sec:counts} agree with those for $x$, also after multiplication by $j$. The same trace argument as for $x$ gives $\mathrm{Co}_1$ position 2 for $v$ and $uv$. In particular $v\ne1,u$. All remaining positions over this involution class are $3,10,22$.

\begin{lem}\label{lem:27}
The order of $C_D(v)$ is divisible by $27$.
\end{lem}
\begin{proof}
Return to the extraspecial group $E$ over $A_3$ in the normalizer of $b$. Its commutator gives a perfect alternating pairing on $A_3$ over $\F_3$. The site involutions $x,y$ act symplectically, and $j$ acts antisymplectically since it inverts $b$.

Each of $x,y,xy$ has negative multiplicity eight on $\La\otimes\Q$, hence four on $A_3$. To see this, take the two direct summands at three using the idempotents $(1\pm x)/2$, or those for the other involutions. Each summand is free over the local Eisenstein ring with the cubic root acting by $r$, since it is torsion-free over this discrete valuation ring. Reduction modulo $1-r$ and duality give the stated multiplicities. Simultaneous sign decomposition now gives fixed dimension six for $\langle x,y\rangle$ on $A_3$ (the three nontrivial characters have multiplicity two each). This fixed space is nondegenerate, since distinct sign spaces are orthogonal. The two $j$-eigenspaces on it are isotropic and pair perfectly, so each has dimension three.

Each of the $27$ jointly fixed labels has exactly one lift to $E$ fixed by $j$, since $j$ acts by inversion on the central kernel of order three. Uniqueness forces these lifts to centralize $x,y$ as well. They form a group and inject into $\mathrm{Co}_1$ on projection from $C_\M(j)$ because the kernel is a two-group. Its image centralizes $u,v$.
\end{proof}

Only position $22$ meets this divisibility test. Consequently $v$ and the image of an $\cl{8E}$ root have conjugate images in $D/J$. The isomorphism on taking the last Tate operation follows by lifting a conjugator to $D$. All identifications used here respect the modes and the vacuum pairing, as they are induced by group actions and the same subquotient operations on $M_\Z/2M_\Z$. The dimension evaluation is multiplicative by Section~\ref{sec:joint}. This proves Theorem~\ref{thm:8E}. In particular the obstruction at the cusp has reciprocal $64/5$, independently of the integral form.

\begin{cor}\label{cor:over}
Every Monster subgroup containing an element of class $\cl{8E}$ admits a failing species. The same holds for every overgroup of any of the four-groups in Proposition~\ref{prop:odd}.
\end{cor}
\begin{proof}
Precompose the full-ring map with restriction before passing to the Moonshine subring.
\end{proof}

\section{The other cyclic two-groups}\label{sec:two}

A cyclic two-subgroup is a useful test of a proposed explanation by the number of successive Tate operations. Its subgroups form a chain, so one cannot attribute the failure for $\cl{8E}$ to a choice between incomparable intermediate subgroups. We prove the following classification.
\begin{thm}\label{thm:two}
For a cyclic two-subgroup of the Monster, every species gives a finite-level Hauptmodul if and only if the group contains no element of class $\cl{8E}$.
\end{thm}

Here and below a normalized shift by $a$ sends $f(\tau)$ to $e^{2\pi i a}f(\tau+a)$. Shifts with denominator dividing $8$ preserve the finite-level property. In fact if $a=r/s$ in lowest terms, an element of $\Gamma_0(s^2N)$ has equal diagonal entries modulo $s$ since every unit modulo $s$ squares to one. Thus its conjugate by this translation belongs to $\Gamma_0(N)$.

\subsection{A signed action on twelve coordinates.}

For the proof in class $\cl{8D}$ we need a specific root of $u$ acting on $R_n'$. We construct it inside the order-three comparison. Use $e_i=a_i+b_i$, $w'_i=a_i-b_i$, and write $U_+,U_-$ for the coefficient lattices of $\La^j,\La^{-j}$ on these two sets, respectively. Write $F=1-\mathbf1\mathbf1^t/6$ for the reflection of Section~\ref{sec:four}. Then
\[
           F U_+=D_{12}^+,\qquad U_-=\Z^{12}+\mathcal C/3,
\]
where $D_{12}^+$ uses the odd-sum half-integer coset. The second equality follows directly from the glue conditions. The group $H$ of signed permutation automorphisms of $\mathcal C$ is the perfect double cover $2.M_{12}$, and a signed point stabilizer has type $M_{11}$ \cite{Atlas}. In particular the number of sign changes is even.

\begin{lem}\label{lem:signed}
There is a simultaneous action of $H$ in the comparison of Section~\ref{sec:comparison}. A signed permutation $P$ acts on both coefficient spaces by $FPF$ and commutes with $r,j$. Its image in $\mathrm{Co}_1$ lifts to $\mathrm{Co}_0$ with character on the natural space equal to the permutation character on the 24 signed points.
\end{lem}
\begin{proof}
The action preserves $U_+$ by the even-sign condition. At three, $3FU_-$ is the preimage of $\mathcal C$ modulo three in $\Z_3^{12}$. Indeed for a code lift $c$ the sum of the entries is divisible by three (the all-ones vector is a codeword), so $Fc$ is integral at three and lies in the code modulo three. The same holds for $F(3\Z_3^{12})$. Covolumes give equality. Away from two and three the assertion of preservation of $U_-$ is immediate. At every odd prime $\La$ splits into the two eigenlattices. At two $U_+=U_-=\Z_2^{12}$ before reflection, and preservation of $U_+$ suffices as $\La$ has local basis $a_i,b_i$ and the matrix acts on the sites of both. This proves the isometry assertion. The action preserves the cocycle, so gives sign-free lifts on the lattice side. On the Monster side use the unique lift of each action on $U$ commuting with $j$, since $j$ inverts the kernel $\langle b\rangle$. Uniqueness makes this a homomorphism.

The subgroup $E^j$ of Lemma~\ref{lem:27}, before imposing invariance by $x,y$, has order $3^6$ and embeds in $\mathrm{Co}_1$. Its character space as an $H$-module is
\[
           (\La/(1-r)\La)^j \simeq U_+/3U_- \simeq \F_3^{12}/\mathcal C.
\]
Indeed $1+2r$ is a unit times $1-r$ at three and sends the minus space to the plus space by multiplication by $3$ up to sign. The last isomorphism uses $F$. The nonzero orbits here have lengths $24,264,440$. One quick verification is to represent the cosets by the eleven dot products with the block indicators. Close the 729 syndromes under the shift of $\F_{11}$, $y,\pi,-1$, and the signed matrix below. The three orbits have least support sizes $1,2,3$ respectively, so they cannot merge under $H$. In particular the action is faithful.

Lift $E^j$ uniquely as an odd subgroup of $2.\mathrm{Co}_1$. Since $H$ is the universal central extension of $M_{12}$ (its Schur multiplier has order two \cite{Atlas}), its action lifts to $2.\mathrm{Co}_1$ as well. The lifts normalize the odd subgroup. The natural 24-dimensional representation is faithful there, so its characters on $E^j$ must be exactly the orbit of size 24, each once. The stabilizer of one of these lines acts trivially on it by perfectness of $M_{11}$. Transport a nonzero vector on this line to obtain the asserted permutation character.
\end{proof}

Use the signed permutation $P$ with underlying permutation
\[
 (2\,4\,8\,3)(5\,10\,9\,6)
         \quad\text{and negative signs at }1,5,6,7,9,10.
\]
It preserves the code by checking the eleven indicators and has square $x$. Write $d$ for the corresponding Monster element. Then $d$ has class $\cl{4B}$ and $d^2=x$. Its position in $C_\M(j)$ is 48 or 54, above position 11 or 12 in $\mathrm{Co}_1$ respectively. The character of degree 276 of $\mathrm{Co}_1$ is the second exterior power of the 24-dimensional representation of $2.\mathrm{Co}_1$ (also clear by the least nontrivial degree and the symmetric real type). It has value $(4^2-8)/2=4$ on $\bar d$ by Lemma~\ref{lem:signed}. The values at positions $11,12$ are $4,-4$ \cite{CT}. Thus $\bar d$ is exactly the class needed for $\cl{8D}$.

\subsection{The measurement for \texorpdfstring{$\cl{8D}$}{8D}.}

On the twelve sites over $\Z_2$ the matrix $FPF$ splits into two blocks of size six. Up to an overall sign on each block it is a four-cycle with two fixed points minus the all-ones matrix divided by three. This follows by expanding $FPF$ since the signs sum to zero. Its square is $x$, so the action on the sites is positive at the square. Removing two regular modules by Lemma~\ref{lem:inflate} leaves an involution on four coordinates. The rank of $FPF-1$ modulo two is eight, four per block. On a block the four-cycle contributes three, and the sum functional supplies one more since the two extra sites are fixed. Thus the remaining four coordinates form two transpositions. We can use a permuted basis of cycle lengths $2,2,4,4$ on the sites.

It follows that $R_n'$ restricted to $\bar d$ has a permuted basis. In fact take the same new local basis on both sets of alphabets $a_i,b_i$, still exchanged by $j$, and use the $j$-fixed momentum labels. The $d$-fixed momenta can be counted on $D_{12}^+$ using $P$. The negative fixed coordinates exclude all half-integers. The two positive singletons have even sum, and each four-cycle supplies an unconstrained integer (the negative cycle has alternating entries). Hence
\[
 \sum_n\dim\T_d\T_x R_n'\,q^{n-1}
   =\frac{\theta_3(q^2)^2\theta_3(q^4)^2}{\eta_4^2\eta_8^2}
   =\left(\frac{\eta_4\eta_8}{\eta_2\eta_{16}}\right)^4=:V .
\]
The last equality is the theta product. Since $\bar d$ is conjugate to the projection of an $\cl{8D}$ root, this gives the desired measurement.

Here $V$ is a finite-level Hauptmodul. Indeed $V^2=H_8(2\tau)+8$, which has only one pole orbit for the conjugate of the Fricke group by dilation. On that group $V$ transforms by a sign. Its kernel contains $\Gamma_0(32)$ by the eta criterion. The stabilizer of infinity already sees both signs, by the translation by $1/2$. Hence there is still just one pole orbit on the kernel and the pole is simple.

\subsection{All species at order eight.}
Let $t=g^4$ and write $X$ for the $\Z_2[C_4]$-lattice of Lemma~\ref{lem:inflate}, with generator $a$. Put
\[
      e=\epsilon_t(n),\qquad
      s=\dim\T_{a^2}(X/2X),\qquad
      v=\dim\T_a\T_{a^2}(X/2X).
\]
Then $\rk X=|\Tr(t\mid L_n)|$ and $\Tr(a^i\mid X)=e\Tr(g^i\mid L_n)$ for $1\le i<4$. For the rank in the negative case take the actual positive decomposition of $I_G\otimes L_n$. In all cases $s$ is the coefficient of $U_{g^2}$.

Two small points about local lattices are useful. The integral order-four classification used in Section~\ref{sec:four} suffices over $\Z_2$ too. Indeed the rational irreducibles over $\Q_2$ are the two lines and the Gaussian representation, all defined over $\Q$. A stable lattice in this rational model over $\Q_2$ can be realized by a global one. Intersect it with the rational vectors integral outside two in a fixed stable lattice. The result is between two powers of two times that lattice and is dense at two by approximation. Also, if $X/2X$ is a permutation module, $X$ is a sum of $A,B,E,C,D$. Split off the regular summands by lifting, and on the rest $a^2$ is trivial modulo two, so $(1\pm a^2)/2$ split the two eigenspaces integrally. These give ordinary involution lattices and free Gaussian lattices.

For precision, if the regular character of the group of order eight is killed, the only additional factor in evaluating $L_n$ is the value $\pm1$ of the augmentation ideal in the negative case. This effects at most a normalized half-shift. On the order-four inflation algebra the following rules suffice.
\begin{itemize}
\item For $A,B,E,C,D$ alone the possible functions are the rank on $X$, the trace at $a^2$, the total Tate dimension $s$, the trace at $a$, and $v$. Indeed $C^2=E^2=2E$, $CE=2C$ in the tensor ring (here juxtaposition denotes tensor product). With $D$ killed, $E=2$ gives $B=1,C=\pm2$ in the evaluation, and $E=0$ gives $C=0,B=\pm1$.
\item When all grades involve only $A,B,E,D,C_A,C_B,C$, the extra choices on $C_A,C_B$ are controlled by $C_B=I_{C_4}$ and $C_A=B I_{C_4}$, with $I_{C_4}^2=1$ stably. If $E=2$ its product with $I_{C_4}$ is stably $C$, so the only two stable rules here are trace at $a^2$ and $s$. If $E=0$, one chooses signs independently on $B,I_{C_4}$.
\end{itemize}
These statements use the subalgebra generated by the indicated classes, adjoining the augmentation ideal when needed. It is finite dimensional by the relations above, so passing to a subring introduces no additional evaluation on the grades.

Here are the cases, with $v$ always read as a series over the grades.
\begin{enumerate}
\item[$\cl{8A}$.] The equality argument in Section~\ref{sec:eight} gives $v=s$ and $\Tr(a\mid X)=e s$. By the order-four list and the restrictions in \cite[Lemma 6.4]{CU}, equality permits, apart from $D$, only $A,C_A$ if $e=1$ and $B,C_B$ if $e=-1$. For $E=0$, the two sign choices therefore give $s$ or the trace at $a^2$, each up to a half-shift.
\item[$\cl{8B}$.] Here $g^2$ is in $\cl{4A}$, so $a^2$ is scalar on $X$ by the trace. The projection of $g$ in $\mathrm{Co}_1$ has position 4 (centralizer position 20). This is also the position of $\bar z$. Indeed $z$ has class $\cl{2B}$ since it is the square of the element of Section~\ref{sec:four} in class $\cl{4D}$. The only possible positions of a projected involution are $1,2,4$. On $R_2'$ the Tate dimension for $z$ is twelve, from zero momentum and the twelve partition labels. The other two positions give $276,36$ respectively. Thus $v=K_8$ by the self-conjugate partition count.
\item[$\cl{8C}$.] Use $g=j\sigma$ with $\sigma=(0\,1\,\infty\,7)(2\,6\,4\,9\,8\,10\,3\,5)$. This preserves the code and $\sigma^2=\pi$. Since $g^4=x$, the power map identifies the class. The $t$-positive decomposition gives $X$ positive at $a^2$, since the restriction to $\langle g^2\rangle$ consists of permutation lattices by the $\cl{4B}$ calculation. Thus only $A,B,E,D$ occur. On either side of the comparison the nontrivial rotation eigenspaces are exchanged, so they contribute nothing to the final Tate dimension or the trace. Every individually fixed label on the lattice side has even degree, as for $j\pi$. Thus $v=T_g$.
\item[$\cl{8D}$.] Here $X/2X$ is permutation by the preceding subsection and $v=V$.
\item[$\cl{8F}$.] Use position 132 of \texttt{6.Suz.2}, outside \texttt{6.Suz} with fourth power at position 4. As for $\cl{4D}$ this gives a reversing element with fourth power $z$. Its square arises from an isometry of square $-1$ centralizing $r$. To identify the class, compute on the reversing element itself. On the six chains of a basis over $\Z_2[\zeta_8]$, each of length four with a final minus sign, a fixed label has zero momentum and a common self-conjugate partition on each chain. Hence the trace series and $v$ are respectively
\[
             q^{-1}\prod_{m>0\text{ odd}}(1-q^{4m})^6,\qquad
             q^{-1}\prod_{m>0\text{ odd}}(1+q^{4m})^6 .
\]
The weight-two trace zero and fourth power $\cl{2B}$ identify $\cl{8F}$. The second series is a normalized eighth-shift of the first. Here $s=K_8$ and the trace at $a^2$ has absolute value $s$ coefficientwise, by the signed $\cl{4D}$ calculation. Thus $X$ is positive at $a^2$ for $4\mid n$, negative for $n\equiv2\bmod4$, and free in odd weights. In the negative case $v=0$, so the choices with $E=0$ vanish there and give only $v$ or the trace at $a$ on the other grades.
\end{enumerate}
All listed series are finite-level Hauptmoduln. The sign descriptions concern properties of the whole grade, so a single shift works throughout each series.

\subsection{A lifting argument at sixteen.}
We include the local argument, since a cyclic group of order eight has far too many integral lattices for an appeal to a finite list.

\begin{lem}\label{lem:cut}
Let $G'=\langle a\rangle$ have order eight, $B'=\langle b\rangle$ with $b=a^2$. Suppose a $\Z_2[G']$-lattice $Y$ restricts to $B'$ as free modules, $p$ copies of $A$ and $r$ copies of $C_A$. Then $r$ is even and $Y$, up to free summands, is
\[
      U_0\ \oplus\ (\Ind_{B'}^{G'} C_A)^{r/2}
\]
where $U_0$ is inflated from $G'/B'$ and has rank $p$.
\end{lem}
\begin{proof}
Work first modulo maps factoring through free $B'$-lattices. Write $K=C_A$, realized as the kernel of the map $\Z_2[B']\to\Z_2$ given by $b\mapsto-1$. The stable endomorphism rings of $A,K$ are both $\Z/4$, generated by the identity. This is clear for $A$, and tensoring with $K$ is invertible in the stable category by Lemma~\ref{lem:inflate} and the sign twist. The element $b$ acts as $-1$ on $K$ stably, since multiplication by $1+b$ factors through $\Z_2[B']$.

The two cross homomorphism groups in this category have order two. Generators are the norm $1\mapsto1+b+b^2+b^3$ and half the augmentation on $K$. These span the integral homomorphisms by the invariant line and the augmentation image $2\Z_2$. Their doubles are zero stably since $b$ acts by opposite signs. Either composite is twice the identity stably. Indeed both have trace two, and a map factoring through a free lattice has trace divisible by four by cyclicity of trace.

Write the action of $a$ on the restriction stably in block form $\left(\begin{smallmatrix}P&U\\W&Q\end{smallmatrix}\right)$. Thus $P,Q$ are over $\Z/4$, while $U,W$ are binary. The equation $a^2=b$ becomes
\[
       P^2+2UW=1,\qquad Q^2+2WU=-1,\qquad
       \bar P U=U\bar Q,\qquad \bar Q W=W\bar P.
\]
The bars indicate reduction modulo two. On the Tate space of $\bar P$, $UW$ induces zero. Indeed for a lift $t$ of a fixed vector, $(P-1)t=2t'$ gives $UW\bar t=(1+\bar P)\bar t'$. In the same way $WU$ induces the identity on the Tate space of $\bar Q$. But there $(WU)^2=W(UW)U$ induces zero. Thus this latter Tate space vanishes, proving that $\bar Q$ is free as a binary involution.

Choose $r/2$ copies of $K$ by a change of basis such that their maps and their translates by $a$ give a basis on this multiplicity space. The induced map from $(\Ind_{B'}^{G'}K)^{r/2}$ into $Y$ has a $B'$-linear retraction. Indeed projection to the $K$-part gives a square matrix invertible modulo the radical of $\operatorname{End}_{B'}(K)$, hence invertible. Here $K$ is indecomposable already by its reduction, a single block of size three, and the stable endomorphism ring has the same residue field. To obtain a $G'$-linear retraction, take the component of the retraction to the first coset and induce by coinduction. Explicitly if this component is $f$, use $v\mapsto1\otimes f(v)+a\otimes f(a^{-1}v)$.

After splitting off this induced part, the remaining restriction consists of $A$ and free modules. Apply Lemma~\ref{lem:inflate} at $a^4$. On the resulting inflation the restriction of $b$ must be trivial by Krull--Schmidt, proving the assertion.
\end{proof}

For $g$ in $\cl{16A}$ use $a$ for the corresponding generator of the quotient of order eight, $t=g^8=j$, and arrange $\overline{g^4}=u$. By the class tables, the projection of $g$ has position 30 in $\mathrm{Co}_1$, position 18 in $D$, and position 6 in $D/J$. We identify its action on $S_n=\T_u R_n'$ by means of $z$.

Both $\bar z$ and $\overline{xz}$ have position 4 in $\mathrm{Co}_1$. For the latter, in weight two the joint fixed count for $j,xz$ is four oscillator labels and eight momenta. Indeed on $D_{12}^+$ one of the four transpositions of $x$ carries an opposite pair of units. As for $z$, this excludes positions 1 and 2. The possible positions of $\bar z$ in $D$ are $11,15,20$. Multiplication by $u$ interchanges $11,10$, so $11$ is excluded. One can check this from the character of degree 128 with values $128,-128,16,-16$ at $1,2,10,11$ and the quotient positions over position 4 of $D/J$. Position 20 projects to position 2 in $D/J$, giving Tate dimension twelve on $S_2$ by Theorem~\ref{thm:8E}. But $z$ gives just the four single-site oscillators and zero momentum. Hence it has position 15 and gives the required image class 6. In all weights this yields
\[
      \sum_n\dim\T_g S_n\,q^{n-1}
       =q^{-1}\prod_{m>0\text{ odd}}(1+q^{2m})^4(1+q^{4m})^4=V .
\]

To finish, take the inflated $X$ at $t$ from Lemma~\ref{lem:inflate} over $G'$, and put $Y=I_{G'}^{\otimes n}\otimes X$, using just the parity of $n$. Its traces at $a,a^2,a^4$ are the original ones at $g,g^2,g^4$ because the signs cancel. Also $\T_{a^4}(Y/2Y)$ is $S_n$, since $I_{G'}$ contributes a trivial line there. As $g^2$ is in $\cl{8A}$ we have
\[
       \Tr(b\mid Y)=\dim S_n,\qquad b=a^2 .
\]
Thus only $A,C_A$ and the regular module occur in the restriction to $B'$ as in the equality argument above. For the notation of Lemma~\ref{lem:cut},
\[
       p+r=\dim S_n,\qquad p-r=\Tr(g^4\mid L_n).
\]
Stably $\Ind_{B'}^{G'} C_A=I_{G'}\otimes C$ where $C$ denotes the inflation of the Gaussian module. This follows by restricting the augmentation ideal, using the projection formula and inducing the sign from $B'$. In particular this part contributes zero to $\T_a S_n$, since $C/2C$ is regular for the quotient of order two acting there.

If the original regular module survives, the evaluation is the rank. If the inflated regular module from $G'$ survives but the original one does not, it gives the rank of $X$ up to a half-shift, as above. Otherwise the two augmentation factors only affect a half-shift. In evaluating $Y$, the inflated $E$ (regular on $G'/B'$) takes value two or zero. In the former case $U_0$ gives $p$ and the induced part gives $\pm r$, so the value is one of the two displayed series. In the latter case $C$ vanishes and $U_0$ gives its trace at $a$ or its Tate dimension at $a$, yielding $T_g$ or $V$. In particular the same finite-dimensional character argument applies by adjoining the two augmentation classes and inflations. All choices are therefore of finite level.

The power maps have just three classes of order sixteen, $\cl{16A},\cl{16B},\cl{16C}$. The last two square into $\cl{8E}$, and both classes of order 32 have a fourth power in $\cl{8E}$. There are no higher two-powers. This proves Theorem~\ref{thm:two}.

\section{Every Monster four-group}\label{sec:V4}

Use a string of three letters for the involution classes, dropping the 2. For a four-group all of whose involutions are in $\cl{2B}$, distinguish the position of a second involution in the library table of the centralizer of the first. The three possibilities are $4,9,16$. They can equivalently be distinguished by the orders of the pointwise centralizers.

\begin{thm}\label{thm:v4}
The following table exhausts the conjugacy classes of elementary abelian groups of order four. In the third column a positive entry means that \emph{every} species gives a finite-level Hauptmodul. The last column gives the test in the negative cases and the additional series beyond subgroup tests in the positive cases, allowing normalized half-shifts.
\[
\begin{array}{cccl}
 \text{type}&|C_\M(P)|&\text{all pass}&\text{test or additional series}\\\hline
 AAA&306129918735099415756800&\text{no}& \text{joint Tate, reciprocal }16/5\\
 AAB&709767191322427392000&\text{no}&\text{weight three}\\
 ABB&11689182992793600&\text{yes}&H_8\\
 BBB_4&8412055600858398720&\text{no}&\text{weight three}\\
 BBB_9&43293270343680&\text{no}&\text{weight three}\\
 BBB_{16}&1594506608640&\text{yes}& K_8
\end{array}
\]
Among elementary abelian two-groups, failure first occurs in rank two.
\end{thm}

\subsection{Exhaustion and the odd multiplicity test.}
For a distinguished $\cl{2B}$ involution the remaining involutions outside its centre are at positions $3,4,6,7,9,16$ in its centralizer \cite{CT}. Positions $3,6$ fuse to $\cl{2A}$ and the others to $\cl{2B}$. In the extraspecial kernel both elements of a noncentral pair have the same fusion. Outside it the central product interchanges $6,7$ (the pair $x,jx$), and the other two positions are fixed by their distinct centralizer orders. These orders are the orders of $C_\M(P)$, so changing the distinguished involution cannot connect different $BBB$ rows. For a distinguished $\cl{2A}$ the centralizer table \texttt{2.B} has remaining involution positions $3,4,5,7$. The last three account for $AAB,ABB$ by their orders and fusions. Position 3 gives $AAA$, realized by $\langle x,y\rangle$. This also identifies $BBB_{16}$ with $\langle j,z\rangle$ by the projection to $\mathrm{Co}_1$. For clarity, the preceding enumeration uses the conjugacy class of a distinguished involution followed by a class in its centralizer. In particular the ordered pairs of types $A,B$ with product of type $B$ are conjugate, since they arise from position 6 at the $B$ involution.

The argument of Proposition~\ref{prop:odd} applies without the prime 23 whenever an odd-order centralizing element has odd trace on $L_3$. Indeed reduce its trace at a prime above two. If every eigenspace had even dimension the reduction would vanish. For $BBB_9$, take the square of an element of order 30 at position 333 in \texttt{2\^{}1+24.Co1}. Its fifteenth power has position 9, and its square is in $\cl{15C}$ with trace 19 on $L_3$. This covers the remaining weight-three row. The conclusions of Theorem~\ref{thm:bounded} and Corollary~\ref{cor:CU} apply here too.

\subsection{All species in the two positive cases.}
A signed permutation lattice for $P$ is a sum of lines induced from sign characters of subgroups. Over $\Z_2$ these transitive terms are indecomposable, since their reductions have one-dimensional fixed space. The same reasoning holds over a finite unramified extension. If a $\Z_2$-lattice becomes a direct sum of these terms after such extension, it was already such a sum. Indeed on forgetting the extension we get copies of the original lattice and of the same transitive terms, so Krull--Schmidt applies.

On the algebra spanned by these classes, a character nonzero on a permutation module $\Z_2[P/H]$ with $H<P$ depends only on restriction to $H$. The module evaluates to $[P:H]$ by its square, and its tensor product with any lattice is the induction of the restriction. In the other case all terms induced from proper subgroups vanish, as every sign character of $H$ extends to $P$. The character evaluates the remaining lines by a fixed element of $P$ by biduality. These alternatives suffice on subalgebras by Lemma~\ref{lem:Reiner}. In the first case the induced evaluation of the restrictions is a character on their algebra by the tensor identity, so Section~\ref{sec:comparison} applies.

Take $P=\langle j,c\rangle$ with $c=x$ or $z$. Over the unramified extension at two the nontrivial rotation spaces on the two sides of the comparison are induced from $\langle c\rangle$. They are signed permutation lattices by the integral description at an involution. The lattice side itself is a signed permutation lattice, using Schur labels. Its fixed space for the rotation is a direct summand. Lemma~\ref{lem:comp} and the preceding descent argument therefore apply to $L_n$. In the case vanishing on proper inductions, all that remains are the labels fixed by $P$ in the lattice model with their signs. For $c=x$ the signs on $j,x$ are $(-1)^n,1$, giving $H_8$ or its normalized half-shift. For $c=z$ there is zero momentum and each self-conjugate partition occurs twice. Both signs are positive, giving $K_8$.

\subsection{An obstruction with three positive signs.}
Take $P=\langle x,y\rangle$. The whole plane $A'$ of Section~\ref{sec:comparison} centralizes $P$. For each nonidentity $b'\in A'$ the triple $(x,y,b')$ is conjugate to $(x,y,b)$. Indeed in the centralizer of $x$ the product $yb'$ has order six, cube at position 3 of \texttt{2.B} and square of Monster type $\cl{3B}$. Only position 31 has these two properties, and powering recovers the ordered pair.

Consequently the spaces $L_n^L$ for the four lines $L$ of $A'$ are all isomorphic for $P$. They are permutation lattices at two, since they come by comparison from the rotation-fixed direct summand of a permutation lattice. So is $L_n$ by Lemma~\ref{lem:plane}. Beyond the characters from proper subgroups the only rule on the grades counts the individually fixed basis elements, given by $\dim\T_y\T_x$. Write $F$ for its series and $B$ for the same series on $L_n^b$. Direct summands give coefficientwise
\[
                              B\ \le\ F\ \le\ 4 B.
\]
On the lattice side the twelve sites form six orbits of lengths $\mathcal E=(1,1,2,2,2,4)$, with two alphabets at each site. Put $\Theta=\sum_{\lambda\in\La^P}q^{(\lambda,\lambda)/2}$. For $0<q<1$,
\[
          \frac{\Theta-1}{3\prod_{d\in\mathcal E}\eta(d\tau)^2}
               \ \le\ B\ \le\
          \frac{\Theta}{\prod_{d\in\mathcal E}\eta(d\tau)^2}.
\]
Indeed the upper bound ignores the rotation projection. For the lower bound retain only nonzero momenta fixed by $P$. The rotation acts freely on these labels and cyclically identifies their oscillator spaces. In each such triple taking the invariant subspace retains exactly one copy as a $P$-module. The lattice $\La^P$ has positive rank. Hence the theta factors on both sides have only polynomial effect at zero. The exponential rate of $F$ is $2\sum_{d\in\mathcal E}d^{-1}/24=5/16$. The reciprocal is not integral. This completes Theorem~\ref{thm:v4}.

\section{Exact integral optima on the original pair}\label{sec:sharp}

We return to $P_3<P_4$. Here the exceptional rank can be minimized \emph{exactly}, in every weight, and we can describe what accounts for it. Let $K=\langle x,y\rangle$ in this section. Write $A=T_{\cl{2A}}$, $B=-T_{\cl{2B}}(\tau+1/2)$, $F_i=f_{\phi_i}$ for $i=3,4$. Use $\mathcal E,\Theta,F$ as in the $AAA$ calculation of Section~\ref{sec:V4}, with $F$ the count on $K$. Put
\[
 \Theta_0=\sum_{\lambda\in\La^K\cap N_0}q^{(\lambda,\lambda)/2},
 \qquad
 R=\prod_{d\in\mathcal E}\frac{\eta(d\tau)}{\eta(3d\tau)} .
\]
\begin{thm}[Exact minima]\label{thm:sharp}
Let $D_i(n)$ be the least rank of a complement to copies of $\Z[P_i]$ in $L_n$, and write $D_i=\sum_{n\ge0}D_i(n)q^{n-1}$. Then
\begin{align*}
 3F&=\frac{4\Theta-3\Theta_0}{\prod_{d\in\mathcal E}\eta(d\tau)^2}+2R,\\
 D_3&=3A+4B-2F-12H_8+8F_3,\\
 D_4&=3A+12B-2F-36H_8-32K_8+24F_3+96V-64F_4.
\end{align*}
The optima can be attained successively. After removing the maximum at $P_4$, restrict the remaining complement to $P_3$ and split off further regular copies to attain the maximum there. With $m=n-1\to\infty$, both optima satisfy
\[
       \frac{D_i(n)}{d_n}=
       \frac{3}{2^{1/4}}\exp\big(-4\pi(1-1/\sqrt2)\sqrt m\big)
                       \big(1+O(m^{-1/2})\big).
\]
Every species on these groups gives, up to normalized half-shift, a series in the corresponding row of the mark table below. The only failure series up to this shift are $F,F_3$ on $P_3$, with also $F_4$ on $P_4$.
\end{thm}

\subsection{Permutation bases at two.}
Use $b,h$ of Section~\ref{sec:comparison}, with $zhz=h^{-1}$. The actions of $j,z$ on $\langle b,h\rangle$ are the two separate sign changes. Indeed $j$ fixes the image of $h$ modulo $\langle b\rangle$ and commutation with $z$ forces it to fix $h$. Each line together with $x,y$ is conjugate to the triple for $b$ by the $AAA$ argument. There are two fixed lines $\langle b\rangle,\langle h\rangle$, and one orbit of two, with stabilizer $\langle jz,x,y\rangle$.

For $\langle b\rangle$ the grade lattices fixed by the line are signed permutation for $P_4$ at two by the comparison and Schur labels. At $\langle h\rangle$ we claim that the roles of $j,z$ can be interchanged for this argument. In fact $jh$ is conjugate to $zb$. On $L_2^h$ the trace of $j$ equals its trace on $L_2^{A'}$ since it exchanges the two other $b$-spaces. On the lattice side this is the trace on the $t_p$-fixed rotation invariants. The same exchange argument for $\rho$ gives twelve oscillator labels and $132$ short labels in $N_0$ fixed by $j$, hence $144$. This short count is also obtained from Section~\ref{sec:four} by setting $k=0$ there. On $L_2^b$ the trace of $z$ is $144$ since the mixed oscillator space contributes $12^2$ and no nonzero rotation orbit of momenta is fixed by negation. Averaging now gives ordinary trace $78$ for both $jh,zb$, hence class $\cl{6B}$. Powering recovers the pairs.

Here are the details ensuring compatibility with the \emph{other} generators. Identify a generator of the line under consideration with $b$, taking $x,y$ to the original site operators. On the lattice side the lifts of $x,y$ can thus be taken to be the original ones. In lifting the whole stabilizer through the order-three kernel, the lifts of the subgroup commuting with the rotation are unique on involutions. For the line of $h$ the lift of $j$ has underlying isometry $-1$, since the pair with $h$ is conjugate to the pair $z,b$ and $-1$ is central among isometries. For the orbit of size two we need no such extra centralizing generator.

In both cases the involution $s$ reversing the line ($z$ or $jz$, respectively) acts on the underlying $2$-adic lattice as a semilinear involution for the free module over $\Z_2[\omega]$ given by the rotation. It commutes with $K$. Its invariant lattice $J$ extends back to the original one by unramified descent. Explicitly the pair of coordinates in an expansion $a\omega+b'\omega^2$ with invariant $a,b'$ is solved for by using the element and its transform under $s$, since the determinant is a unit. As a $K$-module this extension is the permutation lattice on the twelve sites. Thus $J$ itself is a permutation lattice by the descent in Section~\ref{sec:V4}. Use $\omega,\omega^2$ times a permutation basis of $J$ as the oscillator labels. The involution $s$ exchanges the two copies, $K$ permutes the labels and the possible extra $-1$ transposes Schur labels up to sign. The action on momentum lines introduces at most signs after an appropriate choice of representatives. Indeed on a stabilizer of a line the scalars are signs since the group has exponent two, and representatives may be transported along an orbit. All changes are over the local splitting ring, since the torus factors in the comparison have order dividing three. This proves the signed permutation property on the lattice space and hence on the rotation-fixed summand. Applying Lemma~\ref{lem:plane} and descent proves it for $L_n$ on $P_4$.

\subsection{The mark table.}
For each subgroup $H$ the mark counts the individual labels fixed by $H$, ignoring signs. Equivalently it is the dimension following the iterated Tate operations for a basis of $H$, in \emph{any} order. The number of subgroups of each kind is given in the last two columns.
\[
\begin{array}{cc|c|rr}
 |H|&|H\cap K|&\text{mark}&P_3&P_4\\\hline
 1&1& T_1&1&1\\
 2&2&A&3&3\\
 2&1&B&4&12\\
 4&4&F&1&1\\
 4&2&H_8&6&18\\
 4&1&K_8&0&16\\
 8&4&F_3&1&3\\
 8&2&V&0&12\\
 16&4&F_4&0&1
\end{array}
\]
Here is a direct computation of the rows involving both $j$ and $z$. It explains why the answer depends only on the two orders in this table. All nonidentity elements of $K$ have type $\cl{2A}$, by the common counts for $x,y,xy$. For $a\in K$ the element $ja$ reverses the rotation. It has trace $12+264=276$ in weight two by Section~\ref{sec:counts}, so it has type $\cl{2B}$. We may compute $\T_{ja}$ and all subsequent quotients on the lattice side by the exchange of the nontrivial rotation spaces.

Let $H=\langle ja,zc,L\rangle$, with $a,c\in K$ and $L\le K$. The alphabet pairs under $ja$ are indexed by the twelve sites, with one common partition at cost twice its size. Passing to $L$ gives one partition per site orbit of length $d$, at cost $2d$ per box. The action of $zc$ sends the partition to its transpose on the orbit moved to by $c$. Write $P(q)=\prod_{m\ge1,\ m\ {\rm odd}}(1+q^m)$. We claim that the whole mark, including momenta, is
\begin{equation}\label{eq:twisted}
                 q^{-1}\prod_{O\in L\backslash\{0,\ldots,10,\infty\}}
                       P(q^{2|O|}).
\end{equation}
If $c\in L$ negation forces zero momentum and the partitions are self-conjugate, which proves the claim.

Suppose $c\notin L$. The lattice $\La^{ja,zc}$ has rank four. Indeed the four transpositions of $c$ give a negative eigenspace of dimension eight, with trace zero for $ja$ there by the root interchange. There are eight short vectors in this fixed lattice, forming four opposite pairs on mutually orthogonal lines. For $l\in K\setminus\langle c\rangle$ exactly two are fixed by $l$ and two negated. These small counts can be checked by the enumeration of Section~\ref{sec:counts}. In the tripled coordinates there, retain the vectors satisfying
\[
         (A_{a(i)},B_{a(i)})=(B_i,A_i),\qquad
         (A_{c(i)},B_{c(i)})=(-A_i,-B_i)
\]
and take dot products in $A_2^{12}$ before dividing by nine. In each of the twelve cases the Gram matrix has diagonal $4$, one entry $-4$ per row and all other entries zero. The four axes generate the fixed lattice. Otherwise reducing the coordinates of an extra vector to $[-1/2,1/2]$ gives another nonzero vector of norm at most four. If $L=\langle l\rangle$ the remaining two axes are exchanged up to signs. Thus the fixed theta sum is $\theta_3(q^2)^4$ for $L=1$ and $\theta_3(q^2)\theta_3(q^4)$ for $|L|=2$.

For $L=1$ there are four exchanged pairs of site orbits of length one. For $|L|=2$ there is one exchanged pair of length one and one of length two. Each exchanged pair has an arbitrary common partition up to transpose, and the theta factor just found converts its contribution to that of two fixed orbits by the Jacobi product
\[
      \frac{\theta_3(q^{2d})}{\prod_{m\ge1}(1-q^{4dm})}=P(q^{2d})^2 .
\]
This proves \eqref{eq:twisted}. Its three possibilities are $K_8$, $V=(\eta_4\eta_8/(\eta_2\eta_{16}))^4$, and $F_4$, with $\eta_i=\eta(i\tau)$. As $V^2=H_8(2\tau)+8$, the same sign-kernel argument as for $K_8$ proves the Hauptmodul assertion for $V$. The kernel contains $\Gamma_0(32)$ by the eta criterion and the half-translation changes the sign.

In particular the joint mark for $ja,zc$ has coefficient twelve in weight two. In the centralizer of $ja$, projection of $zc$ to $\mathrm{Co}_1$ can only have position $1,2$ or $4$. The first two give $276,36$ by Corollary~\ref{cor:coone} and Section~\ref{sec:four}, respectively. Position $4$ has involution lifts of Monster type $\cl{2B}$, proving this type for both $zc$ and $jazc$. Any plane meeting $K$ in a line has type $ABB$, hence the $H_8$ mark. Indeed at the $B$ involution the other generator of type $A$ has position $6$ in the centralizer, since position $3$ would give two lifts of type $A$. We can therefore use $j,x$.

For the three hyperplanes containing $K$ use $s=j,z,jz$. Each reverses a pure $\cl{3B}$ line commuting with $K$, at which $x,y$ can be taken to the original site operators. Therefore Lemma~\ref{lem:27} applies with $s$ in place of $j$. Indeed the proof requires only reversal of the rotation, fixing $K$ pointwise by conjugation, and the simultaneous sign dimensions of $K$. The two images of $x,y$ at $s$ and their product have Conway position 2 since each makes an $ABB$ with $s$. Hence the same position 22 argument gives the mark $F_3$. The subgroup counts now follow by elementary binary linear algebra.

For the formula for $F$, use $\sum_L e_L-3e_{A'}=1$ with the four lines. These idempotents commute with $K$, so we may take the same linear combination of marks, by direct-sum decomposition. The mark on $L_n^b$ comes from the rotation-invariant part on the lattice side. Taking invariants for the odd rotation commutes with the Tate operations. All nonzero $K$-fixed momenta have free rotation orbits. At zero momentum the Brauer trace of the rotation after the two operations has series $R$. In fact each site orbit of length $d$ contributes one copy of the two-alphabet oscillator space at degrees scaled by $d$, with matrix entries of the rotation raised to the $d$-th power over the binary field. This follows by writing the tensor basis and keeping the diagonal labels, and the two eigenvalues of the rotation in degree one remain the two primitive cube roots. Equivalently lift the two-alphabet trace to characteristic zero, where each positive mode contributes $(1-q^{dm})/(1-q^{3dm})$. Thus averaging gives $(\Theta/\prod\eta(d\tau)^2+2R)/3$. For the remaining $A'$-fixed summand the same argument uses $\Theta_0$ in place of $\Theta$. This proves the formula.

Each transitive label set with stabilizer $H$ has a single sign character on $H$ since $P_i$ is abelian. Its values on involutions are forced by Lemma~\ref{lem:sign}. Thus the marks determine even the signed multiplicities, by subtraction in decreasing order of subgroup size. They suffice for every species by the interpolation and restriction argument of Section~\ref{sec:V4}, applied inductively to the signed permutation algebra. In any weight the additional sign from a fixed group element is either one or $(-1)^n$ according to its type. All marks occur by the Tate evaluations. The cusp test in Section~\ref{sec:joint} excludes $F_3,F_4$. We prove the rate $5/16$ at zero for $F$ below. Its reciprocal $16/5$ likewise excludes it. The remaining rows are the ordinary or translated series and the three functions just checked.

\subsection{A single signed basis over the integers.}
We can descend the entire mark calculation to $\Z$. The point is that some of the nonfree summands have small enough index to absorb the determinant of the change of basis.

\begin{lem}\label{lem:patchfour}
Let $E$ be an elementary abelian two-group, $L$ an integral $E$-lattice, and $D$ a direct sum of lattices $\Ind_S^E\Z_\chi$ for sign characters $\chi$ of subgroups $S$. Suppose $D_2\simeq L_2$ over $\Z_2$, where the subscripts in this lemma denote completion. Suppose each rational character of degree one occurring in $D$ occurs in at least one of the indicated summands with $[E:S]\le4$. Then $D\simeq L$ over $\Z$.
\end{lem}
\begin{proof}
All rational irreducibles are linear. Over $\Z[1/2]$ their idempotents split both lattices into free modules of matching ranks. Choose an isomorphism there and use it to identify $L$ with $D$ away from two. A local isomorphism at two then gives a matrix $A$ in $\prod_\lambda\mathrm{GL}_{m_\lambda}(\Q_2)$, indexed by the characters of positive multiplicity.

In the designated summand the projector $e_\lambda$ onto the $\lambda$-line has denominator dividing $[E:S]$. Indeed $\lambda|_S=\chi$ and one can sum over coset representatives in the character idempotent. For any $u\in1+4\Z_2$, acting by $1+(u-1)e_\lambda$ on this summand and by the identity elsewhere therefore gives an automorphism of $D_2$. Its inverse uses $u^{-1}$. It multiplies just the $\lambda$-determinant by $u$.

Write each determinant as $2^v w$ with $w$ a two-adic unit. Choose a sign $\epsilon\equiv w\bmod4$. By precomposing with the automorphisms just constructed, using $u=\epsilon/w$, make the determinants exactly $\epsilon 2^v$. They are now units of $\Z[1/2]$. We can approximate the adjusted matrix arbitrarily closely at two by automorphisms over $\Z[1/2]$ with these determinants. After removing a diagonal matrix with the required determinant, use elementary matrices over $\Q_2$ and density of $\Z[1/2]$ in $\Q_2$. In dimension one nothing remains to approximate. The local isomorphisms from $D_2$ to $L_2$ form an open set. A sufficiently close approximation is thus an isomorphism at every prime, as required.
\end{proof}

\begin{thm}[Simultaneous integral basis]\label{thm:signedZ}
Every $L_n$ has a $\Z$-basis permuted up to signs by $P_4$. For every subgroup of $P_4$ the mark table determines the multiplicity and sign of each transitive summand of the restricted basis.
\end{thm}
\begin{proof}
The initial weights are clear. For $n\ge2$ take $D$ to have the signed orbits found locally. Two kinds of orbit suffice for Lemma~\ref{lem:patchfour}.

First $K$ is an exact stabilizer. For $\lambda=a_0-b_\infty$ the stabilizer of its rotation orbit is $K$. The two sites are fixed by $K$, the interchange $j$ requires different rotations at the two sites, and negation cannot be a common rotation, even after interchange. On the rotation invariants of these three momentum spaces use the oscillator at the representative $\lambda$. A single partition of degree $n-2$ at $3a_0$, empty in degree zero, gives a trivial $K$-summand. Induction on the momentum orbit gives the required transitive summand in $L_n^b$ and hence in $L_n$ after local extension. Its presence descends by Krull--Schmidt as in Section~\ref{sec:V4}.

Next $\langle j,x\rangle$ is an exact stabilizer. In the permuted basis of $\T_j$ use the reflected $D_{12}^+$ coordinates of Section~\ref{sec:four}. In even weight take the vector with entries one at sites $0,1$ and zero elsewhere. In odd weight take all entries $1/2$ except $-1/2$ at site $1$. The weights are two and three, respectively. Each vector is fixed by $x$, and $y$ takes it to neither itself nor its negative. Thus $z,y,yz$ are excluded. Fill the remaining even weight with equal partitions on the two alphabets at site zero. This proves the assertion since the labels after $\T_j$ record the orbits with stabilizer containing $j$. Equivalently their transitive binary permutation modules are indecomposable and distinguished by their kernels. By the mark table the same exact count holds for every plane meeting $K$ in a line. Indeed linear automorphisms preserving $K$ permute these planes transitively and preserve every mark, hence every exact count.

Now a character trivial on $K$ occurs on the first orbit. Otherwise let $S_0$ be its kernel on $K$ and choose $t\in jK$ on which it takes the value $(-1)^n$. On $\langle S_0,t\rangle$ it agrees with the required sign by Lemma~\ref{lem:sign}. Thus it occurs on the second kind of orbit. Both indices are four. Lemma~\ref{lem:patchfour} proves the result.
\end{proof}

\subsection{The integral optimum.}
On any integral regular summand the group sum has rank one modulo two. On a transitive term with nontrivial stabilizer it has rank zero, since each orbit point occurs an even number of times in the sum. Thus the free orbits in this basis give the maximum possible number of regular summands, integrally and after restriction. The subgroup M\"obius coefficients in dimensions $1,2,3,4$ over the binary field are $-1,2,-8,64$ by the subgroup counts, which gives the two expressions for $D_i$. Removing all free $P_4$-orbits and then all newly free $P_3$-orbits attains both minima. The same is true starting with any maximizing decomposition over $P_4$. To see this, the remaining lattice over $P_3$ has the same local type by cancellation at two. Its nonfree terms still include the restrictions of the index-four orbits used above, since each stabilizer plane meets $P_3$ nontrivially. Every rational character of $P_3$ extends to $P_4$. Lemma~\ref{lem:patchfour} therefore applies again.

\subsection{The cost of each stabilizer.}
One rule gives all nine growth rates in the mark table. It explains why the two optima agree to leading order, and also measures how much is gained by restricting from $P_4$ to $P_3$.

\begin{thm}[Growth by stabilizer]\label{thm:markrates}
For $S\le G\le P_4$ put $a=|S\cap K|$ and $b=[S:S\cap K]$. Define
\[
 e(1)=1,\quad e(2)=\tfrac12,\quad e(4)=\tfrac5{16},
 \qquad \alpha(S)=\frac{e(a)}{b^2},\qquad
 C_\alpha(m)=\frac{\alpha^{1/4}e^{4\pi\sqrt{\alpha m}}}{\sqrt2\,m^{3/4}} .
\]
Thus $e(a)$ is the sum of reciprocal lengths of the site orbits of $S\cap K$, divided by twelve. Write $N_S(G,n)$ for the number of transitive terms with stabilizer exactly $S$ on restriction to $G$. With $m=n-1\to\infty$,
\[
 [G:S]N_S(G,n)=
 \begin{cases}
  C_{\alpha(S)}(m)(1+O(m^{-1/2})) & b\le2,\\
  2C_{\alpha(S)}(m)(1+O(m^{-1/2})) & b=4,\ n\text{ even},\\
  0 & b=4,\ n\text{ odd}.
 \end{cases}
\]
The last vanishing holds in every odd weight. For $G$ the following three conditions are equivalent.
\begin{enumerate}
\item every integral species on $G$ gives a finite-level Hauptmodul,
\item $K\not\le G$,
\item $1/\alpha(G)$ is an integer.
\end{enumerate}
\end{thm}

\begin{proof}
We first count fixed labels, including those with larger stabilizer. We explain the coefficient estimate to retain the constants and the parity restriction. For a mark $f$, set $\tau=x+iy$, $y=\sqrt{\alpha/m}$. On $|x|\le y/2$ the main term is $\exp(2\pi i\alpha/\tau)$ with exponentially small relative error in $1/y$. We check this assertion and the complementary arcs below. Fourier inversion at the main arc gives $C_\alpha(m)(1+O(m^{-1/2}))$. Indeed put $u=x/y$ and $t=(\alpha m)^{1/4}u$. After extracting $e^{4\pi\sqrt{\alpha m}}$ the real integrand becomes
\[
   e^{-2\pi t^2/(1+u^2)}
         \cos\!\left(2\pi t^3(\alpha m)^{-1/4}/(1+u^2)\right).
\]
Its difference from $e^{-2\pi t^2}$ is $O(m^{-1/2}(t^4+t^6)e^{-c t^2})$ for some $c>0$. The Jacobian is $\alpha^{1/4}m^{-3/4}$.

For $T_1$ and $A$ use inversion and Fricke inversion, respectively \cite{DGO}. Their peak heights are $\alpha/y$ with $\alpha=1,1/2$. Outside the main arc in $|x|\le1/2$, every translated height is at most $4/5$ of the peak for small $y$. Indeed for $T_1$ use primitive integral bottom rows. For $A$ the nonzero first entries in the bottom rows from $\Gamma_0(2)$ have absolute value at least two. In the other coset the rows have shape $\sqrt2(d,-c/2)$ with $c$ even and $d$ odd. The only rows reaching the peak are the inversion rows up to sign. Each function has just one pole orbit, giving the required exponential saving.

Write $P(q)=\prod_{r\ge1,\ r\ {\rm odd}}(1+q^r)$. The five product marks have the following forms, with $q$ multiplying the indicated functions:
\[
\begin{array}{c|l|c}
 &\text{product}&\alpha\\\hline
 q(B+24)& P(q)^{24}&1/4\\
 q(H_8+8)&P(q)^8P(q^2)^8&1/8\\
 qK_8&P(q^2)^{12}&1/16\\
 qV&P(q^2)^4P(q^4)^4&1/32\\
 qF_4&P(q^2)^2P(q^4)^3P(q^8)&5/256
\end{array}
\]
These follow from the preceding formulas and the product for $T_{\cl{2B}}$ \cite{CN,DGO}. Inversion of $q^{-1/24}P(q)=\eta(2\tau)^2/(\eta(\tau)\eta(4\tau))$ gives unit leading constant and rate $1/96$. For a factor $P(q^d)$ divide the rate by $d$. The last three rows have a second arc at $1/2$, contributing equally in even weight, and no odd weights.

Here and in the two remaining rows one can bound all other arcs directly. For $0<r<1$,
\[
 \log\frac{|1+re^{i\theta}|}{1+r}\le-\tfrac14 r(1-\cos\theta).
\]
In a product with least dilation $d=1$ or $2$, sum this bound over odd multiples using $r=e^{-2\pi d y}$ as the first radius and $\theta=2\pi d x$. Away from $\|dx\|_{\R/\Z}\le d y/2$ the loss is at least $c/y$. Indeed the ratio of the odd cosine sum to the odd geometric sum is
\[
       \frac{(1-r^2)^2\cos\theta}{(1-r^2)^2+4r^2\sin^2\theta},
\]
bounded away from one there. For reciprocal partition factors the same loss follows from just the first term in the logarithm, summed over all positive multiples. All remaining terms have nonpositive log ratio.

For $F$ use the displayed identity of Theorem~\ref{thm:sharp}. The fixed lattice $\La^K$ has rank twelve and covolume $\prod_{d\in\mathcal E}d=32$. In fact the fixed root lattice has covolume $3^3\prod d$. The fixed code has $27$ words, by enumeration, and representatives constant on the orbits lift them all. Passing to $N_0$ has index three by the root at site zero, and adjoining $H/3-a_0$ restores that factor. Poisson summation on the two lattices and eta inversion now give the main constant
\[
        \frac{4-3/3}{3}\,\frac{\prod d}{32}=1,
          \qquad \alpha=\frac1{12}\sum_{d\in\mathcal E}d^{-1}=\frac5{16}.
\]
The theta numerators are bounded by their values on the positive radius. The denominator has a partition factor at dilation one. The remaining term $R$ is exponentially smaller throughout the circle. Replacing its numerator products by $\prod(1+|q|^{dj})$ and its reciprocal factors by their positive-radius values bounds its rate by $(1/2+1/3)\sum d^{-1}/24=25/192$.

Finally, for $F_3$ use the reflected coordinates of Section~\ref{sec:four}. On the six site orbits the exponent of the theta sum is $\sum d\,v_d^2$, with repeated orbit lengths indexed separately. The integer coordinates with even weighted sum give even exponents. The half-integer coordinates with odd weighted sum give odd exponents, since $\sum d=12$. Each part is a translate of an index-two sublattice of the coordinate grid, with Euclidean covolume $2\prod\sqrt{2d}$ in the lattice metric. Poisson summation therefore gives main constant $1/2$ for each part after division by $\prod\eta(2d\tau)$. The two arcs for the partition factor of dilation two add for the permitted parity of each part and cancel for the other. This gives constant one in both parities, at rate $\sum d^{-1}/48=5/64$. The Poisson and eta expansions used here have exponentially small relative errors on the main arc since $\operatorname{Im}(-1/\tau)\gg1/y$ there.

This proves the estimates for fixed labels. The rate strictly decreases under strict enlargement of $S$, since neither $a$ nor $b$ can decrease and their product increases. Thus subtracting the labels with larger stabilizer leaves the same leading term. Each exact orbit accounts for $[G:S]$ labels. Finally the classification of the species from the mark table applies also after restriction to $G$. Exactly the marks at subgroups containing $K$ fail. These are exactly the cases with nonintegral reciprocal rate, proving the equivalences.
\end{proof}

\begin{cor}\label{cor:gain}
The two exceptional ranks have a common second scale after subtracting the exact leading trace. More precisely,
\[
 \begin{aligned}
 3[q^m]A-D_i(n)&=2C_{5/16}(m)(1+O(m^{-1/2})),\quad i=3,4,\\
 \frac{D_4(n)-D_3(n)}8&=C_{1/4}(m)(1+O(m^{-1/2})).
 \end{aligned}
\]
The second line counts the extra free copies acquired on restricting the common complement.
\end{cor}
\begin{proof}
In the mark formulas the next largest rate after $A$ is that of $F$, with coefficient $-2$ in both. After subtraction the largest surviving term is $8B$. Dividing the leading term $3[q^m]A$ by $d_n$ gives the asymptotic in Theorems~\ref{thm:first} and~\ref{thm:sharp}.
\end{proof}

\subsection{The smallest summand carrying the failures.}
The nonfree complement still contains far more than the species detecting failure can see. We can specify the smallest summand they need, even if we ask to recover their values after restriction to \emph{every} subgroup of $P_4$.

For $S\le P_4$ write $m_S$ for the unsigned mark, realized by successive Tate dimensions for a basis of $S$ in a fixed order. We apply it to $P_4$-lattices by restriction. Let
\[
   Q=P_4/K,\qquad
   (r_n,s_n,t_n)=[q^{n-1}](F,F_3,F_4).
\]
Call a species failing if its series on the original grades is not a finite-level Hauptmodul.

\begin{thm}[Minimum supporting summand]\label{thm:support}
Among the $P_4$-summands $W$ of $L_n$ satisfying
\[
     \phi([\Res_G W])=\phi([\Res_G L_n])
        \qquad(G\le P_4,\ \phi\text{ a failing species on }G)
\]
the minimum rank is $r_n$. The minimizer is unique up to isomorphism. Inflating from $Q$, it is
\begin{equation}\label{eq:support}
 \Z[Q]^{(r_n-3s_n+2t_n)/4}\ \oplus\
 \bigoplus_{\substack{U\le Q\\|U|=2}}
       \big(\Ind_U^Q\Z_{\epsilon_n}\big)^{(s_n-t_n)/2}
       \ \oplus\ \Z^{t_n},
\end{equation}
where $\epsilon_n$ sends the nonidentity element of $U$ to $(-1)^n$.
For just the two original tests $\phi_3,\phi_4$ the minimum is $s_n$, and for $\phi_4$ alone it is $t_n$. These minima can all be achieved by nested summands.
\end{thm}

\begin{proof}
Take a basis from Theorem~\ref{thm:signedZ}. For each $S$ let $W_S$ be the span of the labels whose stabilizer contains $S$, ignoring signs. This is a summand since the group is abelian. In particular $K$ acts trivially on $W_K$ by the signs. The mark table gives $r_n$ labels here, $s_n$ for each of the three hyperplanes containing $K$ and $t_n$ for the full group. Subtraction gives \eqref{eq:support}. The last term is trivial since $t_n=0$ for odd $n$.

Here is why no other information is needed even for species defined only on the Moonshine ring. For $G\le P_4$ write $[H,\chi]$ for the signed transitive lattice induced from $H\le G$ with sign $\chi$. The complexified algebra of these classes embeds into a product of copies of $\C$ by the evaluations
\[
      [H,\chi]\ \longmapsto\
      \begin{cases}
         [G:H]\chi(g)& S\le H,\\
         0 & S\not\le H
      \end{cases}
      \quad (S\le G,\ g\in S).
\]
Indeed the product is given by intersection of stabilizers and multiplication of signs, with multiplicity $[G:H_1H_2]$ for two factors. The evaluation matrix is block triangular with invertible diagonal blocks given by the character tables times the indices. The signed classes are independent already over $\Z_2$ by Krull--Schmidt. Thus every character on the subalgebra generated by the actual signed summands is the restriction of such an evaluation, by interpolation on a finite set. Those summands belong to the Moonshine ring by indecomposability. This reasoning only uses that a given species restricts to their algebra.

On the grades the displayed evaluation gives the mark of $S$ up to the fixed half-shift prescribed by $g$. Hence failure requires $K\le S$ by Theorem~\ref{thm:markrates} and its proof. Every orbit outside $W_K$ is then killed, also after restriction. Conversely $m_K$ itself fails. Any $W$ preserving it has rank at least $r_n$, since taking Tate quotients cannot increase dimension. The same argument for the other two minima uses $m_{P_3},m_{P_4}$ and $W_{P_4}\subseteq W_{P_3}\subseteq W_K$.

Finally over $\Z_2$ any summand is a sum of a submultiset of the original signed orbits. To retain $m_S$ at precisely its rank one must keep all and only the orbits counted by $m_S$. For $S=K,P_3,P_4$ all of these have index at most four, so Lemma~\ref{lem:patchfour} gives uniqueness over $\Z$.
\end{proof}

There is an intrinsic quotient behind the splitting. Put $X=L_n/2L_n$. Then
\[
     X(K)=X^K\Big/\sum_{H<K}\Tr_H^K X^H,\qquad
     \Tr_H^K v=\sum_{a\in K/H}av .
\]
This is the Brauer quotient. In a permuted basis the transfers kill the sums of the nontrivial $K$-orbits and have zero coefficients on the fixed labels. Thus $W_K/2W_K\to X(K)$ is an isomorphism. The map from common invariants to an iterated Tate quotient has the same kernel by this basis calculation, for either order of generators. The analogous observation for all $S\ge K$ permits taking $K$ first. Each transfer subspace in the sum is stable under all products with invariants on both sides. Hence the identifications of quotients preserve the modes. The integral splitting itself need not do so.

In particular in weight two \eqref{eq:support} has $155$ free $Q$-orbits, five orbits for each of the three lines, and two fixed points. The ranks decrease from $13988$ in the full nonfree complement to $652$, $12$ and $2$ for these three requirements. Asymptotically the whole family of failing species uses only
\[
     \frac{r_n}{D_4(n)}
       \sim \frac{(5/8)^{1/4}}{3}
        \exp\!\left(-\pi(2\sqrt2-\sqrt5)\sqrt{n-1}\right)
\]
of that complement, by Theorem~\ref{thm:markrates}. The same $r_n$ accounts to leading order for half the correction to the first estimate in Corollary~\ref{cor:gain}.
\parttop{III}{Cyclic subgroups}{Cyclic subgroups and the field of definition}{The comparison of integral forms has a field of definition. Keeping track of it allows us to analyze prime squares, to insert commuting elements of coprime order and to decide the question on every cyclic subgroup. We compare the answer with the vanishing of first cohomology.}

\section{Integral comparison across a cyclic orbifold}\label{sec:tame}

The extension of the comparison to all the odd primes calls for care about the identification on a common subalgebra. We give an independent argument. The key observation is that the denominators in a product of two charged components can be measured by inserting \emph{one neutral mode} between two products. The resulting numbers add as a cocycle. This lets us extend the integral form from the neutral component in either direction.

Here is the issue with directly using the proof of \cite[Lemma 3.2, pp.~26--27]{C}. For the order-$N$ rotation of that lemma the complex fusion modules for the fixed algebra are $W_{i,j}$, with $(i,j)\in(\Z/N)^2$. The two extensions have underlying modules $\bigoplus W_{i,0}$ and $\bigoplus W_{0,j}$. Even when both extensions are abstractly isomorphic to $V_\La$, embeddings of the same $V_\La$ onto the two extensions agreeing pointwise on the fixed algebra and carrying its eigenspaces to the prescribed sectors cannot exist. Their composite would give a fixed-algebra module isomorphism $W_{i,0}\simeq W_{0,i}$ for $i\ne0$, contrary to \cite[Theorem 5.13]{EMS}. An automorphism on the fixed algebra may be necessary. What the comparison needs is equality of the two \emph{lattices} on $W_{0,0}$. We prove this equality below without assuming the pointwise assertion. We use no integral comparison from \cite[\S3]{C}.

\subsection{Taking products over a valuation ring.}

Fix a rational prime $\ell$. Write $\mathcal O$ for a valuation ring of $\C$ extending a chosen $\ell$-adic place of $\overline{\Q}$, with valuation $\nu$. Such a place extends by the ordinary extension theorem for valuations. The value group is divisible. Every lattice below is a full free $\mathcal O$-module of finite rank in each grade. No compactness or lattice discreteness will be needed.

We recall two facts about integral modes. For homogeneous inputs on specified grades we can express products of modes $u_i v_j$ as finite linear combinations of single modes of $u_kv$, and conversely. In a twisted module resolve $u,v$ into characters of a twist of order prime to $\ell$, and use the permitted fractional indices. The coefficients belong to $\mathcal O$. Indeed for $w$ in the input grade take $l$ in the mode coset of $u$ so large that $z^lY(u,z)w$ has no negative powers. Twisted weak associativity gives
\begin{equation}\label{eq:weakint}
 (x+y)^lY(u,x+y)Y(v,y)w=(y+x)^lY(Y(u,x)v,y)w ,
\end{equation}
expanding in nonnegative powers of the second summand, by the twisted Jacobi identity \cite[(3.6)]{BK}. The left coefficient of $x^{l-i-1}y^{-j-1}$ is $u_i v_jw$ plus terms $u_{i-d}v_{j+d}w$ with $d>0$. Descend in $j$ from truncation. Conversely divide the right side by $(y+x)^l$. For each desired coefficient only finitely many terms of this inverse enter by the lower $x$-bound on the right. Use the equality for those coefficients and truncation on the left. All binomials have upper entries rational and $\ell$-integral. This also proves the assertions for spans on an entire given grade, with no coefficient choices depending on a vector.

Second, in a graded self-dual form stable under divided $L(1)$-powers, the modes span all matrices between each two given grades. Indeed an adjoint of a creation mode maps into the vacuum space by any prescribed functional on its grade. It is an integral sum of modes by the invariant form formula. Then use creation out of the vacuum, and compress the two operations by~\eqref{eq:weakint}. In a grading by characters of a cyclic group of order prime to $\ell$, keep just the component in the required charge difference.

\begin{lem}[Extension of a neutral lattice]\label{lem:scales}
Let $X=\bigoplus_{a\in I} X_a$ be a complex VOA of nonnegative integral weights with $X[0]=\C\vac$, graded by a finite abelian group $I$, with all components nonzero, $X_0$ containing the conformal vector. Suppose its normalized invariant form is nondegenerate and pairs opposite charges. Assume an integral graded self-dual form $B$ of $X_0$ stable under divided $L(1)$-powers. In each $X_a$ suppose there is a lattice $B_a$ stable under the modes of $B$ and divided $L(1)$-powers, with $B_0=B$. Suppose the modes of $B$ span all matrices between any two grades of $B_a$. Then $X$ has a unique graded, charge-split self-dual form over $\mathcal O$ with neutral lattice $B$. It is stable under divided $L(1)$-powers.
\end{lem}
\begin{proof}
Any lattice on $X_a$ stable under these modes is homothetic to $B_a$. Matrix units give one common fractional ideal of coordinates, principal by finite generation in a nonzero grade. The lattice dual to $B_{-a}$ is stable by the adjoint formula on $B$. Thus we can scale the $B_a$ to make the opposite pairings perfect, using square roots when $a=-a$. Consequently divided $L(-1)$-powers also preserve them. Then
\[
                  (B_a)_r B_{-a}\subset B
                   \qquad (r\in\Z).
\]
Indeed pair with $B$, transfer the mode of $B_a$ by the invariant form and use skew symmetry to reduce to modes of $B$ on $B_a$. The vacuum lies in the span of these products. Take a lowest-weight vector of charge $a$ with a unit pairing with its opposite and use the top mode, since the first vector is primary.

In bases of the chosen lattices let $J(a,b)$ be the $\mathcal O$-span of the entries, in all grades, of the products from $B_a,B_b$ to $X_{a+b}$. It is a possibly unbounded submodule of $\C$ for now. We claim
\[
                       J(-a,a+b)J(a,b)=\mathcal O .
\]
For the inclusion in $\mathcal O$, insert an arbitrary matrix between the two products. It is a sum of modes of $B$ between the required intermediate grades. Compress first the mode of $B_{-a}$ with this neutral mode using~\eqref{eq:weakint}. By skew symmetry and divided translation this gives modes of $B_{-a}$. Compress with the mode of $B_a$ to obtain modes of $B$. These are integral on $B_b$. Taking the intermediate matrix to be an individual matrix unit proves the inclusion for every product of entries. Conversely the vacuum identity acting on a nonzero grade of $B_b$ is obtained by the reverse direction of~\eqref{eq:weakint}, expressing the action of the product of opposite charges in that order. This proves the equality.

Thus each $J(a,b)$ is principal and nonzero. In a finite sum of products equal to $1$ at least one product is a unit, and its factors generate their respective ideals. Moreover
\[
                J(a,b+c)J(b,c)=J(a+b,c)J(a,b).
\]
Indeed on the left insert any neutral mode between the two factors and compress it with the first as above. Reassociate by~\eqref{eq:weakint}, giving inclusion in the right side. For the reverse inclusion apply a neutral mode to the intermediate \emph{state} $u_m v$ with $u\in B_a$, $v\in B_b$. Compression makes this a sum of products from $B_a,B_b$, and the reverse part of~\eqref{eq:weakint} then gives inclusion in the left side. In both directions matrix units separate the individual products of entries. This is why control of all matrices, including those between different grades, matters.

Put $w(a,b)=\nu(J(a,b))$ and $t(a)=-|I|^{-1}\sum_b w(a,b)$. We have $w(0,b)=0$, and summing the cocycle identity gives $w(a,b)=t(a+b)-t(a)-t(b)$. Rescale $B_a$ by a scalar of value $t(a)$. All the product ideals now equal $\mathcal O$, including the opposite products, so the pairings remain perfect. For any further change of values $s(a)$ preserving the products integrally we must have $s(a)+s(b)\ge s(a+b)$ and $s(0)=0$. Thus $s(a)\ge0$ by finite order, and perfectness forces equality. This proves the lemma.
\end{proof}

\subsection{Twisted matrix units.}
Let $r$ be an isometry of $\La$ of square-free order $N>1$, prime to $\ell$, with every nonidentity power fixed-point-free. Use a signed lift $g$ of order $N$ on $V_\La$. Let $U=V_\La^g$ and $B=(V_{\La,\mathcal O})^g$. This is self-dual by averaging and stable under the divided $L(1)$-powers by adjunction from creation on the lattice form. A normalized pairing here and below is the one equal to $1$ on the vacuum.

\begin{prop}\label{prop:units}
For each $i$ let $T_i$ be the irreducible $g^i$-twisted module of $V_\La$. In each eigenspace of the centralizing action of $g$ on $T_i$ there is a graded lattice stable under the modes of $B$ and the divided $L(1)$-powers. Between any two grades in that eigenspace the modes of $B$ span all matrices over $\mathcal O$ in lattice bases.
\end{prop}
\begin{proof}
We give the construction, including for $\ell=2$. First work on an entire twisted module. The untwisted case before charge projection was just proved by the vacuum argument. Otherwise put $s=r^i$ of order $d$. Choose the notation of \cite[(4.25)--(4.30)]{BK} for projections $\pi_j$ to eigenvalues $\zeta^{-j}$, $\zeta=e^{2\pi\mathrm{i}/d}$. On the twisted oscillator module with ground space $S$, putting $z=u^d$, the exponential field for $a\in\La$ is
\[
 u^{-d(a,a)/2}U_a
 \exp\left(\sum_{m>0}\frac{d\,a(-m/d)}{m}u^m\right)
 \exp\left(-\sum_{m>0}\frac{d\,a(m/d)}{m}u^{-m}\right).
\]
The creation and annihilation labels are projected by $\pi_{-m}$ and $\pi_m$ respectively.

There is a lattice $S_0$ on which the $U_a$ are invertible and span the full matrix algebra. In fact by \cite[(4.30), (4.37)--(4.38), \S4.3]{BK}, $U_aU_b$ is a unit times $U_{a+b}$, since all factors besides signs are powers of $d$ and $1-\zeta^j$ for $j\not\equiv0$. Also $U_{sa}=\pm U_a$. Thus the projective operators are indexed by $\La/(1-s)\La$, with the kernel acting by units. For composite $d$ the determinant is one by $\Phi_d(1)=1$ for square-free composite $d$ and the primitive spectrum. For prime $d$ the commutator is a perfect alternating bicharacter. Indeed substituting in the product formula gives, up to inversion,
\[
     \exp(2\pi\mathrm{i}((1-s)^{-1}a,b)),
\]
using $(1-s)\sum_{j=1}^{d-1} j s^j=-d$ on the fixed-point-free space. Perfection follows by unimodularity and alternation by evenness. The finite group is killed by $d$. Choose complementary Lagrangians. On one, normalize lifts of basis vectors to have order $d$ by unit scalars. A common eigenline and its translates by the other Lagrangian span by irreducibility of the ground representation. The characters are distinct by perfection, so the translates form a basis. Their span over $\mathcal O$ works by Fourier projection, since $d$ is a unit. This includes negation at odd $\ell$.

Here is a direct construction of the oscillator lattice. Start with the ordinary symmetric-function oscillator lattice, and on its rational oscillator coordinates project frequency $m$ by $\pi_{-m}$. This algebra endomorphism is integral. Indeed it sends $H_a(T)$ to
\[
                    \prod_{j=0}^{d-1} H_{s^ja}(\zeta^{-j}T)^{1/d},
\]
by taking logarithms. All binomials are integral at $\ell$. Identify the image coordinates with the twisted ones of frequency $m/d$. The coefficients of the creation exponentials above generate precisely this image as an algebra, since the extra multiplier $d$ on the logarithms is inverted by taking the $1/d$ power. The same statements hold with the opposite projections and either sign on the labels.

For clarity the contractions of the annihilation coefficients with the creation coefficients give a perfect graded pairing. Before projection use the ordinary oscillator pairing, with $h(m)$ paired against $k(-m)$ by $m(h,k)$ and the sum over matchings on products. This is perfect on the integral form by the symmetric-function Cauchy identity in dual lattice bases. The two projections are adjoint, so their images pair perfectly. Replacing $m$ by $m/d$ is again perfect by the same $1/d$ power substitution on one side. Thus each creation or annihilation coefficient preserves the model lattice. For annihilation use the adjoint of multiplication in the opposite oscillator algebra.

Tensor this lattice with $S_0$. All twisted modes of the lattice form preserve it. Indeed the exponential fields do, and their states generate the lattice form by dividing off the scalar cross factors in ordered products. Use~\eqref{eq:weakint} in the reverse direction after character projection, which costs only powers of $d$. To see that strings of modes span all matrices, first take ground input. The cross factors for products of fields, apart from monomials, are products of integral powers of $1-\zeta^j v/u$ by \cite[(4.33)--(4.35)]{BK}. Divide these out in the ordered expansion. What remains on the ground is a product of creation exponentials times an invertible ground matrix. Arbitrary initial ground matrices are available from the degree-preserving first action on the ground. Thus these strings span all matrices out of the ground. Taking ground output instead gives the annihilation coefficients by the same ordered expansion and supplies all matrices into the ground by the perfect pairing. All extractions use homogeneous degrees and finite sums per coefficient. Compose and use~\eqref{eq:weakint} to get every matrix between two specified grades by single modes.

The lattice is also stable under $L(1)^j/j!$. On the ground the positive powers are zero. Commute $\exp(tL(1))$ through the generating exponential fields, using the primary transformation
\[
             Y(e^a,z)\ \longmapsto\
          (1-tz)^{-(a,a)}Y(e^a,z/(1-tz)).
\]
This follows from the Virasoro commutator by formal differentiation and uses only $\ell$-integral binomials.

Finally take $g$ on the twisted module with the normalization of order $N$ of \cite[Theorem 5.13]{EMS}. It preserves the model lattice, since it carries it into another stable lattice, necessarily homothetic by the all-matrices assertion. Its finite order gives value zero for that scalar. Project onto any of its eigenspaces. Between two grades of this eigenspace take the desired matrix extended by zero, express it by modes on the full module, and average over $g$. The resulting modes are modes of $B$. The projection commutes with $L(1)$. This proves the proposition.
\end{proof}

\subsection{Recognizing a lattice form, also at two.}
\begin{lem}\label{lem:valued}
A graded self-dual $\mathcal O$-form of $V_\La$ stable under a signed lift of a fixed-point-free isometry equals the standard form.
\end{lem}
\begin{proof}
Call the form $D$. Every $u\in D[1]$ has $(u,a)\in\mathcal O$ for all $a\in\La$: these are eigenvalues of its zero mode on finite grades. Hence $D[1]\subset\La_{\mathcal O}$ by unimodularity, and equality follows by self-duality. These zero modes project integrally in weight two onto residue classes of momenta. Indeed different residues are separated by an eigenvalue difference which is a unit. For a union of eigenlines of one residue, eliminate each other eigenline by a zero mode minus the corresponding eigenvalue. The product is invertible with unit eigenvalues on the desired part. Its inverse there is a polynomial over $\mathcal O$ by its characteristic polynomial, giving the projection.

The nonzero momenta in weight two are short. They are nonzero in the residue lattice, and two with the same residue are equal or opposite by the minimum. Thus each opposite pair block is a direct summand with perfect pairing. Write $a_s$ for the value of the coordinate ideal on $e^s$ of this summand. Put $h_s=-a_s-a_{-s}\ge0$, the determinant valuation of the inclusion of the summand in the sum of its two projections. At two a projection to a single coordinate need not be integral, which is why the following test is useful.

For any shorts $s,t,s+t$ the product of index one on the two blocks is coordinatewise multiplication up to signs into the third. Indeed $(s,t)=-2$, so the crossed terms disappear. It follows that
\[
           a_{s+t}\le a_s+a_t,\qquad h_{s+t}\ge h_s+h_t.
\]
Apply the same inequalities around the triangle, using opposite vectors. All three $h$ vanish. Every short belongs to such a triangle, since $s,rs,s+rs$ work for a fixed-point-free order-three rotation $r$. Thus each block splits even at two.

The shorts generate $\La$ by Section~\ref{sec:comparison}. Ordered products of the corresponding exponentials give any momentum with scale the sum of the values on the chosen shorts, using the leading mode at each step. In any relation the sum of those values is nonnegative by the vacuum line. Negating the relation reverses the sum, so the values define an additive function on $\La$. Stability under the lift makes it zero since the isometry is fixed-point-free. All exponentials thus belong to $D$. They generate the standard integral form by the ordered-product argument, and perfectness gives equality.
\end{proof}

\subsection{The two axes and the mixed extension.}
Take
\[
             N=pq\in\{6,10,14,26,15,21,35,39\},
\]
with $p>q$ primes. We always take $\ell\nmid N$. Use a rotation with characteristic polynomial $\Phi_N^{24/\varphi(N)}$. For existence see \cite[Lemma 3.1]{C} or check the natural character of $\mathrm{Co}_0$ on divisor powers as in Section~\ref{sec:boundary}. The positions of the covering table for these eight orders are respectively $8,24,44,92,96,120,155,\{159,161\}$. In the same table, the order-$p$ elements of trace $-24/(p-1)$ occupy a single class for each $p=2,3,5,7,13$, at positions $2,7,23,43,91$ respectively. Thus the prime-order fixed-point-free rotations used in different pairs are conjugate. Choose a signed lift $g$ of this order. For odd $N$ use odd-order splitting, and for even $N$ multiply the odd-order lift by the standard negation, which commutes with signed lifts.

For a power of order $d>1$ its twisted ground weight is
\[
          \frac1{4d^2}\frac{24}{\varphi(d)}
           \sum_{\substack{1\le i<d\\(i,d)=1}}i(d-i)
         =1-\frac{\mu(d)}{d}.
\]
This is the oscillator formula \cite[(2.2)]{ALY} and inclusion-exclusion. In particular $g$ has type zero, all nontrivial sectors have positive lowest weight, and we may use the ordinary complex cyclic orbifold theorem \cite[Theorems 5.13 and 5.16]{EMS}. In the fusion coordinates $W_{i,j}$ of that theorem, $i$ denotes the twist, $j$ the $g$-character, and the weight modulo one is $ij/N$. Put $U=W_{0,0}$. The axes
\[
                 V=\bigoplus_j W_{0,j},\qquad
           \widetilde V=\bigoplus_i W_{i,0}
\]
are both isomorphic to $V_\La$. For the second axis, the integral part at a primitive twist has $24/\varphi(N)$ weight-one states: the ground has dimension one, the increment is $1/N$, and only the first oscillator can occur. The other twists contribute none, by the displayed formula. Thus $\dim\widetilde V[1]=24$ and the identification follows from \cite[Theorem 3]{DM}. Its dual automorphism, multiplying $W_{i,0}$ by $e^{2\pi\mathrm{i} i/N}$, has again primitive spectrum on weight one. Choose the identification so it is a signed lift, with the same convention for negation as before. Indeed it acts on weight one by a lattice isometry by the momentum decomposition. An automorphism trivial on weight one is a torus character, by the exponential lines and products. Any torus factor can be conjugated away since $1-r$ is invertible over $\Q$ for the corresponding isometry.

Start with the standard lattice on $V$ and take its fixed part $B$. By Proposition~\ref{prop:units} and Lemma~\ref{lem:scales}, $B$ extends to a graded self-dual lattice on $\widetilde V$, split by these charges. By Lemma~\ref{lem:valued} this is exactly the standard lattice in the chosen identification. We have proved agreement of the two induced lattices on $U$, allowing the actual transition automorphism on $U$.

Finally take the holomorphic extension
\[
                     Z=\bigoplus_{q\mid i,\ p\mid j} W_{i,j}.
\]
It is the orbifold by $g^q$ of order $p$, since in each twist $g^i$ with $q\mid i$, $i\ne0$, it takes exactly the integral weights, and in twist zero the fixed space of $g^q$. Thus $Z\simeq M$ by \cite[Theorem 4.4]{ALY}. In using these common subextensions one may take isomorphisms fixing $U$ whenever the \emph{labels} of the two subextensions agree. Indeed their products have the same one-dimensional intertwining spaces by fusion. Their nonzero ratios give a scalar two-cocycle by associativity. All the subgroups involved here are cyclic, so rescaling the components removes it, by choosing an appropriate root for the generator. Nonvanishing follows also by using an opposite pair in the vacuum identity as in Lemma~\ref{lem:scales}.

The characters on $i$ and on $j$ give commuting Monster automorphisms $b,c$ of orders $p,q$. Thus
\[
         Z^b=V^{g^q},\qquad
         Z^c=\widetilde V^{(\tilde g)^p},\qquad
         Z^{b,c}=U
\]
with $\tilde g$ the dual. The classes are $\cl{pB},\cl{qB}$ by the fixed dimensions. For a prime $a$ here, the dimension of weight two of the lattice fixed algebra is
\[
  196560/a+
   \begin{cases}
     300,& a=2,\\
     (a-1)(24/(a-1))^2/2,&a>2 .
   \end{cases}
\]
Use opposite oscillator pairs and free momentum orbits, then compare with the power maps and character $1+196883$ in \cite{CT}.

\begin{prop}\label{prop:tame}
For the indicated orders the standard fixed-algebra comparisons over $\mathcal O$ at the two primes $p,q$ are equivalent for any graded self-dual Monster-stable form. Also there exists a self-dual form on $Z$ with these two comparisons, stable under both normalizers.
\end{prop}
\begin{proof}
If either comparison holds, the common fixed part is $B$ by averaging. Both standard fixed lattices are charge-split self-dual extensions of $B$ for the corresponding subgroups of the axes. Uniqueness in Lemma~\ref{lem:scales} now gives the other comparison. To see existence apply the same lemma to $Z$ directly. Restrictions to both axes are the required ones by uniqueness. All actions of the two normalizers on their respective fixed lattices preserve them. Indeed they lift to the lattice VOAs by the weight-one distinction and the simple-current lifting theorem, as in Section~\ref{sec:comparison}. They are signed normalizing lifts times characters of prime-power order as explained in Section~\ref{sec:unique}. For a prime-order negation use the standard lift and binary characters. In particular these automorphisms act integrally. A translate of the form on $Z$ by the normalizer of $b$ now agrees on $Z^b$ and splits by $b$-charges. By the vacuum matrix argument at the start of this section on the form on $Z$, its $b$-components meet the hypotheses of Lemma~\ref{lem:scales} over $Z^b$. Thus the translate is equal to the original. Apply the same reasoning to $c$.
\end{proof}

\subsection{Existence and descent without identifying inequivalent modules.}\label{sec:descend}
We include the global argument. It gives another construction of the form in \cite[Theorem 3.22]{C}. The construction in \cite[Appendix A]{BC} instead starts from \cite[Theorem 3.2]{BR} and uses two subgroups of order three. Here we use only complex orbifold theory for the input extensions. The plane calculations of Section~\ref{sec:comparison} used below, including purity, are the complex group and trace calculations, independent of the assumption of an integral form. A pure $BBB$ plane exists already by the fusion of position 4 of the $\cl{2B}$ centralizer in \cite{CT}, or by the extraspecial kernel there.

\lead{A rational model.}
For $\sigma$ of class $\cl{2B}$ identify $M^\sigma$ with $V_\La^+$ by the usual negation construction \cite{FLM}. All automorphisms of this algebra preserve the two axes of its complex fusion plane, distinguished by weight one, and lift to both extensions by \cite[Theorem 2.1]{CLS}. On the lattice side they come from signed isometries. Indeed the residual torus character must be trivial on $2\La$, and all signed lifts commute with standard negation, as seen from a bimultiplicative cocycle with diagonal $(-1)^{(s,s)/2}$. In particular all the automorphisms are defined over $\Q$. The group $2^{24}.\mathrm{Co}_1$ has trivial centre. A central element would lie in the sign group by simplicity of the quotient and be fixed by a fixed-point-free order-three rotation there, which has no nonzero fixed vectors, even modulo two.

For $\gamma\in\Aut(\C/\Q)$ the ordinary coefficient action on $V_\La^+$ extends to a $\gamma$-semilinear automorphism of $M$. Indeed transport the second summand by $\gamma$ using a homogeneous basis. The transported simple module is isomorphic to the original, since among the four modules only this one has lowest weight two \cite[Theorem 5.13]{EMS}. All weights are rational. On the product of two such summands rescale the module identification by a square root of a scalar to match the two nonzero intertwining operators, by fusion multiplicity one. This proves the extension assertion using only mode identities. It also follows from the simple-current extension argument above.

The induced abstract automorphism of $\M=\Aut M$ is inner by \cite[Theorem 1.1, Table 1]{Lyons}. Thus for every $\gamma$ there is a unique semilinear lift centralizing $\M$, by centrelessness. These lifts compose. On \emph{each} $\cl{2B}$ fixed algebra the action must be the ordinary lattice coefficient action: their ratio centralizes the full automorphism group there by the lifting just proved, so is trivial. The three fixed algebras for the involutions of a $BBB$ plane span $M$, by simultaneous sign decomposition. In each weight choose a complex basis from the union of their rational forms. Every member is fixed by every lift. Since the fixed field in $\C$ is $\Q$, this gives a rational form with the full Monster action. In particular no continuity assumption on descent of an infinite-dimensional group is necessary.

\lead{Local existence.}
For $\ell\ne2$ use $N=10$ if $\ell\ne5$, and $N=6$ if $\ell=5$. For $\ell=2$ use $N=15$. The lattice of Proposition~\ref{prop:tame} is Monster-stable. Indeed the $\cl{2B}$ centralizer and $\cl{3B}$ normalizer are maximal \cite{Atlas,BW}. In each indicated pair the second normalizer, at $\cl{5B}$ for $10,15$ and at $\cl{3B}$ for $6$, cannot lie in the first, by the powers of five or three in their orders \cite{CT}. It follows that we have the standard fixed comparison for \emph{every} conjugate of the first element. The choice of complex identification does not matter since the full fixed-algebra automorphism group preserves the standard lattice over $\mathcal O$.

\lead{Descent in the rational model.}
Over $\Z[1/2]$ take the sum of the three standard fixed lattices on a $BBB$ plane. At each odd $\ell$ after extension to $\mathcal O$ this is the local form just constructed, since summing the three projectors and subtracting twice the whole-plane projector gives the identity. Thus the sum is self-dual, closed under modes and Monster-stable. Indeed in the rational basis these inclusions and perfectness are checked on matrices at each odd place.

At two take the sum for the four lines of the pure $\cl{3B}$ plane, over $R=\Z_{(2)}[\omega]$. The requisite fixed lattices are defined over this ring inside the rational model extended to $\Q(\omega)$. Here are details. Under a complex comparison $f:V_\La^\rho\to M^b$ the ratio $f^{-1}\gamma(f)$ conjugates the coefficient transform of each automorphism back to that automorphism, since all automorphisms on the right lift to $\M$. If $\gamma$ fixes $\omega$, the ratio is the identity. Otherwise the ratio is signed negation $z$. In fact the group on the lattice side consists of the torus $A_3$ and the signed normalizer modulo $\langle\rho\rangle$. The signed normalizer is rational, $z$ commutes with it and inverts the torus. The centre is trivial by the faithful action in Lemma~\ref{lem:faith} below and inversion on the torus. The proof of that lemma concerns the Leech lattice alone. This proves the assertion on the field and stability under the nontrivial coefficient conjugation.

By the four-projector identity, after extension to $\mathcal O$ the sum is again the local form already constructed. The sum descends over $\Z_{(2)}$: for $a=u+\omega v$, write $v=(a-\bar a)/(\omega-\omega^2)$ and use that the denominator is a unit. This gives the required lattice at two. Intersect with the lattice away from two in the common rational model. The intersection recovers both localizations by clearing denominators, is finite free in each grade, and inherits self-duality, the conformal vector, Monster symmetry and all the vertex products. This proves existence.

\section{The second integral comparison and the field of definition}\label{sec:unique}
We now need local information at odd primes. We first show that the integral form cannot be varied to change an answer. We include the argument since the uniqueness in \cite[Theorem 3.22]{C} is formulated with specified base changes.

\begin{thm}\label{thm:un}
There is exactly one graded self-dual $\M$-stable integral form inside the complex Moonshine module. For $\sigma$ of class $\cl{2B}$, under the standard complex orbifold identification,
\[
                  (M_{\Z[1/2]})^\sigma=V_{\La,\Z[1/2]}^+ .
\]
Here $+$ uses the lift of $-1$ sending $e^s$ to $e^{-s}$ with a bimultiplicative sign cocycle of diagonal $(-1)^{(s,s)/2}$.
\end{thm}

\begin{proof}
Existence was proved in Section~\ref{sec:descend}. We recall a rationality observation. If two rational models of a complex VOA are both invariant under its entire automorphism group and the latter has trivial centre, they coincide. Indeed the two semilinear actions for any $\gamma\in\Aut(\C/\Q)$ have linear ratio centralizing the group. Take invariants, in each finite grade separately.

Apply this first to the Moonshine module, then to $V_\La^+=M^\sigma$ \cite{FLM}. For the second application both extensions of the fixed algebra, to $V_\La$ and to $M$, are preserved by every automorphism in the sense of preserving the extending simple currents. Indeed the fusion plane has two isotropic axes and the weight-one spaces distinguish them \cite[Theorems 5.13, 5.16]{EMS}. The lifting theorem \cite[Theorem 2.1]{CLS} gives all automorphisms on either side. On the lattice side these come from signed isometries, since a torus element commuting with negation has order dividing two and the signed lifts commute with this choice of negation. The group $2^{24}.\mathrm{Co}_1$ has trivial centre. The simple quotient acts faithfully and without fixed vectors on the sign group. For example a nonzero fixed vector would give a nonzero invariant linear functional on $\La/2\La$ by unimodularity, impossible by the fixed-point-free rotation of order three. This proves the needed rationality, including for the chosen complex identification.

Work over $R=\Z_{(\ell)}$, $\ell$ odd. The standard and actual fixed forms are perfect. The signs of the torus separate short pairs in weight two, since distinct short vectors congruent modulo $2\La$ must be opposite by the minimum. A short vector is nonzero modulo $2\La$. Hence
\[
                         X_s=e^s+e^{-s},\qquad s^2=4,
\]
spans an isolated character line. Its squared norm is 2. By rationality, character projection and perfectness, the actual lattice on it is $R X_s$.

Here is a generation argument valid even at three. The product $(X_s)_1 X_s$ is $s(-1)^2\vac$. These squares span all quadratics over $R$. Indeed in the binary Leech coordinates \cite{CS} the shorts include $(\pm4,\pm4,0^{22})/\sqrt8$ on every pair. Use the orthogonal basis of vectors of length $\sqrt8$ on the axes, available over $R$. Taking sums and differences of squares gives each off-diagonal and each diagonal pair sum, and a third index separates every diagonal.

In the reduction, a self-adjoint endomorphism $F$ of the oscillator space gives the operator
\[
        D_0(F)=\tfrac12(t,Ft)+\sum_{n>0}h(-n)^t F h(n)
\]
on momentum $t$ by mode one of the corresponding quadratic, in orthonormal notation with the metric understood. For $m>0$ let $D_m$ omit the scalar and include $n^m$ in the sum, also allowing skew-adjoint arguments. The bracket of $D_i(F)$ and $D_j(G)$ is $D_{i+j+1}([F,G])$. In particular for each traceless self-adjoint $F$, $D_{\ell-1}(F)$ is available. Indeed commutators of symmetric matrices span the skew matrices and commutators of skew with symmetric matrices span the traceless symmetric matrices, as seen on matrix units. This works also if $\ell$ divides 24.

On weight $n$, raise $D_0(F)-D_{\ell-1}(F)$ to a power $\ell^a>n$. Only the scalar survives. The remaining frequencies before powering were multiples of $\ell$ and their oscillators commute, so each powered term with positive modes vanishes by truncation. The scalars separate reduced momenta up to sign. Indeed two matrices $tt^t,uu^t$ differing by a scalar matrix must agree by rank, whence $u=\pm t$. We can interpolate the corresponding projections.

We detail the path argument. From a momentum $m$ nonzero modulo $\ell$, one can isolate the sum at $\pm(m+s)$ in applying the field of $X_s$, since $m+s$ and $m-s$ are distinct even up to sign modulo $\ell$. Every short is nonzero modulo $\ell$. Reach any target as a sum of shorts, avoiding zero modulo $\ell$ after the first step up to the last. If an intermediate sum vanishes, replace the two steps $s,t$ through it by $c,s,t,-c$ where $c$ is short with residue outside $\{0,\bar s,-\bar t\}$. The new intermediate residues are nonzero. This decreases the number of intermediate zeros. The zero target itself can be reached by a two-step return. To obtain an arbitrary oscillator alphabet, insert loops $c,-c$ at a nonzero intermediate point, changing the sign of $c$ to keep the loop nonzero. For a single-step nonzero target one may append loops there. Either sign suffices since $H_{-c}=H_c^{-1}$. Now divide out the scalar factors in the ordered products exactly as in Lemma~\ref{lem:comp}. This generates all the invariant orbit sums, including at zero momentum where the sum operator is twice the projector. Thus the actual lattice contains the standard lattice by Nakayama, proving the comparison by perfectness.

Consequently at every odd prime the fixed lattices of all $\cl{2B}$ involutions agree for any two choices of $M_\Z$. Sum over the three lines of a $BBB$ plane from Theorem~\ref{thm:v4}. The sum of the three projectors minus twice the whole-plane projector is the identity. At two use Lemma~\ref{lem:comp} and the four lines of the pure three-plane, with coefficient three for the correction. Equality descends from the faithfully flat extension used there. This proves uniqueness inside the common rational form.
\end{proof}

\subsection{The precise cyclotomic twist.}
Let $p\in\{3,5,7,13\}$, let $r$ be fixed-point-free of order $p$ on $\La$, and let $\rho$ be an integral signed lift. Write
\[
   U=V_\La^\rho,\quad A=\La/(1-r)\La,\quad A^*=\Hom(A,\mu_p),
            \qquad N=N_{\mathrm{Co}_0}(\langle r\rangle)/\langle r\rangle .
\]
The comparison $f:U\to M^b$ uses $b$ in $\cl{pB}$ \cite{ALY,C}. We use the standard coefficient structure on the lattice side. For any element of the Leech normalizer there is a unique signed lift normalizing $\rho$, since $1-r$ is invertible on sign characters. As in the proof above both isotropic axes are invariant. The twisted ground weight is $(p+1)/p$, and each nontrivial untwisted sector has weight one present. Thus every automorphism lifts to both extensions. It follows that
\[
                    \Aut U=A^*\rtimes N,
\]
where the complement uses the indicated signed lifts. Indeed the kernel over the Leech isometries consists of the torus characters fixed by the rotation. In particular the full group on the right preserves the standard integral form after adjoining $\zeta_p$.

\begin{lem}\label{lem:faith}
The action of $N$ on $A$ is faithful. If $s$ conjugates $r$ to $r^a$ then its multiplier on $A$ is $a$ for the alternating form
\[
                         (u,(1-r)^{-1}v)\bmod\Z .
\]
\end{lem}
\begin{proof}
This form takes values in $\tfrac1p\Z/\Z$ since $1-r$ divides $p$ in $\Z[r]$. It is perfect by unimodularity and alternating since $(1-r)^{-1}+(1-r^{-1})^{-1}=1$. The multiplier follows by substituting $r^{a^{-1}}$ for $r$ in the inverse. In fact $(1-r^d)/(1-r)$ is a cyclotomic unit for $p\nmid d$, reducing to $d$ modulo $1-r$.

If $s$ acts trivially it therefore commutes with $r$. Write $\pi=1-r$ and regard $\La$ as a module over $\Z[\zeta_p]$ via $r$. We have $s=1+\pi B$ for an integral endomorphism $B$, hence $s^p\equiv1\bmod\pi^p$. The latter congruence subgroup is torsion-free. If $X-1$ has exact depth $d>1$ in the $\pi$-filtration, a power prime to $p$ has the same depth and a $p$-th power has depth $d+p-1$, by the binomial expansion. Thus $s^p=1$. Now the eigenvalues of $B$ over $\Q(\zeta_p)$ are among $(\zeta_p^i-1)/(1-\zeta_p)$, with pairwise unit differences. Interpolation splits $\La$ integrally into the sublattices $s=r^i$. They are mutually orthogonal, since a cross pairing is invariant under a nonidentity power of $r$ on just one of its arguments. The Leech lattice has no nontrivial orthogonal splitting, since a smaller even unimodular summand of rank at most twelve would have roots. Hence $s$ is one power of $r$.
\end{proof}

\begin{thm}\label{thm:field}
For the signed lift the comparison holds over $R=\Z[1/p,\zeta_p]$, including at $p=13$. An isomorphism of the two standard forms over a subfield $F\subset\C$ exists exactly when $\zeta_p\in F$. Over $\Z[1/p]$ there is a canonical rule giving the required twist. For each $\lambda\in\F_p^\times$ there exists exactly one element $s_\lambda\in N$ acting as $\lambda$ on $A$. It conjugates $r$ to $r^{\lambda^2}$ and is central in $N$. The Galois action on the lattice fixed algebra giving the Monster form is
\[
                v\ \longmapsto\ s_\lambda\gamma_\lambda(v),
       \qquad \gamma_\lambda(\zeta_p)=\zeta_p^\lambda
\]
with the signed lift understood.
\end{thm}
\begin{proof}
Take an arbitrary complex comparison $f$. It preserves normalized forms by uniqueness. For any field automorphism $\gamma$ of $\C$ fixing $\Q$, set $\beta=f^{-1}\gamma(f)$. Since $\Aut(M^b)$ lifts to $\M$, every one of its elements is rational. Thus $\beta\gamma(c)\beta^{-1}=c$ for every $c\in\Aut U$. In particular $\beta$ centralizes the signed complement and acts on $A^*$ by $\lambda^{-1}$ when $\gamma$ acts on roots by $\lambda$. Commuting with the signed lift of $-1$ forces the $A^*$ part of $\beta$ to vanish. The lemma now gives exactly $s_\lambda$, including existence since all $\lambda$ occur. In particular $f$ is defined over $\Q(\zeta_p)$ and no smaller field suffices. These elements form a copy of $\F_p^\times$ by faithfulness.

For integrality work at any prime of $R$ over $\ell\ne p$ and extend the valuation to $\C$. If $\ell$ is odd use Proposition~\ref{prop:tame} with $q=2$, starting from Theorem~\ref{thm:un}. If $\ell=2$ use Lemma~\ref{lem:comp} for $p=3$, and apply Proposition~\ref{prop:tame} with $q=3$ for $p=5,7,13$. All signed lifts of the given odd-prime rotation are conjugate by sign characters. Every complex comparison thus gives the equality over $\mathcal O$, since both fixed lattices are stable under the full corresponding groups of automorphisms. As $f$ is defined over the fraction field of $R$, testing each place proves equality over $R$. Finally the cyclotomic extension away from $p$ is Galois and finite étale. Transporting its ordinary coefficient action on the Monster side proves the last assertion.
\end{proof}

For emphasis, the negative assertion at the odd primes in \cite[Conjecture 3.27]{C} for standard coefficients is already in \cite[Appendix B]{BC}. Its real argument even forbids a conformal embedding. A nonzero sum over a short momentum orbit is primary of weight two and its third product with itself vanishes, since no two momenta are opposite. This is impossible in the Monster-stable real form, by definiteness on the absolutely irreducible primary part of weight two. For an order-$p$ lift over the ground field with arbitrary torus factors, necessity of $\zeta_p$ still follows by acting with $A^*$ on a nonzero fixed orbit line with primitive eigenvalue, since all automorphisms on the Monster side are defined over the field. Sufficiency in the theorem uses the signed lift. At two Theorem~\ref{thm:un} gives the requested comparison directly.

\section{The two axes with fractional modes}\label{sec:dualphase}

We give a more precise comparison with \cite[Lemma 3.2 and Proposition 3.3]{C}.
The argument up to Theorem~\ref{thm:field} only used bilinear forms on
ordinary vertex operator algebras. On the full abelian intertwining algebra
one needs to specify the phase of the adjoint. The phase matters even
before descent to a coefficient ring.

\subsection{A double adjoint test.}
Use $e(t)=\exp(2\pi\mathrm i t)$, $D^{(r)}=L(1)^r/r!$, and allow all the
mode indices of the algebra. Suppose a perfect complex \emph{bilinear}
form has the property in \cite[Definition 2.37, p.~18]{C}, literally,
for every homogeneous $u$ of weight $k$:
\[
          (u_n)^\dagger=e(k/2)\sum_{r\ge0}
                   (D^{(r)}u)_{2k-r-n-2}.
\]
Here $(Ax,y)=(x,A^\dagger y)$. Applying the rule twice gives
\begin{equation}\label{eq:dd}
  (u_n)^{\dagger\dagger}
   =e(k)\sum_{s\ge0}\sum_{r=0}^s
          (-1)^r\binom sr (D^{(s)}u)_{n-s}
   =e(k)u_n .
\end{equation}
No symmetry assumption on the pairing is necessary. Indeed $L(0)$
is self-adjoint, so on the direct sum of finite weight spaces one can
define $T$ by $(x,y)=(y,Tx)$. Double adjunction is conjugation by $T$.
It fixes every mode from either integral axis. It fixes the vacuum
vector in the sense that $T\vac=\vac$, by perfectness on the vacuum line.
Hence $T$ is the identity on the algebra generated by the axes.

For the rotations in Section~\ref{sec:tame} this is the entire algebra.
Indeed products between the corresponding two axial simple currents
are nonzero, and their coefficients span the target simple module by the
neutral commutator formula. Yet the primitive twisted ground has weight
$1-1/N$, so for a nonzero vector $u$ there, \eqref{eq:dd} applied to
$u_{-1}\vac$ gives a contradiction. Thus the literal all-charge rule
cannot hold in this application. This test does not affect invariance
under the neutral algebra, or the usual invariant forms on the individual
ordinary extensions.

\subsection{A compatible normalization.}
For $a=(i,j)$, $b=(h,l)$ in $D=(\Z/N)^2$ take
\[
          q(a)=ij/N\pmod1,\quad F=1,\qquad
          \Omega(a,b)=e(-il/N).
\]
Write $W_a=W_{i,j}$. Choose the nonzero products in
$W=\bigoplus_a W_a$ with this normalization. This is possible by
\cite[\S4, Theorems 4.1 and 5.13]{EMS}, since the diagonal of $\Omega$
is $e(-q)$. On each coordinate axis and on either mixed subgroup
in \cite[Proposition 3.3]{C}, $\Omega$ is identically one.

\begin{prop}\label{prop:dualphase}
There is a unique symmetric nondegenerate bilinear form normalized at the
vacuum and pairing opposite charges for which
\begin{equation}\label{eq:dualphase}
 (u_n v,w)=e(-k/2)\Omega(a,b)\sum_{r\ge0}
             (v,(D^{(r)}u)_{2k-r-n-2}w),
 \qquad u\in W_a[k],\quad v\in W_b .
\end{equation}
On each of the four ordinary extensions this is the usual invariant pairing.
In particular the extra scalar in the double adjoint is now
$e(-k)\Omega(a,b)\Omega(a,-a-b)=e(-k+q(a))=1$.
\end{prop}
\begin{proof}
Here is an ordinary VOA derivation that keeps track of the branch.
Take an even positive lattice $K$ with discriminant form $(D,-q)$.
For example choose $t\in E_8$ primitive of norm $2N$ and $(t,s)=1$,
$s\in E_8$. One may take two initial entries $1,1$, four integral
squares summing to $2N-2$ for the next four entries and two zeros.
This vector belongs to $D_8$, is primitive even in $E_8$ and admits
such an $s$ by unimodularity. Take $K=\ker((t,\cdot)\bmod N)$ in $E_8$.
Then $t/N-s,-s$ give the two isotropic generators in $K^*/K$ with
mutual pairing $-1/N$ modulo $\Z$, proving the assertion.

Let $\gamma,\delta\in K^*$ have classes $a,b$, and put
$h_\gamma=(\gamma,\gamma)/2$. Use a bimultiplicative lattice cocycle
$\varepsilon$ on $K^*$ with commutator
\[
     \frac{\varepsilon(\gamma,\delta)}{\varepsilon(\delta,\gamma)}
               =\Omega(a,b)^{-1}e\big((\gamma,\delta)/2\big).
\]
The right side is alternating since $h_\gamma=-q(a)$ modulo one, so
one can prescribe it above the diagonal of a basis. The ordinary
exponential fields on the rational lattice with this cocycle have
associator $1$ and exchange factor $\Omega^{-1}$ in the convention
$Y(x,z)y=\Omega^{-1}(a,b)e^{zL(-1)}Y(y,e^{\pi\mathrm i}z)x$.
Indeed the leading scalar on the ordered exponentials is
$\varepsilon(\gamma,\delta)z^{(\gamma,\delta)}$ and the oscillator
products give the same branch factor, by the exponential field formula
\cite[\S\S3.4, 5]{BKgen}. This also follows by cancelling the powers
in the two expansions of the exponential product. Thus the diagonal
extension
\[
                   X=\bigoplus_{a\in D} W_a\otimes V_{K+a}
\]
with the tensor products of the fields is an ordinary VOA. Here $K+a$
means a coset in $K^*$. The cocycles cancel and the diagonal subgroup is
isotropic, as in \cite[Theorem 4.2]{EMS} applied to the product of the
neutral algebras. In particular $X$ has a nondegenerate symmetric
normalized invariant form $\langle\, ,\,\rangle$.

Heisenberg zero modes pair opposite momenta, and positive oscillators
kill the pure exponential. Hence the pairing of the pure momentum
spaces $W_a\otimes e^\gamma$, $W_{-a}\otimes e^{-\gamma}$ is perfect
weight by weight. Write it as
\[
 \langle u\otimes e^\gamma,w\otimes e^{-\gamma}\rangle
   =d_\gamma B_\gamma(u,w),\qquad
 d_\gamma=\varepsilon(\gamma,-\gamma)e(-h_\gamma/2).
\]
Apply ordinary invariance to the three momentum vectors with momenta
$\gamma,\delta,-\gamma-\delta$ and first component vectors $u,v,w$.
Only the terms with no lattice oscillators pair. After removing
$z^{(\gamma,\delta)}$ on both sides the adjoint in the first factor
is the expression in \eqref{eq:dualphase}, since
\[
  (-1)^{k+h_\gamma}
   \frac{\varepsilon(\gamma,-\gamma-\delta)d_\delta}
        {\varepsilon(\gamma,\delta)d_{\gamma+\delta}}
     =e(k/2+h_\gamma)\Omega(a,b)=e(-k/2)\Omega(a,b).
\]
Here the pairing on the left is $B_{\gamma+\delta}$ and that on
the right is $B_\delta$. Taking $v=\vac,\delta=0,n=-1$ determines
$B_\gamma$ solely from the neutral pairing, independently of the lift
of $a$. Symmetry follows from $d_\gamma=d_{-\gamma}$. This proves
existence and uniqueness since the neutral form is the normalized one.
\end{proof}

\subsection{Gluing with the corrected phase.}

\begin{thm}\label{thm:glue}
For all eight orders in Section~\ref{sec:tame}, take
$R=\Z[1/N,e(1/(2N))]$. With the specified normalization the two standard
axial lattices extend uniquely to a charge-graded $R$-form. Each
homogeneous piece is finite projective and the pairing
\eqref{eq:dualphase} is perfect over $R$. The two mixed extensions
give isomorphic self-dual $R$-forms, both isomorphic to $M_\Z\otimes R$.
\end{thm}
\begin{proof}
First compare on the actual common subspace $U$. In the mixed extension
$Z$ of Section~\ref{sec:tame}, fix a complex identification with $M$.
Each of $Z^b,Z^c$ has its standard lattice from its axis, and this
lattice agrees with the fixed lattice from $M_\Z\otimes R$ by
Theorems~\ref{thm:un} and~\ref{thm:field}. At $2$ here the comparison
means the one for an involution after inverting $2$. In applying
these comparisons the signed lifts can be taken as in
Section~\ref{sec:tame}. Indeed $1-g$ on the underlying Leech lattice
has determinant $1$ by $\Phi_N(1)=1$, so even the change between signed
lifts uses only a sign character. Taking the remaining fixed points
gives equality of the two axial lattices on $U$, by averaging. This step
uses the mixed \emph{complex} VOA and the independently established
integral comparisons. It does not assume that a lattice on the full
intertwining algebra has already been constructed.

Let $P_a$ denote the axial lattices when $a$ is on either axis. For two
submodules let their product be the span over $R$ of all coefficients
of their fields on one another. We work with submodules closed under
divided $L(-1)$-powers. Products again have this property by translation.
On charge-homogeneous such submodules products commute by skew symmetry
(the phases are units), and they associate. For the latter assertion use
the two coefficient extractions of \eqref{eq:weakint} with the fractional
mode cosets of \cite[Lemma 2.36]{C}. Here $F=1$. In the forward
direction the triangular descent is finite by the lower bound on weights.
In the reverse direction multiply the iterate expansion by $(y+x)^{-l}$
in nonnegative powers of $x$, using the lower bound on $x$ in the
iterate. Each coefficient then involves only finitely many of the
left-hand coefficients. All binomials of elements of $(1/N)\Z$ lie in
$\Z[1/N]$ by testing at primes away from $N$.

On either axis $P_aP_{-a}=P_0$. Indeed a unit vacuum pairing is obtained
locally at every prime from the lowest weights, by graded self-duality
and the integral charge projections. The lowest states are killed by
$L(1)$, so this gives the vacuum line in the product. Multiplying by
$P_0$ and reassociating gives the assertion. Consequently
$P_aP_b=P_{a+b}$ on an axis, by multiplying the inclusion for
$P_{-a}P_{a+b}$ by $P_a$. Now set
\[
                   P_{(i,j)}=P_{(i,0)}P_{(0,j)}.
\]
These are the specified lattices on the axes and satisfy
$P_aP_b=P_{a+b}$ everywhere. They span their sectors over $\C$ by
the nonzero products and irreducibility used above. They are stable
under divided $L(1)$-powers: apply
\[
  e^{tL(1)}Y(u,z)e^{-tL(1)}
     = Y\big(e^{t(1-tz)L(1)}(1-tz)^{-2L(0)}u,\ z/(1-tz)\big)
\]
to the two factors, using the integral binomials and axial stability.
The identity follows by differentiating with respect to $t$ and using
the $L(1)$ commutator.

For a fixed grade in $W_a$, express the identity by modes of the vacuum
in $P_aP_{-a}$. Reverse coefficient extraction as above gives a finite
identity $\sum_i (x_i)_{r_i}(y_i)_{s_i}=1$ on this grade with
$x_i\in P_a$, $y_i\in P_{-a}$. The intermediate spaces are neutral.
Thus the grade of $P_a$ is a direct summand of a finite sum of grades
of $P_0$, by maps defined over $R$. The maps continue to split the
identity over $\C$, so complexification is injective as well as
surjective. This proves the assertion on pieces.

Taking $v=\vac$ in \eqref{eq:dualphase} shows that the resulting form
is $R$-valued. If $w\in W_a$ of one weight pairs integrally with
$P_{-a}$, every mode of $P_{-a}$ on $w$ pairs integrally with $P_0$ by
the same formula. Such outputs belong to $P_0$ by neutral self-duality.
The finite identity puts $w$ in $P_a$, proving perfectness. The same
identity forces uniqueness for any charge-graded extension agreeing on
the axes, since the neutral component is prescribed.

Finally on a mixed subgroup its two axial intersections generate it.
Their products span each $P_a$. On the copy of $M_\Z\otimes R$ these
same two intersections give the prescribed lattices by the comparisons,
and their products span the same components by the vacuum argument.
Use this for either choice of mixed subgroup, interchanging the two
primes. This proves the last assertion without any assumption that a
pointwise coordinate switch on $U$ extends.
\end{proof}

\section{The odd-primary calculation}\label{sec:odd}
For cyclic subgroups containing $\cl{9B}$ or $\cl{25A}$ we will need cohomology with an action in the defining characteristic. We give details of the integral input. They also address the proviso about the unpublished construction in the proof of \cite[Theorem 6.1]{B3}.
\subsection{Comparison through the ground space.}
The following observation treats twists of orders two and three with the same argument. Work over a local principal ring of characteristic zero inverting the twist order $h$ and containing its roots of unity. We use localizations of rings of integers. Suppose the fixed lattice algebra has been identified and consider an integral-weight sector of a twisted module. Use the convention $z=u^h$.

\begin{lem}\label{lem:returnground}
Suppose the fields of lattice exponentials are monomials in $u$ times ground matrices times creation and annihilation series. Assume the matrices are units spanning the ground endomorphisms. Suppose the scalar factors for commuting annihilation past creation are integral series in the inner over the outer variable with unit constant, and products of creation coefficients span a graded oscillator lattice while products of annihilation coefficients to ground span its graded dual. Then the actual lattice in the sector is the tensor of the ground and oscillator lattices in that sector up to one scale.
\end{lem}
\begin{proof}
From ground, coefficients of products span all matrices to every homogeneous piece. Divide out the scalar cross factors in radial order as in Lemma~\ref{lem:comp}. Only pure creations remain. To prescribe the ground component append at the input a field taken in relative degree zero, using invertibility of the other ground matrices. In reverse take output at ground by total degree. Only pure annihilations remain after division and one can prescribe the ground component at the output end. Thus all matrix units between integral weights are integral combinations of strings through ground.

Each such string acts on the actual lattice. Project the input states onto twist characters by averaging. Integral total change requires trivial total character. For consecutive modes on $w$ use twisted weak associativity
\[
 (x+y)^l Y^{\rm tw}(a,x+y)Y^{\rm tw}(b,y)w
       =(y+x)^lY^{\rm tw}(Y(a,x)b,y)w .
\]
where $l$ in the mode coset of $a$ is large enough that $z^lY^{\rm tw}(a,z)w$ has no negative powers. This follows by taking that residue in twisted Jacobi, killing the reverse product. Expand each binomial in its second argument. At $x^{l-i-1}y^{-j-1}$ the left gives $a_i b_jw$ plus terms $a_{i-d}b_{j+d}w$ with $d>0$, the right uses modes of $a_k b$ with coefficients integral since the binomial exponents lie in $h^{-1}\Z$. Descend from large $j$ and iterate. This reduces the string to modes of integral fixed states without requiring any lattice in the intervening grades. Stability under the matrix units identifies all coordinate modules. Each has rank one by the total rank in one weight, hence a common generator.
\end{proof}

Keep $\sigma$ of class $\cl{2B}$. Use the FLM model of the negative piece of $M$ in the negation-twisted module of $V_\La$ \cite[Ch.~9 and the Moonshine construction]{FLM}. Write $S$ for the ground space, the $4096$-dimensional representation of the extraspecial group $Q=2^{1+24}_+$. Choose a signed permutation basis of $S$ using the standard two complementary maximal singular subspaces of $Q/Z(Q)$. Let $R=\Z[1/2]$. On the half-integer Fock space put
\[
 H_s^{o}(u)=\exp\left(\sum_{m>0,\ m\text{ odd}}
                 2s(-m/2)u^m/m\right),\qquad s\in\La .
\]
Let $\mathcal H^o$ be the algebra generated over $R$ by these coefficients, graded by $u$-degree. It is a polynomial algebra on odd coefficients for a basis of $\La$. Indeed $H_s^o(u)H_s^o(-u)=1$ determines the even coefficients successively and independence holds over $\Q$. The grading in the twisted module is half the $u$-degree plus $3/2$.

\begin{lem}\label{lem:twisted}
For any odd prime $\ell$, the $\sigma$-negative lattice, in this model over $\Z_{(\ell)}$, is up to a common scalar
\[
                         S_R\otimes\mathcal H^o_{\rm odd}
\]
localized at $\ell$. An element of $C_\M(\sigma)$ acts by a matrix on $S$ and the natural oscillator action of a lift of its Conway image. Both factors are integral at $\ell$.
\end{lem}
\begin{proof}
The exponential field is
\[
    Y^{\rm tw}(e^s,u^2)=2^{-(s,s)}u^{-(s,s)}
      H_s^o(u)\exp\left(-\sum_{m>0,\ m\text{ odd}}
                2s(m/2)u^{-m}/m\right)\widehat e_s .
\]
The signed permutations $\widehat e_s$ span all ground matrices by Fourier inversion on a maximal singular subgroup and translations. Cross factors are $((u-v)/(u+v))^{(s,t)}$. The oscillator contraction is perfect. Indeed the ordinary integral oscillator pairing is perfect by unimodularity and \cite[Lemma 2.43]{C}. Its odd-frequency factor is orthogonal to the others in the tensor decomposition obtained by the binomial series $(H_s(u)/H_s(-u))^{1/2}$ and its complementary factor. It is therefore perfect, testing against the other factor's unit. For the half modes the logarithm of the generating pairing is $2\sum_{m>0\ \mathrm{odd}}(s,t)(uv)^m/m$, twice the odd-frequency one. This is invertible rescaling on labels since $2$ is a unit. Thus Lemma~\ref{lem:returnground} applies by Theorem~\ref{thm:un}.

A signed isometry acts on the twisted fields by its oscillator action and a ground intertwiner for $Q$. By irreducibility over $V_\La^+$ absorb the scalar in the ground matrix. This matrix is integral and invertible by restriction to $S\otimes\La$ in weight two. It is orthogonal since the invariant form there is the orthonormal pairing on $S$ times a scalar multiple of the Leech form. Indeed use $Q$-invariance on $S$ and self-adjointness of all symmetric operators on $\La$ by the quadratic zero modes of Theorem~\ref{thm:un}. The half modes give $F/2$ there up to a scalar for the quadratic with matrix $F/2$.
\end{proof}

\subsection{An equivariant exterior algebra.}
In this section $p$ is one of the four odd primes of Section~\ref{sec:unique}. Write $d=24/(p-1)$. For $b$ of order $p$, put $H^i=\widehat H^i(\langle b\rangle,-)$ with $i$ taken modulo two. We use the total Tate functor from $\Z_p[\langle b\rangle]$-lattices to super vector spaces over $\F_p$. The cup product map for tensor products is an isomorphism \cite{BR,B3}. Briefly, every such lattice is a sum of the trivial line, the cyclotomic lattice $I=\Z_p[\zeta_p]$ and the regular lattice. Indeed the rational idempotents give two projected lattices over discrete valuation rings. The original lattice pairs quotients of these killed by $p$ and $1-\zeta_p$, respectively, by the norm and $1-b$. A basis adapted to the pairing gives the assertion since the regular lattice is precisely the fiber product over $\F_p$. The regular part vanishes in cohomology, and tensoring by $I$ implements the parity change, by the exact sequence from the norm inclusion into the regular lattice. Its connecting map is compatible with cup products and periodicity, proving the assertion.

Lift the fixed-point-free $r$ of order $p$ from the Leech isometries through $C_\M(\sigma)$ to an element $b$ of order $p$. This uses the odd-order splitting over a two-group. On $\La$ the trace is $-d$. On $S$ the trace is 1. Indeed $\operatorname{End}(S)$ has a basis of group operators indexed by $\La/2\La$, permuted up to signs with just the identity fixed, so the absolute value is one. The trace on $S$ is rational by the action on the bottom of Lemma~\ref{lem:twisted} and $4096\equiv1\bmod p$. In weight two the untwisted part therefore has trace $(d^2-d)/2$ from the oscillators, and the twisted part trace $-d$. The pairs of traces at $b,b\sigma$ are
\[
                     (54,78),\quad (9,21),\quad (2,10),\quad(-1,3).
\]
These give respectively $\cl{3B},\cl{5B},\cl{7B},\cl{13B}$ and $\cl{6B},\cl{10D},\cl{14C},\cl{26B}$ \cite{CT}.

We will also use the description in the order-$p$ orbifold. Its signed negation lifts to an involution commuting with $b$, since it fixes the lattice axis pointwise on labels and hence also the other axis by the fusion pairing. On $(M^b)_2$ it has trace $d^2(p-1)/2$. Indeed each pair of opposite eigenspaces supplies $d^2$ oscillator vectors and no nonzero momentum orbit contributes. By averaging and the same character table this is precisely the pair $(b,\sigma)$ up to conjugacy. Thus in
\[
          E=O_p(C_\M(b)),\qquad E/\langle b\rangle\simeq A^*
\]
the involution $\sigma$ inverts the quotient. Here we use the extraspecial structure
$p^{1+d}.K$ of the centralizer, with $K$ respectively $2.\mathrm{Suz}$, $2.J_2$, $2.A_7$, $2.A_4$ \cite{Atlas,B3}. The identification follows since the torus characters lift to the centralizer, being trivial on the two axes of labels. Their inverse image has the full order of $E$. The image of $\sigma$ is central in $K$.

\begin{prop}\label{prop:ext}
As graded modules for simultaneous centralizers, using the negation orbifold to specify the action, we have
\[
 \begin{split}
 H^0(b,M_\Z)&=\bigwedge\nolimits^{\rm even}
                     \left(\bigoplus_{m\ge1,\ p\nmid m}A[m]\right),\\
 H^1(b,M_\Z)&=H^0(b,S)\otimes\bigwedge\nolimits^{\rm odd}
              \left(\bigoplus_{m\ge1,\ (m,2p)=1}A[m/2]\right)[3/2] .
 \end{split}
\]
Here $A[t]$ places the vector space at weight $t$, the final $[3/2]$ is an additive shift, and the Tate line of $S$ is taken in degree zero. For a commuting element in $C_\M(b,\sigma)$ use a Leech lift commuting with $r$, with its corresponding matrix on $S$. The sign ambiguity in the two factors cancels. The whole $E$ acts trivially, and $\sigma$ acts by the parity.
\end{prop}
\begin{proof}
We refine the oscillator computation of \cite[Proposition 5.2 and Lemmas 5.4--5.5]{B3}. In the ordinary integral oscillator algebra use the multiplicative rule $H_{s+t}=H_sH_t$, so $H_{as}=H_s^a$ for an integer $a$. Work over $\Z_p$ and take the independent $p$-typical factors $W[m]$ of Proposition~\ref{prop:fock}. For the half-oscillator version keep only odd $m$ and halve the degrees. Indeed the even and odd frequencies split there, and multiplying a label by two is invertible.

For clarity compute the Tate algebra of a single $W$ first on $P=\Z_p[C_p]$. Its variables $Y_{b^i,p^j}$ indexed by basis elements at each degree $p^j$ are cyclically permuted. The cohomology is a polynomial algebra on the products $P_j=\prod_{i=0}^{p-1}Y_{b^i,p^j}$, all even in Tate parity. Passing to $I$ sets $Z_j=Y_{\sum b^i,p^j}$ equal to zero for each $j$. These form part of a coordinate system since the sum is primitive. The class of $Z_0$ vanishes and that of $Z_j$ for $j\ge1$ is $P_{j-1}$. To see the latter, identify the $p$ alphabets and reduce modulo $p$. This kills orbit sums and is injective on the polynomial algebra of the products. The sum alphabet becomes the $p$-th power of the series, so the new coordinate is the $(j-1)$-st coordinate raised to the $p$-th power.

Quotient first by $Z_0$. Its exact sequence gives the polynomial algebra plus one free copy shifted by degree one and parity one. Each further $Z_j$ acts injectively on these two copies until it is killed, removing exactly $P_{j-1}$ by the same exact sequence. In each finite degree this stabilizes. Thus the cohomology on $I$ has only the unit and the odd degree-one generator. Now $\La\otimes\Z_p$ is free of rank $d$ over $\Z_p[\zeta_p]$, and $W$ takes direct sums to tensor products. Cup products give the exterior algebra on the first degree $H^1(b,\La)=A$. This description is functorial without a choice of splitting, since the indicated generators are the entire first degree and the action commutes with the splitting by $m$.

All nonzero momenta before negation projection give free orbits. On the untwisted oscillators negation acts by exterior parity. For the twisted sector $H^*(b,S)$ is one even line, since the group-operator basis of $\operatorname{End}(S)$ used above gives one such line for the endomorphism space and the dimension of $S$ is $1$ modulo $p$. Only odd oscillator degree survives integral weight. This proves both formulas and the statement for $\sigma$. Since every element acts preserving Tate parity and $b$ acts trivially, inversion by $\sigma$ kills the action of the odd group $E/\langle b\rangle$. This last argument is \cite[Theorem 6.1]{B3}.
\end{proof}

\begin{rmk}
There are two occurrences of a Leech rotation in this calculation. In the first we used the negation orbifold to obtain the spaces in Proposition~\ref{prop:ext}. In the second we used the order-$p$ orbifold to identify the extraspecial quotient with the dual of a Leech quotient. We compare their actions below, without identifying the two Leech models equivariantly by fiat.
\end{rmk}

\section{Odd prime squares and the obstruction from one Jordan block}\label{sec:square}

Let $g$ have order $p^2$ and $b=g^p$. We will need three cases. In all of them $b$ is in $\cl{pB}$. Later we analyze the one case in which the obstruction vanishes.

\begin{lem}\label{lem:jordan}
To compute $g$ on Proposition~\ref{prop:ext} use an order-$p$ representative $h$ commuting with $b,\sigma$. The ground Tate line is fixed. The Jordan decompositions on $A$ are
\[
 \begin{array}{c|c|c}
    g&p&A\\\hline
 \cl{9A}&3& J_2^6\\
 \cl{9B}&3& J_3^2\oplus J_2^2\oplus J_1^2\\
 \cl{25A}&5& J_4\oplus J_2 .
 \end{array}
\]
Here $J_i$ denotes the unipotent block of dimension $i$. Taking another generator gives the same table.
\end{lem}
\begin{proof}
First calculate on $E/\langle b\rangle$. Put $B=N_\M(\langle b\rangle)$, $D=C_B(\sigma)$. We have
\[
                B=E D,\qquad E\cap D=\langle b\rangle .
\]
Indeed $\sigma$ is central modulo $E$ in $B$ by the signed negation description. All involutions in its coset are conjugate by $E$, and $\sigma$ inverts the labels in $E/\langle b\rangle$. In particular every label has a unique lift inverted by $\sigma$, by adjusting the central coordinate. Such lifts have $p$-th power one since $\sigma$ fixes the centre.

Here are the character-table details. Use the ordinary library normalizers \texttt{3\^{}(1+12).2.Suz.2} and \texttt{5\^{}(1+6):2.J2.4} and their fusion to $\M$, and to $\bar B$ equal to \texttt{2.Suz.2} and \texttt{J2.2}, respectively \cite{CT}. The latter maps factor through $B/E$ with kernels there of orders 1 and 4. The only $B$-class of length $p-1$ is position 2, comprising the nonidentity powers of $b$. The element $\sigma$ is at 5 by its centralizer order, obtained by multiplying $|C_\M(b\sigma)|$ by $p-1$. Indeed $D$ maps onto $B/E$. Position 6 is occupied by $b\sigma$ up to choice of generator.
\[
\begin{array}{c|rrrr|rr|c}
 g& B:g &\bar B:g & B:h &B:h'\! &|C_B(h)|&|C_B(h')|&\nu\\\hline
 \cl{9A} &18&6&21&56&85710804480&117573120&1\\
 \cl{9B} &24&8&28&57&306110016&419904&1/9\\
 \cl{25A}&63&8&17&36&25000&1000&1
\end{array}
\]
Take $h'$ in the indicated class with $(h')^p=\sigma$ and $h=(h')^2$. Both $h$ and $g$ have the same order-$p$ image up to conjugacy in $\bar B$, hence also in $B/E$ by conjugacy of complements in the preimage of a cyclic subgroup. This suffices since $E$ acts trivially and conjugation in $B$ transports the Tate spaces (a change of generator induces at most a scalar change in the periodicity identification). The ground line is fixed by the $p$-element, with its odd-order Leech lift.

For the last column, list all $p$-elements of $B$ over that class of $\bar B$. The lists are $18$--$21$, $22$--$28$, and $17,18,19,21,63$. Weight by reciprocal centralizer order. The fraction with $p$-th power at 1 or 2 is $\nu$. In the last list the fraction with power at 2 alone is $4/5$. These data can be checked by the fusion and power maps alone, summing fused class lengths from the covering table \texttt{3\^{}(1+12):6.Suz.2} in the first two rows.

For $V=E/\langle b\rangle$, the ratio of centralizer orders in each row is $|V^h|$. In fact $C_B(h')=C_D(h)$ and an element $ed$ centralizing $h$, with $e$ the inverted lift and $d\in D$, must have the label of $e$ fixed by $h$ by the semidirect product modulo $\langle b\rangle$. Its lift then centralizes $h$ by uniqueness. Also $\nu=p^{-\rk(h-1)^{p-1}}$ on $V$. Over each conjugate image in $B/E$ the label of the $p$-th power of $eh$ is $(1+h+\cdots+h^{p-1})\bar e$. All such elements are $p$-elements. This proves the two equalities, giving fixed dimensions $6,6,2$ and numbers of full blocks $0,2,0$. The dimensions $12,12$ force the first two shapes.

At five, $3+3$ and $4+2$ remain. In inverted-lift coordinates the multiplication law of $E$ adds half the alternating commutator form to the central coordinate. Indeed the product and its reverse differ by the commutator, and their midpoint in the central fiber is inverted by $\sigma$. The central coordinate of $(eh)^5$ is therefore
\[
      \tfrac12\sum_{i=1}^4(5-i)\langle v,h^i v\rangle,\qquad v=\bar e .
\]
It would vanish identically for $3+3$ since $\sum_{i=1}^4 i h^i=-h(h-1)^3$ in characteristic five. The nonzero fraction above rules this out.

Finally, $C_\M(b,\sigma)/\langle b,\sigma\rangle=K/Z(K)$ in these rows. In the order-$p$ orbifold the action on $V$ is dual to the natural action on the Leech quotient. In the negation orbifold, projection induces an isomorphism
\[
 C_\M(b,\sigma)/\langle b,\sigma\rangle
            \simeq C_{\mathrm{Co}_0}(r)/\langle r,-1\rangle .
\]
Indeed the extraspecial two-kernel has fixed group $\langle\sigma\rangle$ under $b$, and all lifts of an order-$p$ generator through this kernel having order $p$ are conjugate in the kernel. Lifting a centralizing isometry from $\mathrm{Co}_1$ to $\mathrm{Co}_0$ cannot introduce a sign in conjugating an odd-order element. The rotations in the two models are conjugate \cite[Lemma 3.1]{C}. Thus the two projective identifications differ by an automorphism of $\mathrm{Suz}$ or $J_2$. Each such automorphism preserves order-$p$ classes up to powering. The distinct rational classes have distinct centralizer orders $9797760,34992,3240$ and $300,50$, respectively \cite{CT}. The order-$p$ lift of an action modulo signs is unique, and $r$ acts trivially on $A$. Neither powering by a unit nor contragredience changes the Jordan lengths. This proves the lemma.
\end{proof}

\subsection{A positive species and a cusp exponent.}
We use completion as at the start of Section~\ref{sec:local}.

On the split modular ring of $C_p$ define
\[
                \chi(J_i)=\frac{\sin(i\pi/p)}{\sin(\pi/p)}
                            \qquad(1\le i\le p).
\]
This is multiplicative. Modulo projectives, $J_2J_i=J_{i-1}+J_{i+1}$ for $1\le i<p$, with $J_0=0$. Indeed realize $J_i$ as the $(i-1)$-st symmetric power of the two-dimensional translation representation. Multiplication onto the next symmetric power has the determinant kernel and splits by polarization divided by $i$. The sine recurrence gives a character of this generated ring, since the recurrence with $J_p=0$ presents a free group of rank $p-1$. The value is nonnegative on every object. In particular for $p=3$ it just counts the nonprojective blocks.

For $\delta=\pm1$ compose total Tate at $b$ with $\chi$ on the residual action of $g$ and give the odd part the factor $\delta$. The cup product isomorphism makes this a species on the integral split ring of $\langle g\rangle$. Write $F_\delta$ for its series. Use the polynomial
\[
      P(X)=\sum_i\chi(\bigwedge^i A)X^i,\qquad
      \begin{array}{c|l}
       g&P(X)\\\hline
       \cl{9A}&(1+X+X^2)^6\\
       \cl{9B}&(1+X)^2(1+X+X^2)^2(1+X^3)^2\\
       \cl{25A}&(1+2\cos(\pi/5)X+X^2)(1+X+X^2+X^3+X^4).
      \end{array}
\]
For $J_p$ use cyclic permutation of subsets. For $J_{p-1}$ the exterior powers are successive syzygies of the unit up to free summands, by the exact sequences from the augmentation inside the regular module. Both possible stable classes have value one. This proves the table by Lemma~\ref{lem:jordan}.

For $\epsilon=\pm1$ set
\[
 D_\epsilon(q)=\prod_{m\ge1,\ p\nmid m}P(\epsilon q^m),\qquad
 B_\epsilon(q)=\prod_{m\ge1,\ (m,2p)=1}P(\epsilon q^m).
\]
Proposition~\ref{prop:ext} gives the convergent series
\begin{equation}\label{eq:odd}
   2F_\delta=q^{-1}\big(D_+(q)+D_-(q)\big)
     +\delta q^{1/2}\big(B_+(q^{1/2})-B_-(q^{1/2})\big).
\end{equation}

\begin{thm}\label{thm:9fail}
Each of $\cl{9B}$ and $\cl{25A}$ gives a counterexample by the species with $\delta=1$. The reciprocal cusp exponents are respectively $27/2$ and $125/7$. Every subgroup containing an element of either class therefore fails the universal assertion.
\end{thm}
\begin{proof}
The two even and odd sums contribute positively. On the imaginary axis each minus product is exponentially smaller than its corresponding plus product, by comparison on an interval where the arguments of the factors are bounded away from zero and one. Taking Riemann sums with $q=\exp(-2\pi/u)$ gives the same limiting rate for both plus products,
\[
         \alpha=\frac{1-1/p}{4\pi^2}\int_0^\infty \log P(e^{-t})\,dt .
\]
The integral divided by $\pi^2$ equals $4/9$ and $7/25$, respectively. For a factor $1+X+\cdots+X^{k-1}$ it gives $(1-1/k)/6$, by expanding logarithms. For $1+2\cos\theta X+X^2$ it gives $1/6-\theta^2/(2\pi^2)$ for $0\le\theta\le\pi$ by the Fourier series of the quadratic. The criterion of Section~\ref{sec:joint} proves the claim. Restriction supplies all overgroup examples.
\end{proof}

\section{Saturation for \texorpdfstring{$\cl{9A}$}{9A} and its twists}\label{sec:nine}

For the remaining prime square we need a statement about actual lattices. Let $P=\langle g\rangle=C_9$, $b=g^3$, $\bar P=P/\langle b\rangle$, $k=\F_3$. We use $\Delta$ for the number of nonfree Jordan blocks of a $k\bar P$-module. This is both $\chi$ and the dimension of either Tate group over $k$.

\begin{lem}\label{lem:c9}
For a $\Z_3P$-lattice $X$,
\[
           \Tr(g\mid X)\le \Delta H^0(b,X)+\Delta H^1(b,X).
\]
Equality implies that $X$ is a direct sum from the following list, where bars on group names in modules mean inflation:
\[
 \begin{array}{c|l|cc|r}
       &\text{module}& H^0 &H^1&\Tr(g)\\\hline
 A_0&\Z_3 &J_1&0&1\\
 E_0&\Z_3[\bar P]&J_3&0&0\\
 C_0&\ker(\Z_3[P]\to E_0)&0&J_3&0\\
 O_0&\ker(\Z_3[P]\to I_{\bar P})&0&J_2&1\\
 D_0&\Z_3[P]&0&0&0 .
 \end{array}
\]
Here the map in the fourth row sends $1$ to $\bar g-1$. The same holds with any unramified coefficient extension.
\end{lem}
\begin{proof}
Put $U=X^b$, $V=\ker N_b$ with $N_b=1+b+b^2$. Then $V$ is free over the local cyclotomic ring of ninth roots. The glue $W=X/(U+V)$ embeds in $U/3U$ via $N_b$ and in $V/(1-b)V$ via $1-b$. These injections follow by subtracting an integral vector whenever the image vanishes. Their cokernels are the two Tate groups. The latter ambient module is free over $k\bar P$, so $\Delta W=\Delta H^1$ by the exact Tate sequence. The first sequence gives
\[
 \Tr(g\mid X)=\Tr(g\mid U)\le\Delta(U/3U)
                       \le\Delta W+\Delta H^0 .
\]
Indeed $V$ has trace zero and the three local types for $U$ have $(\Tr,\Delta)$ equal to $(1,1),(-1,1),(0,0)$.

In equality $U$ is thus a sum of $A_0,E_0$. Both Tate groups of $W$ inject into those of $U/3U$, by equality at the middle term of each degree of the exact sequence. A $J_2$ in $W$ is impossible since its socle maps to zero in the trivial part. Hence $W$ consists of regulars and trivial lines, the latter projecting independently to the trivial part. We justify simultaneous choice of coordinates. Project the regular generators to the regular part of $U/3U$. They generate a free summand there by independence of their socle vectors, so change regular bases and subtract their trivial components by augmentation maps. Use the independent trivial projections for the remaining lines, subtracting their regular components by norm maps. All these operations lift to $U$, since the two changes of basis lift over local rings. On the other side the residual ring of $V$ modulo $1-b$ is $k\bar P$. Split off the matched free columns, then choose a regular basis matching the remaining socle vectors. Both changes lift over the ninth cyclotomic ring. These are coordinates for the original lattice since the two glue maps specify its graph in the rational direct sum by division by $3$ and $1-b$. The unmatched coordinates give $A_0,E_0,C_0$, the matched free coordinates give $D_0$ and each remaining match gives $O_0$. For the last identification, the kernel displayed above has fixed lattice the norm line of $P$, and $N_b$ on it surjects onto that line since $1+g+g^2$ belongs to the kernel. Thus its glue is nonzero. This also verifies the table.
\end{proof}
\subsection{Equality of the trace and the block count.}
Put $R(\tau)=\eta_3^2/(\eta_1\eta_9)$ and $D=R^6$. For class $\cl{9A}$ equation~\eqref{eq:odd} becomes
\[
             2F_\delta=D+e+\delta(u-v),\qquad
        e=\frac{D(2\tau)}{D},\quad u=\frac{D(\tau/2)}D,\quad
        v=\frac{D^2}{D(\tau/2)D(2\tau)}.
\]
For example $P(-X)=P(X^2)/P(X)$, and the odd product is obtained by removing the even indices. The identities
\[
                   D-12=e+u-v,\qquad D-6=T_{\cl{9A}}
\]
follow by the preceding test. For the first replace $\tau$ by $2\tau$ and work at level 36 with total pole bound 18. For the second use level 9 and bound 14. In particular $F_+=T_{\cl{9A}}$. Thus Lemma~\ref{lem:c9} is an equality in every weight. This equality will supply the mixed cases without an estimate of any unknown glue rank.

\subsection{Local characters with a commuting factor.}
Here and below a cyclic group splits as a Sylow subgroup and a prime-to-$p$ part. Extend to the unramified ring containing the roots for the latter. On finitely generated lattices this loses no complexified ring information. Restriction of scalars after extension multiplies the additive class by the degree. The prime-to-$p$ idempotents give the split ring over this extension as the group ring of the character group with coefficients in the Sylow lattice ring. A species therefore chooses a single prime-to-$p$ element $h$ for all grades, and evaluates the Sylow rule on the eigenspaces, weighting by the eigenvalues at $h$. We read roots of unity through a fixed complex lift.

For $g$ in $\cl{9A}$ every such eigenspace satisfies the equality of Lemma~\ref{lem:c9} by additivity and the inequality. The algebra generated by the table is contained in the finite-dimensional algebra obtained by adjoining the two augmentation ideals and the inflated regular. Indeed $I_P^2=1$ modulo the regular class, by periodicity, and $C_0,O_0$ are stably $I_P E_0,I_P I_{\bar P}$ by the indicated presentations. If $D_0$ survives the rule is rank. Otherwise $I_P$ gives a sign. If $E_0$ survives, the inflated modules give rank, and the choices are the sum and the difference of the two Tate dimensions. With $h$ these are $T_{b\sigma h'}$ and $T_{bh}$, respectively, with $h'$ a prime-to-three representative of $hE$ commuting with $\sigma$. Such a representative exists by the decomposition with $D=C_B(\sigma)$ used above and conjugacy of complements. The trace difference is the ordinary trace at $bh$ by the prime-order classification on each eigenspace, and $\sigma$ supplies the change of sign by Proposition~\ref{prop:ext}.

If $E_0$ vanishes, $I_{\bar P}$ gives a sign. Write $a(h),o(h)$ for the multiplicity series of $A_0,O_0$, weighted by $h$. We have only
\[
                    a(h)+o(h)=T_{gh},\qquad a(h)-o(h)=2a(h)-T_{gh}.
\]
In particular computing just the ordinary part of Proposition~\ref{prop:ext} suffices.

Let $W$ be the six-dimensional multiplicity space of the $J_2$ blocks on $H^1(b,L_2)$. More intrinsically take their tops, with the action of $h$. Since $h$ has order prime to three, each eigenspace splits into such blocks. In the even exterior formula we can use $H^1(b,L_2)$ in place of $A$. Indeed in the joint centralizer the difference is a single ground character over $\F_3$ and its square is one. This even exterior action also factors through $E$-coinvariance in the sense that $E$ acts trivially on both sides, so the description extends to all of $C_\M(b)$.

Use the frame notation $\prod d^{m_d}$ for $\det(1-Xh\mid W)=\prod(1-X^d)^{m_d}$ on complex lifts of eigenvalues. We obtain the following list. The $h^2$ column uses the row for $gh^2$.
\[
\begin{array}{c|c|c|c|r|c}
gh & bh & b\sigma h' & h^2\text{ row}&\Tr(h\mid W)&W\\\hline
\cl{9A}&\cl{3B}&\cl{6B}&\cl{9A}&6&1^6\\
\cl{18B}&\cl{6D}&\cl{6E}&\cl{9A}&2&1^2 2^2\\
\cl{18C}&\cl{6E}&\cl{6D}&\cl{9A}&-2&1^{-2}2^4\\
\cl{36A}&\cl{12B}&\cl{12H}&\cl{18C}&2&1^2 2^{-2}4^2\\
\cl{36C}&\cl{12G}&\cl{12G}&\cl{18B}&0&2^1 4^1\\
\cl{45A}&\cl{15B}&\cl{30D}&\cl{45A}&1&1^1 5^1
\end{array}
\]
For verification in the three-normalizer take positions $18,63,59,146,159,177$, the preimages with the chosen central line as cube of the nine-part. For $m=|h|>1$ the power $9(9^{-1}\bmod m)$ gives $h$. In $2.\mathrm{Suz}.2$ multiply by the central involution, swapping the positions $(4,3),(3,4),(13,12),(15,15),(19,20)$ in rows two through six by fusion to $\mathrm{Suz}.2$. Each quotient position has one lift with $m$-th power at position $2$. This gives columns two and three by fusion. Their weight-two trace difference (third minus second) is twice the trace on $H^1$, hence four times that on $W$. Apply to powers of $h$ for the last column, using Frobenius at three which generates at orders $2,4,5$.
Write
\[
      D_h=\prod_d R(d\tau)^{m_d},\qquad
      e_h=D_{h^2}(2\tau)/D_h .
\]
An eigenblock of eigenvalue $\xi$ contributes $1+\xi X+\xi^2X^2$ in the exterior algebra with $\Delta$ applied. Multiply over the blocks, use $(1-X^3)/(1-X)$ and project to even exterior parity. Cubing the eigenvalues permutes them. Changing the sign of $X$ gives the quotient of the product with squared arguments by the original one. Thus
\[
                            2a(h)=D_h+e_h .
\]
Negating the entire eigenvalue list interchanges the two summands. Write $[f]$ for removal of the constant term and $E_m=\prod_{s}(R(2s\tau)/R(s\tau))^{e_s}$, where the exponents are $e_1=6$ for $m=1$ and $e_1=e_5=1$ for $m=5$, zero otherwise. Also put $E_*^{(4)}=R(4\tau)^2/R(\tau)^2$. The pairs $([D_h],[e_h])$ in order are
\[
 \begin{array}{cc}
 (T_{\cl{9A}},[E_1]),&(T_{\cl{18B}},T_{\cl{18C}}),\\
 (T_{\cl{18C}},T_{\cl{18B}}),&(T_{\cl{36A}},[E_*^{(4)}]),\\
 (T_{\cl{36C}},T_{\cl{36C}}),&(T_{\cl{45A}},[E_5]).
 \end{array}
\]
Check the ordinary identifications by the rule in \S\ref{sec:returns}. In increasing class order the levels are $9,18,18,36,72,45$, the bounds $14,40,38,76,152,76$. In particular the fourth row requires the actual square frame $1^{-2}2^4$. Reversing its sign would confuse $[E_*^{(4)}]=q^{-1}-q+6q^2+\cdots$ with $T_{\cl{18C}}$, of linear coefficient three. See \texttt{nine}.

\begin{lem}\label{lem:E5}
The three functions $E_1,E_5,E_*^{(4)}$ are finite-level Hauptmoduln.
\end{lem}
\begin{proof}
Proposition~\ref{prop:returns} gives $4,8,4$ successful returns at levels $18,90,36$ respectively (\texttt{returnmap}, plane I with spectra $1^6,1^2 5,1^2 4^2$, taking negatives). Thus the remaining species always passes.
\end{proof}

\section{Completing the two-local tests with odd commuting elements}\label{sec:mixed}

The remaining difficulty for cyclic groups is that taking a root may cease to be possible inside the centralizer of a specified odd element. We use a second ordering of a four-group. This changes which prime-order fixed algebra is useful.

\subsection{Reduction to two families.}
Let $g$ be the two-part and $h$ an odd element of the given cyclic group. As in Section~\ref{sec:nine} the latter need not generate its odd subgroup. On each unramified eigenspace use the same local characters as in Sections~\ref{sec:four}--\ref{sec:two}. The lattice lists and relations there persist. For clarity, any particular decomposition can be extended first, then projected onto the eigenspaces. Krull--Schmidt gives the same lists of summands. The individual transitive, Gaussian and augmentation types used there remain indecomposable by reduction (single Jordan blocks, or the Gaussian local ring). The induced summand in Lemma~\ref{lem:cut} has reduction a single block of length six, by inducing a block of length three. Equivalently the lifting argument works verbatim over an unramified ring. The stable endomorphism and cross groups in that argument are obtained by flat base change.

Thus rank becomes $T_h$, trace at $w$ becomes $T_{wh}$ and Tate dimensions become Brauer traces of $h$ on the same Tate spaces. We use complex lifts of the odd roots of unity. All sign choices and normalized shifts attached to the whole grade remain valid. We make explicit a useful saturation rule. If in a grade
\[
                 |\Tr(g\mid L_n)|=\dim\T_g\T_{g^2}\cdots\T_t(L_n/2)
\]
with $t$ the involution of $\langle g\rangle$, and the corresponding inequality holds for each eigenspace, equality holds there too with the same sign wherever nonzero. Consequently the Brauer trace is given with that sign by $T_{gh}$. The inequality for orders two through eight is given by the integral involution description, Lemma~\ref{lem:inflate} and Lemma~\ref{lem:trace8}. At sixteen in the surviving class $\cl{16A}$ it follows from the last involution on $U_0$ of Lemma~\ref{lem:cut}, since the induced term has zero trace and zero final Tate space.

For orders four, eight and sixteen all cases in our positive lists saturate at the last step except $\cl{4C}$ and $\cl{8D}$. Here we use in particular $K_8=T_{\cl{8B}}$ and $V=T_{\cl{16A}}$, from the modular test at levels 16 and 32 with bounds 28 and 52. The signs for $\cl{4D},\cl{8F}$ give normalized quarter and eighth shifts. In using the lists for orders eight and sixteen some earlier steps may also be required. They are exactly the corresponding tests on the powers $g^i$, with the same $h$. For example the two possible signs on the induced summand in Lemma~\ref{lem:cut} give the two combinations $p+r,p-r$ with multiplicities now weighted by $h$. These are the preceding Tate measurement and the trace at the corresponding power. It remains to treat the two exceptions including all their odd twists.

\subsection{A change of involution.}
Use $P=\langle j,x\rangle$ of type $ABB$, $u=\bar x$, $D=C_{\mathrm{Co}_1}(u)$, $J=O_2(D)$, and write $O=D/J=\Omega^+_8(2)$. Let $S=\T_x\T_j(M_\Z/2)$. Its $O$-action was proved in Section~\ref{sec:eight}. Every element in $D$ lifts to $C_\M(P)$. Indeed the latter group has order $2^{17}|D|$ by Theorem~\ref{thm:v4}, and the kernel has order at most $2^{17}$ since $x$ fixes a 16-space on $\La/2\La$ (use the site model). Thus
\[
                       C_\M(P)/O_2(C_\M(P))\simeq O .
\]
The action on $S$ is compatible with the automorphism of this quotient induced by interchanging $j,jx$. To see this explicitly, use the Brauer quotient at $P$, namely $P$-fixed vectors modulo relative traces from proper subgroups. For a permutation module its natural map to the iterated Tate quotient is an isomorphism. Both retain just the individual fixed labels and the map is induced by the identity on fixed vectors. Our module is permutation on $P$ by Section~\ref{sec:V4}. The normalizer contains the desired interchange since the two ordered pairs are conjugate by the centralizer table. Thus the change of ordering preserves even the action on the quotient.

Here and below numbers for $O$ refer to positions in \texttt{O8+(2)}. The relevant fusions are as follows \cite{CT}. For the first table, the three position columns give $\mathrm{Co}_1,D,O$ for the image of the element in the first column, always taking the involution in the cyclic subgroup to be $j$ and its projected two-part's involution to be $u$.
\[
\begin{array}{c|rrr|c}
 &\mathrm{Co}_1&D&O&\text{odd part in }O\\\hline
 \cl{4C}&2&2&1&1\\
 \cl{12E}&22&55&11&11\\
 \cl{12H}&21&67&9&9\\
 \cl{12I}&23&57&10&10\\
 \cl{20F}&42&133&20&20\\
 \cl{28C}&60&151&35&35\\
 \cl{60D}&93&148&53&53\\\hline
 \cl{24B}&49&56&11&11\\
 \cl{24C}&48&59&10&10\\
 \cl{56A}&87&154&35&35\\\hline
 \cl{8D}&11&13&5&1\\
 \cl{24D}&53&89&33&11\\
 \cl{24H}&52&75&26&9\\
 \cl{40CD}&73&140&43&20
\end{array}
\]
The possible order 36 with four-part $\cl{4C}$ already contains $\cl{9B}$. Its two-local image is position $40$ in the last column, from $D$-position $125$. We supply this extra test in Lemma~\ref{lem:hidden} for use when three is inverted. The first block calls for the Brauer trace on $S$. Positions $11,10,35$ can be read from the second block by saturation for $\cl{8A}$. Its projected two-part lies in $J$ and acts trivially on $S$. This gives the three ordinary series of that block, respectively. We must compute positions $9,20,53$.

For the last block the measurement is on $\T_v S$ with $v$ in $O$ at position 5. In fact the product with the odd element has the displayed position, so this is a question about a commuting pair in $O$. To see what the interchange does, let $h$ denote an odd lift in $C_\M(P)$ for the positions of interest.
\[
\begin{array}{c|ccc|cc|c}
 O:h &xh&jx h&j h&C_\M(j):xh&C_\M(j):jx h&O:h\text{ after interchange}\\\hline
 9&\cl{6D}&\cl{6B}&\cl{6E}&87&86&7\\
 20&\cl{10C}&\cl{10D}&\cl{10E}&167&166&18\\
 53&\cl{30F}&\cl{30A}&\cl{30G}&330&331&51
\end{array}
\]
Indeed the positions over $u\bar h$ in the centralizer with two-part 6 and 7 respectively give these columns. After interchange the class of the product with the new distinguished involution determines the new odd position here. The powers of position 53 of orders three and five have positions 9 and 20. In $O$ the three involution classes at $3,4,5$ have equal centralizer order $46080$, different from the other two. The order-six classes with involution in this triple and odd part at $7,8,9$ pair them respectively with $3,4,5$, in classes $24,25,26$. Thus interchange takes $5$ to $3$, $26$ to $24$ and likewise $43$ to $41$ by the order-ten power maps.

\subsection{The exterior space at negation.}
We need the following elementary calculation in characteristic two. On the standard lattice model the Tate quotient at negation is, equivariantly for signed isometries,
\[
           \T_{-1}(V_{\La,\Z}/2)\simeq
            \bigwedge\left(\bigoplus_{m>0\ {\rm odd}}(\La/2\La)[m]\right)
\]
as graded vector spaces. Indeed all nonzero momenta disappear. The products of distinct odd-frequency single oscillators for each member of a basis are fixed modulo two. They are independent in Tate by pairing with the corresponding products for a dual basis. The Heisenberg contractions give odd diagonal entries without factorial factors, and boundaries pair to zero with fixed vectors. The count is exact by the self-conjugate partition basis. Squares pair to zero with that dual list, by frequency and label, so the construction factors through the exterior algebra.

For an involution $x$ and a space $W$ over $\F_2$, computing $\T_x$ on $\bigwedge W$ leaves a copy of $\T_x W$ in degree one and a copy of $(1+x)W$ with Frobenius-twisted action in degree two as exterior generators. For commuting odd actions this statement follows by taking invariant complements to split $W$ into singletons and exchanged pairs. On a pair only the unit and the wedge of both members survive, and on a system of such pairs the matrix entries on these wedges are squared. We will use the same calculation for several commuting involutions when the splittings are simultaneous permutation splittings.

\subsection{The three missing values on \texorpdfstring{$S$}{S}.}
Set
\[
 A(\tau)=\frac{\eta_2\eta_4}{\eta_1\eta_8},\qquad
 L_m(\tau)=\prod_{d\mid m} A(d\tau)^{8\mu(m/d)/\varphi(m)}
                         \qquad(m=1,3,5,15).
\]
In particular $L_1=H_8+8$.

\begin{prop}\label{prop:Lm}
The series of Brauer traces on $S$ at positions $9,20,53$ is $[L_m]$ with $m=3,5,15$, respectively.
\end{prop}
\begin{proof}
Take $h$ of order $m$ as in the second table, using powers of the same choice for order 15. Write $\sigma=jx$. Compute the fixed part $S^h$ by taking the $h$-fixed lattice first. This is valid because the odd averaging idempotent commutes with the Tate operations. We may now use the order-$p$ comparison of Theorem~\ref{thm:field} at two, with $p=3$ or 5 for prime $m$, and $p=3$ at $m=15$. By the classes of $\sigma h$ and its powers, $\sigma$ acts on the lattice side by standard negation up to conjugacy, as proved in Section~\ref{sec:odd}. The other involution $x$ lifts to a commuting involution, and at 15 we lift also the order-five part. Indeed these groups have order prime to $p$ and their projection has a complement through the cyclic kernel. The torus part centralizing the rotation can be removed by conjugacy of complements as well.

The two prime rotations at 15 are both fixed-point-free on the Leech space. For clarity, in the three-normalizer table position 49 in $\cl{15C}$ maps to position 17 in \texttt{2.Suz.2}. In \texttt{6.Suz.2} the corresponding order-five lift at 31 maps to 23 in \texttt{2.Co1}, the fixed-point-free class. The two order-five possibilities are distinguished even up to automorphisms by their different centralizer orders. This checks the simultaneous assertion. The involution lifting $x$ is noncentral, since $x\notin\langle\sigma,h\rangle$. The noncentral involutions commuting with these fixed-point-free rotations have positions 3 and 4 in \texttt{2.Co1}. One sees this by powering its positions $29,30$ or $61,62$, respectively. They project to position 2 of $\mathrm{Co}_1$, so have the same binary action as the site involution $x$. Thus on $W=\La/2\La$ the action has eight singles and eight pairs.

We have identified $S^h$ with the rotation invariants of the iterated Tate space of the \emph{full} lattice algebra, taking negation first and $x$ second. In the composite-order case both rotations are used. Before invariants this last space has series
\[
        q^{-1}\prod_{r>0\ {\rm odd}}\big((1+q^r)(1+q^{2r})\big)^8=L_1 .
\]
For a rotation of order $d\mid m$ the trace series is $L_d$. Indeed both eight-dimensional multiplicity spaces $\T_x W,(1+x)W$ are self-dual under the rotation, the latter by identifying it with $W/\ker(1+x)$ and using the invariant form. Each prime rotation has no fixed vectors on any subquotient. Thus the eigenvalues of the rotation are primitive $d$-th roots, equally often. For $d=3,5$ use Frobenius and for $15$ use Frobenius together with inversion. The formula follows by replacing each factor with its determinant, using the cyclotomic product, and observing that each Frobenius twist just permutes the eigenvalues.

Consequently the series of dimensions of $S^h$ is $m^{-1}\sum_{d\mid m}\varphi(d)L_d$. In the original $S$, the classes of the powers of each order are rational classes in $O$ by the power maps. Inverting this system and using the identity series $H_8=L_1-8$ gives
\[
              L_m-\frac{8\mu(m)}{\varphi(m)}=[L_m].
\]
\end{proof}

\subsection{The twists at \texorpdfstring{$\cl{8D}$}{8D}.}
We compute $\T_v S$ at the three product positions $26,43,33$ in the first table.

\begin{prop}\label{prop:8D}
The series at $26,43$ are respectively the square roots of $L_3(2\tau),L_5(2\tau)$ with leading term $q^{-1}$. The series at $33$ is $T_{\cl{48A}}$.
\end{prop}
\begin{proof}
For the first two, switch the distinguished involution as above. With $m=3,5$ we now need product positions $24,41$ in $O$. Choose lifts at $72,136$ respectively in $D$. These project in $\mathrm{Co}_1$ to $19,39$ and have two-part at 8 in $D$. Lift again to the centralizer of the four-group, using surjectivity already proved. In the centralizer table the only positions over these Conway classes are 81 and 159 respectively. Both have two-part at 13, squaring to the distinguished involution $\sigma$. Thus $v$ can be implemented on the space by an element $a$ of order four commuting with $x$ and the odd lift $h$, with $a^2=\sigma$. We still have $\sigma h$ of class $\cl{6B}$ or $\cl{10D}$.

As before take the fixed part for $h$ first. On the full lattice side $a^2=-1$ on the Leech lattice and $x$ is a commuting involution with rational eigenspaces of dimensions 16 and 8 in some order. This follows from the same involution fusion. Regard the lattice at two as free of rank twelve over $\Z_2[i]$ via $a$. The smaller rational eigenspace has rank four over this ring. In fact we can choose four exchanged pairs and four signed singletons over this ring. To prove this, project to the two eigenspaces and describe the lattice by the common quotient of the projections by the pure eigenlattices, as for the involution glue. The quotient is killed by two. Its binary dimension equals the rank of $1-x$ modulo two, namely eight. Indeed the image is $2$ times the projected negative lattice modulo $2$ times the pure negative lattice. This is maximal on the smaller side, so the entire quotient is free of rank four over $\Z_2[i]/2$. Lifting matched bases gives the claim. The bases can moreover be chosen in blocks equivariant for the rotation of order $m$. For instance extend scalars unramified to split this odd action, then carry out the same argument in each eigenspace. Maximality on the smaller side persists in every summand.

In the binary model a Gaussian coordinate gives an exchanged pair under $a$. In each such coordinate which is single for $x$, taking both involutions on the exterior algebra leaves a generator of doubled degree. A pair over the Gaussian ring gives a regular orbit of four and leaves a generator of quadrupled degree. Each group of four generators at a given odd frequency has primitive $m$-th roots equally often as eigenvalues, since the prime rotation acts freely of fixed vectors, Frobenius is transitive and the weights only square the eigenvalues. Thus the full lattice answer at identity is $V$ and at the rotation is the asserted square root by the product formula. Since $\dim\T_v S$ itself has series $V$, the fixed-part average now gives the same square root for the required trace, with no constant correction.

For $33$ use the signed root $d$ with matrix $P$ in Section~\ref{sec:two}. Use also the element of $E^j$ corresponding under the code duality there to
\[
                     c=(1,0,1,1,1,0,0,0,1,0,0,1)\in\mathcal C .
\]
It is fixed by $P$ and so commutes with $d$. On the 24 eigenlines of Lemma~\ref{lem:signed} its eigenvalues are $\omega^{\pm c_i}$. The trace is 6, and the trace after multiplication by $x$ is 2 on those lines, counted on the four fixed sites. Thus the degree-276 character gives $15,-1$ respectively. These specify positions 6 and 22 of $\mathrm{Co}_1$ with the indicated orders and powers. The odd image has position 11 in $O$, so its product with the image of $d$ has position 33 by the power maps.

On the $d$-fixed momenta use the coordinates after reflection by $F$. The character there is $\omega^{c\cdot t}$ for a momentum $t$ in these coordinates. The two positive singletons have sum $2b$ and difference $2b'$, and the positive four-cycle has common entry $k$. Thus the exponent is $2b+4k$. In the theta calculation for $V$, one copy of each of $\theta_3(q^2),\theta_3(q^4)$ acquires a primitive cubic phase. The theta product replaces $(1+X)^4$ at each corresponding odd multiple by
\[
             (1+X)^2(1+\omega X)(1+\omega^{-1} X)=(1+X)(1+X^3).
\]
This gives $A(2\tau)A(6\tau)=T_{\cl{48A}}$ by the modular comparison at level 96 with bound 200.
\end{proof}

\begin{lem}\label{lem:genmixed}
All the series in Propositions~\ref{prop:Lm} and \ref{prop:8D} are finite-level Hauptmoduln.
\end{lem}
\begin{proof}
Proposition~\ref{prop:returns} gives $4,4,8$ returns for $L_3,L_5,L_{15}$ at levels $24,40,120$, and $8,8$ for the square roots at levels $96,160$ (\texttt{returnmap}). The last series is ordinary.
\end{proof}

\section{The cyclic classification}\label{sec:class}
\begin{thm}\label{thm:allcyc}
A cyclic subgroup of $\M$ satisfies the integral conjecture for every species exactly when it avoids
\[
                             \cl{8E},\quad\cl{9B},\quad\cl{25A}.
\]
Among 172 conjugacy classes of cyclic subgroups, 155 pass and 17 fail. For the failed ones there is a witness on the full split ring, nonnegative on actual lattices in the subgroup test and on all the grades. The least order of a cyclic failure is eight.
\end{thm}

\begin{proof}
Restriction of the full-ring counterexamples gives the necessary condition. For sufficiency take a character at one of the local primes as justified by Lemma~\ref{lem:Reiner}. Decompose into the Sylow and prime-to-$p$ parts as in Section~\ref{sec:nine}.

When the Sylow part is cyclic of order $p$ the only rules are rank, ordinary trace and total Tate dimension. Indeed the regular module forces rank or vanishes, and in the latter case the augmentation ideal squares to one. For $p=2$ these give ordinary series or their normalized half-shifts, by Lemma~\ref{lem:sign} on each odd eigenspace. For odd $p$ in a Fricke class we use the first-cohomology vanishing in modular Moonshine \cite{BR,B3,C}. This includes $\cl{3C}$ and the prime-order classes other than $\cl{pB}$ for $p=3,5,7,13$. It applies on each eigenspace by additivity. Hence only ordinary traces occur there. For the four exceptions Proposition~\ref{prop:ext} shows that the total Tate rule on a prime-to-$p$ trace is the ordinary series $T_{b\sigma h'}$. Here $b$ generates the Sylow factor, and $h'$ is a representative commuting with $\sigma$ as in Section~\ref{sec:nine}, available by the same complement argument. This is the square-free mechanism already announced in \cite[\S6]{Proc}.

For larger Sylow subgroups the power maps leave only the positive two-part classes of Section~\ref{sec:two}, the cases at four, and the nine-part $\cl{9A}$. Sections~\ref{sec:nine} and \ref{sec:mixed} prove sufficiency including every commuting twist, using also Lemma~\ref{lem:hidden} below at $36\mathrm D$ if three has been inverted. All the local algebras used on these grades have finite-dimensional enlargements with the indicated character rules, by their displayed multiplication relations. This verifies the hypothesis of Lemma~\ref{lem:Reiner}.

For the count one can use the following list instead of class-letter conventions. The bad generator positions among the 194 ordinary classes, grouped by the indicated power test in the order of the theorem, are
\[
\begin{array}{c|l}
 8&25,55,56,86,107,108\\
 9&28,58,61,62,91,92,115,117,146\\
25&88,142 .
\end{array}
\]
Take an element of order $n$ to its $(n/a)$-th power when $a\mid n$ and compare with positions $25,28,88$ respectively. Each of the listed positions forms a single rational class by itself. On all positions take orbits of the power maps prime to $n$ to get the stated count. This counts cyclic subgroups since two generators generate conjugate subgroups precisely up to conjugacy and powering by a unit.
\end{proof}

The two sign formulas in the prime-order argument can be read without any convention about series indexed by the shifted weight. Write $X=T_{bh}$ in the ordinary normalization. At $\cl{2B}$ the two Tate traces in weight $n$ are the coefficient of $X$ for even $n$ and zero for odd $n$, and the negative of that coefficient for odd $n$ and zero for even $n$, respectively. At odd $\cl{pB}$ they are $(Y+X)/2,(Y-X)/2$ with $Y=T_{b\sigma h'}$. This uses that the ordinary trace is the \emph{difference} of the two. In particular for $b$ in $\cl{3B}$ the weight-two values at identity are 66 and 12. These signs matter in comparing the formulas printed in \cite[Corollary 3.25]{C}.

\subsection{The integral input to prime-order vanishing.}
For the small odd primes the vanishing used above is \cite[Theorem~4.7]{BR}, including $\cl{3C}$. The form over $\Z[1/2]$ is the one in Theorem~\ref{thm:un} by the same fixed-lattice argument at each odd prime. For $\cl{13A}$ and prime order at least $17$ we use \cite[Theorem~4.1]{B3}. The latter work specifies an integral hypothesis on the Monster Lie algebra \cite[p.~8 of the preprint]{B3}. Namely, at $p$ one needs perfect duality and the graded Monster-module identification for first coordinate $0<m<p$. This is the local case of \cite[Theorems~3.4 and 3.6]{CU}. We give an explicit formula for it, both to isolate the precise input and because the same identification enters the estimates of Section~\ref{sec:heat}.

\begin{lem}[A local transverse lift]\label{lem:transversechart}
Take $R=\Z_{(p)}$, $p$ any prime. For $\beta=(m,n)\in II_{1,1}$ of norm $-2mn$, assume that at least one of $m,n$ is a unit in $R$. In the integral tensor product of $M_\Z$ with the hyperbolic lattice algebra over $R$, let $P_\beta$ be the momentum-$\beta$ part in weight one killed by all positive Virasoro modes. The quotient by the radical for the pairing with $P_{-\beta}$ is equivariantly isomorphic to $L_{1+mn}\otimes R$ and pairs perfectly with the opposite quotient. A negative subscript means zero.
\end{lem}

\begin{proof}
Write $U(f)$ for the action of a change of variable $f(z)=z+\sum_{i\ge1}f_i z^{i+1}$, with infinitesimal $L(i)$ at $z^{i+1}$. Thus $U(f)U(g)=U(f\circ g)$. To obtain the action in characteristic zero, truncate at any weight and exponentiate the weight-lowering operators. The bracket of the two infinitesimal substitutions in composition order is $(i-j)z^{i+j+1}$, agreeing with the Virasoro bracket. The truncated group is unipotent, with successive coefficients obtained by composing flows in increasing order. In particular these matrices are polynomials in the finitely many relevant $f_i$.

On $M_\Z$ the polynomials have integral coefficients. First consider the Leech lattice algebra. For an exponential vector of weight $d$ the primary commutator and exponentiation give
\[
 U(f)Y(e^a,z)U(f)^{-1}=f'(z)^d Y(e^a,f(z)).
\]
The coefficients of products of such fields on the vacuum span the integral lattice. The substitution uses only integral polynomials, also for negative powers of $f(z)/z$. Each coefficient uses a finite sum, by successive truncation starting at the innermost field. This proves integrality there with $f_i$ indeterminates. The operators commute with isometries and all conformal identifications. Apply the spanning identities of Section~\ref{sec:descend}, using the three involutions at odd primes and the four order-three lines at two. The latter check descends by faithful flatness. This proves the claim for the Monster lattice.

Choose a null basis vector $\gamma$ with $k=(\beta,\gamma)\in R^\times$, and in the momentum-$\beta$ space use the polynomial alphabet
\[
 H(z)=1+\sum_{j\ge1}h_j z^j
      =\exp\left(\sum_{j\ge1}\gamma(-j)z^j/j\right).
\]
The coefficients are integral by the lattice construction. Suppress the vector $e^\beta$ after each polynomial in them. On these polynomials $L(i)$ for $i>0$ acts by a derivation with
\[
 L(i)H(z)=z^i(k+z\partial_z)H(z).
\]
Indeed commuting through $\gamma(-j)$ gives $j\gamma(i-j)$, with the zero mode acting by $k$ and every positive mode commuting to the right since $\gamma$ is null. Thus $U(f)$ on this alphabet replaces $H(z)$ by $(f(z)/z)^k H(f(z))$.

Set $\psi(z)=zH(z)^{1/k}$. All its coefficients are integral at $p$, since $1/k\in\Z_{(p)}$, and its compositional inverse also has integral coefficients. The substitution on the alphabet simply sends $\psi$ to $\psi\circ f$. Lift each $v\in L_{1+mn}$ by
\[
                  v\ \longmapsto\
                 \big(U(\psi^{-1})v\big)e^\beta ,
\]
where $U$ in this formula acts on the Monster factor and the polynomial coefficients in $h_j$ act on the lattice factor. Each increase of oscillator weight equals the decrease of Monster weight, so this is a finite expression in weight one. Under the diagonal action the operator becomes
$U(f)U((\psi\circ f)^{-1})=U(\psi^{-1})$.
Taking infinitesimals gives all the required primary equations.

Lift at $-\beta$ with the same null direction. Only the constant terms of the two polynomials pair, since the oscillators are mutually orthogonal on the null line. Hence the lifts pair by the original perfect form, up to the unit pairing between the two ground vectors. The characteristic-zero no-ghost theorem \cite[Theorem~5.1]{Bor} gives the dimension of the entire quotient. Consequently every integral primary differs from a unique integral lift by a vector in the radical, by pairing with the opposite lifts. All maps commute with the Monster.
\end{proof}

For example, on divided translates of a primary of weight $d$, put $g=\psi^{-1}$. The coefficient carrying the translate of order $a$ to that of order $j$ is
$[z^a]g'(z)^d g(z)^j$.
The test \texttt{transversal} obtains these coefficients by Lagrange inversion and checks the primary equations directly. The unit condition concerns the choice of null direction. At $d=2$, the coefficient from order one to zero is $-4h_1/k$ and that from two to one is $-5h_1/k$. A direction with nonunit $k$ need not work even in these low degrees.

\subsection{Which primes must be kept?}\label{sec:base}
We work with base changes of $M_\Z$. Over a domain one may take finite projective lattices (projective over the coefficient ring), or finite-rank torsion-free modules with torsion removed after tensor and exterior powers. The qualification matters in the generality of \cite[Definition 2.1]{CU}. For algebraically independent $x,y$ in $\C$, let $I=(x,y)$ in $\Q[x,y]$. Then $x\otimes y-y\otimes x$ in $I\otimes I$ is nonzero modulo $I$ and killed by $x$. The actual grades, summands and constructions from them lie in the projective convention.

\lead{Positive tests.}
In Lemma~\ref{lem:Reiner} retain only group primes which are nonunits of $R$. Indeed first pull back to the grade algebra over $\Z$ with the other group primes inverted. Chinese remaindering and regular splitting there use only noninverted primes, and bounded-rank finiteness follows by spanning each lattice by finitely many integral orbits before localization. If no group primes remain use ordinary traces. For two rationally isomorphic lattices clear denominators in the isomorphism and use the same fibre product as in that lemma, with cokernel order prime to $|G|$. Thus the assertion applies to every $G$, independently of the Adams closure.

\begin{lem}\label{lem:valuation}
Let $R\subset\C$ be a unital subring, $p$ a nonunit of $R$, and $G$ finite. Prescribe any complex species of the split ring of finitely generated $\Z_p[G]$-lattices. There exists a species on $\Rep^\natural_R(G)$ with the prescribed values on all the grades, using the base changes of $M_\Z$. This holds with either convention in Section~\ref{sec:base}.
\end{lem}
\begin{proof}
Embed $R$ and $\Z_p$ into a common valuation ring $S$ of residue characteristic $p$ with algebraically closed fraction field. Indeed $R\otimes_\Z\Z_p$ is flat over both factors and nonzero modulo $p$. Take a minimal prime inside a prime above $p$. Every nonzero element of either factor is regular, hence avoids the minimal prime. Dominate the resulting local domain at the chosen prime and extend the valuation to an algebraic closure. By integrality $S$ contains the rings $A_f$ of integers in the finite unramified extensions of $\Q_p$.

In the directed union $B$ of complexified split lattice rings over the $A_f$, scalar extension is injective by restriction of scalars. This union is integral over the first ring, since the Galois invariants at each stage descend by summing conjugates and dividing by their number. Hence the character extends to $B$ by lying over.

Inside the split ring over $S$, $B$ embeds and contains every summand of each of its actual scalar extensions. For a finite list take the endomorphism algebra of its sum over $A_f$. Formation commutes with flat extension. After a finite unramified extension the residual semisimple quotient is a product of split matrix algebras. Its radical kernel remains nilpotent under residue extension. Lift diagonal matrix idempotents through this kernel and then by completeness. The same matrix sizes apply over $S$ since invertibility lifts in a finite free algebra over a local ring by the determinant of multiplication. The primitive corners stay local and distinct blocks give different types. Every idempotent is conjugate to a sum of these primitive idempotents. This holds in the matrix quotient, units lift, and for $e,e'$ equal modulo the radical the conjugating unit is $e'e+(1-e')(1-e)$.

Even stabilization by modules of finite rank preserves these multiplicities. For a primitive summand $D$ with local endomorphism ring $E$ use
\[
       \Hom(D,X)/\{u:vu\in\operatorname{rad} E\text{ for all }v:X\to D\}.
\]
Its dimension over the residue division ring is additive and counts copies of $D$, since a surviving map splits off a copy and rank bounds the process.

Take the image of scalar extension to $S$ inside the generic fibre. This preserves sums and tensor products with the torsion convention since torsion-free modules over $S$ are flat. On grade summands it lands in $B$ by the preceding comparison, and stays there under tensor and exterior powers of projectives by base change. Adams operations are additive on differences. Thus the character pulls back to the required subring.
\end{proof}

\begin{thm}\label{thm:base}
Let $R$ be a subring of $\C$. For cyclic groups in Theorem~\ref{thm:allcyc}, retain the tests $\cl{8E},\cl{9B},\cl{25A}$ precisely when $2,3,5$, respectively, are nonunits of $R$. Every species gives a finite-level Hauptmodul if and only if the group avoids all retained tests. For the four-groups of Theorem~\ref{thm:v4} retain the negative rows exactly when two is a nonunit.
\end{thm}
\begin{proof}
Keep the positive tests above. At a retained prime each negative witness on the full local ring, including one obtained by reduction, pulls back by Lemma~\ref{lem:valuation} after restriction to the witness group.
\end{proof}

\section{When cyclic measurements are ordinary traces}\label{sec:urano}

Vanishing of odd Tate cohomology and the genus-zero condition pose different questions. A version of the vanishing statement stable under passage to subgroups admits a particularly short answer. It also singles out when one can dispense entirely with new functions, requiring the ordinary trace to come from the subgroup being tested.

\begin{thm}\label{thm:inherited}
Let $C\le\M$ be cyclic. The following conditions are equivalent.
\begin{enumerate}
\item No element of $C$ belongs to
\[
         \cl{2B},\quad\cl{3B},\quad\cl{5B},\quad\cl{7B},\quad\cl{13B}.
\]
\item For each prime $p\mid |C|$ the restriction of every $L_n$ to the Sylow $p$-subgroup is a permutation lattice over $\Z_p$.
\item For every subgroup $D\le C$ and every $n$ one has $\widehat H^1(D,L_n)=0$.
\item For every $D\le C$ and every integral Moonshine species on $D$ there is a \emph{single} $d\in D$ giving the species values on all grades by ordinary trace.
\end{enumerate}
Condition (4) is unchanged if required for every unital subring of $\C$ and the base-changed form. There are $60$ conjugacy classes of cyclic subgroups with these properties. Eleven have non-square-free order.
\end{thm}

\begin{proof}
For (1) implies (2) first take a Sylow subgroup of prime order. For $p=2$ use Lemma~\ref{lem:sign}. For odd $p$ use the prime-order vanishing theorem of modular Moonshine \cite[Theorem 4.7]{BR}, \cite[Theorem 4.1]{B3}, with the integral hypotheses checked in Theorem~\ref{thm:un} and Lemma~\ref{lem:transversechart}. This includes $\cl{3C}$. On restriction to a cyclic group of order $p$ the three indecomposable local lattices are the unit, the regular lattice and the augmentation ideal. To recall the proof, project to the rational trivial and cyclotomic components. Each projected lattice is free over its integer ring. The common quotient identifying their residues is killed by $\zeta_p-1$ on the cyclotomic side and $p$ on the trivial side. After basis changes the pairs with equal residues are regular, by evaluation at $1,\zeta_p$, and each unused cyclotomic coordinate is the augmentation ideal. The latter contributes one dimension to first cohomology by the augmentation sequence. Thus it is absent.

Here is the whole further power-map check. The entries on the right are the types of the subgroup of prime order, given by a generator, with no distinction between inverse generators.
\[
\begin{array}{ll}
\text{class of a generator of order }p^a,\ a\ge2&\text{prime type}\\ \hline
4B,\ 8C&2A\\
4A,4C,4D,\ 8A,8B,8D,8E,8F,\ 16A,16B,16C,\ 32A,32B &2B\\
9A,9B,\ 27A,27B &3B\\
25A&5B
\end{array}
\]
Use the ordinary power maps in \cite{CT}. Only the first row needs work.

For clarity we give a direct permutation proof for that row which does not need the order-sixteen analysis. On the two sides of the rotation comparison take $g=j\pi$ or $j\sigma$ respectively, with
\[
 \pi=(0\,\infty)(1\,7)(2\,4\,8\,3)(5\,6\,9\,10),
 \qquad \sigma=(0\,1\,\infty\,7)(2\,6\,4\,9\,8\,10\,3\,5).
\]
These preserve the code, $\sigma^2=\pi$ and $\pi^2=x$. On the Monster side these choices have the asserted types by the table. On the lattice side the action on partition and momentum labels is monomial with signs. A label has a stabilizer either contained in $\langle g^2\rangle$, acting without signs, or containing $g$. In the latter case the oscillator degree is even, and on each even site cycle the squared lengths of the components of the momentum are equal. Tripling makes each component integral in $A_2$, so its total half norm is even as well. The sign is positive. Transporting signs on orbits gives a permutation basis.

Work over $\Z_2[\omega]$. The rotation invariants on the lattice side are a summand of this permutation lattice. The two nontrivial rotation spaces on the Monster side give an induced lattice from $\langle g^2\rangle$. Its inducing module is a summand of the restriction of $L_n$ to that group. For $g=j\pi$ the restriction is permutation by the case $\cl{2A}$. For $g=j\sigma$ use the case $\cl{4B}$ just proved, since $\pi$ is also of that Monster type. For a $p$-group transitive permutation lattices over a complete local coefficient ring of residue characteristic $p$ are indecomposable by their fixed dimension one on reduction. Hence the rotation invariants and the inducing module are permutation by Krull--Schmidt. Lemma~\ref{lem:comp} and descent by restriction of scalars give (2).

For (2) implies (3) use restriction to a Sylow subgroup and corestriction, separately at each prime. Cohomology commutes with the flat extension to $\Z_p$ and in degree one vanishes on permutation lattices by Shapiro's lemma. Conversely a prime-order element in the excluded list has negative trace, as follows from the first ordinary coefficients \cite{Bor,CT}.
\[
\begin{array}{c|rrrrr}
 &2B&3B&5B&7B&13B\\\hline
 n&3&3&4&4&2\\
 \Tr(g\mid L_n)&-2048&-76&-30&-5&-1
\end{array}
\]
In the three-type description this forces an augmentation summand and contradicts (3).

For (2) implies (4) write $D=P\times J$ with $P$ the Sylow subgroup at the chosen prime. Over an unramified splitting extension for $J$, each character summand of the grade is a permutation lattice for $P$, again by Krull--Schmidt. The algebra generated by these modules over $\C$ is contained in the tensor product of the permutation ring on $P$ and the group algebra of the character group of $J$. More precisely the external tensor products of the transitive classes and the lines form a ring with these multiplication rules, and are linearly independent by the same indecomposability. Its separating characters are fixed-point counts at subgroups of $P$ and evaluations at elements of $J$. Indeed the fixed-point matrix on transitive sets is triangular with nonzero diagonal, and on $J$ one has finite Fourier inversion using compatible lifts of roots of unity. Since $P$ is cyclic the fixed-point count is an ordinary trace at a generator of the testing subgroup. Extension of coefficients is injective after complexification by restriction of scalars. Thus Lemma~\ref{lem:Reiner} gives precisely the assertion, including simultaneous agreement on the grades. For the trivial group the claim is immediate. A species over a larger ring pulls back on the algebra of the actual grades over $\Z$.

Finally for an excluded prime-order group use total Tate dimension, the rule taking values $1,0,1$ on the unit, regular and augmentation ideal. It is multiplicative since the augmentation ideal squares to the unit modulo regular lattices by the cyclic resolution. It is nonnegative in the displayed weight so cannot be a trace at a nonidentity element. For odd $p$ its value there is strictly below the rank since the augmentation ideal has rank $p-1$. At two use Lemma~\ref{lem:sign} and $2048<21493760$. Thus (4) also forces (1).

For the count group the ordinary positions into orbits of powering by units modulo the order and discard those whose power sets meet positions $3,5,12,20,46$ of \cite{CT}. The surviving non-square-free generator classes in library order notation are
\[
  4B,\ 8C,\ 12C,\ 20B,\ 28A,\ 40A,\ 52A,\ 60A,\ 68A,\ 84A,\ 104A .
\]
\end{proof}

\begin{cor}\label{cor:urano}
For a self-dual graded Monster-stable integral form, Urano's Conjecture 5.11 \cite{Urano} holds. In fact it suffices for each prime-order power of $g$ to be Fricke. More generally, if a subgroup $G\le \M$ has cyclic Sylow subgroups and avoids the five listed prime classes, then $\widehat H^1(H,L_n)=0$ for every $H\le G$ in every weight.
\end{cor}
\begin{proof}
The five classes are non-Fricke \cite[Appendix A]{DGO}. One can see this from the absence of exponential growth at zero of their normalized eta quotients. Apply the theorem, and for the last assertion use the same Sylow restriction argument.
\end{proof}

Carnahan \cite[\S6]{Proc} announced the vanishing under the all-powers hypothesis for square-free order. The condition on \emph{all subgroups} in the equivalence matters. The generator of a $\cl{4A}$ subgroup has vanishing first cohomology while its square does not in weight three. Indeed the only nonfree terms at odd weights in Section~\ref{sec:four} are $C_A$, the syzygy of the sign, with first cohomology the degree-zero Tate group of the sign, which is zero. At even weights the terms are permutation. Urano's $\cl{8A}$ example \cite[Theorem 5.10]{Urano} already disproves vanishing for all Fricke elements without the condition on powers.

\section{A single weight detects cyclic first cohomology}\label{sec:detect}

The subgroup condition in Theorem~\ref{thm:inherited} can now be removed and the resulting change described exactly. We mean the cohomology of the whole cyclic group here. A vanishing answer need not persist on passing to its proper subgroups.

\begin{thm}\label{thm:detect3}
For $C\le\M$ cyclic, the following are equivalent.
\begin{enumerate}
\item $\widehat H^1(C,L_n)=0$ for every weight $n$.
\item $\widehat H^1(C,L_3)=0$.
\item Every nontrivial Sylow subgroup of $C$ is generated either by a Fricke element of prime order or by an element of one of the four classes
\[
                           \cl{4A},\quad\cl{4B},\quad\cl{8B},\quad\cl{8C}.
\]
\end{enumerate}
There are $74$ such classes of cyclic subgroups. In particular the hereditary answer changes in exactly $14$ cases. Weight two alone is insufficient.
\end{thm}

We give the proof in steps. We write $H^1$ for the ordinary first cohomology, equal to the first Tate group. If $C=P\times\langle h\rangle$ with $P$ its Sylow $p$-subgroup, the $p$-part is $H^1(P,X)$ with $X=(L_n\otimes\Z_p)^h$, by prime-to-$p$ averaging. All the cohomology groups considered in a single weight are finite.

\subsection{Sufficiency.}
The prime cases and $\cl{4B},\cl{8C}$ follow from Theorem~\ref{thm:inherited}. For $\cl{4A}$ use the last paragraph of Section~\ref{sec:urano}. For $\cl{8B}$ use the inflated lattice of Section~\ref{sec:two}, with generator $a$ on that lattice. Since the square of the generator of $P$ is in $\cl{4A}$, $a^2$ acts by $(-1)^n$. In odd weights $L_n$ is stably the syzygy of an inflated lattice without invariants. Its first cohomology is zero by dimension shifting. In even weights $a$ acts as an involution, and its trace equals the dimension after its Tate operation, since $T_{\cl{8B}}=K_8$ and the preceding operation at $a^2$ changes nothing. Thus there are no sign lines in its integral involution decomposition and the lattice is permutation. This proves (3) implies (1), and (1) implies (2) immediately.

\subsection{The ordinary trace calculation.}
As in \cite[Corollary 5.8 and Theorem 5.10]{Urano}, ordinary traces can prove nonvanishing. Here is the exact calculation in a form that also states its limitation. For $|P|=p^a$, put $r_j=\dim_\Q (L_3\otimes\Q)^{C^{p^j}}$ for $0\le j\le a$. The difference of the $p$-lengths of the two Tate groups in degrees zero and one is
\begin{equation}\label{eq:herbrand}
             a r_0-\sum_{j=1}^a (r_j-r_{j-1})/\varphi(p^j).
\end{equation}
Indeed the difference is additive and zero on finite modules, by cyclic periodicity and the kernel and image formulas. Thus it depends only on the rational representation over $\Q_p$. A trivial summand contributes $a$. Each nontrivial cyclotomic summand contributes $-1$, by quotienting the cyclotomic integers by $1-\zeta_{p^j}$. This proves~\eqref{eq:herbrand}. Equivalently sum the traces of $x\in C$ with $p$-part of order $p^e>1$ with multiplier $(e+1/(p-1))/|C|$. This follows by expanding the subgroup averages.

Here are reproducible instructions for the small table check. For each of the 194 class positions propagate powers modulo the order, beginning with power one and following prime power maps in \cite{CT}. Keep the smallest position in each orbit of powers by units. Flag (3) using the list of five prime exceptions in Theorem~\ref{thm:inherited} and positions $7,8,22,23$ for the four higher orders. For $r_j$ average the character $1+196883+21296876$ over powers divisible by $p^j$. Of the 172 rows, 74 are flagged and 77 have a strictly negative value of~\eqref{eq:herbrand} for at least one prime. The two sets are disjoint. The remaining 21 positions are
\[
\begin{gathered}
 12,20,31,46,52,53,66,71,103,113,156,\\
 27,59,114,116,134,\qquad 91,92,146,\qquad 88,142 .
\end{gathered}
\]
We exhibit first cohomology in weight three in each of these cases. This is where the action on individual Tate groups, as opposed to the alternating length, is important.

\subsection{The low weights of the odd-prime comparison.}
Let $b$ generate the order-$p$ subgroup of $P$, of class $\cl{pB}$ with $p$ odd. Write $W=\widehat H^1(b,L_2)$ and $d=\dim W=24/(p-1)$. As modules over $\F_p$ with the action of $C_\M(b)$, Proposition~\ref{prop:ext} gives
\[
\begin{array}{c|cc}
 & \widehat H^0(b,-)& \widehat H^1(b,-)\\\hline
 L_2&\bigwedge^2 W&W\\
 L_3&W\otimes W&\bigwedge^3 W\oplus W^{\oplus\epsilon}
\end{array}
\quad
\epsilon=\begin{cases}0&p=3,\\1&p>3.\end{cases}
\]
Indeed the ground line has a perfect form by the cup pairing on the orthogonal $S$, hence its square is trivial. It suffices to verify the formulas on $C_\M(b,\sigma)$ since the normal $p$-group acts trivially and this centralizer maps onto the quotient. In odd Tate parity the extra mode of frequency $3/2$ is present just when $p\ne3$. The module $W$ is symplectic by the cup product into $\widehat H^2(b,\Z)=\F_p$ and the perfect symmetric pairing on $L_2$. For nondegeneracy apply the total Tate tensor isomorphism to evaluation and coevaluation and use the duality identities.

Suppose first $|P|=p$. Put $m=|h|$ and $t_k=\Tr(h^k\mid W)$, using Brauer traces. The cyclic prime-order Euler trace identity for each $h$-eigenspace gives
\begin{align*}
 \Tr(bh^k\mid L_2)&=(t_k^2-t_{2k})/2-t_k,\\
 \Tr(bh^k\mid L_3)&=t_k^2-(t_k^3-3t_kt_{2k}+2t_{3k})/6-\epsilon t_k .
\end{align*}
Here are the eleven cases in the first line of positions. The fourth column gives the exponents of the eigenvalues in a primitive $m$-th root, with repetitions indicated by superscripts. The last column counts the triples of distinct indices of sum zero modulo $m$, plus $\epsilon$ times the number of zero exponents.
\[
\begin{array}{r|rr|l|r}
 \text{position}&p&m& W&\dim H^1(P,X)\\\hline
 12&5&1&0^6&26\\
 20&7&1&0^4&8\\
 31&5&2&0^4,1^2&12\\
 46&13&1&0^2&2\\
 52&5&3&1^3,2^3&2\\
 53&5&3&0^2,1^2,2^2&10\\
 66&5&4&0^2,1^2,3^2&10\\
 71&7&3&0^2,1,2&4\\
 103&3&10&1,2^2,3,4^2,6^2,7,8^2,9&16\\
 113&5&7&1,2,3,4,5,6&2\\
 156&5&12&1,4,5,7,8,11&2
\end{array}
\]
For an elementary check partition the residues into orbits under multiplication by $-1,p$. Take unions with repetition of total size $d$, using even multiplicities on singleton orbits. In row order this leaves $1,1,4,1,4,4,10,3,30,2,40$ possibilities. Test the two trace equations at $0\le k<m$ modulo $241$, or $337$ when $m=7$, taking the least positive residue of order $m$ for the root. For $bh^k$ use the power congruent to $1$ modulo $p$ and $k$ modulo $m$ of the row generator. Only the displayed list survives in each row. Reduction here is a necessary test and existence is automatic from the module. The positive last column proves the required nonvanishing.

\subsection{Detection by transfer.}
Write $Q=P/\langle b\rangle$ and $g$ for a generator of $P$. The image of $H^1(P,X)$ in $H^1(b,X)$ contains the image of the norm of $Q$, by restriction after corestriction. Thus a single free $\F_p[Q]$ block in $H^1(b,L_3)$ on which $h$ acts trivially suffices. We may extend the residue field to count these blocks since kernels and ranks are preserved.

At the five positions $27,59,114,116,134$ the Sylow three-generator belongs to $\cl{9A}$. On $W$ it gives six copies of $J_2$. By the calculation in Section~\ref{sec:nine}, the eigenvalue exponents of $h$ on their multiplicity space are respectively
\[
 (0^6),\quad (0^4,1^2),\quad (0^2,1^2,3^2),\quad
 (0^2,1,2^2,3),\quad(0^2,1,2,3,4)
\]
modulo $1,2,4,4,5$. In the exterior cube each triple of distinct blocks contributes their tensor product. Over $\F_3$ one has $J_2^{\otimes3}=J_2\oplus J_3^2$ by the recurrence of Section~\ref{sec:square}. The triples with trivial product give $40,16,16,8,8$ free blocks respectively.

At the positions $91,92,146$ the element $g$ has order $27$ and $g^3$ is in $\cl{9B}$. On $W$ the blocks for $g$ are $J_8,J_4$. Indeed a block of size $3u+v$, $0\le v<3$, gives $v$ blocks of size $u+1$ and $3-v$ of size $u$ on cubing, ignoring zeros. The two blocks of size three in Lemma~\ref{lem:jordan} require one of size eight since two of size seven are too large. The remaining $2,1,1$ come from size four. In the last case $h$ is an involution and acts positively on $J_8$. Its trace $t$ lies in $\{\pm12,\pm4\}$ by decomposing into eigenspaces, and $(t^2-12)/2-t=-2$ from the class of $bh$, so $t=4$. Now $\bigwedge^3 J_8$ contains a free block. In the basis in which the generator lowers subscripts by one after subtracting the identity, the coefficient from $(1,5,8)$ to $(1,2,3)$ in the norm is
\[
            \sum_{k=0}^8\left(\binom k3\binom k5-\binom k6\binom k2\right)
                  \equiv1\pmod 3 .
\]

At position $88$, $g$ has order $25$. In $\bigwedge^3(J_4\oplus J_2)$ the summand $\bigwedge^2 J_4\otimes J_2$ contains a free block. Indeed $\bigwedge^2 J_4$ is stably the trivial module by the augmentation calculation, and its dimension is six.

\subsection{The last group and the role of integral glue.}
The preceding norm test on weight three does not work at position $142$, class $\cl{50A}$. Here $g$ has order $25$ and $h$ is an involution. The blocks of $W$ are $J_4,J_2$, with signs $+,-$ respectively. Indeed $(t^2-6)/2-t=-3$ from $\Tr(bh\mid L_2)$, and $t\in\{\pm6,\pm2\}$. Taking $h$-invariants in the low-weight calculation gives
\[
 \widehat H^1(b,X)=J_4^3,\qquad
 \widehat H^0(b,X)=J_1^2\oplus J_3\oplus J_5^3.
\]
For example $\bigwedge^3 J_4=J_4$ by duality, $J_4\otimes J_4$ is stably one, and $J_2\otimes J_2=J_1\oplus J_3$.

Suppose $H^1(P,X)=0$. Then $H^1(Q,U)=0$ for $U=X^b$ by inflation, so $U$ is a permutation lattice for $Q$ by the prime-order classification. As in Lemma~\ref{lem:c9}, the glue $Z=X/(U+\ker N_b)$ has embeddings into $U/5U$ and into $(\ker N_b)/(1-b)(\ker N_b)$ with cokernels $\widehat H^0(b,X)$ and $\widehat H^1(b,X)$, respectively. The latter ambient module is free for $Q$, since the cyclotomic lattice is free over $\Z_5[\zeta_{25}]$. Thus $Z$ is a sum of free modules and three copies of $J_1$, by taking a projective cover of $J_4^3$.

But quotienting a sum of $J_1$ and $J_5$ by such a submodule can produce only $J_1,J_4,J_5$. Split off its free summands first, by self-injectivity of the group algebra. What remains is a subspace in the socle. Choose a basis adapted to the projection to the trivial summands. Remove the components in the free socles of the independent projections by maps from trivial summands to the socles. The rest just removes socles of some free coordinates. This proves the assertion and contradicts the $J_3$ in the degree-zero group.

This finishes (2) implies (3). To see why weight two alone is insufficient, take $\cl{9A}$. In that grade $\widehat H^1(b,L_2)$ has only $J_2$ blocks. The table in Lemma~\ref{lem:c9} precludes the only type $C_0$ there with nonzero first cohomology for the whole group, since $C_0$ would contribute a $J_3$. Indeed $O_0$ contributes $\widehat H^0(P,I_{\bar P})=0$ by dimension shifting. This proves Theorem~\ref{thm:detect3}.

The theorem separates three questions. There are $60$ cyclic types on which all subgroups have vanishing first cohomology, $74$ with vanishing on the whole group, and $155$ giving genus zero for all integral species. The first two conditions admit a uniform test in low weights. The genus-zero decision uses additional information on the multiplication of lattice classes and on the growth of their series.

\section{The decomposition question at six}\label{sec:six}
We separate two questions in \cite[Proposition 6.14 and Conjecture 6.16]{CU}, using the numbering and wording of the second arXiv version. One is about an additive function of an isomorphism class, the other about the possible displays of a lattice as a sum of indecomposables. The relation below already occurs over $\Z_{(p)}\cap\Z_{(q)}$ in \cite[\S6.2, p.~21 of the PDF]{UranoD}. For $p=2,q=3$ the corner of rank $p+q-1$ in Table~9 has value $-1$ for the primitive trace and its three variants. Theorem~6.13 there gives the decomposition avoiding this corner and the resulting traces in the case of interest. Square-free modularity was announced in \cite[\S6]{Proc}. We give a direct argument over $\Z$ and determine all multiplicity lists, including those containing the corner. We claim no priority for the relation or for the disappearance of the extra evaluation.

Inflate $A=\Z[C_2]$ and $B=\Z[C_3]$ to $C_6$, put $D=\Z[C_6]$, and put $J=\ker(\epsilon_A-\epsilon_B:A\oplus B\to\Z)$. If $u,v$ are the orbit sums, $(-u,-v)$ splits this map. Hence
\begin{equation}\label{eq:six}
                         J\oplus\Z\simeq A\oplus B .
\end{equation}
The three rational constituents of $J$ have conductors $1,2,3$ and multiplicity one. A nontrivial decomposition would make at least one individual projector integral. Applied to a pair of orbit representatives, the three projectors give $(u/2,v/3)$ and the two separate remainders after subtracting these averages. None is integral. Thus $J$ is the indecomposable of type $\Gamma(1,2,3)$.

\roomforstatement
\begin{prop}\label{prop:six}
Fix $g$ in class $\cl{6A}$. In one grade write $h_j=\Tr(g^{6/j}\mid L_n)$. Set
\[
   a=h_6,\qquad b=(h_3-a)/2,\qquad c=(h_2-a)/3,\qquad
   d=(h_1-a-2b-3c)/6 .
\]
The possible ordered lists of multiplicities for $(\Z,A,B,J,D)$ are precisely
\[
                     (a+t,b-t,c-t,t,d),\qquad
                     0\le t\le\min(b,c),\quad t\in\Z .
\]
There are no other indecomposable types. In weight two the list starts at $(79,352,1431,0,31968)$, so all $353$ choices occur. The extra evaluation assigning $+1$ to $J$ and zero to $A,B$ is impossible in the split ring.
\end{prop}

\begin{proof}
Here is a direct classification for the particular lattices needed. The restrictions to both Sylow subgroups have only regular and trivial summands by modular Moonshine for $\cl{2A},\cl{3A}$. The property is inherited by summands (use local Krull--Schmidt). Write $r_i$ for the multiplicities at cyclotomic conductors $i=1,2,3,6$. Project onto the rational components. Each projected lattice is free over its cyclotomic ring, either $\Z$ or the Eisenstein integers. The original lattice embeds in this direct sum with surjective projections, and only the primes two and three can occur in the quotient.

At two, separate the odd action. The pairs to glue are $(1,2)$ over $\Z_2$ and $(3,6)$ over the unramified quadratic ring. In either pair a subdirect product identifies a quotient of one side with a quotient of the other, by projecting modulo the one-side intersections. The common quotient is killed by two since the involution acts with opposite signs. Its dimension counts the regular summands over the local coefficient ring. Indeed after choices of bases each identified pair is the regular lattice, described by equality of residues, with all leftover coordinates split. No sign summands are allowed. Hence the quotient on the higher side is the whole residue space. At three, separate the signs. The pairs $(1,3),(2,6)$ have common quotient over $\F_3$ since the primitive cube root must act trivially on it. Each joined pair is the regular lattice by the map evaluating a polynomial at $1,\zeta_3$ (the image consists of pairs with equal residues, by subtracting a constant and dividing by $X-1$). Again no higher-side coordinate can be left over.

These local basis choices can be achieved simultaneously on the projected lattices. Only the residue changes matter, and elementary matrices lift by the Chinese remainder theorem. The required determinants lift too, by $\{\pm1\}$ for $\Z$ and by the six units for the Eisenstein ring, mapping onto $\F_4^\times\times\F_3^\times$. Thus the four multiplicities determine the lattice, and the only inequalities are
\[
                       r_1\ge r_2,r_3,\qquad r_2,r_3\ge r_6.
\]
Cutting the diagram at each positive integer height gives lower ideals in the divisibility order. The five nonempty lower ideals are realized by the five lattices listed, all indecomposable (for $D$ the residue joins connect all four components). Hence the list is exhaustive. Taking traces gives the stated parametrization with lower bound $\max(0,-a)$, and every nonnegative choice works by the same classification. Equation~\eqref{eq:six} excludes the extra evaluation.

We include a positivity check which removes the lower-bound qualification. Put $X=(\eta(\tau)\eta(2\tau)/(\eta(3\tau)\eta(6\tau)))^4$. Then
\[
                       T_{\cl{6A}}=X+4+81/X .
\]
Indeed $X$ has trivial character on $\Gamma_0(6)$, with simple poles at denominators $6,3$ and simple zeros at $1,2$ by the eta criterion. The involution $W_2$ preserves its divisor and fixes a point of $\HH$ (use $\left(\begin{smallmatrix}2&-1\\6&-2\end{smallmatrix}\right)$), so fixes $X$. The Fricke involution sends $X$ to $81/X$ by inversion. This gives the normalized principal part for the group $6+$ of \cite[Appendix A]{DGO}.

Let $B_j=[q^j](qX)^{-1}$. These count partitions with parts prime to three, four colours on odd parts and eight on even parts. Also $|[q^j]qX|\le B_j$. For $j\ge1$ we have $B_j\le 7 B_{j-1}$. In a fixed ordering remove one smallest part if it is one, using four labels to reverse the operation. If the smallest part $k$ is $2\bmod3$, reduce it by one. It becomes uniquely smallest and the colour change costs at most two labels. If $k\equiv1\bmod3$ and $k>1$, replace it by $k-2$ of the same colour and a fixed unit. This is reversible since $k-2$ is then the unique smallest nonunit. Thus $81B_{n-2}> B_n$ for $n\ge2$, proving positivity in all those grades. Grades zero and one are immediate.
\end{proof}

Consequently a choice \emph{without} $J$ exists in every grade, while universal absence even as a direct summand fails. The values on the grades in the split ring are just ordinary traces, since $A^2=2A$, $B^2=3B$ and $AB=D$.
\parttop{IV}{Asymptotic freeness}{Integral freeness for the full Monster}{The norm method of Part~\hyperref[part:I]{I} supplies the starting estimate. The passage from positive density to density one requires a pointwise argument at the prime two. The conclusion applies simultaneously to all subgroups by restriction.}

\section{Uniform integral free summands for the whole Monster}\label{sec:pack}

The lattice-orbifold argument saw the regular module in independent oscillator factors. We now dispense with a choice of orbifold. There is a cost in the strength of the conclusion.

We distinguish this assertion from the ordinary distribution problem studied in \cite{DGO,Larson,AB}. In particular \cite[pp.~3--4 and proof of Theorem 1.3]{Larson} already uses the language of a free part and identifies the role of $\cl{2A}$. That calculation takes the minimum of the ordinary irreducible multiplicities divided by their degrees. It measures the regular copies permitted by the complex character. The decompositions below are equivariantly split on the prescribed integral lattice itself. Even the two lattices $\Z[C_2]$ and the direct sum of a positive and a negative line have the same ordinary character and different free ranks, as reduction modulo two shows.

\begin{thm}\label{thm:uniform}
There is a constant $c>0$ such that for every sufficiently large $N$ the lattice $L_N$ has a split free $\Z[\M]$-summand of rank at least $c\,d_N$ over $\Z$. In particular the same proportion works simultaneously by restriction to every subgroup, and after every base extension.
\end{thm}

We give the argument in detail. In particular, obtaining a bound in every grade requires some care in characteristics two and three. No positivity of a modular Hermitian form is used.

\subsection{Coefficient estimates used below.}\label{sec:estimates}
For the pointwise estimates we give details of the required accuracy. These estimates also follow from Moonshine coefficient formulas \cite[\S8]{DGO}. For $h\to\infty$ we use
\begin{equation}\label{eq:coeff}
 d_{1+h}=\frac{e^{4\pi\sqrt h}}{\sqrt2\, h^{3/4}}\big(1+O(h^{-1/2})\big),
\qquad |\Tr(g\mid L_{1+h})|\ll e^{(4\pi-\epsilon)\sqrt h}\quad(g\ne1).
\end{equation}
For the first estimate use Fourier inversion for $J=j-744$ on $\tau=x+i/\sqrt h$ with $|x|\le 1/2$. For $|x|\le1/(2\sqrt h)$ inversion replaces $J(\tau)$ by $\exp(2\pi i/\tau)+O(1)$. Outside this interval all translates under the modular group have height at most $4\sqrt h/5$ for large $h$, directly from the bottom row. On putting $x=t h^{-3/4}$ in the main integral and using symmetry, the integrand after removing $e^{4\pi\sqrt h}$ is
\[
 e^{-2\pi t^2/(1+t^2/\sqrt h)}
        \cos\left(\frac{2\pi t^3 h^{-1/4}}{1+t^2/\sqrt h}\right).
\]
Its difference from $e^{-2\pi t^2}$ is bounded by $C h^{-1/2}(t^4+t^6)e^{-c t^2}$ on that interval. Integration gives the estimate.

For the other traces let $\Gamma$ be the Hauptmodul group. The proof of the area bound in Section~\ref{sec:klein} gives $|c|\ge1$ for nonzero lower left entries. The minimum is achieved by discreteness after left and right translations reducing the two diagonal entries modulo $c$. If it were one, conjugating by a real translation would give a group containing both $T$ and $\left(\begin{smallmatrix}1&0\\-1&1\end{smallmatrix}\right)$, by conjugating $T$ by an element with $c=1$ and upper left entry zero. Thus $T_g$ would be a phased translate of $J$, by its sole simple pole and its normalization. Its trace in weight two would have absolute value $d_2$, forcing $g$ to act as a scalar, impossible by faithfulness and the trivial centre. So $|c|\ge C>1$ whenever $c\ne0$. The only pole is the orbit of infinity, where the growth is bounded by a constant times the exponential of $2\pi$ times the translated height. Thus on the same line the function is $O(\exp(2\pi\sqrt h/C^2))$, proving the saving.

\subsection{A contraction with a fixed total shift.}
Fix a prime $p\mid |\M|$, work in $V=M_\Z\otimes k$, $k=\F_p$, and put $G=\M$. For homogeneous $u$ of weight $a$ write
\[
 u[s]=u_{a-1-s},
 \qquad
 [u[s],v[t]]=\sum_{j\ge0}\binom{a-1-s}j (u_jv)[s+t].
\]
Thus the bracketed argument is the change in weight. The commutator formula holds integrally. The sum stops at $a+\mathrm{wt}(v)-1$. All calculations involving binomials below are made with integer-valued polynomials before reduction, including at negative arguments. For a state $u$ of weight zero we identify $u[0]$ with a scalar.

Take a fixed number $h$ of pairs of states $(a_i,b_i)$ of positive weights $(A_i,B_i)$, and put $k_i=A_i+B_i-1$, $D=\sum k_i$. Let $r_i$ be positive integers, $S_i=\sum_{j\le i}r_j$, $S_0=0$, and suppose $r_i-S_{i-1}\ge L>0$. On $V_n$ consider
\[
   b_1[-r_1]\cdots b_h[-r_h]\, a_h[r_h]\cdots a_1[r_1].
\]
Up to a sum of a bounded number of operators of rank at most $\max_{j\le n-L}d_j$ this is an operator-valued binomial polynomial of total degree at most $D$. The bound on the number depends only on the list of weights. Modulo terms of degree less than $D$ the polynomial equals
\begin{equation}\label{eq:top}
         \prod_{i=1}^h
          \binom{B_i-1+r_i}{k_i}(b_i)_{k_i}a_i
                       \quad\text{times the identity}.
\end{equation}
The scalar pairing in this formula means the coefficient of $\vac$.

To see this, start at the centre. After the inner pairs have been processed, a typical term between $b_i[-r_i]$ and $a_i[r_i]$ is a product of zero-shift modes. Give such a product cost equal to the sum of the weights of its states. Keep the sum of polynomial degree and cost bounded by $\sum_{j>i}k_j$. Move $a_i[r_i]$ left through this product by commutation. The direct term costs nothing extra. Each commutator with $u[0]$ replaces $a_i$ by $u_j a_i$ and removes $u$, losing at least one from the combined state weights, with a coefficient independent of the shifts. Weight-zero factors are already scalars. Commute $b_i[-r_i]$ past the resulting creation mode. The term acting in reverse order factors through weight $n+S_{i-1}-r_i$ and is charged to the stated rank error. A bracket adds polynomial degree at most $j$ and leaves weight $B_i+A_i'-1-j$, where $A_i'$ is the weight of the current creation state. The new degree plus cost is therefore at most $\sum_{j\ge i}k_j$. Equality at the end in degree alone requires that no zero-shift commutator was used and that every remaining state has weight zero. This proves~\eqref{eq:top}. All branching is bounded independently of the shifts.

Take $h\ge4$, $k_i=3$ for $i<h$, and $k_h=3$ if $p$ is odd, $4$ if $p=2$. We can extract the scalar product of contractions even with the restriction $S_h=S$ fixed. Vary $r_i$ by $t_i$ for $i<h$ and $r_h$ by $-\sum_{i<h}t_i$. Choose nonnegative $e_i$ of sum $k_h$. Take forward differences of orders $3+e_i$ in $t_i$ at zero. These kill all lower-degree terms, and on the top binomial product the scalar multiplier is
\[
                (-1)^{k_h}\prod_{i<h}\binom{3+e_i}3 .
\]
Indeed the top rational monomial calculation is exact after taking the differences over $\Z$. At two put all four extra differences on one variable, obtaining $35$. At three put all three on one variable, obtaining $-20$. At every larger prime put one on each of three variables, obtaining $-64$. Thus the multiplier is invertible in every case. This use of an unequal-weight pair at two avoids a parity obstruction to the ordinary equal-weight calculation.

\subsection{Separating the elements of the Monster.}
The action of $G$ on $V_2$ is faithful. The kernel of reduction in a finite subgroup of integral matrices is a $p$-group, as is seen by passing successively to congruence quotients. The action before reduction is faithful by simplicity and its character. Every linear form on $V_2$ is given by pairing with a state of weight two using mode three, since $L_1$ in the Virasoro action kills weight two and the lattice is perfect. Here and below the Virasoro operators are distinguished from the graded lattices by context.

Consequently the function $g\mapsto\mathbf1_{g=1}$ is a linear combination of products of functions $g\mapsto b_3(ga)$ in weight two. Indeed for each $g\ne1$ choose a matrix coefficient distinguishing it from $1$, subtract its value at $g$ and normalize at $1$, then multiply. The products can be taken of one common length, at least four. For instance, the constants are themselves linear combinations of matrix coefficients of length two by the invariant perfect pairing, and one may instead use the following exact padding at length one. The conformal vector has nonzero reduction, since its mode one acts by $n$ on $V_n$ and some $V_n$ with $p\nmid n$ is nonzero. It gives a fixed vector to pair with a linear form taking value one.

At two append a pair $(a,b)$ of weights $(3,2)$ with $b_4a=1$. It suffices to find a $b$ of weight two with $b_{-2}\vac\ne0$ modulo two, by adjunction. Over the residue extension in Lemma~\ref{lem:comp} take $X_s$ for any short $s$. The derivative has a nonzero term $s(-1)e^s$ since $s$ is primitive at two. Averaging over $b$ of order three in that lemma ensures this nonvanishing persists in the ambient module. It follows over the prime field by scalar extension. The additional matrix coefficient leaves the point indicator unchanged.

\subsection{A simultaneous embedding.}
Fix the resulting words and all finite differences. Let $K>0$ be a constant to be chosen and $L=\lceil K\sqrt N\rceil$. For instance set the initial $r_i=2^{i-1}(L+2D+1)$ and put $n=N-S_h$. Then $r_i-S_{i-1}\ge L$ throughout the difference calculation, and $n=N-O_K(\sqrt N)$ for fixed words. Insert $g$ between the two strings of modes and move it to the right. Formula~\eqref{eq:top} and the differences now give fixed maps $A_j:V_n\to V_N$ and $B_j:V_N\to V_n$, $1\le j\le l$, independent of $g$, such that
\[
       \sum_{j=1}^l B_jgA_j=\mathbf1_{g=1} I+E_g,\qquad
       \rk E_g\le C\max_{t\le n-L}d_t.
\]
Here $l,C$ do not depend on $K,N$. The coefficient asymptotic~\eqref{eq:coeff} shows that the upper limit of the ratio of this maximum to $d_n$ is $e^{-2\pi K}$. Choose $K$ large enough that, for all sufficiently large $N$, the common kernel $X$ of the errors has dimension at least $d_n/2$.

Map $kG\otimes_k X$ into $V_N^l$ by $g\otimes x\mapsto (gA_jx)_j$, with action on the first factor alone in the source. Applying $\sum_j B_j u^{-1}$ to the components recovers the coefficient at any specified $u\in G$. This is a split injection by self-injectivity. Krull--Schmidt, applied to each projective indecomposable in the regular module, now gives at least $\lfloor d_n/(2l)\rfloor$ regular copies in $V_N$. For fixed $K$ the ratio $d_n/d_N$ has a strictly positive limit. Taking the minimum over the finitely many primes and using Lemma~\ref{lem:crt} proves Theorem~\ref{thm:uniform}.

\begin{rmk}
The hypotheses on weight two are extremely light. In the proof the choice of $G$ enters only in faithfulness, finiteness and preservation of the vertex operations. The ranks at neighbouring grades and the single derivative at two supply the other essential inputs. This result leaves a substantial gap to asymptotic regularity in general. The fixed proportion obtained by the argument is very small.
\end{rmk}

\section{From a positive fraction to asymptotic regularity}\label{sec:heat}

\begin{thm}\label{thm:oddregular}
For every subgroup $G$ of odd order there is a split decomposition in every weight
\[
                    L_N=\Z[G]^{a_N}\oplus R_N,\qquad
               \rk R_N/d_N=O_G(\exp(-c_G\sqrt N)),\quad c_G>0.
\]
The conclusion also holds if the Sylow two-subgroup of $G$ satisfies the hypothesis of Theorem~\ref{thm:plane}.
\end{thm}

There are two ingredients in the proof. Short strings for the Virasoro algebra balance averages in certain progressions. The Monster Lie algebra relates averages on products of two and three independent inputs. In the three-input calculation it matters that the subtraction arising from the third exterior power can be incorporated with \emph{nonnegative} weights. The positive lower bound just proved will rule out a second limiting solution to the inequalities.

\subsection{Multiplicities and reflection.}
Fix a $p$-subgroup $P$, and use $k=\F_p$. Write
\[
    X_h=V_{1+h},\qquad c_h=\dim X_h,\qquad f_h=\delta_P(X_h)
       \quad(h\ge-1).
\]
By Theorem~\ref{thm:uniform}, $f_h\le c_* c_h$ in all sufficiently large grades for a constant $c_*<1$.

We will apply scalar-operator identities to a graded vector space with dimensions $f_h$. Here is the justification. For each nonprojective indecomposable $D$ use the additive functor
\[
      Y\longmapsto \Hom_{kP}(D,Y)/\mathrm{rad}(D,Y),
\]
where the radical consists of maps $a$ with every $ba$ in the radical of $\operatorname{End}(D)$. Its dimension over the endomorphism residue division ring counts copies of $D$, by Krull--Schmidt and the local endomorphism property. We take each such dimension with weight $\dim_k D$. One may do the argument one $D$ at a time and sum. Equivalently, extend scalars from the finite division ring to an algebraic closure and take $\dim_k D$ copies. Every grade has only finitely many contributions. Operators commuting with $P$ act functorially. In particular all sums and products of Virasoro maps retain their identities, including divided powers.

For $r>0$ prime to $p$ use the following $\mathfrak{sl}_2$ operators, writing $L(j)$ for Virasoro modes:
\[
    E=L(-r)/r,\qquad F=-L(r)/r,\qquad
    H=2(L(0)+r^2-1)/r.
\]
Indeed $[E,F]=H$ since the central charge is 24. On $X_h$ the eigenvalue is
$\lambda_h=2(h+r^2)/r$.

We explain integrality. On the Leech algebra a primary exponential of weight $b$ transforms under $\exp(t L(r)/r)$ by the change
\[
             z\mapsto z(1-tz^r)^{-1/r}
\]
on its field and the $b$-th power of the derivative as multiplier. This follows by differentiation from the primary field commutator. All coefficients are $p$-integral. The vacuum is fixed and the exponentials generate integrally, as is also seen by dividing out the scalar factors in their ordered products. Adjointness and perfection give the opposite divided powers. The same holds on the Moonshine lattice. At odd primes use the three negative-Leech fixed spaces in the $BBB$ argument of Theorem~\ref{thm:un}, and at two use the pure $\cl{3B}$ plane of Lemma~\ref{lem:comp}. They span by the averaging identities. Thus the divided powers of $E,F$ and $\binom{H}{j}$ act integrally at $p$. All are equivariant, since before reduction the ordinary Virasoro operators are.

For a nonnegative sequence $b_h$ bounded by $C c_h$ define its normalized mean in a progression by
\[
 \mathcal A_{a\bmod d}(b;\beta)=
        d\,e^{-4\pi^2/\beta}
          \sum_{\substack{h\ge1\\h\equiv a\bmod d}} b_h e^{-\beta h},
                 \qquad \beta>0 .
\]
In particular $\mathcal A(c;\beta)\to1$ for every fixed progression. This follows from the coefficient estimate used above by the Gaussian sum at $h_0=4\pi^2/\beta^2$. In detail
\[
       4\pi\sqrt h-\beta h
        =4\pi^2/\beta-\beta(\sqrt h-\sqrt{h_0})^2.
\]
In a window $|h-h_0|\le R\beta^{-3/2}$ Taylor expansion and Riemann sums give the normalized Gaussian integral. On $[h_0/2,2h_0]$ the tails are bounded by Gaussian tails and outside the interval there is exponential saving. Consequently fixed translates of an input sequence have the same means up to $o(1)$ after shifting the progression.

\begin{lem}\label{lem:reflect}
For odd $p$, at fixed parity and every $q=p^s$, the means of $f$ on
\[
                     h\equiv a,\ -a-2r^2\pmod q
\]
differ by $o(1)$ if $r$ is even. At two the same reflection holds modulo $2^{s-1}$, for $r$ odd, without an additional parity constraint.
\end{lem}
\begin{proof}
Use the divided powers of orders $0,\ldots,q-1$ and the corresponding Cartan binomials. For clarity we give the finite-string argument. These operators span, under multiplication, an algebra spanned by
\[
                 F^{(i)}\binom Hj E^{(l)},\qquad 0\le i,j,l<q .
\]
The ordinary divided-power identity
\begin{equation}\label{eq:ef}
 E^{(u)}F^{(v)}=\sum_{j=0}^{\min(u,v)}
      F^{(v-j)}\binom{H-u-v+2j}j E^{(u-j)}
\end{equation}
follows by induction in characteristic zero and hence survives reduction. Products in a single direction vanish when a sum of two indices below $q$ reaches $q$, by the carry in the binomial coefficient. The Cartan functions depend only on the eigenvalue modulo $q$ and form a basis of functions on these residues by triangularity. This proves the spanning assertion.

Apply this algebra on the graded multiplicity space. The submodule generated by grades through $m$ is finite dimensional and supported through $m+r(q-1)$. These submodules form an exhaustive filtration. Each successive quotient has a finite graded composition series. A graded simple subquotient has a top vector $v$ of eigenvalue residue $0\le\lambda<q$. It is spanned by $F^{(j)}v$ with $0\le j<q$. Such a vector is nonzero exactly when $\binom\lambda j$ is nonzero modulo $p$. Indeed applying $E^{(j)}$ gives this scalar by~\eqref{eq:ef}. If the scalar is zero no ordered monomial can return that vector to the top, contradicting simplicity if the vector survives. The indices $j$ allowed digit by digit pair off under $j\mapsto\lambda-j$. The Cartan residues in each pair are opposite and their grades differ by at most $r(q-1)$. For even $r$ the parity agrees. The equation on indices is precisely the asserted reflection, losing one bit when $p=2$. Summing over the filtration pairs all multiplicities with bounded shifts. The weight factors differ by a relative $O(\beta)$, and discarding the finitely many initial grades changes the means by $o(1)$.
\end{proof}

For $p\ge5$ choose even $r$ with two different nonzero squares modulo $p$. The product of the two reflections is a nontrivial translation. Thus at each parity all the means modulo $p$ agree up to $o(1)$. For $p=3$, even $r=2,4$ give translations generating $3\Z/9\Z$ modulo nine, and reflection interchanges the residues $0,1$ modulo three. This gives equality up to $o(1)$ within each of the two sets of classes
\[
         \{0,1,3,4,6,7\},\qquad \{2,5,8\}\pmod 9
\]
at either parity. At two take $q=8$, $r=1$. The residue classes $0,2$ modulo four have equal means up to $o(1)$.

\subsection{Two short Lie complexes.}
All split-ring calculations here are local at $p$. Use the integral Monster Lie algebra of \cite[Definition~3.9 and \S4]{CU} for the form fixed here. A positive root of bidegree $(i,j)$ has lattice equivariantly isometric at $p$ to $L_{1+ij}$ if one coordinate is a unit at $p$, by Lemma~\ref{lem:transversechart}. We pair opposite root spaces after the usual sign-reversing involution on the hyperbolic plane. Equivalently one works bilinearly between opposite complexes. We use no such assertion for roots divisible by $p$.

In bidegree $(m,b)$ take $b>0$ prime to $p$, $m=2$ or, for odd $p$, $m=3$. The root and every constituent of every higher chain group satisfy this local unit condition. Indeed in higher chains each first coordinate is 1 or 2, with 2 used only for odd $p$. Thus the opposite-bracket differential is integral. By the Lie Laplacian computation of \cite[Theorem~4.11 and Corollary~4.12]{CU} its anticommutator with the boundary is, up to sign convention, $(m-1)b$ times the identity. The characteristic-zero identity suffices since both maps preserve the local lattices. Dividing by this unit contracts the complex equivariantly. In particular its alternating sum vanishes in the \emph{split} ring after reduction. There is no inference here from exactness alone in a nonsplit category.

Here is a short independent check of the scalars, so only the root description of the Monster Lie algebra in \cite[\S\S6--7]{Bor} and the local integral comparison are essential. Work temporarily in characteristic zero. Let $x,y,z$ be orthonormal basis labels in the direct sum of the first-coordinate-one roots, with respective second coordinates $i,j,k$, allowing repetitions of labels. The adjoint of bracketing by $x$ is bracketing by $x^*=-\omega x$, where $\omega$ is the Cartan involution. We have
\[
   [y,x^*]=\delta_{xy}h_x,\qquad [h_x,z]=-(i+k)z ,
\]
by invariance and the absence of roots $(0,l)$ for $l\ne0$. The Jacobi identity gives
\[
 [x^*,[y,z]]=\delta_{xy}(i+k)z-\delta_{xz}(i+j)y.
\]
Thus the bracket on the second exterior power in row two has adjoint square $b$ times the identity. It is surjective in characteristic zero since the simple roots are all in row one. In row three, with $b=i+j+k$, let $C$ denote the map taking $x\wedge y\wedge z$ to the cyclic sum of $x\otimes[y,z]$, and $D$ the bracket out of that tensor space. The same calculation gives
\begin{align*}
 C^*(x\otimes[y,z])&=(j+k)x\wedge y\wedge z,\\
 D^*D(x\otimes[y,z])&=(b+i)x\otimes[y,z]\\
       &\quad +(j+k)(y\otimes[x,z]-z\otimes[x,y]).
\end{align*}
These vectors span. Hence $C^*C=2b$, $CC^*+D^*D=2b$ and $DD^*=2b$ by surjectivity of $D$ and $DC=0$. These are identities of the integral maps after localizing as above. In particular this calculation never requires the adjoint lattice at a root with both coordinates divisible by $p$.

Write products for tensor products and use rational coefficients in the split ring. The resulting identities, to leading order in normalized means, are
\begin{align}
 X_{2b}&\simeq_{\rm av} \tfrac12\sum_{i+j=b}X_i X_j,\label{eq:co2}\\
 X_{3b}&\simeq_{\rm av}\sum_{i+j=b}X_i X_{2j}
                 -\tfrac16\sum_{i+j+k=b}X_i X_j X_k.\label{eq:co3}
\end{align}
All sum indices displayed are positive integers. In this notation the norm of an element is the sum of the absolute multiplicities times the dimensions of its indecomposables. An error for row $m$ has norm with weighted sum $o(e^{4\pi^2/\beta})$ against $e^{-\beta m b}$, also on any subset of indices. To verify the identities, expand the second exterior power for the first row, the second and third for the second row. Distinct factors are exactly as displayed. Contributions involving the real root $(1,-1)$ lose an exponential by using only $m-1$ positive units of first degree, and weight one of $M$ vanishes. For repeated identical bidegrees the sum of dimensions is negligible in these means. For instance the largest normalized individual mass $c_i e^{-\gamma i-4\pi^2/\gamma}$ tends to zero. Two independent draws agree with probability tending to zero. This argument counts the full possible dimensions of the repeated tensor powers and their exterior powers. It does not require exponentially small diagonal terms.

The norm is submultiplicative, and
\begin{equation}\label{eq:submult}
            \delta_P(A\otimes B)\le \delta_P(A)\delta_P(B).
\end{equation}
For odd $p$, substitute~\eqref{eq:co2} in~\eqref{eq:co3} whenever $j$ is prime to $p$. This is legitimate also in the presence of the extra factor $X_i$, since the weighted sums multiply at parameter $3\beta$ and the normalization exponents add. We get
\begin{equation}\label{eq:positive3}
 X_{3b}\simeq_{\rm av}
   \sum_{\substack{i+j=b\\p\mid j}} X_i X_{2j}
   +\tfrac16\sum_{i+j+k=b}\big(2-\#\{l\in(i,j,k):l\equiv b\bmod p\}\big) X_i X_j X_k ,
\end{equation}
where entries are counted with multiplicity. The coefficient is nonnegative: all three entries cannot be congruent to $b$ as $2b\ne0$ modulo $p$.

Here are the exact normalization rules for the formulas. On a fixed residue class of $b$ modulo $p$ with $p\nmid b$, and optionally at fixed parity of $b$, normalize a row for $X_{mb}$ as a progression of indices $h=mb$. Terms $X_i$ are drawn with weights $c_i e^{-m\beta i}$, terms $X_{2j}$ with weights $c_{2j} e^{-m\beta j}$. The second sum has half the asymptotic mass of the corresponding full heat sum at parameter $m\beta/2$. In~\eqref{eq:co2} the factor 2 for the progression cancels $1/2$. Thus one uses the uniform conditional average on the two residues summing to that of $b$. In~\eqref{eq:positive3} the first sum has total weight $3/(2p)$, the second $1-3/(2p)$. Indeed the first has the dilation factor $3/2$ and $j\equiv0$ has probability $1/p$. For the second the coefficient relative to the uniform conditional average is $1-\#\{l\equiv b\}/2$, of mean $1-3/(2p)$. At odd $p$ each parity pattern compatible with the sum is equally weighted in the unconstrained products. These facts use only the arithmetic progression estimate above. To bound the defect one uses~\eqref{eq:submult} and the same arithmetic with normalized defect means in each input progression. The near-projective information concerns this entire split calculation, not traces of individual elements.

\subsection{Odd primes.}
Let $V_a,U_a$ denote upper limits of the means of $f_h$ at $h\equiv a\bmod p$ of even and odd parity respectively. All are at most $c_*<1$. First suppose $p\ge5$. By Lemma~\ref{lem:reflect} write $V_a=v$, $U_a=u$ independently of $a$. From~\eqref{eq:co2} at $b$ fixed modulo $p$ and with unrestricted parity,
\[
                    v\le ((v+u)/2)^2.
\]
For any $h$ choose an odd $r$ prime to $p$ such that $h+r^2\not\equiv0\bmod p$. This can be done as a function of the residue only. The identity $EF-FE=H$ on the multiplicity spaces expresses the identity in that grade through the two neighbouring grades at distance $r$. Thus $u\le 2v$.

For a third inequality fix a nonzero residue of $h$ modulo $p$ and restrict to odd $h$. On the third divisible by three apply~\eqref{eq:positive3}. Bound the two-factor contribution simply by its total weight. In three out of the four allowed parity patterns of the triple, two factors have even indices, so their contribution is at most $v^2$ times the corresponding full weight. On the other two thirds of the odd progression use the trivial bound by dimension. This gives
\[
          u\le 1-\tfrac14(1-3/(2p))(1-v^2).
\]
If $v>0$, put $x=\sqrt v$. Then $2/3\le x<1$ and $u\ge 2x-x^2$. But
\[
        (1-x)^2<\tfrac7{40}(1-x^4)
           \qquad(2/3\le x<1),
\]
as is seen by cancelling $1-x$ and checking the left endpoint. This is a contradiction.

At three put $a=\max(V_0,U_0)=\max(V_1,U_1)$, using reflection. By the equality of means modulo nine one may estimate the progression divisible by three using just $h=3b$ for $b\equiv1\bmod3$, at either parity. In~\eqref{eq:positive3} every triple has a factor of residue 0 or 1 since $2+2+2\equiv0$. Its weighted bound is at most $a c_*^2$ times its full weight. In the first sum the input $i$ has residue 1, so its bound at each parity is at most $a$. The other factor has bound $c_*$ by Theorem~\ref{thm:uniform}, even without controlling its particular subsequence. Thus $a\le (a c_*^2+a c_*)/2$, giving $a=0$.

For $h\equiv2\bmod3$ choose $r$ odd prime to three so that $h+r^2$ is divisible by three just once. One of $1,5,7$ works, and we take a fixed choice per residue modulo nine. In~\eqref{eq:ef} with $u=v=3$ the last term $\binom{H}{3}$ acts by a unit in this grade. Thus the identity factors through a sum of the spaces at shifts $-3r,r,2r,3r$ (the extreme shifts arise on the two sides). The middle shifts have index of residue $0$ or $1$ modulo three, hence zero limiting mean. The two others at odd $h$ have mean $V_2$ by reflection modulo nine. Therefore $U_2\le2V_2$. The two-input identity for $h=2b$, $b\equiv1\bmod3$, has only one potentially surviving residue pair, $(2,2)$. We obtain
\[
                  V_2\le\tfrac13((U_2+V_2)/2)^2\le\tfrac34 V_2^2.
\]
This proves that every mean vanishes for all odd primes.

\subsection{Pointwise and exponential estimates.}\label{sec:boot}
For odd $p$, from the first complex, without discarding any diagonal, we have
\begin{equation}\label{eq:raw2}
 f_{2b}\le f_{b+1}+\sum_{j=1}^{b-1} f_j f_{b-j}\qquad (p\nmid b).
\end{equation}
Indeed on the diagonal the exterior square is a summand of the tensor square. The first term accounts for the real root. In this application the complex has just two nonzero terms, isomorphic under the boundary.

For $j\in[b/4,3b/4]$ take $\gamma=2\pi/\sqrt{b/2}$. Uniformly on this interval,
\[
       \frac{c_j c_{b-j}}{c_{2b}}
                \le C c_j e^{-\gamma j-4\pi^2/\gamma}.
\]
Use the tangent line to $4\pi\sqrt x$ at $b/2$ for the exponent of $c_{b-j}$, and bounded ratios of the polynomial factors there. Off the interval the sum of ratios is exponentially small by strict concavity. It follows that $f_{2b}/c_{2b}\to0$ along these indices.

There is an absolute finite bound (for fixed $p$) on the number and size of the shifts needed to bound $f_h$ by a sum of such $f_{2b}$. For $p\ge5$ choose $r$ of the parity of $h$, a unit modulo $p$, avoiding $r^2=-h$ and $r^2=h^2$ modulo $p$. If possible the two shifts $\pm r$ suffice. For $p=5$ if this fails, just avoid the first forbidden square and transfer any resulting multiple of five by a second application with an even unit. For $p=3$, $h\equiv0$ is transferred to two even unit indices by matching parity using $r=1$ or $2$. For residue one use the same rule followed by the previous step if necessary. For residue two of odd parity use the divided-power calculation and then the steps already proved. All inequalities are dimension inequalities on the multiplicity spaces, so may be composed. The coefficient ratios for bounded shifts tend to one, giving $f_h=o(c_h)$ everywhere.

We include the upgrade to exponential saving to avoid inferring a speed from the limiting estimates. Put $z_h=f_h/c_h$ for $h\ge1$. Apply the bounded transfers and~\eqref{eq:raw2}, discarding the real-root and off-centre terms into $C e^{-\epsilon\sqrt h}$ after normalizing. For each of a bounded list of $2b=h+O(1)$ the remaining contribution is at most
\[
            C\sum_{b/4\le j\le3b/4}\frac{c_j c_{b-j}}{c_{2b}}\,
                                       z_j z_{b-j}.
\]
The sum of the weights stays bounded even after multiplying them by
$\exp(\lambda(\sqrt h-\sqrt j-\sqrt{b-j}))$ for $0\le\lambda\le\min(1,\epsilon/2)$. Indeed the modified weights are bounded by
$C' b^{-3/4}\exp(-c'(j-b/2)^2/b^{3/2})$ by the coefficient estimate and Taylor's formula. Choose $\eta>0$ so small that the combined bound on the total weights, including all constants, times $\eta^2$ is less than $\eta/2$. Take $h_0$ sufficiently large that $z_h<\eta/2$ for $h\ge h_0$ and the weighted exponential error is at most $\eta/2$. Choose $\lambda>0$ sufficiently small that $z_he^{\lambda\sqrt h}\le\eta$ for $h_0\le h\le 12h_0$. For higher indices all recursive indices lie between $h_0$ and $h-1$. Induction proves the estimate.

\subsection{Arbitrary subgroups and integral descent.}
Let $P$ be a Sylow $p$-subgroup of $G$. By splitting the induction--restriction counit using the invertible index, the nonprojective part of $L_N/pL_N$ over $\F_p G$ has dimension at most $[G:P]f_{N-1}$. For $p=2$ under the additional hypothesis use Theorem~\ref{thm:plane}. For the projective part use Brauer characters on $p$-regular classes. Those of the projective indecomposables are linearly independent by the nonsingularity of the Cartan matrix and Brauer's character theorem as recalled below. The assertion descends to the prime field by the disjoint Galois orbits of absolutely simple heads. On $p$-regular elements the Brauer trace of the reduction is the ordinary trace, since the eigenvalues have order prime to $p$. All nonidentity traces are $O(d_N e^{-\epsilon\sqrt N})$ by the usual Moonshine coefficient estimates \cite{DGO}. The discarded part makes an error at most its dimension. Inverting the fixed character matrix on its image, the projective multiplicities differ from those in $d_N/|G|$ regular copies by $O(d_N e^{-\epsilon'\sqrt N})$. Thus at every prime dividing $|G|$ we can split off the same number of regular copies up to this loss. Lemma~\ref{lem:crt} proves Theorem~\ref{thm:oddregular}.

Here is a quick justification of the linear independence used above. Work first in a splitting modular system with complete valuation ring. The Brauer characters of the simples are independent: their reductions are the traces on the simple matrix factors, independent by surjectivity onto the semisimple quotient. These traces are determined on $p$-regular elements, since the commuting unipotent factors do not change them. A putative dependence prior to reduction could be scaled over the cyclotomic coefficient field to reduce nontrivially. Let $D$ be the matrix of composition multiplicities in reductions of ordinary irreducibles. This matrix has full column rank since the restrictions of the ordinary characters span all functions on $p$-regular classes and are given there by $D$ times the simple Brauer characters. A lifted primitive idempotent acts on an ordinary lattice with rank equal to its rank after reduction, which is the corresponding composition multiplicity. Thus the projectives lifted using these idempotents have ordinary multiplicities $D^t$ and their reductions have composition matrix $D^tD$. This proves independence. Over the prime field the semisimple quotient splits into matrix factors over finite fields, so distinct indecomposable projectives split over the larger field into disjoint families, as asserted.

\subsection{What the calculation at two gives directly.}
At two let $v,u$ be the upper limits for even and odd $h$, respectively. Reflection identifies the even mean with the mean at $h\equiv2\bmod4$. In~\eqref{eq:co2} with $b$ odd there is one input of each parity. Thus $v\le vu$, and $v=0$ since $u<1$. The same Gaussian bound shows convergence to zero pointwise for $h\equiv2\bmod4$. In the pairing of Lemma~\ref{lem:reflect} every contribution at $h\equiv0\bmod4$ can be matched at a bounded distance with a contribution at $h\equiv2\bmod4$. This proves pointwise convergence there too. Consequently \emph{every} subgroup has asymptotic integral regularity along all odd weights, by the same induction and Brauer argument. This step alone leaves the even weights in characteristic two open.

\section{The parity gap and asymptotic regularity for every subgroup}\label{sec:parity}

\begin{thm}\label{thm:global}
In every sufficiently large weight $N$ there is a simultaneous decomposition
\[
                 L_N=\Z[\M]^{a_N}\oplus R_N,\qquad
                 \rk R_N/d_N=O(N^{-1/4}).
\]
On odd weights the proportion is $O_A(N^{-A})$ for every fixed $A>0$. In particular the answer to \cite[\S7(5)]{CU} is affirmative for \emph{every} subgroup and every indicated coefficient ring, for the integral form and its base changes.
\end{thm}

The difficulty at two is real. Modulo two the Virasoro commutator used to transfer individual grades has lost its scalar. We work directly with the \emph{image of the group norm}. It is stable under Virasoro operators. Although it has no prescribed orthogonal basis, there is a monomial count that works for every stable subspace.

\subsection{Independent changes of oscillator labels.}
Work over $\F_4$ and embed the graded module $V$ into four copies of the standard Leech space in characteristic two. Project to the four line-fixed spaces of the pure plane and use Lemma~\ref{lem:comp}, one line at a time. The projectors jointly have zero kernel by the averaging identity of Lemma~\ref{lem:plane}. This embedding commutes with the Virasoro operators. No action of $P$ on the ambient spaces is required.

Let $W$ be any graded subspace of this direct sum stable under all $L(-r)$ for positive odd $r$. Write $w_N=\dim W_N$. For oscillator coordinates use the coefficients $H_{i,n}$ of $H_{s_i}$, $n>0$, for a basis $(s_i)$ of the Leech lattice. Label monomials also by momentum and copy. Use the following order in each grade. Prefer smaller total polynomial length, then larger sum of the variable weights
\[
             B(n)=\begin{cases}2n^2& n\text{ even},\\
                                  n^2+2n&n\text{ odd},\end{cases}
\]
with multiplicities. Break remaining ties by a fixed order on copies and momenta and a lexicographic order of exponent vectors. In particular applying the same change of exponents preserves comparisons. The set of available leading monomials in each grade of $W$ has cardinality $w_N$ by row reduction.

On the oscillator polynomial at fixed momentum the length-preserving part of $L(-r)$ is
\[
              \sum_i\sum_{n>0\ {\rm even}}
                           H_{i,n+r}\,\partial_{H_{i,n}}.
\]
Indeed commuting it past the series $H_{s_i}(u)$ gives multiplication by $\sum_{m>0}s_i(-m-r)u^m$ times the series. The linear term of the power sum $s_i(-j)$ is $jH_{i,j}$ by logarithmic differentiation. Acting on the momentum line itself only increases length. For even $n$ the change $B(n+r)-B(n)$ is a strictly concave quadratic maximized at $n=r+1$. Break the exponent ties giving priority to $H_{1,2r+1}$ over other sites at the same frequency, and to higher frequencies first. Thus write
\[
                 x_r=H_{1,r+1},\qquad y_r=H_{1,2r+1}.
\]
Whenever a leading monomial has odd exponent of $x_r$, replacing one $x_r$ by $y_r$ gives an available leading monomial in grade higher by $r$. Indeed the indicated summand is nonzero, has maximal change, and remains first among ties. A different starting monomial cannot cancel it since even the formal maximal change on a smaller monomial ranks lower. All these pairs of variables are disjoint.

\subsection{Many comparisons with a common shift.}
Put $m=\lfloor\sqrt N/30\rfloor$. For $0\le i<m$ use the triples
\[
           (4m+2i+1,\quad 6m+2i+1,\quad 12m-4i+1).
\]
These are $3m$ distinct odd numbers. Each triple has sum $s=22m+3$. A monomial is a source for the triple if its three $x_r$ exponents are odd, and a target if they are even and the three $y_r$ exponents are positive. Let $A,B$ now count the numbers of source and target triples of a monomial. For every fixed triple the three successive replacements are injective on sources. Consequently for the leading sets $\mathcal L$,
\begin{equation}\label{eq:label}
      \sum_{u\in\mathcal L_{N-s}} A(u)
                     \le\sum_{u\in\mathcal L_N} B(u).
\end{equation}

We specify the error in this comparison. Write $z=\exp(-2\pi/\sqrt N)$. In the full ambient monomial basis of grade $D=N$ or $N-s$, the probability of being a source for a given triple is
\[
          a_i+O(N^{-1/2}),\qquad
          a_i=\prod_{r\ \mathrm{in\ the\ triple}}
                           \frac{z^{r+1}}{1+z^{r+1}}.
\]
For a target the analogous main term is $z^s a_i$, since each factor becomes $z^{2r+1}/(1+z^{r+1})$. Joint probabilities for two distinct triples have the products of the corresponding main terms up to the same uniform error.

Here is a justification of the uniformity. The one-copy ambient dimensions $b_D$ equal $d_D$ for $D\ge2$ by the Leech character $J+24$. The relative error is $O(D^{-1/2})$ by~\eqref{eq:coeff}. Hence, for $D$ as above and $0\le j\le D/2$,
\[
         b_{D-j}/b_D=z^j
            +O\!\left(N^{-1/2}(1+j/\sqrt N)^2 e^{-c j/\sqrt N}\right).
\]
This follows by Taylor expansion of the square root and the power prefactor, using the mean value theorem between negative exponents both bounded above by $-c j/\sqrt N$. For larger shifts the two quantities are exponentially small in $\sqrt N$, taking negative grades as zero. For each event its counting series is the ordinary ambient series multiplied by the displayed rational factors with $z$ replaced by an indeterminate. Expand the denominators geometrically. Each added exponent is between two fixed positive multiples of $\sqrt N$ and the number of denominator factors is bounded by six. Summing the error is therefore $O(N^{-1/2})$, including the exponentially small tail.

Let $a=\sum_i a_i\gg m$. The means of $A,B$ are $a,z^s a$ up to $O(1)$. Their variances are $O(m+m^2/\sqrt N)=O(m)$ by the joint estimates. By Cauchy--Schwarz the absolute deviations summed over \emph{any} subsets of the two bases are $O(\sqrt m\,d_N)$. Thus~\eqref{eq:label} gives
\[
           a w_{N-s}\le z^s a w_N+O(\sqrt m\,d_N).
\]
Since $d_{N-s}/d_N=z^s+O(N^{-1/2})$ and $z^s$ stays bounded below, we have proved
\begin{equation}\label{eq:parity}
                  \frac{w_{N-s}}{d_{N-s}}\le
                          \frac{w_N}{d_N}+O(N^{-1/4}).
\end{equation}
The matching of the probability ratio with the dimension ratio is needed here. A bound treating the two counts as equal would lose a fixed fraction at this scale.

\subsection{Conclusion.}
Apply~\eqref{eq:parity} to the image of $\sum_{g\in P}g$ in the embedded module. Write $y_N=f_{N-1}/d_N$. Then $|P|w_N/d_N=1-y_N$. For even $N$ we have
\[
                        y_N\le y_{N-s}+O_P(N^{-1/4}).
\]
The index $N-s$ is odd. Hence $y_N\to0$ in both parities.

To check the rate, let $Y(t)=\sup_{N\ge t} y_N$ and $Y_o(t)$ the same supremum on odd weights. At even indices $h=2b$ with $b$ odd,~\eqref{eq:raw2} has no diagonal term and uses one input of each parity. At other even indices $h$ use the bounded matching at the end of Section~\ref{sec:heat}. The Gaussian estimates of Section~\ref{sec:boot} therefore give for large $t$
\[
       Y_o(t)\le C e^{-c\sqrt t}+C Y_o(t/10)Y(t/10),\qquad
       Y(t)\le Y_o(t/2)+C t^{-1/4}.
\]
Since $Y$ tends to zero, the first inequality gives $Y_o(t)=O_A(t^{-A})$ for every $A>0$, by starting where $C Y(t/10)<10^{-A}/2$ and iterating. The second gives the asserted rate for all weights. Apply the Sylow and integral argument of Section~\ref{sec:boot} to the Monster itself. This proves Theorem~\ref{thm:global}.

One can record a uniform speed on odd grades. For every $0<a<1/(8\log 4)$ the relative remainder there is
\[
                         O_a\big(\exp(-a(\log N)^2)\big).
\]
Indeed take $D>4$ with $2a\log D<1/4$. For $N\ge t$ the summands of~\eqref{eq:raw2} with an index below $t/D$ lie a fixed positive fraction away from the midpoint, even after the bounded transfers. The Gaussian estimate thus permits $t/D$ in place of $t/10$ in the first inequality, with a new exponential error. Multiply by $\exp(a(\log t)^2)$ and use $Y(t/D)=O_D(t^{-1/4})$. The coefficient of the correspondingly weighted $Y_o(t/D)$ is $O_D(t^{2a\log D-1/4})$, eventually less than $1/2$. The weighted error stays bounded. This proves the claim by iteration and the same integral descent.

\subsection{The sharp rate when the elementary abelian tests pass.}\label{sec:primerate}

There is a converse use of the classification. It gives a sharp exponential estimate on a family containing every good group. In particular it decides when the regular multiplicity over $\C$ gives even the right order of magnitude for the integral remainder.

For $s>0$ and $m=n-1>0$ put
\[
             A_s(m)=\frac{\exp(4\pi\sqrt{m/s})}{\sqrt2\,s^{1/4}m^{3/4}}.
\]
For each subgroup $\ell$ of prime order $p$ take the entry $s$ in the following table. In the third row omit the line entirely if $3\nmid n$.
\[
 \begin{array}{l|c|c}
  \text{class of a generator}&s&\text{leading multiple of } A_s(m)
        \text{ in the modular defect}\\\hline
  \cl{2B}&4&1\\
  \cl{3B},\cl{5B},\cl{7B},\cl{13B}&2p&p/2\\
  \cl{3C},\quad 3\mid n&9&3\\
  \text{all others}&p&1
 \end{array}
\]
Write $s_G(n)$ for the least entry retained in $G$. Denote by $D_{G,\C}(n)$ the minimum in the definition of $D_G(n)$ after tensoring with $\C$.

\begin{thm}[Prime subgroups and the integral remainder]\label{thm:primerate}
Suppose every elementary abelian subgroup of $G$ is good over $\Z$. On each residue class of $n$ modulo three with a retained entry $s=s_G(n)$ one has
\[
                   D_G(n)\asymp_G A_s(n-1).
\]
If the minimum occurs in the second row then
\[
                  D_{G,\C}(n)=O_G\big(D_G(n)e^{-c_G\sqrt n}\big)
                   \qquad(c_G>0).
\]
In all other rows $D_{G,\C}(n)\asymp_G D_G(n)$. With no retained entry $D_G(n)=0$.
\end{thm}

The hypothesis holds for all good groups by the full-ring obstructions in Theorem~\ref{thm:second}. It also holds for the $91$ members of the list of $118$ which are not elementary abelian. Indeed the elementary failures minimal over $\Z$ number $5$ at two, $7$ at three and $7+5+1+2$ at higher primes by Theorem~\ref{thm:118}.

\begin{proof}
\lead{Detection.}
For $E$ an elementary abelian $p$-group in $G$, write $\delta_E(n)=\delta_E(L_n/pL_n)$. We first claim
\begin{equation}\label{eq:linebound}
            \delta_E(n)\ll_E \max_{\ell\le E,\ |\ell|=p}\delta_\ell(n)
\end{equation}
for nontrivial $E$. At $p\ge5$ there are only lines by Theorem~\ref{thm:oddrestriction}. At two, Theorems~\ref{thm:elementary} and~\ref{thm:signedZ} give a permutation basis modulo two. In fact all the groups on the positive list embed up to conjugacy in $P_4$. On a nonfree orbit a line in its stabilizer fixes every point. Summing the line defects bounds the full defect.

At three use Theorem~\ref{thm:3class}. We give the details because restriction to the rational lines does not in general detect a nonfree module. Call an indecomposable lattice relative if it is a summand of an induction from a proper subgroup. On the planes $AABB,ACCC,BCCC$ that pass, and on any passing group of order $27$, the proofs in Sections~\ref{sec:aabb}, \ref{sec:accc} and~\ref{sec:3classification} give the following bounds. Modulo relative terms every individual grade is a sum of trivial modules and copies of a module $B$ of respective ranks
\[
                          4,\quad 1,\quad 8,\quad 64.
\]
Here $B$ is the tensor product of two augmentation ideals, the unit, the cycled tensor cube of one ideal, or the cycled tensor cube of the product of two ideals. In each case $B^{\otimes2}$ is the unit modulo relative terms. These are identities in the split group before reduction, so they retain the multiplicities of all nonrelative indecomposables. By the argument following Lemma~\ref{lem:fullmark}, $B$ has exactly one such summand and its rank is prime to three. Indeed a summand of rank prime to three reflects relativity under tensor product by the split trace. A second nonrelative summand would therefore give extra summands in the square. Each surviving indecomposable costs at most $64$ dimensions and contributes at least one to the defect at every line.

For a relative summand $U$ choose $H<E$ such that $U$ splits off an induction from $H$. Then it also splits off $\Ind_H^E(U|_H)$, since the counit has a section on any induced object, hence on a summand. After reduction this gives
\[
                    \delta_E(\overline U)\le [E:H]\delta_H(\overline U).
\]
Indeed free summands induce to free summands. Sum over the summands assigned to each $H$ and use the bound on the restriction of the whole grade, taking zero at $H=1$. Induction on $|E|$ proves~\eqref{eq:linebound}.

Let $b_n$ be the maximum of the line defects and all absolute values $|\Tr(g\mid L_n)|$, $1\ne g\in G$, with empty maximum zero. We have
\begin{equation}\label{eq:tracesize}
                  b_n\le D_G(n)\ll_G 1+b_n .
\end{equation}
The lower bound follows by restricting a free splitting. For the upper bound apply Lemma~\ref{lem:serre} to each Sylow subgroup, then use the induction and Brauer-character inversion of Section~\ref{sec:boot}. The nonprojective part has dimension $O_G(b_n)$, and on the projective part the error in each multiplicity from the regular proportions is $O_G(b_n)$. Taking integer parts and using Lemma~\ref{lem:crt} costs a bounded further rank. Over $\C$ the same bounds hold using only the nonidentity traces, by ordinary character orthogonality.

\lead{Estimates for the traces.}
We recall the coefficient estimates from \cite[Theorem~1.2 and Lemma~3.1]{Larson}, giving the short argument for the cases used here. If $|g|=r$, the groups in \cite[Appendix~A]{DGO} lie in the conjugate by $\operatorname{diag}(1/h,1)$ of the indicated Atkin--Lehner extension of $\Gamma_0(r/h)$, with $h\mid r$. Thus a nonzero lower left entry in determinant-one normalization has absolute value $r|j|/\sqrt e$ for $j\in\Z-\{0\}$ and $e\mid r/h$. In particular the minimum $k$ of its square satisfies $k\ge r$.

For the simple pole, each inequivalent lowest row $(c,d)$ with $c=\sqrt k$, taken modulo right translation, contributes
\[
          A_k(m)\left(\exp(2\pi i(md-a)/c)+o(1)\right)
\]
to the coefficient at $q^m$, where $a$ is the top left entry. To see this take the horizontal integral at height $y=(km)^{-1/2}$. Near $-d/c$ the polar term is given by the transform
$a/c-1/(c^2(u+iy))$, where $u$ measures real displacement. Outside the disjoint intervals $|u|\le y$ the exponential is smaller by a fixed factor in the exponent. Indeed all larger $c^2$ are separated from $k$, the transformed heights are $y/|c\tau+d|^2$, and the function is bounded off a neighborhood of its only pole on the compactified quotient. On each interval substitute $v=u\sqrt{m/y}$. After removal of the phase and the leading exponential the integrand tends to $e^{-2\pi v^2}$ and is bounded by a constant times $e^{-\pi v^2}$. This gives the displayed contribution and the bound $O_g(A_r(m))$.

At the prime-order entries in the last row the Fricke matrix gives the sole arc with $k=p$ and phase one. At $\cl{2B}$ we have $\Gamma_0(2)$ with one arc, $k=4$ and phase $(-1)^n$. At $\cl{3C}$ the group is the kernel in $\Gamma_0(3|3)$ of the order-three multiplier. Translation by $1/3$ multiplies the function by $e^{-2\pi i/3}$ and the Fricke map $\tau\mapsto-1/(9\tau)$ fixes it, since the latter has order two in the projective group. There are just three arcs at $k=9$, the translates of zero, giving the third row and exact vanishing off $3\mid n$. For the second row the group at $b\in\cl{pB}$ is $\Gamma_0(p)$ with $k=p^2$, whereas $b\sigma$ has class $\cl{6B},\cl{10D},\cl{14C}$ or $\cl{26B}$. Its Fricke arc at $k=2p$ is unique and has phase one. In these Fricke cases $h=1$, so at $c=\sqrt r$ both $a$ and $d$ are multiples of $\sqrt r$.

\lead{The integral comparison.}
At two use Lemma~\ref{lem:sign}. At odd primes outside the second row the vanishing in Section~\ref{sec:class} makes the line defect equal to the ordinary trace. In the second row a trivial lattice costs one and a cyclotomic lattice costs $p-1$ in the modular defect. Thus by Proposition~\ref{prop:ext} and the sign formulas of Section~\ref{sec:class} the defect is the coefficient of
\[
                 \frac p2 T_{b\sigma}-\frac{p-2}{2}T_b .
\]
This proves every entry, including its leading constant. For composite order $r$ with a prime divisor $p$ giving a retained entry we have $r\ge 2p$. An element of order nine has cube in $\cl{3B}$, so every composite order supplies such a divisor. Hence $r\ge s$. If the second row realizes the minimum, $G$ has odd order and $r\ge3p>s$. All ordinary nonidentity traces then have strictly smaller exponential rate. Otherwise one such trace already has magnitude asymptotic to a positive multiple of $A_s(m)$. Now use~\eqref{eq:tracesize}.

If there is no retained line, the only nontrivial possibility is a single $\cl{3C}$ subgroup with $3\nmid n$, by Theorem~\ref{thm:3class}. Here the lattice is free over $\Z_3[C_3]$ and free integrally. Indeed splitting the rational projections gives free lattices over $\Z$ and the Eisenstein integers. Gluing occurs only over the common residue field $\F_3$, where local freeness pairs the full reductions. Every gluing matrix lifts on the trivial side by elementary operations and signs.
\end{proof}

For cyclic subgroups the strict exponential discrepancy occurs in all three residue classes for the following fourteen generator types.
\[
\cl{3B},\cl{5B},\cl{7B},\cl{9A},\cl{9B},\cl{13B},\cl{15C},
\cl{21D},\cl{25A},\cl{27A},\cl{27B},\cl{33A},\cl{35B},\cl{39CD}.
\]
There is one more, $\cl{15D}$, precisely on $3\nmid n$. These assertions follow by taking the prime-order powers in \cite{CT}. For instance $\cl{15D}$ contains $\cl{3C}$ and $\cl{5B}$, so that the least entry changes from $9$ to $10$ when the first line disappears. The calculation in \texttt{primerates} checks the list and recomputes both exterior products through weight $256$.
\parttop{V}{Local tests and multiplication}{Local tests and multiplication}{Here we pass from single elements to simultaneous actions. We show how an odd symmetry changes a measurement at two, which product tensors distinguish the elementary abelian cases, and why the positive assertion reduces to normal prime-power subgroups with cyclic complement.}

\section{Failure created by a commuting odd element}\label{sec:cross}
It is tempting to conjecture that abelian groups can be tested on cyclic and elementary abelian subgroups. Even testing all proper subgroups can miss a new obstruction at two different primes. We give a classification in which this happens for the first three odd orders $3,5,9$. The analytic obstruction is in the \emph{second} term at a cusp.

\begin{thm}\label{thm:cross}
Let $G=P\times\langle h\rangle$ be a Monster subgroup, $P$ a four-group and $h$ of odd order. Require first that $P$ and the cyclic subgroups pass Theorems~\ref{thm:v4} and \ref{thm:allcyc}. These conditions suffice for the integral conjecture if $P$ has type $BBB_{16}$. For $ABB$ take the image of $h$ in $O=\Omega^+_8(2)$ as in Section~\ref{sec:mixed}. One must and need only exclude positions
\[
                 8,\qquad19,\qquad39,\qquad52
\]
of orders $3,5,9,15$, respectively. The first three give examples for which every proper subgroup passes. The last contains the first two. In particular a common abstract group $C_2^2\times C_3$, with $P$ of type $ABB$ and the order-three generator of type $\cl{3A}$, can give either answer.
\end{thm}

\begin{proof}[Reduction to three computations]
All odd-local evaluations on the grades reduce to cyclic subgroups. In fact after unramified extension one decomposes for the prime-to-$p$ action, and a character on its linear characters evaluates them at one group element. The $p$-part with that element is cyclic. This uses the finite lists and interpolation as in Section~\ref{sec:mixed}. The same reasoning at two now uses the finite signed permutation algebra of Section~\ref{sec:V4}. In particular after separating the odd eigenspaces all the listed modules are still signed permutation modules, by indecomposability and Krull--Schmidt. For the proper inductions the answer again comes from a cyclic group. Otherwise it suffices to test the Brauer traces of each $h^i$ on the iterated Tate quotient. The signs on lines in each grade are determined by each involution's single allowed sign, so can at most add a normalized half-shift.

For $BBB_{16}$ the projected position in $\mathrm{Co}_1$ of the second involution times the odd element is one of $4,24,26,43,77$. This follows by taking the positions $16,102,109,171,286$ in the involution centralizer. They have the same projections respectively as $20,105,111,174,287$ with two-part of type $\cl{8B}$ and fourth power of the two-part the distinguished involution. Its square has type $\cl{4A}$ and acts trivially after the first Tate operation. Thus the answer follows by fusion and saturation, exactly as for the two-local twists in Section~\ref{sec:mixed}.

For $ABB$, recall $S=\T_x\T_j(M_\Z/2)$. The odd positions in $O$ are exhausted as follows:
\[
\begin{array}{c|l|l|l}
\text{order}&\text{earlier twists}&\text{cyclic failure}&\text{others}\\\hline
1&1&&\\
3&7,9,10,11&&8\\
5&18,20&&19\\
7&35&&\\
9&&38,40&39\\
15&51,53&&52
\end{array}
\]
Here positions $38,40$ lift to $\cl{9B}$ and $39$ to $\cl{9A}$, and $52$ powers to $8,19$. Position $39$ cubes to $10$. Both $8$ and $11$ lift to $\cl{3A}$. The statements about powers and lifts follow by the same table fusions, since odd lifts through a two-group are conjugate. Hence the remaining task is to exclude the Brauer trace on $S$ at each of $8,19,39$. This is a genuine species test on the full ring by reduction, two Tate operations, and evaluation of the odd character. The following computations complete the proof.
\end{proof}

\subsection{Two ternary phases.}
For a tuple $d=(d_1,\dots,d_l)$ of orbit lengths on the twelve sites, let $L(d)$ be the lattice of vectors in $\Z^l$ with even $d$-weighted sum, together with the vectors in $(\Z+1/2)^l$ with odd $d$-weighted sum. Use
\[
    \mathcal F(d,c,p)=
    \frac{\displaystyle\sum_{v\in L(d)}
               e^{2\pi i\,c\cdot v/p} q^{\sum_i d_i v_i^2}}
         {\prod_{i=1}^l\eta(2d_i\tau)} .
\]
All $c$ used below have even sum, so the phase has order dividing $p$.

At position $8$ take the element of $E^j$ corresponding in Lemma~\ref{lem:signed} to the codeword
\[
                     (1,1,0,0,0,0,-1,1,0,0,-1,-1).
\]
At $39$ take the product of the element corresponding to
$(0,0,1,0,0,1,0,1,1,1,0,1)$ with the permutation
$(0\,1\,7)(2\,4\,5)(3\,9\,8)$. Both centralize $x$. The latter permutation preserves the code and the cube of this product is nontrivial (sum the word round the cycles). The traces on the 24 eigenlines of the signed model, for $h,xh$ respectively, are $6,-4$ in the first case and $3,-1$ in the second. Indeed one sums the two phases on each fixed site. Squaring either element in a pair gives $h^2$ with the same trace as $h$. Hence the values of the degree-276 character for the two pairs are $(15,5)$ and $(3,-1)$, identifying the stated $O$-classes by the power and fusion maps.

The calculation on $\La^j$ in the reflected coordinates is equivariant for these actions. A fixed oscillator label for $j,x$ and the permutation part of $h$ repeats one partition $2d_i$ times on the corresponding orbit. A fixed momentum is a vector of $L(d)$ and the code character evaluates on it by the dot product of Lemma~\ref{lem:signed}. Consequently the two answers are $\mathcal F(d,c,3)$ with
\[
\begin{array}{c|c|c}
 O&d& c\\\hline
8&(1,1,1,1,2,2,2,2)&(1,1,1,-1,-2,0,0,0)\\
39&(3,1,6,2)&(1,1,-2,0).
\end{array}
\]
For the second row the last two sums before choosing residues are $4,0$. Replacing $4$ by $-2$ has no effect even on half-integers.

\subsection{The quinary phase from six points.}
Use the normalizer $B=5^{1+6}:2.J_2.4$ with central rotation $b$ as in Section~\ref{sec:odd}. We choose a new realization of the pair $j,x$. The four involution positions of $B$ are $5,7,8,79$, fusing to $B,A,B,B$ in the involution notation. The first three centralize $b$, the last inverts $b$. There are $75$ choices of $x$ at position $7$ with $jx$ at position $79$ for fixed $j$ at $79$. This is the ordinary class multiplication coefficient
\[
 \frac{|B|}{|C_B(x)|\,|C_B(j)|}
          \sum_{\chi\in\mathrm{Irr}(B)}
                  \frac{\chi(x)\chi(j)^2}{\chi(1)}
\]
from the library table. In particular $j,x$ commute and generate $ABB$.

Use Theorem~\ref{thm:field} and lift this pair simultaneously to the lattice model with $r$ of order five. We can take signed lifts without torus factors by coprime conjugacy. The involution $j$ inverts $r$ and has trace zero on $\La$. Thus it is the same Conway class as our earlier lattice $j$ (the involutions in $2.\mathrm{Co}_1$ are at $2,3,4,6$ with only the last of trace zero). We can again use $\La^j=\sqrt 2 D_{12}^+$. The involution $x$ has trace eight on $\La$. To detail the sign, it commutes with $r$ and is noncentral since its product with $b$ has class $\cl{10C}$, whereas negation gives $\cl{10D}$. The two noncentral possibilities have traces $\pm8$. Multiplication by the lift of negation interchanges them. In the quotient by the extraspecial group they have equal centralizer orders by centrality of negation. The orders upstairs are $48000000$ and $1920000$ at positions $7,8$. The ratio is $25$, coming from the fixed spaces on the six-dimensional torus, since complements for an involution lift uniquely up to conjugacy by the odd kernel. The torus fixed dimensions are four and two for positive and negative trace, respectively, by taking the ranks over the fifth cyclotomic ring and reducing modulo $1-r$. Thus the larger order specifies the positive sign.

Write $T$ for the $j$-fixed subgroup of the extraspecial group. It is a three-dimensional vector group over $\F_5$, acting by torus phases on the lattice side. Indeed the centre is inverted and the anti-symplectic involution on the quotient has complementary isotropic eigenspaces. On $\La^j$ these phases are given by twelve linear forms on $T$, in the coordinates of $D_{12}^+$ reduced modulo five. We show that up to sign their projective pattern consists of six points, each occurring twice, with no three collinear.

For $h\in T$ nontrivial, $jh$ has position $88,89,90$ in $B$, in orbits of lengths $24,40,60$ under $C_B(j)$. Indeed these positions have the specified two-part and five-part in the extraspecial group, with centralizer orders $5000,3000,2000$ against $120000$ for $j$. Their counts exhaust $T-0$. The respective weight-two traces in the Monster are $1,21,6$. They are also the Brauer traces of $h$ in weight two after taking $\T_j$, by the positive sign in this grade. On the lattice side put $s$ equal to the sum of all 24 phases on the twelve coordinate pairs of opposite signs. The answer is
\[
                          (s^2-s^{(2)})/2 ,
\]
where the superscript squares each phase. Indeed there are twelve oscillator labels, and the remaining terms are the phases on roots of $D_{12}$. This uses only the rotation comparison, since the other eigenspaces are exchanged by $j$.

If $z,a,b'$ count coordinates of absolute residue $0,1,2$, then $s=2z-b'+(a-b')(\zeta_5+\zeta_5^{-1})$. Substitution gives the respective triples
\[
                             (2,5,5),\quad(0,6,6),\quad(4,4,4).
\]
For example compare the irrational parts first and enumerate $0\le z,a\le12$ with $z+a\le12$. Thus all 24 signed forms as a multiset are invariant under scalar multiplication, by Fourier inversion of the integer-valued sum $s$. No column vanishes identically, since the total number of zeros over the 31 projective choices of $h$ is $6\cdot2+15\cdot4=72=12\cdot6$. A nonzero column vanishes on six points, a zero column on 31. Each projective multiplicity is even by the scalar invariance, while the total number of equal projective pairs is
\[
     \bigl(6\textstyle\binom22+15\binom42-\binom{12}2\bigr)/5=6
\]
by counting intersections of kernels. Hence the projective pattern is as asserted, with the two representatives in each direction differing by a factor of two up to sign.

Now $x$ acts on $T$ with fixed dimension two by the same symplectic pairing on the $x$-fixed space of dimension four. On $\La^j$ it has trace four since $jx$ also inverts $r$, and is a signed permutation, as it preserves the roots of $D_{12}$. At most two of the six projective points lie in the positive eigenplane on the dual. Thus there are at most four positive fixed sites. The trace forces exactly four and no negative fixed site. The other four projective points come in two exchanged pairs. Take $h$ annihilated by the two points in one such pair. It is fixed by $x$, because their span contains the negative eigenline. Exactly four coordinates vanish, so $jh$ has position $90$ and $h$ is of class $\cl{5A}$, giving position $19$ in $O$.

For completeness we check the oscillator basis. At two the operators $r-r^{-1}$ and $r+r^{-1}$ are invertible (the reduction of $r$ has no fixed vectors). The fixed lattice of $j$ modulo two has dimension twelve and its translate by $r$ is complementary, since a vector fixed by $j$ with $r$-translate fixed would be fixed by $r^2$. On the full binary space $1-x$ has rank eight by the Conway involution class. It therefore has rank four on the fixed lattice modulo two. This shows that over $\Z_2$ the fixed lattice has four transposed pairs and four trivial coordinates by the integral involution classification. Apply $r$ and $r^{-1}$ to this basis. The resulting alphabets are a basis on the full lattice since $r+r^{-1}$ is a unit on the fixed part and the two translates are complementary modulo two. They are exchanged by $j$. Thus we have the same oscillator computation as before.

In the momentum coordinates orient the exchanged pairs by sign changes, correcting sign parity on a singleton if necessary. Up to permutation the four single coordinates have absolute phases $1,1,2,2$ modulo five and the four pairs have absolute phases $1,2,0,0$. Flipping both coordinates of a pair preserves the glue. The result is $\mathcal F(d,c,5)$ with
\[
              d=(1,1,1,1,2,2,2,2),\qquad c=(1,1,2,\pm2,2,4,0,0).
\]
Both possible parities will give the same obstruction.

\subsection{The second term at one half.}
For all four rows just obtained, including both signs at five, we claim
\begin{equation}\label{eq:second}
             \mathcal F(d,c,p)(1/2+iy)=-e^{2\pi/(a y)}-1+o(1)
             \qquad(y\downarrow0)
\end{equation}
where $a$ is $12,36,40,20$ in the order $8,39,19(+),19(-)$. A finite-level Hauptmodul in our normalization cannot have this expansion. If the cusp is a pole, it is equivalent to infinity. Composing with a fractional linear map sending the cusp to infinity takes the vertical line to a vertical line, so after the single growing exponential the constant term must be zero.

Here is the Poisson calculation. Set $\alpha=\sum_i1/(48d_i)$. The denominator has leading term
\[
              -\prod_i(2d_i y)^{-1/2}e^{-2\pi\alpha/y}
\]
by inversion and the translation phase from $\sum d_i=12$. Its relative error is $O(e^{-2\pi/(2\max_i d_i\,y)})$. In the numerator the sign from the half-translation is positive on the integer coset and negative on the half-integer coset. The integer sublattice has covolume two, the union has covolume one. The extra sign selects the coset of the dual with sign $-1$ on the glue vector $(-1/2,1/2,\ldots,1/2)$. Poisson summation therefore gives the same prefactor without the minus sign, times the sum of $\exp(-2\pi D(u)/y)$ over
\[
 \begin{gathered}
   u\in\Z^l,\qquad u\equiv 0\ \text{or}\ d\pmod2,\qquad
                  \sum u_i-2u_1\equiv2\pmod4,\\
                  D(u)=\sum_i\frac{(pu_i-2c_i)^2}{16d_i p^2}.
 \end{gathered}
\]
Here $u$ is twice a dual frequency. The complete list with $D\le\alpha$ is small:
\[
\begin{array}{c|c|c}
     &D=\alpha-1/a &D=\alpha\\\hline
8&(1,1,1,-1,-2,0,0,0)&(0,0,0,0,-2,0,0,0)\\
39&(1,1,-2,0)&(0,0,-2,0)\\
19(+)&(1,1,1,1,2,2,0,0)&(0,0,0,0,0,2,0,0)\\
19(-)&(1,1,1,-1,0,2,0,0)&(0,0,0,0,0,2,0,0).
\end{array}
\]
This is checked by retaining in each coordinate only terms individually bounded by $\alpha$, with $|u_i|\le6$, then imposing the two congruences. As $1/(2\max d_i)>\alpha$, this proves~\eqref{eq:second} and finishes the classification.

In particular the reciprocal growth check at this cusp alone would not suffice. After scaling to a unimodular cusp representative the corresponding reciprocal is $a/4$, always integral.

\section{A genus-zero test from four product tensors}\label{sec:tensors}

The vanishing in Section~\ref{sec:joint} also occurs on the successful series $K_8$. Even with the perfect pairing retained, the weight-two product alone has lost much of the information we need. There is, however, an exact answer using the \emph{creation} product $u_{-1}v$. Consider
\[
              K=\T_z\T_j(M_\Z/2),\qquad \langle j,z\rangle
                       \text{ of type } BBB_{16}.
\]
We may take any ordered pair of distinct involutions generating this type, by the centralizer fusion. Allow an arbitrary finite sequence of further Tate operations, each at a grading-preserving involutive automorphism of the preceding vertex algebra. This includes the operations induced by commuting group elements or lifts whose squares have become trivial. Write $W$ for the result, allowing also the empty sequence. The operations can be taken over the prime field or its algebraic closure. For $h=2,4,8,16$ form the tensor with output in weight $h$
\[
    m_h:\bigoplus_{0<i<h} W_i\otimes W_{h-i}\longrightarrow W_h,
             \qquad u\otimes v\longmapsto u_{-1}v .
\]
Let $a,b,c,d$ be the four output codimensions $\dim W_h-\rk m_h$ in this order.

\begin{thm}\label{thm:fourranks}
One has $a+2b+4c+8d=12$. The normalized dimension series of $W$ is a finite-level Hauptmodul if and only if
\[
                          8a+4b+2c+d\ \mid\ 1536 .
\]
Equivalently this weighted sum is three times a power of two. In particular an obstruction read from these tensor ranks detects the order-sixteen example. Within this family no higher-weight condition is needed.
\end{thm}

This is a test on actual products of states, with no choice of a basis or a comparison of small numerical errors. We prove it by showing why the codimensions recover the entire product expansion for the character. It is important to justify that no additional relations become visible after a nonsemisimple change of generators.

\subsection{Exterior spaces with their fields.}
Extend scalars to an algebraically closed field of characteristic two. Call an exterior factor of scale $e$ and space $B$ a system with underlying space
\[
               \bigwedge\bigoplus_{\substack{r>0\\r\ {\rm odd}}} B[er],
\]
where $B$ has a nondegenerate symmetric bilinear form $(\, ,\,)$. The currents $u=u(-1)\vac$ have fields
\[
                    Y(u,X)=\sum_{r\ {\rm odd}} u(r)X^{-e(r+1)}.
\]
For positive odd $r$, $u(-r)$ is exterior multiplication at frequency $r$ and $u(r)$ contracts there with $u$. We need only this description of the generating fields, since the vacuum and these fields generate the whole space and determine its vertex operations by the iterate identity. In a product of factors the indicated operators act on their own factors. The calculation of Section~\ref{sec:mixed} identifies $\T_{-1}(V_{\La,\Z}/2)$ with just such a factor of scale one on $\La/2\La$. Indeed the Heisenberg modes are precisely the indicated creation and contraction operators. The even negative frequencies pair to zero with the whole dual list there, as do the even positive modes on the odd oscillators.

\begin{lem}\label{lem:fields}
Suppose $s$ preserves the grading and vertex operations of a product of exterior factors at distinct scales. It acts by isometries on the respective current spaces. For $s^2=1$, taking $\T_s$ replaces each space $B$ of scale $e$ by
\[
   \ker(1+s)/\im(1+s)\text{ at } e,\qquad
   \big(B/\ker(1+s)\big)^{(1)}\text{ at } 2e.
\]
Here $(1)$ denotes the Frobenius twist. Add spaces of coincident scale by orthogonal sum.
\end{lem}
\begin{proof}
At the smallest scale the first positive grade consists exactly of the currents of that scale. The top contraction recovers the form, and all their creation operators are coefficients of their fields. The joint kernel of the positive-frequency contractions is just the product of the remaining factors with vacuum in that first one, by the exterior basis and a dual basis. Continue in this kernel. This proves the assertion for automorphisms, including when a larger scale equals a sum of smaller ones.

Use the tensor property of Tate, and work on one space. Write $N=1+s$. Then $N$ is self-adjoint, $N^2=0$ and $\im N=(\ker N)^\perp$. Choose a complement of $\im N$ in $\ker N$ and split it off orthogonally. This gives the first space with its induced form. On the remainder $B'$ choose a permuted basis $u_i,su_i$ in pairs. At each frequency Tate retains the wedge of each such pair and the empty pair. In particular it has an exterior basis on these double occupancies. The assignment
\[
                    u\bmod\ker N\longmapsto u(-1)(su)(-1)\vac
\]
in Tate is additive since the mixed terms are a norm. It squares scalars and kills the kernel. The pairing on this second space is $(u,Nv)^2$, which is nonsingular on the indicated twist.

Indeed the field of the displayed state is the normally ordered product of the two currents, by the $(-1)$-product identity. Terms at two distinct frequencies occur in exchanged pairs after normal ordering and give boundaries on fixed inputs. At frequency $-r<0$ equal creation frequencies wedge the pair. At frequency $r>0$ the only surviving contractions remove a whole pair, since two half-occupied pairs have no individually fixed label. The coefficient for removing the pair of $v$ is
\[
                    (u,v)^2+(u,sv)^2=(u,Nv)^2 .
\]
The exponent of $X$ is doubled throughout. These fields again generate, proving the lemma.
\end{proof}

On the lattice side we may interchange $j$ and $z$ in the iterated Tate calculation, since in the Schur basis they act by signed permutations. More explicitly, the simultaneous fixed space modulo the sum of transfers from proper subgroups has the individually fixed labels for basis after reduction. Its natural maps to the two iterated quotients are isomorphisms and respect every mode. As $z$ acts here by negation, the preceding lemma applies to $j$ on the scale-one space. It exchanges the two roots on each site. Thus $K$ has a single scale-two factor of dimension twelve, with paired form the identity in these coordinates. This argument uses the comparison at $j$ \emph{before} interchanging on the lattice side.

\subsection{Reading the exponents.}
Each replacement preserves $\sum e\dim B_e=24$. Thus only the four scales $2,4,8,16$ can occur. At any such grade $h$, every exterior monomial of length one comes from a current of that precise scale, since its frequency is odd. Every monomial of length at least two is in the image of $m_h$. Indeed exterior creation $u(-r)$ is the $(-1)$-mode of the state $u(-r)\vac$ by the vacuum and divided-derivative identities, valid also in this characteristic. Conversely, products of lower grades are still in the factors of lower scales. This proves that the four codimensions are exactly the dimensions of the four current spaces.

With $U(q)=\prod_{r>0\ {\rm odd}}(1+q^r)$ the result is
\[
          q^{-1} U(q^2)^a U(q^4)^b U(q^8)^c U(q^{16})^d .
\]
As $U(q^h)=q^{h/24}\eta_{2h}^2/(\eta_h\eta_{4h})$, the exponential rate at zero is $(8a+4b+2c+d)/1536$. This proves necessity. Among the twenty nonnegative solutions to the dimension equation, divisibility leaves
\[
    (12,0,0,0),\ (4,4,0,0),\ (0,6,0,0),\ (2,1,2,0),\
       (0,2,2,0),\ (0,0,3,0),\ (0,0,1,1).
\]

The first two are $K_8,V$. Apart from $(2,1,2,0)$ the remaining functions are their dilated roots $f(l\tau)^{1/l}$, $l=2,4$, with leading term $q^{-1}$. They have trivial character on $\Gamma_0(16l^2)$ or $\Gamma_0(32l^2)$, respectively, by the eta test. On the conjugated group of the indicated $f$, the character of the root has all its values already on the translation by $1/l$ fixing infinity. Thus restricting to its kernel preserves the single pole orbit and gives a simple pole.

For $(2,1,2,0)$ the eta exponents at $2,4,8,16,32$ are $-2,3,-2,3,-2$. This is a modular function on $\Gamma_0(64)$, invariant under $W:\tau\mapsto-1/(64\tau)$. Its cusp orders, indexed by the divisors in increasing order, are $-1,-1,1,0,1,-1,-1$. Each polar denominator has one cusp. Under $A:\tau\mapsto\tau+1/2$ the function changes sign. Thus $W$ and $WAWA$ preserve it, and carry infinity to zero and $-1/32$, respectively. Applying $W$ also reaches $1/2$. The quotient by these symmetries therefore has just the single simple pole, as required. This proves Theorem~\ref{thm:fourranks}.

For example, $x$ on $K$ has four single sites and four pairs, giving $(4,4,0,0)$. In the order-sixteen example $x,y$ together give $(2,3,1,0)$. Their weight-two products at mode one vanish in both cases. The four tensor ranks separate them. The argument gives the implication from ranks to genus zero only for this stated class of quotients. No freedom to replace a vertex product by an arbitrary tensor of the same dimension is used.

\subsection{The least sufficient weight.}

The four ranks above admit a sharp reduction. Here we continue to allow all grading-preserving involutions of the successive vertex algebras. We do not require them to lift to the Monster.

\roomforstatement
\begin{cor}[One product in weight eight]\label{cor:oneproduct}
The dimension of the target and the rank of $m_8$ determine the entire graded dimension series. After normalization this series is a finite-level Hauptmodul exactly for the pairs
\[
       (1,0),\ (3,0),\ (3,1),\ (7,5),\
           (15,15),\ (47,47),\ (639,639).
\]
Even the full vertex operations restricted to weights below eight do not suffice. If only a single dimension may be used, the first possible weight is twelve. The test is then
\[
           \dim W_{12}\in\{0,6,14,26,150,3774\}.
\]
\end{cor}
\begin{proof}
In weight eight, besides the $c$ new currents, the possible weights of the exterior generators in a monomial are
$2+6,\ 2+2+2+2,\ 2+2+4,\ 4+4$. Thus
\[
 \rk m_8=a^2+\binom a4+b\binom a2+\binom b2,\qquad
 \dim W_8=\rk m_8+c .
\]
For a short verification, take $d=0,1$, then $0\le c\le 3-2d$ and
$0\le b\le6-4d-2c$, with $a=12-8d-4c-2b$. The twenty pairs are distinct. Keeping $8a+4b+2c+d$ a divisor of $1536$ gives the displayed list. On the same rows take the coefficient of $t^6$ in
\[
    (1+t)^a(1+t^2)^b(1+t^3)^a(1+t^4)^c(1+t^5)^a(1+t^6)^b .
\]
It gives the six values stated on the positive rows. On the other rows its possible values are
\[
 2,\ 10,\ 12,\ 28,\ 38,\ 50,\ 88,\ 240,\ 374,\ 596,\ 866,\ 1866 .
\]

All rows occur. Start with twelve orthonormal currents and interchange two at the same scale. By Lemma~\ref{lem:fields} this produces one orthonormal current at twice that scale and leaves the other factors unchanged. Such transpositions act on the fields, since they just permute identical factors. Hence any partition into powers of two can be realized by successive pairings.

For sharpness compare $(0,2,2,0)$ with $(0,2,0,1)$. The two realizations share the entire factor on the two currents of weight four and have nothing else below eight. Their target dimensions in weight eight are three and one and their answers differ. At weight eight alone compare $(2,1,2,0)$ with $(0,4,1,0)$, both of dimension seven. At weight ten the first pair again agrees, since both are supported in multiples of four. All odd weights vanish.
\end{proof}

\subsection{Which tensors arise from further elementary abelian tests?}\label{sec:flags}
Here is a more restrictive consequence for the actual Monster. Write $P=\langle j,z\rangle$ of type $BBB_{16}$. Take an elementary abelian two-group containing $P$ and start a sequence of Tate operations with $j,z$, then use any further elements of this elementary abelian group.

\begin{thm}\label{thm:flags}
For all these tests the only possible failure series is $f_{\phi_4}$ of Section~\ref{sec:joint}. Failure requires two or three independent further operations on the twelve-dimensional space $K_2$. In particular there is no failure of these tests on groups of order eight. This assertion concerns the indicated operations. A different subgroup, order of operations or kind of species may already witness failure.
\end{thm}
\begin{proof}
We first prove the factorization on $K$. In $C_\M(j)$ let $Q_j$ denote the normal extraspecial group and denote images modulo it by bars. We use the standard involution centralizer description \cite{Atlas,FLM}: the quadratic space $Q_j/\langle j\rangle$ is the binary Leech space $W_0=\La/2\La$, with square form $q(w)=(w,w)/2\bmod2$ and its natural Conway action. The two lifts of a short-vector class have type $\cl{2A}$. Indeed opposite shorts are the only coincidences modulo two, by applying the minimum bound to their half-sum and half-difference. The number of lifts is $196560$, the size of position 3 and smaller than position 4.

On $W_0$, $\bar z$ is conjugate to the interchange of roots in Section~\ref{sec:comparison}. This follows from its Conway position 4 and the involution lifts of positions $2,3,4$, of traces $\pm8$ for 2, order four for 3 and trace zero for 4. Thus the fixed space equals the image of $1+\bar z$, has dimension twelve and has nonzero restricted $q$. The nonzero value follows also from $3(a_i+b_i)$. On this fixed space the commutator of a lift with $z$ is given by $q$. In fact a vector there has lift $v v^z$ for $v\in Q_j$ and the commutator is the pairing of the two images, equal to the square form on their sum. Thus
\[
             B_j=C_{Q_j}(z)\text{ has order }2^{12}.
\]
The centralizer order in Theorem~\ref{thm:v4} now gives a surjection $C_\M(P)\to C_{\mathrm{Co}_1}(\bar z)$.

Write the latter centralizer as $N:M_{12}:2$, with $N$ elementary of order $2^{11}$, using Bates--Rowley \cite[\S2.3]{Bates}. The module $N/\langle\bar z\rangle$ is irreducible for this centralizer. For example the noncentral orbits in $N$ have lengths $792,495,495,264$ in Table~4 there. Multiplication by $\bar z$ exchanges the odd-sized orbits. The lengths after quotienting are $396,495,132$, and no nonempty proper subcollection sums to a power of two minus one.

The subgroup $B_z=C_{Q_z}(j)$ maps onto $N$. Its image is a normal two-subgroup. Interchanging $j,z$ in the preceding fixed space calculation, choose in $B_z$ a lift $a$ of a short class fixed by $\bar j$ in that calculation. Such classes exist by the count of 264 short vectors. Then $a,az$ both have type $\cl{2A}$. But $aj,azj$ have type $\cl{2B}$ since they project in $C_\M(z)$ to position 4 of the Conway group. Consequently neither $a$ nor $az$ can lie in $Q_j$, as a noncentral involution there has the same type as its product with $j$. In particular $\bar a\notin\langle\bar z\rangle$. The image of $B_z$ contains $\bar z$, proving the assertion by irreducibility.

Now $B_j$ acts trivially on $K$ by Corollary~\ref{cor:coone}. So does $B_z$, since interchanging the Tate operations is equivariant for $C_\M(P)$ by the signed permutation property of Section~\ref{sec:V4} and the simultaneous quotient used above. Hence the action factors through $M_{12}:2$.

For elementary extensions it even factors through the subgroup $M_{12}$ of this quotient. In fact for any further element $v$, the positions of $\bar v,\overline{zv}$ are among $1,2,4$ by the involution table in $C_\M(j)$. They have lifts of square one in $\mathrm{Co}_0$, so the lifts of $\bar v$ commute with the lifts of $\bar z$. This index-two centralizer condition is nontrivial because the two lifts at position 4 are conjugate (position 6 in \texttt{2.Co1}). It contains $N$ since all its noncentral involutions have positions $2,4$. The assertion follows.

It remains to specify an action and a small binary computation. The signed group of Lemma~\ref{lem:signed} maps onto this $M_{12}$, since it is perfect with central involution $z$ and acts faithfully modulo $j$ on the order-three characters there. In the scale-two description, the current space is the doubled space for the site interchange. A signed matrix $P'$ from that lemma acts by the reduction of $FP'F$ on it, because the same matrix acts on both sets of simple-root alphabets. The sign of $P'$ makes no difference.

For reproducibility, conjugate the first nontrivial image to a representative of cycle type $1^4 2^4$ or $2^6$ on the unsigned sites, denoted $4,6$. There are 495 and 396 of these involutions, respectively. Use ordered lists of independent commuting involutions, omitting operations that have already become trivial. The numbers of failing lists with a prescribed first element are
\[
\begin{array}{c|cc|cc|cc}
 &\multicolumn{2}{c|}{\text{length one}}&
 \multicolumn{2}{c|}{\text{length two}}&\multicolumn{2}{c}{\text{length three}}\\
 &\text{all}&\text{fail}&\text{all}&\text{fail}&\text{all}&\text{fail}\\\hline
 4&1&0&42&24&288&144\\
 6&1&0&50&0&480&0
\end{array}
\]
There are no longer independent lists. To check this, close the unsigned images of the four generators given by the shift, $y,\pi$ and the displayed signed element of Section~\ref{sec:two}, retaining the sign of the first coordinate positive. This gives 95040 elements. Square to select involutions and close each of the two conjugacy orbits under these generators. After each choice keep just those involutions commuting with the choice and outside the generated group. For each matrix $s$ in turn use the induced matrices on $\ker(1+s)/\im(1+s)$ and on $\im(1+s)$ for the two spaces of Lemma~\ref{lem:fields}. Binary coefficients remove the Frobenius twist. The only failing tuple is $(2,3,1,0)$. These steps are included in the companion computation. The enumeration allows all lists in the quotient, without an assumption that each lifts to a group of the required type. A failure actually occurs, by $P_4$.
\end{proof}

\section{The complete elementary abelian two-group test}\label{sec:rankthree}
Here we go beyond a specified order of Tate operations. A plane means a subgroup of order four. Call a group good if every species gives a finite-level Hauptmodul.

\begin{thm}\label{thm:elementary}
The good elementary abelian two-subgroups of the Monster, up to conjugacy, are exactly
\[
      1,\quad \cl{2A},\quad\cl{2B},\quad
      ABB,\quad BBB_{16},\quad E_*=\langle j,z,x\rangle.
\]
The last group has rank three, with a single $\cl{2A}$ involution. There is also a rank-three group with the same seven involution classes and the same seven plane types in the same incidences, for which two orders of iterated Tate give $K_8$ and $f_{\phi_3}$, respectively. Thus a proper-subgroup test fails even within elementary abelian two-groups.
\end{thm}

\subsection{The positive example.}
We first check $E_*$. By Section~\ref{sec:two}, including the calculation at sixteen, $x$ has type $\cl{2A}$ while $z,xz$ have type $\cl{2B}$. Thus $\langle z,x\rangle$ is an $ABB$ plane. The comparison at $b$ shows that the grades are signed permutation lattices on $E_*$ locally at two. Indeed the lattice model has this property on Schur labels, and the nontrivial rotation spaces on both sides are induced from summands for $\langle z,x\rangle$, which has the signed permutation property. Use Krull--Schmidt as in Section~\ref{sec:V4}.

The labels fixed by $\langle j,z\rangle$ have zero momentum. Those still fixed by $x$ have series $V$ by Theorem~\ref{thm:fourranks}, with trivial signs. Also $jx$ has type $\cl{2B}$, and $z,xz$ project at $j$ to position 4 with all involution lifts of type $\cl{2B}$. Thus the planes through $x$ are $ABB$. The four pure planes inherit signed permutation lattices, excluding $BBB_4,BBB_9$ by the odd eigenspaces in weight three. They have type $BBB_{16}$. Applying Section~\ref{sec:V4} to proper inductions now proves goodness.

\subsection{The centralizer of a positive pure plane.}
Write $P=\langle j,z\rangle$ of type $BBB_{16}$, $C=C_\M(P)$, $R_0=O_2(C)$, and for $i\in P^\times=P-\{1\}$ let $B_i=Q_i\cap C$ as in Section~\ref{sec:flags}. We record the small amount of binary geometry needed below.

Project at $j$ to $\mathrm{Co}_1$, using bars. The centralizer of $\bar z$ has the model
\[
        N:(M_{12}:2),\qquad
        N=\mathcal G/\langle\mathbf1\rangle ,
\]
with $\mathcal G$ the extended binary Golay code. Indeed realize $\bar z$ by changing signs on a dodecad $D_0$ in the usual Leech construction \cite{CS}. Code signs and the permutations preserving the complementary pair give the whole centralizer by the order in \cite{Bates}. The subgroup $M_{12}$ fixes the dodecad and the other coset swaps it with its complement. The ten-space $N/\langle\bar z\rangle$ identifies by restriction with
\[
          V_0=\{\text{even subsets of }D_0\}/\langle D_0\rangle .
\]
The kernel is as claimed since no octad lies inside a dodecad. Here the quadratic form $q_0$ is half the subset size modulo two. It is well-defined also on switching dodecads since code weights are multiples of four. Its polar form is intersection parity. The representation is irreducible by the orbit lengths in Section~\ref{sec:flags}. The nonzero invariant alternating pairing is unique, since by four-transitivity its value on two pairs depends only on intersection size, and disjoint pairs pair to zero by splitting the second pair through a fifth point. The quadratic refinement is unique by irreducibility.

For each involution in the projection of an elementary extension we may use commuting involutory lifts to $\mathrm{Co}_0$, as in Section~\ref{sec:flags}. Indicate the classes of $\bar v,\bar z\bar v$ by $A,C$ for Conway positions $2,4$, of absolute trace $8,0$ respectively. The following table concerns pairs in which at least one entry is $C$, excluding central pairs. For $AC$ count just the order $A,C$. In the column $r$ we give the number of transpositions induced on $D_0$. The last column gives the joint fixed dimension on $W_0=\La/2\La$.
\[
\begin{array}{cccc}
 r & \text{pair} &\text{orbit length}&\text{dimension}\\\hline
 0 & AC&495&10\\
 4 & AC&7920&8\\
 0 & CC&792&10\\
 4 & CC&47520&6\\
 6 & CC&12672&8
\end{array}
\]
These are the five suborbits in \cite[Table 4]{Bates}, using $\bar z\bar v$ as the second $C$ in the first two rows. One can assign the rows by counting signs. For a given permutation with $0,4,6$ transpositions the number of sign choices for $CC$ is $792,96,32$, respectively. For $AC$ the counts are $495,16,0$. Indeed take the signs in $\mathcal G$ fixed by the permutation, modulo the all-ones word, and compute the signed sums at the fixed coordinates with and without the dodecad sign. There are $1,495,396$ permutations of the three types, respectively. At $r=0$ the unordered pair is $AC$ exactly for a nonzero singular vector of $V_0$. At $r=4$ write $\pi$ for the permutation. On $V_0$ its difference $1+\pi$ has rank four, so
\[
                    V_0^\pi/(1+\pi)V_0
\]
is a nondegenerate alternating plane. A fixed class can be represented by a fixed codeword because $\pi$ fixes points on both dodecads. For each $\pi$ the unordered $AC$ lifts form one orbit under sign conjugacy and multiplication by $\bar z$. Indeed these operations on their signs add $(1+\pi)V_0$ and switch the two choices over $V_0$, already accounting for $32$ possibilities. We include checks of the binary table and fixed dimensions in the replay.

The last $CC$ row cannot lift to an elementary extension in $\M$. A representative uses a permutation without fixed points with no sign changes. The vector with entries $2/\sqrt8$ on the complementary dodecad and zero elsewhere belongs to the Leech lattice and is fixed by both lifts. Its squared norm is six. At each of $\bar v,\bar z,\bar v\bar z$ the commutator character on the fixed binary space is the square form, as proved in Section~\ref{sec:flags}. All three characters would therefore be nontrivial at this vector. This contradicts multiplication of the first two values.

\begin{lem}\label{lem:tri}
For distinct $i,k\in P^\times$ we have $R_0=B_iB_k$. All three intersections $B_i\cap B_k$ are the same order-two subgroup $H=R_0'$, and $P H=P\times H$. In $R_0/(PH)$ the three images of $B_i$ can be written
\[
                    V_0\oplus0,\quad 0\oplus V_0,\quad
                    \{(v,v):v\in V_0\}.
\]
Commutation between the first two is the polar form of $q_0$ with values in $H$. The forms obtained in the three dodecad descriptions agree under these identifications.
\end{lem}
\begin{proof}
Section~\ref{sec:flags} gives $B_i B_k=R_0$ and intersection of order two. Each $B_i$ is elementary abelian since its image on the binary Leech space is totally singular. The commutator subgroup lies in every intersection and is nontrivial. Indeed, at $j$ a sign in the first $AC$ row acts nontrivially on the eleven-space $B_j/\langle j\rangle$, since its joint fixed dimension with $\bar z$ is ten. Also $B_i\cap P=\langle i\rangle$, giving the assertion about $H$. The maps from two different $B_i$ give complementary ten-spaces by orders, and the third is the graph of an isomorphism between them. Use it to identify the two spaces. The commutator pairing between the two is nondegenerate by irreducibility. It is alternating in these common coordinates since the diagonal consists of involutions modulo the elementary central group $PH$, with actual involution representatives there. Uniqueness of the invariant pairing and refinement proves the claim.
\end{proof}

\subsection{No pure extension with every plane good.}
Suppose $E$ has rank three and all planes good. There is at most one involution of class $\cl{2A}$, since two such involutions would generate a bad plane. Thus $E$ contains a $BBB_{16}$ plane, which we take as $P$. For $v\in E-P$, its projection in $C/R_0$ lies in $M_{12}$ and its type $r=0,4,6$ is independent of the distinguished $i\in P^\times$, since the two nonidentity classes have different sizes. If all involutions are $\cl{2B}$ then each of the three projections gives a $CC$ pair. We already excluded $r=6$.

If $r=0$ write the image of $v$ modulo $PH$ as $(a,b)$. The three observed classes modulo the dodecad signs are $a,b,a+b$. In particular $q_0$ is one on all three. Their first two therefore pair to one. But by Lemma~\ref{lem:tri} the square of a representative is precisely this commutator, a contradiction.

For $r=4$ we give the lifting detail since it will also settle uniqueness. Use $x$ from $E_*$ as base lift. It has unordered $AC$ at all three projections, and has $r=4$ by its nontrivial action on $K$ and the $AC$ rows. Conjugating within $C$, arrange $v\equiv x\bmod R_0$, with common image $\pi$. Write
\[
                   v=x\,a'b',\qquad a'\in B_j,\quad b'\in B_z,
\]
and let $a,b\in V_0$ be their classes. The condition $v^2=1$ implies $\pi a=a$, $\pi b=b$.

In fact $x$ centralizes both $a'$ and $b'$. To prove it for $a'$, its commutator with $x$ lies in $\langle j\rangle H$. Projection at $z$ kills the commutator since the corresponding code sign is fixed by $\pi$ as proved above, so it lies in $H$. On the other hand, at $j$ the operator $1+\bar x$ on $W_0^{\bar z}$ has rank four by the $AC$ table. Its induced rank on the ten-dimensional quotient of $B_j/\langle j\rangle$ is already four. Thus a vector there fixed in the quotient was fixed before quotienting. The commutator lies in $\langle j\rangle$ as well, proving triviality. The proof for $b'$ exchanges the two involutions.

It follows that $a,b$ pair to zero. But $CC$ in all projections requires $a,b,a+b$ all nonzero in the alternating plane $V_0^\pi/(1+\pi)V_0$, since zero keeps the unordered $AC$ class. This is impossible. Every rank-three group with good planes therefore has exactly one $\cl{2A}$. It also follows that no group of rank four has good planes throughout, by choosing a hyperplane avoiding that involution.

\subsection{Counting the lifts by addition in the ten-space.}

\begin{prop}\label{prop:one8}
There is just one conjugacy class of minimal failures on an elementary group of order eight, even with a marked ordered basis of one of its pure planes.
\end{prop}
\begin{proof}
We have to classify $v$ of type $\cl{2A}$ giving $AC$ at all three projections. First impose only $AC$ at $j$, writing $u=\bar v$. For a fixed $u$, any two lifts differ modulo $j$ by a vector of
\[
       L=U\cap F,\qquad U=(1+u)W_0,\quad F=(1+\bar z)W_0=W_0^{\bar z}.
\]
Indeed both centralize $z$ and all lifts of $W_0^u=U^\perp$ in $Q_j$ by the kernel order $2^{17}$ in Section~\ref{sec:mixed}. Only one central sign gives $\cl{2A}$. As $\dim U=8$ and $(1+\bar z)U=(1+u)F$ has dimension $2,4$ in rows $0,4$, the bounds are $64,16$.

Both bounds are attained at every $u$. In $C_\M(j)/\langle j\rangle=2^{24}.\mathrm{Co}_1$ the coefficient at a fixed element of class 14 in the product of classes 5 and 14 is
\[
                         158400=495\cdot64+7920\cdot16.
\]
Here and below numerical positions refer to the indicated character table. Class 5 lifts to positions $6,7$ at $j$, one of each type, and class 14 only to position 16, consisting of involutions. Thus the product counts exactly our choices. The product with $z$ is an involution upstairs, forcing commutation. In row 4 conjugation by $B_j$ realizes all sixteen lifts, since $1+u$ has rank four already on the ten-space. This gives precisely the orbit of $x$.

In row 0 use the coordinates in Lemma~\ref{lem:tri}, taking the $B_z$ coordinate $a$ to be the singular class of $u$. The other coordinate $b$ ranges over an affine space of size 32 in $a^\perp-\{0,a\}$. Indeed the lifts fill a translate of $L$ in the binary image of $B_j$. The line lost in passing to the ten-space is the image of $H$, contained in $L$ since $[B_j,v]=H$. The two choices in each fibre are conjugate under $B_j$. We note also that $T=F\cap W_0^u$ lies in $S_0=B_j/\langle j\rangle$. Indeed $1+u$ on $S_0$ has rank one with image the line of $H$, so its kernel has the full dimension ten of $T$. Orthogonality follows by squaring. A zero coordinate among $b,a+b$ would put $v$ above the identity or the central dodecad sign at another projection. The sign has only type $\cl{2B}$ lifts. Above the identity both central choices would be of type $\cl{2A}$, impossible by the $AC$ condition at $j$.

The set of $b$ is invariant under the stabilizer of $a$ in $M_{12}:2$, since the two signs over $a$ have distinct Conway types. Its suborbits on $a^\perp-\{0,a\}$ have lengths
\[
\begin{array}{c|l}
q_0(b)=0&6,16,24,96,96\\
q_0(b)=1&8,12,12,48,48,48,96.
\end{array}
\]
There are two possible unions of size 32. The union $8+12+12$ has 56 distinct pairwise sums, whereas an affine five-space has only 32. Thus we have $8+24$. One reproduces this test by applying the $384$ dodecad-pair symmetries fixing the class of \texttt{0000ff} to the even subsets in the indicated domain modulo complement, using code lifts for a dodecad interchange. Take all exclusive sums within each candidate union (\texttt{affine8.py}). The singular orbit of length 24 gives exactly the two remaining $AC$ conditions, since $q_0(a+b)=q_0(b)$ and $v$ has type $\cl{2A}$. This proves uniqueness even with the marking, since the ordered pure plane has one orbit.

If $r=0$, the image of $z$ in $D=C_{\mathrm{Co}_1}(\bar v)$ has position $20$. Indeed its joint centralizer has order $389283840/495=786432$ by the first $AC$ row, which determines that position among those considered at sixteen. Its image in $O$ has position 2. Thus on $S=\T_v\T_j(M_\Z/2)$ it acts up to conjugacy precisely as the final involution of Theorem~\ref{thm:8E}. This gives $f_{\phi_3}$. In contrast on $K=\T_z\T_j(M_\Z/2)$ the action of $v$ is trivial since $v\in R_0$. This gives $K_8$. The order of the last two operations has changed the answer on the same integral form and subgroup.
\end{proof}

This also completes Theorem~\ref{thm:elementary}. The pointwise centralizers in rows 0 and 4 have orders $2^{26}$ and $2^{22}\cdot3$, by dividing $|C|=2^{12}\cdot389283840$ by $495\cdot48$ and $7920\cdot16$, respectively.

\lead{Binary replay.} In the standard $1/\sqrt8$ coordinates one can use Golay generator masks
\[
\begin{gathered}
 \mathrm{fff0f0},\ \mathrm{ff0ff0},\ \mathrm{f0fff0},\ \mathrm{0ffff0},
 \ \mathrm{cccc00},\ \mathrm{aaaa00},\\
 \mathrm{6ac0c0},\ \mathrm{c6a0a0},\ \mathrm{a6c00c},\ \mathrm{6ca00a},
 \ \mathrm{11111e},\ \mathrm{ffffff}.
\end{gathered}
\]
Use signs on $\mathrm{333cf0}$ and $\mathrm{0000ff}$ for $\bar z$ and a row-zero $u$. Reduce a Leech vector by removing its common parity times $(-3,1,\ldots,1)$, then twice a codeword, using twice that first generator for the all-ones term. After division by four the remaining data are an even binary word modulo the code and the coordinate sum divided by two modulo two. These give $11+1$ bits in addition to the original parity and eleven code bits. On a selected basis from the first vector, doubled codewords, $4(e_i-e_1)$ and $8e_1$, binary elimination gives the five joint dimensions above (\texttt{dodecad.py}).

\section{A local criterion allowing noncommuting extensions}\label{sec:normal}

There is a useful general induction principle behind the list of obstructions. Call $D$ a $p$-test group if it is generated by a normal $p$-group and an element of order prime to $p$. We use only such groups lying in the Monster.

\roomforstatement
\begin{prop}\label{prop:induction}
For each $p\mid |G|$ it suffices to give a finite separating list as in Lemma~\ref{lem:Reiner} on the grades restricted to every $p$-test subgroup $D$ of $G$, over $\Z_p$. If each series on the lists is a finite-level Hauptmodul, then $G$ is good.
\end{prop}
\begin{proof}
Conlon induction \cite[Theorem 80.51]{CR} writes the unit of the rationalized split $\Z_p$-lattice ring as a rational linear combination of permutation modules $\Z_p[G/D]$ for those subgroups. To pass from the modular version to lattices, clear denominators and collect positive and negative terms separately. The two permutation modules become isomorphic by cancellation over $\F_p$. Every intertwining matrix lifts integrally, since its entries are constant on the diagonal $G$-orbits of pairs. A lift of the isomorphism has unit determinant. Hence restriction to their product is injective by the tensor identity, including after complexification. The same holds on extending to any fixed finite unramified coefficient ring by restriction of scalars. If all the evaluations vanish, take a sufficiently high power to kill all the restrictions and apply Lemma~\ref{lem:Reiner}.
\end{proof}

\begin{cor}\label{cor:supportlists}
For each noninvertible group prime $p$ in a unital subring $R\subset\C$
take one representative $D$ of each $G$-conjugacy class of $p$-test
subgroups. In the split lattice algebra over the unramified extensions
of $\Z_p$, take the quotient for $D$ in Lemma~\ref{lem:cliff}.
Evaluate the restricted grades on all complex characters of this
quotient. Each sequence so obtained occurs over $R$. If the union
of the lists of sequences is finite and there is at least one retained
prime, it gives \emph{exactly} the possibilities over $R$, in either
convention of Section~\ref{sec:base}. With no retained prime the
possibilities are exactly the ordinary traces.
\end{cor}
\begin{proof}
For a fixed $p$ write $A(H)$ for the complexified split lattice
algebra in the statement at $H$, and $e_D$ for the idempotent of
Section~\ref{sec:local}, so the quotient identifies with $e_D A(D)$.
There is an algebra isomorphism
\[
 A(G)\ \longrightarrow\
 \prod_{[D]}\big(e_D A(D)\big)^{N_G(D)},\qquad
 a\longmapsto\big(e_D\Res_D^G a\big)_D .
\]
Indeed if the image vanishes, induction on $|D|$ gives $\Res_D^G a=0$,
since $1-e_D$ is a sum of proper inductions with rational coefficients
and all subgroups of $D$ are test groups. Now use the preceding
proposition's injectivity argument. For an invariant element $y$
of the factor at $D$ the inverse on that factor is
$[N_G(D):D]^{-1}\Ind_D^G y$. In Mackey's formula a proper
intersection on the source side restricts $y$ to zero, and on the
target side gives an induction killed by its idempotent. Only the
normalizer terms on the same factor survive.

Consequently vanishing on the indicated sequences implies nilpotence
on the grade algebra at each retained prime by Lemma~\ref{lem:lists}
applied to the countable-dimensional factors before taking invariants.
In the finite-list case the proof of Lemma~\ref{lem:Reiner} and
Section~\ref{sec:base} apply. Conversely a character on one factor
before taking invariants pulls back by projection and restriction
to the full split ring over $\Z_p$. Apply Lemma~\ref{lem:valuation}.
Ordinary traces always occur, and suffice in the absence of retained
primes by Section~\ref{sec:base}.
\end{proof}

In particular a sequence giving a failure at a test subgroup can be
used on every overgroup even if some other test subgroup has infinitely
many lists. No extension of an arbitrary Moonshine species from a
subgroup is needed.

\begin{thm}\label{thm:norm2}
Let the Sylow two-subgroup of $G$ be cyclic or elementary abelian, including trivial. Suppose for each odd prime $p$ all $p$-test subgroups of $G$ are cyclic. In particular these hypotheses hold for any extension of a cyclic group of odd order by a normal cyclic or elementary abelian two-group. Then $G$ is good exactly when all three conditions hold.
\begin{enumerate}
\item It contains no $\cl{8E},\cl{9B},\cl{25A}$.
\item All elementary abelian two-subgroups are on the good list of Theorem~\ref{thm:elementary}.
\item The centralizing odd-order tests at $ABB$ planes avoid the four positions of Theorem~\ref{thm:cross}.
\end{enumerate}
In the third condition it suffices to exclude the first three positions.
\end{thm}
\begin{proof}
All exclusions have witnesses on full rings, so necessity follows by restriction. For the example of the hypotheses, a normal odd $p$-subgroup in a test group maps injectively to the cyclic odd quotient. Conjugation on it is therefore trivial. The test group is cyclic.

Use Proposition~\ref{prop:induction}. Only the two-local assertion for $D=P\rtimes C_m$ with $m$ odd needs attention. If $P$ is cyclic its automorphism group is a two-group, so the cyclic analysis applies. Otherwise it is on the elementary list. Write $h$ for a generator of $C_m$.

By Lemma~\ref{lem:cliff} the signed permutation bases leave only lines at full support. Their character on $P$ is prescribed by the grade on every involution. It is trivial in even grades. For $ABB$ the action on the plane is trivial, so the odd character gives exactly the sign test of \S\ref{sec:V4}. For $BBB_{16}$ and $E_*$ no such line occurs in odd grades. In the latter cases Lemma~\ref{lem:fullmark} therefore reads the Brauer trace of $h$ on the Brauer quotient at $P$.

It remains to justify that the odd action in this quotient produces no extra obstruction. First suppose $P$ has type $BBB_{16}$. On its quotient $K$ every odd-order element of its normalizer has the same action as some element of $M_{12}$. To see this, the $M_{12}$ of Section~\ref{sec:flags} acts faithfully, by simplicity and nontrivial action. It is normalized by the normalizer of $P$, being the derived group of the centralizer image. Its outer automorphism group has order two \cite{Atlas}. Thus the action on $M_{12}$ is inner, by an element $s$ of odd order. The quotient of the two actions centralizes $M_{12}$ and has odd order, since the normalizing element fixes $s$. On $K_2$ its matrix must lie in the span of the identity and the all-ones matrix $J_{12}$. For the finite check, insert the four generators from Section~\ref{sec:flags} into $A X=X A$ on the 144 entries of $X$, using the reduced matrices $F P' F$. The rank is 142 and both indicated matrices commute. As $J_{12}^2=0$ and the action preserves the current form, any such isometry has square one. This remains true over the scalar extension. Since $K_2$ generates, the odd centralizing action is trivial. An odd-order preimage of $s$ exists in the centralizer by coprime splitting. Thus Theorem~\ref{thm:cross} applies.

For $P=E_*$ an odd action fixes $x$ and preserves some complementary plane since their number is four. Take it as $\langle j,z\rangle$. Its Brauer quotient followed by $\T_x$ gives the quotient at $P$ by permutation. On $K$ the action is by an element of $M_{12}$ centralizing the involution of type $r=4$ given by $x$. This centralizer has order $95040/495=192$. Up to conjugation in it we can realize the action by an element centralizing $P$ pointwise. Indeed $|C_\M(P)|=2^{22}\cdot3$ by Section~\ref{sec:rankthree}, and the kernel on $K$ inside $C_\M(j,z)$ is a two-group. Apply Sylow conjugacy.

For an odd element of order three in this centralizer, the answer on $\T_x K$ is $T_{\cl{48A}}$. Indeed one may switch to $\T_z\T_x\T_j$ on a permutation module. In $O$ of Section~\ref{sec:mixed} the image of $z$ has position $6$ and the odd image still has order three since the kernel is a two-group. The only order-six position with this two-part is $34$. Its square has position $11$. The saturation calculation for $16A$ with odd twist reads exactly this measurement, since the element of order 48 is at position $307$ of the involution centralizer, over Conway position $84$, position $97$ in the table of $C_{\mathrm{Co}_1}(\bar x)$ and position $34$ in $O$. The untwisted answer is $V$. These checks finish the induction.
\end{proof}

\section{Two applications of arithmetic tensor geometry}\label{sec:atg}

In Section~27 the weight-two product vanishes in examples on both sides of the genus-zero question. How much multiplication survives in higher weights? We shall recover the growth at the cusp zero from the creation product in the stated family. We first give the diagonal construction for the original Monster product. Only the simulation bounds use the two-error estimate of OpenAI \cite[Theorem 1.1]{ATG}.

At the vertices of a unit equilateral triangle a wire of size $d$ shares a single index of that size between two vertices. It costs $\log_2 d$. Costs add on products. A restriction applies a linear map at each vertex, and we allow sums of such restrictions. We count the largest wire product cost in the sum. In the following model with scale $h\to\infty$ we approximate a specified integral array $Y$ by $Z$ with
\begin{equation}\label{eq:errors}
  Y=Z+G+L,\quad Z\in 2^{-b}\Z,\quad G\in2^q\Z,\qquad
  b/q\longrightarrow0,\quad \|L\|_F/\|Y\|_F\longrightarrow0 ,
\end{equation}
where membership is entrywise, $b\ge0,q\ge1$ are integers and the sum forming $Z$ has $2^{o(h)}$ terms. The congruence error $G$ can be arbitrarily large.

For a product of shared indices $Y$ with $2^{O(h)}$ entries, the cited estimate gives a cost lower bound $w(Y)-o(h)$. Each binary wire contributes its cost to $w$, and a three-way diagonal of size $d$ contributes $\frac32\log_2 d$. Indeed the coefficients of $\log_2(\#\text{entries})$ in the two-error bound tend to zero, and the number of summands contributes only $\frac32\log_2(\#\text{terms})$ by direct sum and restriction. This uses the finite-size theorem, so the individual index sizes can vary.

\subsection{A large shared index inside the multiplication.}
Use the coordinates of Section~\ref{sec:comparison}. For a short vector $s$ put $X_s=\sum_{a=0}^2 e^{r^a s}$. For short $s,t,u$ let the first two legs select $X_s,X_t$ and read the coefficient of $e^{-u}$ in $(X_s)_1 X_t$ at the third. This integer is
\begin{equation}\label{eq:oriented}
     \sum_{r^a s+r^b t+u=0}(-1)^{(r^as,r^{b+1}t)} .
\end{equation}
Indeed a hit forces inner product $-2$, so only the leading term of the lattice field contributes. We read one momentum in the output orbit, which avoids any averaging denominator. A diagonal in the following result permits different coordinate selections in the three legs and unit sign corrections.

\begin{thm}\label{thm:bigindex}
The weight-two product of $V_{\La,\Z}^\rho$ restricts integrally to a three-way diagonal of size $2048$. In tensor power $m$ it restricts to diagonals of sizes at least $28061^{m-o(m)}$. Both assertions hold for the full Monster product over $R=\Z_{(2)}[\omega]$ and after reduction over $\F_4$. A simulation satisfying \eqref{eq:errors} on these latter large diagonals with $h=m$ has cost at least
\[
               \tfrac32 m\log_2 28061-o(m).
\]
\end{thm}

\begin{proof}
For the one-copy assertion we use the supplied matching certificate. Checking orbit distinctness within each leg and testing the three rotations of the second input with the first input fixed and the output rotated exhaust all terms in \eqref{eq:oriented}, by simultaneous rotation. Among the resulting $3\cdot2048^2$ input-output pairs the joins give just the $2048$ diagonal triples with one hit each, $754$ positive and $1294$ negative. The replay verifies membership in the lattice and checks all coordinates in each join.

For the power assertion write $(x_i,y_i)$ for the simple-root coordinates of $3s$ and put
\[
              l(s)=\sum_{i=0}^3 (x_i+2y_i)\pmod 7.
\]
Then $l(rs)=2l(s)$. Use \emph{all} short vectors with $l=1$ in each input and $l=5$ in the third leg. No orbit repeats within one leg. Since $2^a+2^b=2\bmod7$ forces $a=b=0\bmod3$, the support consists precisely of the triples $s+t+u=0$, each with a unit coefficient. The following are integer counts, with degree counting ordered triples.
\[
\begin{array}{lrrrr}
 &\text{vertices}&\min\deg&\max\deg&\sum\deg^2\\\hline
 s\text{ or }t&28098&562&723&12166949004\\
 u&28098&520&758&12174688848
\end{array}
\]
There are $M_0=18483528$ triples. To reproduce the enumeration run through $e=0,\pm1$ and $c\in\mathcal C$. Take $(x_i,y_i)\equiv (2c_i+e,c_i+e)\pmod3$, sum of the coordinates $21e\bmod9$, and $\sum_i(x_i^2-x_iy_i+y_i^2)=18$. Each coordinate has absolute value at most five. There are $196560$ vectors before the $l$ test. Enumerate unordered pairs of distinct first-leg labels and look up their negative sum in the third list. Equal labels cannot contribute. Base $32$ packing of the signed coordinates is injective for the zero-sum test by the bound $15$ on each coordinate of a triple sum.

Here is the integral lower-bound argument for a tight support, following Strassen \cite{Str}. Use the distribution uniform on these triples. Each marginal has entropy $H_i$ in bits satisfying
\[
                2^{H_i}\ \ge\ M_0^2/\sum \deg_i^2 >28061
\]
by concavity of logarithm. Take $m$ a multiple of $M_0$ and on each leg restrict to words of exactly the marginal type. Their cardinalities are $v_i=2^{mH_i+o(m)}$. Take \emph{all} support edges left on these words. At least one survives by the given distribution. With $E$ edges, their degrees on side $i$ are constant $E/v_i$ by coordinate permutations.

Use the integer-packed labels $s,t,u$ and choose an odd prime $p$ larger than every one-letter label difference in absolute value and larger than $6\max_i E/v_i$, within a constant factor of the maximum of these thresholds. Choose a random linear functional $\mu$ on $\F_p^m$ and independent uniform $a,b\in\F_p$. Hash the three words to
\[
            a+\mu(s),\qquad b+\mu(t),\qquad
                   (a+b-\mu(u))/2.
\]
Keep only hashes in a progression-free subset of size $p^{1-o(1)}$ as $p\to\infty$. Such a set follows by taking a most populous sphere in a box of dimension $\lfloor\sqrt{\log p}\rfloor$ with digits below $B=\lfloor(p/3)^{1/\lfloor\sqrt{\log p}\rfloor}/2\rfloor$ in base $2B$. The loss from fixing squared length is at most $1+\lfloor\sqrt{\log p}\rfloor B^2$, addition has no carries or wraparound and a sphere admits no proper midpoint. For bounded $p$ take one point. On a surviving edge the three hashes agree. Its survival probability is the size of the subset divided by $p^2$. Conditional on this event $\mu$ is still uniform, so any different edge meeting it survives with probability $1/p$ by injectivity on letters. Thus at least half the expected surviving edges are isolated. Keeping their vertices gives an induced matching of size at least
\[
                  (E/p)2^{-o(m)}\ \ge\ \min_i v_i\,2^{-o(m)} .
\]
Each selected coefficient is a unit. Padding with one-edge restrictions handles all tensor powers. The transport follows by Lemma~\ref{lem:comp}, extending the output functional by $(1+b+b^2)/3$ on the Monster side, here with $b$ the order-three automorphism. Applying \eqref{eq:errors} to the resulting integral diagonals proves the last assertion.
\end{proof}

The coefficient exceeds $22.16$ bits per copy. A single flattening of the full product has logarithmic rank at most $\log_2 196884<17.59$. We make no optimality claim. There is no assumption that a small relative norm error on the entire multiplication tensor will remain relatively small on a chosen restriction. Exact simulations and integral simulations correct modulo two in the selected coordinates do qualify. The finite diagonal by itself gives no criterion for genus zero.

\subsection{The cost of retaining all grades.}
For a graded vertex algebra $W$ over a field, write $d_n=\dim W_n$, $W_{\le N}=\bigoplus_{0\le n\le N}W_n$, and $o(a)=a_{\mathrm{wt}\,a-1}$ on homogeneous states, extended linearly. We use the actual truncated trace tensor
\begin{equation}\label{eq:tracearray}
       (a,b,c)\longmapsto
         \Tr_{W_{\le N}}\!\big(o(a)o(b)o(c)\big),
                \qquad a,b,c\in W_{\le 4N}.
\end{equation}
Assume finite-dimensional grades, no negative weights, $W_0$ spanned by the vacuum, and the following vacuum separation property. On $W_n$ the maps
\[
                   x\longmapsto v_{\mathrm{wt}\,v+n-1}x
                  \quad (\mathrm{wt}\,v\le n)
\]
span the dual with values in the vacuum line.

\begin{lem}\label{lem:separation}
The two Tate algebras of Section~\ref{sec:joint} and every algebra of Theorem~\ref{thm:fourranks} satisfy vacuum separation. Under this property the image of $o$ from $W_{\le4N}$ on $W_{\le N}$ equals $\bigoplus_{n\le N}\operatorname{End}(W_n)$.
\end{lem}
\begin{proof}
For an invariant perfect form with integral divided raising operators $L_1^{(j)}$, use
\[
 \langle a,x\rangle
 =\langle a_{-1}\vac,x\rangle
 =(-1)^n\sum_{j=0}^n
       \langle\vac,(L_1^{(j)}a)_{2n-j-1}x\rangle,\qquad a,x\in W_n .
\]
On the self-dual Moonshine form the divided operators are integral as adjoints of the divided translations. For the two specified flags this identity descends step by step, since the operators commute with the involutions and the new form remains perfect by $\im(1+s)=(\ker(1+s))^\perp$.

One can also see separation directly for arbitrary exterior factors in Section~\ref{sec:tensors}. Use the perfect exterior pairing, so creation and contraction are adjoints. For a current of scale $e$ the adjoint field is $z^{-2e}Y(u,z^{-1})$ by the displayed frequencies. A monomial of creation operators has field the normally ordered product of the corresponding divided derivatives. This follows by successively placing a current derivative on the left, using its $(-1)$-mode. Reversal and taking adjoints preserve normal order, since positive and negative frequencies interchange. For the derivative of index $k$ take the coefficient of $t^k$ in
\[
           (z+t)^{-2e}Y(u,(z+t)^{-1}).
\]
Expanding at $z^{-1}$ gives a sum of monomials in $z$ times fields of divided derivatives of indices at most $k$. Normal ordering thus gives a linear combination of fields of states of weight at most the starting weight. Taking the adjoint of $a_{-1}$ on $W_n$ and projecting to the vacuum proves separation, also when no conformal vector has been specified.

Now choose a functional on $W_n$ and follow its vacuum extraction by $u_{-1}$, $u\in W_n$. The resulting operator is a chosen rank-one operator there and kills all lower grades. We show these compositions on $W_{\le N}$ are single zero modes or sums thereof. Write $v$ for an extracting state of weight $k\le n$, $i=-1$, $j=k+n-1$, $\ell=n+N$. Use weak associativity with factor $(x+y)^\ell$, valid uniformly since $z^\ell Y(u,z)$ has no negative powers on the truncated space. Taking the coefficient of $x^{\ell-i-1}y^{-j-1}$ expresses $u_i v_j$ as a sum of modes of $u_{i-\ell+t}v$, $0\le t\le\ell$, and terms $u_{i-d}v_{j+d}$ with $d>0$. Iterate on the latter. The accumulated shift $d$ is at most $N-n$ before the right operator vanishes. All resulting single modes preserve grade and their states have weight at most
\[
                  n+k+\ell+N-n\le4N .
\]
This uses integer binomial coefficients only. Starting with the smallest $n$ and correcting successive higher blocks gives the asserted surjectivity.
\end{proof}

Pass to the quotient by the common kernel in \eqref{eq:tracearray}. The trace pairing on a full matrix algebra is perfect in any characteristic by the matrix units. Taking one factor to be the identity shows that the kernel in each leg is precisely the kernel of $o$. Use matrix units for each grade on this quotient. In these coordinates the array has a canonical zero-one lift
\[
                    Y_N(W)=\bigoplus_{\substack{0\le n\le N\\d_n>0}}
                         \Tr(A_nB_nC_n),
                    \qquad A_n,B_n,C_n\in\mathrm{Mat}_{d_n}.
\]
It is independent of the choice of bases of the $W_n$ used to define the units. The use of the quotient and the specification of coordinates are part of the assertion. No metric on the set of arbitrary lifts of states is implicit here.

\begin{thm}\label{thm:slope}
Suppose the character converges on the upper half-plane and
\[
 \alpha(W)=\lim_{t\downarrow0}\frac{t}{2\pi}
         \log\left(\sum_{n\ge0}d_n e^{-2\pi(n-1)t}\right)
                       \quad\text{is finite and positive}.
\]
Let $\gamma(W)$ be the least asymptotic cost, i.e. the infimum of the upper limits of the cost divided by $\sqrt N$ in \eqref{eq:errors} for $Y_N(W)$ with $h=\sqrt N$. Then, subject to the cited two-error theorem,
\[
                     \gamma(W)=\frac{12\pi}{\log 2}\sqrt{\alpha(W)} .
\]
Moreover the infimum of $\rho>0$ such that sums of $2^{o(\sqrt N)}$ restrictions of $Y_{\lfloor\rho N\rfloor}(U)$ alone can simulate $Y_N(W)$ with the same errors is $\alpha(W)/\alpha(U)$ for any two such algebras.
\end{thm}
\begin{proof}
First $\log D_N\sim 4\pi\sqrt{\alpha N}$ for $D_N=\sum_{n\le N}d_n$, $\alpha=\alpha(W)$. Here and below unmarked logarithms are natural. Indeed for $F(x)=\sum d_n e^{-nx}$ we have $\log F(x)\sim A/x$ with $A=4\pi^2\alpha$. Use $D_N\le e^{Nx}F(x)$ at $x=\sqrt{A/N}$ for the upper bound. In the distribution $d_ne^{-nx}/F(x)$, $nx^2$ concentrates at $A$. To see this, for any $\epsilon>0$ bound the upper tail above $(1+\epsilon)A$ by
\[
          e^{-\delta(1+\epsilon)A/x} F((1-\delta)x)/F(x)
\]
and use the opposite signs for the lower tail below $(1-\epsilon)A$, with sufficiently small fixed $\delta>0$. Both bounds decay exponentially in $1/x$. Taking $x=\sqrt{(1+\epsilon)A/N}$ and removing the exponential weights on this interval gives the lower bound as $\epsilon\downarrow0$.

Each matrix block is exactly a product of three pairwise wires of size $d_n$. Thus the exact upper bound is $3\log_2 D_N$ with at most $N+1$ terms. For the lower bound put $S=\sum_{n\le N}d_n^3=\|Y_N\|_F^2$. The blocks with $d_n^3\ge S/(2(N+1))$ carry at least half this mass. By averaging, one has squared relative norm error at most $2\|L\|_F^2/S$ on some such block. The block has $\log d_n=\log D_N+O(\log(N+1))$ since $D_N^3/(N+1)^2\le S\le D_N^3$. Restrict the approximation to its three sets of matrix units. The dyadic and congruence conditions persist, and the selected block has $d_n^6=2^{O(\sqrt N)}$ entries. The two-error estimate now gives $3\log_2 d_n-o(\sqrt N)$.

For the last assertion expand each source into its polynomially many wire products to obtain necessity. For any strictly larger $\rho$, one source block is eventually large enough to contain every target block by the growth estimate. Restrict a separate copy to each, exactly. This proves the stated infimum without assuming attainment at equality.
\end{proof}

\begin{cor}\label{cor:price}
For the algebras of Theorem~\ref{thm:fourranks}, the finite-level Hauptmodul property is equivalent to
\[
                  \left(\frac{12\pi}{(\log 2)\gamma(W)}\right)^2\in\Z .
\]
For the order-eight and order-sixteen examples this number equals $64/5$ and $256/5$, respectively. In particular the two-way simulation overhead, the larger of the two directional infima, against \emph{any} algebra satisfying Lemma~\ref{lem:separation}'s hypotheses with finite-level Hauptmodul character and positive $\alpha$, is at least $65/64$ and $256/255$, respectively. Against each other the overhead is exactly four.
\end{cor}
\begin{proof}
For a finite-level Hauptmodul, the cusp calculation gives $\alpha=1/c^2$ for an element taking zero to infinity. The matrix is projectively rational because it commensurates $\SL_2(\Z)$ and so preserves its rational cusps. Hence $c^2$ is rational in determinant-one normalization, and the trace argument of Section~\ref{sec:joint} makes it integral. In the stated exterior family sufficiency follows from Theorem~\ref{thm:fourranks}. The bounds follow by minimizing the larger of the ratios to $1/m$ and from $1/m$ for positive integral $m$. It suffices to test the two adjacent integers.
\end{proof}

In particular, the integral tensor costs provide a robust formulation of the growth obstruction. Once the entire zero-mode image has been recovered the cost depends only on graded dimensions. It cannot distinguish two different multiplications with those same dimensions, nor does it turn reciprocal-integral growth into a sufficient condition outside the stated family. This limitation matters in examples with additional polar cusps.

\subsection{Simultaneous errors before extracting the diagonal.}\label{sec:prehash}

The estimate on the large diagonals of Theorem~\ref{thm:bigindex} tests the approximation \emph{after} a restriction that retains exponentially few coefficients. We now allow errors on all entries of a fixed multiplication table \emph{before} making any restriction depending on the approximation. In particular the small norm error may concentrate on zero entries or on an entire previously chosen diagonal. We give a general bound because the order of the quantifiers makes a difference.

Call an array tight if the three index sets have injective integer labels $s,t,u$ on their respective sets such that $s+t+u=0$ on its support. No converse implication is imposed. Let its $M$ nonzero entries be signs and let $H$ be the least of the three marginal entropies in bits for a uniform support entry. Write $r=\log_2 M-H$.
\begin{thm}\label{thm:prehash}
Suppose \eqref{eq:errors} holds for the whole $m$-fold power of such an array, with $h=m$ and relative error $\epsilon_m\to 0$. Let $\theta=\liminf_m -(\log_2\epsilon_m)/m$, with value $+\infty$ for the term at a zero error. Subject to the two-error theorem, the lower limit of the cost per copy is at least
\[
               \frac32\left(H-\max\{0,r/2-\theta\}\right).
\]
In particular for the \emph{entire} $28098\times28098\times28098$ array of \eqref{eq:oriented} on the three indicated congruence classes, this bound exceeds
\[
        \frac34\log_2\left(\frac{28061^3}{18483528}\right)>15.14
\]
bits per copy, even with arbitrarily slow decay of $\epsilon_m$. Each single cut has logarithmic rank at most $\log_2 28098<14.78$ per copy.
\end{thm}

\begin{proof}
We may assume the proposed bound is positive. Delete vertices in any leg of the power whose degrees exceed $D=2^{mr+o(m)}$, choosing the sublinear correction so that only $o(M^m)$ edges are deleted. Indeed the log degree at a uniformly sampled edge is a sum of $m$ bounded independent variables with common mean at most $r$. A correction of $m^{2/3}$ suffices by Chebyshev. Choose a prime $p$ between $12D$ and $24D$, also larger than all absolute one-letter sums and all absolute differences within each leg. Use the three hashes of Theorem~\ref{thm:bigindex}, on the integer labels reduced modulo $p$. Take a progression-free set of size $k\le p$ with
\[
           \frac{\log_2 k}{m}\longrightarrow\min\{r,r/2+\theta\},
            \qquad \epsilon_m^2\,k^2/p\longrightarrow 0 .
\]
Put $\lambda=\min\{r,r/2+\theta\}$. Take the least of the available progression-free size, $\lfloor2^{m\lambda}\rfloor$ and $\lfloor\sqrt p/(m\epsilon_m)\rfloor$, omitting the last bound at zero error. The three bounds have lower logarithmic rates $r$, $\lambda$ and at least $r/2+\theta$. All are eventually positive, since even at $r=0$ we took the $m^{2/3}$ correction. This gives both limits, including when the error exponent oscillates.

The probability of retaining a support edge before isolation is $P=k/p^2$. Conditional on retaining it, any other edge meeting it is retained with probability $1/p$, by independence of the linear functional from the two hashes and injectivity of the remaining labels. Thus the expected number of isolated edges is at least $PM^m/2$ for large $m$. Keep just the corresponding vertices. They give a diagonal of signs.

Here is the extra estimate for zeros. On an arbitrary triple of words, the three hashes have the form
\[
                  A,\quad B,\quad (A+B-\mu(s+t+u))/2 ,
\]
with $A,B$ independent uniform and independent of $\mu$. If the label sum vanishes, retention has probability $P$, even if this is a zero of the array. Otherwise the three hashes are independent, and retention has probability $(k/p)^3$. Removing vertices can only lower either probability. Consequently the expected squared norm of the restricted error $L$ is bounded by
\[
    \max\{P,(k/p)^3\}\,\epsilon_m^2 M^m
       = P M^m\,\epsilon_m^2\max\{1,k^2/p\} = o(PM^m).
\]
One can thus achieve both a diagonal of size at least $PM^m/4$ and relative error tending to zero. For example subtract the squared restricted error divided by a slowly vanishing positive quantity from the diagonal size, choosing that quantity so that the expected penalty is $o(PM^m)$, then take an outcome at least as good as the expectation. Correct signs by one diagonal matrix. All maps preserve divisibility and denominator bounds and can be composed with the simulation at no cost.

The log size per copy is at least $\log_2 M-2r+\min\{r,r/2+\theta\}-o(1)$. Apply \cite[Theorem 1.1]{ATG} on the extracted diagonal. For the numerical conclusion use the three collision sums of Theorem~\ref{thm:bigindex}. This bound is on entries in the specified coordinates, with the same relative norm for the whole array at each power.
\end{proof}

There is a reason to specify the unit coefficients. If one takes an integral array with some nonzero even entries and uses the whole power, the fraction of squared norm carried by odd entries can tend to zero exponentially. With $q=1$ the zero simulation then qualifies by placing all even entries in $G$ and all odd entries in $L$. This applies even to \eqref{eq:oriented} on the unrestricted short orbits, since $s+rs+r^2s=0$ gives two hits of the same sign at $(s,s,s)$. Thus a theorem in this error model for that larger array without further qualifications would be false.

\subsection{A sharp bound on the creation product itself.}
There is a more direct measurement. It uses only one product and needs no passage to a matrix algebra. Denote by $Q_N(W)$ the largest size of a three-way diagonal obtainable by linear restriction of
\[
             W_{\le N}\otimes W_{\le N}\ \longrightarrow W_{\le N},
              \qquad a\otimes b\longmapsto\operatorname{pr}_{\le N}(a_{-1}b).
\]
We work over $\F_4$ or an extension for the two examples and over the defining field for the exterior factors. Here is an upper bound valid for \emph{every} graded product, and a sharpness assertion that does depend on the product.

\begin{thm}\label{thm:creation}
Always $Q_N\le 2D_{\lfloor N/2\rfloor}$. For both algebras of Section~\ref{sec:joint} and all the exterior algebras of Theorem~\ref{thm:fourranks} one has
\[
             \lim_{N\to\infty}\frac{\log Q_N}{\sqrt N}
                  =2\sqrt{2}\,\pi\sqrt{\alpha(W)} .
\]
The lower bound uses only coordinate selections in the bases below. In the two-error model on these extracted diagonals the optimal leading cost in bits per $\sqrt N$ is therefore
\[
               \kappa(W)=\frac{3\sqrt{2}\,\pi}{\log2}\sqrt{\alpha(W)}.
\]
It exceeds the logarithmic dimension bound for a single cut of the \emph{unrestricted} tensor by a factor $3/(2\sqrt2)$ at leading order.
\end{thm}
\begin{proof}
If both inputs have grades above $N/2$ the product vanishes in the target. For a diagonal restriction of size $d$, the two preimages of these high-grade spaces in the input copies of $k^d$ each have dimension at least $d-D_{\lfloor N/2\rfloor}$. Their supports are disjoint under coordinatewise multiplication. This proves the first bound, and the cumulative estimate in Theorem~\ref{thm:slope} gives the upper exponent.

For the lower bound we describe a collection of binary labels, each with a positive weight and a positive length. On the top length in a product the rule in our selected coordinates will be disjoint union. More precisely, restrict the first and second legs to basis states of prescribed lengths $L_1,L_2$ and the third to length $L_1+L_2$. The coefficient on subsets $A,B,C$ of the binary labels is one if $A\cap B=\varnothing$ and $A\cup B=C$, and zero otherwise.

For the exterior systems the labels are the basis currents at odd frequencies, weight $er$ and length one. Normal ordering as in Lemma~\ref{lem:separation} proves the rule. Indeed a contraction lowers length, and the term using only creation operators at the constant power is ordinary exterior multiplication by the vacuum identity.

For the order-eight example use only zero momentum on the lattice side. In each symmetric-function alphabet use the monomial symmetric functions $m_\lambda$ and length $\ell(\lambda)$, summed over alphabets. This is an integral basis by the unitriangular transition from Schur functions. Over $\Q$ the length filtration is the one counting Heisenberg factors, since for a partition with multiplicities $c_r$ the top part of $m_\lambda$ is $\prod p_r^{c_r}/c_r!$ in power sums. In this rational calculation a contraction again lowers length and the top of the creation product is ordinary multiplication. The resulting top coefficient at the union of parts is
\[
                         \prod_r \binom{c_r+c'_r}{c_r}
\]
in each alphabet, with no other term at that length. Since the lattice is closed under the modes and the basis adapted to the filtration, this statement is integral. In particular it remains true in characteristic two. The coefficient is odd exactly when binary addition is carry-free, by factoring $(1+x)^m$ according to the binary digits of $m$.

The involutions $j,x,y$ permute the alphabets on zero momentum. Retaining precisely the individually fixed labels, one obtains binary labels for each alphabet orbit of size $d\in\mathcal D$, each $r\ge1$ and each digit $i\ge0$, with
\[
                 \mathrm{weight}=d\,2^i r,\qquad
                 \mathrm{length}=d\,2^i .
\]
The carry condition is unchanged by repeating the same binomial coefficient across an orbit. This proves the rule for all the stated algebras.

The labels have asymptotic density $\delta$ per unit weight, with finitely many arithmetic progressions or a convergent union of them. In the exterior case $\delta=\sum_e\dim B_e/(2e)$ and in the zero-momentum case $\delta=\sum_{d\in\mathcal D}2/d$. The character computations give
\[
                         \delta=48\alpha(W).
\]
In the latter case we can first use a finite set of digits and then take a supremum. We give the proof for any fixed finite set of the progressions, using its density $\delta'$.

Group the labels in each progression into bins by weight divided by $\sqrt N$, with a fixed fine mesh in a fixed compact interval in $(0,\infty)$. Choose exactly the same number of occupied positions in the first two legs in each bin, twice that number in the output. Thus the three lengths are prescribed as required. Use occupation fractions in the two inputs close to
\[
                  P(x)=\frac{1}{1+\exp(\lambda x)},\qquad
                    \lambda>\pi\sqrt{\delta'/6},
\]
rounding down. Since
\[
               2\delta'\int_0^\infty xP(x)\,dx
                     =\frac{\delta'\pi^2}{6\lambda^2}<1 ,
\]
we can make the maximum output weight at most $N$ by using sufficiently small bins. The same is true of either input. Stirling's formula gives the logarithms of the vertex counts divided by $\sqrt N$ arbitrarily close to
\[
             \delta'\int_0^\infty H(P(x))\,dx,\qquad
             \delta'\int_0^\infty H(2P(x))\,dx
\]
for an input and the output respectively, by first taking the compact interval large enough and then refining the mesh. Here $H(s)=-s\log s-(1-s)\log(1-s)$. The first integral is $\pi^2/(6\lambda)$. The second is strictly larger. Indeed after multiplication by $\lambda$ the two integrals become
\[
        \int_0^1 H(s)\frac{ds}{s},\qquad
        \int_0^1 H(s)\left(\frac{1}{s}+\frac{1}{2-s}\right)ds
\]
by substitution and symmetry. These integral evaluations follow also by expanding $\log(1+e^{-x})$ and integrating termwise.

On these three families take all disjoint-union edges. They exist since the doubled occupancy fits each bin. Their degrees are constant on each leg by permutation within bins. Apply the isolated-edge argument of Theorem~\ref{thm:bigindex} with the labels now the zero-one incidence vectors, negated in the third leg. Distinct labels stay distinct over any odd prime. There are $\exp(O(\sqrt N))$ edges, so the loss from the progression-free set is $\exp(o(\sqrt N))$. We obtain a diagonal restriction in this one truncated product with logarithmic rate at least $\delta'\pi^2/(6\lambda)$ in the limit over meshes. Letting $\lambda\downarrow\pi\sqrt{\delta'/6}$ and $\delta'\uparrow\delta$ gives precisely $\pi\sqrt{\delta/6}$.

The two-error lower bound follows from \eqref{eq:errors}. For completeness, the cost $\frac32\log_2 d+o(\log d)$ to reproduce a size-$d$ diagonal is attainable exactly. In the product of three size-two wires the support triples are the three cyclic pairs of independent bits. Label each vertex by the difference of the two bit vectors placed in their corresponding distinct edge coordinates. These labels are injective on each leg and sum to zero on every triple. Their uniform marginals have two bits of entropy. The same type and hashing proof as in Theorem~\ref{thm:bigindex} on the $m$th power gives diagonal size $2^{2m-o(m)}$ at cost $3m$. Taking $m$ slightly above $\frac12\log_2 d$ and then sending the excess proportion to zero proves the assertion. Finally $\log_2 D_N/\sqrt N\to 4\pi\sqrt{\alpha}/\log2$.
\end{proof}

Thus the reciprocal slope test also reads
\[
              \left(\frac{3\sqrt2\,\pi}{(\log2)\kappa(W)}\right)^2
                               \in\Z
\]
on this list of algebras. The two examples have costs approximately $5.37472$ and $2.68736$, respectively. The sharpness proof is essential. A graded vector space with all positive-degree products set to zero has bounded diagonal size regardless of its character. The creation test measures a shared index obtainable from actual products. The cost of simulating an entire truncated product with arbitrary errors on its original coordinates is a different question.
\parttop{VI}{Prime normalizers}{Normalizers of lines and cyclic groups}{A complement may permute the eigenspaces on which a local calculation is made. We keep the multiplier in the action. The resulting tests range from a rationality condition on a characteristic polynomial to the exclusion of a critical point of a modular function.}

\section{Odd-primary tests through a central line}\label{sec:primary}

Fix $p=3,5,7,13$, a Monster $p$-group $G$ with central element $b$ of class $\cl{pB}$, and the species
\begin{equation}\label{eq:resid}
        X\ \longmapsto\ \chi\big([H^0(b,X)]+\delta[H^1(b,X)]\big),
             \qquad\delta=\pm1 .
\end{equation}
for any split-ring character $\chi$ of $k[G/\langle b\rangle]$-modules, $k=\overline{\F}_p$. These tests through $b$ are multiplicative by cup product. By Proposition~\ref{prop:ext} the grades after Tate factor through the image $H$ of $G$ modulo $E=O_p(C_\M(b))$. On $A$ use the simultaneous Conway model of \eqref{eq:sign-normalizer} (the ground line is trivial). At three name the types
\[
             U=J_2^6,\qquad V=J_3^4,\qquad
             W=J_3^2\oplus J_2^2\oplus J_1^2.
\]
\begin{thm}\label{thm:oddflags}
Every test through $b$ gives a finite-level Hauptmodul precisely in the following cases.
\begin{enumerate}
\item At $5,7,13$, the image $H$ is trivial. This is automatic at $13$.
\item At three, $H$ is trivial, a line of type $U$ or $V$, or a four-line elementary abelian plane with exactly one line of type $U$ and three of type $V$.
\end{enumerate}
Already at order $27$ there are counterexamples in which each line in the image passes and a joint evaluation fails. The two different calculations for a plane consisting entirely of type $V$ give reciprocal growth $486/41$ and $243/13$. They occur even on groups of exponent three.
\end{thm}

\lead{Character extension.}
In a countable-dimensional commutative complex algebra every residue field at a maximal ideal is $\C$, since for transcendental $u$ the fractions $1/(u-c)$ with $c\in\C$ are independent. Thus a character on any finite-dimensional subalgebra extends by taking a maximal ideal in the factor cut out by its primitive idempotent. A character also extends along inflation between split rings over $k$. Indeed kernel invariants give an additive retraction linear over the source, so the extended ideal is proper. Countability holds since $k$ is countable. Thus a failure on any subgroup of $H$ suffices, by extension to its preimage followed by restriction.

\lead{Lines.}
Trivial $H$ gives $T_b,T_{b\sigma}$ by the prime-order rule. For a line use the block characters in \S\ref{sec:square}. Type $W$ and $J_4+J_2$ at five fail by Theorem~\ref{thm:9fail}. The remaining possibilities above three are $2J_3$ at five and $J_4$ at seven. Indeed in Lemma~\ref{lem:jordan} the other five-position $7$ uses $14,33$ with centralizer orders $150000,6000$, giving two blocks. No element of order $25$ lies over it, excluding length four since $-\sum ih^i=h(h-1)^3$ would be nonzero skew adjoint and the fifth power would have nonzero polarization. At seven use $32,33$ of \texttt{7\^{}(1+4):(3x2.S7)}, with orders $686,98$ and the same central positions $2,5,6$. This gives one block, exhausting lines by the seven-part of $2.A_7$. At thirteen $2.A_4$ has no such line. For the last two line tests put
$P_\theta(X)=1+2\cos\theta\,X+X^2$. The positive block rule gives
\[
      \big((1+X)P_{2\pi/5}(X)\big)^2,\qquad
                    P_{\pi/7}(X)P_{3\pi/7}(X).
\]
Indeed the second exterior powers of $J_3$ at five and $J_4$ at
seven are $J_3$ and $J_5+J_1$ respectively. For the latter, acting
on the six pairs of a Jordan basis gives successive difference
ranks $4,3,2,1,0$. The integrals in Theorem~\ref{thm:9fail} divided
by $\pi^2$ are $17/50,34/147$, giving reciprocal exponents
$250/17,343/17$.

At three the remaining rules besides dimension kill $J_3$ and send $J_2$ to $\pm1$. Changing the sign on odd exterior degree just interchanges $\delta$ in \eqref{eq:odd}. Type $U$ thus gives $T_{\cl{9A}},[E_1]$ by \S\ref{sec:nine}, and $V$ gives $(1+X^3)^4$ since $\bigwedge^2J_3=J_3$.

\lead{The mixed plane.}
Write $t,g$ for generators of types $U,V$. By Lemma~\ref{lem:syl} below, $g$ acts freely on $A/(t-1)A$. Lifting generators gives $A=2(J_2(t)\otimes k[\langle g\rangle])$ by dimension and Nakayama. A character nonzero on a transitive permutation module from a proper subgroup factors through restriction there by the tensor identity, and thus gives an earlier answer. Otherwise all proper inductions vanish by that identity. In each summand take three cycled exterior algebras on $J_2$. Only equal degrees survive. In middle degree this leaves the cycled tensor cube of $J_2$, of square one in the quotient. Indeed $J_2^{\otimes2}=J_1+J_3$, mixed terms are induced and the cycled regular cube is permutation without $t$-fixed points. Thus the polynomial is $(1\pm X^3+X^6)^2$.

For the two polynomials in order, taking positive signs, set
\[
         D_1=(\eta_3/\eta_9)^4,\qquad
         D_2=(\eta_9^2/(\eta_3\eta_{27}))^2.
\]
With $D=D_i$ and $e,u,v$ of \S\ref{sec:nine}, the four unsigned terms in \eqref{eq:odd} are $e,D,v,u$ and $D,e,u,v$ respectively. Again $D-e=u-v$ (double the argument, levels $108,324$, pole bounds $27,54$). This leaves $D,e$, both positive cases of Proposition~\ref{prop:returns} at levels $27,54$ and $81,162$ (\texttt{returnmap}, II and III).

\subsection{Detecting two translations simultaneously.}\label{sec:ninefield}
On $D=\langle g,h\rangle=C_3^2$ take the two-dimensional translation module $V=V_\lambda$ at $1,\lambda$, where $\lambda\in\F_9-\F_3$. Put $X=X_\lambda=\operatorname{Sym}^2 V$ and $B=B_\lambda=\Omega X$ (kernel of a projective cover). Prime means $\lambda\mapsto\lambda^3$ and lower-case letters denote split classes, using $w,y$ for $V',X'$. Taking $L=\log g$, $R=\log h$ with $\log(1+t)=t+t^2$ gives
\[
 kD=k[L,R]/(L^3,R^3),\qquad
 X_\lambda=kD/(R-\lambda L),\qquad
 B_\lambda=kD/((R-\lambda L)^2).
\]
by translation on quadratics, then multiplication by $R-\lambda L$.
\begin{lem}\label{lem:ninefield}
There is a modular species for which
\[
  x=1+2\cos(2\pi/9),\quad y=0,\quad
  w=\pm1,\quad v=2w\cos(\pi/9),\quad [\Omega k]=w .
\]
\end{lem}
\begin{proof}
With $T$ regular,
\[
       x=v^2-1,\qquad y=w^2-1,\qquad xy=T,\qquad
                         x(v^3-3v-w)=0 .
\]
Indeed $V^{\otimes2}=k\oplus X$ and multiplying quadratics by cubed quadratics gives octics by monomials, regular by evaluation at all nine points. For the last identity the multiplication $X\otimes V\to\operatorname{Sym}^3 V$ has kernel $V$ via $u\mapsto eu\otimes f-fu\otimes e$ in a determinant-one basis. After tensoring with $X$ on the left this splits. Apply
\[
  m\otimes ab\otimes z\longmapsto ab\otimes\mu(z,m),\qquad
  \mu(z,cd)=\det(z,c)d+\det(z,d)c.
\]
On the kernel this gives $1-\partial\,\mathrm{mult}$, invertible since $\mathrm{mult}\,\partial=0$ for $\partial(abc)=ab\otimes c+bc\otimes a+ca\otimes b$. In cubics the cubes form $V'$ with quotient $V$ (basis $e^2f,-ef^2$ modulo cubes). This too splits after tensoring with $X$, by multiplication to quintics, an isomorphism on $X\otimes V'$. This proves the relation.

Thus $x(x^3-3x^2+3)=T$ by eliminating $v,w$. Modulo $T$, $x$ is nonzero by dimension and indecomposability on $\langle g\rangle$. Its minimal polynomial over $\Q$ remains minimal over $\C$ by scalar extension, hence contains the Eisenstein cubic. Take the root in the statement and extend as above. The relations give $y,w,v$ as claimed. Finally $B=X\otimes V'$. Indeed on this product $R-\lambda L$ is the square-zero translation difference of $V'$ times a unit with constant $\lambda^3-\lambda$, by setting either factor difference to zero. Thus $L^2(R-\lambda L)\ne0$ and a vector detecting this socle generates the displayed six-dimensional quotient. Now $[\Omega X]=[\Omega k]x$ modulo $T$ by Schanuel, proving the last assertion.
\end{proof}

For this species set $\theta=\pi/9$, $P_Y(t)=\sum_i\chi(\bigwedge^iY)t^i$, $\operatorname{TS}$ the symmetric algebra modulo cubes and
\[
             Q(t)=\prod_{j\in\{1,3,5\}}(1+2\cos(j\theta)t+t^2).
\]
Then
\begin{align}
 P_{2X_\lambda+2X'_\lambda}(t)
     &=(1+t)^2(1+2\cos(2\theta)t+t^2)^2(1+t^3)^2,\label{eq:splitpoly}\\
 P_{B_\lambda+B'_\lambda}(wt)&=Q(t)(1+t^3+t^6),\label{eq:kernelpoly}\\
 \sum_i\chi\big(\operatorname{TS}^i(X_\lambda+X'_\lambda)\big)t^i
     &=Q(t)(1+2\cos(\theta)t^3+t^6).\label{eq:truncpoly}
\end{align}
All the modules in question are self-dual with trivial determinant, so degrees through the middle suffice by the complementary monomial pairing for $\operatorname{TS}$ and exterior duality. This gives the first identity. For each of $\operatorname{TS}(X)$ and $\bigwedge B$ (the latter at $wt$) the values through degree three are $1,x,x^2-x,x+2\cos\theta$, precisely the expansion of $Q$. For the conjugates they are $1,y,y^2-y,y+2\cos\theta$ and $1,y,y^2-y,y+1$ respectively. Here is the middle calculation.

Multiplication gives $\operatorname{Sym}^3 X=X\oplus\operatorname{Sym}^6 V$. Its kernel is the discriminant times $X$ by dimension, split by contraction over the three pairs with the determinant-induced metric. Indeed the inverse metric multiplies to zero and contraction on its product with a vector gives $(3+2)$ times the vector. Contraction kills cubes. In sextics modulo cubed quadratics, multiplication of cubics modulo cubes by the two basis cubes identifies the quotient with $V\otimes V'$ by monomials. This gives $x+vw$ in truncated degree three, with $vw=2\cos\theta$.

For $B=X\otimes V'$ the alternating square gives $xy+x^2-x$ by the two signed projections. For the cube use Koszul on $P=kD\to X$ (split over the field to check exactness),
\[
 0\to\bigwedge^3 B_\lambda\to\bigwedge^3 P
 \to\bigwedge^2 P\otimes X\to P\otimes\operatorname{Sym}^2 X
 \to\operatorname{Sym}^3 X\to0.
\]
Tensor with $X$, also when applying the sequence to $X'$. The three inner terms become projective since $\bigwedge^2 P$ is free and $\bigwedge^3 P$ is permutation with proper stabilizers on which $X$ is free. Thus the value of the alternating cube is $w^3$ times that of the symmetric cube by Schanuel and cancellation of $x$. Sextics are stably $\Omega V$ since multiplication by the fixed variable squared embeds them in regular octics with quotient $V$ (translation coefficient $8$). This gives $x+wv$ and $y+w^2$ after the substitution, as required.

\lead{A check on the actual modules.}
For $(Y,C,U)=(X,B,V)$ and $(X',B',V')$, the middle formulas
can also be checked over $\F_9$ before applying any character.
For instance,
\[
 \operatorname{TS}^3 Y\simeq Y\oplus (V\otimes V'),\qquad
 X\otimes\textstyle\bigwedge^3 C
      \simeq (X\otimes C)\oplus(X\otimes U)\oplus T^{\oplus 4}.
\]
For the latter comparison take the two translations on the
$60$-dimensional spaces. Split off a regular orbit whenever the
product of the squares of the two differences is nonzero on a
vector. This works because every nonzero ideal meets the socle
and the regular module is injective. In order, there are four
and six regular summands. On the remaining spaces solve the two
intertwining equations simultaneously and test the resulting map
for invertibility. The dimensions of the spaces of maps are $92$
and $6$ respectively. The check \texttt{ninetrans.py} constructs
and verifies full-rank maps for all six choices of $\lambda$,
including for the relation in Lemma~\ref{lem:ninefield}.

\subsection{The ternary enumeration.}
\begin{lem}\label{lem:syl}
In a Sylow three of $C_\M(b)/E$ the following hold.
\begin{enumerate}
\item There are $22$ elements of type $U$, $432$ of type $V$ and $436$ of type $W$, exhausting order three. Every other nonidentity element cubes to type $W$.
\item There are $630$ elementary planes avoiding type $W$. Of these, $144$ have a single line of type $U$ and the other three of type $V$. They have the mixed-plane action used above. On the other $486$, all lines have type $V$. The module $A$ on these planes has the form
\[
   \begin{array}{c|c}
      54&2 X_\lambda\oplus 2 X'_\lambda\\
      432&B_\lambda\oplus B'_\lambda
   \end{array}
\]
with a suitable $\lambda\in\F_9\setminus\F_3$ for a basis of the given plane.
\item There are $108$ nonabelian groups of order $27$ and exponent three whose centre has type $U$ and whose noncentral elements have type $V$. For a central generator $t$ the module $(t-1)A$ over the elementary quotient is $X_\lambda\oplus X'_\lambda$.
\end{enumerate}
\end{lem}
\begin{proof}
Use the sites of \S\ref{sec:comparison}, rotating by codewords $d$ with $d_0=0$ modulo the common rotation, and using
\[
       (0\,1\,4)(2\,7\,5)(8\,9\,\infty),\qquad
       (0\,4\,1)(2\,7\,5)(3\,6\,10).
\]
These permutations preserve the code. Rotations preserve $N_0$ since the change in $H$ lies in $3N$. They preserve the neighbour too. On $H/3$ the changes at values one and two are $-w_i,-(a_i+2b_i)/3$, jointly in $N_0$ by the code and weight conditions, and the change on $a_0$ lies there too. This gives $3^5\cdot9$ elements, the full three-part of $2.\mathrm{Suz}$.

Here and in \texttt{joint3} compute matrices on $A$ by pairing modulo three with $(u,(1-r)v)$, of radical $(1-r)\La$ by unimodularity and $(1-r)(1-r^2)=3$. Use independent rows on the generators given by differences of simple roots, a tripled simple root, the eleven block glues and $H/3-a_0$. Cube each element, reading types by ranks of the difference and its square. Pair commuting distinct lines, testing also product and quotient and deduplicating by the four lines. In the mixed case check two free blocks on $(t-1)A\simeq A/(t-1)A$. For the last count work modulo each central $U$-line in its centralizer, pairing distinct lines with nontrivial commutator. Require all central translates for both generators, product and quotient to have type $V$. Collection gives exactly the required groups, again counted once by their four quotient lines.

In either simultaneous splitting take logarithms $L,R$ of a generating pair on the indicated $m=12,6$ coordinates. Try $\lambda=i-j$, $i^2=-1$, $0\le j<3$, and $s=1,2$ with $D=R-\lambda L$. Select $m/(6s)$ vectors $v\in\ker D^s$ by independence of the real and imaginary parts of $L^2D^{s-1}v$. Verify full rank on $L^aD^bv$, $0\le a<3$, $0\le b<s$, and their conjugates. These are the presentations in \S\ref{sec:ninefield}. For $m=12$ the counts for $s=1,2$ are $54,432$. All $108$ tests for $m=6$ give $s=1$.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{thm:oddflags}]
Use \eqref{eq:splitpoly}, \eqref{eq:kernelpoly} on an all-$V$ plane, with $\delta=1,w$ respectively. The integrals of Theorem~\ref{thm:9fail} divided by $\pi^2$ give
\[
         2(1/4-2/81)+1/18=41/81,\qquad
         1/2-35/162+1/27=26/81 .
\]
Both obstructions occur. Pull either plane back in $C_\M(b,\sigma)$ with kernel $\langle b\rangle$. In Lemma~\ref{lem:jordan} the order-three representative over position 10 of \texttt{2.Suz.2} is at 30, the square of 66. The centralizer orders $1049760,12960$ give fixed dimension four, hence type $V$. The cube of a representative at $66$ can be taken to be
$\sigma$. The square is then an order-three lift in $C_\M(b,\sigma)$.
Every other lift there of the same image differs by a power of
$b$, so has order three too. Position $30$ is the only order-three
position above $10$, hence every lift off the central line in
these pullbacks has class $\cl{3C}$. The pullback cannot be abelian by the necessary index-three subgroup without C elements \cite[proof of Proposition~2.1]{Wilson}.

Otherwise $H$ avoiding $W$ has exponent dividing three. In a subgroup of order $27$ every plane would have just one $U$-line. This excludes the elementary group since thirteen planes cannot distribute in fours. In the extraspecial group the three noncentral lines in each plane are conjugate, so the central line has type $U$.

At a central generator $t$ put $N=t-1$ and retain in parities zero and one
\[
   \ker N/(\ker N\cap\im N),\qquad
   \ker N^2/(\ker N+\im N)
\]
as modules of the quotient. The tensor maps on representatives use the ordinary tensor except on two odd factors, where they give $Na\otimes b-a\otimes Nb$. They are well-defined isomorphisms by checking blocks. $J_3$ disappears with its products, $J_1$ gives the unit and the alternating tensor gives the surviving $J_1$ on two $J_2$'s. Associativity need only be checked on three $J_2$ generators. There the difference is the sum with one $N$ inserted, zero modulo $\im N+\ker N$ since in $N(a\otimes b\otimes c)$ the sum with two insertions and the triple insertion are killed by $N$.

Thus the exterior algebra becomes the truncated symmetric algebra on the odd survivors. The odd-odd signs cancel, each generator squares to a nonzero volume multiple and cubes to zero, and tensoring over blocks gives all dimensions. The generator space identifies by $N$ with $(t-1)A$, naturally for the quotient. Apply \eqref{eq:truncpoly} with positive sign. The normalized integral is $1/2-35/162+(1/6-1/162)/3=82/243$, giving reciprocal exponent $729/41$.
\end{proof}

\section{A Galois test on prime normalizers}\label{sec:galois}
For $p=3,5,7,13$ and $b$ of class $\cl{pB}$ put $B=N_\M(\langle b\rangle)$. Retain $E,\sigma,D=C_B(\sigma)$ from Lemma~\ref{lem:jordan}. We compute the normalizer traces of \cite[\S7, Problem 6]{BR} for these classes. The field of definition in Theorem~\ref{thm:field} enters a test for genus zero.
Let $h\in B$ have order prime to $p$, acting on $b$ by $\alpha$, and choose $\beta^2=\alpha$ in $\overline\F_p$. Lift eigenvalues in a fixed Brauer convention. Write $H^0=L^b/N_bL$, $H^-=\ker N_b/(b-1)L$, $N_b=\sum b^i$, with the direct action of $h$. In Tate degree one the action on $H^-$ becomes $\alpha^{-1}h$ since a transported cocycle uses $b^{\alpha^{-1}}$.
\begin{lem}\label{lem:speciesnormal}
For $\delta=\pm1$ the following gives a species on the full split ring of $\langle b,h\rangle$:
\[
              L\longmapsto\Tr(h\mid H^0)
                               +\delta\beta^{-1}\Tr(h\mid H^-)
\]
with Brauer traces. Together with the ordinary traces, using every power of $h$, these tests suffice on the $p$-local ring of finite lattices.
\end{lem}
\begin{proof}
Tate is tensor by checking the trivial, regular and augmentation types, the last giving a shift by the augmentation sequence. To multiply two negative terms use the degree-two unit of character $\alpha^{-1}$ by the connecting map from degree one with $\Q_p/\Z_p$ coefficients. This gives the stated normalization. For exhaustion extend unramified as in \S\ref{sec:nine}. Each lattice splits from induction of its restriction to the line. Thus the three types extended by conjugation and twisted by complement characters exhaust indecomposables. A test surviving on the permutation lattice factors through the complement by the tensor identity. Otherwise projectives die. The two Tate spaces with action then detect all remaining twists, so the augmentation ideal squares to the inflated character $\alpha$ by cup product ($H^-$ has character $\alpha$). This leaves just the two signs at each complement evaluation.
\end{proof}

Replace $h$ modulo $E$ by a prime-to-$p$ representative in $D$ by Lemma~\ref{lem:jordan}. By Proposition~\ref{prop:ext} the action agrees. Choose the sign of its Conway lift $u$ in Lemma~\ref{lem:twisted} to give trivial ground action on $H^0(b,S)$. Indeed the ground matrices preserve the signed permutation pairing. In weight two invariance by $Q$ forces this factor up to scalar, and self-adjointness of symmetric quadratic modes forces the Leech pairing on the other factor. Thus the ground Tate line, perfect by duality, has sign action. Changing signs on both factors does not affect the odd sector. This unique choice gives
\begin{equation}\label{eq:sign-normalizer}
 D/\langle b\rangle\simeq N_{\mathrm{Co}_0}(\langle r\rangle)/\langle r\rangle .
\end{equation}
A kernel element can be adjusted by $b$ to have trivial Conway image, hence belongs to $\langle\sigma\rangle$ by the action of $b$ on the extraspecial labels. But $\sigma$ maps to $-1$. Orders agree by \S\ref{sec:unique} since $|E|=p^{1+24/(p-1)}$.

On $A=\La/(1-r)\La$ set $Y=\beta^{-1}u$, symplectic by Lemma~\ref{lem:faith}. Define $P(X)=\det(1+XY)$ using the lifted eigenvalues. Use $D_\pm,B_\pm$ of Section~\ref{sec:square} with this $P$, and put
\[
           U_\pm(\tau)=q^{-1}D_\pm(q),\qquad
           V_\pm(\tau)=U_\pm(\tau/2)/U_\pm(\tau).
\]
\begin{thm}\label{thm:normalizer}
The graded Brauer traces of $h$ in Tate degrees $0,-1,1$ with the usual shift in weight are respectively
\[
       \frac{U_++U_-}2,\qquad
       \beta\frac{V_+-V_-}2,\qquad
       \beta^{-1}\frac{V_+-V_-}2 .
\]
For each $\delta$ the species of Lemma~\ref{lem:speciesnormal} gives a finite-level Hauptmodul if and only if $P$ is rational. This always holds for $\alpha$ square. For $\alpha$ nonsquare it holds precisely when $P$ is even.
\end{thm}
\begin{proof}[Traces and square multipliers]
In Proposition~\ref{prop:ext} putting $j$ degree-minus-one generators back in degrees $0,-1$ uses $\lfloor j/2\rfloor$ periodicity units. Thus use exterior powers of $Y$ with the extra $\beta$ in odd degree. Now $V_\pm=q^{1/2}B_\pm(q^{1/2})$, giving the formulas and
\[
             F_\delta=\tfrac12(U_++U_-+\delta(V_+-V_-)).
\]
If $\beta\in\F_p$, $s_{\beta^{-1}}u$ realizes $Y$ in the centralizer by Theorem~\ref{thm:field}. Such prime-to-$p$ actions lift on $\La\otimes_{\Z[\zeta_p]}\Q(\zeta_p)$ by reduction at $1-\zeta_p$. Their polynomials are rational by disjoint conductors. Taking a prime-to-$p$ lift $k$ commuting with $b,\sigma$ in \eqref{eq:sign-normalizer} gives $T_{bk},T_{b\sigma k}$ by the prime-order rule.
\end{proof}

\subsection{Why the odd coefficients matter.}
For $\alpha$ nonsquare, raising the lifted eigenvalues to the power $p$ takes $P(X)$ to $P(-X)$ since $u$ is defined over $\F_p$ and $\beta^p=-\beta$. Also $Y^2$ has rational characteristic polynomial by the commuting-lift argument for $s_{\alpha^{-1}}u^2$. Thus if $P(X)=Q(X^2)$,
\[
             \det(1-XY^2)=Q(X)^2,\qquad Q(0)=1.
\]
This determines $Q$ rationally, and its coefficients are algebraic integers. This proves the rationality assertion.

Suppose $P$ is not even. Neither sign is invariant under any $\Gamma_0(N)$. In this step the precise level requirement in \cite[Conjecture 1.1]{CU} matters. Set $\ell=\operatorname{lcm}(2,\operatorname{ord}Y)$. Take $\gamma=\left(\begin{smallmatrix}a&b'\\ c&d'\end{smallmatrix}\right)$ of determinant one with
\[
       c=48Np\ell^2,\qquad d'\equiv p\bmod\ell,\qquad
                   b'\equiv0\bmod48 .
\]
Choose $d'$ prime to $48c$ by the Chinese remainder theorem and $a$ inverse to $d'$ modulo $48c$. We claim that $\gamma$ interchanges $U_+,U_-$ and interchanges $V_+,V_-$.

Indeed, take reciprocal eigenpairs on $Y$ for $U_-$ and on $-Y$ for $U_+$. Writing $\exp(2\pi i z)$ for the first member, each pair contributes
\[
                 J(z,\tau)/J(z,p\tau),\qquad
                 J(z,\tau)=\vartheta_1(\pi z\mid\tau)/\eta(\tau).
\]
At zero use the ratio of derivatives. The product formula has the required leading exponent since there are $12/(p-1)$ pairs. On the two standard generators the theta transformations \cite{DLMF} give the law
\[
 J(z,\gamma\tau)=\chi(\gamma)
         e^{\pi i c(c\tau+d')z^2}J((c\tau+d')z,\tau)
\]
where $\chi$ is the weight-one character of $\eta^2$. This character factors modulo $12$. Its fourth and third powers kill the normal closures of $T^3,T^4$ respectively for translation $T$ by one. These closures are the respective principal subgroups, since the triangle presentations $(2,3,3),(2,3,4)$ bound the orders of the quotients modulo the centre by $12,24$, and reduction attains the resulting bounds $24,48$ before dividing by the centre.

The shift by $cz\tau$ in the argument cancels the exponential up to $(-1)^{cz}\exp(-\pi i cd'z^2)=1$. Use $(a,pb',c/p,d')$ in matrix order for the denominator. The characters cancel, leaving the ratio at $d'z$. At zero the weight factors on the derivatives cancel too. The same calculation applies at $\tau/2$ with $(a,b'/2,2c,d')$. This proves the claim by the power-$p$ action. Hence $F_\delta(\gamma\tau)=F_{-\delta}(\tau)$. They are distinct, since the first odd coefficient of $P$ survives at the same degree in $B_+-B_-$. The series nevertheless have principal congruence invariance by the same calculation with $\gamma$ congruent to the identity at sufficiently high level.

\lead{Even spectra.}
Suppose $P(X)=Q(X^2)$ and take a prime-to-$p$ lift $t$ of $s_{\alpha^{-1}}u^2$ centralizing $r$. The ordinary Leech polynomial of $rt$ is $(Q(X^p)/Q(X))^2$ by restriction of scalars, since each embedding contributes $Q(X)^2$ on $t$ and a different primitive $p$-th root on $r$. Write $Q(X)=\prod(1-X^i)^{a_i}$. Then
\[
      F_+=F_-=\prod_i(\eta_{2i}/\eta_{2pi})^{a_i}.
\]
For this small list an equivalence holds even without assuming $t$ exists. For every cyclotomic $Q$ of degree $12/(p-1)$ with constant term one, indices prime to $p$ and even multiplicity at $1$, the product passes precisely when a Conway isometry has the indicated polynomial of $rt$:
\[
\begin{array}{c|rrrr}
p&3&5&7&13\\\hline
\text{candidates}&21&5&5&1\\
\text{passing}&13&4&5&1\\
\text{successful returns}&72&28&29&4
\end{array}
\]
Indeed generate indices $m\le2\varphi(m)^2\le72$. Test at $v$ dividing $p$ times their lcm for a single Conway class of that order with power traces $2(p\mathbf1_{p\mid v}-1)\sum_{i\mid v}ia_i$ (the $24$-row as in \S\ref{sec:boundary}). Compare term by term with Proposition~\ref{prop:returns} in \texttt{returnmap}. The other nine choices all fail divisor comparison. This finishes Theorem~\ref{thm:normalizer}.

\subsection{Detection in weight two.}\label{sec:mirror}
Use bars in $K=B/E$, with central involution $\bar\sigma$.
\begin{thm}\label{thm:mirror}
Let $p=3,5,7,13$, let $b$ be of type $\cl{pB}$, and suppose $h\in N_\M(\langle b\rangle)$ has order prime to $p$ and induces a nonsquare on $\langle b\rangle$. The following are equivalent.
\begin{enumerate}
\item One of the two series of Theorem~\ref{thm:normalizer} is a finite-level Hauptmodul.
\item Both are, and the two series coincide.
\item Their coefficients at $q$ coincide.
\item The Brauer trace of $h$ on $\widehat H^{-1}(b,L_2)$ vanishes.
\item $\bar h$ is conjugate to $\bar\sigma\bar h$ in $K$.
\end{enumerate}
Consequently every failure in this test is already visible in weight two. Its two coefficients at $q$ are irrational and interchanged by raising the roots in the spectrum to the $p$th power.
\end{thm}
\begin{proof}
The coefficient difference is $2\beta^{-1}\Tr_{\rm Br}(u\mid A)$, and the power-$p$ operation interchanges the answers. Conjugacy implies evenness, equivalent to success by Theorem~\ref{thm:normalizer}. We prove nonvanishing whenever $\bar h$ and $\bar\sigma\bar h$ are not conjugate. Call this splitting. Details are in \texttt{mirror} and \texttt{fixedlift}.

At three $K=2.\mathrm{Suz}.2$. Only the two faithful twelve-rows of the Brauer table are possible since the next spin degree is $208$ and defect-zero degrees are divisible by $3^7$. Either gives the squared absolute traces below on the outer prime-to-three positions with two lifts in the fusion to $\mathrm{Suz}.2$ (last pair unordered).
\[
\begin{array}{c|rrrrrrrrrr}
i&46&48&50&51&52&58&59&65&67&68\\\hline
|\Tr|^2&32&8&8&20&5&2&11&14&7\pm2\sqrt{10}&7\mp2\sqrt{10}.
\end{array}
\]
For $p\ge5$ use the ordinary normalizer tables (\cite{CT}, \texttt{7\^{}(1+4):(3x2.S7)} and \texttt{13\^{}(1+2):(3x4S4)} for the last two). Splitting means some character of value minus its degree at $\sigma$ (position $5$ by length) is nonzero, since these kill $[E,\sigma]=E$ and characters separate. On the nonsquare part (unique quadratic character), at prime-to-$p$ orders this gives
\[
\begin{array}{c|l}
p&i\\ \hline
5&115\text{--}120,\ 123,124,\ 129\text{--}132,\ 139\text{--}150,\ 157\text{--}160\\
7&43,44,\ 46\text{--}49,\ 69,\ 71\text{--}75,\ 96\text{--}101\\
13&43\text{--}46,\ 49\text{--}56 .
\end{array}
\]
At thirteen these orders have two-part four. A trace-zero $Y$ would have order four by determinant, impossible since $\beta$ has order divisible by eight. At seven remove the odd multiplier by a central scalar, retaining splitting and nonvanishing. This leaves $43,44,46$--$49$ by the cubic character.

At five and seven one may test the dual of $E/\langle b\rangle$ instead of $A$. Indeed the identifications of $K$ with the Leech quotient by \S\ref{sec:unique} and \eqref{eq:sign-normalizer} differ by an automorphism, preserving splitting and multiplier orders. The centre consists of the scalars by projection to $\mathrm J_2.2$ or $S_7$ with kernel of order $p-1$. Write $m=|h|$ and $a=4,2$ respectively for the multiplier order. Take multisets $I$ of $24/(p-1)$ exponents modulo $m$ with $\gcd(m,I)=1$, invariant under $i\mapsto pi,m/a-i$ with even multiplicities at $2i=m/a$, by Lemma~\ref{lem:faith} after choosing a primitive root. For each order the total count and the count giving trace zero by reduction modulo $\Phi_m$ are
\[
\begin{array}{c|rrrrr|rrr}
 p&5&5&5&5&5&7&7&7\\
 m&4&8&12&24&56&6&20&24\\\hline
 \text{all}&4&9&4&38&2&5&2&2\\
 \text{zero}&0&3&2&2&0&1&0&0 .
\end{array}
\]
To exclude these last cases, for the powers $v=h^j$ indicated compare the count of zeros in $jI$ with
\[
 v_p(|C_B(v)|/|C_{K/Z(K)}(\bar v)|)-\mathbf1_{a\mid j}
\]
by coprime lifting, subtracting the central line. Use the fusion to $\mathrm J_2.2$ at five. At seven the odd permutation cannot centralize a seven-cycle.
\[
\begin{array}{cc|c|c|c}
p&m&j&\text{trace zero}&\text{actual}\\\hline
5&8&(1,2)&(0,0),(1,2)&(0,2),(2,2)\\
5&12&3&0,3&1,2\\
5&24&8&2&0\\
7&6&1&0&1
\end{array}
\]
This proves the equivalences.
\end{proof}
\begin{cor}\label{cor:normal}
At each of the four primes there is a failing group $\langle b,h\rangle$ with \emph{every proper subgroup good}. One can take the following data, where $i$ is the one-based class position in the normalizer and $m=|h|$.
\[
\begin{array}{c|rcrcc}
 p&i&h\text{ in }\M&m&|\alpha|&|\langle b,h\rangle|\\\hline
 3&213&\cl{22B}&22&2&66\\
 5&115&\cl{4D}&4&4&20\\
 7&48&\cl{24F}&24&2&168\\
 13&43&\cl{4D}&4&4&52
\end{array}
\]
In particular the obstruction at five and thirteen needs only the faithful action of a cyclic group of order four on the indicated prime group.
\end{cor}
\begin{proof}
Fusion and linear characters give the table. The generators of the linear characters of orders $2,4,2,4$ have values $-1,\mathrm i,-1,-\mathrm i$ for suitable choices, and the cubic character at seven gives one. At three the projection to $\mathrm{Suz}.2$ is $59$, so all rows split.

The cyclic subgroups pass by Theorem~\ref{thm:allcyc} (at seven $h^3$ has class $\cl{8F}$). For other primes than $p$ the test groups of Proposition~\ref{prop:induction} are cyclic, since their normal Sylow subgroup embeds in the cyclic quotient and is central. At $p$ consider a proper complement subgroup. Its action is square except possibly at three and seven for elements of orders dividing two and eight respectively. Then powering $u$ by $p$ agrees with inversion. Since $\alpha=-1$, reciprocal pairing with multiplier gives evenness. Use Lemma~\ref{lem:speciesnormal}.
\end{proof}

\section{Fricke normalizers}\label{sec:forbidden}
The odd Tate group can vanish and the trace on the even group can still fail to generate a modular function field. We first treat the Fricke classes $p\mathrm A$ for $p\ge5$.

\begin{lem}\label{lem:critical}
Suppose $F$ is a normalized finite-level Hauptmodul. If $F'(iy)=0$ at an interior point of holomorphy, then $3/y^2$ is a positive integer. The same test applies to any coefficientwise conjugate.
\end{lem}
\begin{proof}
A critical point has nontrivial stabilizer since the descended coordinate is unramified. Every determinant-one representative in the group has integral trace square. Indeed it is projectively rational by Lemma~\ref{lem:area} and some power belongs to $\Gamma_0(N)$, so its eigenvalues are algebraic integers. If $g$ fixes $iy$ with lower left entry $c\ne0$, then $c^2$ is rational and $\Tr(gTg^{-1}T)=2-c^2$ is integral for unit translation $T$. Now $4c^2y^2=4-\Tr(g)^2\in\{1,2,3,4\}$. Apply Lemma~\ref{lem:area} also to conjugates.
\end{proof}

Put $P=\langle b\rangle$, $K=N_\M(P)/P$, $C=C_\M(P)/P$, $W_i=H^0(b,L_i)$. By \cite[Theorem 4.7]{BR}, \cite[Theorem 4.1]{B3} and integral comparison we have $H^-=0$. The lattices are $p$-locally permutation for $P$, so the form on $W_i$ is perfect and the Virasoro operators retain their adjoints. For $p$-regular $h\in K$ write
\[
 F_h=q^{-1}+\sum_{n>0}a_h(n)q^n,\qquad a_h(n)=\Tr(h\mid W_{n+1}).
\]
These are the Brauer traces of Lemma~\ref{lem:speciesnormal}. In particular $F_1=T_b$, and $F_h=T_{b\tilde h}$ for $h\in C$ with $p$-regular lift $\tilde h$.

\subsection{The outer actions.}
For the primes $17$, $19$, $23$, $29$, $31$, $41$, $47$, $59$, $71$ the groups $C$ are
\[
 \GL_3(2),\ A_5,\ S_4,\ C_3,\ S_3,\ 1,\ C_2,\ 1,\ 1
\]
and $|K/C|=16,18,11,28,15,40,23,29,35$, respectively \cite[\S11]{Wilson}. At $17,19,29$ project onto the extensions by the inverse transpose, the outer involution and inversion, respectively. At $41$ project onto the quadratic character. Elsewhere in this list the odd cyclic factor acts trivially.

\begin{thm}\label{thm:pf}
For every $p\ge17$ dividing the Monster order, all the $F_h$ above are finite-level Hauptmoduls with exactly two exceptions by projected order:
\[
   (p,\text{projection},\text{order})=(19,S_5,6),\qquad (17,\Aut\GL_3(2),8).
\]
Besides ordinary series, the positive possibilities are the following. Write $h'$ for the projection on the group acting on the primary spaces, with the sign group used at $41$. For each row one has
\[
               F_h^2=T_{\cl{NA}}(2\tau)+2c .
\]
\[
\begin{array}{c|c|rr|rrrr}
p& h' &N& c & a(1)&a(2)&a(3)&a(5)\\\hline
17&\text{outer }2&17&1&1&0&3&4\\
19&\text{transposition}&19&2&2&0&1&3\\
29&\text{transposition}&29&1&1&0&1&1\\
41&\text{negative sign}&41&0&0&0&1&1\\
19&4&38&0&0&0&1&1\\
17&\text{outer }6&51&1&1&0&0&1
\end{array}
\]
At $41$ both series occur, with the nonordinary row exactly on the nonsquares.
\end{thm}

\subsection{The Mathieu and projective linear cases.}\label{sec:medium}
\begin{thm}\label{thm:medium}
The normalizer traces on $W$ factor through the indicated projections
\[
 \begin{array}{c|c|c|c}
 p&C&K\longrightarrow\Aut C&\text{outer orders failing}\\\hline
 11&M_{12}&M_{12}.2&10,12\\
 13&L_3(3)&L_3(3).2&6,8,12
 \end{array}
\]
in the sense that elements with the same projection act identically. Inner projections give ordinary series. All remaining outer projections give finite-level Hauptmoduls, as follows. Positions $i$ refer to the ordinary table of $\Aut C$.
\[
\begin{array}{c|r|c|c|r|rrrr}
 p&i&\text{order}&F_{h^2}& c & a(1)&a(2)&a(3)&a(5)\\\hline
 11&13&2&11\mathrm A&3&3&0&4&11\\
 &14&4&22\mathrm B&-1&-1&0&0&-1\\
 &15&4&22\mathrm A&1&1&0&2&1\\
 &16&6&33\mathrm B&0&0&0&1&2\\\hline
 13&10&2&13\mathrm A&2&2&0&4&6\\
 &11&4&26\mathrm A&2&2&0&0&2
\end{array}
\qquad F_h^2=F_{h^2}(2\tau)+2c .
\]
\end{thm}

\subsection{The Held and Harada--Norton cases.}\label{sec:smallnormal}
\begin{thm}\label{thm:smallnormal}
For $p=5,7$ and $b$ of type $p\mathrm A$, the action of the normalizer on $W$ factors through $\mathrm{HN}.2$ and $\mathrm{He}.2$ respectively. Take $h$ of order prime to $p$. An inner projection gives an ordinary series. For an outer projection the complete list yielding a finite-level Hauptmodul is the following, with positions in the ordinary tables of these two extensions. Each listed series satisfies $F_h^2=T(2\tau)+2c$ where $T=F_{h^2}$.
\[
\begin{array}{c|rrrrrrrrr}
 p=5,\ i&45&47&48&50&51&53&55&60&67\\
 T&5\mathrm A&10\mathrm A&10\mathrm B&15\mathrm A&15\mathrm B&20\mathrm A&20\mathrm D&35\mathrm A&60\mathrm B\\
 c&8&4&0&2&-1&0&0&1&0\\\hline
 p=7,\ i&27&28&30&34&40\\
 T&7\mathrm A&14\mathrm A&21\mathrm A&28\mathrm B&70\mathrm A\\
 c&5&1&2&1&1
\end{array}
\]
\end{thm}

\begin{thm}\label{thm:114}
There is a subgroup $D_{38}\times C_3$ of the Monster, with $D_{38}$ dihedral of order $38$, for which the $19$-local test fails. The offending series has integral coefficients and is the actual trace on degree-zero Tate cohomology.
\end{thm}
\begin{prop}\label{prop:irrational}
At $p=17$ the normalizer series for an outer projection of order eight is not a finite-level Hauptmodul.
\end{prop}

We prove these assertions together. Each positive outer trace is determined by its square and leading coefficient. The problem is to recognize this square in every degree when the denominator identity omits some of the comparisons. We give one argument for all $26$ rows.

\subsection{Recovering coefficients.}
Define $C_h=\prod_{i,j>0}\det(1-u^iv^jh\mid W_{ij+1})$. Evaluating \eqref{eq:den} gives $(1-u/v)C_h$ times a unit supported on $p\Z^2$. Indeed a wedge fixed as a set in a permutation basis uses only single fixed points and whole free orbits, the latter of positive sign. All other orbits give regular modules. Thus in Tate degree zero the exterior algebra has generators in exterior degrees one and $p$. The first space is canonical by cup product. An $h$-invariant complement to its products in degree $p$ still gives free exterior generators by triangular change of basis. The extra factor therefore disappears from the vanishing condition of Theorem~\ref{thm:splitden}. We have
\begin{equation}\label{eq:normaldiagonal}
 [u^mv^n]C_h=[u^{m-1}v^{n+1}]C_h\qquad(m\ge2,\ p\nmid(m-1)n).
\end{equation}
Writing $a=a_h$, $A=1-\sum_{i,j>0}a(i+j-1)u^iv^j$, we get
\begin{equation}\label{eq:normalfaber}
 a(mn)=-[u^mv^n]\log A-\sum_{1<d\mid(m,n)}a_{h^d}(mn/d^2)/d=:R_{m,n}
\end{equation}
for $2\le m<p$, $m+n\le p+1$ (the rectangle agrees with $A$), and for $m=2$, $p\nmid n$ (only the top entry and row one matter). At $p\ge11$ start with $a(1),a(2),a(3),a(5)$. Row two and $R_{2,2i}=R_{4,i}$ give the series through $2p-4$. Indeed $a(2i+1)$, $i\ge3$, occurs only on the left with coefficient one. Only $h^2,h^4$ are needed. The tests $R_{3,j}=a(3j)$, $j=3,5$, use in addition $a_{h^3}(1)$.

More generally, when all required powers are known below $t$, put the remaining coefficients equal to zero to form $C^0$. In $mn<4t$ we have exactly
\[
 C_h=C^0\left(1-\sum_{ij\ge t}a(ij)u^iv^j\right).
\]
Indeed changed terms for a power $d\ge2$ require $mn\ge d^2t$, and two changes require $mn\ge(\sqrt t+\sqrt t)^2$. Thus \eqref{eq:normaldiagonal} for $2\le m\le n$, $mn<4t$ is linear. Eliminate high columns first and continue at the least unresolved index among the powers in use.

\begin{lem}\label{lem:fouraction}
A $p$-regular element trivial on $W_2,W_3,W_4$ acts trivially throughout.
\end{lem}
\begin{proof}
If $j$ is the first exponent with nontrivial action of an element, then $j\ge4$. The coefficient at $2i$ agrees with the dimension whenever $p\nmid i$ and $i+1<j$, by~\eqref{eq:normalfaber}. Equality to the dimension forces identity for a prime-to-$p$ action. In particular $j$ cannot be even prime to $p$. Take a moved eigenvector of weight $1+j$. Positive Virasoro modes kill it, so $L_{-r}$ is nonzero on it if $2r(j+r^2)\ne0$ in the field, by $[L_r,L_{-r}]$. This produces another moved vector at exponent $j+r$. For even $j$ divisible by $p$ take $r=2$. For odd $j$ take $r=1$ unless $j\equiv-1\bmod p$, when one takes $r=3$ and $j\ge2p-1$. Each time $j+r=2i$ with $i$ as above.
\end{proof}

\begin{lem}\label{lem:transfernormal}
For $p\ge17$ reduction of Monster invariants onto $W_i^K$ is surjective in every weight. In weights two and three the invariant spaces are precisely the vacuum descendant lines and contain no nonzero primary.
\end{lem}
\begin{proof}
For $p\ge17$ transfer a $P$-fixed lift of a $K$-invariant over $\M/P$. On restriction the free $P$-orbits give norms and the other terms give $|K|$ times the class, a unit multiple. In weights two and three even the averages over $C_\M(\cl{2B})$ are both one (sum the traces divided by centralizer orders over its $349$ classes \cite{CT,Bor}, or use \texttt{normtransfer.py}). The vacuum descendants have norms $12,48$, so give the entire invariant images.
\end{proof}

\subsection{Determining the signs.}
For any of these normalizers the primary characters $x,y,z$ in weights two through four give
\[
 a(1)=1+x,\qquad a(2)=1+x+y,\qquad a(3)=2+2x+y+z
\]
when the descendant blocks are nonsingular. Besides one-step factors twice the primary weight the blocks are
\[
 \begin{pmatrix}120&72\\72&384\end{pmatrix},
 \qquad\begin{pmatrix}20&12\\12&40\end{pmatrix}
\]
on $L_{-4},L_{-2}^2$ of the vacuum and $L_{-2},L_{-1}^2$ of a weight-two primary. The exceptions are $71,41$. The following subtractions all use the ordinary series on $C$ and the fusions of \cite{CT}. On each absolutely irreducible primary space an extension preserving the form is unique up to sign by Schur's lemma. Thus the even powers of a multiplier generator covering an involution act trivially, by Lemma~\ref{lem:fouraction}. In the direct products an odd-order multiplier has no sign choice.

At $23,31,47,59,71$ the dimensions of the three primary complements are $(3,3,2)$, $(2,0,0)$, $(0,1,0)$, $(0,0,0)$, $(0,0,0)$, using only the nonsingular vacuum line in degree four at $71$. Each nonzero complement is absolutely irreducible. At $23$ the traces on the two involution types are $(-1,-1,2),(1,-1,0)$ and on orders three and four are $(0,0,-1),(-1,1,0)$. At $31$ use the standard representation. At $41$ the primary line in weight two has nontrivial sign by Lemma~\ref{lem:transfernormal}, $W_3=L_{-1}W_2$ and the vacuum block and one primary descendant exhaust $W_4$. At $29$ powering by $19$ interchanges the two classes of order $87$ while fixing the three-part. Inversion exchanges the two nontrivial dual lines of $C_3$ in weight two and squares to one by the form. The weight-three primary line has negative sign by transfer and there is no new primary in weight four.

At $19$ powering by $56$ exchanges the two classes of order $95$ with five-part fixed, giving the outer automorphism of $A_5$. Use the standard module $D$ of $S_5$ and the permutation module on pairs minus that on letters, $E$. The restrictions are $E,D,E$. On a transposition the signed triple is $(s,2t,w)$. Testing the eight sign choices with $|a(5)|\le61$ in \eqref{eq:normalfaber} at $(3,3),(3,5)$ leaves $(+,-,-)$ and $a(5)=3$. Thus for $(12)(345)$ the first three coefficients are $2,3,4$ and the same tests give $a(5)=9$. The traces are integral by rational conjugacy. The preimage of this cyclic group in the copy of $S_5$ over the multipliers $\{\pm1\}$ lifts by coprime splitting to $D_{38}\times C_3$.

At $17$ powering by $29$ exchanges the two classes of order $119$ with seven-part fixed. Extend the primary modules of dimensions $6,7,8$ by using the deleted point module of the Fano plane with polarity given by the incidence matrix divided by $\sqrt2$, the deleted module of the eight Sylow seven-groups, and the unique eight-space in the symmetric square of the first. The incidence matrix divided by $\sqrt2$ squares to one on the deleted point space. Subtracting $1+2\cdot6$ on $\GL_3(2)$ leaves norm one. The outer traces on orders $2,6,8$ are
\[
 (0,1,2),\quad (0,1,-1),\quad (\pm\sqrt2,-1,0).
\]
One can sum over the $168$ bases with duality in \texttt{fricke.py}. In the symmetric square the two sixes have opposite signs since the eight-space has rational character and the symmetric square has trace one at order eight. The involution tests with $|a(5)|\le92$ force signs $-,+$ in degrees seven and eight. At order eight choose the conjugate with positive radical. The $(3,3)$ test with $T_{\cl{68A}},T_{\cl{34A}}$ for the square and fourth power gives $a(5)=6+4\sqrt2$.

At $5,7,11,13$ use the subdirect products of $\F_p^\times$ and $\Aut C$ with matching signs \cite[\S11]{Wilson}. The restrictions of the primary triples are irreducible individually and admit self-dual extensions. Here are the character checks. For $11,13$ take the first ordinary character of the indicated degree in the extension, on $p$-regular classes, and write $\epsilon$ for the outer sign.
\[
\begin{array}{c|ccc}
 & X&Y&Z\\\hline
 11&\chi_{45}-Y&\epsilon(\chi_{120}-\chi_{144}+\chi_{54})-1&
                   \epsilon\chi_{54}-1\\
 13&\chi_{12}-1&\epsilon\chi_{27}-X&\chi_{26}
\end{array}
\]
Here $\chi_{26}$ is nonzero on the outer involution. For clarity,
number the ordinary rows locally after omitting the defect-zero
rows in each table. The supports of the three decomposition
columns, in the order $X,Y,Z$, are as follows \cite{CT}.
\[
\begin{array}{c|ccc}
 &X&Y&Z\\\hline
 M_{12}.2 &(3,4)&(4,9)&(7,11)\\
 M_{12} &(2,3,4)&(4,6)&(5,7)\\
 L_3(3).2 &(3,8)&(5,6,8)&\text{defect zero}\\
 L_3(3)&(2,7)&(3,4,5,6,7)&\text{defect zero}
\end{array}
\]
The nonzero entries are one. On each regular class, subtract
the known constituents from a row with just one unknown and
repeat. The degrees obtained are $16,29,53$ and $11,16,26$.
The check \texttt{outerbrauer.py} solves these systems,
checks restriction on all regular classes and compares the
outer values with the three displayed formulas. The values are
real, so the extensions are self-dual.
The signed traces on an outer involution come from $(2,3,-1),(-1,-2,2)$ with signs $(+,-,-),(-,+,+)$ forced respectively by the two tests with bounds $533,258$ on $|a(5)|$. For all outer classes the first test is affine with nonzero slope in $a(5)$ except position $14$ at eleven, where the second leaves only $-1$ (integral by order four and duality). Linear continuation gives agreement through $82,46$ on the positive rows and through $40,46$ on the others (\texttt{medium.py}).

At $5,7$ use the first fourteen Brauer characters of the principal block of the extension. They come in pairs differing by sign, hence restrict irreducibly by Clifford theory. Taking the first of each pair, in order, gives degrees
\[
 (1,133,626,2451,6326,8152,9271),\qquad(1,50,153,426,798,1072,1700).
\]
Positions two through four give the primary spaces. On restriction the weight-six multiplicities are $(4,5,3,2,1,l,1)$ with $l=2,1$ respectively. To reproduce the subtraction take on inner classes the fusion with nonzero translation in $p{:}(p-1)$. Try the three signs and replace each multiplicity $m$ by $-m,-m+2,\ldots,m$ simultaneously on outer classes. Use linear continuation at $t=6$ and, when possible at five, $11$, rejecting inconsistency and nonintegral rational traces. Positions $45,46$ at five and $27,28,29$ at seven leave just $(+,-,+)$ and $(4,5,-3,2,1,-l,1)$. For the two stalls at five set $a(7)=1+X$ at $60$, $a(11)=1+X$ at $67$. Eliminate through $t=17$ in increasing $(m,n)$ with constant pivots only. At $60$ rows $(4,12),(5,6)$ give $X^2-X^3=-X+X^2-X^3/2=0$ and at $67$ row $(7,9)$ gives $-X/2=0$. Thus $X=0$. Agreement on the positive rows extends through $161,57$ respectively (\texttt{small.py}). For $p\ge17$ it extends through $2p-4$ by the two tests and recursion, using also $(3,6)$ to exclude $(1,2,3,5)$ at $29$ (residual $-6$ after multiplication by three).

\subsection{Excluding the other traces.}
Set $D(y)=-1+\sum_{n\ge1}n a(n)e^{-2\pi(n+1)y}$. In each row below $D$ changes from positive to negative between $y_0=\sqrt{3/(m+1)}$ and $y_1=\sqrt{3/m}$, contradicting Lemma~\ref{lem:critical}. Use the conjugate with larger $a(1)$ and the positions of \cite{CT}, except that $17,19$ use outer order.
\[
\begin{array}{c|rrrrrrrrrrr}
 5&46&49&52&54&58&59&61&68,69&70&75&76,77\\
 m&23&35&47&94&332&71&106&57&161&50&52\\\hline
 7&29&31&32,33&35&36&38,39&41,42&43\\
 m&35&107&47&59&71&95&61&934\\\hline
 11&17,18&19&20,21\\ m&59&71&71\\
 13&12&13&14,15\\ m&107&95&71\\
 17&8\\m&95\\19&6\\m&107
\end{array}
\]
For $p\ge11$ replace $y_1$ by the closer $y_0+10^{-5}$ at $11,13$ and $y_0+10^{-6}$ at $17,19$. For exponent $L$ onward use the dimension bound and Fricke invariance to majorize the absolute tail by
\[
 L e^{-2\pi((L+1)y_0-L/(pe))} T_b(ie)
 \ \le\ L e^{-2\pi((L+1)y_0-L/(pe))} j(ie)
\]
since $2\pi L(y_0-1/(pe))>1$. At $5,7$ take $(L,e)=(51,3)$ except $(161,6),(95,4),(257,6)$ at $58,70,43$. Use $j(ie)<2\exp(2\pi e)$. At $11,13$ take $L=41,47$, $pe=24$ and $j(ie)<10^6$. At $17,19$ take $L=37,35$, $pe=25$ and $j(ie)<14000,5000$, bounding $31$ through $36$ at $17$ separately by dimensions. The latter two truncated initial values through $30,34$ exceed $20,8$ in units $10^{-8}$ and the total errors are less than $2,5$ such units. For the $j$ bounds use $E_4-1\le240q(1+4q+q^2)/(1-q)^5$ and $\prod(1-q^n)\ge1-q/(1-q)$. The checks use rational intervals, Machin's formula, integer square roots and Taylor expansion through degree $110$ with geometric remainder after subdividing large arguments (\texttt{small.py}, \texttt{medium.py}, \texttt{fricke.py}, \texttt{critical.py}).

\subsection{The square roots.}
For every positive row put $T=F_{h^2}$ and take $g=g_h$ with leading term $q^{-1}$ and $g^2=T(2\tau)+2c$. It suffices for genus zero to prove meromorphy and invariance under some $\Gamma_0(L)$. Indeed on the group of the square the sign is nontrivial on translation by $1/2$, so its unique simple pole pulls back with ramification two on the kernel and $g$ has just one simple pole.

Here is a common modular certificate. Write $R_d=E_6(d\tau)/\eta(d\tau)^{12}$, $R_d^2=j_d-1728$, $j_d=j(d\tau)$, and $J_d=R_dR_{2d}(j_{2d}-j_d)$. For square-free $N$ with $T$ the series of $N+$ (all exact divisors), put $a$ equal to its odd part. Form $B$ from the $R_d$ if $N$ is odd, the $J_d$ otherwise. On the divisors of $a$ in increasing order use the signs
\[
 \begin{array}{c|c}
 a\text{ prime}&-,+\\
 N=15,21,33,51,70&-,-,+,+\\
 N=35&-,+,-,+
 \end{array}
\]
Here $33$ means $\cl{33B}$. The identity to check, with $D=(a+1)/2$ or $(7a+1)/2$ respectively, is
\begin{equation}\label{eq:polytest}
 (T+2c) B^2=P(T)^2,\qquad \deg P=D .
\end{equation}
Indeed $R_1$ has the sign of reduction modulo two by its square and translation. All odd divisors give the same sign on $\Gamma_0(N)$, and the even ones agree among themselves. Thus $B^2$ descends. At a cusp $W_e\infty$ the pole order of $j_d$ is $ed/(e,d)^2$ by conjugation and the pairs $\{d,2d\}$ are permuted for even $N$. The two sides have poles of order at most $2D$ at the $r=2^{\omega(N)}$ cusps, nowhere else. Match the polynomial part of $B\sqrt{T+2c}$ down to the constant by monic powers of $T$. In all rows $q^D(B\sqrt{T+2c}-P(T))$ vanishes through $2Dr$, sufficient by the pole bound. Thus $g=P(T(2\tau))/B(2\tau)$ is modular on $\Gamma_0(4N)$ (dilation by $2d$ kills the signs).

We record all variants so the same finite test suffices. For each pair $A,T$ below $(A-T)(T-e)=s$ by the index-two inclusion of groups \cite{CN,DGO} and comparison through $q^8$ (the pole degrees on the smaller group are two and one).
\[
\begin{array}{c|ccccc}
 A&\cl{10A}&\cl{14A}&\cl{30B}&\cl{15A}&\cl{22A}\\
 T&\cl{10B}&\cl{14B}&\cl{30C}&\cl{15B}&\cl{22B}\\
 e&4&3&1&2&2\\
 s&16&8&4&9&4
\end{array}
\]
The last two give $(T-2)(A+4)=(T+1)^2$ and $(T-2)(A+2)=T^2$, respectively. For the first three use $N=2a$, $c=0,-1,0$ and take $(T-e)^a$ times the odd $R_d$ combination with signs $(-,+),(+,+),(+,-,-,+)$ respectively. At cusps where $T$ has no pole, $T-e$ has a simple zero and $R_d$ has pole order at most $a$. Elsewhere the latter order is at most $a/2$. The test \eqref{eq:polytest} therefore works with $D=(3a+1)/2$ and the same $r$. Moreover the series of $\cl{20A},\cl{28B},\cl{60B}$ are $-T(\tau+1/2)$ respectively, by comparison through $q^{32}$ on $\Gamma_0(4a)$ (each pole degree $2^{\omega(4a)}$). Take $i g(\tau+1/4)$ from the corresponding row. Quarter translation conjugates $\Gamma_0(16a)$ into $\Gamma_0(8a)$.

Finally
\[
 T_{\cl{20D}}^2=T_{\cl{10B}}(2\tau)-4,\qquad
 T_{\cl{10B}}-4=\left(\frac{\eta(\tau)\eta(5\tau)}
                 {\eta(2\tau)\eta(10\tau)}\right)^4 .
\]
Check through $q^{90}$ on $\Gamma_0(40),\Gamma_0(10)$ respectively. The series of $\cl{20D}$ has pole degree four there by the group $20\Vert2+5$ of \cite{DGO}, and each side of the second equation has pole degree at most two \cite{Eta}. Take the eta quotient at $4\tau$, of level $160$.

\subsection{Comparison to all orders.}
For the cube use the same row except for the following replacements, specifying the square series of the source and of the target:
\[
\cl{51A}\to\cl{17A},\quad\cl{33B}\to\cl{11A},\quad
\cl{21A}\to\cl{7A},\quad\cl{15A},\cl{15B}\to\cl{5A},\quad
\cl{60B}\to\cl{20A}.
\]
With these choices
\begin{equation}\label{eq:row3lift}
 g^3-3cg=g_{h^3}(3\tau)+\sum_{i=0}^2 g((\tau+i)/3).
\end{equation}
Indeed let $L,L'$ be the two levels just proved, $d,d'$ the pole degrees there obtained by squaring, and $\mu$ the index of $\Gamma_0$. The difference is modular at $3L$ by permutation of the three cosets. Its pole degree is bounded by $\mu(3L)(6d/\mu(L)+d'/\mu(L'))$ by counting on a common cover and dividing by the covering degree. The coefficients vanish from $-3$ through this bound. Both this check and \eqref{eq:polytest} use ordinary replication \cite[(9.1)]{Bor} and series multiplication (\texttt{squares.py}, \texttt{quadratic.py}).

Form $C_g$ by replacing $a_h$ in $-\log C_h$ by the proposed coefficients, using the known ordinary even powers. Up to row four $C_g=1-\sum_{i,j>0}g_{i+j-1}u^iv^j$, $g_j=[q^j]g$. This follows by taking logarithms. Row three is \eqref{eq:row3lift}. Rows two and four use vanishing of even coefficients and ordinary replication for $T$, since $g^4-4cg^2+2c^2-4g_3=T(2\tau)^2-2[q]T$.

Suppose the first difference among these rows of series for fixed $p$ occurs at exponent $t$. For one such series put $D=F_h-g$, $U_mD=\sum d_{mn}q^n$ where $d_n=[q^n]D$, and $H=U_2D$, $B=U_3D$. Subscripts now denote coefficients. The same linearization used for finite continuation, multiplied by $g(u)-g(v)$, gives
\begin{equation}\label{eq:threecuts}
 H_n=(gD)_n,\qquad B_n=(gH-g_1D)_n,\qquad H_{2n}=(gB-g_1H)_n
\end{equation}
respectively for $m=2,3,4$, $mn<4t$ and $p\nmid n$. Indeed $(m-1)(n+1)\le mn$ for $n\ge m-1$, and smaller indices see no changes.

Put $b=\lceil t/2\rceil$. Initially $H$ vanishes below $b$ and off multiples of $p$ below $t-1$. If $B$ starts at $j<b-1$ then $p\mid j$, so row four gives $H_{2j-2}=B_j$, impossible by row two. If $H_b\ne0$, then $p\mid b$ and $H_b=B_{b-1}=H_{2b-4}=0$ by the same rows. Thus $t=2K+1$, $H$ starts at least at $K+2$ and $B$ at least at $K+1$ (repeat the argument at $b-1$). Unless $p\mid K(K+1)(K+2)$, \eqref{eq:threecuts} gives $d_t=H_{2K}=B_{K+1}=H_{K+2}=0$.

It remains to check nine residues of $K$ modulo $3p$. Here are the sizes of the linear systems required.
\[
\begin{array}{c|rrrrrrrr}
p&5&7&11&13&17&19&29&41\\\hline
 K\text{ at least}&81&29&41&23&15&17&27&39\\
 L&36&11&5&5&5&4&5&7
\end{array}
\]
In particular $K\ge2L+4$. For $0\le i\le L$ impose, in order, the following equations only at the indicated indices prime to $p$:
\[
\begin{aligned}
 H_{K+i+2}&=0,& B_{K+i+1}&=(gH)_{K+i+1},&
 H_{2K+2i}&=(gB-g_1H)_{K+i}.
\end{aligned}
\]
In the last equation test $K+i$. For $m=2K+s$, $0\le s\le2L+1$, set $d_m=H_{m/2}$ when even, and $H_m=(gD)_m$ if $p\nmid m$. If $3\mid m$, $d_m=B_{m/3}=0$. If also $p\nmid m$, use
\[
 H_m=B_{2m/3}=(gH)_{2m/3}
   =\sum_{\substack{0\le r\le s,\ r\equiv s\bmod3\\p\mid (4K+2r)/3+1}}
       g_{2(s-r)/3-1}\,E_r .
\]
Indeed only odd indices $J\le 2m/3+1<2K$ of $H$ enter, necessarily multiples of $p$. For $3(J-1)/2<2K$ they vanish in increasing order since $H_{3(J-1)/2}=B_{J-1}=(gH)_{J-1}$ and the first member vanishes by row two. Leave all other $H_J$, $J=(4K+2r)/3+1$, as independent $E_r$.

In every case the unit row for $d_{2K+1}$ lies in the rational row span. To reproduce the elimination put this variable first, use $K=ap-j$, $1\le a\le3$, $0\le j\le2$ in divisibility tests only, and write every index as an offset from its indicated origin. Expand $qg$ by squaring, reduce on the rightmost nonzero column and test for a pivot in the first column. The largest required $i$ in each column of the table is exactly the displayed $L$ (\texttt{bandproof.py}). This contradicts the choice of $t$ and finishes all five assertions.
\hfill$\square$

\begin{cor}\label{cor:min114}
The order-$114$ example is minimal by inclusion.
\end{cor}
\begin{proof}
Proper subgroups missing the $19$-part are cyclic of order dividing six. Otherwise their projected orders divide two or three and the $19$-test is positive. At $2,3$ normal Sylow factors have order at most that prime and the three-part is central, so the test groups are cyclic. Apply Proposition~\ref{prop:induction} and the cyclic theorem.
\end{proof}

\subsection{Reversing a three-element.}\label{sec:threea}
\begin{prop}\label{prop:th}
For a cyclic subgroup of type $\cl{3C}$ the normalizer traces are all ordinary series. In the factorization $N_\M(P)=S_3\times\mathrm{Th}$ they ignore the first factor.
\end{prop}
\begin{proof}
Use \cite[Theorem 4.7]{BR}, integral comparison and \cite[Theorem 7.26]{GL}. The compressed algebra over $\overline{\F}_3$ is of type $E_8$, generated by the old $W_3$ with nonzero bracket \cite[Theorem 6.3, Proposition 7.18]{GL}. The Thompson involution gives trace $[q^2]T_{\cl{6F}}=-8$ \cite[Corollary 4.8]{BR}. Thus the action is nontrivial and absolutely irreducible by simplicity and the minimum dimension $248$ \cite[Table 1 and \S4.3.12]{Jansen}. A commuting transposition is scalar and preserves the bracket, hence acts trivially.
\end{proof}

Now take $b$ of type $\cl{3A}$, $K=\mathrm{Fi}_{24}'.2$. Retain the trace notation, \eqref{eq:normaldiagonal} and row two of \eqref{eq:normalfaber}, valid by the same permutation argument. We first give the test for the prime two part of a reverser.

\subsection{Two-elements.}\label{sec:morethree}
\begin{prop}\label{prop:twoouter}
Here is the full outer two-element table. The middle entry is the class of a prime-to-three lift $k$. The next column gives $a_k(1)$, and the last gives either the integer $m$ for a forbidden critical point $m<3/y^2<m+1$, or the class of $T$ in
\[
                        F_k^2=T(2\tau)+2a_k(1).
\]
\[
\begin{array}{c|c|r|c@{\qquad}c|c|r|c}
i&k&a_k(1)&m\text{ or }T&i&k&a_k(1)&m\text{ or }T\\\hline
98&2\mathrm A&277&11&99&2\mathrm B&21&3\mathrm A\\
100&4\mathrm B&37&23&101&4\mathrm B&5&6\mathrm A\\
102&4\mathrm C&5&6\mathrm C&103&4\mathrm D&-3&6\mathrm C\\
115&8\mathrm B&9&47&116&8\mathrm B&1&12\mathrm A\\
117&8\mathrm E&1&12\mathrm E&137&16\mathrm A&3&92
\end{array}
\]
Consequently $\langle b,k\rangle$ at $100$ is bad and at $101$ good, although the class of $b^s k^t$ agrees for all $(s,t)$ between the two groups. The same holds at $115,116$. At $117$ the local test displayed succeeds but the cyclic subgroup generated by the lift is already bad.
\end{prop}

\begin{proof}
Work in the negation centralizer $Q.\mathrm{Co}_1$ of $\sigma$ as in \S\ref{sec:odd}. Use the binary Golay model \cite{CS} with vectors $x/\sqrt8$, $x\bmod4\in m\mathbf1+2\mathcal G$, $\sum x_i\equiv4m\bmod8$. The numbering of \texttt{threea.py} gives isometries
\[
\begin{aligned}
 r={}&(5,6,7)(9,11,10)(12,16,20)(13,19,22)(14,17,23)(15,18,21),\\
 u={}&(4,8)(5,9)(6,10)(7,11)(16,20)(17,23)(18,21)(19,22).
\end{aligned}
\]
with $uru=r^{-1}$. On $A=\La/2\La=A_0\perp A_1$, $A_0=A^r$, both summands have dimension twelve. Binary elimination gives $\rk(1+u)=8$ and $(a,ua)=0$ for all $a$, using $(-3,1^{23})$, twice the code generators and $4(e_0+e_i)$ as generators. The norm-four counts for $r,u,-u$ are $756,4320,240$.

Lift $r$ to order three. On the twisted ground space $S$, conjugation on the signed operator basis of $\operatorname{End}S$ gives trace square $2^{12}$, hence trace $64$ by reduction modulo three. The total ordinary trace in weight two is $(6^2+6)/2+756/2+6\cdot64=783$, as required. Lift $u$ to $h$ normalizing $P$, possible by Sylow conjugacy. Its square has label in $A_0$. On $A^u$ conjugation signs are linear with exponent
\[
 (w,uw)+(w,\overline{h^2})\qquad\text{on }w+uw,
\]
by multiplying lifts. They vanish on $A_1^u=(1+u)A_1$ since $A_1^u$ and $rA_1^u$ intersect trivially. Kill the remaining signs by multiplying by $Q_0=C_Q(b)$, which maps onto $A_0$ by coprime action. The formula then gives $h^2\in\langle\sigma\rangle$. Its ground operator is real with trace square $2^{16}$, excluding square $-1$. The traces of $h,\sigma h$ in weight two thus differ by $4096$. Choose $h$ with trace $4372$, hence ground trace $256$. The untwisted upper bound $(8^2+24)/2+(4320+240)/2$ is attained. These are the two lifts over $98,99$ by fusion.

To compute the ground trace after reduction observe that $(x,ry)$ on $A_1^u$ is symmetric by reversal, alternating by applying $(a,ua)=0$ to $a=rx$, and nonsingular since the two complementary six-spaces are totally isotropic for the original polar form. Also $(x,rx)$ equals the quadratic value by $x+rx=r^2x$. A Lagrangian $E$ therefore gives an $r,u$-stable totally singular six-space $E\oplus rE$. Diagonalize its elementary abelian inverse image on $S$ over $\Z_{(3)}$. The $64$ characters with prescribed central sign form a torsor, permuted transitively by the extraspecial operators over $A_1$. Their spaces are irreducible for $Q_0$ of degree $64$. Exactly one character is fixed by $b$, whose linear part on the torsor has no fixed vector. There $b$ is a rational scalar, hence trivial. All other spaces form free triples. The eight $h$-fixed characters each contribute at most $32$ by the $2^{10}$ fixed labels on $A_0$ in the endomorphism space. Equality in their sum forces trace $32$ on $H^0(b,S)$.

\lead{A common formula.}
For a reverser $k$ centralizing $\sigma$ with isometry $v$ put $D=\La^r$, $B=(1+r+r^2)\La/3D$, $U=(D/3D)/B$. The radical $B=3D^\vee/3D$ and $U$ have dimension six. Use Brauer determinants $P_J(X)=\det(1-Xv\mid J)$ and let $\Theta_s$ be the theta series of $D^{sv}$ with signs of $k$ on momentum pairs. These are linear signs since one can compose with inversion. With $x=q^{1/2}$ we obtain
\begin{equation}\label{eq:reversing}
 F_k=\sum_{s=\pm1}\frac{\Theta_s}{2q}\prod_{a>0}\frac1{P_U(sq^a)P_B(sq^{3a})}
 +x\Tr(k\mid H^0(b,S))\left[\prod_{a>0\ {\rm odd}}\frac1{P_U(x^a)P_B(x^{3a})}\right]_{\rm odd}.
\end{equation}
Indeed the coordinates at three are six singles and six triples. Lift bases of $U,B$ by fixed vectors and norms, averaging the maps over $\langle k\rangle$ and using reversal on triples. Independence on the socle gives a permutation basis for $P$. Filter the complete-function algebra by generator counts from largest frequency downward. Modulo lower products a generator changes by the original matrix. On the triples only products of three equal choices survive Tate reduction, giving its entrywise cube, unchanged over $\F_3$. This proves the formula including the twisted term by Lemma~\ref{lem:twisted} and the ground decomposition. Nonfixed momenta give free orbits.

For $h$ on both sets of six labels four are fixed and two exchanged. With $\eta_d=\eta(d\tau)$ write
\[
 X=\frac{\Theta_+}{\eta_1^4\eta_2\eta_3^4\eta_6},
 \quad Y=\frac{\Theta_-\eta_1^4\eta_3^4}{\eta_2^5\eta_6^5},
 \quad Z=\frac{\eta_2^3\eta_4\eta_6^3\eta_{12}}{\eta_1^4\eta_3^4}.
\]
Then
\begin{equation}\label{eq:s3two}
      F_{h},\,F_{\sigma h}=\frac{X+Y}{2}
                   \ \pm\ 16\left(Z(\tau/2)-Z((\tau+1)/2)\right)
\end{equation}
in that order. Here both theta signs are positive by the construction on fixed labels, including pairs interchanged by $u$. Moreover $F_{\sigma h}=G+27/G$, $G=(\eta_2/\eta_6)^6$. To check this, the two eigenlattices have ranks $10,2$, determinants $4\cdot3^5,4\cdot3$ by counting triple coordinates and using $\rk(1+u)|_{A_0}=2$ (projection of a unimodular lattice gives the dual). Their level divides six since $(a,ua)$ is even, so the half projections have integral norms. The character is $(-3/\cdot)$ \cite[\S2]{Walling}. On $\Gamma_0(12)$ the pole degrees of $X,Y,G,G^{-1}$ are bounded by $10,4,3,3$. After doubling the argument on level $24$ double these bounds and add six for each translated $Z$ \cite{Eta}. Comparison through $q^{35}$ suffices. For all theta checks sum over codewords and parity, assigning one signed variable per orbit and convolving norms and coordinate sums modulo eight. The square identity follows since $z=(\eta_1/\eta_3)^{12}$ is a coordinate on $X_0(3)$ and Fricke sends $z$ to $729/z$, giving $T_{\cl{3A}}=z+729/z+12$.

\lead{Order four.}
Multiply $h$ by lifts in $Q_0$ of
\[
 (0^4,6^4,0^4,6^{12}),\qquad(-9,3^3,15^4,9^4,13^{12}),\qquad2d,
\]
where $d$ has hexadecimal mask \texttt{eee111}, low bit first. For a vector $t$ here the sign becomes $(-1)^{(t,y)}$. In the first two cases the nonzero square label $(1-u)t$ in $\sqrt2 A_2=D^{-u}$ has a norm-four representative, so gives $\cl{2A}$ and the lift $\cl{4B}$. Conjugation by a fixed label changes the central sign since $t\notin(1+u)A_0$, killing the twisted trace. The last vector is fixed of norm six, giving square $\sigma$, class $\cl{4C}$ and zero twisted trace by duality. Formula \eqref{eq:reversing} gives respectively $5,37,5$ at $q$. At $103$ the square is again $\sigma$ but the projected position $3$ in $\mathrm{Co}_1$ lifts to $v^2=-1$. Both polynomials are $(1+X^2)^3$ by irreducibility over $\F_3$, with no nonzero momenta.

\lead{The two lifts of class $\cl{8B}$.}
Compose $u$ with sign changes on $d$. Now $v$ has traces $2,-2$ on $U,B$, and $A_0^v=(1+v)A_0$ has dimension six. The square label $(1+v)t$ runs uniformly over it as one multiplies by $Q_0$. The fourth power is $\sigma$ for $(t,vt)$ odd, killing the twisted trace by rational conjugacy of fifth powers. In that case the signs are $(-1)^{(y,y)/2+(t,y)}$, by the conjugation formula since locally at two $D^{\pm v}=(1\pm v)D$. There is just one order-eight class over this projection in the negation centralizer. Of $64$ labels, $32$ give order eight, with $12$ traces $9$ and $20$ traces $1$ in weight two. The ratio identifies $115,116$ since their centralizer orders are $15360,9216$. Indeed fixing the fourth power restricts conjugation to $C_K(\sigma P)$, and fibres over conjugate images modulo $Q_0$ have constant size within each class. A representative centralizing $\sigma P$ centralizes its unique involution $\sigma$.

\lead{Orders eight and sixteen.}
At $117,137$ put $o=4,8$ respectively. Here $k^o=\sigma$ and rationality again kills the twisted term. The positions of $k,bk^2$ in the negation centralizer are $(42,92),(125,190)$ respectively. Above positions $10,30$ in $\mathrm{Co}_1$ the natural traces of $v,z=v^{o/2},rz$ are $0,-8,\pm2$ by the ordinary square characters. Hence $\Tr(z\mid D)=-4$. The fixed lattice of $z$ is $\sqrt2 E_8$ by the octad model. After dividing the form by two, $D^z$ is even of rank four and determinant nine. Indeed its discriminant embeds in the fixed discriminant of the moving complement, of order at most $\det(1-r)=9$ there by mapping $y$ to $(1-r)y$ modulo $(1-r)$ of that complement. Determinants one and three are excluded by even unimodularity and reduction modulo four.

The two eigenranks of $v$ here are two by trace zero on both the full and the primitive $o$ part. Up to exchange the two determinants after division are $2^j3^A,2^j3^{2-A}$, $j\le2$, $A=0,1$, with elementary primary discriminants by projection. Thus the possible half-norms back in $D$, with $Q'=x^2+xy+y^2$, are
\[
\begin{array}{c|cc}
0&2(x^2+y^2)&6(x^2+y^2)\\
1&2sQ'&2sQ'\quad(s=1,2)\\
1&2(x^2+3y^2)&2(x^2+3y^2).
\end{array}
\]
This is binary reduction for determinants $1,2,4$ or $3,6,12$, dividing by three first at valuation two. At determinant twelve the entries are even, and a mixed pair cannot glue since only one discriminant pairing at two is alternating. The radical dimensions on the two lines of eigenvalues are $A,2-A$. The primitive part has dimension four in each space with roots in one orbit under cubing and inversion. Thus
\[
 P_U=(1-X)^{2-A}(1+X)^A(1+X^{o/2})^{8/o},
 \qquad P_B=(1-X)^A(1+X)^{2-A}(1+X^{o/2})^{8/o}.
\]
Try all four linear signs per binary form and apply row two of \eqref{eq:normalfaber} at even $2\le n\le18$, $3\nmid n$, with square series $\cl{12E},\cl{24B}$. This leaves $-1,1,3$ at $117$ and $1,3$ at $137$. To determine these and distinguish $100,101$ use
\[
 2\sum_{i\ {\rm in\ the\ table}} a_i(1)/|C_K(i)|\in\Z_{(2)}.
\]
Indeed multiply the character by one minus the outer sign and sum over two-elements divided by $|K|$. Apply Brauer induction to the trivial character. In each elementary subgroup the two-elements form its Sylow two-subgroup, giving only odd denominators. The unique triple at $100,117,137$ is $37,1,3$. At $117$ the trace determines the \emph{sum} of the two theta terms. Indeed with all signs retained (\texttt{sign117.py}) six choices have $s=1$ with precisely one trivial sign. One further choice has both forms $2(x^2+3y^2)$ and both signs trivial. In the former case an isometry of $Q'$ takes the nontrivial sign to $(-1)^y$. Averaging the two theta series restricts to even $y$ and
\[
 2Q'(x,2t)=2\big((x+t)^2+3t^2\big).
\]
The oscillator factors coincide since $A=1$. This proves equality in every degree. At $137$ all four choices have $A=0$ and sign $(-1)^y$ on both forms after independent coordinate exchanges.

\lead{Verification.}
Use \texttt{threea.py}, \texttt{threeplus.py}, \texttt{rev16.py}. For $98,100,115,137$ the derivative test uses $35,36,55,87$ coefficients respectively. For the other squares at $101,102,103,116,117$, the levels are $24,24,24,48,24$ with pole bounds $28,28,4,48,4$ before squaring. A signed theta equals twice the kernel theta minus the original for nontrivial sign, growing the level by at most four. At $116$ the rank-six determinants are $2^6 3^2,2^6 3^4$ by the projections, with unsigned level dividing twelve. The theta characters cancel the eta characters, at $116$ with exponents $(-2,-2,2,-4),(2,-4,-2,-2)$ on $1,2,3,6$, at $117$ with $1,-2,1,-2$ on $2,4,6,12$. Double the bounds and add the index for the comparator as in \S\ref{sec:nine}. Checks through $105,105,57,193,57$ suffice. The sign kernel gives genus zero.

Finally the ambiguous pairs have the same square in $K$ at positions $2,9$ respectively. Even powers have unique lifts of two-power order in their $P$-cosets, and $b^sk^t$ for odd $t$ is conjugate to $k^t$. Apply Lemma~\ref{lem:speciesnormal} and Proposition~\ref{prop:induction}. At primes other than three all test groups are cyclic since a normal Sylow subgroup commutes with the normal three-part and the commutator lies in both.
\end{proof}

\begin{thm}\label{thm:s3}
A subgroup of the Monster whose order is the product of two \emph{distinct} primes is good except precisely for an $S_3$ with three-cycle of type $\cl{3A}$ and transpositions of type $\cl{2A}$. Such a group exists. Keeping the three-cycle fixed and using a transposition of type $\cl{2B}$ instead gives a good $S_3$.
\end{thm}
\begin{proof}[Conclusion of Theorem~\ref{thm:s3}]
For $b$ in $\cl{3A}$ the quotient $K$ is $\mathrm{Fi}_{24}'.2$. Its two outer involution classes occupy positions $98,99$ and lift to the indicated classes of the Monster by \cite{CT}. All involutory lifts of the same image are conjugate by $P$. Thus the calculation exhausts the two possibilities. At $\cl{3C}$ use Proposition~\ref{prop:th}.

A noncyclic group of order $pq$ with $p>q$ primes has normal Sylow $p$ and a complement of order $q$. At $q$ only cyclic test subgroups occur. At $p$ use Lemma~\ref{lem:speciesnormal}. For a non-Fricke $p$-element the multiplier of the complement is a square if $q$ is odd. If $q=2$ and it is a nonsquare, the symplectic operator $Y$ of Theorem~\ref{thm:normalizer} has square $-1$ since $u^2$ acts trivially on $A$ by~\eqref{eq:sign-normalizer}. Its spectrum consists of reciprocal pairs, so $P(X)$ there is even. This treats all non-Fricke primes. At the other Fricke primes, the exceptional projections of Theorems~\ref{thm:pf}, \ref{thm:medium} and \ref{thm:smallnormal} all have composite order. Apply Proposition~\ref{prop:induction} and use the cyclic theorem for cyclic groups. Failure is detected by the actual degree-zero Tate species for the indicated $S_3$.
\end{proof}

\subsection{The odd factors of a reverser.}\label{sec:threeend}
\begin{cor}\label{cor:28}
There is a minimal bad subgroup $C_3\rtimes C_{28}$ with a $\cl{3A}$ kernel and complement generator in $\cl{28D}$. Here minimal means that every proper subgroup is good.
\end{cor}
\begin{proof}
At $159,160$ take $\sigma=k^{14}$. The position $222$ of the negation centralizer projects to $59$ in $\mathrm{Co}_1$, lifting to $93$ in $2.\mathrm{Co}_1$, so $v^{14}=-1$. An order-seven isometry fixes less than twelve dimensions \cite{CT}. Thus $v^4$ acts nontrivially on $D$, forcing $\Phi_{28}$. The two factors over $\F_3$ have degree six by $3^3\equiv-1\bmod28$, and lift to
\[
 (1+X^2)^3\pm\sqrt7(X+X^3+X^5),
\]
as is checked by multiplication and splitting of three in $\Q(\sqrt7)$. There are no nonzero fixed momenta or fixed binary labels on $A_0$ since $\Phi_{28}(1)$ is odd. Thus the reduced ground trace is $\pm1$ by its endomorphism algebra and duality. Exchanging the two factors reverses the odd oscillator sign and preserves the untwisted sum. The two choices give $a(1)=4\pm\sqrt7$, both excluded with $135$ coefficients at $m=55,156$ respectively (\texttt{threeplus.py}). Proper subgroups lie up to conjugacy in the complement, the cyclic group of order $42$ or the extension by the order-four group at $103$.
\end{proof}

\begin{thm}\label{thm:threeend}
Let $P=\langle b\rangle$ have type $\cl{3A}$. For $k\in N_\M(P)$ of order prime to three inverting $P$, the group $\langle b,k\rangle$ is good precisely at the following positions of $kP$ in $K$:
\[
                        99,\ 101,\ 102,\ 103,\ 116,\ 136,\ 149 .
\]
In addition to the previous tests, the two local traces at $136,149$ have squares $T_{\cl{21A}}(2\tau),T_{\cl{30B}}(2\tau)$, respectively. There are minimal bad groups $S_3\times C_5$ and $S_3\times C_{11}$, at $119$ and $150$ respectively.
\end{thm}
\begin{proof}
Power maps \cite{CT} leave four more positions with acceptable two-part, namely $119$, $136$, $149$ and $150$. We first do the pair with five-part $c$. Use $2\times\mathrm{Fi}_{23}\le K$ with central involution $h$ at $98$. Position $40$ in the second factor maps to $36$, with involution $\sigma$ at $3$ and five-part at $12$. The products $\sigma h,\sigma hc$ are at $99,119$. Lift this abelian subgroup of order prime to three. As above $\sigma$ is of negation type, $h$ has isometry $u$ of trace eight and positive signs on both fixed lattices, forced by the ordinary trace difference and nonzero ground trace.

In the negation centralizer $bc$ lies at $239$, type $\cl{15A}$. A representative uses the previous $r$ with $c$ given by
\[
 (1,2,3,4,8)(5,19,14,18,11)(6,22,17,21,10)(7,13,23,15,9),
\]
as one checks by the product cycles $1,3,5,15$ and fusion. Thus $D^c$ has rank four and determinant $3^25^2$, with elementary primary discriminants. The minus lattice of $u$ on $D$ is $\sqrt2 A_2$ since it has rank two in $\sqrt2 E_8$ and determinant $2^j3^a$, $j,a\le2$ by projection (divide by two and use the binary determinant modulo four). It is fixed by $c$. The plus lattice on $D^c$ therefore has determinant $4\cdot3\cdot5^2$, by unimodularity at two and splitting at odd primes. Its matrix is divisible by five, giving $\sqrt{10}A_2$. The polynomials on $U,B$ for $uc$ are both $(1+X)(1-X^5)$, since $c$ acts with lengths $1,5$ and the minus rank for $u$ is one on each. The ground trace of $hc$ on reduction is $2$ by the two fixed binary dimensions and congruence to $32$ modulo five (the latter also follows by subtracting the two weight-two traces at $98,99$). This gives $q^{-1}+6q+10q^2+16q^3+\cdots$ at $119$, excluded at $m=59$ with $63$ coefficients.

Multiply $h$ by a lift centralizing $b,c$ of a label in $A_0^c$ moved by $u$. The square is of type $\cl{2A}$ as before. With or without $c$, conjugation by a fixed label kills the twisted term. Both signs on the binary lattices are nontrivial since their reductions equal the common fixed plane in $A_0^c$, its own orthogonal complement. This gives $a(1)=0$, excluding $148$ by congruence to $37$ modulo five. At $149$ the signed theta terms in \eqref{eq:reversing} have level $120$. The eta exponents are $1,-1,-1$ on $1,2,5$ and $-1,1,-1$ on $1,5,10$, repeated at triple indices. The characters cancel and each pole degree is bounded by $28$. Squaring and comparing through $401>112+\mu(120)$ suffices (\texttt{fivedual.py}).

\lead{A second prime.}
For $136,150$ take $\ell=7,11$. In both cases $k^\ell$ is at $99$. Rational conjugacy gives integral $a(n)$ congruent modulo $\ell$ to the corresponding coefficient there. Even powers are ordinary and odd powers coprime to $\ell$ repeat the series. To lift by one digit change $a(j)$ by $\ell^e x_j$, $e\ge1$. The change in $C_k$ divided by $\ell^e$ is, modulo $\ell$,
\[
  -C_{k^\ell}\sum_{d\ {\rm odd},\ \ell\nmid d}\frac1d
                              \sum_{i,j>0}x_{ij}u^{di}v^{dj}.
\]
This follows by logarithmic division since the varied coefficients have unit denominators and $\ell$ is odd. In fact $C_k\equiv C_{k^\ell}\pmod\ell$. In the logarithm of $C_k^\ell/C_{k^\ell}(u^\ell,v^\ell)$ the terms with $\ell\mid d$ cancel and every other coefficient belongs to $\ell\Z_\ell$. Exponentiate and apply Frobenius. This argument includes the even powers.

Apply \eqref{eq:normaldiagonal}, $2\le m\le n$, $mn\le L$. For either position $(I,J)$ in a comparison mark every $ij$ for the displayed $d$ with $di<I,dj<J$ or $di=I,dj=J,d>1$. Unmarked variables enter the exact equations only by leading differences $a(mn)-a((m-1)(n+1))$. Eliminate in increasing $(m,n)$, highest column first. Remove equations marking a free column other than one. If none, propagate from such free columns to pivots depending on them in increasing order and remove equations marking reached columns. Repeat until stable. Here are the ranks from \texttt{fischer.py}.
\[
\begin{array}{r|rrrrrr}
 &L&\text{kept}&\text{rank}&\text{free boundary}&e_{\rm last}&\text{prefix}\\\hline
136&440&348&311&308&56&134\\
150&420&414&359&324&36&62
\end{array}
\]
No marked or required column is reached. Boundary choices are harmless even at higher precision, since a homogeneous change confined to unmarked columns is constant along each connected component of the leading differences and lifts by the same integer on the whole component. Column one is forced for $136$. At $150$ prescribe it from $[-783,783]$ with the required residue and parity of $[q]T_{\cl{33B}}$ by squaring. The $72$ choices leave seven modulo $11^3$, only $10$ modulo $11^4$. The final moduli exceed twice the largest dimension in the respective prefixes. At $150$ we get $q^{-1}+10q+22q^2+39q^3+\cdots$, excluded at $m=43$ with tail starting at $63$. Minimality at $119,150$ follows from the already settled tests on proper subgroups.

\lead{Continuation at $136$.}
The other prefix agrees with $g=\sqrt{T_{\cl{21A}}(2\tau)}$ normalized at infinity. Linear continuation at $135,223,439$ gives agreement through $222,438,876$ in turn. Use \eqref{eq:polytest} with $c=0$, $B=-R_1+R_3-R_7+R_{21}$, $D=11$ through $88$ to get genus zero and level $84$. Use $g$ on powers coprime to $14$, the known series otherwise. Through row nine
\[
 (u^{-1}-v^{-1})C_g=(g(u)-g(v))E(u^3,v^3)\pmod{u^9},\qquad E(0,0)=1.
\]
Indeed compare negative logarithms off $3\Z^2$ as in \eqref{eq:normalfaber}. Even rows reduce by parity to ordinary replication at half the index. For $m=3,9$ the monic Faber polynomial of $g$ with principal part $q^{-m}$ and zero constant differs from $mU_mg$ only on multiples of three. At $m=5,7$ the difference is $g_{k^m}(m\tau)$. For the first pair subtract the translate by $1/3$. The four differences are modular on levels $252,252,420,84$ by permutation of the cosets (use level twelve at $99$). The pole bound as for \eqref{eq:row3lift} gives sufficient comparison orders $432,1296,792,252$, all checked in \texttt{threewindow.py}.

Divide out $E$, which preserves the comparison region. If the difference $D=F_k-g$ starts at $t\ge877$, put $D_m=U_mD$ and $H=D_2$. Linearizing as in \eqref{eq:threecuts} gives
\[
 [q^n]\left(D_m-gD_{m-1}+\sum_{i=1}^{m-2}g_iD_{m-1-i}\right)=0
\]
for $2\le m\le9$, $3\nmid(m-1)n$, $mn<4t$. We have $g_1=g_2=0$.

If $H$ starts at $r\le t-5$ then $3\mid r$ by row two and $9\mid r$ by row three at $2r/3$. For $3\nmid j$, $j<r$, rows three and six give
\[
 [q^{2j}]gH=[q^j]gD_5 .
\]
Thus $D_5$ vanishes below $\lceil r/2\rceil-1$, by row five since $D_4=U_2H$, or for a first term at a multiple of three by the display one index earlier. If $r=2l$, row five gives $(D_5)_{l-1}=H_r$, contradicting the display at $l-2$. If $r=2l+1$ then $l\equiv1\bmod3$ and at $j=l$ it gives $H_r=(D_5)_{l+1}=H_{r+3}$ by row five. But the latter is zero by row three since $9\nmid r+3$. Therefore $H$ starts at least at $t-4$ and $t=2K+1$.

For $j\le t+82$ both $d_j$ and $H_j$ vanish if $3\mid j$, $27\nmid j$, or if $5\mid j$, $3\nmid j$. Apply respectively row three, nine or five at $j/m,2j/m$, taking row nine for $9\parallel j$. Here $D_8=U_4H$ and $D_5$ starts at least at $K-2$ by the preceding argument with lower cutoff $t-4$. Indeed the largest $H$ indices required by the leading products of rows three, five and nine are bounded respectively by
\[
 \frac{2(t+82)}3+1,\qquad 2\left(\frac{2(t+82)}5+1\right),
 \qquad 4\left(\frac{2(t+82)}9+1\right),
\]
each less than $t-4$. In row nine the remaining terms involve only $D_5,D_3,D$ through $2(t+82)/9$, below their starting indices. Also $H_j=0$ for odd $j$ prime to three by row two and parity. Put
\[
 (X_i,Y_i,Z_i,A_i)=(H_{2(K+i)},H_{2(K+i)+1},d_{2(K+i)+1},(D_5)_{K+i}),
\]
zero below offsets $-1,-2,0,-2$ respectively. For $-3\le i\le38$, $3\nmid K+i$, use row two and the display with $v_j=g_{2j-1}$:
\[
 X_i=\sum_{j\ge0}v_j Z_{i-j},\qquad
 \sum_{j\ge0}v_jY_{i-j}=\sum_{j\ge0}v_j A_{i+1-2j}.
\]
Substitute $A_i=\sum_{j\ge0}v_jX_{i+1-2j}$ for $3\nmid K+i$ by row five, zero for $3\parallel K+i$ by row three at $5(K+i)/3$, otherwise a free variable. The unit row for $Z_0$ reduces to zero over $\Q$ for every $K\bmod135$ by \texttt{threewindow.py}, contradicting the choice of $t$.
\end{proof}

\section{The orthogonal test for a reversed nine}\label{sec:v9}

There is one more step between the prime normalizer problem and a criterion for arbitrary subgroups with cyclic Sylow subgroups. Let $g$ have type $\cl{9A}$, set $P=\langle g\rangle$, $b=g^3$, and suppose $h$ has order prime to three and $hgh^{-1}=g^{-1}$. In $B/E=2.\mathrm{Suz}.2$ write $s=gE$. Use the action on $A$ of~\eqref{eq:sign-normalizer} and put
\[
                         W=A/(s-1)A .
\]
Write $\Phi_j$ for a full set of primitive $j$th roots of unity, read on Brauer lifts, and $+,-$ for the two signs.

\begin{thm}\label{thm:v9}
The group $\langle g,h\rangle$ is bad exactly in the following cases, up to a common sign on the eigenvalues of $h$ on $W$. All three occur, and all three are minimal bad groups.
\[
\begin{array}{c|c|c|c}
 \text{spectrum}&|h|& \text{group order}&\text{reciprocal cusp exponent}\\\hline
 +^4,\Phi_4&4&36&72/5\\
 +^2,\Phi_8&8&72&144/5\\
 -^2,\Phi_5&10&90&45/2
\end{array}
\]
Here minimal means that every proper subgroup passes.
\end{thm}

\subsection{An equivariant block count.}
Write $H=\langle h\rangle$, $D=P\rtimes H$, $\alpha(h)=-1$. Over an unramified splitting ring for $H$, extend the table of Lemma~\ref{lem:c9} to $D$. The permutation modules $D_0,E_0$ have the conjugation action of $H$ on the group bases, and $C_0$ has the induced action on the kernel. For $O_0$ use the kernel of
\[
          \alpha D_0\longrightarrow I_{\bar P},
                        \qquad 1\longmapsto\bar g-\bar g^{-1}.
\]
This has the desired restriction since $1+\bar g^{-1}$ is a unit in the local group ring. As in Lemma~\ref{lem:speciesnormal}, induction and splitting show that the grades are sums of these extensions and $A_0$, each tensored with complement lines. The ring they generate lies in the finite algebra obtained by adjoining the augmentation ideals $I_P,I_{\bar P}$ and the lines. In fact $I_P^2=\alpha$ modulo projectives, using the kernel of $\alpha D_0\to I_P$ with $1\mapsto g-g^{-1}$ and the augmentation presentation. Similarly $I_{\bar P}^2=\alpha$ modulo terms in $E_0$ times lines. The relations $C_0= I_P E_0$, $O_0= I_P I_{\bar P}$ modulo projectives follow from comparison of the projective presentations. Products with $E_0$ or $D_0$ reduce by the tensor identity, using only the three prime-order types for restriction to $\langle b,H\rangle$.

For characters surviving on $D_0$ or $E_0$ the tensor identity reduces the calculation to $H$ or $\langle b,H\rangle$ respectively. For example, vanishing of a restriction implies vanishing of its product with the corresponding permutation module, and the smaller algebras are finite dimensional. Otherwise only $A_0$ and $O_0$ contribute, and the product of the two augmentation values is a sign. Fix the choice of element on the complement lines. An even power of $h$ gives the commuting test by restriction. For an odd power use the following full-ring realization, writing $h$ for that power.

Take the two Tate groups for $b$ in degrees $0,-1$ with direct action on representatives, as in Lemma~\ref{lem:speciesnormal}. Keep their $\bar P\rtimes H$ actions. On this modular ring kill the length-three blocks and evaluate the complement lines at $h$. For a length-two block with top character $\xi$ use $\beta\xi(h)$ where $\beta^2=-1$. This is multiplicative. Indeed all blocks extend and split up to complement lines by induction. The square of a length-two block with trivial top gives the line $\alpha$ modulo projectives, from its exterior square and its regular symmetric square. Apply the resulting character to degree zero plus $\delta\beta^{-1}$ times degree $-1$, for $\delta=\pm1$. The periodicity unit calculation remains equivariant since $\bar P$ commutes with $b$. This construction evaluates $O_0$ at $\delta$. Indeed its degree $-1$ group is $\widehat H^{-2}(b,I_{\bar P})$, a block with top character $\alpha^2=1$ by the presentation and periodicity. This proves both realization and exhaustion on the grades.

On each $s$-block of length two, write $\lambda$ for the top eigenvalue of $h$. The bottom eigenvalue is $-\lambda$. The exterior calculation of Theorem~\ref{thm:normalizer} now gives the factor
\[
                     1+\lambda X+\lambda^2X^2.
\]
The linear term uses $\beta^{-1}$ from the first operation and $\beta$ from the second. The determinant uses $\beta^{-2}(-1)=1$. Consequently the tests are \emph{exactly} those for a commuting six-space of the same spectrum. In the notation of Section~\ref{sec:nine}, using the spectrum of $W$ to form $D_h,e_h$, they read
\[
       2F_\delta=D_h+e_h+\delta\left(
        \frac{D_h(\tau/2)}{D_h(\tau)}-\frac{e_h(\tau/2)}{e_h(\tau)}\right).
\]
Negating the spectrum interchanges the tests. Also the prime-order tests at $b$ pass. Indeed on $A$ each eigenvalue on $W$ is accompanied by its negative, so the polynomial of Theorem~\ref{thm:normalizer} is even. For even powers use the commuting result.

\subsection{The six-space and its isometries.}
Let $N=s-1$. We have $N^2=0$, $\ker N=\im N$ by Lemma~\ref{lem:jordan}. Thus
\[
                    (v,w)_s=\langle v,Nw\rangle
\]
gives a nondegenerate symmetric form on $W$, using the alternating form of Lemma~\ref{lem:faith}. The adjoint of $N$ is $-N$. Simultaneous inversion of $b,s$ preserves this symmetric form, since both the multiplier and the sign on $N$ are negative.

Let $J$ consist of the elements of $B/E$ acting on $b,s$ by the same sign, and $J_0$ of those acting trivially on both. Then on $W$
\[
        \im J=\mathrm{SO}_6^-(3),\qquad
        \im J_0=[\mathrm O_6^-(3),\mathrm O_6^-(3)],\qquad
        \ker(J\to\GL(W))=\langle s\rangle .
\]
We give the details. The class of $s$ is position $6$. Its centralizer has order $39191040$ in $2.\mathrm{Suz}.2$, and half this in $2.\mathrm{Suz}$, by the centralizer orders in the two tables \cite{CT}. Use the ternary Sylow calculation of Lemma~\ref{lem:syl} below. For $s$ we can take the site word supported on $3,6,8,9,10,\infty$ with all nonzero digits one. Its block type is $J_2^6$, identifying the order-three class by the same calculation (or the three classes and their centralizer orders). It commutes with the displayed Sylow group. The induced matrices on $NA$ have $729$ distinct values. To check this, take rows spanning the image of $s-1$ by successive independence and express their translates in that basis. The image on $W$ is isomorphic for the centralizing group. The isometry $j$ switching $a_i,b_i$ simultaneously in Section~\ref{sec:comparison} inverts the two rotations, and has determinant $+1$ on $NA$ (two minus signs) and hence on $W$. These calculations are given in \texttt{reverse9.py}. In particular $|J|=39191040$.

In $J_0$ the kernel is a three-group since it acts trivially on both layers and $A$ is faithful. Its order is three by the Sylow calculation. An element of $J$ outside $J_0$ acting trivially on $W$ would act by $-1$ on $NA$. We exclude this possibility as follows. The orthogonal group has order $2\cdot3^6(3^3\mp1)(3^2-1)(3^4-1)$ for the two types, so divisibility by seven forces minus type. The image of $J_0$ has index four in the orthogonal group. Any subgroup of this index is its derived group. Indeed consider the action on four cosets. In each of the two norm classes, reflections in orthogonal lines of the same norm have equal image. To see this, embed the deleted permutation space of $S_5$, scaled appropriately, taking $e_1-e_2,e_3-e_4$ onto the given pair. Its form has nonsquare determinant and the remaining hyperbolic plane gives the required six-space. The alternating group of degree five acts trivially on the cosets by simplicity. Any two lines of the specified norm admit a common perpendicular line of that norm, since their common perpendicular has nonsingular quotient of dimension at least three. Hence the image is abelian of order at most four by reflection generation and invariance of norms under conjugation. This proves the claim and in particular gives determinant $+1$ on $J_0$.

Finally if $y\in J\setminus J_0$ were in the kernel, its square would be in $\langle s\rangle$, simultaneously fixed and inverted by $y$. Thus $y$ would be an outer involution with at most three conjugates in $J_0 y$, since $[J_0,y]\le\langle s\rangle$. Its centralizer would have order at least $6531840$. The unique outer involution position $63$ has centralizer order $380160$ \cite{CT}. This proves the assertion about the kernel and hence the image by the determinant calculation for $j$.

\subsection{Reduction to a five-space.}
\begin{cor}\label{cor:three9}
Each row of Theorem~\ref{thm:v9} is a single conjugacy class of subgroups of the Monster.
\end{cor}

\noindent We finish the theorem and prove the corollary together.
We record the lifting condition. Write $V=E/\langle b\rangle$. Up to a common conjugation, its action is the dual of $A$ up to a sign character. Indeed the two descriptions in Lemma~\ref{lem:jordan} and~\eqref{eq:sign-normalizer} give isomorphisms of $B/E$ to the full Conway normalizer quotient. Passing modulo signs gives $\Aut(\mathrm{Suz})$ \cite{Atlas}. Every automorphism of the latter group is inner, since its simple socle is characteristic and has trivial centralizer. After conjugating, the difference upstairs is a character into the centre of order two. Duality also changes the natural representation only by its multiplier. In particular the two six-space spectra agree up to sign.

Write $g=et$, lifting $s$ by an element $t$ of order three in $C_B(\sigma)$ and writing $e\in E$ in the coordinates of Lemma~\ref{lem:jordan}. The label of $e$ has class $v$ in $V/(s-1)V$. It represents a nonsingular vector, since the central coordinate of $g^3$ is
\[
       \tfrac12\big(2\langle v,sv\rangle+\langle v,s^2v\rangle\big)
                         =\tfrac12\langle v,(s-1)v\rangle .
\]
Use the action on this second six-space. The same image and kernel statements hold there: the only possible change is a twist by the sign on $J/J_0$, and the central scalar $-1$ already lies in the image of $J_0$. Denote the action on $b$ by $\epsilon$.
Modulo a normal three-group the normalizer of $\langle g\rangle$ is exactly
\[
               K=\{y\in\mathrm{SO}_6^-(3): yv=\epsilon(y)v\}.
\]
Necessity follows by taking the top vector of $g^j$ for a unit $j$ modulo nine. Conversely lift an element satisfying this condition through $J$ into $C_B(\sigma)$. The conjugate of $t$ is $t^\epsilon$ up to $\langle b\rangle$. Thus the conjugate of $g$ differs from $g^\epsilon$ by an element of $E$ with label in $(s-1)V$. Conjugation by $E$ removes any such label, and the residual centre belongs to $\langle g\rangle$. The kernel lies over $\langle s\rangle$, proving the assertion. By coprime splitting and conjugacy, conjugacy of the cyclic complements reduces to $K$.

In fact $K\simeq\mathrm{SO}(v^\perp)$ by $y\mapsto\epsilon(y)y|_{v^\perp}$. Extend an isometry of determinant one by the identity on $v$ and multiply by its sign to get the inverse. Thus the six-space spectrum, up to negation, is $+$ together with the spectrum of a semisimple element of $\mathrm{SO}_5(3)$. On the five-space the sign multiplicities are odd for $+$ and even for $-$. The remaining nonsign roots occur in reciprocal and Frobenius orbits of total size at most four. A pair must be $\Phi_4$. A single orbit of size four under cubing and inversion has order dividing $3^2+1$ or $3^2-1$, so gives $\Phi_5,\Phi_{10}$ or $\Phi_8$.

After adding back $+$, compare with the six commuting frames in Section~\ref{sec:nine}, up to negation. The only new cases on the five-space are
\[
            +^3,\Phi_4\qquad +,\Phi_8\qquad +,\Phi_{10}.
\]
Each exists and determines one conjugacy class. The fourth-root plane is anisotropic with a quarter turn, the eighth-root space a dual pair with hyperbolic pairing, and the tenth-root space the field of order $81$ with invariant form $\Tr(cxy^9)$, $c\in\F_9^\times$, unique up to norm rescaling. In the first case this means that a vector and its quarter turn are orthogonal of the same norm, so one can use a vector of either norm. In each case the fixed complement has prescribed dimension and determinant. A conjugating isometry may be negated to have determinant one. The new classes must reverse, since otherwise they lift by coprime splitting to commuting elements, contradicting the commuting list. The calculation \texttt{reversal.py} also enumerates all $51840$ isometries of determinant one. The three class sizes are $540,6480,5184$.

Orders are unchanged through the three-kernel. The only possible complement orders are $1,2,4,5,8,10$. At eight the square has the $\cl{36A}$ frame $1^2\,2^{-2}4^2$, hence class $\cl{4A}$, forcing $\cl{8B}$ by the power maps. Thus the complements pass. No good frame gives an exceptional one by taking powers, and each exceptional class gives one class of cyclic subgroups.

Finally set
\[
       L(h)=\sum_d m_d/d,\qquad L(-h)=L(h^2)/2-L(h)
\]
in the frame notation on $W$. Eta inversion gives rates $L(h)/54$ and $L(-h)/54$ for $D_h$ and $e_h$ at zero. Division at the half argument gives those same rates in order. Up to simultaneous negation choose the frames
\[
         1^{-4}2^3 4,\qquad 1^{-2}2^2 4^{-1}8,\qquad 1^{-3}2^2 5.
\]
The pairs of numerators are
\[
             (-9/4,15/4),\qquad(-9/8,15/8),\qquad(-9/5,12/5).
\]
Taking $\delta=-1$ adds the two dominant positive terms on the imaginary axis, giving the asserted nonintegral reciprocals. Section~\ref{sec:joint} excludes a Hauptmodul. All proper subgroup tests pass. Indeed a group meeting $P$ in at most the cube reduces to the prime or complement tests by coprime conjugacy. A subgroup containing $P$ and projecting properly to $H$ uses commuting elements or, in the last case, a reversing involution. At primes other than three all test groups are cyclic, by the commutator argument of Section~\ref{sec:threeend}. This proves Theorem~\ref{thm:v9}. \hfill$\square$

\section{A classification with cyclic odd Sylow subgroups}\label{sec:criterion}
\begin{thm}\label{thm:criterion}
Suppose the odd Sylow subgroups of $G\le\M$ are cyclic, and a Sylow two-subgroup is cyclic or elementary abelian. Then $G$ is good if and only if the three conditions in Theorem~\ref{thm:norm2} hold together with the following two tests.
\begin{enumerate}
\item For every $P$ of odd prime order $p$ in $G$ and every prime-to-$p$ element $h\in N_G(P)\setminus C_G(P)$ use the following table. Each indicated test must pass.
\[
\begin{array}{c|l}
 P &\mbox{test}\\\hline
 3\mathrm B,5\mathrm B,7\mathrm B,13\mathrm B&
       \mbox{rational polynomial of Theorem~\ref{thm:normalizer}}\\
 3\mathrm C&\mbox{automatic}\\
 3\mathrm A&\mbox{seven positions of Theorem~\ref{thm:threeend}}\\
 5\mathrm A,7\mathrm A&\mbox{inner or listed in Theorem~\ref{thm:smallnormal}}\\
 11\mathrm A,13\mathrm A&\mbox{avoid the exceptions of Theorem~\ref{thm:medium}}\\
 \mbox{larger primes}&\mbox{avoid the exceptions of Theorem~\ref{thm:pf}}
\end{array}
\]
\item For every group of type $\cl{9A}$ in $G$, its prime-to-three reversers must avoid all three spectra of Theorem~\ref{thm:v9}.
\end{enumerate}
In particular this decides the conjecture on every group in the Monster with all Sylow subgroups cyclic.
\end{thm}
\begin{proof}
Failures pass to overgroups. Conversely apply Proposition~\ref{prop:induction}. The two-local part of Theorem~\ref{thm:norm2} was independent of the odd hypotheses. The excluded classes leave odd cyclic Sylow groups of order $p$ or $9$ since both $27$-classes cube to $\cl{9B}$. Use Lemma~\ref{lem:speciesnormal} and the indicated results for all complement powers (Proposition~\ref{prop:th} at $\cl{3C}$). At nine the only nontrivial prime-to-three action is inversion. The remaining tests are cyclic.
\end{proof}
The group $C_9\rtimes C_{10}$ of Theorem~\ref{thm:v9} passes every prime-line test. Thus the nine-test is essential.

\subsection{The minimal failures with a normal prime line.}
\begin{prop}\label{prop:linecount}
Among the nonabelian subgroups $H$ having a normal subgroup $P$ of odd prime order $p$ with cyclic quotient of order $m$ prime to $p$, the failures minimal by inclusion form $58$ Monster conjugacy classes. They have $34$ isomorphism types and $25$ distinct orders.
\end{prop}
\begin{proof}
Write $H=P\rtimes\langle h\rangle$ and $a=|H/C_H(P)|$. Since $H'=P$, the normal line is characteristic. With $P$ fixed the Monster classes in question correspond to conjugacy classes of cyclic complements in the normalizer, by conjugacy of complements inside $H$. The abstract isomorphism type is exactly $(p,m,a)$: $\Aut P$ is cyclic, and reduction of units from $m$ to $a$ is surjective.

It suffices to retain complements passing the cyclic criterion for which the test at $P$ fails on $h$ and passes on all $h^d$, $d>1$ dividing $m$. Indeed a subgroup missing $P$ embeds in the cyclic quotient, and one containing $P$ is the inverse image of a divisor subgroup. Every cyclic subgroup of such an $H$ passes. In fact its $p$-part is contained in $P$, and each other primary part is conjugate into the retained complement, so none contains a forbidden prime power of Theorem~\ref{thm:allcyc}. At a different prime any normal Sylow subgroup in a test group embeds in the cyclic quotient, hence is central in the test group, making the latter cyclic. Apply Theorem~\ref{thm:criterion}.

Here is the list. A cell $m:i,j$ represents two cyclic complements of order $m$, with generators in ordinary table positions $i,j$ \emph{in the normalizer of the line}. The labels refer to \cite{CT}. At $19$ a dash means one complement, described below.
\[
\begin{array}{c|r|l}
P&a&m:\text{positions}\\\hline
3\mathrm A&2&2:172,\quad4:174,\quad8:189,\quad10:193,\quad16:211,\quad22:224,\quad28:233\\
3\mathrm B&2&8:96,102,113,\quad16:182,\quad20:197,203,\quad22:213,\quad56:250\\
5\mathrm A&4&4:144,\quad8:150,152,\quad12:147,157,\quad24:166,\quad36:159\\
5\mathrm B&4&4:115,117,\quad8:119,123,\quad24:147,\quad56:157\\
7\mathrm A&2&6:133,135,\quad8:136,\quad10:139,\quad12:140,\quad16:142\\
&6&6:114,116,\quad12:121\\
7\mathrm B&2&6:43,\quad20:46,\quad24:48\\
&6&6:69,71,\quad24:74\\
11\mathrm A&2&10:98,\quad12:100,101\\
&10&10:80,81\\
13\mathrm A&4&8:76,\quad12:75,77\\
&12&12:69,71,72\\
13\mathrm B&4&4:43,45\\
19\mathrm A&2&6:\text{--}\\
&6&6:\text{--}
\end{array}
\]
Use the normalizer tables of \cite{CT} in this order:
\[
\begin{array}{c|ll}
p&\mathrm A&\mathrm B\\\hline
3&3.\mathrm{Fi}_{24}'.2&3^{1+12}.2.\mathrm{Suz}.2\\
5&(D_{10}\times\mathrm{HN}).2&5^{1+6}{:}2.J_2.4\\
7&(7{:}3\times\mathrm{He}){:}2&7^{1+4}{:}(3\times2.S_7)\\
11&(11{:}5\times M_{12}){:}2&\\
13&(13{:}6\times L_3(3)).2&13^{1+2}{:}(3\times4S_4)
\end{array}
\]
Here are details of an exhaustive calculation (\texttt{linescan.py}). At $\cl{3B}$ pass from the covering table to the indicated normalizer across a three-group kernel, bijectively on prime-to-three classes by coprime conjugacy. Use the criterion on all prime-to-$p$ columns. In the A column of the array use the outer exceptions in the projected automorphism group $S$ of the simple factor, in the B column the nonsquare split classes of Theorem~\ref{thm:mirror}. The multiplier on the left is read in $p{:}(p-1)$, or by sign at three. On the right the abelianization has order $p-1$ and gives the multiplier. Split classes are detected by the support of characters negative on the central sign of the quotient, by column separation. The numbers before and after identifying generators, in increasing prime order down each column, are
\[
\begin{array}{c|c|c}
 &\text{retained columns}&\text{cyclic complements}\\\hline
 \mathrm A&8,16,14,13,20&7,7,9,5,6\\
 \mathrm B&16,16,14,4&8,6,6,2.
\end{array}
\]

For the identification act by units $u\bmod m$ on the character columns by $\zeta_m\mapsto\zeta_m^u$. Equality in this field can be checked by pairing with all powers of $\zeta_m$ under field trace. For A, the pair (multiplier, class in $S$) separates the outer columns, as checked by the fusions. Fix one generator of the multiplier image and use just the units $u\equiv1\bmod a$ on the $S$-columns. This last restriction matters at $\cl{13A}$ with $m=12$, where fifth powers can merge two positions at $a=4$ but cannot at $a=12$.

By Theorem~\ref{thm:pf} the only larger primes to check are $17,19$. The simultaneous projection modulo $P$ to $S\times C_{p-1}$ is onto the pairs with equal signs by the centralizers and orders in Section~\ref{sec:forbidden}. For $17$ the exceptional projection in $S=\Aut\GL_3(2)$ has order eight, and the multiplier order sixteen. For $19$ the projection in $S=S_5$ has order six and $m=6,18$. Each overgroup below contains the full normalizer. The order-$17$ and order-$19$ elements form a single class in their respective overgroups, at positions $12,10$ with centralizer orders $2856,1140$. These are the full centralizer orders in $\M$. Thus the overgroup already realizes every automorphism of the prime line and contains the full kernel of this action. In $(L_3(2)\times S_4(4){:}2).2$ and $(A_5\times\mathrm U_3(8){:}3){:}2$ respectively \cite[\S11]{Wilson}, the columns with these projections and $m=16,18$ all square into $\cl{8E},\cl{9B}$ respectively by \cite{CT}. At $m=6$ the disjoint three-cycle and transposition gives one class for each $a=2,6$, both minimal. This gives $56+2$ classes. Counting triples and products $pm$ in the list proves the other assertions.
\end{proof}
\parttop{VII}{Families of species}{Families of species and the integral grading}{A four-group can have continuously many species. We compute their series using the integer indexing the syzygies. The same calculation separates integrality, congruence modularity and the Hauptmodul property. It also clarifies which symmetries preserve the grading.}

\section{The denominator with only primitive comparisons}\label{sec:denom}
Write $X_h=L_{1+h}$, zero for $h<-1$, and $\lambda_{-t}(U)=\sum_i(-t)^i[\bigwedge^i U]$.
\begin{thm}\label{thm:splitden}
Let $G\le\M$. For any prime $p$, in the split ring of $\Z_p[G]$-lattices the product
\begin{equation}\label{eq:den}
            \mathcal F(u,v)=
   \prod_{m\ge1,\ n\ge-1}\lambda_{-u^m v^n}(X_{mn})
\end{equation}
has zero coefficient at $u^a v^b$ whenever $p\nmid(a-1)b$. Over $\Z$ this coefficient is torsion if $(a-1)b$ is coprime to $|G|$, for $G$ nontrivial. Over $\Q$ the character-valued coefficient is zero whenever $(a-1)b\ne0$.
\end{thm}
\begin{proof}
Use the positive part $\mathfrak n$ of the integral Monster Lie algebra \cite[Definition~3.9]{CU} with our form (see Theorem~\ref{thm:un}). We apply the comparison first over $\Z_{(p)}$ and then complete in each fixed degree. Over $\Z_p$ write $\mathfrak n=B\oplus C$ for degrees outside and inside $p\Z^2$. Each root in $B$ has lattice $X_{mn}$ and perfect contravariant pairing. Indeed one null basis vector pairs by a unit, so Lemma~\ref{lem:transversechart} applies with that vector. The Cartan involution preserves the lattice by the lift of negation. We need neither assertion on root lattices of $C$.

Use the exterior boundary $\partial(x\wedge y)=[x,y]$ with adjoint $d$ over the fraction field, the derivation extending the adjoint bracket. In bidegree $(a,b)$,
\[
            \partial d+d\partial=\lambda(a,b)I,\qquad\lambda(a,b)=(a-1)b,
\]
by \cite[Corollary 4.12]{CU}. More explicitly for any odd derivation raising exterior degree by one, the anticommutator is the sum of the actions on generators and cross terms on pairs, since terms affecting disjoint factors cancel. Thus for $d$ the cross term on degrees $(m,n),(l,k)$ is the polarization $mk+nl$. This suffices over $\Q$ by the ordinary root comparison \cite[\S6]{Bor} and contraction where $\lambda\ne0$.

Delete from $d$ on generators its $C\wedge C$ component and extend as a derivation $d'$. This is integral. In every retained split, contraction against a perfect factor is a projected bracket with its opposite by invariance. For two identical factors the determinant pairing on the exterior square is itself perfect, also at two.

The operator $L=\partial d'+d'\partial$ is triangular in order of increasing number of $C$ factors, breaking ties by decreasing sum of their first coordinates. There are finitely many blocks since the only negative second coordinate occurs once, at $(1,-1)$. On $B$ the operator is unchanged. Denote its restriction to $C$ by $A$. On $B,B$ any change in the cross term gives two $C$ factors from splitting the bracket. On $B,C$ it splits the $C$ factor, then brackets either output with $B$, reducing the remaining first coordinate in $C$. On $C,C$ the new cross term is zero since it has two $B$ outputs whereas both the old term and the removed terms have only $C$ outputs. Thus on each multiset of degrees the diagonal block reduces modulo $p$ to
\[
                 \lambda(a,b)I+1\otimes A^\wedge,
\]
where $A^\wedge$ acts by derivation on $\bigwedge C$. Here $\lambda$ and its polarizations against $C$ vanish on that factor modulo $p$.

Work in one bidegree and take the equivariant projector $e$ of $L$ for the generalized eigenvalue $\lambda$ modulo $p$, by Hensel factorization of its characteristic polynomial. It commutes with $\partial$. For $\lambda$ a unit its image contracts by $ed'e L^{-1}$ on that image. The alternating class is the same as for the diagonal projector, since for two idempotents $e,f$ with the same triangular diagonal, $ef+(1-e)(1-f)$ is an invertible intertwiner. This argument works also for agreement modulo $p$, so on the diagonal we may take $1\otimes e_0$ with $e_0$ the lifted zero projector for $A^\wedge$.

Thus the alternating classes have series $\mathcal F_B\mathcal E_C$ where $\mathcal F_B$ uses the primitive factors of \eqref{eq:den} and $\mathcal E_C$ counts the selected exterior terms of $C$. The latter is a unit supported on $p\Z^2$. Removing it and inserting arbitrary such factors preserves vanishing for $p\nmid(a-1)b$. This proves the local claim, and Lemma~\ref{lem:Reiner} gives the integral claim.
\end{proof}

\subsection{Quasi-replicability.}\label{sec:qparity}
There is an elementary reason the denominator identities cannot by themselves force genus zero. We use the formulation of \cite[Definition 5.8, p.~21]{CU}. It asks for holomorphic auxiliaries $f^{[m]}$ with $f^{[1]}=f$, leading term $q^{-m}/m$, and $[q^j]f^{[m]}=c(mj)$ if $(m,j)=1$, where $f=\sum_{n\ge-1}c(n)q^n$ and $c(-1)=1$. The restricted identity is
\[
   [u^a q^b]\exp\left(-\sum_{m\ge1}u^m f^{[m]}\right)=0
                         \quad \text{if }\gcd((a-1)b,N)=1 .
\]
For a Moonshine species take $N=|G|>1$ and use Newton's identity in the rationalized Adams-closed subring,
\[
           f^{[m]}=\sum_{ad=m} a^{-1}\sum_{j\ge-1}
                                \phi(\psi^a X_{dj})q^{aj}.
\]
Only $d=1$ supplies a negative power, and only $a=1$ contributes at exponents prime to $m$. The exponential is the evaluation of \eqref{eq:den}, so the formal condition holds, also after scalar extension. For $G=1$ take any $N>1$, or at $N=1$ exclude $(a-1)b=0$ as in ordinary replication. Literally $\gcd(0,1)=1$, so keeping these terms in the vanishing test would already exclude the coefficient at $u q^{-1}$. For characters bounded by rank on actual lattices, each fixed Newton polynomial grows at most polynomially in the rank and the series converge on $\HH$.

\begin{prop}\label{prop:qodd}
Every series holomorphic for $0<|q|<1$ of the form
\[
                      f(q)=q^{-1}+\sum_{j\ge0}c(2j+1)q^{2j+1}
\]
is quasi-replicable of every even exponent $N$. In particular the dichotomy proposed on p.~5 of \cite{CU} between Hauptmoduln and finite Laurent polynomials is false under that definition. This holds even for a series from an integral Moonshine species.
\end{prop}
\begin{proof}
Use the same sum with $c(dj)$ in place of the Adams value. It converges by the root test. In any nonzero term $d,j$ are odd, so $m,aj$ have like parity. The exponential preserves this, whereas $(a-1)b$ odd requires opposite parity.

For example take $f=1/(q-q^3)$, or any bounded sequence of odd coefficients of infinite support. On $iy$ it grows exponentially, but after any real unimodular transformation with nonzero lower left entry it is $O(y)$ by geometric summation. This gives uncountably many choices even in $\{0,1\}$ after an arbitrary prefix. In the entire affine family, finite-level modular functions form a meagre set in compact convergence of the regular part. Each level and bound on cusp poles gives a finite-dimensional space by Riemann--Roch.

The arithmetic example is the order-sixteen series of \S\ref{sec:joint}, with forbidden growth $5/256$ and odd exponents \cite{BC}. Its eta quotient is modular on $\Gamma_0(256)$. Any group giving it as a Hauptmodul must already contain that group projectively, since the coordinate separates orbits and countably many nonidentical fractional linear maps cannot give an identification everywhere.
\end{proof}

\section{Unbounded syzygy indices}\label{sec:variation}
\begin{thm}\label{thm:growing}
For $P$ of type $AAB$ or $BBB_9$, write $B_n$ as in Section~\ref{sec:klein}. For every positive multiple $m$ of three, the exponents $m,-m$ both occur in $B_{m^2}$. Consequently a transcendental specialization on the unit circle gives a holomorphic series which cannot be a modular function on any $\Gamma_0(N)$. The result extends to overgroups by restriction.
\end{thm}
\begin{proof}
In $C_\M(j)$ use the element of order 30 at position 248 or 333 respectively. Its fifteenth power with $j$ generates the required four-group. Its square is of class $\cl{15C}$ and supplies commuting $b,s$ of classes $\cl{3B},\cl{5B}$, respectively. Thus $P$ and $s$ centralize $b$. We may take $b$ to be the rotation of our comparison after conjugation.

The action of $P\times\langle s\rangle$ on $U$ lifts to the lattice side commuting with $\rho$ by Schur--Zassenhaus, since the kernel has order three. On projecting to isometries the action is still faithful, since the torus kernel centralizing $\rho$ has order a power of three. For traces of a single element of order prime to three we may use the sign-free lift preserving $r$, by conjugacy of complements in the torus kernel. The involutions centralizing $r$ in $\mathrm{Co}_0$ have just three classes in this centralizer $6.\mathrm{Suz}$ (positions $4,7,10$). Representatives are $z,x,xz$. They are distinguished by their traces $-24,8,-8$ on $\La$. Their traces on $U_2$ are $144,1456,96$ respectively, by the oscillator and short-vector formula of Lemma~\ref{lem:sign}, using zero and 240 fixed shorts for $z,xz$. Therefore $x$ gives type $\cl{2A}$ and the other two give type $\cl{2B}$. Our $P$ cannot contain $z$, since multiplication by $z$ exchanges the other two types and this would give $ABB$. Thus on $\La$ the involution signs of $P$ are precisely positive at $\cl{2A}$ and negative at $\cl{2B}$, by the permuted site basis for $x$ and its negative for $xz$. Their product is negative.

On $U_2$, $s$ has trace $(9+2\cdot9)/3=9$ by the $\cl{5B}$ and $\cl{15C}$ traces. On each of the two 12-dimensional rotation eigenspaces the order-five action has trace $12-5e$ for some $e\in\{0,1,2,3\}$, the same on both. This follows from disjointness of the cubic-root and fifth-root cyclotomic fields. The oscillator contribution is $(12-5e)^2$. The remaining contribution is an even nonnegative integer, the number of short rotation orbits fixed by $s$, paired by negation. Consequently $e=3$. Equivalently the 24-dimensional rational space consists of three copies of the primitive rational representation for $\langle r,s\rangle$ of order fifteen.

Over $k=\overline{\F}_2$ each primitive character space on $\La/2\La$ now has dimension three. It is a $kP$-summand. There is no trivial summand by the incompatible-sign argument of Section~\ref{sec:klein}. Thus each such space is $\Omega k$ or $\Omega^{-1}k$ by Lemma~\ref{lem:syz}.

In the oscillator splitting of Proposition~\ref{prop:fock} take degree one in the $m$ factors indexed by $1,3,\ldots,2m-1$ and degree zero elsewhere. Take zero momentum. This is a direct summand stable under $P,r,s$, of weight $m^2$, and the degree-one part of each factor is $\La\otimes k$. Inside each factor take the very same primitive character space. Their tensor is fixed by $r$ when $3\mid m$. It is a $P$-summand of the rotation-fixed algebra, hence of $L_{m^2}\otimes k$ by Lemma~\ref{lem:comp}. It contributes $\Omega^{\pm m} k$ up to free modules. Self-duality supplies the opposite exponent.
In fact Corollary~\ref{cor:trich} below excludes modularity on any congruence subgroup at every nontorsion parameter. Restrict from any overgroup before applying the species.
\end{proof}

This gives uncountably many quasi-replicable functions even for exponent four by \S\ref{sec:denom}, distinct up to finite fibers already by $B_3$. In all three cases $AAB,BBB_4,BBB_9$ every primitive prime root of order $\ell>3$ gives a failure by Theorems~\ref{thm:jac}, \ref{thm:frameexact}. At all embeddings the values on actual lattices are bounded by rank, being sums of at most that many roots of unity.

\section{The integral oscillator at a threefold twist}\label{sec:threefold}
Use $R=\Z_{(2)}[\omega]$, with $\omega$ a primitive cubic root, and let $\varphi$ send $\omega$ to $\omega^2$. We also use the construction over a finite unramified extension of $\Z_2$, with $\varphi$ the lift of squaring on the residue field. For a free module $B$ on a finite basis define $W(B)$ by one family of polynomial variables $Y_{a,i}$ of degrees $2^i$ for each basis vector $a$. Use the linear coordinates over the fraction field
\[
        p_i(a)=\sum_{j=0}^i 2^jY_{a,j}^{2^{i-j}},\qquad
        p_i\Big(\sum c_a a\Big)=\sum\varphi^i(c_a)p_i(a).
\]
Thus the primitive labels twist by Frobenius. In particular
\[
        \exp\left(\sum_{i\ge0}p_i(a)t^{2^i}/2^i\right)
                    =\prod_{i\ge0}E_2(Y_{a,i}t^{2^i}).
\]
This construction is integral and functorial. Addition of labels multiplies the series, scaling by a Teichm\"uller unit $w$ substitutes $wt$, and scaling by an element of $\Z_2$ raises it to the corresponding binomial power. Such units span the unramified ring over the base. Each coordinate is recovered successively in its own degree. This also shows compatibility with direct sums by tensor product, and base change from the untwisted construction of Proposition~\ref{prop:fock}.
A perfect pairing $B\times B'\to R$ induces a perfect pairing of these polynomial lattices, with the power-sum pairing
\[
                (p_i(a),p_j(b))=\delta_{ij}2^i\varphi^i((a,b))
\]
extended by Wick pairing. Use dual bases and the orthogonal tensor splitting by typical frequencies, as in Lemma~\ref{lem:twisted}. The unit in every other factor tests perfectness of each one. A unit multiple on labels also works.

Let $b$ be the order-three element in Section~\ref{sec:comparison}. Take a two-subgroup $P$ of $C_\M(b)$. Lift it to isometries centralizing $r$ as in Theorem~\ref{thm:growing}, conjugating away torus characters. For one of the two nontrivial $b$-spaces take $r$ as the twist and for the other take $r^{-1}$. Write $\pi_l$ for the projection on eigenvalue $\omega^{-l}$ of this twist, with the sign convention of \cite[(4.25)]{BK}. Set
\[
           B_l=\pi_l(\La_R),\qquad
           \mathcal H_r=\bigotimes_{\substack{m\ge1\\(m,6)=1}} W(B_{-m})[m].
\]
In this formula the subscript $r$ denotes the chosen twist. The two indices are interchanged for the inverse twist.

\begin{prop}\label{prop:tw3}
For each nonidentity $b$-character the actual weight-$n$ module over $R$ for $P$ is
\[
                     S_r\otimes (\mathcal H_r)_{3n-4}.
\]
Here $S_r$ is a free module of rank $729$ with an action of $P$ implementing its action on a finite Heisenberg group. For elementary abelian $P$ it is a permutation module up to a common sign character.
\end{prop}
\begin{proof}
By \S\ref{sec:comparison} we need integral weights in the two twisted modules. Use $u^3=z$.
By \cite[(4.26)--(4.30),(4.37)--(4.38), \S4.3]{BK}, the twisted field of $e^s$ is
\[
    u^{-3(s,s)/2}\,
    U_s
    \exp\left(\sum_{3\nmid l,\ l>0}\frac{3s(-l/3)}{l}u^l\right)
    \exp\left(-\sum_{3\nmid l,\ l>0}\frac{3s(l/3)}{l}u^{-l}\right),
\]
where the indicated modes use the projections $\pi_{-l},\pi_l$ respectively. Put $a=(s,t)$, $c=(rs,t)$. With our sign cocycle
\[
   U_sU_t=(-1)^{-a-c}3^a(1-\omega)^{-c}(1-\omega^2)^{a+c} U_{s+t}
          =D^a\omega^{a-c}U_{s+t},\qquad D=3(1-\omega)\omega .
\]
Thus $A_s=D^{(s,s)/2}U_s$ gives $A_sA_t=\omega^{a-c}A_{s+t}$ and $A_{rs}=A_s$. The exponent form is alternating and nondegenerate on $\La/(1-r)\La$ by unimodularity. Use the model by translations and characters on a Lagrangian. Its matrices span all ground matrices by Fourier inversion. For the inverse twist conjugate and transpose the cocycle by the integral rescaling $(-1)^{(s,s)/2}$ on $e^s$.

The creation coefficients generate exactly $\mathcal H_r$ on oscillators. In fact at $l=m2^i$ take
\[
              p_i(\pi_{-m}s)=(3/m)s(-m2^i/3).
\]
This respects the stated semilinearity since $\varphi^i$ carries $\pi_{-m}$ to $\pi_{-m2^i}$. The factors of different $m$ are recovered separately: in degree $m2^i$ the next coordinate for $m$ enters with coefficient one and all others of lower index in the total grading are already known. For each $m$ the projected integral labels span $B_{-m}$. The same argument applies to annihilation coefficients with the opposite labels. Their contraction into the ground space gives the perfect pairing just proved, with label metric multiplied by the unit $3/m$ by the Heisenberg commutator.
The cross factors are products of integral powers of $1-\omega^j v/u$ \cite[(4.33)--(4.35)]{BK}. Lemmas~\ref{lem:returnground}, \ref{lem:comp} therefore give the lattice up to one scale. The shift is the twisted vacuum weight $4/3$.
Finally, the action of a lifted isometry on the oscillators together with an intertwining action on $S_r$ implements its action on the twisted fields by the formula above. It therefore agrees up to scalar with the action on the integral weights by the irreducibility of this summand as a complex $U$-module. Include the scalar in the ground matrix. The matrices on the oscillator part are integral and invertible, and the equality up to a common scale on each weight forces the same for the ground matrices. If $P$ is elementary abelian, split the alternating space into its orthogonal sign spaces and choose complementary Lagrangians in each. The natural action on the functions on one Lagrangian is by permutations, implementing the required action on $A_s$ exactly. Any scalar discrepancy is then a sign character.
\end{proof}

\begin{cor}\label{cor:c3}
In Theorem~\ref{thm:plane} one may replace the condition by the weaker requirement that each elementary abelian subgroup normalize a subgroup of type $\cl{3B}$.
\end{cor}
\begin{proof}
A pure plane stabilized by an elementary abelian group always contains a stable line. For a stable line the fixed space is covered by Proposition~\ref{prop:fock}. For the remaining pieces one can work in the line centralizer by induction of the two interchanged spaces if necessary. In Proposition~\ref{prop:tw3} the action on $B_1$ is faithful by conjugacy of the two eigenspaces over $\Q$. Its action on $W(B_1)$ modulo two stays faithful. In the proof of Proposition~\ref{prop:fock} a nonzero coefficient $2^d c$ with $c$ a unit gives a series starting after the constant with a unit in degree $2^d$ by the scaling rule. Apply the same block argument on the indices $m\equiv5\bmod6$ around $\sqrt n$. The whole oscillator series at $e^{-t}$ is $\prod_{3\nmid l,\ l>0}(1-e^{-lt})^{-12}$, with logarithm $8\pi^2/(6t)+O(\log(1/t))$ by integral comparison. Take $t=2\pi/(3\sqrt n)$ at oscillator degree $3n-4$. The unmodified exponent is $4\pi\sqrt n+O(\log n)$, and the blocks save a positive multiple of $\sqrt n$. Tensoring with the ground module costs only a constant.
\end{proof}

\section{A finite ring calculation with infinite additive rank}\label{sec:ring}
In this section $P=C_2^2$ and $k=\overline{\F}_2$. A signed syzygy will mean a sign twist of a syzygy of the trivial lattice, including negative syzygies and degree zero. We take minimal covers locally at two.

\begin{thm}\label{thm:ring}
For $AAB$ and $BBB_9$, every grade over $\Z_2$ decomposes as a sum of signed syzygies, regular modules and sign lines induced from involutions. The Moonshine subring of \cite[Definition~2.1]{CU}, generated using individual indecomposable summands and Adams operations, is a finitely generated ring over $\Z$ of infinite additive rank, over both $\Z$ and $\Z_2$ as coefficient rings. Every evaluation on the grades comes either from a proper subgroup or from
\[
                \sum_n B_n(Z)q^{n-1},\qquad Z\in\C^\times .
\]
Every member of this family occurs. In $AAB$ the specialization $Z=1$ gives the unsigned $\cl{2B}$ series and in $BBB_9$ it gives $H_8$.
\end{thm}

\subsection{Homology of the pencil.}
Say that a modular module has the required form if it is a sum of syzygies, regular modules and $k[P/H]$ for $|H|=2$. This class is closed under direct summands, duals and tensor products by Lemma~\ref{lem:syz} and induction from cyclic subgroups. Use $X,Y$ as in that lemma and put $H_D=\ker D/\im D$ for $D=rX+sY$, indexed by $[r:s]\in\mathbb P^1(k)$. Write $h$ for its generic dimension on the module in question.

\begin{lem}\label{lem:pencil}
The module has the required form if and only if
\begin{enumerate}
\item $\dim H_D=h$ away from the three binary directions,
\item for each nonidentity $a$ and any $b$ independent of it, $\dim\T_b\T_a=h$.
\end{enumerate}
Moreover exterior powers of such a module have the required form.
\end{lem}
\begin{proof}
Syzygies have one-dimensional homology everywhere by the free presentations, also after the double operation. Two-point terms have generic and double dimension zero. By descent in Lemma~\ref{lem:syz} all other nonfree indecomposables have equally large top and socle. Their pencil between these is generically invertible. Indeed in the free cover of the inverse syzygy with maps $X',Y'$, the present top consists of pairs
\[
           X'u+Y'v=0,\qquad X(u,v)=v,\quad Y(u,v)=u.
\]
Thus a homogeneous kernel vector has $(u,v)=(rw,sw)$, giving one of lower degree in the inverse syzygy. Iteration excludes this. Normalize one invertible combination to identity. The other map is one Jordan block by indecomposability. Its exceptional parameter must be binary by the first test. There take $X$ nilpotent and $Y=1$ between top and socle. The kernel and cokernel lines of $X$ contribute two to the double count unless the block has length one, the allowed term.

For exterior powers only syzygies need checking. Filter by number of top factors. The pencil lowers this by at least one, with first differential the derivation for the original pencil. It pairs all but a singleton. Each pair leaves its unit and volume in homology. Hence each exterior degree survives at one filtration index, independent of the parameter, with no higher differentials. Constant homology dimension everywhere excludes all the square pencils.
\end{proof}

Call a lattice pure in restriction if at each nonidentity element the nonregular lines have just one sign, allowed to depend on the element. Work over $\Z_2$ or a complete unramified extension, and extend reductions to $k$.

\begin{lem}\label{lem:liftP}
If a lattice is pure in restriction and its reduction has the required form, its indecomposables are exactly of the shapes allowed in Theorem~\ref{thm:ring}. More generally, every individual modular trivial summand in the count lifts to a line, and every individual two-point summand to an induced line, even in the presence of other modular shapes.
\end{lem}
\begin{proof}
Split off regulars by the norm criterion. For a trivial modular summand choose fixed vectors pairing to one in the reduction and its dual, possible over the residue field by linear base change. By \S\ref{sec:klein} twist the compatible signs to positive. Write $J_i$ for the projections of $L$ onto its four rational characters. All signed norms vanish modulo two, so $2J_i\subset L$. For a lift $v$ of the fixed vector, purity gives
\[
       (1-s)v/2\in L^{s=-1}=(1-s)L.
\]
Hence each nontrivial coordinate $v_i$ lies in $2J_i$, taking any $s$ negative there. Since this lies in $(1-s)L$, deleting $v_i$ retains integrality and the pairing modulo two. Do this also in the dual to split the line.

A two-point term with stabilizer $\langle s\rangle$ lifts by induction adjunction since the signed eigenspace of $s$ surjects on the modular fixed space, also in the dual, by cyclic decomposition. Again a splitting exists over the residue field since nonvanishing on the simple top of a composite is a bilinear test. Finally tensor by an opposite integral syzygy to reduce a syzygy to a line. The free presentations and their duals reduce to the modular ones and give inverse tensor shifts up to regulars. Restriction at each involution just twists by $(-1)^i$ up to regulars, preserving purity. Tensor back and use Krull--Schmidt.
\end{proof}

\subsection{Oscillators of signed syzygies.}
\begin{lem}\label{lem:Wsyz}
Let $B$ be the first syzygy or its dual with any sign twist over an unramified extension. Every graded piece of $W(B)$ has the required form on reduction.
\end{lem}
\begin{proof}
By duality take $B$ the regular lattice on four letters modulo the sum signed by $\chi$. Thus in $W$ impose vanishing of the coordinates of this sum. They form part of a variable system by functoriality. Work modulo two and write $Y_{g,i}$ for the original variables in degrees $2^i$, $Q(t)=\prod_{i\ge0}(1-t^{2^i})^{-1}$. Before imposing relations, nonbinary homology is polynomial on $P_i=\prod_gY_{g,i}$ by permutation orbits. An invariant acts by its individually fixed terms since other orbit sums are boundaries. Equivalently identify all four alphabets as in Proposition~\ref{prop:ext}. For $\T_a$ instead, identify letters in pairs, leaving two alphabets of pair products at doubled scale.

For $\chi=1$ write $Z_i$ for the sum coordinates. Generically $Z_{i+2}$ acts by $P_i$, by fourth powering. Kill these first. Each quotient gives the corresponding homology quotient by the exact sequence since the action is injective. Only the unit remains, then $Z_0,Z_1$ give series $(1+t)(1+t^2)$ by degree. On $\T_a$ first kill $Z_{i+1}$ for $i\ge0$. They give the sum coordinates of the two doubled alphabets by squaring, leaving the oscillator on a sign line for $b$. Now $Z_0$ gives another copy shifted by one, split by parity. The sign-line Tate series on its own scale is $1+t$ by the same two-letter calculation (higher relations remove all pair products). This proves both tests.

If $\ker\chi=\langle a\rangle$, use the two coset sums with coordinates $U_i,V_i$. Equating them is equivalent to killing the signed sum, by taking the quotient of their series. Thus impose the invariant regular sequence $Z_i=U_i+V_i$ in characteristic two. For $s\ne0$ we have, also on each previous quotient,
\[
                 D H+H D=Z_i,\qquad H=s^{-1}U_i b ,
\]
where letters act by multiplication. Hence every relation gives a shifted copy as well, with section on cycles given by $H$ modulo the relation. In nonbinary directions the series is
\[
       Q(t^4)\prod_{i\ge0}(1+t^{2^i})
                  = Q(t^4)/(1-t)=(1+t)Q(t^2).
\]
For $\T_b$ or $\T_{ab}$ first, this splitting commutes with $a$ (replace $b$ in $H$ accordingly), so the double series is the same. For $\T_a$ first the $Z_{i+1}$ equate the pair alphabets, leaving one fixed alphabet in doubled degrees and its shift from $Z_0$. All calculations stabilize degree by degree. Apply Lemma~\ref{lem:pencil}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ring}]
By Theorem~\ref{thm:growing} the order-fifteen splitting gives pure three-spaces, hence signed first syzygies or their duals by Lemma~\ref{lem:liftP}. Lemma~\ref{lem:Wsyz} applies throughout the ordinary and both twisted sectors by Propositions~\ref{prop:fock}, \ref{prop:tw3}. Permuted momentum labels, tensor products and direct summands preserve the allowed reduction. Lift on $L_n$ using Lemma~\ref{lem:sign}.

The local span $\mathcal R$ of the allowed shapes is a ring by stable tensor shifts and induction. It is exterior closed. This is clear for signed permutations, and exterior powers of syzygies retain purity by the stable wedge basis at each involution. It uses pairs and possibly one singleton according to degree parity. Apply Lemmas~\ref{lem:pencil}, \ref{lem:liftP} and exterior addition. Thus $\mathcal R$ is Adams closed.
There is no descent ambiguity here. For any integral four-group lattice let $J_i$ be its four projected lattices. Its image lies between $4J$ and $J$ by the norm formulas. A local lattice is described the same way and the gluing modulo four gives a global model just by choosing bases. Local isomorphism at two implies global isomorphism, since on each coordinate the change of basis modulo four lifts to an integral unimodular matrix by elementary operations and the fact that both units modulo four lift to units. This proves bijectivity of the monoids, including for indecomposables.

Write $A$ for the Moonshine subring. It contains a signed syzygy $V$ of nonzero index $i$ by the weight-three test, and its dual by self-duality of the grade. Then $\mathcal R$ is a finite module over $\Z[V,V^*]$: apart from the finite list of signed permutations, it suffices to take the indices modulo $|i|$ and the four twists, since multiplying by $V$ or its dual shifts an index up to regular terms. The submodule $A$ is finite too by Noetherianity. This proves finite generation as a ring. Infinite additive rank was proved in Corollary~\ref{cor:CU}.

Every complex character of $A$ extends to $\mathcal R$ by this finite extension. Indeed one can tensor the inclusion with $\C$ by flatness and use lying over at the maximal ideal defined by the character, with residue field still $\C$. If some proper permutation induction survives, restriction to that subgroup suffices as in Section~\ref{sec:V4}. Otherwise only the signed syzygies count. Their values are $\chi(t)Z^i$ on the twist by $\chi$ of index $i$, for one $t\in P$ and $Z\ne0$, by stable multiplication. For each actual summand in weight $n$ we have
\[
             \chi(s)(-1)^i=\epsilon_s(n),\qquad s\ne1 .
\]
Taking the product gives $i\equiv n\bmod2$. Thus $\chi(t)$ only changes $Z$ to $\pm Z$ on this series. Conversely Lemma~\ref{lem:syz} realizes every such evaluation. Finally $B_n(1)$ is the double Tate dimension by Lemma~\ref{lem:pencil}. Taking the $\cl{2B}$ element first gives the claimed specializations by the kernel and image calculation of Section~\ref{sec:four}: the second element projects to $1$ in $AAB$ and to the class of $\bar x$ in $BBB_9$.
\end{proof}

\section{The two rotation families}\label{sec:families}
\begin{thm}\label{thm:jac}
Write $\mathcal A$ for $AAB$ and $\mathcal B$ for $BBB_9$. In either case
\[
             f(\tau,u)=\sum_{n\ge0}B_n(Z)q^{n-1},
                      \qquad Z=e^{2\pi i u},
\]
is holomorphic on $\HH\times\C$. For fixed $u$, it can be modular for a congruence subgroup only if $Z$ is a root of unity. The precise orders giving a finite-level Hauptmodul are
\[
\begin{array}{c|c}
            \mathcal A &1,2\\
            \mathcal B &1,2,3,4,6.
\end{array}
\]
In $\mathcal B$ at a primitive sixth root the answer begins
\[
              q^{-1}+6q+4q^2+5q^3+20q^4+40q^5+\cdots .
\]
It is a Hauptmodul invariant under $\Gamma_0(24)$, distinct even up to normalized half-shift from all ordinary Monster traces.
\end{thm}
We first obtain the charge formula, including the following coefficients, directly from rotation.
\[
\begin{array}{c|cc}
     & B_2 & B_3\\\hline
    \mathcal A & 188+22s^2 & 1024s\\
    \mathcal B & -4+10s^2 & 4s^5
\end{array}
        \qquad s=Z+Z^{-1}.
\]
We finish the modular assertions after identifying the common lattice construction in \S\ref{sec:latjac}.
\subsection{Counting the syzygy indices.}
It is necessary to keep the indices in Lemma~\ref{lem:Wsyz}, not only their count. We give the details. For $B$ the dual of the augmentation ideal twisted by $\chi$, the $\Phi$-series of $W(B)$ is
\begin{equation}\label{eq:PhiW}
 \begin{cases}
       (1+tZ^{-1})(1+t^2Z^2), &\chi=1,\\
       (1+tZ^{-1}) Q(t^2), &\chi\ne1 .
 \end{cases}
\end{equation}
For the untwisted case we need just degrees $0,1,2,3$, by Lemma~\ref{lem:Wsyz}. Here are small binary matrix details for reproducing the indices. Use the ordinary oscillator with variables $h_{i,j}$, $i=0,1,2$, $j\ge1$, the $j$th coefficients of three label series $H_i$. Put $H_3=(H_0 H_1 H_2)^{-1}$. Act on the monomials of each fixed degree by the two translations of the four labels, putting $X=a-1$, $Y=b-1$. For a sequence $C_{-1}=0$, $C_l=X^{-1}(Y C_{l-1})$, set
\[
             c_l=\dim(C_l\cap\ker Y)-\dim(\ker X\cap\ker Y)-\rk XY,
             \qquad l\ge1 .
\]
This counts the positive indices at most $l$. Indeed $C_l\cap\ker Y$ consists of possible last coefficients of polynomial kernel vectors of degree $l$ of $rX+sY$, with $X$ killing the first coefficient. After removing the joint kernel a regular summand contributes one, and on the top of a syzygy of index $j>0$ the pencil has one kernel generator of degree $j$, by the descent in Lemma~\ref{lem:pencil}. Negative syzygies and square nonsingular pencils add nothing. Transposing both matrices counts negative indices by absolute value, denoted by $c_l^*$. The binary ranks are
\[
\begin{array}{c|r|r|rr|rr}
  \text{degree}&\dim&\rk XY&c_1&c_2&c_1^*&c_2^*\\\hline
  2&9&1&0&1&0&0\\
  3&22&4&1&1&1&1
\end{array}
\]
In degree two this is already the typical factor. In degree three remove the single dual syzygy coming from the factor with scale three. The two surviving indices are respectively $2$ and $1$, as claimed.
For nontrivial $\chi$ use the proof of Lemma~\ref{lem:Wsyz}. For monomials in $U_i$, $i\ge1$, multiply by them from degree zero and from degree one. This gives a map from the predicted lines and first dual syzygies. It induces an isomorphism on nonbinary homology. Indeed the sections there give square-free products of all $U_i$ over the algebra of the $P_i$, with $U_0$ representing the degree-one class. And $U_{i+1}^2=U_{i+1}V_{i+1}$ represents $P_i$ by identification of the four alphabets before quotient.

The same proof applies with $b$ or $ab$ first in double Tate by the equivariant sections. With $a$ first, $U_{i+1}$ gives the surviving pair variable and $(b-1)Y_{1,0}$ represents the odd shift since its $X$-image is $Z_0$ before the last relation. Thus on projecting to syzygy summands the map induces isomorphisms on pencil homology everywhere. Indeed there double Tate on syzygies is the first homology, and $ab-1=a(X+Y)$. Append a free embedding of the source. The cokernel then has zero homology in all directions, hence is free by Lemma~\ref{lem:pencil}. Splitting and cancelling proves \eqref{eq:PhiW}. Duality inverts $Z$.
\subsection{The trace formula.}
Define the following series, depending on $Z$:
\[
         G(t)=(1+tZ)^2(1+t/Z)^2
         \begin{cases}
           Q(t^2)^4 &(\mathcal A),\\
           (1+t^2Z^2)^2(1+t^2/Z^2)^2 &(\mathcal B).
         \end{cases}
\]
Write $\Theta=E_4(2\tau)$, $d=9$ in $\mathcal A$ and $\Theta=1$, $d=1$ in $\mathcal B$. Put
\begin{align*}
 U&=q^{-1}\Theta\prod_{m\ {\rm odd}>0}G(q^m)^2,\\
 V&=q^{-1}\prod_{m\ {\rm odd}>0}G(\omega q^m)G(\omega^{-1}q^m),\\
 W&=q^{1/3}\prod_{m>0,\ (m,6)=1}G(q^{m/3}).
\end{align*}
Then, with fractional powers interpreted using $\tau$,
\begin{equation}\label{eq:jacform}
            3 f(\tau,u)=U+2V+2d\sum_{j=0}^2 W(\tau+j,u).
\end{equation}

The signed first syzygies in Theorem~\ref{thm:growing} have nontrivial twist for $\mathcal A$, trivial for $\mathcal B$ by restriction. Both Frobenius orbits $\pm\{1,2,4,8\}$ of primitive exponents at fifteen contain two of each rotation character and contragredient pairing reverses the syzygy indices between orbits. Thus each rotation space gives $G$ by \eqref{eq:PhiW}. Its typical degree $l$ has eigenvalue raised to $l$ by the scaling rule. Averaging the three weighted $\Phi$-series projects to rotation invariants.
Only $P$-fixed momenta contribute to $\Phi$, by the sizes of the permutation orbits. Nonzero fixed momenta come in threes under rotation, so appear only in $U$. In $\mathcal B$ there are none by the trace calculation. In $\mathcal A$ the fixed rational space has dimension eight by the same calculation and equals the fixed space of its $\cl{2B}$ involution represented on the lattice by $xz$. The lattice there is $(1-x)\La$ by purity at $xz$. Dividing the form by two gives an even unimodular lattice: evenness follows from $(s,xs)\in2\Z$ by the local site basis at two. The projection of the unimodular Leech lattice onto this rational space is the dual of its fixed lattice by primitivity, and $(1-x)$ is twice the projection. This proves unimodularity after division and gives theta series $E_4(2\tau)$.

Finally the ground permutation module of Proposition~\ref{prop:tw3} contributes the number of fixed labels in its Lagrangian. These are $3^2$ and $1$, respectively, since the fixed alternating space has dimension half the fixed rational dimension by reduction over $\Z_3[\omega]$ and averaging by $P$. In the twisted oscillator only one rotation eigenspace at each typical index occurs. Integer weight selection is precisely the translation sum divided by three. This proves~\eqref{eq:jacform}. The products converge normally on compact subsets as claimed.
Use $\theta(v;s)=\sum_{l\in\Z} e^{\pi i l^2s+2\pi ilv}$. Put
\[
        D(\tau,u)=
        \begin{cases}
          \theta(u;2\tau)^2/\eta(2\tau)^6 &(\mathcal A),\\
          \theta(u;2\tau)^2\theta(2u;4\tau)^2/
                     (\eta(2\tau)^2\eta(4\tau)^2)&(\mathcal B).
        \end{cases}
\]
Then $U=\Theta D^2$ and $W=D(\tau/3,u)/D(\tau,u)$ by triple product.

\section{The singular four-group and higher differentials}\label{sec:binary}

The remaining pure four-group $BBB_4$ behaves differently. Each of its three involutions lies in the extraspecial subgroup attached to each of the others. In particular the other involutions act trivially after any one Tate operation. This does not by itself rule out the longer singular blocks of Lemma~\ref{lem:pencil}.

\begin{thm}\label{thm:nobinary}
Take $P$ of type $BBB_4$. In every weight, the pencil of Lemma~\ref{lem:pencil} has its generic homology dimension in all three binary directions. In particular no even-dimensional indecomposable there, apart from the free one, has a binary root. Moreover
\[
                \sum_n B_n(1)q^{n-1}=-T_{\cl{2B}}(\tau+1/2).
\]
\end{thm}
\begin{proof}
\lead{The first obstruction.}
Fix a generating pair $a,b$ of $P$ and write $X=1+a$, $Y=1+b$ in characteristic two. Use the field $k=\overline{\F}_2$. Introduce a parameter $u$ and the square-zero operator
\[
             d=X+uY,\qquad A=\T_a(M_\Z\otimes k).
\]
If the rank drops at $X$, choose across all weights the least positive exponent $r$ in the Smith form over $k[[u]]$. Indeed $d$ splits into arrows $u^i$ and zeros since its kernel is a summand and $\im d\subset\ker d$. Every homology class at zero lifts to $v$ with $dv=u^r v_1$, and
\[
                  \Delta[v(0)]=[v_1(0)]
\]
is well defined, nonzero and square zero by these arrows. It commutes with the centralizer of $P$. We have $r\ge2$ since $Y$ acts trivially on $A$ by Corollary~\ref{cor:coone}.

For any mode product and a second lift $dw=u^r w_1$, we have modulo $u^{r+1}$
\[
 d(v\cdot w)=u^r(v_1\cdot w+v\cdot w_1)+u(1+u)Yv\cdot Yw.
\]
Add $u(1+u)v'\cdot Yw$ to the lift on the left. Since $dv'=Yv+(u^r v_1)'$, $dYw=u^rYw_1$ and $Y^2=0$, this cancels the last term apart from $ru^r v_1\cdot Yw$, zero on homology since $v_1(0)$ is a cycle and $Yw(0)$ a boundary. Thus $\Delta$ is a derivation.

\lead{The single Tate algebra.}
Conjugate $a$ to $j$. By comparison at $j$ the algebra $A$ can be computed as $\T_j(V_{\La,\Z}\otimes k)$. It is graded by the fixed momenta. Give $\La^j$ half its original pairing and denote the resulting lattice by $D$. Thus $D$ is the odd unimodular lattice $D_{12}^+$ of Section~\ref{sec:four}, and $e^\lambda$ has weight $(\lambda,\lambda)_D$. In momentum $\lambda$ its line is the whole lowest space.
The roots and norm-three vectors generate $D$, hence their exponentials give all exponential lines by leading products. They generate the algebra. Indeed the surviving oscillator monomials on each fixed momentum have identical labels in each exchanged pair of alphabets. Their generators $H_{3a_i,l}H_{3b_i,l}$ are precisely the images of $H_{3(a_i+b_i),2l}$ by addition of alphabets. Arbitrary products of the latter coefficients on any exponential are obtained by the ordered formula of \S\ref{sec:comparison}, compensating total momentum in the last field and removing scalar factors before taking coefficients.

Momentum gives a torus $T=\Hom(D,k^\times)$ in the reduced graded automorphism group. This is a linear algebraic group, by the closed conditions on two generator spaces preserving word relations in both directions. The centralizer of $T$ is $T$ by multiplicativity on lowest momentum lines, so $T$ is maximal. Its normalizer acts modulo $T$ by isometries on $D$ by the same lines. Thus every element of order $23$ can be conjugated into $T$. Indeed each component meets the normalizer by conjugacy of maximal tori, and an integral representation in dimension twelve excludes order $23$ by cyclotomic degree. Apply the semisimple element theorem in the identity component \cite[Theorem 16.33 and Corollary 17.36]{Milne}.

Take $h$ of order $23$ in $C_\M(P)$ by Theorem~\ref{thm:v4}. Its fixed dimension on $A_2$ is $276/23=12$. The Brauer traces for nontrivial powers are the ordinary traces after multiplying by $a$, by Lemma~\ref{lem:sign} on the eigenlattices, zero by the order-$46$ rows over $\cl{2B}$ in \cite{CT}.

\lead{The obstruction vanishes.}
Conjugate so that $h$ lies in $T$. Its fixed space in weight two is now exactly momentum zero, parametrized by $t_\lambda=[H_{\lambda,2}]$, $\lambda\in D\otimes k$. Indeed the cross terms vanish by the paired alphabets which give twelve independent labels. Their modes one act on $e^\mu$ by
\[
                  \binom{2(\lambda,\mu)_D}{2}=(\lambda,\mu)_D\pmod2
\]
from the lattice field of $(\lambda(-1)^2+\lambda(-2))/2$. These modes are derivations since weight and norm agree modulo two, forcing only even powers of the field variable. They kill momentum zero in weight two, spanned by opposite exponential products in mode one on roots and mode three on norm-three vectors.

Now $\Delta$ preserves this toral space. In $[\Delta,(t_\lambda)_1]=(\Delta t_\lambda)_1$ the diagonal on each exponential line is zero. Hence $\Delta t_\lambda=0$ by unimodularity. The toral eigenvalues separate roots up to negation since a nonzero difference in $2D$ has norm at least eight. Opposites have distinct $h$-eigenvalues. Thus $\Delta$ kills each root by square zero. On the norm-three lines the operators $(e^\alpha)_1(e^{-\alpha})_1$ for roots $\alpha$ project to those pairing to one with $\alpha$ by the leading product. These tests recover the individual signs by pair sums and differences. Thus $\Delta$ kills all generators, impossible. This excludes the rank drop in each binary direction. The series follows from the pencil and Lemma~\ref{lem:sign}.
\end{proof}

\section{Only finitely many exceptional pencils}\label{sec:finite}
We address the distinction in \cite[\S7(4)]{CU} between finite additive rank and finite generation as a ring.

\begin{thm}\label{thm:V4finite}
For every Monster four-group the Moonshine subring over $\Z$ or $\Z_2$ is finitely generated as a ring. Its additive rank is infinite exactly at $AAB,BBB_4,BBB_9$. At $BBB_4$, apart from regulars and syzygies, every modular block occurring anywhere occurs with its \emph{exact} parameter and length already in weight three.
\end{thm}

The other rows follow from Theorem~\ref{thm:ring} and \S\ref{sec:V4} since signed permutations are exterior closed. At $BBB_4$ we first prove detection by weights two and three together.

\lead{Products.}
Write $B(l,\xi)$ for the block with top-to-socle maps $X=I,Y=J_l(\xi)$, a single Jordan block at $\xi\notin\F_2$ (compare \cite[\S5.9]{Ben}). Its syzygy is itself by the free cover with kernel top $(J_l(\xi)u,u)$. For $l,m\ge2$ modulo free terms,
\begin{equation}\label{eq:bands}
 B(l,\xi)\otimes B(m,\eta)=
 \begin{cases}
 0 & \xi\ne\eta,\\
 2B(\min(l,m),\xi)& \xi=\eta .
 \end{cases}
\end{equation}
Indeed read the elementary divisors as the torsion in the cokernel of $tX+Y$. On $R=k[t,x,y]/(x^l,y^m)$ put $T=x+\xi,U=y+\eta$. By number of socle factors the maps are
\[
       R\xrightarrow{(t+T,t+U)^t}R^2\xrightarrow{(t+U,t+T)}R,
\]
with extra entry $t+TU$ from first to last. Distinct parameters give split row and column locally. Otherwise let $s=t+\xi$ and $l\le m$. The row cokernel is $k[t]/s^l$ by setting $x=y=s$, and the injective column has the same torsion by transposition in the perfect top-coefficient pairing. The row cokernel embeds, with quotient the column cokernel. To split off the latter torsion, apply the column to
\[
       p=\Big(\sum_{i=0}^{l-1}x^{l-1-i}s^i\Big)
         \Big(\sum_{j=0}^{m-1}y^{m-1-j}s^j\Big).
\]
and divide by $s^l$. This is a torsion generator by injectivity and $p\notin sR$. It lifts with last entry zero since $(t+TU)p$ vanishes in the row cokernel by $l+m-2\ge l$.

In exterior degree $2i$ use the filtration of Lemma~\ref{lem:pencil}. At the singular point there are $l-1$ pairs and two singletons, one top and one socle. Taking both or neither gives the same dimension $\binom li$ at top count $i$ as in every other direction. Thus no blocks occur. In odd degree exterior multiplication splits by the coproduct, so stably only the same block occurs by tensoring with the preceding even power.

\lead{Integral blocks.}
Remove syzygies and free terms by Lemma~\ref{lem:liftP}. What remains is free on every binary line by Theorem~\ref{thm:nobinary}. Thus the four projections $J_i$ have equal rank and the glue $C=L/2J$ projects isomorphically to every pair of binary coordinates. Indeed on each rational pair the lattice intersection equals twice its projection by cyclic freeness and contains twice the full pair. Normalizing three of the four invertible matrices gives
\[
           C=\{(v,w,v+w,v+Hw)\},\qquad H,1+H\ \text{invertible}.
\]
This leaves similarity on $H$ and changes of bases lift integrally. Taking negative signs on positions $1,2$ and $1,3$ starting at zero, $X,Y$ map this top to $J/L\simeq2J/2L$ by $(v,Hw),(w,v)$ respectively using the last pair. The relative operator squares to $H^{-1}$ on both spaces and doubles the Jordan lengths since each individual block gives one eigenline. Thus the only extra types are indexed by Frobenius orbits of nonbinary parameters and even lengths.

\lead{No late first occurrence.}
Fix one exact block and let $D_h$ be its multiplicity on $X_h=L_{1+h}$ after reduction and residue extension. Suppose it first occurs at $n>2$. At odd $j>0$ the coefficient at $u^2v^j$ in Theorem~\ref{thm:splitden} gives
\begin{equation}\label{eq:shortdoubling}
           X_{2j}=X_{j+1}+
              \sum_{\substack{0<l<j\\l\ {\rm odd}}}X_l X_{j-l}.
\end{equation}
Hence $D_{2j}=D_{j+1}$ for odd $j\le n$, since a product cannot acquire the chosen block unless a factor has it.

In weight two take a fixed $b'$ pairing to one with $\omega$ by the first paragraph after Theorem~\ref{thm:frameexact} below. That splitting uses the binary theorem and the syzygy filtration, neither of which requires finite generation. In characteristic two
\[
    [L(2),L(-2)]=0,\qquad
    [L(2),b'_{-1}]=[b'_3,L(-2)]=1.
\]
by the central charge and mode commutator, since $L(1)b'=0$ and the weight and translation terms are even. Take multiplicity spaces by mapping from the chosen block modulo the radical. When $D_{h-2}=0$, compose the two raising maps with the two lowering maps. The result has zero upper left and identities off the diagonal, giving
\begin{equation}\label{eq:doubleinject}
              D_{h-2}=0\quad\Longrightarrow\quad D_{h+2}\ge 2D_h .
\end{equation}

For odd $n$ we also have
\begin{equation}\label{eq:spinshift}
                             D_{n+1}+D_{n+3}>0 .
\end{equation}
Indeed $u_5v$ pairs weight three perfectly. By adjunction the extra operator is $1+L(-1)L(1)$, invertible by the bracket and vanishing of weight one. Higher terms vanish by the same vanishing and adjunction against divided translation of the vacuum. Pair a syzygy summand in weight three (Proposition~\ref{prop:odd}) with its dual. Contract their invariant tensor to the vacuum by this pairing, since the dimension is odd. On our block apply
\[
          (u_5v)_{-1}
          =\sum_{j=0,1,4,5}
              \big(u_{5-j}v_{j-1}+v_{4-j}u_j\big).
\]
Every rightmost mode lowers weight or raises by one or three, except at zero. Expand $w_0=[L(-1),w_1]$ to pass through a raise by one. With the invariant tensor inserted first, every term factors equivariantly through one of these intermediate spaces tensored with zero, one or two of the syzygies. Syzygies preserve the block types. Thus if both proposed multiplicities vanished the identity would factor through a sum missing our block, a contradiction.

Now let $e$ be the first even index with $D_e>0$, so $n\le e\le n+3$. Choose $2j=e$ or $e+2$ with $j$ odd. Then $D_{2j}>0$ by \eqref{eq:doubleinject}, $j\le n$ (also at $n=3,4$), and $j+1<e$ unless $e=4$. This contradicts doubling, also when $e=4$ since $D_6\ge2D_4$. We have proved, separately for every block,
\begin{equation}\label{eq:cut60}
               D\ne 0\quad\Longrightarrow\quad D_1+D_2>0 .
\end{equation}

Use as $\mathcal R$ the span of all signed syzygies and permutations together with exactly the integral blocks detected. It is closed under products and exterior powers. On reductions this follows from the block rules, Lemma~\ref{lem:pencil} and freeness of blocks on lines. Integrally, products of individual types and exterior powers of each are pure on each line by the paired subset argument. Apply the lifts and exterior addition. The finite module proof of \S\ref{sec:ring} now applies since a nonzero index and its dual occur by the weight-three test. Corollary~\ref{cor:frame3only} below removes weight two.

\section{A torus behind the syzygy index}\label{sec:degree}
We retain $k=\overline{\F}_2$ and the additive measurement $\Phi$ of Lemma~\ref{lem:syz}. In type $BBB_4$ we will reduce the entire Laurent series to two integers in weight two. We begin with a calculation applicable to all three infinite-rank cases.

\subsection{A line bundle and exterior powers.}
Given a modular four-group module $U$, use the pencil $D=rX+sY$ of Lemma~\ref{lem:pencil} on $\mathbb P^1_k$, and the middle homology sheaf
\[
       U\otimes\mathcal O(-1)\xrightarrow{D}
       U\otimes\mathcal O\xrightarrow{D}U\otimes\mathcal O(1).
\]
On a syzygy $\Omega^m k$ this is a line bundle $\mathcal O(-m)$. Indeed for $m>0$ the map from top to socle is everywhere surjective, so the kernel of $\mathcal O^{m+1}\to\mathcal O(1)^m$ is precisely this line. Duality and the unit give the remaining cases. In particular, on homology at any point a map from index $m$ to index $n>m$ induces zero, since the formation of the line commutes with specialization. Regular modules have zero homology.

\begin{prop}\label{prop:adsyz}
For $m>0$ the evaluation of the exterior polynomial satisfies
\[
       \Phi\big(\lambda_{-t}(\Omega^m k)\big)
                    =(1-Z^m t)(1+Z^{-1}t^2)^m .
\]
For $-m$ invert $Z$. For $m=0$ use $1-t$.
\end{prop}
\begin{proof}
Use the top-count filtration in Lemma~\ref{lem:pencil}. For the differential lowering the count by one, the top quotient by its kernel line is $\mathcal O(1)^m$, identified with the socle twisted by $\mathcal O(1)$. Write $S$ for the constant socle space. Locally pair a lift of each basis element of $S\otimes\mathcal O(1)$ with its corresponding socle element. Their two-fold wedge classes generate the homology of the exterior algebra together with the kernel line in degree one. The bundle of these degree-two generators is $S^{(1)}\otimes\mathcal O(1)$, with $(1)$ denoting the Frobenius twist on the vector space. In fact a change of basis on $S$ acts by its entrywise square. The cross terms are boundaries of wedges of two top elements, and changing lifts adds a boundary from the kernel line wedged with a top element. There is one copy of the twisting factor from the top quotient.

It follows that on exterior degree $2i$ the homology bundle is $\mathcal O(i)^{\binom mi}$, and on degree $2i+1$ it is $\mathcal O(i-m)^{\binom mi}$. In each degree this is the only surviving filtration step, so it is the actual homology bundle. More explicitly use the entire complex with term $U'\otimes\mathcal O(j)$ at $j$, where $U'$ is the exterior power. The filtration is finite in every term, and after the differential lowering by one no differential lowering by more can reach another surviving step in the adjacent term. The direct sum of syzygy lines determines their degrees with multiplicities, for example by counting sections after every twist. There are no even nonfree terms by Lemma~\ref{lem:pencil}. This proves the formula.
\end{proof}

\subsection{A filtration on one Tate algebra.}
Let $P=\langle a,b\rangle$ have type $BBB_4$ and use the Tate algebra $A=\T_a(M_\Z\otimes k)$ of Section~\ref{sec:binary}. In each grade, in a direct sum decomposition, retain in $F_i A$ the images of syzygies of index $\le i$. All other indecomposables give zero in $A$ by Theorem~\ref{thm:nobinary} and the regular-module calculation. By the line-bundle observation every module map preserves this filtration. In particular it is canonical and preserved by the pointwise centralizer of $P$. For every vertex product it satisfies
\[
                    (F_i A)_r(F_j A)\subset F_{i+j} A .
\]
Indeed the Tate operation at $a$ is tensorial and the syzygy indices add in a tensor product modulo projectives. Its associated graded dimensions in weight $n$ have generating polynomial $B_n(Z)$. Those dimensions are symmetric under $i\mapsto-i$. Also only indices of parity $n$ occur by purity and Lemma~\ref{lem:liftP}.

Use the lattice $D=D_{12}^+$ of Section~\ref{sec:binary} with half-integer vectors of odd integral-part sum. Define $\deg v$ for a nonzero homogeneous vector as the least $i$ with $v\in F_i A$, where homogeneous here refers to the original weight. All statements on oscillator labels and momenta use the identification of that section, conjugated so that an element $h$ of order $23$ acts by momentum scalars.

\begin{thm}\label{thm:torus}
After an isometry of $D$ there is a vector
\[
           v=(c,c,\ldots,c,d)\in\Z^{12},\qquad c+d\equiv2\pmod4,
\]
with eleven entries $c$, such that $F_i A$ is exactly the sum of the momentum spaces with $(v,\lambda)_D\le i$. In particular
\begin{equation}\label{eq:torus}
            \sum_{n\ge0} B_n(Z)q^{n-1}
               =\frac{\sum_{\lambda\in D}Z^{(v,\lambda)_D}
                             q^{(\lambda,\lambda)_D}}{\eta(2\tau)^{12}} .
\end{equation}
The vector of degrees, before the isometry, is determined by the filtration of weight two. In particular a single finite lattice determines this part of the species calculation in all weights.
\end{thm}
\begin{proof}
The $h$-fixed subspace of weight two consists exactly of the toral states $t_\lambda$ of Section~\ref{sec:binary}. A nonzero linear combination of these cannot have negative degree. Its mode one would strictly lower the filtration and hence be nilpotent in every weight, whereas on the exponential lines it acts diagonally and some eigenvalue is nonzero. The index multiplicities on the $h$-fixed subspace are symmetric. Indeed apply the syzygy calculation to the self-dual summand cut out by the averaging idempotent of $h$, commuting with $P$. Thus this subspace is concentrated in degree zero.

The filtration in weight two therefore splits over the root lines and the toral subspace. Indeed the commuting modes of the $t_\lambda$ and $h$ preserve it and distinguish these lines, as in Section~\ref{sec:binary}. Opposite roots have opposite degrees. Their leading product is the vacuum, so the sum of their degrees is nonnegative, and the total sum is zero by symmetry. In weight three the commuting modes and $h$ leave at most opposite pairs undistinguished. These pairs too split in the filtration. For a norm-three vector $\nu$ choose a root $\alpha$ with $(\nu,\alpha)_D=1$. The operator
\[
                    (e^\alpha)_1 (e^{-\alpha})_1
\]
preserves the filtration by opposite degrees, acts as identity on $e^\nu$, and kills $e^{-\nu}$ by the lattice leading product. Indeed on the other norm-three lines it is diagonal as well. The same vacuum and total-sum argument proves opposite degrees for each such pair.

For any momentum $\lambda$ and a root or norm-three vector $\alpha$, the leading product with $e^\alpha$ gives
\[
               \deg e^{\lambda+\alpha}\le\deg e^\lambda+\deg e^\alpha .
\]
Returning with $e^{-\alpha}$ gives equality. Since the generators span $D$, the degrees are given by an integral linear functional $(v,\lambda)_D$, $v\in D$. The generation by ordered products in Section~\ref{sec:binary} places the entire momentum space in this same step. These inclusions are equalities as filtrations. Indeed the new dimensions obtained by assigning the stated degree to each momentum space are symmetric by momentum negation, and the actual dimensions are symmetric as well. An enlargement of any step with no decrease at the others would strictly decrease the sum of the indices in that weight.

We include the symmetry reducing the number of parameters. An element normalizing $\langle h\rangle$ on $A$ normalizes the momentum torus $T$. To prove this, the connected centralizer of $h$ preserves the toral states in weight two, and acts on their simultaneous spectra in weights two and three. The spectra span the dual of the toral space by unimodularity and generation of $D$, so the connected centralizer fixes that space pointwise. It now preserves each root line and, by the same two-root projections as above, each norm-three line. Their generating property gives just $T$. Conversely $T$ is connected and centralizes $h$.

The centralizer of $P$ contains a normalizer element inducing an automorphism of order eleven on $\langle h\rangle$. Indeed $|C_\M(h)|=23\cdot24$ and the normalizer multiplier has order eleven. By the centralizer order of Theorem~\ref{thm:v4} the number of Sylow groups is $8412055600858398720/(23tu)$ with $4\mid t\mid24$ and $u=1,11$. Only $(t,u)=(4,11)$ gives one modulo $23$. The resulting isometry on $D$ is a signed permutation, since it preserves the root system $D_{12}$. The twelve coordinate values of the torus point $h$ are distinct up to inversion, since no root is fixed. Here evaluate on the coordinate directions using extension of the order-$23$ character through index two. Thus there is exactly one trivial coordinate and one orbit of length eleven up to sign. The degree functional is preserved, so the absolute values on these eleven coordinates agree. An even sign change puts them in the displayed form.

Finally the root degrees are even. This forces the coordinates to be integers of one parity, since the sums and differences are even. The degree on the half-vector with just the final sign negative is $(11c-d)/2$, necessarily odd. This gives the stated congruence. The roots span over $\Q$, hence weight two suffices. Counting the oscillator basis proves~\eqref{eq:torus}.
\end{proof}

\subsection{The test at the opposite cusp.}

For either $d=(1^{12}),(1^4,2^4)$ in \S\ref{sec:cross}, write $[x,y]=\sum d_i x_i y_i$. For $0\ne v\in L(d)$ set
\[
 f_v(\tau,u)=\frac{\sum_{\lambda\in L(d)}q^{[\lambda,\lambda]}
                     e^{2\pi i u[v,\lambda]}}{\prod_i\eta(2d_i\tau)},\qquad J=[v,v].
\]
With variable $z=u/2$ this has the Jacobi laws of index $J$ and weight zero on $\Gamma_0(8)$. Indeed elliptic translation shifts the lattice by $v$. For the modular law project the ordinary and half-integral sums to prescribed parity. Each block gives theta characteristics at $2d_i\tau$ with arguments $2d_i v_i z$. The scaled matrix belongs to $\Gamma(2)$, where all four multipliers agree in fourth powers, by translation by two, its inversion conjugate and $-I$. Thus the common multiplier after the index factor can be read on the zero characteristic at argument zero. Its theta constant divided by $\eta_{2d_i}$ is $\eta_{2d_i}^4/(\eta_{d_i}^2\eta_{4d_i}^2)$ by triple product. The product has trivial character by the eta test. In particular
\begin{equation}\label{eq:jaclaw}
 f_v\left(\frac{\tau}{c\tau+1},u\right)=
     e^{2\pi i I c(c\tau+1)u^2} f_v(\tau,(c\tau+1)u),
        \qquad I=J/4,\quad 8\mid c .
\end{equation}
For fixed $u$ we have modularity on a congruence subgroup exactly for $u\in\Q$. Indeed elliptic translation at torsion kills the shift and the residual phase at level $8\,\mathrm{den}(u)^2$, with cusp meromorphy by theta transformation. Otherwise choose $c>0$ with this lower unipotent in the subgroup. On the right the exponents $n-1+cmu+Ic^2 u^2$ for distinct weights and charges $(n,m)$ are distinct and their real parts tend to infinity since $m^2\le Jn$. Period one forces every exponent integral. To see uniqueness, at the least real part in the difference of the translated series use mean square in $\Im\tau$ after removing the common decay, then repeat. Subtract the vacuum exponent from the one with $\lambda=v$, giving a contradiction.

\begin{thm}\label{thm:torusH}
For $BBB_4$ the syzygy series at $Z$ is a finite-level Hauptmodul precisely when
\[
                 Z^c=Z^d,\qquad
                    \operatorname{ord}(Z^c)\in\{1,2,3,4,6\}.
\]
Equivalently, it suffices to read $B_2(Z)$ and $B_3(Z)$ as Laurent \emph{polynomials} to determine all the successful parameters. In the three successful cases up to signs the answers are $T_{\cl{2B}},T_{\cl{6B}},T_{\cl{8B}}$ up to normalized half-shift.
\end{thm}
\begin{proof}
Use this modularity test, then take \eqref{eq:torus} with an arbitrary \emph{real} angle vector $z=(u^{11},w)$ in place of the multiple of $v$. Integer shifts of either angle and adding $1/2$ to both affect at most the spin terms by a common sign, hence give at most the normalized half-shift. Negation has no effect. Reduce to $0\le u\le1/4,\ |w|\le1/2$, so $Q_0=\|z\|^2\le15/16$. By Poisson summation
\[
             f(i/t)=\frac{\sum_{\lambda\in D}
                      \exp(-\pi t\,\|\lambda-z\|^2/2)}
                         {\eta(it/2)^{12}}.
\]
The term at zero grows and all terms are positive. For a Hauptmodul the right side must be the expansion at infinity evaluated at $a/c+it/c^2$ by \S\ref{sec:joint}. The growth rate is rational by finite level. Thus there is exactly one growing term, the leading phase is one and all coefficients at infinity are nonnegative integers. Since there is no constant term, we have
\[
     R=\frac4{1-Q_0}\in\Z,\qquad
     \frac R4\big(\|\lambda\|^2-2(\lambda,z)\big)\in\Z_{\ge2}
                                 \quad(0\ne\lambda\in D).
\]
Taking $e_1-e_2,e_1+e_2,e_1\pm e_{12}$ gives $R$ even, $A=Ru,B=Rw$ integral of like parity, $R-A-|B|\ge4$. Moreover
\[
  11A^2+B^2=R(R-4),\qquad
             3R-\max(11A-B,9A+B)\in 4\Z_{\ge2}
\]
by definition and norm-three vectors with one minus sign. Testing even $4\le R\le64$ and $0\le A\le R/4$ leaves only
\[
             (R,A,B)=(4,0,0),(6,1,1),(10,2,4),(16,4,4),(64,16,32).
\]
The last becomes the absent pair $(1/4,0)$ by the shifts. Write $x=e^{2\pi iu},y=e^{2\pi iw}, p=x+x^{-1},s=y+y^{-1}$. At $R=10$ the coefficient $12+55p^2+11ps=56-55p$ of $q$ is irrational. This proves necessity.

It remains to prove sufficiency. At zero use Theorem~\ref{thm:nobinary}. At $u=w=1/4$ the spin contributions cancel. The integer part divided by $\eta(2\tau)^{12}$ is $K_8$ by the Jacobi triple product. Indeed the paired factors at odd frequencies $m$ are $(1+iq^m)(1-iq^m)$. At $1/6$ twice the quotient is
\[
     E_1+E_2+729 E_3-E_4 ,
       \qquad E_i=\prod_{d\mid 12}\eta(d\tau)^{a_{id}},
\qquad
\begin{array}{c|rrrrrr}
 a_{id}/12 &1&2&3&4&6&12\\\hline
 1& 1&-2&-1&1&2&-1\\
 2&-1&1&1&0&-1&0\\
 3&0&-1&0&0&1&0\\
 4&0&1&0&-1&-1&1
\end{array}
\]
by projecting the integer sum to even parity and the half-integral sum to odd parity. The paired factors are $1\pm q^m+q^{2m}$ at odd and even frequencies respectively, with the half-integral leading constants $(2\cos\pi/6)^{12},(2i\sin\pi/6)^{12}$. All four are functions on $\Gamma_0(12)$ with total common pole bound nine by the eta test. The difference from $2(E_2-12)$ vanishes through $q^9$, and $E_2-12=T_{\cl{6B}}$ by the level six comparison with bound fourteen. This proves sufficiency.

Finally in the polynomial $B_2=12+55p^2+11ps$ with $x=Z^c,y=Z^d$ the terms at $\pm2c$ have multiplicity at least $55$ and the cross terms only $44$ in all. This determines $|c|$, then $s$ by division. If $cd\ne0$, changing only the sign of $d$ changes $B_3$ by a nonzero signed product $(X-X^{-1})^{11}(Y-Y^{-1})$ for $X=Z^{c/2},Y=Z^{d/2}$ by spin parity. This recovers the relative sign.
\end{proof}

\section{A quaternion obstruction with only one involution}\label{sec:quaternion}
\begin{thm}\label{thm:quaternion}
There is a subgroup $Q\simeq Q_8$ in the Monster with all six elements of order four in $\cl{4A}$ and an integral Moonshine species whose series is
\[
 \frac1{2q}\left(
    \prod_{m>0\ {\rm odd}} (1-q^m)^2(1+q^m)^{22}
    +\prod_{m>0\ {\rm odd}} (1+q^m)^2(1-q^m)^{22}
                 \right).
\]
This begins $q^{-1}+188q+\cdots$ and has reciprocal cusp growth $16/3$. In particular it fails, whereas every proper subgroup passes. The iteration through the central involution followed by taking ordinary Tate dimensions along any flag fails to detect this phenomenon.
\end{thm}

\subsection{Simultaneous signs on a quaternion lattice.}
Write $Q=\langle i,j\rangle$, $i^2=j^2=t$, $ji=tij$, and $P=Q/\langle t\rangle$. Temporarily use $i,j$ as abstract generators. Stable isomorphism means up to free summands. We first work over $\Z_2$, then extend to $R=\Z_2[\omega]$ with $\omega$ of order three. We write $\Omega_G$ for the augmentation syzygy for $G$, also for the corresponding stable tensor operation. Its stable inverse is the dual by the two presentation arguments of Section~\ref{sec:ring}.

Call a lattice $D$ of sign $\epsilon$ if for every cyclic subgroup of order four its restriction consists of regular summands and lines on which the generator acts by $\epsilon$. In either case $t$ is positive. We prove the following classification.
\begin{lem}\label{lem:qplus}
The positive-sign lattices $D$ are stably sums of the unit and $E=\Omega_Q^2\Z_2$. The latter has rank nine and stable square one. The negative-sign lattices $D$ are stably sums of one lattice of rank ten. On extending to $R$ this last lattice splits as two rank-five lattices $H_1,H_2$ which are nonisomorphic and are permuted by an automorphism of $Q$ according to the sign of its permutation on the three nonzero elements of $P$. Stably
\[
                   H_1^2=H_2^2=1,\qquad H_1 H_2=E.
\]
Here we write products for tensor products and allow the letter $E$ also over $R$.
\end{lem}

The same calculation will serve for two further quaternion types. For a lattice positive at $t$ with trivial $P$-action on $C=\T_t\bar D$, restriction to each fourth root gives regulars and lines by Lemma~\ref{lem:inflate}. The projection onto the negative lines induces a canonical idempotent on $C$, since maps between unlike lines vanish.

\begin{lem}\label{lem:simq}
If the three projections sum to $\delta I$ over $\F_2$, then up to free terms and linear sign twists the only summands needed over $\Z_2$ are
\[
              1,E\quad(\delta=0),\qquad
              H_1\oplus H_2\quad(\delta=1).
\]
Conversely each such list has the indicated sum.
\end{lem}
\begin{proof}[Proof of both lemmas]
The projections commute, by squaring the expression for the third in terms of the first two. Remove free summands. With $A=D^t$ and $B=D^{-t}=(1-t)D$, the maps $1-t,1+t$ on $D/(A+B)$ give the graph $\bar B\hookrightarrow\bar A$ with cokernel $C$.

The norm vanishes on $\bar D$, else a regular summand splits. Hence $(1+i)(1+j)$ kills $\bar B$ by primitivity of $B$. Thus $B$ is a lattice over the Hurwitz order
\[
 \mathcal O=\Z_2[\rho]+\Z_2[\rho]\pi,\qquad
 \rho=(-1+i+j+ij)/2,\quad\pi=i-j .
\]
Indeed $\rho^3=1,\ \pi^2=-2,\ \pi\rho=\rho^2\pi$ and this basis has determinant of valuation $-1$ in the ordinary quaternion basis. The norm of $a+b\pi$ is $a\bar a+2b\bar b$, with valuation $\min(2v_2(a),1+2v_2(b))$. Thus the ideals form a chain of powers of $\pi$, and projecting onto successive coordinates gives $B\simeq\mathcal O^m$.

On $\bar B$ the differences $X=1+i,Y=1+j,X+Y$ have common kernel and image $S$, the radical layer. Their leading coefficients are distinct units after division by $\pi$, by their norms and the norm of $i-j$. Write $Y=\xi X$ for the resulting $\F_4$-structure on $S$. All three images on $\bar A$ also equal $S$, being contained in $\bar B$ and killed by the corresponding differences. In particular $XY=0$ there.

\lead{Four coordinates.}
Index the rational characters of $P$ by $0,1,\xi,\xi^2$, zero trivial, the others positive just at $i,j,ij$ respectively. Write $J_a$ for the projected lattices of $A$, $J=\bigoplus J_a$. Then $2J\subset A\subset J$ by $XY=0$ modulo two. Set $Z=2J/2A$ and let $V_a\subset Z$ be the image of $2J_a$. We have $S\subset Z$ and $Z\cap\bar B=S$. Twice any pair of coordinates of a vector of $A$ has image in $S$ by $1\pm i,1\pm j,1\pm ij$. Thus modulo $S$ the four $V_a$ have the same image. But $Z/S$ embeds in $C$, where these images have distinct sign triples. Hence $Z=S$.

Lift bases of the kernels of $\bar J_a\to V_a$ in $J_a\cap A$, splitting pure lines off $A$. Write $L_a$ for their reductions, $L=\bigoplus L_a$. Modulo $S$, $\bar A$ is $L$ plus
\[
 R_0=\{(r_a)\in\textstyle\bigoplus V_a:\ \sum r_a=0\},\qquad
 Xr=r_0+r_1,\qquad Yr=r_0+r_\xi
\]
by taking the kernel of summation to $2J/2A$. Every pair of $V_a$ spans $S$ by surjectivity of the differences. The graph of $\bar B/S$, parametrized by $z=Xr$, is therefore
\[
       b_a(z)=\ell(z)+az,\qquad f_a(z)\in L_a
\]
with binary linear $\ell,f_a$. The space $L$ injects into $C$ with ordinary signs, so vanishes for $\delta=1$.

\lead{Reading the signs.}
On $C'=C/L$ put $c=\xi Xr+Yr$. To read the sign at $i$, subtract the unique graph vector killing $X$. The remaining equal pairs at $0,1$ and $\xi,\xi^2$ lift separately to $A$, giving exactly the positive and negative components. The other two signs work likewise. Label a joint space by $a$ if its signs are those of character $a$ for $\delta=0$, their opposites for $\delta=1$. For each nonzero $d\in\F_4$ in order $1,\xi,\xi^2$ the representative killing $X,Y,X+Y$ respectively has just the pair
\[
                   d^{-1}c,\ d^{-1}c
       \quad\text{at } a,a+d\ \text{or the complementary indices for }\delta=1 .
\]
In particular $c$ determines a class on each joint space. Subtracting any two representatives gives
\[
                  b_a(\alpha c)=(1+\delta)\alpha^2 c
                  \quad(\alpha\in\F_4).
\]
Consequently the $\F_4$-spans $S_a$ of the images are independent. Indeed decompose $\ell$ uniquely into linear and Frobenius-semilinear parts over $\F_4$ by its values on a basis and $\xi$ times that basis. The linear part has eigenvalue $a$ on $S_a$. For $\delta=0$ the semilinear part fixes the binary basis vectors $c$, making them independent even over $\F_4$ by separating coefficients $u+\xi v$.

\lead{Why these are all the coordinates.}
Put $S'=\bigoplus S_a$ and use binary dimensions $s',s$ for $S',S$. For $\delta=0$ each $c$ accounts for its whole plane in $V_a$ and three distinct lines in the other $V_b$ by the formulas for $b_b$. For $\delta=1$ each $S_a$ occurs in every $V_b$ with $b\ne a$. Thus $\sum_b\dim(V_b\cap S')\ge 2s'+\dim C'$. Pairwise spanning costs at least $2(s-s')$ more in the quotient. Since
\[
                    \sum_b\dim V_b=s+\dim R_0=2s+\dim C',
\]
all are equalities. For $\delta=1$ each joint space therefore maps onto $S_a$.

On $S/S'$ every induced map $\ell+a$ has image of dimension at most half, by equality for every pair. Their kernels $K_a$ intersect pairwise in zero and hence are pairwise complementary. For $z\in K_\xi$ we have $\xi z\in K_1$ and $\xi^2 z\in K_0$, by decomposing $z$ along $K_0,K_1$. Thus $K_1=\xi^2 K_0$. Using $K_{\xi^2}$ gives $K_1=\xi K_0$. This forces $K_1=K_0=0$, proving $S=S'$. As a check, in binary dimension four the last three slopes alone allow $30$ maps $\ell$ among $65536$, all four allow none (\texttt{refinement.py}).

\lead{Lifting the decomposition.}
For $\delta=0$, $f_b$ kills $\ker b_b$. On a plane labelled $a\ne b$ use the two representatives missing $b$ of a simultaneous eigenvector lifted to $C$. Their difference has zero $L_b$-coordinate and supplies the kernel line. On label $b$ the map is injective. Subtracting maps $J_b\to$ the pure lines now removes $f_b$. The pure lines split off $D$.

Choose bases on the projected coordinates adapted to the planes. Basis changes on $S$ over $\F_4$ lift by elementary operations and units on the free Hurwitz lattice. The remaining discrepancy from the top of $\bar B$ to $S$ is changed by $\sum_b M_b b_b$ using $1+2M_b$ on the integral coordinates. These span all binary maps between any two planes. For $\delta=1$ use any coordinate different from both labels. For $\delta=0$ use the common label when equal. Between different labels $a,d$, coordinate $a$ gives all maps into its target line and $d$ all maps killing its source kernel line. Either remaining coordinate supplies the last dimension by distinctness of the lines (\texttt{qsigns.py}).

\lead{Identifying the blocks.}
Twist each label to zero. For $\delta=0$ the projected ranks are $2,1,1,1$ and $B$ has rank four. This unique rank-nine block is $E$. Indeed the minimal two-generator presentation of the augmentation ideal gives rank nine without free terms, positive cyclic signs and negative $t$-eigenspace of rank four by ordinary characters. Its dual is the same block and its stable inverse.

For $\delta=1$ the ranks are $0,2,2,2$ and $B$ again has rank four. Conversely this block exists. Take two copies of $\Omega_P$ for $A$ (in the three nontrivial coordinates each has top $a+b+c=0$ modulo two by projecting the augmentation generators), and use the graph $b_d(z)=dz$ on the top of $\bar B$ and identity on $S$. The formulas for $X,Y$ give equivariance. Glue by this graph in the half-lattices. It gives precisely the positive condition at $t$ with trivial $P$-action on $C$, and all three cyclic signs negative by the pair rule.

Over $R$ split $B$ by the two right idempotents of $R[\rho]$, simultaneously diagonalizing $\xi$ on $S$. The graph splits as above, giving $H_1,H_2$ with one $\Omega_P$ each. Their slopes $Y/X$ are distinct and are interchanged by odd permutations of the three directions. They are indecomposable since $\Omega_P$ is and $\bar B$ injects. Each is self-dual. The dual pair is the original pair by uniqueness over $\Z_2$ and the negative eigenspace of each dual is dual to the projection $\frac12 B_i$ for the corresponding rank-two $B_i$. Its slope is unchanged by the invariant determinant, since $i,j$ square to $-1$ and are conjugate to their negatives.

Tensor squares and the mixed product have positive signs, hence are stably $1$ or $E$ by descent from the sum and Krull--Schmidt, since their $t$-Tate dimension is one. The square splits off the unit by self-duality and odd rank. The mixed product cannot do so, since opposite maps between different indecomposables compose in the radical and have zero trace modulo two. This proves the product formulas. The converse on signs follows by inspection.
\end{proof}

\subsection{A grading invisible to Tate dimensions.}
Let all three roots of the quaternion group in $\M$ have type $\cl{4A}$. By \S\ref{sec:four}, $L_n$ has positive sign for even $n$ and its syzygy has negative sign for odd $n$. Hence the stable list over $R$ in order of degrees modulo four is
\[
             1,\quad F_1=\Omega_Q^{-1}H_1,\quad E,\quad F_2=\Omega_Q^{-1}H_2 .
\]
These multiply by addition of degrees. On $\mathcal A=\T_t(M_\Z\otimes\overline\F_2)$ the grading is intrinsic. Maps across different degrees vanish there. By tensoring with the dual it suffices to test invariant vectors in nonunits. For $F_i$ use the negative sign at $t$. For $E$ invariants lie in $A^P$ in the preceding proof. They reduce into $S\subset\bar B$, since the code tuple with $X=Y=0$ lies on the intersection of three distinct lines, hence vanishes. Thus all products preserve the grading.

A primitive fourth root gives a species even on the full ring. Reduce over $\overline\F_2$ and kill the regular class. Stable invertibility gives a single nonprojective indecomposable in each type. The two $H_i$ remain distinct since $(1-t)$ has image $\bar B_i$ with its distinguishing slope and free terms add only regular $P$-modules there. Hence $E\ne1$ and we have the cyclic group algebra on complexifying. Use \S\ref{sec:primary} to extend the character. Ordinary flags from $t$ read only total dimensions.

\subsection{The rotation torus.}
The model of \S\ref{sec:binary} is the lattice vertex superalgebra of $D=D_{12}^+$ over $\overline\F_2$ with variable $w=z^2$. Map exponentials identically and creation coefficients of degree $l$ to fixed labels of degree $2l$. This is bijective by the paired basis. In ordered products only even powers survive, and the scalar factors agree since pairings double. This proves the assertion on generators and spanning products, hence for all fields by weak associativity, doubling the clearing exponent.

Root reflections lift to the neutral component of the reduced graded group. Before variable replacement, the divided powers of $(e^\alpha)_0$ preserve the integral form for each root. In the residue of $r$ fields against ordered exponential products the new variables contribute the Vandermonde square times a symmetric Laurent series. Expand one Vandermonde. Antisymmetry of the remaining factor makes equal-exponent extraction divisible by $r!$. One can expand all old variables inside the new ones, and the old coefficients span integrally by removal of scalar factors. Exponentiate, a finite sum in each weight by momentum shift. The derivation and automorphism identities descend from characteristic zero, as does the three-exponential Weyl element from the root $\mathfrak{sl}_2$, which permutes momentum spaces integrally since its inverse also preserves the lattice.

Every component meets the normalizer of the momentum torus $T$ by conjugacy of maximal tori. Even signed permutations generate $\Aut D$ and are generated by these reflections. The same argument proves connectedness for the reduced centralizer of an elementary abelian three-subgroup of $T$. Its coordinate characters are defined by unique extension from the even-sum lattice at odd order. Permutations fixing the tuple come from signed transpositions between labels equal up to sign and even signed permutations of zero labels. These reflections lift by roots trivial on the subgroup. Thus any elementary abelian three-group can be brought into $T$, one generator at a time inside the preceding connected centralizer \cite{Milne}.

\subsection{An anisotropic plane.}
Take the plane of $3a_\infty,3b_\infty$ in the binary Leech space of Corollary~\ref{cor:coone}. Both vectors and their sum have odd half norm, giving $Q$ of the prescribed type. Its stabilizer preserves degrees up to sign, according to the sign of the permutation on the three points.

Conjugate the $3^6$ code rotations of Lemma~\ref{lem:syl} into $T$. Their twelve coordinate characters are the site characters up to signs and permutation. Indeed for any nonidentity rotation $h$ lift to order three at $t$. The trace of $th$ in weight two gives the Brauer trace on $\mathcal A_2$ by positivity, and agrees with the exterior-square trace on the natural Conway space \cite{CT}.
\[
\begin{array}{c|rrrr}
 C_\M(t)\text{ position of } th&22&24&28&33\\
 \mathrm{Co}_1\text{ position}&5&6&7&8\\
 \text{Monster class}&\cl{6B}&\cl{6C}&\cl{6E}&\cl{6F}\\
 \text{common trace}&78&15&6&0
\end{array}
\]
The list of the twelve characters with their negatives also gives this exterior square by the roots and toral vectors. In either list the trace $a$ is divisible by three and gives $a(a-1)/2$, determining $a$. Use Fourier inversion.

Since the self-dual code has minimum six, the root characters are distinct and nonzero. Root lines are therefore homogeneous. Opposite roots give all root toral vectors in degree zero. They span a hyperplane, with annihilator generated by $2e_1$ inside it since the root lattice has index two in $D$. Any toral vector of degree two kills each root by degree, hence vanishes. The spin lines are homogeneous by the degree-zero two-root projections of Theorem~\ref{thm:torus}. Leading products and generation give the degree $(v,\lambda)_D\bmod4$ at momentum $\lambda$, $v\in D/4D$. The rotation normalizer acts by the signed permutations of the characters, since its connected centralizer is $T$ by the same spectrum and spin projections as in that theorem.

Use the shift of the first eleven sites and
\[
       (2\,4\,8\,3)(5\,10\,9\,6),\qquad
         \text{negative at }1,5,6,7,9,10 .
\]
Both preserve the eleven-indicator code and fix the plane pointwise. Swap $a_i,b_i$ at negative sites to preserve the glue and $H$ and use equality of simple root images modulo $N_0$ for the neighbour. Even degrees on roots make the $v_i$ integral of common parity. Testing $e_1+e_\infty$ in the second symmetry makes $v_1$ even. Thus $v=2w$ and the shift forces all first eleven $w_i$ equal modulo two. Odd spin degree gives one or eleven odd entries. Opposite spin terms cancel, and the sign $(-1)^{(w,\lambda)}$ on integral momenta gives the stated product by Jacobi and even-sum projection. In Theorem~\ref{thm:torusH} the angles $0,1/2$ give squared distance $1/4$, hence rate $16/3$, impossible by \S\ref{sec:joint}.

\section{Recovering the quaternion plane from multiplication}\label{sec:recover}
We give a stronger form of the obstruction. Its dependence on the actual placement of the group can be read by a linear operator of rank two on the natural binary $24$. This also supplies a second derivation of Theorem~\ref{thm:quaternion}.

\begin{thm}\label{thm:recover}
For \emph{every} $Q_8$ all of whose elements of order four are of class $\cl{4A}$ the species in Theorem~\ref{thm:quaternion} has the same stated value. Together with ordinary traces and the total Tate dimension it gives all the species series for this group. On the $274$-dimensional Lie subquotient of the single Tate space in weight two, the projection onto degree two of the quaternion grading is the infinitesimal action of orthogonal projection onto the defining plane in $\La/2\La$. In particular the multiplication, grading and Conway identification recover that plane.
\end{thm}

\subsection{The natural module in characteristic two.}
Work over $k=\overline{\F}_2$. Let $W$ have a hyperbolic basis $w_i,w_{-i}$ for $1\le i\le12$, quadratic form $q_W=\sum x_i x_{-i}$ and polar form $B$. Write
\[
   R_{u,v}(w)=B(w,u)v+B(w,v)u,\quad
   \mathfrak l=\langle R_{u,v}\rangle=\bigwedge^2 W,\quad
   \mathfrak l_0=\ker(R_{u,v}\mapsto B(u,v)).
\]
The identity lies in $\mathfrak l_0$. For $L=\mathcal A_2$ with mode-one bracket put $L_*=[L,L]/Z(L)$. Then
\begin{equation}\label{eq:natLie}
                   L_*\ \simeq\ \mathfrak l_0/kI .
\end{equation}
Indeed the toral states are $D\otimes k$, with centre the line of $2e_1$ and derived part the span of the roots. These assertions follow from the Cartan action, nonzero root sums and opposite-root brackets of Section~\ref{sec:binary}. In the quotient send a signed root exponential with two indices $i,j$, $i\ne\pm j$, to the class of $R_{w_i,w_j}$, and send $t_{e_i\pm e_j}$ for positive indices to $R_{w_i,w_{-i}}+R_{w_j,w_{-j}}$. On the toral part this is reduction of the even-sum sublattice modulo two in the ordinary coordinates, then quotient by the all-ones vector. Indeed $2D$ adds the all-ones relation, and the remaining kernel is the class of $2e_1$. The elementary brackets now agree. In particular taking the bracket with the root at $i,j$ replaces an occurrence of $-i$ by $j$ or one of $-j$ by $i$.

We justify the use of this identification for arbitrary automorphisms and for the infinitesimal calculation below. First, the reduced graded automorphism group of $\mathcal A$ is generated on $k$-points by $T$ and the root groups constructed in Section~\ref{sec:quaternion}. To prove this, bound its dimension by computing graded derivations. Decompose a derivation into shifts $\delta\in D$ under $T$. If $\delta\notin 2D$, taking the commutator with a toral mode one pairing nontrivially with $\delta$ shows that the derivation itself is a mode one from momentum $\delta$ in weight two, up to scalar. Thus only the $264$ root directions are possible here. A nonzero shift in $2D$ in weight two can only take a root to its negative, by the minimum of $D$. Writing the root as a sum of two roots with inner product $-1$ shows this term vanishes. A derivation killing the roots commutes with all the two-root projections of Section~\ref{sec:degree}. They separate the individual spin lines, since on $e^\nu$ the projection for $\alpha$ tests precisely $(\nu,\alpha)=1$ and both signs can be used. Hence in this nonzero shift the derivation vanishes also in weight three. For zero shift the toral vectors are killed by the commutator formula on each exponential line and unimodularity. The scalars on all exponentials add by the leading product. Thus we have at most twelve further dimensions, and generation makes these bounds sufficient.

The ordered multiplication map of $T$ and the $264$ root groups has differential of rank $276$ at the identity, by the same weights and their nontrivial actions. Its image therefore contains a dense open subset of the connected group of Section~\ref{sec:quaternion}. Here we use the elementary dimension and constructible image theorems for algebraic groups \cite{Milne}. This proves generation, since two nonempty open sets meet.

On~\eqref{eq:natLie} the action of the torus is by conjugation by the diagonal torus of $\mathrm{SO}(W)$, since the two character lattices meet in index two and squaring on $k^\times$ is bijective. The root group for $i,j$ acts by conjugation by $1+s R_{w_i,w_j}$ with parameter $s$. For this check, away from the opposite root the action is given by the first bracket, while at the opposite root one adds also $s^2$ times the original positive root vector by the divided power formula. The same formulas follow by multiplying the matrices. These subgroups generate the identity component $\mathrm{SO}(W)$ of the isometry group by the same open image argument, since its tangent space is $\mathfrak l$ of dimension $276$. The action of $\mathrm{SO}(W)$ on $\mathfrak l_0/kI$ is faithful on $k$-points. In fact a discrepancy by a scalar in the conjugation of a root matrix is zero by rank, and the centralizer of the root matrices consists of scalars. For the last assertion their image planes intersect in each individual coordinate line, and the root matrices connect all the lines. Consequently the automorphisms act on~\eqref{eq:natLie} through a well-defined surjection on $k$-points to $\mathrm{SO}(W)$.

The induced action of $\mathrm{Co}_1$ on $W$ is its natural binary Leech action. Here are details identifying the representation, so that the plane used below is unambiguous. For every odd-order $h$ in the quotient of $C_\M(t)$ lift to the same order. The Brauer character of $L$ is the ordinary trace on $L_2$ of $th$. This agrees with the character of degree $276$ on the Conway side. This is a check on $29$ odd classes, using the entries of \cite{CT} in the centralizer with $2$-part $t$ as in Section~\ref{sec:quaternion}. The two missing lines on each side of~\eqref{eq:natLie} are trivial for the perfect group $\mathrm{Co}_1$. Let $a,b$ be the Brauer characters of $W$ and $\La\otimes k$. Each odd class is fixed by squaring. Thus
\[
                  a(h)(a(h)-1)=b(h)(b(h)-1).
\]
In particular $a(h)$ is integral. The natural exterior and traceless symmetric squares have characters of degrees $276,299$ respectively, by the least degrees \cite{Jansen,CT}, so $b=\chi_{299}+1-\chi_{276}$ on the odd classes. At each nonidentity such class there is a prime $p$ dividing its order which does not divide $1-2b(h)$, directly by these two rows. Reduction at $p$ of the roots of unity gives $a(h)\equiv a(h^p)$ and similarly for $b$. Induction on order therefore gives $a=b$. Both modules are irreducible by the least degree $24$ in \cite{Jansen} and nontriviality of the character. They are isomorphic by their Brauer characters. The isomorphism can be taken isometric by Schur's lemma, scaling the polar form and observing that the remaining difference of the quadratic forms is the square of an invariant linear functional.

\subsection{A projective endomorphism determined by the normalizer.}
The degree-two projection $D_Q$ on $L$ is a Lie derivation, since the degrees of $L$ are even and we may divide by two before reducing modulo two. On $L_*$ it is the commutator with a matrix $X$ satisfying
\begin{equation}\label{eq:sim}
                  B(w,Xw)=s q_W(w)\quad(w\in W)
\end{equation}
for some scalar $s$. Indeed for a momentum shift not in $2D$ use the same toral commutator proof as above on $L$ alone. Nonzero shifts in $2D$ vanish as before. The zero shift acts by scalars on root lines which add at each root sum. It sends toral states to the centre by the bracket on root lines, and its scalars at opposite roots agree since their bracket is a noncentral toral state. Hence the scalars come from an additive functional on the root lattice. Explicitly on $e_i-e_j$ they have the form $x_i+x_j$ by root addition, and those on $e_i+e_j$ then have the form $x_i+x_j+s$ with $s$ constant, by adding differences. Use $X$ diagonal with entries $x_i,x_i+s$ on the hyperbolic pairs. Combining with the root terms gives~\eqref{eq:sim}. The inducing matrix is unique modulo scalars, since a scalar discrepancy in a commutator with a root matrix must vanish by rank, and again their common centralizer is scalar.

The three positions with square $t$ in its centralizer are $5,8,13$, of types $\cl{4A},\cl{4C},\cl{4D}$ respectively, and only the first has trivial Conway projection. Thus our $Q$ is the inverse image of an anisotropic plane $\Pi$ in $W_0=\La/2\La$. Every element of $\mathrm{Co}_1$ preserving $\Pi$ preserves $D_Q$ since degree two is fixed under negation. We use the following binary calculation:
\begin{lem}\label{lem:planeEnd}
For every such plane, the solutions to~\eqref{eq:sim} with $gXg^{-1}-X$ scalar for all $g\in\operatorname{Stab}_{\mathrm{Co}_1}(\Pi)$ are precisely
\[
                X=a I+b\,\operatorname{pr}_\Pi,\qquad s=0 ,
\]
where $\operatorname{pr}_\Pi$ is orthogonal projection onto $\Pi$.
\end{lem}

\begin{proof}
Both displayed generators are solutions. For the upper bound we give a reproducible finite calculation with the orbit and rank data. The linear equations have coefficients in $\F_2$ so ranks apply over $k$.

Use the standard binary Golay coordinates of \cite{CS}, scaling by $1/\sqrt8$. In unscaled coordinates the lattice consists of vectors with common parity $p$, with $(v-p\mathbf1)/2$ reducing to a codeword and $\sum v_i\equiv4p\bmod8$. A generating list consists of $\mathbf1-4e_0$, twice each binary basis word, $4(e_i+e_0)$ for $i\ne0$, and $8e_0$. Use the first $24$ independent vectors modulo two by testing inner products with this list, using the actual pairing. Read the matrices of the following isometries on them via the nonsingular Gram matrix. We specify the data in the companion calculation \texttt{qplanes.py}. The first three maps are the dodecad permutations there acting by $v_i\gets v_{p(i)}$. The next two are changes of signs on the first two basis words. The last map subtracts half the sum in each of the six consecutive tetrads from every entry in it and then negates the first tetrad. Check membership and Gram preservation on the generating list before reduction.

Number the six maps from zero. Apply the two words $(0,5,4)$ and $(1,2,3,5)$ from left to right. The following table uses binary integers with the first basis vector in the low bit. Start at $x=34$. The orbit has size $8\,386\,560=2^{23}-2^{11}$, all nonsingular vectors. In the stabilizer of $x$ enumerate the orbits of $y$ with $q_W(y)=B(x,y)=1$. Two searches suffice, since there are $2^{22}-2^{11}$ such vectors by the split quadratic form. In the last four columns we give solution dimensions, first for the commutation modulo scalars alone and then including~\eqref{eq:sim}. The last pair of dimensions includes two plane permutations.
\[
\begin{array}{r|r|rr|rr}
 y&\text{orbit size}&\multicolumn{2}{c|}{x,y\ \text{fixed}}
        &\multicolumn{2}{c}{\Pi\ \text{fixed}}\\\hline
 132&3934656&10&4&3&2\\
 157&257600&5&2&2&2
\end{array}
\]
For detail, in each orbit use breadth-first enumeration with the generators in order, recording maps $U_z$ from the basepoint by first discovery, starting with the identity. For stabilizer generators take the first four distinct nonidentity maps
$U_{g z}^{-1}gU_z$ in the first search and the first six in the second. To select edges, start at $j=0$, divide $3820911j+3732903$ by the orbit size, use the quotient modulo the number of generators for $g$ and the remainder for $z$, both lists numbered from zero, and increment $j$. With $U$ for the first orbit and $V$ for an orbit based at $y$, append $V_{x+y}$ and $U_y V_{U_y^{-1}x}$, which give two transpositions on the plane. For each map $g$ set $Xg+gX$ proportional to $g$, by eliminating the factor against one nonzero entry. Impose~\eqref{eq:sim} by comparing coefficients of the $24$ squares and $\binom{24}2$ cross terms. Elimination gives the table. Only the resulting upper bounds are needed, so the selected loops need not generate each whole stabilizer.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:recover}]
By applying the lemma, $D_Q$ on $L_*$ is either zero or induced by the projection, since $D_Q^2=D_Q$. Work in coordinates in which the plane over $k$ is the first hyperbolic pair. This is possible by a change in $\mathrm{SO}(W)$ and hence by an automorphism, since a basis interchange within the pair can adjust the component. Thus on the quotient the derivation is diagonal in root coordinates with scalar zero or one according to whether the root uses the first coordinate, or is identically zero. The same is true on all root lines in $L$. Indeed the nonzero shifts would be inner root directions detectable in the quotient, as shown above. All toral states are then killed, since the derivation maps them into the centre and kills that centre by the opposite-root brackets and their equal eigenvalues.

The spin projections now give an additive momentum grading $(v,\lambda)\bmod 4$ exactly as in Section~\ref{sec:quaternion}. Even degrees and equality of the degrees on $e_i+e_j$ and $e_i-e_j$ force $v=2w$ with $w$ integral in ordinary coordinates. An odd number of $w_i$ must be odd by the spin parity. This excludes the zero derivation, since it would make all $w_i$ equal modulo two. The projection gives one or eleven odd entries as required, proving the series formula. Uniqueness of the matrix modulo scalars singles out its unique representative of rank two, giving the recovery assertion.

Finally the stable classes of the four types form the group algebra calculation above, and adjoining the regular class gives a finite dimensional algebra with just the additional dimension character. Scalar extension to $R$ is injective on the complexification of the split local lattice ring by forgetting the extension. Evaluations on the stable part amount to choosing a fourth root of unity. At $1,-1$ these give the total Tate series and its half-shift, and at the two primitive roots they agree by the formula. Lemma~\ref{lem:Reiner} proves exhaustion.
\end{proof}

\section{Recovering the singular vectors}\label{sec:recoversing}

We finish a geometric comparison suggested by the preceding calculation. Fix $t$ of type $\cl{2B}$ and write $Q_t=O_2(C_\M(t))$. A nonzero singular vector $u$ of $W_0=Q_t/\langle t\rangle$ corresponds to an elementary plane $P$ containing $t$ in this group. The two possibilities are $AAB$ (a short vector pair) and $BBB_4$ (a frame). Indeed the two orbit lengths, from the orders in Theorem~\ref{thm:v4}, are $98280$ and $8292375$. The $98280$ short pairs have distinct reductions by the minimum, so form the first orbit. A frame vector $8e_0/\sqrt8$ belongs to the second. Congruence to a short vector would give two nonzero lattice half-sums, with the two choices of sign, of average squared norm three.

\begin{thm}\label{thm:recoverflag}
In both cases the syzygy filtration on the weight-two single Tate space at $t$ determines the original vector $u$. More explicitly, in the notation of Theorem~\ref{thm:torus},
\[
\begin{array}{c|c|c}
 & \text{parameters}&\dim\text{ lowest filtration step in weight two}\\\hline
 AAB& c=0,\quad |d|=2&22\\
 BBB_4& |d|>|c|>0&11.
\end{array}
\]
In the first case the theta series~\eqref{eq:torus} with these parameters equals the three-sector expression~\eqref{eq:jacform} identically. In particular the specialization at $Z=i$ and the quaternion species of Theorem~\ref{thm:recover} give the very same failure.
\end{thm}
\begin{proof}
First, Theorem~\ref{thm:torus} also applies in type $AAB$ with $a=t$. Indeed in this case the list in Theorem~\ref{thm:ring} allows two-point terms, but none whose restriction to $t$ is trivial. Such a term would give a nontrivial permutation action on the Tate space, excluded by Corollary~\ref{cor:coone}. Thus the syzygies again give exactly the homology at this binary point. The line-bundle argument, the product bounds and the toral argument of Theorem~\ref{thm:torus} apply without needing any regularity at the other two points. There is an element of order $23$ in the short-vector stabilizer. The order-eleven action can be seen simultaneously with it inside $M_{24}$, fixing a coordinate and hence the short pair of $\mathbf1-4e_0$ after relabeling. Indeed the extended binary Golay code in its quadratic residue presentation admits the affine maps with square slope on $\F_{23}$, fixing the extension coordinate \cite{CS}. These elements lift to the pointwise centralizer of the plane since an unwanted exchange of the two lifts can be corrected by conjugation in $Q_t$. The weight-two polynomial $188+22(Z+Z^{-1})^2$ of Section~\ref{sec:families} forces the first row by the recovery formula of Theorem~\ref{thm:torusH}.

For the second row we use the action of the centralizer on all three binary fibers. Write $P=\langle t,b\rangle$ and $C=C_\M(P)$. The image of $C$ at $t$ in $\mathrm{Co}_1$ is the frame stabilizer $2^{11}:M_{24}$. Indeed the sign changes in codewords modulo the all-ones word and all the coordinate permutations preserving the code fix the frame vector, and their order is the full stabilizer order. Both lifts can again be interchanged by $Q_t$.

Put $K_b=C\cap Q_b$ with the same notation for $K_t$. Each has order $2^{24}$, and the derived groups are respectively $\langle b\rangle,\langle t\rangle$ by extraspeciality, since the polar form on a vector perpendicular has rank $22$. Thus $K_b$ has nontrivial image at $t$. This image is the entire sign group: it is a normal two-subgroup, and the faithful $11$-dimensional $M_{24}$-module of signs is irreducible by \cite{Jansen}. Indeed it is nontrivial by the code action and a nontrivial composition factor is necessary by simplicity.

Every element of $K_b$ acts trivially on the associated graded of the syzygy filtration at $t$. In fact it acts trivially on the entire fiber at $b$, by Corollary~\ref{cor:coone} since $P$ has the same type at $b$. Between equal-index syzygies the induced line-bundle map has constant scalar and so agrees at $b$ and $t$. Other terms cannot affect this assertion by Theorem~\ref{thm:nobinary}. On $L_*$ of~\eqref{eq:natLie} the filtration is the one induced by assigning the weights $\pm v_i$ to $w_{\pm i}$ in $W$. This follows directly on roots, with weight zero on the toral quotient.

We give a detail on passing the filtration assertion to $W$. If $g$ preserves the filtration on $L_*$, conjugate its operator on $W$ by $\operatorname{diag}(z^{-v_i},z^{v_i})$, in hyperbolic pairs. The resulting Laurent matrix $g_z$ acts on $L_*$ without a pole at zero. So $g_z R_{w_i,w_j}g_z^{-1}$ for $i\ne\pm j$ has no pole even as a matrix on $W$, since a leading polar coefficient would be scalar but have rank at most two. Multiplying two such matrices with index pairs $(i,j),(i,-j)$ shows that $g_z w_i\otimes B(g_z w_i,-)$ is also regular. Hence the column $g_z w_i$ is regular, and this works for all signed $i$. This proves preservation of the filtration on $W$. If the action on the associated graded on $L_*$ is trivial then $g_0=1$ by faithfulness in Section~\ref{sec:recover}, so the action on the associated graded on $W$ is trivial as well.

Consequently each difference of a code sign from identity strictly lowers the filtration of $W$. A product of three such differences can be nonzero. Indeed use the codewords with hexadecimal masks
\[
             \mathrm{FFF0F0},\quad\mathrm{FF0FF0},\quad\mathrm{11111E}
\]
in the coordinates of Lemma~\ref{lem:planeEnd}. Their triple intersection has odd size, so the product applied to $\mathbf1-4e_0$ gives the frame vector modulo two. Here $8e_i$ all have the same nonzero class. Thus the four possible weights $c,-c,d,-d$ must all occur distinctly.

The common fixed space of the signs on $W$ is just the frame line. To see this over $\F_2$ use the membership test of Lemma~\ref{lem:planeEnd}. An odd vector is moved by a nonconstant code sign. For an even fixed class with representative $2a$, the word $a\bmod2$ lies in the code and its intersection with every codeword must be a codeword. Such words form an $M_{24}$-submodule containing the constants. It is proper by the odd triple intersection and self-duality, so consists of the constants by irreducibility. Thus $a$ is even or odd in all coordinates. Write $a=p\mathbf1+2x$ with $p=0$ or $1$. For each code support $S$ the half-difference under this sign has sum divisible by eight, giving $\sum_{i\in S}a_i\equiv0\bmod4$. Since all weights are divisible by four, $x\bmod2$ lies in the dual code, which is the same code. As $\sum a_i\equiv0\bmod4$, the vector $a$ therefore belongs to the lattice after adding either zero or $4e_0$. This proves the assertion on the fixed space, and it persists under extension to $k$.

The lowest nonzero step on $W$ is fixed pointwise, and thus has dimension one. It follows that $|d|>|c|>0$. Counting roots at minimum degree gives exactly eleven, as against twenty-two when $c=0$.

Finally in either case pass the lowest nonzero step of weight two to $L_*$. For each of its nonzero vectors take the unique representative matrix of rank two in~\eqref{eq:natLie}. Indeed each is of the form $R_{w_i,z}$ with $w_i$ the lowest coordinate vector and $z$ a nonzero combination of the corresponding lowest partners on the other eleven hyperbolic pairs. Adding any nonzero scalar multiple of the identity gives rank at least $22$. The intersection of all these image planes is the line of $w_i$. In the frame case this is already the required line. In the short case it is invariant under the full short stabilizer $\mathrm{Co}_2$, by centralizer equivariance. This simple group fixes exactly one line. Indeed it contains the order-$23$ element above. Its fixed space on the natural $24$ has dimension two by the rational permutation action, averaging at odd order, and contains the frame vector as well as the short vector. The full short stabilizer is too large to fix the frame. Simplicity excludes nontrivial characters, so this proves the unique-line assertion. Each recovered line contains a unique nonzero binary vector. This proves recovery.

Section~\ref{sec:twointegers} determines the precise integers in the second row. In the first row the claimed identity follows since the two computations count the very same syzygies. At $Z=i$ the spin momenta cancel and one coordinate in the integral part has sign reversed. This is Theorem~\ref{thm:quaternion}.
\end{proof}

\section{The symmetry recovered by remembering the integral summands}\label{sec:restore}
One can now compare three symmetry groups of the same object. This gives an answer at $\cl{2B}$ to the final question 1 of Borcherds \cite[\S7]{B3}, including the qualification about the grading.

Write $A=\widehat H^*(t,M_\Z)$ with the two Tate parities, once each, over $\F_2$, and write $\bar\omega$ for the image of the Moonshine conformal vector. Let $\mathcal S$ be the \emph{unordered} family of the first nonzero steps in weight two for all $AAB$ through $t$. These are binary subspaces obtained by the syzygy filtration in Theorem~\ref{thm:recoverflag}. We only mark the subspaces, without marking the groups or their elements.
\begin{thm}\label{thm:aut2}
There are inclusions
\[
 \underbrace{\Aut_{\rm gr}(A,\mathcal S)}_{\mathrm{Co}_1}
  \ \subsetneq\ 
 \underbrace{\Aut_{\rm gr}(A)}_{\mathrm{SO}_{24}^{+}(\F_2)}
  \ \subsetneq\
 \underbrace{\Aut(A,\bar\omega)}_{\text{infinite}} .
\]
Here $\mathrm{SO}$ means the connected orthogonal group on binary points, also denoted $\Omega_{24}^+(2)$. The image of the Monster centralizer is exactly the first group.
\end{thm}
\begin{proof}
There is a natural isomorphism $A\simeq\T_t(M_\Z/2)$ by reducing both eigenspaces. Check it on the trivial, sign and regular modules. It respects products since multiplication of the two Tate signs is ordinary multiplication up to sign, as is seen on the periodic resolution. In this case the parity is weight parity. Thus after scalar extension we have precisely the algebra of Section~\ref{sec:quaternion}.

The surjection in Section~\ref{sec:recover} onto $\mathrm{SO}(W)(k)$ is injective on points as well. An element of the kernel fixes the root vectors modulo the centre of $L$. Every root vector is a bracket of two root vectors, so is fixed. The two-root projections then force each spin line to be preserved, and root actions connect all of them. The common scalar has square one by the vacuum product with the opposite line. These generators suffice.

The split lattice model over $\F_2$ and $A$ are isomorphic over $\F_2$. Indeed the transition between a $k$-isomorphism and its Frobenius transform can be killed by changing the isomorphism by a graded automorphism. For clarity, in the smooth connected reduced group over $k$ all the orbits of $x\mapsto g x F(g)^{-1}$ for Frobenius $F$ are open, by the differential in $g$, hence there is just one orbit. The transition thus becomes trivial. In the split model the map on points to $\mathrm{SO}(W)$ commutes with Frobenius by~\eqref{eq:natLie} and uniqueness. Also the Conway identification with $W_0$ descends. The isometric intertwiner is unique over $k$ by absolute irreducibility and the triviality of scalar isometries. This proves the assertion on the middle term. The vector $\bar\omega$ is $t_{2e_1}$, since it belongs to the centre of $L$ and acts by one on weight three via mode one. Hence every graded automorphism fixes it.

By Theorem~\ref{thm:recoverflag} the family recovers the set $S$ of $98280$ reduced short pairs in $W_0$. We include the stabilizer argument. Every isometry preserving $S$ preserves the remaining nonzero singular vectors. By Conway transitivity we may arrange that it fixes the frame vector $u=8e_0$ in the unscaled notation of Lemma~\ref{lem:planeEnd}. The shortest lifts of $u$ are exactly $\pm8e_i$. Indeed all these lifts occur, and any two nonopposite shortest lifts are orthogonal, by applying the minimum to their two half-sums. An even shorter lift would contradict the same test with the displayed vectors. If $v,v+u\in S$, take short representatives. Their sum and difference both lift $u$, and their squared norms sum to sixteen, so both are shortest. Thus the members of $S\cap(S+u)$ have precisely the representatives $\pm4e_i\pm4e_j$, $i\ne j$.

Together with $u$ they span a maximal totally singular space $J$ of dimension twelve. In fact $J/\langle u\rangle$ identifies with even subsets modulo the binary Golay code, by sending $4x$ to the support of $x\bmod2$. To check the kernel use the lattice membership test on $2x$, allowing addition of $4e_0$. The pairs are all distinct modulo the code, and two different pairs meet just when their sum is again a pair, by minimum distance eight. The maximal families of size $23$ of pairwise meeting pairs recover the coordinates. The induced permutation preserves the code by the linear relations among the pairs. We may therefore cancel it by $M_{24}$. The remaining action on $J$ adds multiples of $u$ determined by a linear functional on $J/\langle u\rangle$, and all such functionals are realized by changes of signs in codewords. This follows by binary self-duality, since only the two constant words act trivially.

It remains to exclude a kernel fixing $J$ pointwise. Such a map acts trivially on $W_0/J$ by duality, hence by translations on its fibers. On the affine half with pairing one against $u$ the lifts have all coordinates odd. The odd shorts have the form $\mathbf1-4e_i$ with signs changed in a codeword. Modulo $J$ the sign set is determined up to complement by the coordinates modulo four, since adding twice a lattice vector can also change all residues by two. Conversely this labels the $2^{11}$ odd fibers, and each contains the $24$ corresponding short classes. Differences of two distinct such classes in a fiber give the distinct pair labels in $J/\langle u\rangle$. Thus no nonzero translation can permute them, since it would pair them all with the same difference. This affine half spans the quotient, proving triviality. Conversely the centralizer preserves $\mathcal S$ by construction, proving equality. Strictness follows already from orthogonal transitivity on the nonzero singular vectors.

Finally in the split model, before doubling the variable, take the exponential of the zero mode of $e^\alpha$ for $\alpha=m(e_1+e_2)$ with $m$ odd and $m\ge3$. The divided powers preserve the integral lattice by the residue proof of Section~\ref{sec:quaternion}, now with Vandermonde power $2m^2$ (see also \cite{HJ}). The sums are finite on each input because the momentum minimum grows quadratically in the iterate and the weight grows only linearly. On the toral states the exponential sends $t_\lambda$ to
\[
                       t_\lambda-(\alpha,\lambda)e^\alpha .
\]
Indeed the zero mode kills $e^\alpha$ itself. The formulas descend from characteristic zero and give automorphisms also after doubling the variable. They preserve parity and fix $t_{2e_1}$ modulo two, while the images of $t_{e_1+e_3}$ are all distinct. This proves the final assertion.
\end{proof}

\roomforstatement
\begin{cor}\label{cor:ck}
In Carnahan and Kobayashi's question \cite[\S5(4)]{CK} the integer grading is essential even with the usual conformal vector retained. For every positive definite even lattice $B$ of rank at least two and prime $p\nmid\det B$, the conformal-vector stabilizer in the group of all product-preserving automorphisms over $\F_p$ has infinitely many points. The same holds already in rank one for norm eight and $p=3$.
\end{cor}
\begin{proof}
Choose $\lambda$ with half norm $1$ modulo $p$. In odd characteristic diagonalize a nonsingular plane and intersect the two sets of residues $a x^2,1-b y^2$, each of size $(p+1)/2$. For $p=2$ the quadratic form cannot vanish identically by its polar form. Choose $\mu$ pairing nontrivially with $\lambda$ modulo $p$. Take $\alpha=(1+jp)\lambda$ for $j>0$. The same divided-power proof gives the displayed change of $t_\mu$, and the conformal vector changes by
\[
                 ((\alpha,\alpha)/2-1)T e^\alpha
\]
where $T$ is translation. Indeed use the primary-vector commutator over $\Q$ and commutation with translation. Higher divided powers vanish on both inputs. These identities descend over $\Z_{(p)}$ since the conformal vector exists there, the inverse Gram matrix having even diagonal at two. Thus all the automorphisms fix this vector modulo $p$ and the changes of $t_\mu$ occupy distinct momenta. In the rank-one example use a generator for both $\lambda,\mu$.
\end{proof}

\section{Which Conway action lifts the binary algebra?}\label{sec:conwaylift}

Borcherds and Ryba \cite[\S5, pp.~12--13 of the preprint]{BR} describe two possible actions in characteristic zero. They ask about integral forms and suggest both reductions might work. One must distinguish a reduction as a vertex algebra from a reduction with the action.
\begin{thm}\label{thm:conwaylift}
Both Conway actions on the central charge twelve lattice superalgebra of $D_{12}^+$ have graded self-dual integral forms stable under $\mathrm{Co}_0$. After reduction modulo two, doubling weights and replacing the field variable by its square, both give $A$ as graded vertex algebras. With the $\mathrm{Co}_1$ action on $A$ inflated to $\mathrm{Co}_0$, precisely the \emph{faithful} characteristic-zero action gives the equivariant reduction. No invariant lattice for the other action can do so.

In the matching form $B$, $-1\in\mathrm{Co}_0$ acts by parity. For every odd-order $h\in C_\M(t)$ and the same-order lift $\tilde h$ of its Conway image,
\[
               \sum_{r\in\frac12\Z}\operatorname{str}(\tilde h\mid B_r)q^{2r-1}
                    = T_{th}(\tau).
\]
\end{thm}
A form here is a vertex superalgebra over $\Z$ with the indicated grading and a unimodular invariant pairing. The normal conformal vector is defined after inverting two. This qualification is necessary since its energy operator on weight $3/2$ cannot act integrally. The field substitution in the theorem records the Frobenius change to the vertex operations as well as the change of grading. We thus obtain the lift and trace statements at $\cl{2B}$ with those conventions, without assuming the general compatibility of successive lifts in \cite[\S7]{B3}. The characteristic-zero Conway module and its principal moduli are studied in \cite{DMC}.

\subsection{An integral spin structure.}
We use the split group $G=\operatorname{Spin}_{24}$ over $\Z$, attached to twelve hyperbolic planes. For background on Clifford and spin groups over $\Z$, including the even-rank sequence with kernel $\mu_2$ in the flat topology, see \cite[Appendix C, especially C.2 and C.4]{Conrad}. We give details of the integral twist, since dividing an orthogonal matrix by a choice of spinor norm at two need not be legitimate.

\begin{lem}\label{lem:spin}
For either orientation the torsor of oriented isometries from the split quadratic space to $(\La,q_\La)$, $q_\La(x)=(x,x)/2$, lifts to a $G$-torsor over $\Z$ in the faithfully flat topology. It carries an action of $\mathrm{Co}_0$ over the action on isometries.
\end{lem}
\begin{proof}
Here is a direct construction. The full Clifford algebra $C$ of the Leech form has a rational module of dimension $4096$. In fact the form is a sum of $24$ squares over $\Q$, using $4e_i$ in unscaled coordinates. For eight squares take the rational octonions with norm a sum of eight squares. Concretely use pairs of Hamilton quaternions with multiplication
\[
          (a,b)(c,d)=(ac-\bar d b,\; da+b\bar c).
\]
The sum of the two quaternion norms is multiplicative by expansion and cyclic invariance of the scalar part. Thus left multiplication $L_x$ satisfies $L_x^t L_x=L_x L_x^t=q(x)I$. Use it and its transpose as off-diagonal blocks on two copies, graded by the two blocks. The graded tensor product of three such modules gives the asserted Clifford action.

Choose any full lattice in this rational module and take its $C$-span $U$. Then $C=\operatorname{End}(U)$ integrally. Indeed modulo each prime the full Clifford algebra is a matrix algebra over an algebraic closure, by the hyperbolic exterior model and nonsingularity of the polar form. The unital action is therefore an isomorphism over that closure by simplicity and dimension. The same endomorphism description holds for the split form with its exterior module $U_s$.

In both cases Clifford reversion is the adjoint for a unimodular bilinear pairing on the module. To see this compose with transpose. An automorphism of a matrix algebra over $\Z$ is inner by a unimodular matrix, as one sees by choosing a generator of the image of the first diagonal matrix unit and transporting it by the other matrix units. This gives the pairing, unique up to unit. The centre of the even Clifford algebra is split quadratic \'etale: it is split over $\Q$ by the product of the orthonormal basis vectors and hence split over $\Z$ by normality. Thus we can choose either order of its two idempotents for the isometry condition.

Take pairs of compatible oriented quadratic and module isometries from the split model to this model, respecting Clifford multiplication. They exist locally for the flat topology. First take an oriented quadratic isometry, possible locally since the quadratic form is nonsingular and a reflection exchanges the orientations in the split model. The induced map of full matrix algebras is locally implemented by a linear isomorphism as above. It respects the pairings up to a unit because it respects reversion. Adjoining a square root of the inverse unit is finite faithfully flat and gives the required rescaling. The group of the split pair is precisely $G$: the implementing element is even for an oriented isometry, normalizes the quadratic subspace and has Clifford norm one. This constructs the lift for both choices.

Finally $\mathrm{Co}_0$ is perfect and has trivial Schur multiplier \cite{Atlas,BR}. It preserves orientation. Every commutator lifts over $\Z$, since commutators of local lifts are independent of the lifts by centrality, hence descend. Thus the preimage on integral points is a central extension with kernel $\{\pm1\}$, which splits uniquely. This acts on the constructed torsor as claimed.
\end{proof}

\subsection{Descent and the orientation test.}
\begin{proof}[Proof of Theorem~\ref{thm:conwaylift}]
Start with the usual integral exponential and complete symmetric function form of the lattice superalgebra on $D$. Recall why the form and the action used for descent are integral.

Choose bimultiplicative signs $\epsilon$ with commutator
$(-1)^{(\lambda,\mu)+(\lambda,\lambda)(\mu,\mu)}$. Pair opposite momentum lines by
\[
        (e^\lambda,e^{-\lambda})
             =\epsilon(\lambda,\lambda)(-1)^{\lfloor(\lambda,\lambda)/2\rfloor},
\]
and use transpose $a(n)^t=-a(-n)$ on the Heisenberg algebra. This is the invariant symmetric pairing in the convention with factor $(-1)^{\lfloor h\rfloor}$ for transposition of primaries of weight $h$ and ordinary matrix transpose. On exponential fields the formula follows by moving the creation series across and using the displayed commutator on the momentum factors. In particular root zero modes are skew. Perfectness follows by pairing complete symmetric functions in a basis against monomial symmetric functions for the negative dual basis, which is again an integral basis by unimodularity. Indeed the coherent-series pairing in opposite dual alphabets is the Cauchy product $\prod_{i,j}(1-x_i y_j)^{-1}$.

The algebra carries the split $G$ action over $\Z$. Over $\Q$ the weight-one root vectors and Cartan modes give the split Lie algebra of type $D_{12}$ and integrate on every weight to the simply connected group. More explicitly, take simple-root exponentials and their negatives with signs chosen to give the simple coroot brackets. The root string formulas give the Serre relations, and all other root operators are obtained by brackets with unit coefficients. Their exponentials are integral by the divided-power proof of Section~\ref{sec:quaternion}. The torus acts by the momentum weights, which lie in the weight lattice. These formulas extend the action across every prime: on the big cell the matrices and their inverses are regular over $\Z$ by the ordered root product, hence are regular at the generic point of every special fiber. The group scheme is smooth with irreducible fibers, hence normal, and all other height-one regularity holds over $\Q$. This proves extension, and the group law, product identities and isometry identities follow by flatness. The rational conformal vector is fixed, and twice it is integral by its orthogonal contraction formula.

Twist by the two torsors of Lemma~\ref{lem:spin}. Faithfully flat descent on each finite rank piece gives free $\Z$-modules with all the operations, grading, pairing and action. In characteristic zero over $\C$ these are the two actions of \cite[\S5]{BR}: reversing orientation interchanges the two half-spin representations in weight $3/2$. Modulo two the torsors are trivial by the Frobenius argument of Theorem~\ref{thm:aut2} applied to $G$. Thus both give the split lattice algebra and hence the asserted reductions on forgetting the action.

In the binary orthogonal model of Section~\ref{sec:recover} the two reduced actions are given by the two orientations of the isometry with the binary Leech module. Indeed on the Lie subquotient~\eqref{eq:natLie} the split spin action is conjugation through the natural orthogonal group by the same root and torus formulas. Changing the chosen integral orientation exchanges the two components of the isometry torsor also at two, since the component invariant is \'etale. Thus the isometric Conway identification in Theorem~\ref{thm:aut2} matches exactly one of the two reductions.

To decide which, take the odd lift at Conway position $5$ of order three and natural trace $-12$. Its product with $t$ has class $\cl{6B}$ and $[q^2]T_{\cl{6B}}=364$ by \cite{CT,Bor}. The Brauer trace on $A_3$ is $-364$ since this weight has negative Tate sign. Indeed the supertrace of every odd lift in Tate cohomology is the trace after multiplying by $t$, by restriction to each odd eigenlattice. On the nonfaithful action the ordinary trace at this weight is
\[
                  1+78+286=365
\]
by the decomposition $1+276+1771$ of \cite[\S5]{BR} and the rows of \cite{CT}. No change of invariant lattice can change this Brauer character. Equivalently, on the faithful action the decomposition is $24+2024$ with traces $-12,-352$. Thus the faithful action is the matching one. Its central element acts negatively on the half-spin module and trivially on weight one, proving the parity assertion by generation. The full trace formula now follows by the odd eigenlattice argument in every weight. Pullback along $C_\M(t)\to\mathrm{Co}_1$ gives the corresponding central double cover of the Monster centralizer.
\end{proof}

The assertion about the scaled conformal vector can be sharpened. In the split model the reduction of $2\omega_D$ is the Heisenberg state $(2e_1)(-2)\vac$. Indeed the characteristic vector of the unimodular lattice $D$ is $2e_1$ modulo $2D$. Reducing the inverse-Gram contraction cancels the off-diagonal terms, and the remaining square of the corresponding mode $-1$ equals its mode $-2$ on the vacuum by the complete symmetric function identity. Hence this reduction in the original grading is the coefficient of $z^2$ in $Y(\bar\omega,z)\vac$. In particular it is nonzero. This also records exactly where an unscaled integral conformal-vector requirement would fail on these forms.

\section{Determining the two missing integers}\label{sec:twointegers}
The frame case of Theorem~\ref{thm:recoverflag} admits an explicit answer. Its proof uses one small part of the ordinary Monster representation. The passage from the ordinary representation to the required modular lattice is important here.

\begin{thm}\label{thm:frameexact}
For the four-group $BBB_4$, take
\[
            v=(2,2,2,2,2,2,2,2,2,2,2,4)
\]
in~\eqref{eq:torus}. Thus the entire family has Jacobi index $15$ in the convention of~\eqref{eq:jaclaw}. The only values $Z$ giving finite-level Hauptmoduln are $1,-1$.
\end{thm}

\subsection{A pencil of order eleven invariants.}
Take $t,b$ as in Theorem~\ref{thm:recoverflag} and let $X=1+t,\ Y=1+b$ over $k$. Fix $a$ of order eleven centralizing both, mapping to a permutation of cycle shape $1^2 11^2$. Write $V$ for the reduction of the integral weight-two space. The line of the conformal vector $\omega$ is isotropic, and
\[
                     S=\omega^\perp/k\omega
\]
is simple of dimension $196882$. Here $\omega$ is nonzero because its degree-preserving mode acts on odd weights by one. The character in characteristic zero is $1+196883$, and the reduction must have a nontrivial constituent, for example by the order-eleven trace. Use the least degree in \cite{Jansen}. The two trivial factors split off together upon restriction to $\langle t,b,a\rangle$. Indeed $\omega$ maps to a nonzero vector of $\T_t V$ by its action in weight three. This vector is fixed by the order-$23$ subgroup in Theorem~\ref{thm:torus}, hence lies in its toral subspace and survives in degree zero. On restricting to the four-group some trivial summand must therefore receive a nonzero projection of $\omega$. This follows by applying the filtration to the map from a trivial module. The projections to negative indices vanish on the associated graded at zero, and those to positive indices vanish even on homology. Dualizing, there is an invariant vector pairing to one with $\omega$. Average over $\langle a\rangle$ and split off the resulting nondegenerate plane.

Put $D_0=S^{\langle a\rangle}$. Its dimension is $17912$ by ordinary averaging and subtraction of the plane. We determine the nonzero syzygy degrees of $D_0$ with multiplicities, initially using $c,d$ as unknowns. Take $c>0$ by simultaneous negation. The two extremal lines of $W$ in Theorem~\ref{thm:recoverflag} are trivial under $a$. On either eleven-space in the associated graded $a$ has every eleventh root once. Indeed the full module has two copies of each nontrivial eigenvalue and four trivial ones. The two eleven-spaces are dual, and each multiplicity is constant under doubling because the filtration is defined over $\F_2$. Equivalently, the negative steps on $W$ are recovered by the binary code signs as below. An element of order eleven has the same eigenvalues on the filtration and its associated graded.
Passing to $\bigwedge^2 W$ computes the answer outside degree zero by~\eqref{eq:natLie}. In degree zero the two removed toral quotients of the exterior square are replaced by two trivial lines in the Lie algebra. Therefore in $\T_t D_0$ we have
\[
\begin{array}{c|cccc}
 \text{degree}&0&\pm2c&\pm(|d|-c)&\pm(|d|+c)\\\hline
 \text{multiplicity at each sign}&10&5&1&1.
\end{array}
\]
Indeed the exterior square of the regular eleven-space has five opposite pairs. Equal degrees are added. The filtration commutes with the averaging idempotent, and there are no binary bands by Theorem~\ref{thm:nobinary}. In particular
\[
          \rk(X|D_0)=\rk(Y|D_0)=(17912-24)/2=8944.
\]

\subsection{Constructing the form without assuming an integral basis.}
Use the rational orthogonal model of Seysen \cite{Sey,Sey2}. The standard axis $u$ has squared norm eight and pairing two with the fixed vector of squared norm $24$ \cite[\S7]{Sey2}. On the span of the axes use $32$ times the given form. This form is integral on all pairs in the orbit. To see this, compare with real Ising vectors in the Moonshine module \cite{FLM,Sak}. Their squared norm and pairing with $\omega$ are both $1/4$, and $\omega$ has squared norm twelve. The corresponding $\cl{2A}$ centralizer fixes a unique line on the nontrivial irreducible summand by \cite{Sey2}. The ratio of the two scalar contributions is $32$ and so is the ratio of the remaining squared norms. Hence $32(u^g,u^h)$ is $1024$ times the corresponding Ising inner product. Theorem~4.4 of \cite{Sak} proves the assertion.

Project the axes away from the fixed vector. The subtraction in the scaled form is $32\cdot4/24$, zero modulo two. Their $\Z_2$-span is a lattice of rank $196883$. Its reduction has constituents $S$ and one trivial line by equality of Brauer characters. The radical quotient for our form is alternating and therefore even-dimensional. As soon as one nonzero pairing is found it must be $S$. Its form then agrees with the original one up to scalar by simplicity. This argument avoids identifying a rational basis of the ordinary representation with a basis of an integral Moonshine form.

\subsection{The finite certificate.}
In the notation of \cite{Sey,Sey2} use $t=x_{-1}, b=x_\Omega$, with $\Omega$ the full word, giving the standard frame. In \texttt{mmgroup} notation use
\[
\begin{array}{c|l}
 t& \mathrm{x}(4096)\\
 b& \mathrm{x}(2048)\\
 a& \mathrm{d}(1045)\,\mathrm{p}(232384845)\\
 z& \mathrm{d}(154)\,\mathrm{p}(8195142).
\end{array}
\]
These act by signed permutations, with $t,b$ diagonal. Check $a^{11}=z^5=1$, $az=za^3$, and commutation with $t,b$ on these coordinates. The $a$-invariant space has dimension $17914$ with respective dimensions $4498,4472,4472,4472$ on signs $++,-+,+-,--$.

The check \texttt{axisaction.py} recovers both signed permutations digit by digit modulo seven. It verifies these relations and the induced cyclic offsets in all four sign sectors against the action on the full space. The certificate in \texttt{axis.py} uses $1024$ words $g$ in the standard generators. Use $u^g$ and its translates by $1,z,\ldots,z^4$, averaged over $\langle a\rangle$. Call the resulting list $(v_i)$. For $R=X,Y,XY$ take the binary matrices
\[
                       B_R=(32(v_i,Rv_j))_{ij}.
\]
In forming this matrix before reduction use the plus signs in $X,Y$. There is no need to assume the vectors span. The following instructions detail the size and precision of this computation.

\begin{enumerate}
\item The words consist of seven successive strings of tags $\mathrm{d,p,x,y,l,t}$, with respective ranges starting at zero of sizes $4096,244823040,8192,8192$, then twice the range $\{1,2\}$. The script specifies the words by Python integer sampling with seed $19717$. A second list with seed $45131$ gives the same ranks. The sampling only selects vectors for a rank certificate.
\item In external coordinate order the metric weights are two at zero-based positions $24$ through $299$ and one elsewhere. Apply the CRT representation at shift $14$ with underflow checks, check norm eight and retain the integer coordinates of $256u^g$. On each signed $a$-orbit sum them after aligning its signs. For the weighted dot product multiply its metric weight by $55$ divided by orbit size. This computes $55$ times the scaled averaged dot product and the extra factor is odd. The sum of absolute products is at most $55\cdot8\cdot 2^{16}$ by Cauchy--Schwarz, so ordinary double-precision integer dot products are exact. Use the signed permutation $z$ for the five offsets.
\item For $XY$ take just the $++$ sector and divide by $512$ before taking parity. For $X$ take both sectors with first sign positive and divide by $1024$. For $Y$ do the same on the second sign. Check all divisions and symmetry. Binary elimination gives
\[
             \rk B_{XY}=4444,\qquad\dim K=676,\quad K=\ker B_{XY}.
\]
On $K$ restrict the two forms $B_X,B_Y$, calling the resulting maps to $K^*$ respectively $x,y$. The ranks are $56,56$, and their joint rank is $63$.
\end{enumerate}

Here is the certification of completeness. For $r=\rk B_{XY}$ a nonsingular principal submatrix gives $r$ generators of a nondegenerate free summand. Indeed pair the generators and their $X,Y,XY$ translates in opposite order, obtaining four copies of that submatrix along the antidiagonal. Orthogonally project the linear combinations indexed by $K$ onto its complement $U$. The discarded parts belong to the radical of the free \emph{module}, since they pair to zero with its $XY$-image. On that radical both forms given by $X,Y$ vanish identically. Thus $x,y$ are exactly the pullbacks from $U$. Here
\[
                  \dim U=136,\quad \rk(X|U)=\rk(Y|U)=56.
\]
The rank equalities show that the image of $K$ maps onto $U/\ker X$ and $U/\ker Y$. Consequently $XYU$ is spanned by the $XY$ images of the projected list. These pair to zero with that list and belong to $\im X$, so are zero by the first surjection. Thus $U$ has no further free summands.

For the joint map, remove the ten trivial syzygies. Each remaining band has equal top and socle dimensions. The seven positive and seven negative syzygies give equal total top and socle dimensions by duality. Therefore $\dim U/(\ker X\cap\ker Y)=63$. The measured joint rank now proves surjectivity to this quotient as well. The two tested forms recover the full pencil there, because their common codomain is dual to the top via the perfect pairing.

Start $D_{-1}'=0$ and put $D_j'=y(x^{-1}D_{j-1}')$. The last-coefficient argument of Section~\ref{sec:families} on the top gives
\[
\begin{array}{c|rrrrrrr}
 j&0&1&2&3&4&5&6\\\hline
 \dim D_j'&7&14&20&26&27&28&28\\
 63-56+\dim D_{j-1}'-\dim D_j'&0&0&1&1&6&6&7 .
\end{array}
\]
Thus the seven positive indices are $2,4,4,4,4,4,6$. This forces $c=2,\ |d|=4$. In fact their total and its dual use the full $136$ dimensions, leaving no band in $U$.

\subsection{Which half-spin module?}
The last sign matters. For example, the other choice would allow a nontrivial third root of unity in Theorem~\ref{thm:torusH}.

Let $E$ be the negative part of $W$ for the filtration of Theorem~\ref{thm:recoverflag}. It is a maximal totally singular twelve-space. It is intrinsically defined over $\F_2$. Indeed it is spanned by all images of $(s-1)(s'-1)$ for code signs $s,s'$. These lie in $E$ since two strict decreases among the four steps take any vector into $E$. In the coordinates of Lemma~\ref{lem:planeEnd} this span has dimension twelve, with generators $4(e_0+e_i)$ for $i\ne0$ and $8e_0$ modulo twice the lattice. The companion script \texttt{qplanes.py} checks equality of these two spans on the twelve code generators.

Take the following isometry $g$ of the Leech lattice. In each consecutive tetrad cycle the last three entries, subtract half the sum of the tetrad from each entry, and negate the first entry. Check membership on the generating list, $g^2+g+1=0$, and $\dim(E+gE)=16$ by the same script. Thus $E\cap gE$ has dimension eight and is the largest $g$-invariant subspace of $E$. For a primitive cube root $\xi$ in $k$, the maximal singular $\xi$-eigenspace meets $E$ in dimension four, since its intersection lies in $E\cap gE$ and the two eigenspaces there have equal dimension.

Two maximal singular spaces in dimension $24$ belong to the same half-spin family just when their intersection has even dimension. Indeed after taking the common directions first in an adapted hyperbolic basis, each complementary exchange interchanges the two spin modules, as seen in the exterior algebra model of the Clifford algebra. For the $\xi$-space, the half-spin character containing the extreme line of this space has Brauer trace $365$ at $g$. The sum of the two traces is $(\xi+\xi^{-1})^{12}=1$ and their difference is $(\xi-\xi^{-1})^{12}=729$, using complex lifts in these formulas. The trace on the actual weight-three space is $-364$ by Theorem~\ref{thm:conwaylift}. Hence the extreme line of $E$ is absent as well. In the lattice $D$ the norm-three momenta have an odd number of negative signs. With eleven positive coordinates $c=2$, the negative subspace $E$ would give an allowed momentum if $d$ were negative. This proves $d=4$ and establishes Theorem~\ref{thm:frameexact} by Theorem~\ref{thm:torusH}. \hfill$\square$

\begin{cor}\label{cor:frame3only}
For $BBB_4$ no block $B(l,\xi)$ of Section~\ref{sec:finite} occurs in weight two. Thus all parameters and maximal lengths in all weights are detected in weight three.
\end{cor}
\begin{proof}
The calculation on $D_0$ shows there are no such blocks on the $a$-fixed subspace of weight two. This includes the two trivial factors split off at the start of this section. The multiplicity space of each block is a module for $C=C_\M(P)$, and taking $a$-invariants on it is the same as taking that multiplicity on the invariants, by the averaging idempotent.

Every nonzero modular $C$-module has nonzero $a$-invariants. It suffices to see this for simple modules by exactness. The normal two-group in the description of $C$ in Theorem~\ref{thm:recoverflag} acts trivially there, leaving $M_{24}$. Its Sylow eleven-subgroups have order eleven. A Sylow eleven-subgroup in a subgroup $23{:}11$ works: on a nontrivial simple module some nontrivial character of the order-$23$ group must occur by simplicity of $M_{24}$. Its eleven conjugate eigenspaces are freely permuted and their sum has nonzero invariants. The trivial module is immediate. Here one can use the affine permutations of the quadratic residue code as in Section~\ref{sec:recoversing}. Thus each tested multiplicity is zero. Apply~\eqref{eq:cut60}.
\end{proof}

\section{A sharp cusp test for the remaining species}\label{sec:frameboundary}

We can decide exactly which series succeed without assuming the absence of nonbinary blocks in weight three.

\begin{lem}\label{lem:frickelow}
Suppose a finite-level Hauptmodul with expansion $q^{-1}+O(q)$ has real coefficients majorizing those of $f_0(\tau)=-T_{\cl{2B}}(\tau+1/2)$ coefficient by coefficient. If its coefficient of $q$ is $276$ then it equals $f_0$.
\end{lem}
\begin{proof}
The function $f_0$ has nonnegative coefficients and is invariant under $W_4:\tau\mapsto-1/(4\tau)$, by the invariance of $T_{\cl{2B}}$ under $\Gamma_0(2)$. Indeed in the translated coordinate this is $(z-1)/(2z-1)$. At zero $f_0(iy)$ therefore has leading term $e^{2\pi/(4y)}$. The given function $f$ is at least this large to leading order, so zero is also a pole for it. The cusp argument of Section~\ref{sec:joint} gives a group element $\tau\mapsto u-1/(w\tau)$ taking zero to infinity. Here $w$ is rational by projective rationality as in Lemma~\ref{lem:area}, hence integral by the trace argument there and in Section~\ref{sec:joint}. We have $1\le w\le4$. The leading phase is positive, so $u\in\Z$ and $f$ is invariant under $W_w$.

For $w=4$ it follows that $(f-f_0)(iy)\to0$ as $y\to0$, by the expansions at infinity. Even one strict excess would preclude this. For $w=1,2,3$ the group generated by the translation and $W_w$ contains $\Gamma_0(w)$ projectively. At one this is clear. At two and three the lower translation by $w$ is available by conjugation. Acting on a primitive first column $(a,wc)$ we can reduce $|c|$ to at most $|a|/2$ and then $|a|$ to at most $w|c|/2$ if $c\ne0$. This strictly reduces $|a|$, which cannot vanish. This proves generation. The only cusps are represented by infinity and zero, both accounted for by $W_w$. Thus the principal part at infinity and zero constant term uniquely determine $f$ by compactness. The three answers are $T_{\cl{1A}},T_{\cl{2A}},T_{\cl{3A}}$ by ordinary Moonshine, with coefficients $196884,4372,783$, respectively. None qualifies.
\end{proof}

\begin{thm}\label{thm:frameall}
For $P$ of type $BBB_4$, the entire list of finite-level Hauptmoduln from the integral Moonshine subring is
\[
         T_{\cl{1A}},\qquad T_{\cl{2B}},\qquad -T_{\cl{2B}}(\tau+1/2).
\]
In particular no new Hauptmodul arises at this plane. Any nonbinary measurement which differs from the syzygy count differs already at weight three and fails.
\end{thm}
\begin{proof}
Extend the character to the ring $\mathcal R$ constructed in Section~\ref{sec:finite}, by the finite module argument in Section~\ref{sec:ring}. The argument applies over $\Z_2$ as well. Nonvanishing on a proper induction makes the grade test one from a proper subgroup, as in Section~\ref{sec:V4}. Otherwise we may discard all those inductions.

The extra integral indecomposable classes, in addition to the signed syzygies, are indexed by an orbit $O$ under Frobenius of nonbinary parameters, and a length $l$, even. Denote them by $E(O,l)$. Indeed the four-coordinate glue there determines the lattice by a single matrix up to similarity. An elementary divisor over the binary field splits into one Jordan block for each conjugate root, and passing to the modular pencil takes inverse square roots of its eigenvalues and doubles block sizes. Conversely this information determines the similarity class over the binary field. Thus for these terms reduction and recording the blocks is injective modulo free summands. For their products and their products with signed syzygies the reductions have only these blocks and free terms by~\eqref{eq:bands}. After removing the free summands the integral lattices are again free on the three lines, so the same identification applies. Consequently signed syzygies multiply each $E(O,l)$ by one in this quotient, and
\[
       E(O,l)E(O',m)=2\,{\bf 1}_{O=O'} E(O,\min(l,m)).
\]

If all these classes evaluate to zero, we obtain precisely a syzygy measurement on the grades. The sign twist is trivial on all the occurring syzygies by their three required signs, and the augmentation class is invertible modulo free summands. Theorem~\ref{thm:frameexact} and parity give only the last two functions. If any such class has nonzero value, all signed syzygies evaluate to one and the nonzero classes of this sort are exactly the lengths at or above a threshold on one orbit, all with value two. Fix $\xi\in O$ and write $D_h(l,\xi)$ for the multiplicity of one exact block as in~\eqref{eq:cut60}. The series at threshold $m$ is
\[
       f_0+2\sum_h d_h q^h,\qquad d_h=\sum_{l\ge m}D_h(l,\xi).
\]
The syzygy count gives $f_0$ since each block is free on every binary line. Each integral block above or at the threshold contributes two, counted once per orbit since it gives one modular block at $\xi$. Corollary~\ref{cor:frame3only} gives $d_1=0$, and~\eqref{eq:cut60} applied separately at each length gives $d_2>0$ whenever there is any change. Lemma~\ref{lem:frickelow} excludes every such series. Finally the three listed series occur by rank, trace and restriction followed by the involution Tate test.
\end{proof}

\begin{cor}\label{cor:kleinall}
Here are the numbers of distinct successful \emph{series} in each row of Theorem~\ref{thm:v4}. Start with $T_{\cl{1A}}$. Include $T_{\cl{2A}}$ when the subgroup contains $\cl{2A}$, and $T_{\cl{2B}}$ and its normalized half-shift when it contains $\cl{2B}$. Write $F^\#=-F(\tau+1/2)$ and let $F$ here be the sixth-root specialization for $\mathcal B$ in Theorem~\ref{thm:jac}. Then the complete additions are
\[
\begin{array}{c|r|l}
       &\text{total}&\text{additional functions}\\\hline
 AAA&2&--\\
 AAB&4&--\\
 ABB&6&H_8,H_8^\#\\
 BBB_4&3&--\\
 BBB_9&8&H_8,H_8^\#,\ \eta(2\tau)^4/\eta(8\tau)^4,\ F,F^\#\\
 BBB_{16}&4&K_8 .
\end{array}
\]
\end{cor}
\begin{proof}
The first group of functions comes from the proper subgroups. For the signed permutation cases use the character computation in Theorem~\ref{thm:v4}. On those rings counting singleton lines with their signs at a chosen element is a character, so the extra choices there occur. Use Theorems~\ref{thm:ring}, \ref{thm:jac}, \ref{thm:frameall} on the other three rows. Changing the sign of $Z$ gives the normalized half-shift by parity. For distinctness, already the pairs of coefficients at $q,q^2$ of $H_8,\eta(2\tau)^4/\eta(8\tau)^4,F,K_8$ are respectively $(36,128),(-4,0),(6,4),(12,0)$. The half-shift negates the second entry.
\end{proof}

\section{The common lattice formula}\label{sec:latjac}
Use $L(d)$ from Section~\ref{sec:cross} and write $[v,w]=\sum d_i v_iw_i$. In the following table exponents on entries indicate repetitions. Set $Z=e^{2\pi i u}$.
\[
\begin{array}{c|c|c|r}
  & d& v & J=[v,v]\\\hline
 AAB   & (1^{12}) & (0^{11},2) &4\\
 BBB_9 & (1^4,2^4)& (1^8) &12\\
 BBB_4 & (1^{12}) & (2^{11},4) &60
\end{array}
\]
\begin{thm}\label{thm:latjac}
For the syzygy character in every row,
\[
 f(\tau,u)=\sum_{n\ge0}B_n(Z)q^{n-1}
       =\frac{\sum_{w\in L(d)} q^{[w,w]} Z^{[v,w]}}
                    {\prod_i\eta(2d_i\tau)} .
\]
With elliptic variable $z=u/2$ this has the Jacobi transformations of weight zero and index $J$ on $\Gamma_0(8)$, with trivial character.
\end{thm}
The middle row admits a stronger statement.
\begin{lem}\label{lem:foldedcharge}
At $BBB_9$ the syzygy filtration of the double Tate algebra is a momentum filtration, with degree functional determined in weight two.
\end{lem}
\begin{proof}
Take $P=\langle t,b\rangle$ with $b$ the fifteenth power at position $333$ in $C_\M(t)$ and $h$ the square there. On $\T_b\T_t$ filter by syzygy index as in \S\ref{sec:degree}. By Theorem~\ref{thm:ring} we need only discard permutations without fixed labels, since these vanish under the double operation. Maps between syzygies act just as at $t$, since the second operation there does nothing. Hence the same argument gives the multiplicative filtration with symmetric dimensions, also symmetric on the $h$-fixed part by self-duality.

In Theorem~\ref{thm:aut2} take the natural $24$ over $k$. The trace of $h$ at powers $1,3,5,15$ is $2,-1,-3,24$ by Conway position $65$ using $1+\chi_{299}-\chi_{276}$. Thus the primitive spectra of orders $1,3,5,15$ occur $2,1,1,2$ times by Frobenius and inversion. Since $b$ has rank eight off identity by position $2$, it exchanges the two copies at each primitive fifteenth root and acts trivially elsewhere. Indeed those eight ranks agree by duality and Frobenius, and all other spaces together could contribute at most four.

Choose hyperbolic coordinates in which $b$ exchanges four pairs of sites and $h$ has exponents
\[
                (0,5,3,6\,;\,1,2,4,8)
\]
on the four singles and the four repeated sites. Take dual bases on inverse eigenspaces, a vector and its $b$-translate on each repeated space. An interchange on the fixed hyperbolic plane corrects the orthogonal component. These actions on $D_{12}^+$ are therefore permutation and torus by the faithful description in \S\ref{sec:restore}.

The surviving momenta form $L(d)$ by repetition on pairs. As in \S\ref{sec:binary} their exponentials generate, and the oscillator degrees are $2d_i$. Indeed on $D_{12}^+$ the four pair differences are $(1-b)D_{12}^+$ by adjusting parity on a single. Thus at two we may take a lattice basis of four pairs and four singles. At fixed momenta the oscillator labels agree on exchanged alphabets, and their products are the images of the even coefficients for the sum alphabet. The roots and norm-three vectors generate $L(d)$ by the even single-coordinate lattice, the four pair units and one half-vector.

The weight-two toral states are the four surviving directions on the original toral space. They act by pairing modulo two against fixed momenta, faithfully since the Tate pairing is perfect and the fixed lattice surjects on toral homology in the permuted basis. The other states are the $24$ single-coordinate roots and eight signed pair units. None is $h$-fixed. The joint eigenvalues separate all $32$: for each root $\alpha$ take $[\alpha,-]\bmod2$ on these roots and on $\tfrac12(1,1,1,-1,1,1,1,1)$, and $[\alpha,-]\bmod15$ on the displayed exponent vector. These give $32$ distinct tuples (\texttt{foldedcharge}). Hence the toral states are in degree zero and the root lines split with opposite degrees as in Theorem~\ref{thm:torus}. The two-root projections there distinguish all $128$ spin lines since they read $[\nu,\alpha]=1$ for norm-three $\nu$. This reads each pair sign and the four single signs by their sums and differences. Thus the leading-product and symmetry argument of that theorem gives a linear functional on momenta, fixed by its values on roots.

By \eqref{eq:jacform}, $B_2=16+10(Z^2+Z^{-2})$. All pairs of single coefficients therefore have sums and differences in $\{0,\pm2\}$. To get twenty nonzero root values the singles have absolute values $1^4$ or $(2,0,0,0)$ up to order, and the four pair coefficients in the weighted pairing have absolute value one. Change pair signs freely. In the first case an even number of single signs are negative by odd degree on the spin lines. The second becomes the first by the normalized Hadamard matrix of order four on the singles, with first row and column positive. It preserves the roots and the half-words of odd sign parity. This gives the middle row of the table.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:latjac}]
Use the lemma and Theorems~\ref{thm:recoverflag}, \ref{thm:frameexact}. In particular the middle identity with \eqref{eq:jacform} holds in every weight. The transformation laws follow from the argument for \eqref{eq:jaclaw}.
\end{proof}

\lead{An identity.}
In particular for $\mathcal B$ write $D_0=D(\tau,2z)$ as in \S\ref{sec:families}. Multiplying \eqref{eq:jacform} by $D_0$ gives
\begin{align*}
  3D_0 f(\tau,2z)&= D_0^3+2P,\\
  P&=D_0(3\tau,3z)+\sum_{b=0}^2(-1)^b D_0((\tau+b)/3,z).
\end{align*}
by $\prod_{j=0}^2G(\omega^jt;Z)=G(t^3;Z^3)$ and the sign on integral translation. This recovers the lattice identity without estimating a Taylor remainder. The separate computation in \texttt{latjac} compares the first sixty weights.
\subsection{Normalization, denominators and an optimal cutoff.}
Here we study the smaller algebra generated by the actual grade values. The Moonshine representation ring also takes individual summands and Adams operations. Put
\[
      x=Z+Z^{-1},\quad p=x^2-2,\qquad A=\Z[B_n:n\ge0]\subset\Z[x],
      \quad A_{\Q}=\Q\otimes A.
\]
Thus $p$ denotes a coordinate in this subsection.

\begin{thm}\label{thm:coeffline}
For the first two rows the integral algebras are
\[
\begin{array}{c|l}
 AAB&\Z[2p,p^2,1024x,1024xp]\\
 BBB_9&\Z[2p,p^2,4x^5,4x^5p].
\end{array}
\]
In particular the rational algebras are $\Q[x]$ and $\Q[x^2,x^5]$. For $BBB_4$ one has $A_{\Q}=\Q[x]$. In all three cases the normalization is $\Z[x]$. A specialization has algebraic integer coefficients precisely when $Z$ is an algebraic unit. The least $k$ such that integrality through weight $k$ forces this condition is $4,4,3$ in table order.

More precisely, at any nonarchimedean absolute value of a number field containing $Z$, put $R=\max(|Z|,|Z^{-1}|)$. For $R>1$ one has
\[
       |B_n(Z)|\le R^{\sqrt{Jn}},\qquad
       |B_{Jm^2}(Z)|=R^{Jm}\quad(m\ge1).
\]
\end{thm}
\begin{proof}
Cauchy--Schwarz gives the bound. Only $\pm mv$ without oscillators attain the endpoints in weight $Jm^2$, so exactly one dominates. In particular $B_J$ is monic in $x$, giving the unit test by $Z^2-xZ+1=0$ and the normalization once we know the rational algebras.

Even weights in the first two rows lie in $\Z[2p,p^2]$. Pair opposite charges $2r$ to give polynomials of parity $r$ in $p$. For odd $r$ the multiplicities are even by negating the eleven uncharged entries or cycling both tetrads, respectively, since fixed terms have charge divisible by four. In odd weights, fixing magnitudes and the last sign in the first row gives $2^{10}$ allowed sign choices. In the second row the first tetrad sums to an odd integer, giving free cyclic orbits of length four, and each coordinate in the second tetrad gives a factor $x$ by sign pairing, since its doubled entry is odd. Pair opposite charges in the first tetrad for another $x$. This bounds the odd parts by $1024x\Z[p],4x^5\Z[p]$.
For the reverse inclusions, direct expansion gives
\[
\begin{array}{c|cc}
 & AAB& BBB_9\\\hline
 B_2&232+22p&16+10p\\
 B_3&1024x&4x^5\\
 B_4&8030+1584p+p^2&70+96p+31p^2\\
 B_5&1024x(22+p)&4x^5(6+p).
\end{array}
\]
In the first column $B_3^2$ and $B_2$ give $2p$, and then $B_4$ gives $p^2$. In the second column the algebra contains $10p^j$ for every $j\ge0$. Induct using $10p$ and $B_4-70$ to get $100p^j,310p^j$. Modulo five it contains $t=p^2+p$ from $B_4$, $p^5$ from $B_3^2$ and $(t+2)p$ from
\[
              B_6=288+444p+240p^2+44p^3 .
\]
Since $p^5=(t^2+3t+1)p-2t^2-t$ and $t^2+3t+1$ takes value $-1$ at $-2$, this gives $p$ modulo five. Lift such an expression, double and subtract a multiple of ten in $\Z[p]$ to obtain $2p$. Now $31p^2,10p^2$ give $p^2$, as required.
In the third row write $t=(B_2-12)/11=p^3+5p^2-2p$, $B_i=x^{i\bmod2}b_i(p)$. In the basis $1,p,p^2$ over $\Q[t]$, the minors on the last two rows for $B_4$ paired with $B_6,B_3^2$ have primitive coefficient lists up to sign
\[
\begin{gathered}
 (-1493520,17482,-21463,3465),\\
 (15574488978,-193894157,196540648,-35650696,236071).
\end{gathered}
\]
by direct expansion through weight six. They have gcd one, as do $b_3,b_5$, giving first $p$ by adjugates and then $x$.
Finally, in the first row $B_4$ is monic. In the second, $B_2^2,B_4$ have relatively prime leading coefficients in degree four. In both cases $x=2^{-1/3}$ passes through weight three without being integral. In the third row the equations $B_i(X)-B_i(x)=0$ for $i=2,3$ have leading coefficients $11$ in degrees six and eleven. Subtract $X^5$ times the first from the second to get leading coefficient $-109$ in degree nine. Together with $X^3$ times the first this gives a monic equation. Weight two alone fails, for instance if $B_2(x)=189$, since $11(x^6-x^4-10x^2)=1$ then precludes integrality.
\end{proof}

\subsection{Periodicity of the specialized Adams sequence.}
There is a second use of the line bundle in Proposition~\ref{prop:adsyz}. On a block $B(l,\xi)$ of Section~\ref{sec:finite}, with $l$ even, one has
\begin{equation}\label{eq:lband}
       \Phi\big(\lambda_{-t}(B(l,\xi))\big)
                =\big((1+Zt^2)(1+Z^{-1}t^2)\big)^{l/2}.
\end{equation}
Indeed odd powers have zero evaluation by the tensor splitting there. For even powers the first differential in the top filtration has constant homology dimension, in precisely top count $i$ for exterior degree $2i$, including at the singular point. The two exceptional singletons there are one top and one socle, and must be taken together or omitted. Thus the first homology bundles for the differential lowering by one are already the answer, as in Proposition~\ref{prop:adsyz}. For this differential, which acts as a derivation, the even homology algebra is exterior on the degree-two bundle. This holds fibrewise by the pair calculation, including the product of the two singletons as one new generator. The degree-two bundle has rank $l$ and receives a generically invertible map from $\mathcal O(-1)^l$ by the cycles $w\wedge Dw$ for the individual top basis vectors $w$. Thus its line summands have degrees at least $-1$ and by self-duality at most one. All indices are odd. Indeed lift the block using the preceding binary glue with $H^{-1}$ one block at $\xi^2$ of length $l/2$ over a finite residue extension. Its restriction to each involution is free, hence its exterior square is pure negative at all three. This excludes even syzygy index by Lemma~\ref{lem:liftP} and the signs of a syzygy. The degree-two bundle therefore splits equally between the two degrees $\pm1$. Taking exterior powers proves~\eqref{eq:lband}.

\begin{cor}\label{cor:trich}
For each of $AAB, BBB_9, BBB_4$ and each $Z\in\C^\times$, the series of the syzygy measurement is holomorphic on $\HH$ and quasi-replicable of exponent two. The following are equivalent.
\begin{enumerate}
\item $Z$ is a root of unity.
\item The evaluated Adams series $\sum_n\Phi_Z(\psi^j L_n)q^{n-1}$ are periodic in $j\ge 1$.
\item The original series is modular for a congruence subgroup.
\end{enumerate}
Each integer $b=Z+Z^{-1}\ge3$ gives a different series with nonnegative integral coefficients and none of these properties. At torsion the coefficients are algebraic integers and the least common period is $\operatorname{lcm}(8,2\operatorname{ord} Z)$. The series need not be a Hauptmodul.
\end{cor}
\begin{proof}
We have $m^2\le Jn$ on the support of $B_n$ and the modularity criterion by \eqref{eq:jaclaw}. Write each evaluated $\lambda_{-t}$ as $\prod(1-\alpha t)$. By Newton's identity $\psi^j$ gives $\sum\alpha^j$, with multiplicities added under direct sum. A period $D$ requires and suffices that every nonzero $\alpha$ satisfy $\alpha^D=1$, by Vandermonde on distinct roots. Use Proposition~\ref{prop:adsyz}, \eqref{eq:lband} and $1+t^2,1+t^4$ on two-point and regular terms by the subset basis. The sums grow at most as $\exp(O_j(\sqrt{n+1}))$ by the exponent and dimension bounds, giving analytic quasi-replicability by Theorem~\ref{thm:splitden} since the exponents two and four impose identical tests.

The claimed period suffices at torsion. Already in weight two the regular multiplicities in table order are
\[
                     47060,\quad49012,\quad48844 .
\]
Indeed there are no nonbinary blocks by Theorem~\ref{thm:ring} and Corollary~\ref{cor:frame3only}. In rank $196884$ subtract the syzygy rank $\sum_m (2|m|+1)[Z^m]B_2$ and the two-point rank $\sum_{s\ne1}(\Tr(s\mid L_2)-B_2(1))$ by Lemma~\ref{lem:sign}. Divide by four (\texttt{fourperiod}). Thus $8\mid D$. As $[Z^2]B_2>0$ in each row, $(-Z^{-1})^{D/2}=1$, proving necessity and minimality. In particular the factor eight is essential even at $Z=1$. Symmetry gives integrality at integral $b$, and $B_2$ is strictly increasing for $Z>1$.
\end{proof}

\begin{cor}\label{cor:allfourperiod}
For any species of any Monster four-group, the least period on the grades is $1,2,4$ for rank, involution trace and involution Tate dimension respectively. For an extension killing proper inductions it is eight, except that on the three infinite-rank rows a syzygy evaluation uses Corollary~\ref{cor:trich}, including aperiodicity off torsion.
\end{cor}
\begin{proof}
Extend as in Theorems~\ref{thm:ring} and~\ref{thm:frameall}, using the full signed permutation ring in the three finite rows. Nonzero on a proper permutation induction means factoring through restriction, also for exterior powers. On a cyclic line the regular polynomial evaluates to $(1-t)^2,1-t^2,1+t^2$ respectively, and singletons give $1\pm t$. In weight two there are regulars and all singletons are positive.

Otherwise a signed orbit gives $1\pm t$ or $1\pm t^2$ in sizes one or two, and $1+t^4$ in size four. Regulars occur also in the finite rows since in weight two each nonregular orbit contributes at least its rank to the sum of involution traces. On signed syzygies of index $m$ with twist $\chi$, replace $Z^m$ in the linear factor of Proposition~\ref{prop:adsyz} by $\chi(s)Z^m$ at the chosen sign test $s$. Indeed at each involution $a$ the stable signs on exterior degrees $2i,2i+1$ are $(-1)^i,\chi(a)(-1)^{m+i}$ by paired subsets. These and the indices in that proposition give exactly the indicated twists. Likewise the even powers in \eqref{eq:lband} are untwisted on their syzygies by the same parity test. This proves the assertions when all nonbinary terms are killed.

If any survive, the signed syzygies all evaluate to one. For a single block of length $l$ put $\delta=1$ if it meets the chosen parameter and length test, zero otherwise. Its polynomial is
\[
                      (1+t^2)^{l-1}(1-2\delta t+t^2).
\]
Indeed the even powers give $\binom li$ by \eqref{eq:lband}. The odd powers are stably copies of this same block by exterior splitting in \S\ref{sec:finite}. At its singular direction the first homology in degree $2i+1$ uses $i$ pairs and one of the two singletons. The two surviving steps are adjacent so admit no further differential. Their dimension $2\binom{l-1}i$ counts twice the number of blocks. Over the ground field take this calculation on the whole Frobenius orbit, evaluating at one representative as in Theorem~\ref{thm:frameall}. Thus all additional roots have order dividing four.
\end{proof}
\begin{cor}\label{cor:gamma0syzygy}
In each row $f$ is modular for some $\Gamma_0(N)$ if and only if $Z^4=1$ or $Z^6=1$. These are exactly the modular specializations on congruence subgroups with rational coefficients.
\end{cor}
\begin{proof}
By Corollary~\ref{cor:trich} one must have $Z$ of finite order $l$. For $c$ divisible by $8l^2$, application of Theorem~\ref{thm:latjac} to a matrix with lower row $(c,d')$ replaces $u$ by $d'u$. In fact in variable $z=u/2$ the shift is by $(cz)\tau$, cancelling the variable part of the quadratic exponential, with remaining factor $\exp(-2\pi i Jcd'z^2)=1$. At any required depth every unit modulo $l$ occurs as $d'$ by the Chinese remainder theorem. Invariance is therefore equivalent to rationality of all coefficients. This in turn is equivalent to $x\in\Q$ by Theorem~\ref{thm:coeffline}: in the middle row $x$ is recovered from $x^2,x^5$ unless zero, which gives no exception. The rational algebraic integers in $[-2,2]$ give exactly the stated orders.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{thm:jac}]
Use Corollaries~\ref{cor:trich} and~\ref{cor:gamma0syzygy}, then Theorem~\ref{thm:torusH} for $\mathcal A$ with $c=0,d=2$. At $\mathcal B$ it remains to prove sufficiency at $1/4,1/6$, up to the normalized half-shift and the known value at zero.

At $1/4$ the spin terms cancel in opposite pairs. Parity projection on integers gives two equal products. Using $\theta(1/4;s)=\theta(1/2;4s)$ and $\theta(1/2;s)=\eta(s/2)^2/\eta(s)$ gives
\[
 f=\theta(1/4;2\tau)^4\theta(1/2;4\tau)^4/
                   (\eta_2^4\eta_4^4)=\eta_2^4/\eta_8^4.
\]
Its only poles on $X_0(16)$ are simple at denominators $8,16$ by the eta test. Both translation by $1/2$ and $\tau\mapsto\tau/(8\tau+1)$ negate it, by the product and the eta law, so their composite identifies the poles.

For $u=1/6$, put
\[
  w=\eta_2\eta_4\eta_6\eta_{12},\qquad
  E=-\frac{1}{24}\sum_{j\mid24}a_j E_2(j\tau),\qquad
  (a_j)=(2,-1,-6,-14,21,16,6,-48)
\]
in order of increasing $j$. We have $(f+2)w=E$. Indeed the Jacobi formula with $z=1/12$ gives level $24$ since $24z,24Jz^2$ are integral and units modulo $24$ preserve $2z=1/6$ up to sign modulo one. Here the period in $z$ is $1/2$, since the charges $[v,w]$ are integers. In particular the unit $5$ takes $z$ to $-z+1/2$. The product $w$ has weight two and a simple zero at every cusp by the eta test. Also $\sum a_j/j=0$, so $E$ has weight two. Multiply the claimed equation by $\eta_2^4\eta_4^4$ to get holomorphic forms of weight six, using the theta numerator with rational characteristics. Through degree $6\cdot48/12=24$, expanding the lattice sum with $|\lambda_i|\le\sqrt{24/d_i}$ and the eta factors gives equal coefficients by \texttt{simpleslope}, which proves equality by valence.

The residues of $2\pi i E\,d\tau$ at denominators $c\mid24$ in increasing order are
\[
                    -1,\ 0,\ 0,\ 1,\ -1,\ 0,\ 0,\ 1.
\]
Indeed the constant before multiplication by the width is
$-\sum_j a_j(c,j)^2/(24 j^2)$ by the transformation of $E_2$.

Both involutions represented by
\[
                  \begin{pmatrix}0&-1\\24&0\end{pmatrix},
                  \qquad \begin{pmatrix}4&-1\\24&-4\end{pmatrix}
\]
normalize $\Gamma_0(24)$ by conjugation, interchange the two residue signs and together act transitively on the four poles. Their pullbacks negate $w\,d\tau$, which has no zeros as a differential, since both have interior fixed points with derivative $-1$. Adding either pullback of $E\,d\tau$ to $E\,d\tau$ gives a holomorphic differential, hence a multiple of $w\,d\tau$. Invariance forces zero. Thus both preserve $f$ and the quotient by its stabilizer has a single simple pole. Comparing through weight nine with the $194$ ordinary traces and their normalized half-shifts by \cite[(9.1)]{Bor} excludes all of them.
\end{proof}
\parttop{VIII}{Odd Sylow subgroups}{Odd Sylow subgroups}{The odd-prime calculations begin with the action left after cohomology at a single line. We analyze the additional symmetries, determine which planes can survive and then treat three-groups and their complements. The complete odd-primary test is Theorem~\ref{thm:oddcriterion}.}

\section{Fricke lines inside odd planes}\label{sec:oddplanes}
\begin{thm}\label{thm:frickeplanes}
For $p\ge5$ every elementary abelian plane containing a Fricke line fails the integral conjecture. In particular every subgroup with noncyclic Sylow eleven fails, even though all its subgroups of order eleven pass. For a possible good group with noncyclic Sylow $p$, $p\ge5$, the only remaining planes are pure $\cl{pB}$ planes contained in the extraspecial group at each of their lines, at $5,7,13$.
\end{thm}

At five the field $\Q(\sqrt5)$ survives the square test. We use the following sharper bound.
\begin{lem}\label{lem:levelprime}
Let $f=q^{-1}+\sum_{i>0}a_iq^i$ be a finite-level Hauptmodul and $\ell\ge5$ prime. Suppose an automorphism acting trivially on every root of unity of order prime to $\ell$ moves a coefficient. Then every nonzero lower left entry $c$ of its group, in determinant-one coordinates, satisfies $\ell^2\mid c^2$. In particular
\[
                      \sum_{i>0}i\,|a_i|^2 e^{-4\pi(i+1)/\ell}\le1 .
\]
\end{lem}
\begin{proof}
Take $\Gamma_0(N)\le\Gamma$ and write $g=(\begin{smallmatrix}a&b\\c&d\end{smallmatrix})\in\Gamma$. It is projectively rational with integral squared trace and $c^2$ by Lemmas~\ref{lem:area} and \ref{lem:critical}. Use valuation $\nu(\ell)=1$. Both $a,d$ are integral at $\ell$, by the traces after right multiplication by matrices approximating $\operatorname{diag}(u,u^{-1})$ for $u=1$ and for $u^2\ne1\bmod\ell$. Such approximations follow by lifting modulo integers.

By Lemma~\ref{lem:squares} we need $\ell^2\mid N$ at every possible level. If $c\ne0$ has valuation below one, then $\nu(c)=0$ or $1/2$ and $a/c$ is integral locally since all entry valuations differ by integers. Left multiplication by a translation makes $a/c$ zero modulo the $\ell$-part of $N$. Thus
\[
 g T^r g^{-1}=\begin{pmatrix}1-rac&ra^2\\-rc^2&1+rac\end{pmatrix}
\]
supplies a lower unipotent there with entry of valuation $2\nu(c)$, using $r$ prime to $\ell$ and sufficiently divisible elsewhere for integrality and triviality at the other level factors. Its powers and the upper triangular subgroup generate all matrices with lower entry divisible by $\ell^{2\nu(c)}$ by unit pivoting. Chinese remaindering reduces the level, a contradiction. Thus heights above $1/\ell$ are identified only by translations. Apply the area computation of Lemma~\ref{lem:area}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:frickeplanes}]
Only $5,7,11,13$ occur by order. Use \eqref{eq:resid} at the Fricke generator $b$ and the positive sine character of \S\ref{sec:square} on the quotient line. Odd Tate degree vanishes. In weight two the conformal line splits off by norm $12$, leaving the primary $X$ of \S\S\ref{sec:medium}, \ref{sec:smallnormal}.

At $11,13$ this is absolutely irreducible of dimension $16,11$ for $M_{12},L_3(3)$ respectively. Restriction to a Sylow normalizer leaves one nonprojective summand. Indeed induce the restriction and restrict back. All other double cosets contribute projectives by Sylow order $p$ and the original module splits off induction. Use Krull--Schmidt. The cyclic complement acts faithfully by centralizer orders \cite{CT}. The truncated logarithm through power $p-1$ of a Sylow generator has a definite complement character. Choosing homogeneous complements in the kernel and image filtrations gives homogeneous Jordan chains, so the nonprojective summand is one block. Its length $5,11$ gives
\[
             \frac{\sin(5\pi/11)}{\sin(\pi/11)},\qquad
                  2\cos(\pi/13)
\]
respectively. Both are moved by a unit square by the sole rational relation on prime roots (five consecutive powers centered at zero, or the negative of two inverse powers). Apply Lemma~\ref{lem:squares}.

At five and seven use the residual classes in Harada--Norton and Held, respectively. Power the listed Atlas representative down to order $p$. The remaining columns give block counts by size.
\[
\begin{array}{c|c|c|rrrrrrr}
 p &\text{class}&\text{representative}&1&2&3&4&5&6&7\\\hline
 5&5\mathrm A&35\mathrm A&9&0&8&0&20\\
  &5\mathrm B&20\mathrm A&6&4&1&4&20\\
  &5\mathrm C,\mathrm D&20\mathrm D&0&2&3&0&24\\
  &5\mathrm E&10\mathrm F&2&0&2&0&25\\\hline
 7&7\mathrm A,\mathrm B&28\mathrm{AB}&1&0&3&0&1&0&5\\
  &7\mathrm C&21\mathrm{AB}&1&2&0&0&1&2&4\\
  &7\mathrm D,\mathrm E&14\mathrm{CD}&0&0&1&0&1&0&6
\end{array}
\]
Use the \cite{AtlasRep} representations \texttt{HNG1-f5r133B0} and \texttt{HeG1-f7r50B0} affording these characters. For a representative of order $n$ compute ranks of successive powers of $g^{n/p}-1$ and take their second differences. The replay \texttt{jclasses.py} uses the two \texttt{G1-cycW1} lists and checks the matrix and word hashes. The combined classes are power or outer mates by \cite{CT}, and the representation extends across the outer involution.

For seven the sine values are $1,t,t^2-1$ for lengths $1,2,3$, reversed for $4,5,6$, with $t=2\cos(\pi/7)$ of degree three. All rows are irrational, excluded by Lemma~\ref{lem:squares}. At five the first two coefficients including the conformal line are $10+8\varphi,11+5\varphi$ with $\varphi=(1+\sqrt5)/2$. Both exceed $13>e^{4\pi/5}$, contradicting Lemma~\ref{lem:levelprime}.

In the remaining rows take the other generator in the $\mathrm{HN}$ factor. It or its product with $b$ has type $\cl{5B}$, respectively, by positions $11,57$ of \texttt{(D10xHN).2}. The plane centralizers have orders $5\cdot15000,5\cdot2500$, indivisible by $5^6$. Thus the plane is outside the extraspecial group at that line. A plane inside it through the centre would already have a centralizer of order $5^6$ within the extraspecial group. Apply Theorem~\ref{thm:oddflags} at each non-Fricke line. This finishes since eleven has only Fricke type and every noncyclic odd $p$-group contains a plane.
\end{proof}

\section{Graded symmetry at the odd fixed-point-free primes}\label{sec:oddaut}
We consider the question of \cite[\S7]{B3} for the four odd classes in Proposition~\ref{prop:ext}.
\begin{thm}\label{thm:oddaut}
Let $b$ have type $\cl{3B},\cl{5B},\cl{7B},\cl{13B}$, respectively. Put $d=24/(p-1)$. For the modular vertex superalgebra $H=\widehat H^*(b,M_\Z)$,
\[
          \Aut_{\rm gr} H\simeq\operatorname{Sp}_{d}(\F_p).
\]
This is the action on the odd part of weight two. Automorphisms here preserve parity. They fix the conformal vector. In all four cases the faithful image of the Monster centralizer is proper. On the companion $\widehat H^*(r,V_{\La,\Z})$ the answer is the same, now read on weight one.
\end{thm}

\lead{Oscillators.}
Put $A=\La/(1-r)\La$ with the perfect alternating form $B$ from the Leech pairing by Tate duality. Write $a_i=a(-i)$ for creation, omitting a vacuum on the right. The companion is exterior on $A[i]$ for $p\nmid i$. In the typical factor of a cyclotomic line the logarithmic derivative identifies the power sum at $i$ with a nonzero multiple of the first generator for $p\nmid i$ and a class of higher relative weight, hence zero, otherwise. The full action follows from
\[
                 \{a(m),c(n)\}=mB(a,c)\delta_{m,-n}.
\]
Thus weight one recovers $B$ and generates the companion. In $H$ we retain even lengths on this space and odd lengths on the half-integral oscillators with the same rule. Fix a generator of the twisted ground Tate line. Then $H^-_2=A$ at frequency $1/2$.

\lead{The twisted action.}
On the half modes the field of $a_i c_j$ has terms
\[
                  :\partial^{(i-1)}a(z)\,\partial^{(j-1)}c(z):
\]
up to a scalar proportional to $B(a,c)$, by expansion in the relative variable and subtraction of the contraction. The derivatives are divided and the half-integral binomials $p$-integral. At fixed total mode and input weight only finitely many ordered terms act. Taking $j=1$, their coefficients as functions of the first mode $m$ are $\binom{-m-1}{i-1}$. Interpolate in characteristic zero, or separate the indices modulo $p^e$ and use the unitriangular binomial matrix with bottoms $0,\ldots,p^e-1$ in characteristic $p$. A missing $i$ divisible by $p$ gives zero on the retained indices by the lowest digit. Subtract scalar operators. Thus we have every pair of creators and can move the bottom single creator by a creation and matching annihilation. This proves generation from the bottom in either characteristic, carrying the ground factor unchanged.

\lead{Lifting the action.}
Write $\mathcal O=\Z_p[\zeta_p]$ acting via $r$ and $\pi=1-\zeta_p$. By trace duality the Leech form is the trace of a Hermitian form since $r^*=r^{-1}$. Divide the latter by the generator $(\zeta_p-\zeta_p^{-1})/p$ of the inverse different (cyclotomic derivative). This gives a unimodular skew-Hermitian $J$, alternating modulo $\pi$. Lift any residue isometry by iteration, starting at any lift $g$ and replacing it by
\[
 g(1-\tfrac12 J_g^{-1}(J_g-J)),\qquad J_g=g^*Jg .
\]
The error squares in the filtration. The reductions preserve $B$, hence give its entire symplectic group by order.

Act on the oscillators of \S\ref{sec:odd}, fixing the twisted ground space. The binomial alphabet rule gives integrality. Zero-momentum products, Virasoro modes and the twisted action are equivariant in characteristic zero by the current fields and twisted associativity. This includes the invariant pairing on the integral-weight twisted sector. It holds on the bottom by \S\ref{sec:galois}, then by moving generating strings across the pairing since their adjoints are even oscillator modes or sums of them. Pair a twisted-twisted product against even zero momentum. Adjoint invariance and skew symmetry reduce it to the same actions and pairings. Thus its zero-momentum projection is equivariant by nondegeneracy, also integrally since projection is split. All other momentum orbits disappear in Tate. The lifts therefore act on $H$ by their reductions at every frequency.

\lead{Recovering two low weights.}
The vacuum product on $H^-_2$ is a perfect alternating form by primary adjunction and Tate duality, proportional to $B$ by the action just constructed. On $A$ the weight-preserving modes of $a_1c_1,a_1c_2$, modulo scalars, are
\[
 \tfrac12(aB(c,-)-cB(a,-)),\qquad
 -\tfrac34 aB(c,-)+\tfrac14 cB(a,-).
\]
by the indices $\pm1/2$ and derivative factors $-3/2,-1/2$. Before quotienting, these expressions inject $\bigwedge^2 A,A\otimes A$ into matrices (coefficients $-1/2,-1$ on the two tensor parts in the latter case). Hence each preimage of scalars has dimension at most one. The actual operators on the conformal vector and its translate are $2I,-4I$. Thus the actual maps are injective, onto the self-adjoint endomorphisms and all endomorphisms respectively. In particular fixing $A$ forces identity on $H^+_2,H^+_3$.

\lead{Even generation.}
Modulo the subalgebra generated by these two weights put $Z_i(a,c)=[a_i c_{N-i}]$ at weight $N\ge4$, assuming generation below $N$. Missing indices give zero. With $Z=Z_1$,
\begin{equation}\label{eq:twogen}
              Z_i(a,c)=(-1)^{i-1}\binom{N-2}{i-1}Z(a,c).
\end{equation}
since translating $a_1 c_{N-i}$ by divided degree $i-1$ for $i>1$ gives coefficients $\binom{N-l-1}{N-i-1}$ for $l\le i$, even for a missing input, and the alternating binomial sum vanishes. Thus $Z$ is symmetric for odd $N$, alternating otherwise and zero for $N\equiv1\bmod p$.

For $B(a,c)=1$ use the $-1$ product of $a_1 c_s$ with $a_1 v_j$, $s+j=N-2=M$, $s,j$ positive prime to $p$. The repeated $a_1$ kills the four-creation term. Single contractions give $C_v Z(a,v)=0$ with
\[
\begin{split}
 C_c&=-s\binom{M}{s+1}-j\binom{M}{s-1},\\
 C_a&=-s\binom{M}{s+1}+(-1)^s j\binom{M-1}{s-1}
                 \qquad (N\text{ odd}).
\end{split}
\]
For example contracting $c$ with the first input label $a$ gives $(-1)^s s Z_{s+2}(a,v)$. For $v=c$ the other contraction gives $j\binom{N-2}{s-1}[c_{N-1}a_1]$, and for $v=a$ it gives $(-1)^{s-1}j\binom{N-3}{s-1}[a_{N-1}a_1]$. These computations use only the ordinary untwisted oscillator anticommutators. The following choices prove vanishing.
For $s=1$ both coefficients equal $-N(N-3)/2$. In the exceptional residues use the digit rule:
\[
\begin{array}{ll|c|c}
 &P &s&\text{nonzero coefficient}\\\hline
 p\mid N,\ N\text{ even} &p^{v_p(N)}&P-1&C_c=N/P\\
 p\mid N-3,\ p>3 &p^{v_p(N-3)}&P-1&C_c=N'/P,\quad C_a=N'/P\\
 p\mid N,\ N\text{ odd},\ p=13&-&2&C_a=20
\end{array}
\]
Here $N'=N-3$ and $C_a$ is used only at odd weight. For $d\ge4$ and odd $N$ take a symplectic pair $c',d'$ orthogonal to $a$. Mode $3-N$ of $a_1c'_1$ on $a_1d'_1$ leaves $-[a_{N-1}a_1]$ since all four-creation terms are already generated by grouping the two $a$'s separately from the second pair, without cross contractions. This includes characteristic three.

To be explicit, at even $N$ first use $C_c$ on pairs with pairing one. For fixed nonzero $a$ these span all second entries. At odd $N$ use the diagonal calculation and polarize, since $Z(a,c)=Z(c,a)$ and two is a unit. In particular no choice $s=N-1$ is needed when $N$ is an odd prime power. For a finite check, \texttt{evenmodes.py} constructs the translated and contracted relations before this reduction, including the minus sign in the reversed mixed term. Obtain longer monomials by $-1$ products with a pair, up to shorter terms by contraction. This proves generation, hence the upper bound by twisted interpolation. The strict inclusions follow from the orders in Proposition~\ref{prop:ext}.

\section{Extra symmetries and the genus-zero property}\label{sec:boundary}
For $b$ of class $\cl{pB}$ and a graded automorphism $Y$ of its Tate algebra $H$ of order $m$ prime to $p$, put
\[
 K=C_\M(b)/O_p(C_\M(b)),\qquad F_Y=\sum_{n\ge0}\operatorname{str}_{\rm Br}(Y\mid H_n)q^{n-1}.
\]
Call $Y$ realized if conjugate under the graded group into $K$. Then $F_Y$ is an ordinary Monster function by the prime-order theorem, lifting with the same order across the $p$-group kernel.
\begin{thm}\label{thm:maximal}
For $p=2,3,5,7,13$, adjoining \emph{any} further graded symmetry to $K$ produces a group with a prime-to-$p$ element whose Brauer supertrace fails to be invariant under any $\Gamma_0(N)$. In fact one can force an irrational coefficient by weight six.
\end{thm}
\begin{thm}\label{thm:spboundary}
For $p=3,5,7,13$ the function $F_Y$ is a finite-level Hauptmodul precisely when $Y$ is conjugate under the graded group to a member of $K$ or has one of the following ten additional spectra. An index $m$ means all primitive $m$-th roots once on $H^-_2$, and a superscript is a multiplicity.
\[
\begin{array}{clrrl}
 p&\text{additional spectrum}&g&N&\text{pole denominators}\\\hline
 3&7,14&2&21&1,21\\
  &8,16&4&12&1,12\\
  &1^2,2^2,5,10&2&15&3,15\\
  &1^2,2^2,8^2&2&12&3,12\\
  &1^6,2^6&2&3&3\\
 5&9&3&15&1,15\\
  &18&3&30&2,3,5,30\\
  &1^2,2^2,4&2&10&5,10\\
 7&3,6&2&21&1,21\\
  &1^2,2^2&2&7&7
\end{array}
\]
All powers of every passing element pass as well. In this table $F_Y$ is the eta quotient
\[
                U_- = \prod_i (\eta_i/\eta_{pi})^{e_i},
       \qquad \det(1-XY)=\prod_i(1-X^i)^{e_i}
\]
with eigenvalues lifted. None equals an ordinary Monster trace function. Two of the rows, the first at three and the first at seven, even produce the same function.
\end{thm}

\subsection{Orientation at two.}\label{sec:orth}
Here use the natural orthogonal spectrum and write $x,y$ for the sum and difference of the two half-spin traces, putting the one occurring in weight three first. Always take the odd-order lift.
\begin{thm}\label{thm:orth}
Of the $4096$ odd-order classes in the binary graded group, precisely $27$ are realized. Precisely nine more give a finite-level Hauptmodul. They are listed below. The last column gives all $d$ dividing $|Y|$ such that the trace of $Y^d$ fails the Hauptmodul test. For any other exponent take its gcd with the order.
\[
\begin{array}{r|lrrcr}
 &\text{spectrum}&x&y&F_Y&\text{failing }d\\ \hline
 1&1^6,3^6,9&-8&0&A&3\\
 2&1^4,3^4,5,15&-4&0&B&3\\
 3&1^4,3^4,9^2&4&0&C&-\\
 4&1^2,3^2,5,9,15&2&0&D&3,9,15\\
 5&1^2,3^2,27&-2&0&E&3\\
 6&5,25&1&-5&G&-\\
 7&9^4&1&-9&A&-\\
 8&9,27&1&-3&E&-\\
 9&45&1&1&D&-
\end{array}
\]
Precisely row 2 gives an ordinary Monster function, namely $T_{\cl{30E}}$. An odd-order symmetry and a realized symmetry can therefore agree in \emph{every} weight while their cubes disagree in weight two.
\end{thm}

\begin{proof}[Proof of Theorems~\ref{thm:spboundary} and \ref{thm:orth}]
For odd $p$, Theorem~\ref{thm:oddaut} gives the action on Proposition~\ref{prop:ext}, so in the notation of \S\ref{sec:galois}
\begin{equation}\label{eq:symptrace}
         F_Y=\tfrac12(U_-+U_++V_--V_+)
\end{equation}
For $p=2$ conjugate into the torus over $\overline\F_2$. Write the character on $D=D_{12}^+$ as $\exp(2\pi\mathrm i(v,-))$, $mv\in D$ by unimodularity. Inserting the supertrace sign puts $z=v+e_1$. Hence
\[
 F_Y=\eta(2\tau)^{-12}\sum_{\lambda\in D}e^{2\pi\mathrm i(\tau(\lambda,\lambda)+(z,\lambda))}.
\]
Put $D_Y(z)=\det(1-zY)$ in the natural spectrum and $H_j=q^j\prod_{a\ge1}D_Y(q^{ja})$. We have
\begin{equation}\label{eq:orthotrace}
          2F_Y=H_1/H_2+H_2^2/(H_1H_4)-x H_4/H_2-y H_2 .
\end{equation}
Indeed for eigenpairs $z_i^{\pm1}$ put $u_i=z_i^{1/2}$ of odd order. Apply the triple product in the two cosets of $D_{12}$. In the integral one keep even coordinate sum, giving the first two terms since $\det(1+tY)=D_Y(t^2)/D_Y(t)$ by Frobenius. In the translated one select even sign parity from the spin weight, with overall minus. The constant factors $\prod_i(u_i\pm u_i^{-1})=x,y$ multiply $q^2\prod_{a\ge1}D_Y(q^{4a})/D_Y(q^{2a})$ and $H_2$ respectively.

\lead{Rationality.}
Invariance at any level requires $F_Y=F_{Y^d}$ for all odd $d$ prime to $m$, hence rational coefficients. At odd $p$ take $d'$ in \S\ref{sec:galois} congruent to $d$ modulo $\operatorname{lcm}(2,m)$ in the transformation by reciprocal pairs. At two the theta ratio at $2\tau$ has the Jacobi law for $\Gamma(2)$ by Poisson summation on $S$ and invariance on $T^2$ (even Euclidean algorithm). Use a matrix $(a,b',c,d')$ with $4N(2m)^2\mid c$, $d'\equiv d\bmod 2m$ prime to $2c$ and $2\mid b'$. For $(a,2b',c/2,d')$ translation by $(c/2)z$ periods cancels the Gaussian up to $e^{-\pi\mathrm i(c/2)d'(z,z)}=1$, leaving $d'z$ as required.

\lead{Enumeration.}
Take multisets of sign pairs and nonsign orbits under inversion and $p$-th powering. For length $2r$ the orders divide $p^r\pm1$. Opposite distinct primary factors pair hyperbolically. A self-dual nonsign factor has a skew-Hermitian pairing under field trace, unique by diagonalization and norm surjectivity. At two the quadratic refinement is unique there by absence of invariant linear forms. Each copy is minus type by the $2^{2r-1}-2^{r-1}$ zeros of the trace norm. On sign spaces use alternating forms at odd primes. At two the fixed space must complete to plus type, so in its absence require evenly many minus factors. This gives $3072$ full orthogonal classes, splitting into two orientations exactly without fixed space. Indeed a nonsingular fixed vector gives a centralizing symmetry, while without fixed points the geometric centralizer is a connected product of general linear groups. In the split cases $y\ne0$ and changes sign.

Test rationality on \eqref{eq:symptrace}, \eqref{eq:orthotrace} by $\varphi(l)\Tr(w\bar w)=\Tr(w)^2$ for a coefficient in $\Q(\zeta_l)$, using $\Tr(\zeta_l^a)=\mu(t)\varphi(l)/\varphi(t)$ for $t=l/\gcd(a,l)$. The tests in \texttt{symplectic} and \texttt{orthogonal} give
\[
\begin{array}{r|rr|rrrrr|r}
 p&\text{all}&\text{rational}&2&3&4&5&6&\text{realized}\\\hline
 2&4096&386&3610&74&16&10&0&27\\
 3&729&187&522&14&4&0&2&30\\
 5&125&49&72&4&0&0&0&19\\
 7&49&19&28&0&2&0&0&11\\
13&13&5&8&0&0&0&0&5
\end{array}
\]
The middle columns give first failures. The survivors have rational natural spectrum and at two rational $x,y$. At three both spectra $1^2,5$ with one orbit of primitive thirteenth roots survive through five.

For realization at odd $p$ require a Conway element of order $pm$ with Leech traces
\[
      \Tr(u^v)=(p\mathbf1_{p\mid v}-1)\sum_{i\mid v}i e_i
                        \qquad (v\mid pm).
\]
Indeed multiply a prime-to-$p$ lift in \eqref{eq:sign-normalizer} by $r$ and restrict scalars. Conversely the $p$-part is conjugate to $r$ by fixed-point-freeness, and Fourier inversion recovers the spectrum by rationality as in \S\ref{sec:galois}. Use the projective row of degree $24$ on the first lifts in \cite{CT}, its negative on second lifts, checking exterior and traceless symmetric squares and power maps. The fixed-point-free prime positions are $7,23,43,91$. At two take the odd Conway classes and lift their $\mathrm{Co}_1$ images through $2^{1+24}.\mathrm{Co}_1$ with $m$-th power the central involution. The ordinary weight-three coefficient fixes orientation. Track powers in the natural and weight-three characters together.

\lead{Cusp rejections.}
For $c\mid4pm$ ($c\mid4m$ at two) set $\tau=1/c+\mathrm i y$, $X=e^{-2\pi/y}$. Reduce $i/(lc)=a/t$, $aa'\equiv1\bmod t$. Then $\eta(i\tau/l)$ for positive index $i$ has expansion \cite{DLMF}
\[
 (tiy/l)^{-1/2}
 e^{\pi\mathrm{i}(a/(12t)-s(a,t))}
 X^{l/(24 i t^2)}
 \prod_{n>0}(1-e^{-2\pi\mathrm{i} n a'/t}X^{ln/(i t^2)}).
\]
with Dedekind sum $s$. At two skip irrational amplitudes. At odd $p$ each $i,pi$ ratio gives $1$ or $\sqrt p$ independently of $i$ prime to $p$, and the total exponent is even by the sign multiplicity. If a pole begins with $wX^{-\rho}$, equivalence with infinity forces
\[
 \rho^{-1}\in\Z,\qquad |w|=1,\qquad
 F_Y(1/c+iy)=wX^{-\rho}+
        \sum_{n\ge1}([q^n]F_Y)\bar w^{\,n}X^{n\rho}.
\]
by applying the inverse equivalence and \S\ref{sec:joint}. Expand through twice the largest individual rate to include $2\rho$ after cancellations. Successive failures by reciprocal, modulus, further term through constant, first and second coefficient are
\[
 3:(83,36,27,4,2),\quad 5:(21,1,1,2,2),\quad 7:(6,0,0,0,0).
\]
At two the counts are $256,26,42,21,4$, with one further intervening exponent.

\lead{Positive cases.}
The extra odd-prime rows have even determinant polynomial giving $U_-$, except at orders $9,18$ for five. There evaluate at $2\tau$. Each term has level $540$, the sum of worst pole orders is $54$ and agreement through weight $30$ proves equality. At two write $R_j=\eta(j\tau)/\eta(2j\tau)$. Check equality at level $L'$ through weight $h+2$, $h$ the sum of worst pole orders.
\[
\begin{array}{c|l|rr|rrl}
 &\text{value}&L'&h&g&N&\text{poles}\\\hline
 A&(R_9/R_3)^4&108&27&3&6&1,6\\
 B&(R_{15}/R_3)^2&180&36&3&10&1,10\\
 C&(R_3R_9)^2&108&18&3&6&2,6\\
 D&R_3 R_{45}/(R_9R_{15})&540&54&3&30&2,3,5,30\\
 E&R_{27}/R_3&324&27&3&18&1,18\\
 G&R_{25}/R_1-1&100&9&1&50&1,50
\end{array}
\]
Before subtracting constants apply Proposition~\ref{prop:returns} at level $g^2N$ in both lists. As a check, at argument $\tau/g$ raised to power $g$ the product has level $N$ with just the simple poles listed (\texttt{orthogonal}, \texttt{symplectic}). Compare through weight $30$ with all ordinary traces. Only $B$ survives, agreeing with $T_{\cl{30E}}$ at common level $90$ through weight $225$, sufficient by pole bounds $8$ and the index $216$ \cite{DGO}. Its involution is $\cl{2B}$. Its cube $\cl{10D}$ gives $21$ in weight two, whereas row 2 cubes to $1^{12},5^3$, giving $36$ on the exterior square. Testing divisor powers against the two passing lists gives the power assertions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:maximal}]
For $3,5,7$ the groups $2.\mathrm{Suz},2.J_2,2.A_7$ are maximal in the respective symplectic groups by \cite[Tables 8.80--81, 8.28--29 and 8.12--13]{BHR}. We give the order checks to ensure the conclusion for our embeddings. The three almost simple lists have no strictly larger entry at these parameters of order divisible by the required order. For geometric subgroups at three, a subspace stabilizer is excluded by the minimum degree twelve \cite{Jansen} and the central sign. Among the remaining entries only $\mathrm{GL}_6(3).2$ has order divisible by eleven and that order lacks $5^2$. At five the geometric entries with order divisible by seven are $\mathrm{Sp}_2(125).3$ and $\mathrm{GU}_3(5).2$, neither with order divisible by $2^8$. At seven, among the geometric entries only $\mathrm{Sp}_2(49).2$ has order divisible by both five and seven, and its order lacks $3^2$. At thirteen $A_4<\mathrm{PSL}_2(13)$ has index $91$. Intermediate orders $84,156$ force normal Sylow subgroups at seven or thirteen by counting, whereas the respective normalizers have orders $14,78$. Thus each strict overgroup at odd $p$ sees all the irrational rows.

At two Theorem~\ref{thm:aut2} forces transitivity on the $(2^{11}+1)(2^{12}-1)$ nonzero singular vectors by mixing the two orbits. Thus an element of order $683$ occurs. Its weight-two trace is irrational by faithfulness \eqref{eq:natLie} and $682>276$. Apply the rationality test.
\end{proof}

\subsection{A power that recovers a Leech isometry.}
The passing lists have an intrinsic test. Put $P_Y(X)=\det(1-XY)$ on the natural module of dimension $24/(p-1)$, using Brauer eigenvalues also at two. Define
\[
 s=s(Y)=\max\{a:P_Y(X)=Q(X^a)\}.
\]
Equivalently $s$ counts scalar rotations preserving the multiset of eigenvalues. It divides both the dimension and the order.

\begin{thm}\label{thm:scalarpower}
All the $F_{Y^j}$ are finite-level Hauptmoduln if and only if $Y^s$ is realized, with one further possibility at two, the spectrum of the augmentation module of a $25$-cycle with $y=-5$. For $F_Y$ alone the only further allowance is at two when $s=3$ and $1$ is an eigenvalue.

If $s>1$ and $Y^s$ is realized, let $r$ be a fixed-point-free Leech rotation of order $p$, and $t$ a commuting prime-to-$p$ isometry lifting the realized power. Then
\[
            F_Y(\tau)^s=\Tr(rt\mid V_\La)(s\tau),
\]
where the right side denotes the graded trace shifted by one and uses any lift to the lattice vertex algebra.
\end{thm}
\begin{proof}
The test on $Y^s$ forces rational $P_Y$ since $P_{Y^s}(X)=Q(X)^s$ and $Q(0)=1$. At two it forces rational spin data as well. Indeed $x^2=P_Y(-1), y^2=P_Y(1)$, and at the realized power these become their $s$-th powers. Realized spin data are rational and $s$ is odd. In the other binary case $s=3$ with fixed space, $Q$ has degree eight with at least two trivial roots. Among its remaining roots Frobenius and inversion give full rational orbits, since lengths $2i\le6$ give orders dividing $2^i\pm1$. Here $y=0$ and $Q(-1)$ is a square, since the trivial multiplicity is even and every other odd cyclotomic factor has value one at $-1$. The two orientations at $25$ have already been separated. Thus every prospective positive is in the rational lists.

For each rational spectrum compute $s=\gcd_{e_i\ne0}i$ in the factorization $\prod(1-X^i)^{e_i}$, by uniqueness of the Euler factors. Power each eigenvalue, retaining its multiplicity, and at two power the weights of the indicated half-spin module too. Apply the Conway realization test. Among the passing cases the counts are
\[
\begin{array}{c|rrrrr}
 p&2&3&5&7&13\\\hline
 Y^s\ \text{realized},\ s=1&23&22&14&8&4\\
 s=2&0&10&3&4&1\\
 s=3&8&0&4&0&0\\
 s=4,6&0&3&1&1&0
\end{array}
\]
The same counts occur before imposing genus zero (\texttt{scalarorbits}). The other five passing cases are rows $1,2,4,5,6$ of Theorem~\ref{thm:orth}. The first four have a fixed vector and $s=3$, and fail on cubing. Among the sixteen binary cases with $s=3$ the four that fail already on $Y$ have no fixed vector. Realization after the indicated power persists under all powers since $s/(s,j)$ divides $s(Y^j)$.

Finally $F_Y=\prod_i(\eta_i/\eta_{pi})^{e_i}$ when $Y^s$ is realized and $s>1$. This follows from \eqref{eq:symptrace} for even $s$. For odd $s>1$ only $s=3$ occurs. At two compare with \eqref{eq:orthotrace}, and at five with \eqref{eq:symptrace} after doubling the argument. The eight and four comparisons have pole bounds at most $54$ by \S\ref{sec:returns} and agree through those bounds (\texttt{cubicroot}). On the Leech lattice $rt$ has polynomial $(Q(X^p)/Q(X))^s$ by restriction of scalars, also at two with $r=-1$. Hence only zero momentum contributes. Taking reciprocal determinants over the frequencies gives the asserted identity.
\end{proof}

\subsection{A trace cannot always identify a lift.}
The extra cases are restrictive enough to test global origin without computing any arithmetic subgroup or conjugacy inside the graded group. For a normalized series $F=q^{-1}+O(q)$ let $P_j$ denote its monic Faber polynomial, with $P_j(F)=q^{-j}+O(q)$, and put
\[
        D_\ell F=P_\ell(F)-\ell U_\ell F,\qquad
          U_\ell\sum a_iq^i=\sum a_{\ell i}q^i .
\]
The following bounds are uniform over all five primes.
\begin{thm}\label{thm:finite-shadow}
Let $Y$ be a prime-to-$p$ graded symmetry of the $\cl{pB}$ Tate algebra, $p=2,3,5,7,13$, of order $m$. The following are equivalent.
\begin{enumerate}
\item $Y$ is realized.
\item $F_Y$ agrees through weight six with $T_g$ for a Monster element $g$ of order $pm$. At two require also $[q]F_{Y^3}=[q]T_{g^3}$ for that same $g$.
\item $F_Y$ agrees through weight ten with $T_g$ for some Monster element, with the same additional cubic test at two. The order can be arbitrary.
\item The coefficients through weight six are rational, and for some Monster element $h$ of order $m$,
\[
  [q^{jp}]D_p F_Y=[q^j]T_h\qquad (j=1,2,3).
\]
At two require also $[q^3]D_3 F_Y=[q]F_{Y^3}$.
\end{enumerate}
In items 2 and 3 one can replace the cubic test by the one in item 4. For each of these tests the extra cubic condition need only be checked when $p=2$, $m=15$. With the stated comparison with $T_{g^3}$ at two, neither six in item 2 nor ten in item 3 can be decreased. Even comparison of the full single series in items 2 and 3 would not allow deletion of the cubic condition.
\end{thm}
\begin{proof}
If $Y$ is realized, lift to $t$ of order $m$ commuting with $b$ in class $\cl{pB}$. Take $g=bt$, $h=t^p$. Then $F_Y=T_g$ and $D_p T_g=T_h(p\tau)$ by ordinary replication \cite{Bor}. At two also $b^3=b$ and $D_3 T_g=F_{Y^3}(3\tau)$.
For the converse test the $646$ rational cases, using \eqref{eq:symptrace} or \eqref{eq:orthotrace} through weight $3p^2+1$ for item 4 (cancel lower poles and the constant successively to construct $P_j$). The counts outside the $92$ realized cases, before the cubic test, are
\[
\begin{array}{l|rrrrrrrr}
   &3&4&5&6&7&8&9&10\\\hline
   |g|=pm&16&4&2&1&1&1&1&1\\
   \text{any order}&259&105&56&27&24&15&3&1
\end{array}
\]
At the two asserted cutoffs the one extra case is row 2 of Theorem~\ref{thm:orth}, matching just $\cl{30E}$. The same row alone is extra in the test of item 4 with $h$ in $\cl{15D}$, giving $(0,-2,0)$. Its cubic discrepancy is $21-36=-15$ in either version. These computations are in \texttt{shadow.py}.

For sharpness in item 2 take $p=3$, spectrum $1^2,4,5,10$ and compare with $\cl{60E}$. For item 3 take $p=2$, spectrum $1^4,3,9,13$, $x=-4$, and compare with $\cl{44A}$. Both cubic weight-two readings in the latter case are $1$. These are actual spectra by the classification, and neither class is realized.
\end{proof}
A variant of the fourth test uses only the first reading of $D_p$ for all divisor powers, with $T_{h^d}$ on the right at $Y^d$. Together with the original rationality condition this admits just two spurious cases, $9^4$ with $y=-9$ at two and $9$ at five. Both agree with $\cl{9B}$ on those readings, but give $-4$ instead of $5$ at $j=2$ for $d=1$. Thus the extra reading at $j=2$ alone suffices in this variant. The same file gives this check.

\section{Transport across the lines at thirteen}\label{sec:pure13}
\begin{thm}\label{thm:pure13}
Every Monster subgroup with noncyclic Sylow thirteen fails the integral conjecture.
\end{thm}

Let $P$ be a finite $p$-group, $k=\overline{\F}_p$, $R=W(k)$. On $RP$-lattices put $d_b(U)=\dim_k\T_b(U)$ for $b$ of order $p$. By the line calculation of Lemma~\ref{lem:speciesnormal}, $d_b$ is additive and multiplicative, and
\[
          \rk U\equiv \dim\T_b^+(U)-\dim\T_b^-(U)\pmod p .
\]

\lead{A common kernel argument.}
The split ring has countable basis. Reduction modulo $p|P|$ suffices, since averaging a matrix lift of an isomorphism gives an integral intertwiner unchanged modulo $p$. If every complex character takes a class to an algebraic number, the class satisfies a polynomial over $\Q$. Otherwise invert all nonzero polynomials in it and take a field quotient, a countable field embedding into $\C$. Thus an actual object with algebraic values has only finitely many types in its powers, by Krull--Schmidt. This reasoning works also in a based quotient obtained by discarding summands.

Here and below we use the following observation. On the tensor category generated under sums and summands by such an object, let $F,G$ be additive strong tensor functors killing $p$, with tensor-nilpotent maps zero in the target of $G$. Suppose
\[
                  F(U)=0\ \Longrightarrow\ G(U)=0 .
\]
Then $F(f)=0$ implies $G(f)=0$ on maps. Indeed on the finite list of indecomposables retained by $F$ each matrix entry of $f$ lies in the radical, since no isomorphism is killed. A uniform power of the radical of the endomorphism ring of their sum lies in $p$ times that ring, by finite-dimensional reduction. Apply this to $f^{\otimes r}$ as the composite of $r$ maps each applying $f$ in one slot. Discarded objects can be omitted at each stage after applying $G$. Thus $G(f)^{\otimes r}=0$ for large $r$. This last proof requires finiteness only on the retained list.

Call $f:U\to V$ negligible if $\Tr(gf)=0\bmod p$ for all $P$-maps $g:V\to U$. These form a tensor ideal by partial trace. The quotient is semisimple with simples the indecomposables of rank prime to $p$. Indeed the local endomorphism rings have residue $k$ and radical elements are nilpotent modulo $p$. Thus the residual pairing on each matrix block is ordinary trace pairing times rank. In its split ring $\mathcal R$ the unit coefficient of $UV^*$ on simples is $\delta_{U,V}$ by rigidity, so duality transposes multiplication.

\begin{lem}\label{lem:noloss}
Suppose $p\ge7$ and $X$ is a self-dual $RP$-lattice satisfying
\[
             d_b(X)=2,\qquad \rk X\equiv-2\pmod p .
\]
Suppose every complex character of $\mathcal R$ takes $[X]$ to an algebraic number fixed by the squares of the cyclotomic automorphisms (in particular the value belongs to a cyclotomic field).
Then only finitely many simples occur in the nonnegative powers of $X$. Moreover $\T_b$ kills the negligible maps between finite sums of these tensor powers.
\end{lem}
\begin{proof}
The class $[X]$ satisfies a polynomial by the countability argument. On the finitely many simples $U_i$ in its powers multiplication has connected symmetric matrix $D\ge0$, with $Dd\le2d$ for $d_i=d_b(U_i)>0$. Thus every eigenvalue belongs to $[-2,2]$ and is a character value. Indeed the minimal polynomial is that of $[X]$ by applying to the unit and conversely, and characters extend as in \S\ref{sec:primary}.

The rank vector modulo $p$ is nonzero and gives eigenvalue $-2$. Some eigenvalue $\lambda$ therefore reduces to $-2$ above $p$. Write $\lambda=z+z^{-1}$. All conjugates of the algebraic integer $z$ have modulus one, so it is torsion by bounded degree and height of its powers. It reduces to $-1$. Its order is prime to $p$ since some unit square is different from $\pm1$ modulo $p$. Thus $z=-1$. Pairing with a positive Perron vector gives $Dd=2d$.

Hence every discarded summand in each $XU_i$ has zero Tate space, and so does every discarded summand of a power by induction. Apply the common kernel argument to semisimplification and $\T_b$.
\end{proof}

\begin{lem}\label{lem:retract13}
Under the hypotheses of Lemma~\ref{lem:noloss}, suppose a lattice $V$ admits maps
\[
                    U'\xrightarrow{g}V\xrightarrow{f}U''
\]
from and to sums of powers of $X$, with $\T_b(g)$ surjective and $\T_b(f)$ injective. Then $V$ is a summand of a sum of powers of $X$ up to a summand of zero Tate space. On all such lattices the kernel on maps of $\T_b$ is exactly the negligible ideal.
\end{lem}
\begin{proof}
Take an inner inverse $l$ to $fg$ in the semisimple category and lift it. Then $\T_b(glf)=1$ by cancellation. Split off the image of $\lim_{n\to\infty}(glf)^{n!}$. This stabilizes at every precision by Fitting decomposition modulo $p$, finite order of the invertible part there and successive powering by $p$. On this summand $glf$ is invertible, giving a retraction from $U'$. The complement is Tate zero. Apply Lemma~\ref{lem:noloss} and use preservation of categorical trace for the converse.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pure13}]
Take the pure $\cl{13B}$ plane left by Theorem~\ref{thm:frickeplanes}. Suppose it passes. Write $V_n=L_n\otimes R$ and $X=V_2\ominus R\omega$, self-dual since the conformal norm is $12$. For every nonidentity $b\in P$, $\T_b X=A$ has dimension two in odd parity by Proposition~\ref{prop:ext}. Every character on $\mathcal R$ gives a species by completion and extension, with value on $X$ the first positive coefficient minus one. Apply Lemmas~\ref{lem:squares} and \ref{lem:noloss}.

All grades satisfy Lemma~\ref{lem:retract13}. Indeed the weight-preserving actions on $X$ with output projected to $X$ inject the even Tate spaces of weights two and three into $\operatorname{End} A$ by \S\ref{sec:oddaut}. Their adjoints cover these spaces. Composing with modes and divided translations covers the even part, then acting on $X$ covers the odd part. A finite sum suffices in each weight and the adjoint supplies the injection. Thus the map kernels agree on all products of grades too.

The group $S=\langle E_b:b\in P-\{1\}\rangle$ induces $\SL_2(13)$ on $P$, since $P\le E_b=O_{13}(C_\M(b))$ by quotient order $24$ and extraspecial commutation gives every transvection about each line. Yet $S$ acts trivially on maps of grade products modulo negligible maps. For each $E_b$ use the injection on maps given by $\T_b$, where $E_b$ acts trivially.

Lift $\operatorname{diag}(\alpha,\alpha^{-1})$ in a basis starting at $b$ to a prime-to-thirteen element of $S$, with $\alpha$ primitive. On $E_b/\langle b\rangle$ the determinant is $\alpha$ and the eigenvalue on $P/\langle b\rangle$ is $\alpha^{-1}$. Thus the projective order is four by ratio $\alpha^3$. This is also the projective order on $A$. Indeed both actions of $2.A_4=C_\M(b)/E_b$ are faithful and absolutely irreducible by their quaternion subgroup, so projective order is the order of the induced automorphism. Normalization by $\beta^2=\alpha$ as in Lemma~\ref{lem:speciesnormal} gives determinant one and order eight.

The resulting Brauer supertrace gives a character on the subalgebra generated by the grades. Indeed every map of products intertwines the normalized operators on Tate spaces by triviality of conjugation above. Isomorphisms modulo negligible maps therefore give intertwining isomorphisms, proving well-definedness on integral relations, hence after scalar extension. Multiplication follows by cup product. The subalgebra is finite dimensional by the two lemmas and the character extends by \S\ref{sec:primary}. Its series is that of Theorem~\ref{thm:normalizer} with negative sign on odd degree. Inverse primitive eighth roots have irrational sum, contradicting that theorem. Every noncyclic Sylow thirteen contains a plane.
\end{proof}

\section{The differential forced by a plane}\label{sec:forced}
\begin{thm}\label{thm:oddrestriction}
Every Monster subgroup with a noncyclic Sylow subgroup for \emph{any} prime $p\ge5$ fails the integral conjecture.
\end{thm}
By Theorems~\ref{thm:oddflags}, \ref{thm:frickeplanes} and \ref{thm:pure13} only five and seven remain, with
\[
 P=C_p^2,\qquad \text{all lines of type }\cl{pB},\qquad
             P\le E_b=O_p(C_\M(b))\text{ for every }b\ne1\text{ in }P.
\]
Use the notation of \S\ref{sec:pure13}. Suppose $P$ passes. Let $\mathcal C$ consist of sums, tensor products and summands of the grades, including the unit.
\begin{lem}\label{lem:finitepowers}
Under this assumption each $V_n$ has only finitely many isomorphism types of indecomposables in all its tensor powers together. Moreover every complex character defined on the split ring of $\mathcal C$ extends to the full lattice ring after complexification.
\end{lem}
\begin{proof}
Every complex character on the full split ring gives a test, so \S\ref{sec:pure13} and Lemma~\ref{lem:squares} give finiteness. Each finite set of objects thus lies in a finite tensor list, taking summands of products of the lists for the grades involved. A character kernel on $\C\otimes K_0^{\rm split}(\mathcal C)$ generates a proper ideal in the full complex algebra. Otherwise an expression for one would contradict character extension for a finite subalgebra (\S\ref{sec:primary}). Take a maximal ideal above it, with residue $\C$ by countable dimension.
\end{proof}

\lead{Two periodic directions.}
For a basis $b,c$ of $P$ take the tensor product of the periodic resolutions with $c$ horizontal \cite{HS}. The degree-two classes $x,y$ shift by two in the $b,c$ directions respectively, also at the edge by the identity comparison map. On $E_2^{i,j}=H^i(c,H^j(b,U))$ for $U\in\mathcal C$, $c$ acts trivially on the inner coefficients for $j>0$ by Proposition~\ref{prop:ext} and tensoriality. Invert $x$. We obtain
\begin{equation}\label{eq:localizedpage}
 k[x,x^{-1},y]\otimes \bigwedge(\epsilon)\otimes\T_b(U),
 \qquad |\epsilon|=(1,0).
\end{equation}
Place the Tate representatives at vertical degrees $0,1$ with $x$ correcting products. Here $\epsilon$ is permanent since $x\epsilon$ is represented up to sign by the integral Bockstein of the two degree-one generators multiplied together (entries $1,-1$ at $(1,2),(2,1)$). The two resolution diagonals with interchange sign give exactly the cup products on the inner line and $H^*(c,k)$. Thus differentials are derivations into tensor coefficients, natural for all lattice maps, in particular modes and pairings, and equivariant for $C_\M(P)$.

The unlocalized second page is finite over $R[x,y]$ by periodicity and finite generation on the edges. Ascending boundary modules stabilize, so the sequence stops at finite stage. Localization therefore commutes with passage to the last page. When the localized differentials vanish,
\begin{equation}\label{eq:slope}
                  \ell_R H^m(P,U)=\tfrac12 m\,d_b(U)+O_U(1)
                  \qquad(m\longrightarrow\infty).
\end{equation}
Indeed each image killed by localization is killed by a power of $x$, so affects only boundedly many rows by homogeneous generation. These have bounded length per entry in positive total degrees. Sum the others along a diagonal. With both shifts inverted the identical argument uses powers of $xy$ and removes two bounded strips.

\begin{lem}\label{lem:forced}
For some choice of basis $b,c$ a localized differential is nonzero on a grade $V_n$.
\end{lem}
\begin{proof}
Otherwise tensoriality and summands give vanishing throughout $\mathcal C$. By \eqref{eq:slope}, $d_b$ is independent of the line even on individual summands. Apply the common kernel argument in \S\ref{sec:pure13} to $\T_b,\T_c$ on powers of $V_2$, finite by Lemma~\ref{lem:finitepowers}. They have equal kernels on endomorphisms. But $E_b\cap C_\M(P)$ and $E_c\cap C_\M(P)$ have equal order and different derived groups $\langle b\rangle,\langle c\rangle$, being hyperplane preimages in symplectic dimensions at least four. For $g$ in just one, $g-1$ vanishes on just one Tate space by faithfulness on $A$ in \S\ref{sec:oddaut}.
\end{proof}

\lead{Parity.}
At the first nonzero localized differential among all grades we can still use \eqref{eq:localizedpage} for all objects. At horizontal degree zero set $x=1$. Bidegree $(r,1-r)$ gives
\[
        d_{2a}=y^a D,\qquad
        d_{2a+1}=\epsilon y^a D
\]
respectively with $D$ odd or even by moving $\epsilon$ to the left. It is a nonzero weight-preserving tensor derivation, killing the vacuum and conformal vector, skew for the pairing.

Split $A=H^-_2$ orthogonally into $m=12/(p-1)$ symplectic planes $A_i$. For a symplectic basis $a,c'$ of one let $w_i=-a_1c'_1$. Then
\[
          (w_i)_1 w_i=2w_i,\qquad
          (w_i)_1|_A=-\tfrac18 I+\tfrac12\operatorname{pr}_{A_i}.
\]
Single contractions give the first identity and identify $\sum w_i$ with the conformal vector by the faithful action on companion currents. For the scalar in the second, also needed at three, subtract $(z-w)^{-2}$ from
\[
 \sum_{r\in 1/2+\Z_{\ge0}} r z^{-1-r}w^{r-1}
   =\frac{\sqrt{z/w}+\sqrt{w/z}}{2(z-w)^2}.
\]
The constant at $z=w$ is $1/(8w^2)$ before negating, over $\Z[1/2]$.

An odd $D$ gives $(w_i)_1Dw_i=Dw_i$ by weight-two commutativity. At seven the eigenvalue one is absent and at five it occurs only on $A_i$. But $\sum Dw_i=0$. Varying the planes gives vanishing on $\bigwedge^2 A$, hence on $A$ by duality. This forces $D=0$. Indeed the adjoints on $A\otimes A$ of the actual lattice actions of weights two and three surject onto both even spaces by \S\ref{sec:oddaut}, hence commute with the differential by naturality. Now use generation.

Thus $D$ acts on $A$ by a nonzero $N\in\mathfrak{sp}(A)$ and adds its actions in all oscillator positions. Indeed $1+tN$ over $k[t]/t^2$ preserves all contractions and twisted scalars, hence all even products and the even action on the odd space. Agreement on $A$ again suffices by generation.
\begin{lem}\label{lem:ledger85zfusion}
On $A$ the operator $N$ is nilpotent, with the following possible block partitions:
\[
\begin{array}{c|l}
p&\text{partitions}\\\hline
5&2\,1^4,\ 2^2\,1^2,\ 2^3,\ 3^2,\ 4\,1^2,\ 4\,2\\
7&2\,1^2,\ 2^2,\ 4 .
\end{array}
\]
\end{lem}
\begin{proof}
The normalizer tables of \S\ref{sec:primary} give $E_b$ at $1$--$4$. The lengths at $3,4$ are $37800,40320$ or $11760,5040$, all later order-$p$ classes too large. Fusion puts $c$ at $4$ with centralizer order $9375000,100842$. Passing to the pointwise centralizer costs index at most $p-1$ and the kernel there has order $p^{24/(p-1)}$. Thus its image contains a Sylow subgroup of order $25,7$ respectively.

Consequently $N$ commutes with a unipotent of type $4+2$ or $4$ by Lemma~\ref{lem:jordan} at five and the seven-line calculation in \S\ref{sec:primary} at seven. Opposite nonzero eigenvalues would force repeated blocks by duality. A single six-block cannot commute with type $4+2$ since its centralizer consists of polynomials, with longest block $\lceil6/j\rceil$ for leading difference power $j$. Finally odd lengths $s$ have even multiplicity by the perfect alternating form $B(v,N^{s-1}w)$ on $\ker N^s/(\ker N^{s-1}+N\ker N^{s+1})$, by adjunction.
\end{proof}

\lead{A species from the differential.}
Now $D^p=0$ everywhere by the tensor rule. Apply the positive block character of \S\ref{sec:square} to $D$. It is multiplicative since $v\mapsto(1+u)v$ takes the additive tensor operator $u+v$ to the unipotent difference $u+v+uv$ in $k[u,v]/(u^i,v^j)$. Extend by Lemma~\ref{lem:finitepowers}.

This gives \eqref{eq:odd} at $\delta=1$. A length $s\le4$ contributes the factor
\[
               \prod_{j=0}^{s-1}
               (1+X\exp(\pi i(s-1-2j)/p)).
\]
For lengths at most three this follows by duality and the sine rule. For length four the additive exterior square has type $5+1$, since the fourth power takes the wedge of the last two basis vectors to twice the wedge of the first two up to sign, and the fifth vanishes. This gives the displayed formula by expanding. As in Theorem~\ref{thm:9fail} the contribution of one block to the integral divided by $\pi^2$ is
\[
                   s/12-(s-1)s(s+1)/(12p^2).
\]
In the respective orders in the lemma the reciprocal cusp exponents are
\[
\begin{array}{c|rrrrrr}
5&125/12&250/23&125/11&250/17&50/3&125/7\\
7&1372/95&343/23&343/17 .
\end{array}
\]
All are nonintegral, proving Theorem~\ref{thm:oddrestriction}. Even without assuming goodness the argument forces either infinitely many types in the powers of $V_2$ or a nonzero differential. The latter gives a character on $\mathcal C$. Either it extends by finiteness or some grade already admits a transcendental value.

\section{Two ternary planes invisible in the extraspecial quotient}\label{sec:short3}

\begin{thm}\label{thm:short3}
For $b$ of class $\cl{3B}$, every elementary abelian plane in $E_b$ containing $b$ fails. This includes the plane with three Fricke lines of class $\cl{3A}$ as well as the pure type in $E_b$.
\end{thm}
The second page of Section~\ref{sec:forced} differs sharply from an iteration using ordinary dimensions alone. In particular one cannot discard the odd part before using the derivation rule.

\subsection{The Fischer input.}
Let $c$ have class $\cl{3A}$. Its even Tate space in weight two has dimension $783$. It has composition factors of dimensions $1,781,1$ for $\mathrm{Fi}_{24}'=C_\M(c)/\langle c\rangle$. To verify the statement, the conformal vector is nonzero in Tate since its mode one acts by $2$. It is isotropic by the conformal norm $12$, so self-duality supplies the two trivial factors. The action is nontrivial, for instance by the involution traces in \cite[Corollary~4.8]{BR} and the fusions in \cite{CT}. Now use the minimum degree \cite[Table~1 and \S4.3.25]{Jansen}.

Here are the data for the $781$-dimensional constituent. For later comparisons we give all five classes. The third column is the pattern of the four lines in the Monster, including $c$, writing just the class letters.
\[
\begin{array}{c|c|c|rrr}
 \mathrm{Fi}_{24}'&\text{representative to power down}&P&J_1&J_2&J_3\\\hline
3\mathrm A&60\mathrm A&AAAA&106&0&225\\
3\mathrm B&45\mathrm{AB}&AAAB&45&20&232\\
3\mathrm C&42\mathrm{BC}&AABB&25&0&252\\
3\mathrm D&18\mathrm{GH}&ABBB&4&6&255\\
3\mathrm E&39\mathrm{CD}&ACCC&1&0&260
\end{array}
\]
Use \cite[\S2]{Wilson} for these fusions. The checks \texttt{jclasses.py} and \texttt{three781.py} use the \cite{AtlasRep} matrices \texttt{F24G1-f3r781B0} and cyclic representatives \texttt{F24G1-cycW1}. To certify the identification, for each of the $30$ three-regular classes of $\mathrm{Fi}_{24}'$ take a representative by powering. In \cite{CT} fuse to \texttt{F3+.2}, take all preimages in \texttt{3.F3+.2} of three times the order, then fuse to $\M$. The $196883$-character minus one is constant on these choices, and agrees modulo three with the matrix trace, as required by the prime trace formula after removing two trivial constituents. This identifies the constituent: independent traces of distinct simples over $k$ are already distinguished on the three-regular classes (use the split semisimple algebra quotient and remove the commuting unipotent part in each trace). The minimum degree also makes the nontrivial matrix module absolutely irreducible. All ranks are taken in characteristic three.

\subsection{Applying the two-line argument.}
\begin{proof}[Proof of Theorem~\ref{thm:short3}]
Assume again that the conjecture holds. In the normalizer table at $b$ of Lemma~\ref{lem:jordan} the noncentral classes in $E_b$ are exactly positions $3,4$ by the fusion to \texttt{2.Suz.2}. The lengths are $465920\cdot3,65520\cdot3$ respectively. The noncentral elements in any one plane together with their powers are all of the same Monster type, by conjugation in the extraspecial group and inversion. In the pure case each of its lines has the same extraspecial incidence: the pointwise centralizer order is at least $2045580181920/2$, whereas every order-three position outside $E_b$ has normalizer centralizer order below this. Thus Lemma~\ref{lem:forced} applies unchanged in the pure case.

In the other case take $c$ of type $\cl{3A}$ in the plane. If the localized sequence starting with $b$ collapsed on $V_2$, the length in \eqref{eq:slope} would have slope $78/2$, since $H^+_2,H^-_2$ have dimensions $66,12$. But the sequence starting with $c$ has odd positive vertical rows zero by \cite[Theorem~4.7]{BR}. In an even positive row the positive horizontal entries have dimension at most $45+20+2=67$, using the second row of the table and the long exact sequences in cohomology. Each nonprojective block contributes one. The edges are bounded and the slope is at most $67/2$, impossible. Thus a differential is forced in this case too.

The odd derivation argument needs one change. On the plane $A_i$ the eigenvalue of $(w_i)_1$ is now zero and off it the eigenvalue is one. Thus $Dw_i$ has zero projection on $A_i$. For $j\ne i$ apply $D$ to $(w_i)_1w_j=0$. On any $A_k$ with $k\ne i,j$ this gives the vanishing of the projection of $Dw_i+Dw_j$. Holding $k$ fixed and using three different indices other than $k$ shows all these projections vanish in odd characteristic. The rest of the argument from Section~\ref{sec:forced} works verbatim, including the two injective actions. There is no division by the conformal norm here.

We check that the nonzero even operator on $A$ has rank one and square zero. The image $J$ of $C_\M(P)$ in $K=2.\mathrm{Suz}$ is the stabilizer of the nonzero label of $c$ in $E_b/\langle b\rangle$. Indeed fixing the label suffices after adjusting by an extraspecial conjugation. The quotient and $A$ are the symplectic Leech reduction and its dual up to an automorphism of $K$, as in Proposition~\ref{prop:ext} and Lemma~\ref{lem:jordan}. The vector orbits have lengths $465920$ and $65520$. These are the counts from the normalizer classes, with nonsplitting on passing to the centralizer supplied by the two orbits in \cite[\S4]{Wilson}. Thus $J$ has order $1924560$ or $13685760$, in particular divisible by eleven.

In the pure case $J$ contains a Sylow three. Its fixed space on $A$ has dimension at most one: even the subgroup of site rotations in Lemma~\ref{lem:syl} has fixed dimension one. The joint matrix of differences for the eleven block words has rank eleven, using the same twelve-coordinate construction (\texttt{three781.py}). Thus the space is indecomposable for this Sylow group, since every nonzero module for a three-group has a nonzero fixed vector. Any commuting symplectic Lie algebra operator is nilpotent: different eigenvalues would decompose the space and a single eigenvalue must equal its negative.

In the short case $J\simeq U_5(2)$ by \cite[\S4]{Wilson}, maximal modulo signs in the sense that $J\langle-1\rangle$ is maximal in $K$ (third maximal in \cite{CT}). Consequently the fixed space on the label module has dimension one. Indeed any nonzero fixed vector must belong to the short orbit by the orbit lengths. Its stabilizer is again $J$, so the number of these vectors is $|N_K(J):J|=2$. Here $J$ is not normal, by simplicity modulo signs. The same fixed dimension holds on $A$: the third maximal is unique up to conjugacy at its order by the maximal subgroup list, and the simple direct factor $J$ is its derived subgroup.

In this case a nonzero eigenvalue would have a generalized eigenspace of dimension at most six, paired with the opposite eigenspace. Both would have to be trivial $J$-modules, impossible. Indeed a nontrivial action of $U_5(2)$ is faithful, and this group contains an extraspecial two-group of order $2^7$. To see it, use an isotropic pair and the orthogonal three-space over $\F_4$. The upper unitriangular isometries for this block decomposition have parameters $v$ in the three-space and $z+\bar z=(v,v)$ in the top corner. The commutator is the trace of the Hermitian pairing. These elements lie in the special group and survive the projective quotient. The central negative eigenspace in a faithful odd-characteristic representation has dimension at least eight, by decomposing for a maximal abelian subgroup and translating a character over its eight conjugates.

Thus in both cases $N$ is nilpotent. An element of order eleven in $J$ acts with a fixed two-space and ten distinct other eigenlines, since three has order five modulo eleven and the dual orbit is distinct. The operator kills those lines and is nonzero on the fixed two-space. This proves the rank assertion. Applying the additive block rule gives one block of length two and ten of length one, with reciprocal exponent $108/17$. This is the same contradiction as in Section~\ref{sec:forced}.
\end{proof}

\section{A positive plane of order nine}\label{sec:aabb}

\begin{thm}\label{thm:aabb}
The Monster plane of type $AABB$ at three satisfies the integral conjecture for every species. The two additional possibilities beyond proper subgroup evaluations are $T_{\cl{9A}}$ and $[E_1]$ of Section~\ref{sec:nine}.
\end{thm}

We give a full decomposition argument. In particular we must control summands which are free on \emph{every} line of order three. Tests at the four rational points alone would miss this issue.

\subsection{An oscillator lemma over the plane.}
Let $R=\Z_3$, $k=\F_3$ and let $P=\langle b,c\rangle$ be a plane of order nine. Let $I_b,I_c$ be the rank-two augmentation ideals for the two factors, inflated by the two respective projections. Set
\[
  L=I_b\otimes I_c,\qquad d=bc,\qquad e=bc^{-1}.
\]
Use $W_n$ for degree $n$ in the single typical factor $W$ of Proposition~\ref{prop:fock}, writing $Y_j=Y_{\cdot,3^j}$.

\begin{lem}\label{lem:ternaryosc}
We have $W_0(L)=R$, $W_1(L)=L$, $W_2(L)\simeq R\oplus RP$. For $n\ge3$, $W_n(L)$ is a direct sum of regular modules and copies of $R[P/\langle d\rangle],R[P/\langle e\rangle]$.
\end{lem}

\begin{proof}
For degree two use the symmetric square formula for a tensor product. The determinants of the two ideals are trivial, and each symmetric square is regular, with cyclic basis $u_0^2,u_1^2,u_2^2$ for the standard three generators of the ideal with sum zero. For $n\ge3$ restriction to either $b$ or $c$ is free by the single-factor calculation of Proposition~\ref{prop:ext}, since the restriction of $L$ consists of two augmentation ideals. Regularity follows from vanishing of both Tate groups.

It suffices to prove, by induction starting at $n=3$, that $\T_d W_n(L)$ is even and free over $k[P/\langle d\rangle]$, likewise for $e$, and that the remainder $D_n$ in the following splitting is free.
Indeed a free basis of the $d$-Tate space lifts to copies of $R[P/\langle d\rangle]$. Choose $d$-fixed representatives to map out of these modules and dual representatives for the retraction by perfect Tate duality. The composite is invertible since its reduction is. Repeat for $e$ by inversion, since $e$ is free on the removed summands. This leaves $D_n$ free on every rational line.

\lead{Degree three.}
Put $v_{ij}=u_i\otimes u_j$. A permutation basis for $d$ is
\[
               s=v_{01}-v_{10},\qquad v=v_{00},\,dv,\,d^2v .
\]
Its determinant is $\pm2$. The only fixed monomials are $s^3,Y_1(s),v(dv)(d^2v)$, giving purely even Tate. The first ghost formula and $s+bs+b^2s=0$ give
\[
                 (1+b+b^2)Y_1(s)=-s(bs)(b^2s)
\]
since the sum of three cubes with the arguments summing to zero equals three times their product. This represents $-s^3$ in Tate since $b$ fixes the class of $s$ in the one-dimensional first weight. Thus the three-space is free.
At $n=3$ the rank is $24$ and the two diagonal lines give one summand each, leaving $18$. The full norm has rank at least two modulo three. Explicitly on $v_{00}^2 v_{11}$ it gives
$v_{00}^3-v_{01}^3-v_{10}^3+v_{11}^3$ modulo three. On $Y_1(v_{00})$ it gives
\[
                    -\tfrac13\sum_{i,j=0}^2 v_{ij}^3
\]
by the first ghost formula, since the corresponding linear power sums total zero. The coefficient of $v_{00}^2 v_{11}$ here is $-1$. Thus two regular summands split, by the norm test, and $D_3$ is free.

\lead{The induction.}
For $n>3$ use
\[
 0\longrightarrow I_b\xrightarrow{\,1\otimes N_c\,}
 U=I_b\otimes R[\langle c\rangle]\longrightarrow L\longrightarrow0 ,
 \qquad N_c=1+c+c^2 .
\]
Filter $W_n(U)$ by first weight at least $j$, that is by
$\sum_{i\ge j} W_i(I_b)W_{n-i}(U)$. The layers are
\[
                    W_j(I_b)\otimes W_{n-j}(L).
\]
Indeed a linear splitting over $R$ gives this decomposition by the tensor rule. A change of lift adds only terms of greater first weight by the Witt addition law, so the layer descriptions are $P$-equivariant.

Call a summand of a sum of proper inductions relative. The whole $W_n(U)$ is relative. Write it as a sum over triples of degrees cycled by $c$. Unequal triples are induced from $\langle b\rangle$ and free on $d,e$. An equal triple uses degree $n/3\ge2$, hence a free $b$-basis by Proposition~\ref{prop:ext}. Its tensor cube is permutation without a fixed point. In particular $\T_d W_n(U)$ is even and free over the quotient, and likewise for $e$.

All layers with $j\ge2$ are relative and free on $d,e$ since the first factor is inflated regular on $b$. The first positive layer is relative by induction. Its $d$-Tate is odd and free over the quotient, by the tensor rule with $I_b$ and induction. The Tate sequence for the positive filtration part in $W_n(U)$ now gives even Tate for $W_n(L)$, an extension of free modules over $k[P/\langle d\rangle]$. Apply the same argument to $e$.

Now tensor by $D_n^\vee$ and reduce modulo three. Every relative term becomes free since $D_n$ is free on proper subgroups. Hence all the positive layers together are free and split from the whole by self-injectivity. The bottom quotient $W_n(L)\otimes D_n^\vee$ is therefore free modulo three. So is its summand $D_n\otimes D_n^\vee$, and hence $D_n$ by the split inclusion
\[
            D_n\longrightarrow D_n\otimes D_n^\vee\otimes D_n
\]
using coevaluation and evaluation on adjacent pairs. Lift a free basis. This proves the lemma without assuming that freeness on rational lines detects projectives.
\end{proof}

\subsection{The two rotations.}
\begin{proof}[Proof of Theorem~\ref{thm:aabb}]
Take the site rotation $b$ with all exponents one in Section~\ref{sec:comparison}, and $c$ with exponents $-1$ on a block of the ternary code and one off that block. Both exponents are codewords, so these are commuting Leech isometries. The first two rotations are fixed-point-free, and $d,e$ have trace six. Lift the plane to the negation centralizer by coprime splitting. Thus the first two lines have type $\cl{3B}$ and the others $\cl{3A}$: in $\mathrm{Co}_1$ the two positions are $5,6$ by the $276$-character, and in the negation centralizer they are $21,23$ by the quotient fusion \cite{CT}. This is the only conjugacy class with the given pattern by \cite[\S2]{Wilson}, since through an $\cl{3A}$ line its image in $\mathrm{Fi}_{24}'$ must have class $3\mathrm C$ and the full preimage of that line is the plane.

The Leech lattice over $R$ is $L^6$ as a $P$-module. Indeed it is a module over $R[P]/(N_b,N_c)$ by the fixed-point-free property. Modulo $(1-b)$ the matrix of $c$ has six Jordan blocks of length two: use the block word in Lemma~\ref{lem:syl}, with combined ranks $6,0$ for the first and second powers of the difference. Thus six generators suffice by Nakayama. The source and target have the same rank, giving the isomorphism.

The twisted ground $S$ is permutation with one fixed point. Indeed the two nontrivial binary plane types with kernels $\langle d\rangle,\langle e\rangle$ each occur six times on $\La/2\La$ by the rotation traces. Diagonalize the corresponding Hermitian forms over $\F_4$. Each plane is anisotropic by its rotation, hence lifts to a quaternion factor in the extraspecial group. On each factor's two-space over an unramified splitting ring at three take $(-1+i+j+ij)/2$ or its inverse, using anticommuting quaternion generators. The order-three rotation acts as the augmentation ideal by its spectrum and the cyclotomic discrete valuation ring. Tensoring gives the ground action: extraspecial matrix units give uniqueness, odd lifts of conjugation agree up to the two-kernel, and no nontrivial scalar character remains over an unramified ring. In each sixth tensor power pair the factors, using $I^{\otimes2}=1+\mathrm{regular}$. Descent follows by restriction of scalars and Krull--Schmidt.

Now take the quotient of Lemma~\ref{lem:cliff}. Nonzero momenta disappear even in pairs since $b$ is fixed-point-free and $P$ odd. In each typical factor the lemma above leaves $1,L,1$, with $L$ squaring to one. Negation acts by parity, and the twisted sector uses odd frequencies with weights halved. Thus~\eqref{eq:odd} gives the two stated answers from $(1+X+X^2)^6$, changing the sign of $X$ if necessary. Both occur by Lemma~\ref{lem:fullmark} since $L$ is indecomposable with local endomorphism algebra and rank four. They pass by \S\ref{sec:nine}.
\end{proof}

\section{Permutation planes and the Thompson centralizer}\label{sec:accc}

\begin{prop}\label{prop:accc}
At three the pure $AAAA$ plane fails, and $ACCC$ passes with one additional series $F$ given by
\[
                         F(\tau)^3=T_{\cl{3A}}(3\tau)+42 .
\]
The two $BCCC$ planes are distinguished by the position of the $B$ line in the Thompson group centralizing a $C$ line. Thompson class $3\mathrm B$ gives failure, and $3\mathrm C$ gives success.
\end{prop}
\begin{proof}
\lead{Two permutation planes.}
Work in the binary coordinates of Section~\ref{sec:threea} with the same order-three permutation $r$ having six fixed letters. For the second generator take, in image notation with labels starting at zero,
\[
\begin{array}{l}
(0,2,3,1,4,5,6,7,8,11,9,10,20,23,21,22,12,15,13,14,16,19,17,18),\\
(8,2,3,1,0,9,11,10,4,16,12,20,7,17,15,22,5,18,13,23,6,19,14,21).
\end{array}
\]
Both are permutations of order three preserving the Golay code and commuting with $r$. The three new lines fix six letters each in the first plane, none in the second. Thus these have types $AAAA$ and $ACCC$ by the lifts to the negation centralizer (Conway positions $6,8$ mapping through positions $23,32$ in \cite{CT}). Each pattern gives one conjugacy class by the table in \cite[\S2]{Wilson}.
Let $m=(m_1,m_3,m_9)$ count the orbits by length. The two triples are $(3,4,1),(0,2,2)$. Thus the lattice at three is permutation. So is the twisted ground module, with $k_0=2^{\sum m_d/2}$ fixed labels. Indeed in \S\ref{sec:aabb} the trivial part of the binary space gives this many, and all other binary planes have even multiplicity, $(2,2,2,2)$ and $(4,2,2,2)$, respectively. By Lemma~\ref{lem:fullmark} we need only the full mark.
Here is the calculation, writing $\eta_d=\eta(d\tau)$ and using
\[
             U=\prod_d\eta_d^{-m_d},\qquad
             V=U(2\tau)/U(\tau),\qquad Z=1/V.
\]
The function of the mark is
\[
   F=\tfrac12\big(\Theta_{\La^P} U+ V\big)
        +\tfrac{k_0}2\big(Z(\tau/2)-Z((\tau+1)/2)\big).
\]
Indeed the permutation alphabets give one complete-function variable for each orbit and each positive frequency, with degree multiplied by orbit length. Use typical generators as in Proposition~\ref{prop:fock}. Negation changes the sign of every such generator, even those attached to an even frequency. This is because the typical exponents are powers of three, and negation inverts the generating series. Every orbit length is odd, so the negative trace is computed by replacing each $(1-q^{dn})$ by $(1+q^{dn})$. Only fixed momenta contribute and only momentum zero contributes to the trace with negation. Indeed pairs fixed up to sign are fixed individually by odd order, and the fixed lifts can be chosen since their stabilizer acts without a sign. The twisted contribution uses just odd frequencies, as in~\eqref{eq:s3two}. This also shows that both sectors after projection are permutation modules: in the momentum-zero and twisted parts project the eigenmonomials, and in a nonzero momentum pair retain one copy.

At $AAAA$ the rate of the first term at zero in the normalization of Section~\ref{sec:joint} is $(3+4/3+1/9)/24=5/27$. The theta factor is at most polynomial. The second term tends to zero, and the odd-frequency part has nonnegative coefficients after projection and is bounded by $k_0 Z(\tau/2)$ along the imaginary axis, of the same rate as the first term. Thus $27/5$ excludes genus zero.

For $ACCC$ it suffices here to compute the coefficient at $q^2$. A fixed norm-six vector in the Golay coordinates is given by
\[
                 x^2+y^2+3z^2+3w^2=16
\]
using unscaled entries on the two triples and two nines. In order of least letter within each length, the fixed binary words are generated by $1001,0110$ by the code generators. There are four even solutions meeting the glue conditions (equal entries $\pm2$ on one pair), and eight odd ones (one triple of absolute value three, other entries of absolute value one, for each word). The momentum pairs give six. The ordinary triple oscillators alone are odd and disappear. Twisted triples give $2k_0=8$. This gives $14$, also checked by \texttt{perm9.py}. We prove the cube identity with the normalizer tests in Theorem~\ref{thm:tt} below, using only this count.

\lead{The Thompson cases.}
For a line generated by $c$ of class $\cl{3C}$ the centralizer is $3\times\mathrm{Th}$. The line of class $\cl{3B}$ must lie in $\mathrm{Th}$ by \cite[Proposition~2.1]{Wilson}. Write $b$ for a generator. The two possible Thompson classes $3\mathrm B,3\mathrm C$ have centralizers of orders $472392,174960$ and are real. Consequently $c$ has centralizer in $N_\M(\langle b\rangle)$ of order six times the respective number. These are positions $22,30$ projecting to $8,10$ in \texttt{2.Suz.2}, respectively $W,V$. The former fails already through $b$ by Theorem~\ref{thm:oddflags}.

For $V$ we can choose the lift centralizing negation as in Section~\ref{sec:primary}. As a $\Z_3[P]$-module, $\La$ is now four copies of $I_b\otimes\Z_3[\langle c\rangle]$. Indeed it is annihilated by the norm of $b$, and reducing by $b-1$ gives four regular blocks for $c$. Apply Nakayama and compare ranks. In the binary space each of the three nontrivial irreducibles with kernel different from $\langle b\rangle$ has multiplicity four. Thus the ground space is permutation with one fixed label.

At $V$, nonzero momentum orbits disappear modulo proper induction. The regular labels cycle three factors on $I_b$ so only equal degrees in a typical factor contribute. Degrees at least two on $I_b$ are free by Proposition~\ref{prop:ext}, giving permutation cubes without fixed points. Degree one gives the cycled cube of $I_b$, squaring to the unit modulo proper induction by applying the same calculation to $I_b^{\otimes2}$, a unit plus a regular. Thus~\eqref{eq:odd} has polynomials $(1\pm X^3)^4$ with signs exchanged by negation, the successful pair for $V$. Apply Lemma~\ref{lem:fullmark}.
\end{proof}

\section{Failure despite all successive line tests}\label{sec:doublelocal}
\begin{thm}\label{thm:doublelocal}
Let $P$ be a plane of type $3B^4(\mathrm{ii})$ in the notation of Wilson. The integral conjecture fails on $P$. In fact the weight-two lattice has infinitely many indecomposable types in its tensor powers over $W(\overline{\F}_3)$. Nevertheless all the tests of~\eqref{eq:resid} through any of its four lines succeed.
\end{thm}
\begin{proof}
Use a basis $b,c$ of $P$ and put $D=C_\M(P)$. We use \cite[Propositions~5.1, 6.1 and Corollary~6.3]{Wilson} and \cite{CT}. In $N_\M(\langle b\rangle)$, $c$ has position $19$ by centralizer order $127545840$ ($|D|=63772920$, index at most two). It has type $U$ on $A=\T_b^-(V_2)$, proving success by Theorem~\ref{thm:oddflags}.

\lead{Both periodic directions.}
In \S\ref{sec:forced} invert both $x,y$, setting them equal to one while retaining both parities. This determines every differential by bidegree. We require no finiteness hypothesis. In each frequency $A=6J_2$ for $c$ and a two-block contributes $J_1,J_2,J_1$ in exterior degrees $0,1,2$. Since $J_2^{\otimes2}=J_1+J_3$, throughout $\mathcal C$ the inner Tate spaces have only $J_1$ in even and $J_2$ in odd parity, up to frees.

Thus the second page is $\mathcal B\otimes\bigwedge(\epsilon)$ for $\mathcal B$ its even total part, retaining the inner parity as auxiliary grading. Each surviving block gives one dimension, using outer degree zero for $J_1$, one for $J_2$. Indeed the product on two degree-one representatives
\[
                \sum_{0\le i<j\le2}c^i a\otimes c^j a'
\]
gives $Na\otimes a'-a\otimes Na'$ up to norms with $N=c-1$, since $Na\otimes Na'$ is a norm. It gives the surviving $J_1$ on two $J_2$'s, and multiplication by $\epsilon$ identifies coinvariants and invariants via $\pm N$ on $J_2$. Thus $\mathcal B$ is strong tensor and symmetric with ordinary swap, the two minus signs cancelling. Write $U=\mathcal B^-(V_2)=A/NA$, of dimension six with perfect symmetric form proportional to $B(Nu,v)$ by the product formula ($N^2=0$ and $N$ is skew adjoint).

\lead{Distinguishing kernels.}
The kernel of $D$ on $U$ is
\begin{equation}\label{eq:Kdouble}
                        K_b=P(E_b\cap D).
\end{equation}
Indeed the centralizer of the image of $c$ in $2.\mathrm{Suz}$ is $6.U_4(3)$ \cite[\S4]{Wilson}. Its kernel on $A/NA$ is a normal three-subgroup since it acts trivially on $NA$ too and the action on $A$ is faithful. Thus the kernel is just the central three generated by the image of $c$. On $E_b/\langle b\rangle$ the fixed space is likewise totally isotropic of dimension six. Commutation of a lifted label with $c$ costs at most one linear condition in $\langle b\rangle$. Thus $K_b$ is elementary of order at least $3^7$.

By \cite[\S\S5--6]{Wilson}, $P$ lies in a unique $E_z=3^{1+12}$ avoiding its centre. Write $P_0$ for its isotropic plane of labels. Then $D_0=D\cap E_z$ is the preimage of $P_0^\perp$, of order $3^{11}$ with centre $P\langle z\rangle$, and $D/D_0=A_6$. Hence $K_b\le D_0$. Its image in the symplectic eight-space $P_0^\perp/P_0$ has dimension at most four, forcing equality and $|K_b|=3^7$.

Two consequences follow.
\begin{enumerate}
\item $\mathfrak{so}(U)^D=0$. Work over $\F_3$ by linearity. The image has order $3^4\cdot360$. Its element of order five has four distinct nontrivial eigenvalues and a nondegenerate fixed plane, ruling out a nonzero commuting nilpotent skew operator. For a nonzero eigenvalue pair of a skew operator, take the Frobenius orbit of $e$ opposite pairs of multiplicity $s$. On these spaces centralizing the semisimple part gives a linear or unitary group of degree $s$ over parameter $3^e$ by contragredience, according as the $e$-th Frobenius preserves or exchanges the two sides. Including the orthogonal complement, the three-part exponent is bounded by $es(s-1)/2+(3-es)(2-es)<6$, impossible.
\item The $K_b$ cannot all agree. Their common image would be an invariant Lagrangian for $N_\M(P)$. Its Suzuki image contains $A_6\times2.A_4$ with central involution acting as $-1$ \cite[proof of Proposition~6.1]{Wilson}. An order-four element splits the Lagrangian over $k$ into two $A_6$-modules of dimension two by Frobenius conjugacy. Both are trivial since a faithful image in $\SL_2$ cannot have several involutions. This gives trivial action of $A_6$ on the Lagrangian, its dual, $P_0$ and its dual, hence on the twelve-space by the unipotent kernel, contradicting faithfulness.
\end{enumerate}

\lead{Rigidity of the second page.}
A first nonzero differential among all grades would restrict on $\mathcal B$ to $\epsilon\partial$, with $\partial$ a natural tensor derivation of auxiliary parity $1-r$, infinitesimally skew and commuting with $D$. In each frequency we now have the symmetric algebra on $U$ truncated by cubes. Indeed on one $J_2$ the product formula gives a nonzero square in the volume line. Tensor over blocks and frequencies. The two signs cancel also on contractions, giving ordinary oscillator brackets with the induced symmetric form. These computations can be made before selecting even untwisted and odd twisted lengths, since all current spaces obey the same block rule.

Weight two is $\operatorname{Sym}^2 U\oplus U$. Take the individual conformal vectors $w_i$ for an orthogonal basis by lifting to a Lagrangian complementary to $NA$ and pairing each lift with its $N$-image. By \S\ref{sec:forced},
\[
  (w_i)_1w_j=0\ (i\ne j),\quad (w_i)_1w_i=2w_i,\quad
  (w_i)_1|_U=1-\operatorname{pr}_i .
\]
If $\partial$ changes parity, put $u_i=\partial w_i$. For distinct $i,j,l$ one has $(u_i)_l+(u_j)_l=0$. Varying the five indices different from $l$ kills all off-diagonal entries, and $(w_i)_1u_i=u_i$ kills the diagonal. Nonsingular squares span by polarization in an orthogonal basis (for opposite norms add a third orthogonal vector and average its two signs). Thus $\partial$ kills the symmetric square and by duality $U$. A parity-preserving $\partial$ kills $U$ by the Lie algebra calculation.

The even spaces of weights two and three are again generated by adjoint modes on $U\otimes U$. Indeed in \S\ref{sec:oddaut} the injections into $\operatorname{End} A$ split for $c$ by adjunction and division by two, so survive the tensor operation. To see generation in higher weights, choose orthonormal labels $a,b'$ and a further orthogonal label $h$. Mode $3-n$ of $a_1h_1$ on $b'_1h_1$ at $n\ge4$ gives
\[
           a_{n-1} b'_1+(a,b')h_{n-1}h_1 ,
\]
up to length-four terms generated below $n$ by grouping the two $h$'s separately. For equal labels recover each diagonal by three pair sums. Now \eqref{eq:twogen}, $-1$ products and the same half-mode interpolation as in \S\ref{sec:oddaut} give every state, proving $\partial=0$.

Consequently \eqref{eq:slope} with both directions inverted has leading term $m\dim\mathcal B/2$, independent of the line on every summand. If powers of $V_2$ involved finitely many types, the common kernel argument of \S\ref{sec:pure13} would identify the kernels on $\operatorname{End}_P(V_2)$ for all four functors. Applying to $g-1$ for $g\in D$ would identify the four $K_b$, impossible. Lemma~\ref{lem:finitepowers} finishes the proof.
\end{proof}

\section{Classification of the three-groups}\label{sec:3classification}
\subsection{Counting planes without a chosen line.}

We record the counting argument also for the other primes, to give a check on the use of \cite[\S\S2--5, 9--11]{Wilson} here and in Section~\ref{sec:counting}. A letter denotes the Monster class of a line.
\begin{lem}\label{lem:markedplanes}
The numbers of classes of elementary planes for $p=2,3,5,7,11,13$ are respectively $6,10,7,5,1,2$. At three their line distributions are
\[
 AAAA,\ AAAB,\ AABB,\ ABBB,\ 3\cdot BBBB,\ ACCC,\ 2\cdot BCCC .
\]
For $p=5,7,11,13$ their numbers of A lines, with repetitions, are respectively
\[
 (6,5,3,2,0,0,0),\quad (8,7,4,0,0),\quad (12),\quad (13,0).
\]
\end{lem}
\begin{proof}
Fix a line $P$, write $N=N_\M(P)$, and mark $P$ in a plane $D$. The marked classes are exactly the $N/P$-classes of lines with elementary preimage. Indeed every element of order $p$ in $N$ centralizes $P$. Group the order-$p$ columns outside $P$ by conjugacy up to powering in $N/P$. Write $n_i=|N:C_N(y_i)|$ for their sizes. In a block $I$, put $n=\sum_{i\in I}n_i$. The number of further lines of color $c$ on $D$, and the order of its marked stabilizer, are respectively
\[
              \frac{p}{n}\sum_{i\in I,\ y_i\text{ of color } c}n_i,
       \qquad s=\frac{p(p-1)|N|}{n}.
\]
Indeed each marked plane accounts for $p(p-1)$ elements. Two marks on one unmarked class have $s$ in ratio at most $p+1$, by orbit-stabilizer in $N_\M(D)$.

At two, see Theorem~\ref{thm:v4}. For odd $p$ use the tables of Proposition~\ref{prop:linecount}. At A use the projection to the extended simple factor. It suffices on $p$-elements since the multiplier is trivial and the two projections together have kernel $P$. At B use all ordinary characters trivial on $P$, read off by their values at the mark. Their columns separate the quotient classes, and at these positions all character values are integers, so powers prime to $p$ are conjugate. At $\cl{3B}$ perform this step on the covering table using characters trivial on the entire preimage of $P$, dividing the masses and group order by the covering degree. At $\cl{3C}$ use $S_3\times\mathrm{Th}$. These rules with \cite{CT} reproduce the lists (\texttt{oddplanes.py}). For clarity the blocks at $\cl{3B}$ in the normalizer itself are
\[
\begin{array}{c|c|c|c|c}
AAAB&AABB&ABBB&BBBB&BCCC\\\hline
4&20,21&27,28&3\mid19\mid26&22\mid30
\end{array}
\]
where separate blocks in one cell are separated by vertical bars. Positions $22,30$ correspond to Thompson positions $4,5$ by comparing $s$ at the unique B mark with the three C marks. The respective orders at B are $17006112,6298560$, three times those at C.

Every pattern containing A has exactly one A-marked class. Each $BCCC$ has a unique B line. For repeated pure B patterns the successive stabilizers in decreasing order have ratios greater than $p+1$ except for a single tie:
\[
\begin{array}{c|r|r|r}
p &\multicolumn{3}{c}{s}\\\hline
3&12273481091520&765275040&76527504\\
5&187500000&25000&25000\\
7&4235364&2058&
\end{array}
\]
At five the tie comes from positions $20,21$, each alone in its block and with $|C_N(y_i)|=1250$. The pointwise centralizer is contained therein. Hence the marked stabilizer induces a nontrivial transvection, fixing the mark and cycling all five other lines. This holds at every marking of such a plane by the ratio test. Transvections fixing two different lines already give transitivity, so the two marked classes remain distinct. This finishes the count.
\end{proof}

\subsection{The three-groups.}
\begin{thm}\label{thm:3class}
The complete list of Monster three-groups satisfying the integral conjecture, up to the indicated tests of embedding, is as follows.
\begin{enumerate}
\item The trivial group, all groups of order three, and the cyclic group of type $\cl{9A}$.
\item The elementary planes of types $AABB$, $ACCC$, and $BCCC$ with the $B$ line in Thompson class $3\mathrm C$.
\item Elementary groups of order $27$ all of whose planes occur in the preceding item. These exist. Each has a plane of type $AABB$ and all nine lines outside it have class $\cl{3C}$.
\end{enumerate}
No nonabelian three-group succeeds.
\end{thm}
\begin{proof}
Here is the plane count. We distinguish three types with four $B$ lines by the numbering of \cite[Proposition~5.1]{Wilson} and write $W,V$ for the two actions associated with $BCCC$.
\[
\begin{array}{c|l}
\text{positive}& AABB,\ ACCC,\ BCCC(V)\\
\text{negative}& AAAA,\ AAAB,\ ABBB,\ BBBB(\mathrm i),\
 BBBB(\mathrm {ii}),\ BBBB(\mathrm {iii}),\ BCCC(W).
\end{array}
\]
Indeed the blocks $3,19,26$ of Lemma~\ref{lem:markedplanes} are the pure cases in the indicated order. Position 3 is in the extraspecial group, 19 is the case of Theorem~\ref{thm:doublelocal}, and 26 projects to $W$, as do $27,28$ for $ABBB$ and 22 for the first $BCCC$. Position 30 gives $V$. Apply Theorems~\ref{thm:oddflags}, \ref{thm:short3}, \ref{thm:aabb} and Proposition~\ref{prop:accc}.

\lead{Groups of order $27$.}
A cyclic group contains $\cl{9B}$. In a noncyclic group with every proper subgroup good, an element of order nine, if present, has cube a central B element by the power maps. For a nonabelian group of exponent three a central C line is impossible, since it would be the derived group in a subgroup of $C_\M(c)=\langle c\rangle\times\mathrm{Th}$, $c$ of type C. Nor can its centre be an A line. Indeed conjugation cycles the other three lines of each plane through the centre, forcing them all to be C.

Take $Q\times J$ of index eight in $(3^{1+2}{:}2^2\times G_2(3)){:}2$ of \cite{CT}, $Q$ extraspecial of order $27$ and $J=G_2(3)$. The three short nonidentity odd-order classes of length at most 27 have lengths $2,12,12$ and types $A,A,C$, hence exhaust $Q-\{1\}$. Thus two lines modulo its A centre have C lifts. If $x$ is such a lift, then $xJ$ contributes $59697$ C elements, since $J$ is perfect and lies in the Thompson factor of $C_\M(x)$, where diagonal products of order three have type C. Multiplying by twelve accounts for all $716364$ C elements of the table (positions $4,17,36,44,103$, \texttt{triple.py}).

By Lemma~\ref{lem:markedplanes} take one of the planes to be $\langle Z(Q),x\rangle$. Its pointwise centralizer is this plane times $J$ by its order $9|J|$ \cite[\S2]{Wilson}. The transvection of a remaining generator $y$ is realized in $Q$, so $y\in Q\times J$. The $Q$-components of $y,xy,x^2y$ cover the three other lines modulo the centre, contradicting the count of C lifts.

\lead{Central B.}
An elementary three-space with every plane good contains B. Otherwise either all lines have type A, or the index-three subgroup without C in \cite[Proposition~2.1]{Wilson} has type $AAAA$. In all remaining cases therefore take a central B line $\langle b\rangle$, using cubes if necessary. The group meets $E=E_b$ just in $\langle b\rangle$ by Theorem~\ref{thm:short3}. Its quotient is a plane in $2.\mathrm{Suz}$ of types $U,V$ only, by the plane list and Lemma~\ref{lem:jordan}. At most one line is $U$ by Lemma~\ref{lem:syl}. Cubing is a homomorphism here, so a nonzero cube map would require three lines with lifts of order nine, hence three $U$ lines. Thus the group has exponent three. If all lines have type $V$ the group fails by Theorem~\ref{thm:oddflags}. Otherwise the preimage of $U$ is $AABB$ and conjugation cannot cycle its three lines off $b$. Thus the group is abelian.

\lead{Realization and simultaneous conjugacy.}
Pull back a mixed plane to $C_\M(b,\sigma)$, with kernel $\langle b\rangle$. As in Lemma~\ref{lem:jordan}, the positions in $N_\M(\langle b\rangle)$ are as follows (\texttt{triple.py}).
\[
\begin{array}{c|c|c|c}
 \text{image}&h\sigma&(h\sigma)^2& |C_{N(\langle b\rangle)}(h\sigma)|\\\hline
 6\ (U)&55,56&20,21&58786560,\ 117573120\\
 8\ (W)&57,58&28,27&419904,\ 209952\\
 10\ (V)&66&30&12960
\end{array}
\]
Over $U$ the three lifts have order three, two A and one B, by the inverse centralizer orders and the fusions. Over $V$ they all have type C. More generally a lift over $V$ whose cube is in $\langle b\rangle$ has label in the kernel of the norm on $A'=E/\langle b\rangle$, hence in the image of the difference since $V$ acts freely. It is therefore conjugate by $E$ to one of these C lifts. The pullback is again abelian by $AABB$.

Write $t$ for the second B generator of the pullback. It is a fixed-point-free Leech rotation by comparison with the representative of Section~\ref{sec:aabb}: $t\sigma$ has position 56, and two conjugate products with cube $\sigma$ are conjugate under its centralizer. Using $t$ in place of $b$, the three C lifts on any plane of type $BCCC$ again project to $V$, since the commuting lifts over $W$ have no C by the table. Hence all planes pass.

Conversely, modulo $\langle b\rangle$ the lifts of a mixed plane are graphs of cocycles with values in $A'$ by Lemma~\ref{lem:jordan}. The cocycle restricts to a coboundary on $t$: the A lift at 20 is conjugate to a commuting one, and the linear complement preserves zero. Kill its value first on a generator $g$ of type $V$ by freeness. The remaining value on $t$ belongs to
\[
        \ker(g-1)\cap(t-1)A'=(t-1)\ker(g-1).
\]
Indeed the simultaneous module of Lemma~\ref{lem:syl} is $2(J_2(t)\otimes J_3(g))$ also for the label action, by duality and transport across the automorphism in Lemma~\ref{lem:jordan}, which preserves each line type. This proves the required conjugacy in a single step fixing $g$.

\lead{The last norm.}
Over $\Z_3$ we have
\[
           \La\simeq
           (I_b\otimes I_t\otimes\Z_3[\langle g\rangle])^{\oplus2}.
\]
Indeed both norms vanish, and reduction by $b-1$ gives the two mixed blocks just used. Lift two generators and compare ranks. In $\La/2\La$ each nontrivial irreducible occurring has multiplicity two (the characters have nontrivial restrictions to both $b,t$, and arbitrary restriction to $g$). Thus the ground representation is permutation with one fixed label, as in Section~\ref{sec:aabb}.
By Lemma~\ref{lem:lists} it remains to work modulo proper induction. Nonzero momenta disappear since $b$ has no fixed vector. In each summand the three $I_b\otimes I_t$ factors are cycled by $g$, so only equal degrees in a typical factor survive. By Lemma~\ref{lem:ternaryosc}, degrees at least three on each copy give permutation modules without a fixed point under $\langle b,t\rangle$, and degree two gives just the unit modulo proper induction. In degree one the cycled tensor cube squares to the unit there by the same argument on $(I_b\otimes I_t)^{\otimes2}$, a unit plus permutation terms without fixed points. Both summands therefore give the same sign. Equation~\eqref{eq:odd} now has polynomial $(1\pm X^3+X^6)^2$ with the corresponding parity, the successful mixed-plane pair in Section~\ref{sec:primary}. This proves sufficiency.

Larger abelian groups of exponent at least nine contain a cyclic group of order $27$ or $C_9\times C_3$. A four-space with all hyperplanes passing would give $40\cdot2$ incidences with A lines, impossible since each line lies in thirteen hyperplanes. In a larger nonabelian group a cyclic nine lies in a group of order $27$ by the normalizer condition. At exponent three take a noncentral element of the second centre and an element not commuting with it. They have central commutator and are independent modulo the centre, hence generate a nonabelian group of order $27$.
\end{proof}

\subsection{How many minimal three-groups?}

\begin{prop}\label{prop:four27}
The minimal failures at three have the following sizes and numbers of Monster conjugacy classes:
\[
 \begin{array}{c|ccc}
 &C_9&C_3^2&3^{1+2}_{+}\\\hline
 \text{number}&1&7&4 .
 \end{array}
\]
For the extraspecial groups, all noncentral elements have type $\cl{3C}$. There are two quotient types and two lifting types for each.
\end{prop}
\begin{proof}
The cyclic and plane entries and the reduction to $27$ follow from Theorem~\ref{thm:3class} and its proof. That proof used only the proper subgroup tests to reduce a possible minimal failure at $27$ to a central B line $\langle b\rangle$ with quotient $H$ an all-$V$ plane in $G=C_\M(b)/E_b=2.\mathrm{Suz}$. Each such group fails by Theorem~\ref{thm:oddflags}.

\lead{The two plane orbits.}
For each $x$ of type $V$,
\[
            C_G(x)=Z_x\times D,\qquad Z_x\simeq C_3^2,\quad D\simeq 2.A_6.
\]
Here $Z_x$ is the three-part of the centre. Use \cite[\S4]{Wilson} or the maximal subgroup $K=(3^2{:}4\times 2.A_6).2$ of $G$ in \cite{CT}. To check the identification, the positions of order three in $K$ are $3,13,15,21,23$, of lengths $8,40,320,40,320$ with images $10,8,10,6,10$ in $G$. The eight points of the normal plane thus have type $V$, and their centralizers have the full order $6480$. In $D\simeq\SL_2(9)$ there are eighty elements of order three in the ten additive root groups. They account for the two short classes of length forty, since $D$ is characteristic in the pointwise centralizer and normal in $K$. The remaining nontrivial diagonal products have type $V$.
Put $S=Z_x\times T$, with $T$ one of the root groups. A diagonal element of order eight in $D$ acts by an order-four scalar on $T$ with orbits the four $U$ and four $W$ elements. The $72$ points off $T$ have type $V$. For any such $v$, $S$ is Sylow in $C_G(v)$, hence contains $Z_v$. Two central planes intersecting nontrivially coincide by the equal centralizer orders. They therefore form nine graphs over $Z_x$ with pairwise invertible differences.

Any all-$V$ plane $H$ through $x$ can be taken into $S$ and is a graph. If noncentral, it meets four distinct central graphs in lines. The four rank-one differences give distinct image lines in $T$, since otherwise some pair of central graphs would have singular difference. Choose the mark $v$ on $H$ giving a $U$ image, and conjugate $v,S$ back to $x,S$ ($T$ is intrinsic as the identity and the non-$V$ points). The diagonal element is transitive on the four graphs of kernel $\langle x\rangle$ and image of type $U$. Thus there is one noncentral class. Both classes occur and the distinction is preserved by the outer automorphism.

\lead{The two lifts in each orbit.}
Modulo $\langle b\rangle$ we work in the semidirect product with label space $A'=E/\langle b\rangle$ and the splitting from $C_\M(\sigma)$. Lifts up to label conjugacy correspond to $H^1(H,A')$. Fix a basis $x,y$ of $H$. Since $x$ acts freely on $A'$ we can kill the value on $x$. The remaining value on $y$ belongs to $W=(A')^x$. The relations give exactly
\[
              H^1(H,A')=\ker(1+y+y^2\mid W)/(y-1)W .
\]
All lifts of the plane give groups of exponent three by freeness on each line and conjugacy there to the zero lift. Every element off the centre is therefore C, so the group is nonabelian by \cite[Proposition~2.1]{Wilson}. Its four planes are $BCCC(V)$, proving minimality. Its centre is characteristic. The normalizer preserves the zero class, by the splitting modulo labels.
The four-space $W$ admits a transitive action of $D$ on nonzero vectors. Indeed $D$ acts faithfully since its central involution negates $W$ and $D$ is quasisimple. A vector stabilizer has odd order by the unique involution, and order prime to five since an element of order five needs four dimensions over $\F_3$. Its order is at most nine, proving transitivity. Thus $Z_x$ acts trivially on $W$, since its nonzero fixed subspace is $D$-stable. For $H=Z_x$ we get $H^1=W$ and exactly two orbits.

For noncentral $H$ the action of $y$ on $W$ has two blocks of size two. Indeed the restriction to $H$ is the second all-$V$ module in Lemma~\ref{lem:syl}: the first would give trivial action on $W$, impossible by faithfulness of $D$. The two possibilities on $W$ also follow immediately from the presentations in the logarithmic variables. The cohomology has dimension two. To see transitivity on its eight nonzero vectors choose a generator $r$ of the four-complement in $K$ centralizing $D$, and the diagonal element $d$ of order eight above. The actions of $r$ on $Z_x$ and of $d$ on $T$ have minimal polynomial $X^2+1$. Each of $rd,rd^{-1}$ therefore fixes eight graphs of invertible intertwiners from $Z_x$ to $T$, which are disjoint sets since $d^2$ acts by negation on $T$. At most eight of the sixteen are central. On one of the noncentral planes thus normalized we have an operator whose fourth power is the central involution of $D$, also that of $G$. This negates the two-dimensional cohomology, so the operator has a single orbit of length eight off zero. The two lifting orbits follow for every noncentral plane. See also \texttt{four27.py} for small arithmetic checks.
As an additional check, \texttt{ternlift.py} reduces the tripled site lattice directly over the Eisenstein integers localized at $1-\omega$. The pivot valuations are $0,1^5,2^5,3$. For each of the $630$ planes in Lemma~\ref{lem:syl} solve for the two cocycle values by the cube and commutation relations, dividing by coboundaries. The dimensions of $H^1$ and of its kernel on restriction to all lines are $(2,0)$ on the $144$ mixed planes, $(4,4)$ on $54$ all-$V$ planes and $(2,2)$ on the other $432$. The actual site lifts commute exactly in the first family.
\end{proof}

\section{Symmetry of the ternary multiplicity spaces}\label{sec:3ext}
For $D=P\rtimes\langle h\rangle$ at three, $h$ may permute the lines of $P$. We calculate the tests of Lemma~\ref{lem:fullmark} without choosing a fixed Tate flag. First suppose that $P$ is noncyclic, good and contains a B line.
Write $b,t$ for generators of the two $B$ lines when both occur, and $b$ when there is only one. Write $g$ for the generator of a complementary $C$ line if there is one. This line can be chosen stable under $h$, because the subspace with no $C$ lines is invariant and $h$ has order prime to three. Use the following three rows:
\[
\begin{array}{c|c|c|c|c}
 &P& L& s&d\\\hline
 \mathrm{I}&AABB&I_b\otimes I_t&1&6\\
 \mathrm{II}&BCCC(V)&I_b&3&4\\
 \mathrm{III}&|P|=27&I_b\otimes I_t&3&2.
\end{array}
\]
Here the last row assumes the positive group of Theorem~\ref{thm:3class}. The action of $h$ on the indicated generators of $B$ lines is a signed permutation. Let $\nu$ be the product of its signs, \emph{without} the sign of the permutation. Write $P_0$ for the group generated by those lines.

\lead{Moving the complement.}
We may take $h$ in $C_\M(\sigma)$ in the models already chosen. Indeed $\sigma$ has central image in the normalizer of the line of $b$ modulo $E_b$. Thus for $h$ fixing this line the discrepancy lies in $C_{E_b}(P)\le O_3(C_\M(P))$. For interchange, $\sigma$ maps to the central involution of
\[
 C_\M(P_0)/O_3(C_\M(P_0))\simeq 2.\mathrm U_4(3)
\]
by the same centrality and \cite[\S2]{Wilson}. Intersect the normal three-subgroup with $C_\M(P)$ to obtain the same assertion. Modulo $O_3(C_\M(P))$ the images of $h,\sigma$ therefore generate an abelian group of order prime to three. In its preimage take a complement containing $h$, then conjugate the lift of $\sigma$ back to $\sigma$ by the normal three-subgroup, using Schur--Zassenhaus twice.

\lead{The residual form.}
The ground multiplicity of the unit is one modulo relative terms by the preceding permutation calculations. Choose the simultaneous sign of the Leech and ground matrices to fix it. The action there is a sign by the perfect ground pairing, which descends by permutation. The matrices now have $|h|$th power one, and the odd rotations lift uniquely.

Write $A=L$ for $s=1$, and $A=L\otimes\Z_3[\langle g\rangle]$ otherwise. By \S\S\ref{sec:aabb}, \ref{sec:accc}, \ref{sec:3classification}, $\La_3\simeq A^d$. Identify $A$ with the local ring $\Z_3[P]$ modulo the norms of the B generators, giving each ideal factor the cyclic basis with its single sum relation, inversion acting on subscripts. Use this action on $A$ together with interchange and conjugation on the regular labels. The rest of the action lifts
\[
                \Xi=\La_3/(3\La_3+\textstyle\sum_{a\in P}(a-1)\La_3).
\]
Indeed take the unique lift of this prime-to-three representation over $\Z_3$, average a lift of the generator map and use Nakayama. The product of the ideal determinants and regular dot product is a perfect pairing on $A$ of multiplier $\nu$. Compare with the Leech pairing and reduce modulo the local radical. The induced form on $\Xi$ has multiplier $\nu^{-1}=\nu$ and is alternating in II, symmetric otherwise, since the ring involution is trivial on the residue field. Thus with $\lambda_i$ the lifted eigenvalues on $\Xi$ and $z^2=\nu(h)$ the list
\[
                            Y=(z\lambda_1^s,\ldots,z\lambda_d^s)
\]
is reciprocal, with even sign multiplicities in II.

\begin{prop}\label{prop:complement}
For the three rows of the table the extra tests of Lemma~\ref{lem:fullmark} are precisely the two signs in~\eqref{eq:odd}, at $p=3$ and with polynomial
\[
  \begin{cases}
        \prod_{y\in Y}(1+y X^s+y^2 X^{2s})&\mathrm{I},\mathrm{III},\\
        \prod_{y\in Y}(1+y X^s)&\mathrm{II}.
  \end{cases}
\]
\end{prop}
\begin{proof}
At $s=1$ retain $L$, and at $s=3$ its tensor cube cycled by $g$. In either case the square leaves one unit on $P$ and $h$ acts on it by $\nu$: use the alternating line in each ideal square, with ordinary permutations on the product of these lines. The rest is relative as in the proofs for $P$ alone. The retained type is distinct from the unit, since restriction to $b$ has zero even Tate group by the odd number of copies of $I_b$ in the tensor.

On $P_0$ in each typical factor for $L^d$, the multiplicities form the truncated polynomial algebra with linear cubes zero for two ideals, and the exterior algebra for one ideal. Indeed Lemma~\ref{lem:ternaryosc} leaves degrees $0,1,2$ with multiplication onto the last by the two determinants. For one ideal Proposition~\ref{prop:ext} leaves $0,1$ with interchange $-1$ on the retained part of the tensor square. Take products for the $d$ copies. This calculation is intrinsic: work modulo the trace radical as in \S\ref{sec:pure13}. It kills the relative terms by their ranks and leaves the generator matrices on $L$, since the endomorphism ring is the local norm quotient and its radical has zero trace modulo three. Thus multiplication from degree one determines every matrix. The coefficient of a retained degree $a$ is multiplied by $z^a$, accounting also for the determinant twist in every pair.

For $s=3$ work first over $\Z_3$. The regular labels give three identical factors. Upon tensoring cyclically only constant triples of summands survive, since nonconstant triples have proper stabilizer. For a relative summand induced from $K<P_0$, even its constant triple disappears: split by triples of cosets of $K$. No triple is fixed by $P_0$. On the remaining multiplicities a matrix entry $u$ becomes $u^3$ modulo three, the coefficient between constant triples. Indeed after identifying types, the entry before cubing is an endomorphism of the unit or $L$. The tensor cube of a radical entry is radical on the surviving type by taking powers, and mixed terms in the expansion about the scalar factor through proper induction by cycling. More explicitly a cyclic sum of maps is the transfer from $P_0$ and factors through $\Ind_{P_0}^P$ of the restricted source. Reversal of the labels uses the chosen permutation on the retained tensor and fixes each constant triple of multiplicities. The eigenvalues are therefore cubed, degrees tripled and determinant signs unchanged. This proves the formula also for nonsplit eigenvalues.

Nonzero momenta vanish by $b$, even after negation projection, and negation on oscillators uses the same parity since $s$ is odd. The normalized ground line and~\eqref{eq:odd} finish the proof.
\end{proof}

\subsection{The spectral test on the three multiplicity spaces.}

\begin{thm}\label{thm:multitest}
Use the data of Proposition~\ref{prop:complement}. Both additional functions are finite-level Hauptmoduln if and only if the spectrum $Y$ is rational and avoids the following multisets up to simultaneous negation. An entry $j$ denotes the set of all primitive $j$th roots once, and exponents are multiplicities of entries.
\[
\begin{array}{c|l}
\mathrm I& 1^5\,2,\quad 1^4\,4,\quad 1^3\,2\,4,\quad 1^2\,8,\quad
           1^2\,10,\quad 1\,2\,5,\quad 4\,5\\
\mathrm{II}&1^2\,4\\
\mathrm{III}&\text{none}.
\end{array}
\]
Rationality here means that the characteristic polynomial has rational coefficients. One only needs to test spectra that actually arise.
\end{thm}
\begin{proof}
First suppose both functions invariant under some $\Gamma_0(N)$. The theta argument of Section~\ref{sec:galois} realizes every Galois automorphism of the roots in $Y$. To spell this out, use the scaling $\tau\mapsto s\tau$. Each reciprocal pair for the single linear factors in II contributes $J(w,s\tau)/J(w,3s\tau)$ with the appropriate sign of the eigenvalue $\exp(2\pi i w)$. For the three-term factors in I and III take the quotient of this expression for $(3w,3s\tau)$ by that for $(w,s\tau)$. The leading powers give $q^{-1}$ on the whole product. Single sign eigenvalues in I and III are separate eta quotients $R(s\tau)$ or $R(2s\tau)/R(s\tau)$, with $R$ as in Section~\ref{sec:nine}. For the odd-frequency products divide the product at $\tau/2$ by that at $\tau$. Choose the lower-left entry divisible by all levels involved and large multiples of the squared eigenvalue orders, as in Section~\ref{sec:galois}.

The sum of the two functions determines all the even coefficients of the polynomial in Proposition~\ref{prop:complement} inductively given the earlier coefficients, and their difference determines the odd ones. Indeed at each degree the only new coefficient comes from the frequency one factor. Thus the polynomial is rational. This determines $Y$ in II. In the other rows the multiset of roots of each trinomial in $X^s$ consists of the inverses of $y$ multiplied by the two primitive cube roots. The prime-to-three part recovers $y^{-1}$. This proves necessity of rationality.

Write $\prod_{y\in Y}(1-yX)=\prod_j(1-X^j)^{a_j}$ and define $A$ by
\[
     A=\prod_j D(sj\tau)^{a_j},\qquad
     D(\tau)=\begin{cases}R(\tau)&\mathrm I,\mathrm{III},\\
                         \eta(\tau)/\eta(3\tau)&\mathrm{II}.\end{cases}
\]
Let $B$ mean the same product for $-Y$, and put $V_A=A(\tau/2)/A(\tau)$, $V_B=B(\tau/2)/B(\tau)$. Since the cube permutes the eigenvalues, the two functions are
\[
                         (A+B\pm(V_A-V_B))/2 .
\]
In I, for the seven excluded multisets in order, the following table gives a sign, a leading rate $r$ at $\tau=i/u$ and, when needed, the next exponent in $x=\exp(-2\pi u)$. Every displayed nonzero coefficient is one.
\[
\begin{array}{c|rrrrrrr}
 &1^5\,2&1^4\,4&1^3\,2\,4&1^2\,8&1^2\,10&1\,2\,5&4\,5\\\hline
 \text{sign}&+&+&+&+&+&-&-\\
 r &1/12&5/72&1/24&5/144&2/45&1/60&1/360\\
 \text{next}&1/36&-&1/72&-&-&1/180&>2r
\end{array}
\]
For the check replace each $\eta(j\tau/l)$ by its inverted product with exponents $l/j$. All leading multipliers cancel within each quotient. By the simple-pole argument of Section~\ref{sec:joint}, $1/r$ must be integral, and with leading coefficient one the expansion must be the original series in $x^r$. This eliminates all seven, since in the last case the original $q^2$ coefficient is $-1$.

For all rows left, including the exclusion in II, the two functions are $[A],[B]$. Here are details of the short eta check. Generate the rational spectra as products of cyclotomic factors with indices prime to three of total degree $d$, requiring even multiplicities of the two sign roots in II. There are $18,6,3$ respectively up to negation. Only indices at most $2d^2$ are required. Test
\[
                    [A]-[B]=V_A-V_B
\]
after replacing $\tau$ by $2\tau$. Use level $18\operatorname{lcm}(2,|Y|)$ times $1,3,9$ respectively, doubling until the eta criterion holds. The maximum pole bounds by the rule of Section~\ref{sec:nine} are $36,114,84$. All comparisons through the bounds agree, see \texttt{prime3tests.py}. In the excluded case of II, $B$ has leading rate $5/432$ at zero, proving the exclusion.
For the $11,5,3$ remaining pairs use Proposition~\ref{prop:returns}. In order the total numbers of polar cusps on both products are $124,117,102$, all successful, with largest projective moduli $126,90,108$ respectively (\texttt{returnmap}).
\end{proof}

\subsection{Redundant tests at three.}

\begin{lem}\label{lem:omit}
Once the tests on proper subgroups pass, rows II and III of Theorem~\ref{thm:multitest} always pass. This also holds in row I when $h$ fixes one $B$ generator and inverts the other.
\end{lem}
\begin{proof}
Use the notation of Section~\ref{sec:3ext}. In III pass to the invariant plane $P_0$ of type $AABB$. Its multiplicity space has spectrum $2X+\epsilon X$ as a multiset sum, where $X$ denotes the spectrum of $z\Xi$, and $\epsilon=1$ or $-1$ according as $h$ fixes or reverses $g$. Indeed the three regular labels give one fixed point and either two more fixed points or a transposition. All spectra are taken up to overall sign. The operator on multisets given by twice the identity plus either the identity or negation of the roots is injective, by considering each pair of opposite roots. It commutes with Galois automorphisms. Hence $X$ is rational. Cubing permutes the eigenvalues of $\Xi$ since the representation is defined over $\F_3$. This proves the claim in III.

In II restrict to the $B$ line. On $A_b=\La/(1-b)\La$ (using the corresponding rotation for $b$), the normalized spectrum is again $2X+\epsilon X$ up to sign, since $\beta^{-1}=\pm z$. Theorem~\ref{thm:normalizer} implies rationality. The exceptional $X=\pm(1^2\,4)$ would make $h^2$ act on $A_b$ with six eigenvalues of each sign. Here $h^2$ centralizes $b$ and the two choices of sign on the original Leech matrix give the same square. By Lemma~\ref{lem:faith} this square has order two modulo $\langle b\rangle$, hence order two. The coefficient in weight two of the ordinary trace of $bh^2$ is then
\[
    \Tr(h^2\mid\textstyle\bigwedge^2 A_b)-\Tr(h^2\mid A_b)=-6
\]
by the commuting Tate trace formula (or the even and odd coefficients in Theorem~\ref{thm:normalizer}). But at order six with square of type $B$ the only possibilities are $78,-2,6$ by \cite{CT}. This eliminates the exception.

In the stated part of I take $b$ to be the inverted generator. Its normalized spectrum is twice $X$ since $t$ is fixed. The line test forces rationality and invariance under negation. No excluded multiset of row I has both properties.
\end{proof}

\section{Two seven-dimensional algebras in the Thompson quotient}\label{sec:tt}
Take $P=\langle a,c\rangle$ of type $ACCC$ with $a$ of type A, and $D=P\rtimes\langle h\rangle$ with $h$ of order prime to three. We may choose the line of $c$ invariant by coprime splitting.

\begin{thm}\label{thm:tt}
In characteristic three take degree-zero Tate cohomology along $c$ and then invariants modulo norm along $a$, over $k=\overline{\F}_3$. Divide the original weights by three, using the compressed products of \cite{GL}. The resulting graded vertex algebra is
\[
                  \overline V_{A_2}\otimes\overline V_{A_2},
\]
where a bar denotes the reduced vertex algebra over $k$. Its first positive weight is a sum of two simple seven-dimensional Lie algebras. The subgroup $G_2(3)$ of the pointwise centralizer acts on them by two inequivalent faithful actions. An element of $\mathrm{Th}$ normalizing $\langle a\rangle$ and inducing inversion interchanges the two ideals.

Every additional test at this plane is a finite-level Hauptmodul. If $h$ is replaced by its Thompson component, then for the six inner orders $m=1,2,4,7,8,13$ the functions $F_h$ satisfy
\[
 \begin{array}{c|rrrrrr}
 m&1&2&4&7&8&13\\\hline
  F_h(\tau/3)^3&
 T_{\cl{3A}}+42&T_{\cl{6C}}-6&T_{\cl{12A}}+6&
 T_{\cl{21A}}&T_{\cl{24A}}&T_{\cl{39A}}+3 .
 \end{array}
\]
For the three outer orders $2,4,14$, take $F_h(\tau/6)^6$ instead and the entries for $m=1,2,7$ respectively.
\end{thm}
\begin{proof}
The test of Lemma~\ref{lem:fullmark} is the Brauer trace on the stated quotient. Either operation retains exactly the fixed permutation labels, with maps reduced on these labels. The action of $S_3\times\mathrm{Th}$ normalizing the line of $c$ factors on the first quotient through $\mathrm{Th}$ by Proposition~\ref{prop:th}. We have $a\in\mathrm{Th}$ by \cite[Proposition~2.1]{Wilson}.

\lead{Two copies of the reduced algebra.}
On the first quotient in compressed weight one, $a$ has Jordan blocks $1^{14}3^{78}$ by the permutation calculation above and dimension $248$. This determines its class in $E_8(k)$ by \cite{Law} with correction, as used in \cite[proof of Proposition~4.1, pp.~9--10]{CST}. Conjugacy lifts by \cite[Theorem~6.3]{GL}. Use $E_8$ in the form $A_2^4$ with discriminant glue $(u,v,u+v,u-v)$ over $\F_3$, even unimodular since every nonzero word has weight three. Rotate the first two summands by order three. This Weyl element lifts with odd order. The fixed lattice $K=A_2^2$ gives twelve fixed roots, the rest forming triples. On the Cartan the norm has image $3K^\vee$ by primitivity, of rank two modulo three, so two regular blocks occur. These exhaust the difference rank since the motion has dimension four. This gives the required blocks.

Over $\Z_3$ lift those regular blocks and split by adjunction, leaving two trivial directions. Thus the algebra of $K$ surjects onto invariants modulo norm. Only fixed momenta survive. Fixed oscillator monomials come from trivial directions and products over triples of coefficients at a common index $j$, the latter obtained modulo norm as the coefficient at $3j$ for the sum direction. The kernel is the radical of the standard pairing on $V_K$. Indeed the pairing in the ambient lattice algebra is perfect, and on a permutation module the radical on invariants is precisely the norm image by adjunction or the fixed labels. The reduced quotient factors over the two orthogonal summands.

For one $A_2$ the same argument with the determinant-four lattice $D_4$ and triality gives one ordinary oscillator and one at triple frequencies. The central root and sum of outer roots have Gram entries $2,-3,6$, giving exactly $A_2$. By \cite[Propositions~5.5, 6.1 and Theorem~6.3]{GL} the first weight $\mathfrak{sl}_3(k)/kI$ generates and has full automorphism group $G_2(k)$ acting on the algebra. Automorphisms of the product can only permute the two simple ideals and act on the two factors.

\lead{The actions.}
The Thompson normalizer of the line of $a$ is $(3\times J){:}2$, $J=G_2(3)$, with quotient $J.2$. In this table in \cite{CT} position $2$ fuses to Thompson position $3$ with the correct centralizer order. At the prime-to-three positions we have
\[
\begin{array}{c|rrrrrr|rrr}
 &1&3&14&24&26&38&41&42&48\\\hline
 G_2(3).2&1&2&7&11&12&17&18&19&25\\
 \mathrm{Th}&1&2&6&12&13&23&2&7&24 .
\end{array}
\]
The simple group $J$ preserves both summands. On them the trace at a prime-to-three element of $J$ agrees modulo three with that on the $248$-space, by freeness of the discarded triples in each eigenspace. At orders two and four the latter traces are $-8,8$, from $[q^2]T_{\cl{6F}},[q^2]T_{\cl{12D}}$ by fusion in $S_3\times\mathrm{Th}$.

Every element of order $m$ prime to three in $G_2(k)$ is conjugate to the diagonal torus on $A_2$, which has the full rank two. On the seven-space the lifted eigenvalue exponents modulo $m$ are
\[
                        0,\quad\pm i,\quad\pm j,\quad\pm(i+j).
\]
At an involution the trace is $-1$. Thus both actions are faithful, since of $14,6,-2$ only $-2$ is congruent to $-8$. At four the two possible traces are $3,-1$, and the congruence forces one of each.

For completeness every element of $J$ of prime-to-three order is conjugate to its cube, by \cite{CT}. Enumerate $i,j\bmod m$ with $(i,j,m)=1$ and the displayed multiset invariant under multiplication by three. Permute $i,j,-i-j$ and change their signs simultaneously to take representatives. This preserves the theta functions below, by the symmetries of the three roots with sum zero. The possibilities for the triples are
\[
\begin{array}{c|l}
1&(0,0,0)\\
2&(0,1,1)\\
4&(0,1,3),\ (1,1,2)\\
7&(1,2,4)\\
8&(1,2,5),\ (1,3,4)\\
13&(1,3,9),\ (2,5,6).
\end{array}
\]
In $J$ the two order-thirteen positions $22,23$ are interchanged by squaring and fuse in $J.2$. Squaring an order-thirteen triple interchanges the two spectra, so the outer action cannot preserve each ideal. Thus it swaps them. At order thirteen we obtain both spectra together. At order eight the two triples square to different order-four triples, so again we must take one of each. This establishes the actions.

\lead{The full character comparison.}
Write $\zeta_m=\exp(2\pi i/m)$ and
\[
   \theta_{i,j;m}(\tau)=\sum_{x,y\in\Z}
       \zeta_m^{ix+jy}q^{x^2-xy+y^2},\qquad
   f_{i,j;m}=\frac{\theta_{i,j;m}}{\eta_1\eta_3}.
\]
This is the graded trace on one factor with prefactor $q^{-1/6}$ by the oscillator calculation. For an inner element take $F_h(\tau)=f_{i,j;m}(3\tau)f_{i',j';m}(3\tau)$ with the two indicated triples (repeat the unique one if necessary). For an outer element take $F_h(\tau)=f_{i,j;m}(6\tau)$ for its square on one factor. Indeed the trace of a swap composed with two operators is the trace of their product on equal degrees, also for Brauer traces: diagonalize the product, and the two-dimensional orbits of unequal basis labels have opposite eigenvalues.

\lead{Comparison.}
We give details of modularity and the finite comparisons. Let $z$ be the vector pairing with the simple roots as $i/m,j/m$, with
\[
                       Q(z)=\frac{i^2+ij+j^2}{3m^2}.
\]
For $\gamma=\left(\begin{smallmatrix}a&b\\d&e\end{smallmatrix}\right)\in\Gamma_0(3m)$, the transformed theta function after weight one slash is the theta function with parameter $ez$, times
\[
                  \left(\frac{-3}{e}\right)
                           \exp(-2\pi i\,deQ(z)).
\]
Indeed use the Jacobi transformation for the even lattice $A_2$. It follows directly by Poisson summation on inversion for the three discriminant cosets, with common factor $\exp(2\pi i d(d\tau+e)Q(z))$ on the shifted argument. Translation acts by the norms of the cosets. Thus the mixing matrix is the same as for zero argument, preserving the zero component with character $(-3/e)$ at level three (the lower unipotent of step three acts trivially, and together with translation and the central sign generates $\Gamma_0(3)$ by reduction). Shifting the summation variable by $dz\in A_2$ gives the formula. The same transformations give holomorphy at all cusps, by completing the square.

Consequently the functions $F_h$ are invariant on some $\Gamma_0(N)$. One may take $N=108m^2$, by the eta criterion and the fact that unit powers permute the indicated spectra with their theta functions. For the outer square cases the one theta character cancels that of $\eta_6\eta_{18}$. For the powered functions in the table take respectively
\[
                         L=3,6,12,21,48,39,
\]
with the same entries for the corresponding outer cases. Indeed $3L(Q(z)+Q(z'))$ is integral in each row and the common denominator $\eta_1^6\eta_3^6$ has trivial character at level three. The numerator is holomorphic of weight six. Hence the total pole degree on $X_0(L)$ is bounded by $\psi(L)/2$. For the comparison with the indicated Monster functions the bound $3\psi(L)/2$ suffices as in Section~\ref{sec:nine}. In \texttt{ttcheck.py} the comparisons agree through the respective exponents
\[
                         6,\ 18,\ 36,\ 48,\ 144,\ 84 .
\]
One can take the rational trace average in the theta products since unit powers merely permute the factors up to symmetry. This establishes the identities. The kernel argument, with translation by $1/3$ or $1/6$, completes the proof.
\end{proof}

\subsection{Six minimal failures from a plane.}\label{sec:plane6}
There is more information in the signed trace than in the pair of functions. The pair is insensitive to changing $h$ to $\sigma h$. The individual line tests can change.

\begin{thm}\label{thm:plane6}
There are precisely six classes of minimal failures with normal elementary abelian Sylow three-group $P$ of order at least nine and nontrivial cyclic coprime complement $\langle h\rangle$. All have $P$ of type $AABB$. Write $m=|h|$ and $T$ for the Brauer trace on $\Xi$ with the sign of \S\ref{sec:3ext}. The action is on the two B generators, chosen up to signed permutation.
\[
\begin{array}{c|c|c|c}
m&\text{action}& Y\text{ up to sign}&T\text{ or }|T|\\\hline
2&\text{interchange}&1^5\,2&+4\\
4&\text{interchange}&1^3\,2\,4&+2\\
4&-I&1^4\,4&-4\\
8&-I&1^2\,8&+2\\
8&\text{quarter turn}&\text{six primitive eighth roots}&|T|=3\sqrt2,\sqrt2
\end{array}
\]
Each signed trace, or absolute trace in the last row, specifies one class within its row.
\end{thm}
\begin{proof}
By Lemma~\ref{lem:omit} and Theorem~\ref{thm:tt} the extra test must be on $AABB$. Every subgroup has complement conjugate into $\langle h\rangle$ by coprime conjugacy. Thus for minimality test the proper powers, the lines they stabilize and the cyclic criterion. Other primes see only cyclic groups since a normal Sylow subgroup at such a prime injects into the cyclic quotient.

\lead{The acting group.}
Use the realization with $\sigma$ of Section~\ref{sec:3ext} and write
\[
      Q=N_\M(P)\cap C_\M(\sigma),\qquad R=O_3(C_\M(P)).
\]
Then $N_\M(P)=RQ$ by coprime conjugacy on the lifts of the central involution modulo $R$ as in \S\ref{sec:3ext}. In fact $R=P C_{E_b}(t)$. The action of $t$ on $E_b/\langle b\rangle$ has six fixed dimensions by \S\ref{sec:v9} and the six ideal factors on $A_b$. For each fixed label the unique lift inverted by $\sigma$ must be fixed by $t$, which commutes with $\sigma$. All other lifts differ by elements of $\langle b\rangle$. Thus $P C_{E_b}(t)$ is normal in $C_\M(P)$ of the requisite order $3^8$ by \cite[\S2]{Wilson}. Also $R\cap Q=P$ since $\sigma$ inverts labels. The map $Q/P\to N_\M(P)/R$ is therefore an isomorphism. Coprime conjugacy over the respective kernels shows that counting cyclic complements in $Q$ neither separates nor identifies any extra classes.

The signed Leech action identifies $Q$ with $N_{\mathrm{Co}_0}(P)$ for the lifted rotations. The sign normalization on the single ground multiplicity is multiplicative even at three. The kernel on projection to $\mathrm{Co}_1$ is $\langle\sigma\rangle$ by the fixed-point-free $b$, and $\sigma$ maps to $-1$. Lift any normalizing isometry by coprime conjugacy over the two-kernel.

In the table $(3^2\times 2).\mathrm U_4(3).D_8$ in \cite{CT} the normal plane has Leech traces $6,-12$ at $3,5$. It gives our plane by Lemma~\ref{lem:markedplanes}. For equality of normalizers, in $6.\mathrm{Suz}.2$ normalizing the line of $b$ there is just one noncentral position of order three and trace $-12$, namely $11$. Its centralizer has order $117573120$. Allowing two images of $t$ and two choices of B line bounds $|Q|$ by four times this, exactly the table order. Thus $Q$ induces the full signed permutation group.

On $\Xi$ we obtain $Q/P\simeq\mathrm{GO}_6^-(3)$, using all similitudes. Indeed the multiplier is $\nu$. The pointwise kernel of the action on $P$, modulo $P$, is $2.\mathrm U_4(3)$ and acts faithfully since its centre acts as $-1$. Any kernel on $\Xi$ now injects into $D_8$ as a normal subgroup. If nontrivial it contains a unique element above $-I$, central in $Q/P$. But every involution reversing both generators has centralizer of order $11520$ in $Q$ (positions $76,77$), whereas such a central involution would have centralizer order $|Q/P|$ by coprime conjugacy. Compare orders for the isomorphism and the minus type. In particular $-I$ on $P$ implies determinant one on $\Xi$, since $-I$ is a commutator in $D_8$ and the pointwise kernel is perfect.

\lead{Which positions can contribute?}
The following table uses positions in $Q$. For an element inducing $-I$ on $P$ the trace on $\Xi$ of its square is the Leech trace of that square divided by four. For an interchange the trace on $\Xi$ of the element itself is half its Leech trace, since the interchange on $I_b\otimes I_t$ has trace two. The row with action of order four lists the positions of the squares.
\[
\begin{array}{c|l|l}
\text{action}&\text{positions}&\text{data in order}\\\hline
-I&75,\ 76/77,\ 78/79,\ 80,\ 85/86& -6,\ 6,\ 2,\ 2,\ 2\\
\text{interchange}&120/121,\ 123,\ 125,\ 126/127,\ 148&
        \pm4,\ 0,\ 0,\ \pm2,\ 0\\
\text{order four}&95/96,\ 97/98,\ 99,\ 100/101,\ 102/103&
        75,\ 75,\ 77,\ 79,\ 78
\end{array}
\]
Here we have kept just two-elements. Indeed, for $-I$ or interchange the only other prime-to-three orders are $10,28$, both failing on a reversed $A$ line by Theorem~\ref{thm:threeend}. For the rotation of order four on $P$ the remaining orders $20,56$ have such squares. Inversion of only one $B$ generator was removed by Lemma~\ref{lem:omit}. When $P$ is centralized the Leech trace divided by four on all powers gives, up to sign, $1^6,1^4\,2^2,1^2\,4^2,1^2\,2^2\,4,1^2\,5,7,4\,8$ at $1,11,29,32,38,58,62$ respectively, all passing. To read the actions in the ordinary table, characters two and three together with character five have values $(1,1,2)$ on elements centralizing $P$, $(1,1,-2)$ for $-I$, $(-1,-1,0)$ for order four, $(1,-1,0)$ for interchange and $(-1,1,0)$ for inversion of just one generator. Indeed the three nonlinear possibilities for noncentral action modulo the commutator of $D_8$ are distinguished by order four in the quotient, and by a nonzero Leech trace somewhere on the interchange coset, impossible for a single inversion. The degree-two character is the inflation from $D_8$.

For $75$ the spectrum is $4^3$, and for $76/77$ it is $1^4\,2^2$ up to sign. At $78/79,80$ the square implies a quarter turn on a plane. The plane carrying the quarter turn is anisotropic (a split binary form has no order-four rotation over $\F_3$). The remaining four dimensions have square discriminant. The signs on them agree at $78/79$ and split two and two at $80$. Indeed in the first case the centralizer in the similitude group has order $2\cdot4\cdot|\mathrm O_4^+(3)|=9216$. In the split case it has order at most $2\cdot4\cdot8^2=512$. These are also the respective centralizer orders in $Q$ since the action on $P$ is fixed-point-free. At $85/86$ an eighth root forces the full orbit of four by cubing and inversion, and the remaining two signs are equal by determinant. Thus the spectra in the $-I$ row fail precisely at $78/79,85/86$.

For interchange the respective spectra up to sign are
\[
             1^5\,2,\quad 1^3\,2^3,\quad 1\,2\,4^2,\quad
                1^3\,2\,4,\quad 1\,2\,8
\]
using the traces and the squares $1,1,11,12,29$. For rotation at $95$--$98$, $h^4$ acts as $-1$ on $\Xi$. Thus $Y$ has six primitive eighth roots and cannot be rational. At $99$ all eigenvalues on $\Xi$ are fourth roots and occur in pairs under multiplication of the two sign roots by $-1$ (similitude) and interchange of the two primitive fourth roots (cubing). Thus $Y$ is even and rational and passes. At $100$--$103$ the square already fails.

\lead{The line deciding minimality.}
This leaves four pairs, $120/121$, $126/127$, $78/79$ and $85/86$, followed by the four positions $95$--$98$. For $-I$ the opposite signs from $I_t$ on $A_b$ force evenness in Theorem~\ref{thm:normalizer}, and likewise at $t$. The remaining actions preserve no B line.

To check fusions project to $\mathrm{Co}_1$ and retain positions in $C_\M(\sigma)$ of the given order whose centralizer orders are divisible by the corresponding orders in $Q$ on all powers. For the four pairs, $95$--$98$ and their square at $75$ this gives $6/7$, $48$, $54$, $122$, $60$, $13$, respectively. The Monster classes are
\[
 \cl{2A}/\cl{2B},\quad\cl{4B},\quad\cl{4B},\quad\cl{8B},
 \quad\cl{8F},\quad\cl{4D}.
\]
Thus the cyclic tests pass. For each reversed A line $\langle a\rangle$ in the four pairs, let $D(h)$ denote its weight-two Tate trace. The options in Proposition~\ref{prop:twoouter}, good first, are
\[
                   (21,277),\quad(5,37),\quad(5,37),\quad(1,9).
\]
The difference $D(h)-D(\sigma h)$ is twice the contribution from $S\otimes\La$ in the ground notation. This contribution is
\[
 \epsilon T\Tr(h\mid\widehat H^0(a,S)),\qquad
 \epsilon=+1\text{ for interchange},\quad -1\text{ for }-I .
\]
Indeed both restrictions are permutation, and the Tate line on $I_b\otimes I_t$ comes from the alternating square after matching the two actions of $a$. Simultaneous inversion gives determinant $-1$. For interchange $a=bt^{-1}$ and after inversion of the second coordinate one has simultaneous inversion followed by transposition, giving $+1$. For interchange the other A generator is fixed, so the ground trace is one modulo three by the normalization on $P$. Indeed the second Tate operation leaves the full unit. Every remaining eigenspace contribution comes in multiples of three by freeness for the other generator. Consequently the differences at $T=4,2$ are $-256,-32$, respectively, by reduction modulo three.

\lead{Simultaneous inversion.}
Here both lines reverse. We give explicit representatives to determine the sign. Put $\mathcal O=\Z[\omega]$ for a primitive cube root $\omega$, and use the rank-twelve lattice $K\subset\mathcal O^6$ with norm $\sum|x_i|^2$ and residues modulo two in
\[
      \mathcal H=\{(a,b,c,a+b+c,a+\omega b+\omega^2 c,a+\omega^2 b+\omega c)\}.
\]
The code is Hermitian self-dual of minimum four by its three generators and $64$ words. Thus $K$ is even of minimum four and determinant $3^6$ by index. Its dual is $K/\sqrt{-3}$ by the same orthogonality at two and the different at three. Use two copies with independent scalar rotations, representing the two A lines.

Take on both the same antilinear isometry $u$, obtained by conjugating, reordering, then multiplying as indicated:
\[
\begin{array}{c|c|l|r|c|r}
 m&\text{order of coordinates}&\text{multipliers}&T&
   (\#\text{fixed},\#\text{positive})&\text{ground trace}\\\hline
 4&123465&(1,1,1,1,1,-1)&-4&(8,2)&-4\\
 8&124563&(1,\omega,\omega^2,\omega,\omega^2,-1)&-2&(4,3)&2
\end{array}
\]
Substitution preserves the code. On the discriminant space $\F_3^6$ we get the negative signed permutation $M$ because conjugation negates $\sqrt{-3}$. Glue along the graph of a commuting anti-isometry. On each fixed pair of coordinates take $(x,y)\mapsto(x+y,y-x)$, and on the moving cycle take $1+M$ for $m=4$, $M+M^{-1}$ for $m=8$. Both multiply the form by $-1$, since on the cycle $M^{m/2}=-1$. The glued lattice is even unimodular without roots since each nonzero dual vector has norm at least $4/3$, hence is Leech \cite{CS}. Its plane is $AABB$ by the rotation traces. Its quotient $\Xi$ is the glue itself since the two rotation differences have images the two copies of $K$. This gives $T$ and locates each pair.

For the final columns take Tate at one scalar rotation. The ground space left is the degree-$64$ extraspecial module for the other copy $V=K/2K$, since the first copy leaves one line. On it write $c$ for scalar $\omega$. Choose lifts $s(x)$ to the extraspecial group by $s(x)s(cx)=s(c^2x)$ and equivariance for $c$. This fixes the simultaneous sign on each triple, and gives
\[
 s(x)s(y)=(-1)^{(y,cx)}s(x+y),\qquad
 h s(x)h^{-1}=(-1)^{q(x)}s(ux),\qquad q(x)=(x,x)/2\bmod2 .
\]
The first identity follows by commuting $s(y)$ through $s(cx)$, the second by reversing a triple and using $(x,cx)=q(x)$ modulo two.

The maximal singular space $E=2\mathcal O^6/2K$ has a unique $c$-fixed character with prescribed central sign, trivial on the $s(e)$ for $e\in E$. Its line has $h$-scalar one by the normalization on $P$, since all other lines form free triples. Translating by $s(x)$ gives one line for each $x\bmod E$ in $\mathcal H$. For a fixed word its sign is
\[
             (-1)^{q(x)+(ux-x,cx)}=(-1)^{(ux,cx)} .
\]
Lifting the letters to $0,1,\omega,\omega^2$ gives the table (\texttt{sixsigns.py}). Thus the differences on each A line are $-32,+8$. This selects $T=-4,+2$ for minimal failure, respectively.

\lead{Quarter turns.}
The last four positions reverse no stable line. Their squares at $75$ pass also on the lines by Proposition~\ref{prop:twoouter}. On $\Xi$, Frobenius and similitude pair the primitive eighth roots as $\{\zeta,\zeta^3\}$ and their negatives. Multiplicities $3,0$ and $2,1$ up to exchange give the two absolute traces. The centralizer in the isometry group is respectively $\mathrm U_3(3)$ or $\mathrm U_2(3)\times \mathrm U_1(3)$ by the Hermitian form over $\F_9$ on each pair. Indeed $3$-power conjugation is also $\lambda\mapsto-1/\lambda$ on these roots. Norm scaling doubles the orders in the similitude group, giving $48384,768$ as at $95/96,97/98$ respectively.

The powers must also pass. For $78/79$ and $85/86$ the even powers centralize $P$ and the odd powers preserve the positions. The same holds for the two contributing interchange pairs. At $95/96,97/98$ the square has position $75$ and all remaining proper powers pass. The positions in each of these last two pairs are interchanged by fifth powers. In the first four rows of the theorem all powers prime to the order stay in the same table position. This proves the six-class count.
\end{proof}

\lead{A check by enumeration in dimension six.}
We give a second calculation of the two-element filter (\texttt{sylowsix.py}). Use the sum of six squares over $\F_3$ with coordinates in three pairs. In each pair use all signed permutations, allow exchange of the first two pairs, and adjoin the map $(x,y)\mapsto(x+y,x-y)$ on all three pairs simultaneously. The last map normalizes the preceding group and squares to the central sign. This gives a Sylow subgroup of order $2048$ in the similitude group. Thus every two-element is conjugate to one in the calculation.

For an isometry the image on $P$ is in the four-group generated by the two signed interchanges. The two classes of reflections by norm must go to different generators of that four-group. Indeed reflections generate, by matching an orthogonal basis successively using differences or sums, and conjugate reflections have equal image. Both have negative determinant, whereas the image $-I$ on $P$ requires positive determinant. Hence for our signed permutations, negative determinant gives interchange. In determinant one the action is $-I$ just when the underlying permutation is odd, since a coordinate transposition and a single sign change use opposite norms. For a negative multiplier the square distinguishes quarter turns from single inversions.

Diagonalize each of the $2048$ matrices over $\F_9$. With multiplier $\nu$, pair $\lambda$ with $\nu/\lambda$ and descend under cubing. For distinct paired Frobenius orbits the isometry centralizer on them is general linear over the eigenvalue field, with the dual action forced on the mate. If cubing exchanges distinct mates it is unitary by the induced Hermitian pairing. For a self-paired eigenvalue use the orthogonal group on its eigenspace, counting a conjugate pair just once over $\F_9$. These descriptions also give conjugacy from the multiplicities and the square classes of the self-paired determinants by choosing bases on each summand. Passing to similitudes identifies simultaneous opposite determinant classes on odd-dimensional self-paired spaces over $\F_3$. Otherwise it doubles the centralizer order, since a common multiplier $-1$ is then possible on every summand.

Match by order, action, centralizer order and Leech traces at powers $1,2,4,8$, multiplying the centralizer order by $|P^h|$ to return to $Q$. This gives respectively $8,8,9,7,7$ classes for the identity action, simultaneous inversion, quarter turn, interchange and single inversion, including the identity. Discard single inversion as above. Applying Theorem~\ref{thm:multitest} to the actual spectra and removing those whose squares already fail leaves exactly $78/79,85/86,95$--$98,120/121,126/127$ before the line tests.

\subsection{The entire odd-primary criterion.}

\begin{thm}\label{thm:oddcriterion}
Let $G$ be a Monster subgroup with no $\cl{8E}$ element. All its odd-primary test groups pass the local tests on the grades if and only if the following hold.
\begin{enumerate}
\item The Sylow subgroups at $p\ge5$ are cyclic. No element has class $\cl{25A}$. A Sylow three-subgroup occurs on the list in Theorem~\ref{thm:3class}.
\item Both normalizer conditions of Theorem~\ref{thm:criterion} hold at all the indicated subgroups.
\item At each $AABB$ plane, every prime-to-three normalizing element passes row I of Theorem~\ref{thm:multitest}. The last case of Lemma~\ref{lem:omit} may be omitted.
\end{enumerate}
Here local passing for a test group at $p$ concerns the $p$-adic lattice ring and includes ordinary trace tests.

In particular, for a cyclic or elementary abelian Sylow two-subgroup, the integral conjecture on $G$ holds if and only if the three tests above and the three conditions of Theorem~\ref{thm:norm2} hold. The exclusion at two already enforces the initial assumption. This class of groups includes every Monster subgroup of odd order.
\end{thm}
\begin{proof}
The Sylow restrictions follow from Theorems~\ref{thm:oddrestriction}, \ref{thm:3class} and~\ref{thm:9fail}. The local negative examples there use the indicated prime. Apply the reasoning of Theorem~\ref{thm:criterion} for cyclic normal Sylow subgroups, retaining its local traces separately. For clarity, a group with a cyclic odd normal Sylow subgroup can fail at another prime via an element in its complement. Here those tests are made separately. For noncyclic normal Sylow at three the possible subgroups are now just the four cases of the last two sections. Lemma~\ref{lem:fullmark} reduces to tests on strictly smaller groups and the additional evaluations of Theorems~\ref{thm:multitest} and~\ref{thm:tt}. Apply Lemma~\ref{lem:omit} in ascending order of the normal three-subgroup. The positive tests on each group use finite-dimensional algebras as required in Proposition~\ref{prop:induction}. In the last assertion add the two-local part of Theorem~\ref{thm:norm2} and apply that proposition. Conversely the listed exclusions give species on the full split ring of the corresponding subgroup, hence also by restriction for the overgroup.
\end{proof}
\parttop{IX}{Abelian two-groups}{Abelian two-groups}{We pass from elementary abelian groups to commuting fourth and eighth roots. The tests keep track of the squares of lifts and of the action on the residual plane. Theorem~\ref{thm:abelsyl} collects the abelian cases with their odd complements.}

\section{A mixed pair of fourth roots}\label{sec:ac}
Work over an unramified dyadic ring $R$ with residue field $k$. In $P=\langle g\rangle\times\langle v\rangle=C_4\times C_2$ set $t=g^2$, $w=gv$, $K=\langle t,v\rangle$. Work modulo proper inductions, a tensor ideal. By the tensor identity a species seeing any induction sees the associated permutation module and reduces to restriction.

Take the sign twist of the augmentation of $\langle g\rangle$, with $v$ acting by $1,-t$ respectively on the two extensions $L,L'$. Write $E=L\otimes L'$. By the cyclic calculation $L^2\equiv (L')^2\equiv E^2\equiv 1$, since on $(L')^2$ the operator $v$ equals $t$. Write
\[
  h(D)=\dim\T_v\T_t\bar D,\qquad c(D)=\Tr(w\mid D).
\]
Both are multiplicative and $(h,c)$ equals $(1,1)$ on $L$, $(1,-1)$ on $L',E$.

\begin{lem}\label{lem:ac}
Assume $D$ is trivial plus regular on $\langle g\rangle$ and permutation on $K$. Then
\[
          D\equiv \tfrac12(h(D)+c(D))\,1+
                   \tfrac12(h(D)-c(D))\,E .
\]
Both coefficients are nonnegative integers.
\end{lem}
\begin{proof}
The hypotheses pass to summands and products and hold for $E$. On $K$ each factor has a $t$-pair and a line of signs $-,+,-$ at $t,v,tv$.

Remove regulars and all $v$-pairs on $C=\T_t\bar D$. For the latter lift a label and its dual to $g$-invariants by the cyclic list. Their translates pair unimodularly by Tate duality, splitting off $R[P/\langle g\rangle]$. Neither removal affects $h,c$. The remaining $C$ is trivial of dimension $h$.

As in Lemma~\ref{lem:qplus}, $A=D^t$ and $B=(1-t)D=D^{-t}$ are glued by $\bar B\hookrightarrow\bar A$ with quotient $C$. Put $X=1-g,Y=1-v$. On $\bar B$ the norm argument gives $XY=0$ and the Gaussian structure gives $\im X=\ker X=:S$ of dimension $r$. Consequently
\[
 X\bar A=S,\qquad Y\bar A=Y\bar B=:S'\subset S,\qquad
 Y|_{\bar B}=NX,\quad N^2=0 .
\]
Indeed $X\bar A\subset\bar B$ is killed by $X$, and the plane restriction splits $\bar B$ for $v$. On $B$ write $Y=(1-i)T$, $i=g$, possible since $Y\bar B\subset S$. Reduce $T^2=(1+i)T$ modulo $1-i$.

On $A$ both involutions are separately permutation. Hence $XA,YA$ are the respective negative lattices. Each splits integrally for the other sign since $XY\bar A=0$. Their projections to the joint negative space reduce to maps $p,q$ on $S,S'$ with $p=qN$, by projecting $Xa,Ya$ for lifts of $\bar B$. The joint space reduces into $S'$ where $N=0$ and $p=1$, so vanishes.

Let $J_0,J_X,J_Y$ be the projections of $A$ to its three remaining characters, trivial or negative just at $g,v$. Their ranks are $r+h-\ell,r,\ell$ with $\ell=\dim S'$. For $J$ their sum, $2J\subset A$ by the negative projections and subtraction, with $2J/2A=S$. In particular on $\bar B$ the map
\[
            \bar B\longrightarrow\bar J_0
            \xrightarrow{\ \times2\ }S
          \quad\text{is}\quad X+Y=(1+N)X.
\]
The first arrow kills $S$, so its image complements the kernel of the second. Lift that kernel to $A\cap J_0$. Dual functionals vanishing modulo two on the first image extend by zero to $D$ by the glue condition. Thus $h-\ell=(h+c)/2$ units split, since $w$ has trace zero on $B$.

For $h=0$ we have $\ell=0$. Then $v=1$ on $A$ and splits into signs on $B$ since $Y\bar B=0$. A Gaussian basis respecting signs matches across the glue isomorphism to a regular basis of $A$ over $R[\langle g\rangle/\langle t\rangle]$ by Nakayama. These are cyclic regular blocks with $v=1$ or $t$, hence induced. In general split the units, leaving $c=-h$ on the remainder. Tensor it by $E$ to obtain $c=h$, hence $h$ units and the zero case. Multiply back by $E$.
\end{proof}

\begin{cor}\label{cor:ac}
Suppose $g,v,w$ have classes $\cl{4A},\cl{2A},\cl{4C}$, respectively, and $K$ has type $ABB$. For $P$ times a cyclic odd centralizing group, the tests on cyclic subgroups and on $K$ times the odd group suffice.
\end{cor}
\begin{proof}
Apply the lemma on each odd eigenspace, in odd weights first tensoring by $L$ by the signs on $K$ and cyclic list of \S\S\ref{sec:V4}, \ref{sec:four}. Off proper inductions the two choices for $E$ give $h$ (plane) or $c$ (ordinary trace at $w$), with a possible normalized half-shift from $L$. Summing with the odd eigenvalues gives the corresponding twists. The algebra is finite dimensional by the square identities and the restriction lists on proper subgroups, closed under tensor and restriction up to sums. Finish by \S\ref{sec:cross} at odd primes and Lemma~\ref{lem:Reiner}.
\end{proof}

\section{Order four times two}\label{sec:fourtwo}
\begin{thm}\label{thm:fourtwo}
For $P=C_4\times C_2$ in the Monster and an odd cyclic centralizing group $H$, first require the tests on all cyclic subgroups and on the plane of involutions times $H$. Then $P\times H$ is good except in precisely one case. This is when all four elements of order four are in $\cl{4C}$. There is a failure already on $P$ in that case, with reciprocal cusp rate $64/5$.
\end{thm}
\begin{proof}
Write $g^2=t$ and choose the complementary involution $j_0$ of class $\cl{2B}$ by Theorem~\ref{thm:v4}. The plane test leaves these positions in $C_\M(j_0)$, with projections to $\mathrm{Co}_1$ and, at $t=6,7$, to $O$ of \S\ref{sec:mixed}. We give the series up to shifts and odd twists.
\[
\begin{array}{r|rrrr|l}
 g&t&\M:g&\mathrm{Co}_1:g&O:g&\text{joint measurement}\\\hline
 36&7&\cl{4A}&9&1&H_8,\ T_{\cl{4C}}\\
 37&7&\cl{4C}&9&1&\text{same}\\
 40&7&\cl{4C}&10&2&\text{failure}\\
 47&7&\cl{4D}&11&5&V\\
 48&6&\cl{4B}&11&5&V\\
 54&6&\cl{4B}&12&3&V\\
 63&16&\cl{4D}&14&-&q^{-1}\prod_{r>0\ {\rm odd}}(1+q^{4r})^6
\end{array}
\]
Multiplication by $j_0$ preserves the square, projection and centralizer size. The first two rows interchange, since two $\cl{4A}$ roots would put $j_0$ in $Q_t$ by the square map at $t$, impossible. Apply Corollary~\ref{cor:ac} with $v=tj_0$. At $40$, $\T_g\T_t\T_{j_0}$ gives the failing $\cl{8E}$ space of \S\ref{sec:eight}.

In all other rows use the order-three comparison on signed bases. The exchanged rotation pieces are induced from the indicated proper groups with signed bases, hence contribute no full labels. An induction of a sign has square a multiple of the corresponding permutation module. Thus even nonextending stabilizer signs disappear at full support. Read the signs on the full lines and the odd action on their binary quotient as in \S\ref{sec:cross}.

At $48,54$ take $j_0=j$ with $d,\pi$ of \S\S\ref{sec:two}, \ref{sec:four} respectively. The exterior square trace $-4$ puts $\pi$ at $54$. Induce from cyclic $\cl{4B}$. In both alphabets take cycles $2,2,4,4$. In the calculation of $V$ for $d$, substituting $\pi$ gives the same numerator $\theta_3(q^2)^2\theta_3(q^4)^2$ since even cycles exclude the odd-sum half coset. Both signs are positive.

At $47,63$ lift the signed site permutation
\[
  (0\,7)(1\,\infty)(2\,3)(4\,8)(5\,10)(6\,9),
                 \qquad\{2,5,7,8,9,\infty\}.
\]
to $a$ by Lemma~\ref{lem:signed}. It preserves the code, commutes with $x$ and squares to $z$. At $47$ take $g=ja$ of type $\cl{4D}$ by \S\ref{sec:four}, $j_0=zx$. Induce from $\langle z,x\rangle$ of type $ABB$. Pair each first letter with its $g$-image in the second alphabet. Fixed labels have zero momentum and a self-conjugate partition per pair constant on $x$-orbits. This gives $V$, with $x$ positive and $g$ of sign $(-1)^{n/2}$ in the even weights that occur.

At $63$ take $g=a,j_0=j$ (pure plane), inducing from cyclic $\cl{4D}$ by Theorem~\ref{thm:four}. Use a common Gaussian site basis on both alphabets. This gives six sets of four letters, each with one self-conjugate partition, all signs positive. Equivalently on the twelve currents at $\langle j,z\rangle$ in \S\ref{sec:tensors}, $a$ exchanges six pairs. Each odd eigenspace halves on taking $\im(1+a)$, and the Frobenius twist preserves the spectrum. The resulting series squared is the corresponding twist of $K$ at $2\tau$. It passes by the root argument of \S\ref{sec:two}. Indeed the odd action comes from $M_{12}$ by \S\ref{sec:flags}, rationally signed permutation with removable signs by Lemma~\ref{lem:signed}. Cycle multiplicities are even by descent on lengths, giving an integral eta quotient after halving. Each odd-frequency product has index product one, and enlarging the level by $24$ times the lcm of the indices suffices.

For $47,48,54$ the possible product positions in $O$ are $\{5,26,43\},\{5,26,33\},\{3,24,31\}$, from $200,272$, $198,204$, $184,208$ for the new positions at $j_0$. The last two sets interchange by centralizer sizes $288,72$ at order six. Thus \S\ref{sec:mixed} applies, including normalized quarter-shifts.
\end{proof}

A consequence using the fourth and eighth power maps in $C_\M(j_0)$ is that every abelian two-subgroup containing both a cyclic group of order at least sixteen and an involution outside it fails. Indeed for order sixteen the only possible positions under the plane condition are $250,253,254$, and the fourth power in each is $40$.

\section{Order eight times two}\label{sec:eighttwo}
\begin{prop}\label{prop:eighttwo}
For $P=C_8\times C_2$ containing an element of class $\cl{8C}$ or $\cl{8F}$, and any odd cyclic centralizing group, the tests on the cyclic subgroups and the plane of involutions times the odd group suffice. The full additional measurement at two is
\[
        W=q^{-1}\prod_{r>0\ {\rm odd}}
                 (1+q^{4r})^2(1+q^{8r})^2,\qquad W^2=V(2\tau)
\]
or its cubic twist or a normalized eighth-shift of either.
\end{prop}
\begin{proof}
Continue with $j_0$ from \S\ref{sec:fourtwo}. The positions, squares, images in $O$ and cubic products (at $j_0$ and then in $O$) are
\[
\begin{array}{c|rrrrr}
 \cl{8C}&140&48&16&311&50\\
 \cl{8C}&145&54&14&304&48\\
 \cl{8F}&141&47&16&312&50
\end{array}
\]
No other odd orders occur. Interchange of the two $B$-points interchanges the first two rows, by the squares $5,3$ and $26,24$ in $O$ with unique square-root positions. At $145$ use $\sigma,j$ with $\sigma^2=\pi$. Induce the exchanged rotation terms from cyclic $\cl{8C}$. The cycles of lengths four and eight exclude half-integers. All signs are positive and the series is
\[
         \frac{\theta_3(q^4)\theta_3(q^8)}
                      {\eta(8\tau)\eta(16\tau)}=W .
\]

For $141$ take $g$ at $132$ in \texttt{6.Suz.2}. Its centralizer of order $1344$ has in $6.\mathrm{Suz}$ a Sylow two-group of order $32$ with central $g^2$ of order four. It admits a second involution by the exponent bound sixteen and the centre of a generalized quaternion group. This is $x$ up to sign and conjugacy (positions $5,8$). Lift through the odd kernel with $g^4=z$. In rank six over $\Z_2[\zeta_8]$, $x$ exchanges two pairs and fixes two singles by maximal glue as in Proposition~\ref{prop:8D}, since the smaller negative rank is two and binary rank eight. Induce from $\langle g^2,x\rangle$ with signed basis by \S\ref{sec:fourtwo}. On the lattice only zero momentum occurs, giving $W$ with $x$ positive and $g$ of sign $(-1)^{n/4}$.

Compute the common cubic twist on $S$ of \S\ref{sec:mixed} at $312$. Here $h$ has position $29$ of class $\cl{3B}$ and $zh$ has type $\cl{6B}$ (interchange from $zx$, with odd part $9$ in $O$). Read invariants on the rotation-fixed algebra for $h$, with $z$ negation. On this new Leech lattice use the same maximal glue and removal of torus lifts as in Proposition~\ref{prop:8D}. Modulo two, $g$ gives six regular four-chains with two pairs exchanged by $x$ and two singles. On the exterior space at negation, $x,g^2,g$ therefore leave two currents each at scales four and eight. There are no rotation invariants on either current space by subquotient and Frobenius. Hence the trace is
\[
        W_3=q^{-1}\prod_{r>0\ {\rm odd}}
             (1-q^{4r}+q^{8r})(1-q^{8r}+q^{16r}).
\]
Equality of untwisted dimensions and of invariants gives this trace also on the Monster side. Now $W_3^4=L_3(4\tau)$. Both products have integral eta exponents with index product one, hence a level after enlargement. Apply the dilation argument for $V$ with quarter translations.
\end{proof}

\subsection{The mixed square.}
\begin{thm}\label{thm:eighttwo}
For $P=C_8\times C_2$ and any cyclic odd centralizing group $H$, goodness of $P\times H$ is equivalent to goodness of its proper subgroups when $H=1$, and in general to the cyclic tests and Theorem~\ref{thm:fourtwo} on the subgroup of exponent dividing four times $H$.
\end{thm}
\begin{proof}
Positions $126,127,130$ square to $40$. In the remaining two cases set $t=g^4$, $v=tj_0$ of class $\cl{2A}$, $Q=\langle g^2,v\rangle$. Denote the two roots in $Q$ by $u,y=uv$ of classes $\cl{4A},\cl{4C}$ up to inversion.
\[
\begin{array}{r|rrrr|r}
  &\M:g&g^2&\mathrm{Co}_1:g\text{ at }j_0&O:g
                       &\text{nontrivial odd products in }O\\\hline
 120&\cl{8D}&y&29&3&24,31,41\\
 122&\cl{8B}&u&30&6&34
\end{array}
\]
The product positions above are from $299,302,345,346$ (last two at $41$) and $305$. Multiplication by $j_0$ preserves position by the square and projection.

On an odd eigenspace $D$ of weight $n$ use
\[
          C=\T_t\bar D,\qquad S=\T_v C=\T_t\T_{j_0}\bar D,
                            \qquad F=\T_g S .
\]
The plane comparison gives the middle equality and $g^2$ acts trivially on $S$. The total series of $F$ is $V$ with good twists by interchange and Proposition~\ref{prop:8D} at $120$, and the $\cl{16A}$ calculation of Theorem~\ref{thm:norm2} at $122$. Thus $F=0$ in odd weight.

At $120$, $u$ acts trivially on $C$, so $v$ acts as $g^2$ and $C$ is permutation by the $\cl{8D}$ calculation. At $122$ the image of $g$ at $t$ has Conway position $4$, still at $6$ in $O$ by uniqueness under interchange, hence position $15$ in the group $D$ of \S\ref{sec:eight}. This is $z$ alongside $x$ in $E_*$, so $\langle g,v\rangle$ acts by permutation on $C$ by Theorem~\ref{thm:elementary}, also on odd eigenspaces by Krull--Schmidt. In odd weight neither $g$ nor $gv$ has singles there since $K_8$ has none.

\lead{Multiplicity spaces.}
A $v$-free orbit on $C$ has stabilizer $\langle u\rangle$ or, at $122$ in even weight, $\langle g\rangle$ or $\langle gv\rangle$. In the first case $C$ counts the unique nonfree type on $u$, a unit or signed augmentation according to parity. Lift a generating label to one copy. The translates split simultaneously on restriction by independence modulo the endomorphism radical, hence give a split induction by the first-coset retraction of Lemma~\ref{lem:cut}. For the larger stabilizers the even $\cl{8B}$ list is permutation by saturation, so lift a fixed label and dual, whose translates pair unimodularly. This leaves $C=S$.

On $Q$ Lemma~\ref{lem:ac} gives the following lists with generator $u$.
\[
\begin{array}{c|cc|c}
 &S\ne0&S=0,\ C\ne0&C=0\\\hline
 n\text{ even}&1,E&R[Q/\langle u\rangle]&
 RQ,\ R[Q/\langle v\rangle],\ R[Q/\langle j_0\rangle]\\
 n\text{ odd}&L,L'&\Ind_{\langle u\rangle}^Q(L|_{\langle u\rangle})&
 RQ,\ R[Q/\langle v\rangle],\ \Ind_{\langle j_0\rangle}^Q(-)
\end{array}
\]
Indeed the tensor step there adds only listed removals by restriction to their stabilizers. Tensor by $L$ for the second row. The rank-nine $E$ is indecomposable since the summand giving $h=1,c=-1$ requires $\ell=1$, $r\ge2$ by $N^2=0$ in that proof, hence rank at least $4r+1$.

Only the first and last columns remain. Maps between distinct first-column types induce zero on $S$. On $\T_{j_0}$ they give maps between blocks of lengths one and three (on $L,L'$ the action of $j_0$ is $t,-1$), hence zero after $\T_t$. Endomorphisms act on $S$ by residue scalars. Thus the same splitting removes the $g$-pairs of $S$ by induction from $Q$. Now $C=S=F$, zero in odd weight.

In even weight $E$ is impossible at $120$ by Lemma~\ref{lem:inflate}. On the inflated part $g$ is trivial modulo two, hence its square is positive, whereas $E$ has a negative line at $y$. At $122$ use $\T_{j_0}$, where $g$ has the projection of a $\cl{16A}$ generator at its involution. Its blocks have lengths $1,2,6,8$ by Lemma~\ref{lem:cut} and the calculation following it. A three on squaring (the $E$ contribution) comes only in an exchanged pair from a six, already removed on $S$.

\lead{The remaining glue.}
Write $A=D^t$, $B=D^{-t}=(1-t)D$, the latter equality by even positivity or odd $C=0$. On $B$ over $R[\zeta_8]$ the sign projections of $v$ glue in pairs of elementary divisor lengths $1\le b\le4$ for $1-\zeta_8$, by lifting matched generators of the common quotient. Only $b=4$ occurs. Over $R[i]$ the lengths become $\lceil b/2\rceil,\lfloor b/2\rfloor$ with zeros dropped, and the list without $E$ gives only full pairs and singles, hence only length two. A full pair splits off a regular by the nonzero norm on $\bar D$.

Now $v$ is trivial on $\bar B$. In even weight $v=1$ on $A$ by the positive plane list. Take a basis respecting the two signs on $B$ and lift across $\bar B\hookrightarrow\bar A$ to the regular summands on $A$ over the cyclic quotient, by the cyclic decomposition and Nakayama. This gives cyclic regular terms with $v=1,t$ and residual lines with $g$ of either sign, positive at $122$. In odd weight $v=1$ on $B$ by the last column. The glue is an isomorphism so $v$ splits into signs on $A$. These are free summands over the local cyclic quotient ring. Lift the matching basis in the other direction to $B$, again giving only inductions from complementary involutions.

Thus off proper inductions we get the twisted $F$ or the sign difference at $120$, the ordinary twisted trace at $g$ since all removals there miss $g$. The algebra of lines and inductions from the proper lists is finite dimensional by double cosets and restriction.
\end{proof}

\section{Extending the positive three-space}\label{sec:rk3root}
To pass from one square to two, we shall need to control stabilizers on restriction. The following choice of three involutions suffices.

\begin{lem}[A plane of tests]\label{lem:liftline}
Let $P$ be an abelian two-group and $T$ a four-group with $1<P^2\le T\le P$. Let $D$ be a lattice over a complete unramified discrete valuation ring at two. Assume signed permutation on proper subgroups with the sign of each element on every label it fixes prescribed independently of the label. If $\T_s\bar D$ is permutation for $P/\langle s\rangle$ for each $1\ne s\in T$, then $D$ is signed permutation. The binary assertion holds with signs dropped.
\end{lem}
\begin{proof}
In each of the three Tate spaces remove nonsingleton orbits. For a label with proper stabilizer $B/\langle s\rangle$, lift it and its dual to $B$-eigenvectors. Indeed a signed basis on $B$ contributes precisely the $s$-fixed labels and there is a $B$-singleton among them by Krull--Schmidt. Its character $\chi$ supplies the prescribed signs on every stabilizer inside $B$. On each $B$-orbit of $s$-fixed labels lift its orbit sum by taking a representative and summing its translates weighted by $\chi^{-1}$ over cosets of the stabilizer. This lifts all the $B$-invariants in Tate. Do the same in the dual. The two translated lists pair by the identity modulo two, so split off $\Ind_B^P\chi$. All assumptions pass to direct summands by Krull--Schmidt, since each transitive signed orbit is indecomposable already on reduction. Iterate until all three Tate spaces are trivial as modules, possibly of positive dimension.

Halve one fourth-order factor to obtain a maximal subgroup $H$, writing $y$ for the original generator. Thus $T\subset H$, $y^2\notin H^2$. Every stabilizer $J<H$ still occurring on $H$ misses $T$ away from one, for otherwise its orbit survives a tested operation. In particular
\[
             |H/J|\ge4,\qquad y^2\notin JH^2
\]
since $H^2\le T$. Choose $J$ maximal among these stabilizers. On the multiplicity space of this signed orbit type $y$ acts by an involution. Split off exchanged pairs by induction as in Lemma~\ref{lem:cut}. The multiplicity action is unchanged on reduction, since the transitive modules stay indecomposable and the signs are prescribed.

If a copy survives, the diagonal block of $y$ on the $J$-terms is the identity modulo the augmentation ideal of $k[H/J]$. Its square is the identity modulo the square of that ideal even including paths through other terms. A path through $J'$ missing an element of $J$ factors on a generator through even $J$-orbit sums killed on return. A path through $H$ contributes a multiple of the norm, of degree at least two. This contradicts the nonzero linear term of $y^2$. Thus only $H$-lines remain. Now $H$ acts by scalars and $y$ is trivial modulo two by any of the three tests. Its square must be positive by reduction modulo four. The projections $(1\pm y)/2$ are integral, finishing the proof. In the binary case the final space is trivial.
\end{proof}

\begin{thm}\label{thm:fourthree}
A Monster subgroup $P=C_4\times C_2^2$ is good exactly when its subgroup $E$ of involutions and the identity is conjugate to $E_*$. In that case it is signed permutation on each grade locally at two, its centralizer is a two-group, and the full fixed labels have series $W$ of Proposition~\ref{prop:eighttwo}.
\end{thm}

\lead{Models for two possible orders.}
We treat at the same time $C_8\times C_2^2$ with the same group $E_*$ of involutions and identity. Let $x$ be its distinguished point of class $\cl{2A}$. Choose $j,z$ independent modulo $x$. The ordered triple is unique up to conjugacy by \S\ref{sec:rankthree}, aligning first the ordered pair $j,z$, then $x$ in the $r=4$ calculation.

Write $g$ for the long generator. If $g^2$ is a $B$-point then $g$ has class $\cl{4D}$ by position $63$ through a pure plane. There is no corresponding element of order eight. If $g^2=x$ or $g^4=x$ then $g$ has class $\cl{4B}$ or $\cl{8C}$ respectively by the table with independent involution. Use the following models on the sites.
\[
\begin{array}{c|c|c}
\text{relation}&g_0&\text{alphabet orbits}\\\hline
g^2=z&a&4,4,8,8\\
g^2=x&\pi&4,4,8,8\\
g^4=x&\sigma&8,16
\end{array}
\]
Negation acts on every orbit via $z$. Take $a$ from \S\ref{sec:fourtwo}, $\pi=\sigma^2$ from \S\ref{sec:two}. For $a$ take a Gaussian basis of the sites with two pairs and two singles under $x$ by Proposition~\ref{prop:8D} (negative rank four over $\Z_2$, binary rank four). Use both alphabets exchanged by $j$. In the rotation comparison the exchanged spaces are induced from $\langle a,x\rangle$, $\langle\pi,z\rangle$, $\langle\sigma,z\rangle$ respectively, with signed bases by \S\S\ref{sec:fourtwo}, \ref{sec:eighttwo}. The models therefore have signed bases. The full labels have zero momentum and a self-conjugate partition per orbit, with positive signs. This gives $W$ in the first two rows and $q^{-1}U(q^8)U(q^{16})$ in the third.

\lead{Matching the lifts.}
Use Lemma~\ref{lem:tri} at $j,z$. Let $p,\xi$ denote the permutations for $g,x$ in $M_{12}:2$. The centralizer of the triple maps onto $C_{M_{12}:2}(\xi)$ by the $r=4$ conjugacy in \S\ref{sec:rankthree}. Its order in the quotient is $384$.

In the last two rows choose $j,z$ independently up to multiplication by $x$ so that the element of order four ($g$ or $g^2$) has Conway position $12$ at each. This is possible by the interchange of $3,5$ in $O$ in \S\ref{sec:mixed}. Its lift has trace zero and square of trace $+8$ as at $54$. In the middle row $p$ preserves the dodecads since anticommuting with the sign lift of the other point would reverse the square trace on multiplication by that lift. In the last row no interchanging permutation has fourth power $\xi$.

In the first row, at $j$, $g$ preserves the dodecads since its square projects to the dodecad sign. Thus $p$ is fixed-point-free on the dodecad negated by the square, hence on both. At $z$ the lifts of both $g,gj$ square to minus one by class $\cl{4D}$ at its own square, so $g$ preserves the dodecads there too.

The three choices of $p$ give single orbits of lengths $12,12,48$ in this centralizer. Thus the centralizer upstairs is a two-group. Align $p$ with the model. In the first row the inner centralizer already acts transitively, so we can still swap the dodecads at $j$ to make the square signs agree there.

At either projection write $\Delta=1+p$, realize $x$ unsigned by the $AC$ calculation, and write $\mathcal G$ for the code. The two lifts being compared have sign words fixed by $\xi$ since they commute with the trace-eight lift (conjugation cannot negate its trace). In the first row use their difference $c$, with $\Delta c=0$ by agreement of squares. In the other rows take $c$ the sign of either lift. The trace-eight power is the unsigned lift of $x$, giving the indicated zero, and we also impose the trace-zero condition just arranged. Here $\operatorname{tr}(p,c)$ is signed permutation trace. The ranks are of $\Delta$ on $V_0$ and of the lift difference $1+\bar g$ on the twelve-space fixed by the other dodecad sign in the binary Leech space.
\[
\begin{array}{c|c|l|r|r|r|r}
 &\text{condition}&\text{trace test}&\#c&\# [c]\text{ in }V_0
      &\rk_{10}&\rk_{12}\\\hline
p^2=1&\Delta c=0& &16&4&4&-\\
p^2=\xi&\Delta c=0&\operatorname{tr}(p,c)=0&16&4&6&8\\
p^4=\xi&\Delta^3c=0&\operatorname{tr}(p^2,\Delta c)=0&64&16&8&10
\end{array}
\]
In each row the classes form one coset of $\Delta V_0^\xi$. To reproduce, take all commuting permutations in \S\ref{sec:rankthree}, then all $256$ fixed words in $\mathcal G^\xi$. Compare the classes translated by the first solution with the image of these words under $\Delta$. For the last rank stack the two binary differences and subtract twelve (\texttt{rootalign.py}).

Write $g=g_0 a'b'$ modulo $\langle j,z\rangle H$, $a'\in B_j$, $b'\in B_z$. Projection at $j$ reads the class of $b'$, that at $z$ the class of $a'$. The quotient in Lemma~\ref{lem:tri} is a direct sum, so conjugation by preimages of the two $\xi$-fixed vectors removes both discrepancies at once. The conjugators centralize $x$ by the fixed-vector calculation of \S\ref{sec:rankthree}. In the last two rows even the remaining $H$-coordinate can be removed. Indeed the rank on $B_j/\langle j\rangle$ is at least $\rk_{12}-1>\rk_{10}$. Some element of $B_j$ therefore has commutator with $g_0$ in $\langle j\rangle H$ nonzero modulo $\langle j\rangle$. It centralizes $x$, since the commutator is fixed by $g_0$. This proves conjugacy of the groups in these rows.

In the first row $H\subset Q_j\cap Q_z$, so either change gives the model action after Tate at $j$ or $z$ by Corollary~\ref{cor:coone}. Repeating for $jz$ gives all three tests of Lemma~\ref{lem:liftline} with $T=\langle j,z\rangle$. Proper restrictions have the required signs by Lemma~\ref{lem:sign} and \S\ref{sec:fourtwo}. A label fixed by an element of type $\cl{4D}$ requires even weight by its square, and has sign $(-1)^{n/2}$ by the equality of absolute trace and final Tate dimension in \S\ref{sec:four}. The lemma gives the signed bases. Taking full labels by stages at $z$ gives the model count and the signs are positive since $4\mid n$. This proves Theorem~\ref{thm:fourthree} by Proposition~\ref{prop:eighttwo} and induction from the proper subgroups.

\begin{prop}\label{prop:rootfiber}
For a fixed $E_*$ the groups in the three model rows above form one
orbit each under $N_\M(E_*)$. In row order their numbers are
\[
                   2304,\qquad 768,\qquad 24576.
\]
Each group of the middle row is contained in exactly $32$ groups
of the last row.
\end{prop}
\begin{proof}
We give a simultaneous count which also proves the stronger conjugacy
assertion in the first row. Fix the marking $x,j,z$. In the last two
rows count only generators for which both choices at $j,z$ give
position $12$ for the element of order four, as arranged above.
In the first require $g^2=z$. Put $F=W_0^{\langle\bar z,\bar x\rangle}$
in the projection at $j$, so $\dim F=8$. For a signed lift $D(c)p$
write $b=\rk(1+p\mid V_0^\xi)$ and
$r=\rk(1+D(c)p\mid F)$. Here $D(c)$ means diagonal sign change.
The following sizes are for each fixed permutation. The two counts
are of sign classes in $V_0$ at $j,z$ respectively.
\[
\begin{array}{c|rr|rr|r}
 &j&z&b&r&\text{generators for the marking}\\\hline
 g^2=z&8&4&2&4&3072\\
 g^2=x&4&4&2&4&1536\\
 g^4=x&16&16&4&6&98304
\end{array}
\]

For the first row take $c\in\mathcal G^\xi$ satisfying
$\Delta c=D_0$ or $\mathbf1+D_0$ at $j$, and
$\Delta c=\mathbf1$ at $z$. Each gives sixteen words, closed
under adding the two dodecads. The alternatives at $j$ have disjoint
images, since $\Delta D_0=0$. For the other rows use the sign and trace
conditions already given. For the last rank stack the three differences
for $z,x,g$ on $W_0$ and subtract $16$. One may use integral Gram
coordinates exactly as in \S\ref{sec:rkthreefull}.
The calculation \texttt{rootfiber.py} checks every sign, including the
two alternatives at $j$.

To see why the product of the two counts is exact, start with a model.
For a given $p$ the attainable sign pairs include the two independent
translates by $\Delta V_0^\xi$ by the commutator argument above.
In the first row a dodecad swap commuting with $p$ interchanges the
two alternatives at $j$. This fills the displayed bounds. Each pair
has at most eight lifts since the joint kernel is $\langle j,z\rangle H$.
The four products by $\langle j,z\rangle$ preserve the conditions.
Indeed in the middle row the sign sets are closed under dodecad
addition, so the trace zero and square trace eight, hence the exterior
trace $-4$, persist. In the last row the square is unchanged.

For the remaining factor of two, $F\cap(B_j/\langle j\rangle)$ has
codimension at most one in $F$. The image of $1+\bar g$ on this
intersection has dimension at least $r-1>b$, whereas after projection
to the ten-space its dimension is at most $b$. Consequently it contains
the line of $H$. The corresponding element of $B_j$ centralizes $x$
by the fixed-vector calculation in \S\ref{sec:rankthree}, and centralizes
$j,z$ by construction. Its commutator with $g$ gives exactly the
remaining change modulo $\langle j\rangle$. Thus all eight lifts
occur, and differ only by conjugacy and choices of generator in the
same subgroup. Multiplying by $12,12,48$ permutations gives the last
column.

In the first row allow all six choices of $z$. In each of the other
rows count ordered markings $j,z$ independent modulo $x$. There are
$24$ possible and exactly six per generator meeting the position
condition, since either point can be adjusted independently by $x$.
All markings are conjugate. Finally divide by $8,8,16$ respectively
for the number of generators of the indicated order in each subgroup.
Every group in the last row has a unique subgroup from the middle
row, namely its elements of order dividing four. Transitivity now
gives the last assertion.
\end{proof}

\section{Two commuting elements of order four}\label{sec:pair}
Let $P=C_4^2$ with mixed plane of squares.
Assume that all proper subgroups of $P$ pass. At the plane use interchange and the table of Section~\ref{sec:fourtwo}. The two directions with square of type $B$ have, in $O$, images of types $1$ or $5$ for one and $1$ or $3$ for the other, depending on the chosen order of the two $B$-points. The third has type $3$ or $5$. In $O$ the product of positions $3,5$ cannot have position $3$ or $5$. For instance the central structure constants per target element at $3,4,5$ are $0,60,0$ by the ordinary character formula in \cite{CT}. Hence exactly one of the first two directions has trivial image. Write
\[
 P=\langle a,g\rangle,\quad a^2=z,\quad g^2=x,\quad b=ag,\quad b^2=j=xz
\]
where $x$ has type $A$, $a$ has type $\cl{4A}$, $ax$ type $\cl{4C}$, and $b,bz$ type $\cl{4D}$. At $j$ the images of $a,g,b$ in $\mathrm{Co}_1$ have positions $9,12,3$ respectively. Indeed the two nonidentity images in $O$ coincide, of type $3$ at $j$ by interchange from position $47$ at $z$. At $z$, $a$ acts trivially on the Tate space.

\begin{lem}\label{lem:pairfront}
On a grade $n$ take either $M_b=\T_b\T_j$ or $M_{bz}=\T_{bz}\T_j$ of the binary reduction. On the result $g$ has only Jordan blocks of sizes one, three and four. Both spaces vanish for odd $n$.
\end{lem}
\begin{proof}
First let $b$ be any element of type $\cl{4D}$ with $j=b^2$. At $j$ the reversed rotation calculation of \S\ref{sec:four} gives an exterior space on twelve currents at scale two. Take invariants for the rotation since $b$ exchanges its other two parts, and on the lattice use negation followed by twelve exchanged pairs.

The currents carry the single Frobenius twist $F^{(1)}$ with $F=(1+\bar b)W$ on the binary Leech space $W$ at $j$. Indeed a lattice lift $B$ squares to $-1$, giving twelve pairs by Gaussian freeness. Skew adjunction and evenness give totally singular $F$ and an alternating isomorphism $F^*\to F$ by the difference. Its symplectic group acts in the connected centralizer on a hyperbolic splitting by dual matrices. On $\bigwedge^2 W$ the Tate classes are the images of $w\wedge \bar b w$. In a paired basis they have one generator per pair. The assignment from $(1+\bar b)w$ is well defined and additive, since cross terms are norms and a fixed $w$ contributes zero. It squares coefficients, so gives $F^{(1)}$ equivariantly for the full centralizer. This is irreducible already on the displayed symplectic subgroup. Passing through \eqref{eq:natLie} changes only trivial factors by exact Tate sequences and Theorem~\ref{thm:aut2}. Indeed the four one-dimensional subquotients in these comparisons have trivial action by connected semisimplicity. Dimension twelve gives the identification equivariantly, since the one nontrivial factor already accounts for twelve dimensions. Lemma~\ref{lem:fields} then determines the action on all frequencies.

Return to the mixed plane. The lifts $A,G$ of $\bar a,\bar g$ have opposite squares of traces $-8,8$ by positions $15,16,20$ of \texttt{2.Co1}. Since $(AG)^2=-1$ they commute. Use Gaussian scalars via $B=AG$. On the negative space of $G^2$ of Gaussian dimension four, $A$ is scalar since $|\Tr A|=8$ and it has trace zero on the complement. Thus $G=\pm i$ there. Glue is maximal by binary rank eight. Modulo $1-i$, identifying with $F$ by $1+i$, $1+G^2$ has rank four with image killed by $1+G$. Thus there are four blocks of size three. Inverting $a$ proves the same for $bz$. The exterior powers of each block have sizes $1,3,3,1$ and its tensor square is stably trivial, proving the result.
\end{proof}

\begin{thm}\label{thm:pair}
For $C_4\times C_4$ with mixed plane of squares, also times a cyclic odd group, goodness is equivalent to the tests on the three maximal two-subgroups with that odd group.
\end{thm}
We prove this together with the inversion case in \S\ref{sec:turn}. Only the positions in the first paragraph will be needed in the meantime.

\subsection{The pure plane.}
\begin{thm}\label{thm:pairpure}
For $C_4\times C_4$ with plane of involutions of type $BBB_{16}$, the grades are signed permutation at two. The full fixed-label series is $q^{-1}\prod_{r>0\ {\rm odd}}(1+q^{8r})^3$. The group passes, also after adjoining a centralizing cyclic odd group provided the proper two-subgroup tests with that group pass.
\end{thm}
\begin{proof}
Take $a^2=z,g^2=j$ as generators of the plane. Every element of order four has class $\cl{4D}$ by the pure plane calculation, with prescribed signs on proper subgroups as in \S\ref{sec:rk3root}. Apply Lemma~\ref{lem:liftline} at the squares. Varying the basis, we need permutation on $\T_j$, hence by the same lemma the three further operations at $z,g,gz$.

At $z$, on the twelve currents of $K$, all three nonidentity images of $a,g,ag$ are fixed-point-free involutions of $M_{12}$. Indeed $a,ag$ have signed squares changing signs on a dodecad at $j$ by position $14$, so preserve both dodecads and act freely. Their product has signed square minus one. The norm $(1+a)(1+g)$ has rank three on the currents for all twenty choices of the second involution given the first, by the signed matrices of \S\ref{sec:flags}. Thus we have three regular copies, giving permutation on exterior monomials.

At $g$ use the current identification in the proof of Lemma~\ref{lem:pairfront}, valid for every element of type $\cl{4D}$. On the Leech lattice at $j$ use Gaussian scalars for $g$. The lift of $z$ commutes with it by dodecad preservation. Its two ranks are six with maximal glue by binary rank twelve. Thus on the twelve currents modulo $1-i$ it exchanges six pairs. Its square root $a$ has three regular cyclic blocks. Replacing $g$ by $gz$ gives the same calculation. This proves signed permutation upstairs.

The three regular orbits give the product in the statement with positive signs. An odd centralizing group has order at most three, since the dodecad kernel is a two-group and an odd permutation group commuting with the free four-group on twelve letters embeds on the three orbits. At order three the action cycles these orbits and hence has trace zero on the signed twelve-space. Each cubic eigenspace is free for the four-group, so gives one regular copy. Complete orbits raise eigenvalues to the fourth power. The twist therefore gives $q^{-1}U(q^{24})$, the cube root of the untwisted product dilated by three. Use Theorem~\ref{thm:fourranks} and \S\ref{sec:two}, with eta exponents $-1,2,-1$ at $24,48,96$ and level enlarged by $24$.
\end{proof}

\section{The rank-three abelian boundary}\label{sec:rkthreefull}
\begin{thm}\label{thm:rkthreefull}
An abelian two-group of rank at least three passes if and only if its involutions with the identity form $E_*$ up to conjugacy. Beyond the elementary group the only possible types then are
\[
                    C_4\times C_2^2,\qquad
                    C_4^2\times C_2,\qquad C_8\times C_2^2 .
\]
All have two-group centralizer. In the last two cases the full fixed-label series is $q^{-1}U(q^8)U(q^{16})$.
\end{thm}
\begin{proof}
The centralizer assertion concerns the three extensions and follows from Theorem~\ref{thm:fourthree}. By Theorem~\ref{thm:elementary} we may assume $E=E_*$. Exponent sixteen is impossible by \S\ref{sec:fourtwo}. In the centralizer of a suitable independent involution the eighth power would require position $16$ (pure plane) or $6$ (class $A$), whereas only $7$ occurs. An element of order eight must have fourth power $x$ by the pure plane test. Independent squares of elements of order four must span a pure plane, since every square root of a $B$-point has class $\cl{4D}$, incompatible with the mixed positions of \S\ref{sec:pair}. Hence no other factor of order at least four accompanies an order-eight factor. Three independent squares would also span a mixed plane. This gives the list.

The one-generator extensions were proved in \S\ref{sec:rk3root}. For $C_4^2\times C_2$ put $a^2=z,g^2=j$, and take $x$ as complement. The maximal subgroups have types $C_4^2$ with this same pure square plane or $C_4\times C_2^2$ with involution group $E_*$. Thus all proper restrictions are signed with prescribed signs. On $\T_j$ permutation on proper restrictions follows by taking the $j$-fixed labels in the corresponding preimages. Apply Lemma~\ref{lem:liftline} first to the plane of squares, then on $\T_j$ to $\langle z,\bar g\rangle$. The second plane contains the square $z$ in that quotient. As $j$ ranges over the square directions these two steps require only the operations at $\langle j,z\rangle$ and at $\langle g\rangle$, allowing replacement of $g$ by $gz$.

\lead{At the square plane.}
On the twelve currents the three images $p,q,pq$ of $a,g,ag$ are as in Theorem~\ref{thm:pairpure}. The image of $x$ is $\xi$. For the $48$ ordered pairs centralizing $\xi$ the ranks of $(1+p)(1+q)(1+\xi)$ and $1+\xi$ are $1,4$ by the matrices of \S\ref{sec:flags}. Split off the regular eight-space by the norm. The other four-space is regular for $p,q$ and trivial for $\xi$.

\lead{At a cyclic subgroup of order four.}
On the twelve currents from $g$ the action of $a$ is regular in three copies as before. The rank of $1+x$ is four by the same Gaussian argument, now with ranks eight and four, maximal glue by binary rank eight and commutation by nonzero trace. On the binary Leech space $W_0$ at $j$,
\[
              \rk(1+\bar x)(1+\bar z)(1+\bar a)(1+\bar g)=1 .
\]
Indeed take $x$ unsigned as in \S\ref{sec:rankthree}. For each $p,q$ above use code signs $c,d$ of $a,g$ fixed by $\xi$, satisfying
\[
           (1+p)c\in\{D_0,D_1\},\quad
           (1+q)d=\mathbf1,\quad (1+p)d+(1+q)c\in\{0,\mathbf1\}.
\]
These include every lift by the squares and commutation modulo scalar signs. Binary Leech reduction gives rank one for all $6144$ choices (\texttt{squares4.py}). By Lemma~\ref{lem:pairfront} this is the norm rank on the currents. Again a regular eight-space splits off, leaving one cyclic regular four-space with trivial $x$.

A separate calculation (\texttt{rootgram.py}) starts with the $4!^2 2^4$ possible bijections of the first dodecad intertwining $\xi$, for each target dodecad. The code modulo dodecad signs identifies the even subsets modulo complements on the two sides. Thus eleven pairs through one point determine the permutation on the other side whenever it exists. Testing code preservation recovers $192+192$ elements. On the Leech space use pairings with an odd Gram minor of size $24$ in place of coordinate reduction. In the $48$ cases with $128$ sign pairs each the ranks on the twelve currents of $1+x,1+z,(1+z)(1+a),(1+x)(1+z)(1+a)$ are always $4,6,3,1$.

A permuted basis on the currents permutes the exterior monomials at all odd frequencies by Lemma~\ref{lem:fields}. Lifting twice gives signed permutation and the complete orbits of lengths eight and four give the stated series, with positive signs by divisibility by eight. Apply Theorem~\ref{thm:fourranks}.
\end{proof}

\subsection{Existence and conjugacy for two independent squares.}

There is an extra issue in realizing the $6144$ possibilities just
tested. Commutation in two Conway projections by itself gives
commutation upstairs only modulo the line $H$ in Lemma~\ref{lem:tri}.
We resolve that ambiguity by computing a square.

\begin{prop}\label{prop:squarefiber}
The good abelian two-groups of rank three and order $32$ form two
Monster classes, one of each abstract type in
Theorem~\ref{thm:rkthreefull}. Over a fixed $E_*$ there are
$12288$ of type $C_4^2\times C_2$ and $24576$ of type
$C_8\times C_2^2$. Each $C_4\times C_2^2$ over $E_*$ with square of
type $B$ lies in exactly $16$ of the former.
\end{prop}

\begin{proof}
Use the marking $x,j,z$ and put $P=\langle j,z\rangle$ as in
\S\ref{sec:rankthree}. We treat the first type, the second being
Proposition~\ref{prop:rootfiber}. We use the same permutation coordinates
on the two projections at $j,z$. To justify this, the identifications
of $C_\M(P)/R_0$ with $M_{12}:2$ differ by an inner automorphism:
$M_{12}:2=\Aut(M_{12})$ by \cite{Atlas}, its simple derived subgroup
is characteristic and has trivial centralizer. Change dodecad frames
accordingly. In each projection arrange that $x$ is the unsigned
$\xi$ by code signs, using the ordered $AC$ calculation. The two
ten-spaces then have their natural identification. Indeed their
equivariant identification by Lemma~\ref{lem:tri} is unique. The
pairing argument on pairs of points in \S\ref{sec:rankthree} applies
to any invariant bilinear form, since four-transitivity also exchanges
the two inputs, and its diagonal is an invariant linear form.

\lead{A central term.}
Write $A=D_0$, $B=\mathbf1+D_0$, $J=\mathbf1$ for the words of
the two dodecads and their union. Let $p$ be one of the twelve
fixed-point-free involutions of $M_{12}$ centralizing $\xi$.
For an element $r\in C_\M(E_*)$ over $p$ write $c,d$ for the signs
of its projections at $j,z$, so $c,d\in\mathcal G^\xi$.
The two classes in $V_0^\xi$ can be prescribed independently, by
$B_z,B_j$ and the fixed-vector calculation in \S\ref{sec:rankthree}.
For $r^2\in PH$ the two words
\[
            u=(1+p)c,\qquad v=(1+p)d
\]
belong to $Z=\{0,J,A,B\}$ and do not depend on representatives.
Conversely this condition puts $r^2$ in $PH$ by the joint kernel.
Identify $H$ with $\F_2$ and write its generator as $h$.
Let $l$ take $A,B$ to $1$ and $0,J$ to $0$. We claim
\[
             r^2=z^{l(u)}j^{l(v)}h^{1+[u,v]},
 \qquad [u,v]=
 \begin{cases}1&u,v\ne0,\ u\ne v,\\0&\text{otherwise}.\end{cases}
 \tag{*}\label{eq:squarefiber}
\]
The $P$-coordinate is read directly in the two projections. To get
the central coordinate observe first that at each word of $Z$
there are four sign classes and they are a single coset of
$(1+p)V_0^\xi$. These changes come from conjugation and preserve
the square. Multiplication by $PH$ also preserves it. Hence the
exponent $f(u,v)$ of $h$ is well defined.

Changing $c$ and $d$ separately by two fixed classes for $p$
is realized by multiplication by elements of $B_z$ and $B_j$.
Their commutators with $r$ lie in $PH$, central here. Consequently
the mixed difference of $f$ is their commutator by expanding the
square. By Lemma~\ref{lem:tri} this is intersection parity, which in
the two word coordinates is the alternating form $[\ ,\ ]$ above.
For the finite check, on the $16$ classes with $(1+p)c\in Z$ compare
all pairs of restricted subsets modulo complements. The four over
zero form the radical, and each pair of distinct nonzero images
gives parity one.

For $l(u)=l(v)=0$ we have $f(u,v)=1$. Otherwise $r$ would lift the
excluded elementary row with six transpositions in
\S\ref{sec:rankthree}. We also have
$f(A,J)=f(B,J)=f(J,A)=f(J,B)=0$ by the already realized roots of
$z,j$ in Proposition~\ref{prop:rootfiber}. Thus $f(u,J)=f(J,u)=1$
for $u=0,J$ and zero otherwise. The mixed difference with base point
$(J,J)$ gives
\[
        f(u,v)=f(u,J)+f(J,v)+f(J,J)+[u+J,v+J]=1+[u,v].
\]
This proves~\eqref{eq:squarefiber}.

\lead{The two roots.}
Seek $a^2=z$, $g^2=j$ and $[a,g]=1$, both roots centralizing $E_*$.
Their permutations $p,q,pq$ must all be among the twelve involutions,
by applying the first model row also at the other choices of square.
There are $48$ ordered pairs, forming a single orbit of the $384$
permutations used above. At $j$ take the two signs $c,d$ of $a,g$.
The conditions for the requested squares in the signed projections
and for commutation modulo scalar signs are
\[
      (1+p)c\in\{A,B\},\quad (1+q)d=J,\quad
                   (1+q)c+(1+p)d\in\{0,J\}.
\]
At $z$ interchange the two roles. These are exactly the tests on
the two roots separately by~\eqref{eq:squarefiber}, together with
commutation in both Conway groups.

For clarity, the rest of the finite calculation
(\texttt{squarefiber.py}) is as follows. At each ordered pair take
the $64$ classes in $V_0^\xi$ for each sign. There are eight pairs
satisfying the display. They form one translate of the eight values
$((1+p)w,(1+q)w)$ on that six-space. The word
\[
                       (1+pq)(c+p d)
\]
is constant on these eight. It is one of $A,B$ and is the
\emph{other} one on reversing $p,q$. Thus the two projections of $ag$
supply distinct nonzero words, and $(ag)^2=jz$ by
\eqref{eq:squarefiber}. As the commutator already lies in $H$,
this proves commutation upstairs. Equal nonzero words would have
given the wrong square.

The two sign pairs can be attained independently, as before. The same
calculation gives rank six for the stacked differences of the two signed
roots on $F=W_0^{\langle\bar z,\bar x\rangle}$, in all $128$ lifts
for each ordered pair. Restricting to $F\cap(B_j/\langle j\rangle)$
leaves rank at least five, and the induced pair on the ten-space has
rank three on $V_0^\xi$. Hence the two remaining $H$-coordinates
can be changed independently by conjugation fixing the marks, exactly
as for one root. This proves transitivity on subgroups for the marking.

Each of the $48\cdot 8^2$ projected choices has $8^2$ lifts, giving
$196608$ ordered root pairs. Each subgroup with square plane $P$
has eight choices for each root, leaving $3072$ groups. There are
four possible square planes, transitively permuted by $N_\M(E_*)$.
Finally each group contributes three subgroups containing $E_*$
of the first row of Proposition~\ref{prop:rootfiber}. Double counting
gives $3\cdot12288/2304=16$ as claimed.
\end{proof}

\section{Two independent eighth roots}\label{sec:eightfour}
\begin{thm}\label{thm:eightfour}
A Monster $C_8\times C_4$ with good involution plane and passing $C_4\times C_2$ subgroups passes, also with a centralizing odd cyclic group provided the corresponding proper tests pass.
\end{thm}
\begin{prop}\label{prop:eighteight}
A $C_8^2$ passes under the tests on its proper subgroups.
\end{prop}
These are consequences of Theorem~\ref{thm:lastK} below. Indeed pure planes admit no eighth root alongside an independent involution by \S\ref{sec:eighttwo}. On the subgroup killed by four use \S\ref{sec:pair}, which gives the mixed kernel $\langle a,x\rangle$. Every proper test through sixteen follows from Theorems~\ref{thm:fourtwo}, \ref{thm:eighttwo}, \ref{thm:pair} and the cyclic tests (the possible eighth-root positions with independent involution exclude $\cl{8E}$ once the fourth-root tests hold). No larger abelian case enters the proof of Theorem~\ref{thm:lastK}.

Here is the form needed there for a cyclic image of order four on $S$. Use the $\cl{8C}$ model of Proposition~\ref{prop:eighttwo}, with the two $B$ marks interchanged to read position $140$ from the site model at $145$. Compute the simultaneous quotient by the site swap and $\sigma$ of cycle lengths $4,8$. The rotation comparison applies since all other terms are induced. Reflect the cycle indicators as in \S\ref{sec:four} to orthogonal momenta $\lambda_L$ of squared norms $2L$, $L=4,8$. Among nonnegative products of their signed exponentials only opposite momenta at mode $2L-1$ survive, giving the vacuum. Indeed only oscillator terms below $2L$ need checking. The only possible one has degree eight on the short cycle, where $\lambda_8$ has coordinate $-8/6$, even at two.

For positive odd $s$ use modes $L(1-s)-1$ for creation, replacing $s$ by $-s$ for contraction. The commutator formula pairs equal frequencies of opposite signs since $\binom{L(1-s)-1}{2L-1}$ is odd by reduction modulo $X^{2L}$ in $(1+X)^{L(1-s)-1}$. Products of distinct creation labels are independent by dual contraction and exhaust $W$ by its graded dimensions. This also shows that a square of a creation operator kills the vacuum, since the square commutes with all the contractions and has positive degree. Hence it vanishes on the spanning products. Thus we obtain nonsingular alternating planes at scales four and eight, the second intrinsically cut out by the first contractions.

\section{Abelian Sylow two-subgroups}\label{sec:abelsyl}
\begin{thm}\label{thm:abelsyl}
For a Monster subgroup $G$ whose Sylow two-subgroups are abelian, the integral conjecture holds if and only if all the following tests pass:
\begin{enumerate}
\item No $\cl{8E}$ occurs. The odd-primary criterion of Theorem~\ref{thm:oddcriterion} holds.
\item Every elementary abelian two-subgroup belongs to the six types in Theorem~\ref{thm:elementary}. No $C_4\times C_2$ has all four order-four elements in $\cl{4C}$.
\item Every $ABB$ plane with centralizing odd element passes the three exclusions of Theorem~\ref{thm:norm2}.
\end{enumerate}
In particular this classifies all abelian Monster subgroups. For abelian groups the normalizer tests in the odd-primary criterion use only centralizing elements. All elementary abelian two-group tests can be made just on the subgroup of involutions of one Sylow two-subgroup and its conjugacy type.
\end{thm}
\begin{proof}
Necessity follows from the stated exclusions. For centralizing odd groups use Theorems~\ref{thm:fourtwo}, \ref{thm:eighttwo}, \ref{thm:pair}, \ref{thm:pairpure}, \ref{thm:rkthreefull} and the elementary tests. The positions after Theorem~\ref{thm:fourtwo} exclude larger exponents at rank at least two. The only deferred cases are the two groups at the start of \S\ref{sec:eightfour}. In particular the argument through order sixteen depends on the mixed fourth-root case in \S\ref{sec:turn} alone among these three forward references.

An odd automorphism trivial on involutions is trivial, since squaring identifies all successive exponent layers with subspaces of the first and the kernel on a filtration has two-power order. At rank two a nontrivial odd action therefore needs a pure $C_4^2$ among nonelementary groups, by class and height. At rank three it allows $C_4^2\times C_2$ or $C_{2^s}\times C_2^2$ with $s=2,3$ and cyclic involution $x$. Otherwise it fixes both $x$ and another point. All these cases have signed bases positive on full labels. Take simultaneous Brauer quotients by stages and use signed induction as in \S\ref{sec:normal}. This is canonical for normalizers since simultaneous invariants map onto the successive quotients with kernel the proper transfers, by the permuted basis.

For pure $C_4^2$ the cube of the action centralizes the group and the centralizer has odd part at most three by Theorem~\ref{thm:pairpure}. The three scale-eight currents admit odd order only one or three here by $|\GL_3(2)|=168$, giving the known twists. At order thirty-two there is one current at each of scales eight and sixteen, both fixed. Finally in $C_4\times C_2^2$ take a stable pure complement to $x$ by odd averaging. On its twelve currents the odd element lies in $M_{12}$ and centralizes the fourth root since the quotient is cyclic. That root squares to $\xi$ and has two-group centralizer by \S\ref{sec:rk3root}. Hence the action is trivial. Use Proposition~\ref{prop:induction}.
\end{proof}
\parttop{X}{Nonabelian groups through order sixteen}{Nonabelian two-groups through order sixteen}{The action of a single central involution can leave several possible extensions. Here the distinction between them is made on the integral lattices or their successive quotients. Theorem~\ref{thm:through16} gives the resulting test.}

\section{Two dihedral groups with the same character data}\label{sec:diaA}
Write $g$ for the rotation of a dihedral group of order eight, $t=g^2$ and $v$ for a reflection.
\begin{thm}\label{thm:diaA}
Suppose $t$ has class $\cl{2A}$. Goodness requires all four reflections to have class $\cl{2B}$. Under this condition there are exactly two conjugacy types. The one with centralizer order divisible by five fails with reciprocal cusp rate $64/5$. The other is good. For this second type and an odd cyclic centralizing group it suffices to check the proper two-subgroups with the same odd group.
\end{thm}

\lead{Counting lifts, including quaternion lifts.}
Opposite reflections are conjugate, so the plane test forces the assertion about reflections. In $C_\M(t)=2.\mathrm B$ the positions of $g,v$ are $6,7$, all lifts over $\cl{2C},\cl{2D}$ in $\mathrm B$. Fix $\bar g$. The number of $\bar v,\bar g\bar v$ both in an involution class $a$ is
\[
 \frac{|\mathrm B|}{|C_{\mathrm B}(a)|^2}
 \sum_{\chi\in\mathrm{Irr}(\mathrm B)}
 \frac{\chi(a)^2\chi(\bar g)}{\chi(1)}.
\]
The following are the counts and positions of $\bar v$ in $T=C_{\mathrm B}(\bar g)=(2^2\times F_4(2)):2$ \cite{Atlas,CT}.
\[
\begin{array}{c|r|r}
 a&\text{count}& T\\\hline
 \cl{2A}&2&125\\
 \cl{2C}&184246272&220\\
 \cl{2D}&710490690&128,129
\end{array}
\]
Use subset sums of involution class lengths (\texttt{dihedral.py}). In the last row exclude $\langle\bar g\rangle\times F_4(2)$ since its lifts commute with $g$ by perfectness of the simple factor. This removes in particular the two classes each of sizes $4385745,350859600$, unique at these lengths in the characteristic simple factor before translating by $\bar g$. In each row squares determine the commutator $t$, so conjugation realizes both changes of sign independently. The last row has orbit lengths $8771490,701719200$, with odd centralizer parts $45,9$ unchanged on lifting.

\lead{Which quotient detects the difference?}
For $A=\langle t,v\rangle$ use the plane quotient $S$ of \S\ref{sec:mixed}. The action factors through $O_8^+(2).2$ since the interchange transposes two classes of $O$, giving an outer transposition in $\Aut O$. The outer involutions $41,42$ have centralizers of orders $2903040,9216$. Thus $128$ gives $41$, by the factor five.

At $t=x,v=jy$ compare two lifts acting on $S$,
\[
\begin{array}{c|l|c}
 \text{interchange}&\text{orbits on oscillator letters with }v&1/\alpha\\\hline
 u=\pi y&2,2,4,4,4,8&64/5\\
 \pi&4,4,8,8&32
\end{array}
\]
Here $y\pi y=\pi^{-1}$ and $j$ times any of $y,xy,u,xu$ has twelve fixed letters and $264$ short vectors. To locate $u$, on the extraspecial quotient $E/\langle b\rangle$ the $j$-spaces are dual as $j$ inverts $b$. The positive one is the ternary code (Lemma~\ref{lem:signed}). Duality persists on invariants of $\langle x,u\rangle$, normalized by $y$. Thus imposing $jy$ leaves the dimension of the positive side, namely three by the $27$ fixed words. These classes lift by coprimality and survive the binary kernel. Hence $u$ gives $41$ since $27\nmid9216$.

Use the lattice calculation in both rows since $v$ exchanges both nontrivial rotation spaces. The theta numerator has polynomial growth at zero and is at least one there along the imaginary axis. The oscillator product gives the displayed rates. On the dihedral group the test is defined on the full ring by $\dim\T_g\T_v\T_t$, since $t$ is central with abelian quotient and on the grades the inner two operations compute $S$ naturally. This excludes $128$.

For $\pi$ the fixed momenta are precisely those for $\pi,j$ since $y$ preserves each cycle. The signs are positive and $\theta_3(q^2)^2\theta_3(q^4)^2$ gives $V$ as at $54$ in Theorem~\ref{thm:fourtwo}. This realizes $129$. The lattice basis is signed, and the exchanged rotation spaces are induced from $\langle\pi\rangle$ with permutation there also on the Monster side. Hence the same signed induction argument applies.

The words fixed by $\pi,y$ in $E^j$ are constant independently on $\{0,\infty,2,3,4,8\},\{1,7,5,6,9,10\}$. They give a Sylow three-subgroup of the centralizer, acting on $S$ by momentum characters through the rotation comparison. Each nonzero constant phases one theta at each scale since both cycle lengths are units at three. By the triple product the ratio at scale $d$ is $U(q^{3d})/U(q^d)^3$ for $U(q)=\prod_{m>0\ {\rm odd}}(1+q^m)$. With $A(\tau)=\eta_2\eta_4/(\eta_1\eta_8)$, one and two nonzero constants give $A(2\tau)A(6\tau)$ and $A(6\tau)^2/A(2\tau)^2$, both good by Proposition~\ref{prop:8D}. Odd-local tests are cyclic. This proves Theorem~\ref{thm:diaA}.

\section{The quaternion group over a class A involution}\label{sec:quatA}
\begin{thm}\label{thm:quatA}
All quaternion groups of order eight in the Monster with central involution of type $\cl{2A}$ are conjugate. The grades are permutation lattices locally at two. Their full fixed-label series is $T_{\cl{8C}}$. Every two-local test on extending by a normalizing odd cyclic group passes.
\end{thm}
\begin{proof}
For $Q=\langle g,v\rangle$ with $g^2=v^2=t$ use the middle row above. We show that the lifts of both elements at $125$ act trivially on $H=\T_g\T_t(L_n/2L_n)$. Set $g=\pi$ and
\[
 \begin{split}
 w&=(0\,1)(2\,9\,8\,5)(3\,10\,4\,6)(7\,\infty),\\
 \sigma&=(0\,1\,\infty\,7)(2\,6\,4\,9\,8\,10\,3\,5),\qquad u=\sigma w^{-1}.
 \end{split}
\]
Then $w^2=x$, $w$ inverts $\pi$ and $\sigma^2=\pi$. Both $u,gu$ are involutions in the plain $M_{11}$, conjugate to $x$, hence project to $\cl{2A}$ by the $AAA$ calculation. On $H^b$ use the common lattice part. The operator $u$ preserves each $\pi$-cycle, hence every fixed label. To span $H$, adjoin to $b$ the all-ones character in $E^j$. Its traces $-12,78$ on the lattice representation and exterior square give Conway position $5$ and fusion $\cl{3B}$ at $j$. This gives a pure plane by extraspecial conjugation. For each nonidentity $b'$ in it, $gb'$ has the unique position $40$ in \texttt{2.B} for these parts. Conjugation preserving $g$ therefore carries the assertion to $H^{b'}$, since both lifts at $125$ act alike. Apply plane averaging.

Take $v=jw$. The grades are signed permutation by rotation comparison as above, and all signs are positive by restriction to $t$ and the three $\cl{4B}$ groups. Thus the full Brauer quotient is
\[
                \T_v H=\T_{uv} H=\T_{j\sigma} H .
\]
Odd elements centralizing $Q$ fix both projections at $125$ and their lifts. Hence we have the cyclic test, including twists, at $\cl{8C}$ by \S\ref{sec:two}.

For a three-cycle of the directions, $C_\M(Q)/\langle t\rangle\simeq{}^2F_4(2)$. Indeed centralizers of the projections lift after adjustment by $Q$, uniquely modulo $t$. Divide the centralizer at $220$ by the projected plane. This is the fixed subgroup of the graph involution on $F_4(2)$. Position $220$ is the unique outer involution class by the direct product counts. The outer action interchanges the other two central elements of the direct product since $|Z(T)|=2$, and interchanges the two root classes. Use a representative inducing the standard graph involution in the split extension. Its fixed group has order $143769600/4$ and is complete, being the full automorphism group of its characteristic simple derived group \cite{Atlas}.

In the conjugate model $Q=\langle\pi,w\rangle$, $e=(0\,\infty\,7)(3\,5\,6)(4\,9\,10)$ sends $\pi,w$ to $w,\pi w$. It preserves both site orbits, acting trivially on the $b$-fixed full quotient. On $E/\langle b\rangle$ the $Q$-fixed space is a symplectic plane. Its positive line consists of constant words by orbit lengths $4,8$ and weights $6,9,12$, the other line is dual. Its preimage centralizes $Q$ by coprimality, giving a Sylow group of order $27$. Here $e$ acts trivially on the lines and centre, hence on the group since it commutes with $z$ acting by negation on the plane. By completeness its action on $C_\M(Q)/\langle t\rangle$ is therefore conjugation by a power of $b$, as a three-element centralizing this Sylow group belongs to its centre. Correct $e$ by the inverse power. It now centralizes $C_\M(Q)$ since the remaining commutators have exponent two. It still acts trivially on the $b$-fixed quotient, hence everywhere by conjugacy of elements of order three in the Ree group (single product position $223$ with two-part $220$) and plane averaging. Conjugate any odd action into the resulting Sylow three-group of the induced automorphisms. It then differs from a power of the corrected $e$ by a commuting odd centralizer element. This reduces the full quotient to the preceding twists and proper inductions to \S\ref{sec:normal}.
\end{proof}

\section{Dihedral rotations with central square of type B}\label{sec:diaB}
\begin{thm}\label{thm:diaB}
Let $P$ be dihedral of order eight with central involution $t$ of class $\cl{2B}$. Goodness is equivalent to both planes having type $BBB_{16}$. With an odd centralizing cyclic group adjoined, require the tests for the proper two-subgroups with that group. These conditions suffice.
\end{thm}
\begin{proof}
Opposite reflections are conjugate, so the plane test gives necessity. Set
\[
          C=\T_t\bar L_n,\qquad K=\T_v C,\qquad F_0=\T_g K .
\]
We show that $C$ is permutation and compute $F_0$ including twists. At $t$ put $a=\bar g,c=\bar v$ in the Conway quotient. Both $c,ac$ have position $4$. For $a$ the possibilities are $1,2,3$ for $\cl{4A},\cl{4C},\cl{4D}$.

For $1$ use $F_0=K$ and Theorem~\ref{thm:cross}. For $2$ use the $AC$ table of \S\ref{sec:rankthree}. In row $r=0$ choose an involution $g_0$ over $a$ commuting with $v$ by the second elementary extension there, conjugacy of the ordered pair and surjectivity at a pure plane. Then $g_0^{-1}g\in Q_t$ has vector in $W_0^{a,c}$ by squares and commutation modulo $t$. This space is singular ($T\subset S_0$ there), so the vector lift commutes with $v$ by the same calculation, impossible. At $r=4$ we have the action of $E_*$, giving permutation and series $V$. The image of $c$ in $O$ at $a$ is $6$, with only product $34$ for a nontrivial odd twist, giving $T_{\cl{48A}}$ by \S\ref{sec:normal}.

\lead{Anticommuting lifts at $3$.}
The Conway lifts of $c,ac$ are involutions with product squaring to $-1$. With $c$ a dodecad sign, $ac$ swaps the dodecads. The $792$ unsigned involutory swaps in $M_{12}:2$ are conjugate under $M_{12}$ by centralizer order $120$. For one swap $\sigma$ both fixed code and image of $1+\sigma$ have size $64$. Hence sign conjugation suffices and there is one orbit. On the binary Leech space $(1+c)(1+ac)$ has rank six, giving freeness (\texttt{dihedral.py}).

Realize such a pair in the lattice model with $v=j,t=z$. In $6.\mathrm{Suz}.2$ the centralizer at $j$ has order $380160$, generated by the signed $2.M_{12}$ and $j$. The stabilizer of the pair $\{\pm j\}$ has twice this order by the unique outer involution position $130$ \cite{CT}. Projecting off dodecad signs gives $M_{12}:2$, since the perfect factor maps onto $M_{12}$ by simplicity and order, and anticommutation swaps dodecads. Thus the kernel is $\{\pm1,\pm j\}$. Lift $\sigma$ in $6.\mathrm{Suz}$ by adjusting by $j$. The lift $g$ anticommutes with $j$, has trace zero and squares to $\pm1$. Involutions there have positions $4,5,8$, fusing to $2,4,3$ in \texttt{2.Co1}, all of nonzero trace. Thus $g^2=-1$ and $gj$ is another reversing involution.

Both reflection planes have the required type by rotation-normalizer conjugacy. The lattice operation at $t$ gives exterior factors at odd frequencies on the free space above. Permutation passes to the Monster since exchanged rotation spaces there induce from the order-two quotient of $\langle g\rangle$. These spaces vanish on passing to $K$ on both sides. Thus $g$ exchanges six pairs on the twelve currents, one pair per regular orbit. This identifies the Monster projection as $3$, since $1,2$ would give ranks zero and four respectively (use $x$ at $r=4$). Halve odd multiplicities as at $63$ in Theorem~\ref{thm:fourtwo}. The twisted series squared is the twist on $K$ at $2\tau$, with the same eta and translation test. In all rows $F_0$ has even weights only.

\lead{Recovering the lattice.}
Work on an odd eigenspace $D$ over an unramified ring. Remove the nonsingleton orbits in $C$ by induction. Free orbits lift with generators and duals at $t$ of the prescribed sign. For length two pass to the Tate space of the stabilizing direction. On a plane use its signed basis with prescribed signs. On $\langle g\rangle$ the surviving types are the two lines in even weight and the signed augmentations in odd weight. Their multiplicities are separated functorially since unlike lines have no maps, and tensoring by the augmentation exchanges the two lists up to free terms. Inversion preserves each type. An exchanged pair thus lifts inside one multiplicity space. The translates split on the stabilizer by independence modulo the endomorphism radical and then on the group by first-coset adjunction as in Lemma~\ref{lem:cut}. The remaining $C$ is still permutation, finally trivial and equal to $F_0$.

On either reflection plane only positive lines, regulars and terms induced from a reflection remain. Induction from $t$ would give pairs in $C$. Opposite reflection terms are distinct on restriction, hence exchanged and removable by induction. Do this on both planes and remove regulars of the full group.

On $\langle g\rangle$ as well we have only regulars and lines by Lemma~\ref{lem:inflate}, since $C$ is trivial and supported in even weights. We give a binary argument used again below. Write $X=g-1$, $Y=v-1$ on the reduction. Use free generators $m$ over $k[X]/X^4$ and trivial terms $T$. The norm vanishes, so $X^3Y=0$ and
\[
 Ym=XmJ+X^2mJ'+X^3mJ''+e,\quad e\in T,\qquad
 vX=(X+X^2+X^3)v .
\]
Since $YT\subset T+X^3\bar D$, the coefficient of $X^2m$ in $Y^2m$ gives $J^2+J=0$. But $X^2\bar D$ is free on $v,gv$ by the plane restrictions, so $J,I+J$ are both invertible. Thus there are no free generators, and $\bar D=C$ is trivial. Both planes therefore act trivially integrally. The induction terms are controlled by proper restrictions, using the finite cyclic and plane lists and the double-coset formula. Full-support tests therefore read precisely the positive lines counted by $F_0$.
\end{proof}

\section{Quaternion groups with central involution of type B}\label{sec:quatB}
Write $Q=\langle g,v\rangle$, $g^2=v^2=t$ of type $\cl{2B}$. A string gives the types of the three cyclic subgroups of order four with the digit omitted. Project at $t$ to $\mathrm{Co}_1$ and write $d$ for the common fixed dimension of the image on $W_0=\La/2\La$.
\begin{prop}\label{prop:qfree}
The only possibilities are $AAA,ACC,CCC,DDD$. In the last case $d=6,8,12$. At $d=6$ the whole group passes, including all the two-local tests on extending by an odd normalizing element.
\end{prop}
\begin{proof}
In \texttt{2\^{}24.Co1}, types $A,C,D$ give positions $4,6,11$ by fusion of $5,8,13$. Lifts square to $t$, so a product within the list gives a quaternion group. The character sum of \S\ref{sec:diaA} for positions $(i,j)$ at $j$ gives
\[
\begin{array}{c|rrr}
 j\backslash i&4&6&11\\\hline
 4&4192256&0&0\\
 6&14336&1566720&0\\
 11&0&0&4767232
\end{array}
\]
and zero for three distinct positions (\texttt{quaternion2.py}).

In $DDD$ fix the first image at Conway position $3$. The second has orbits of lengths $41600,8190,2$ with $d=6,8,12$ \cite[Table 3]{Bates}. Above each there are at most $2^d$ choices with first lift fixed modulo $t$, since any change belongs to the joint fixed space by squares and commutation. Equality follows from
\[
                41600\cdot64+8190\cdot256+2\cdot4096=4767232 .
\]
At $d=6$ conjugation by $Q_t$ accounts for all choices. The first difference has rank twelve equal to its nullity and the second has rank six on the first kernel. Remove central signs by quaternion conjugation.

Use signed sites from Lemma~\ref{lem:signed} with the following images ($11=\infty$) and negative inputs.
\[
\begin{array}{c|l|l}
a&7,5,6,9,8,1,2,0,4,3,11,10&2,5,7,8,9,11\\
b'&10,8,9,6,5,4,3,11,1,2,0,7&1,5,6,7,9,10
\end{array}
\]
All three matrices square to $-1$ on the code model. Take $g=a,v=jb',t=z$. Reversal gives $\cl{4D}$ for $v,gv$, hence for $g$. In the lattice calculation the two differences after conjugation by $F$ have product of rank three on twelve sites. Thus we have three regular four-sets and on both alphabets six, even with interchange since tensoring preserves freeness. Lift six generators and their translates at two, with $t$ acting by negation. The signed basis passes to the lattice vertex algebra, hence to the Monster since the exchanged rotation terms induce from a signed cyclic $\cl{4D}$. After $t,v$ there are twelve currents with six pairs under $g$ by the same exterior calculation as in \S\ref{sec:diaB}. Lemma~\ref{lem:pairfront} thus gives rank six for the product of the differences in the Monster projection, proving $d=6$.

On the six scale-four currents the full signs are positive by the cyclic $\cl{4D}$ sign $(-1)^{n/2}$. Use the same halving for centralizing twists as in \S\ref{sec:diaB}. All powers have integral traces on the twelve by cyclic saturation in weight two, hence also on the six by algebraic integrality. This gives a cyclotomic determinant, sufficient for the eta test since each odd-frequency product has index product one.

Up to Frobenius these six currents carry the action on the image of the product of differences by Lemma~\ref{lem:pairfront}. The whole Conway centralizer lifts by conjugacy and quaternion adjustment. Modulo the projected plane it is $G_2(2)$: the field involution on $G_2(4)$ in $(2^2\times G_2(4)):2$ has orbit $41600$ by its fixed group and the swap on the elementary factor, which also makes its product with the first point conjugate. The quotient is complete by its characteristic simple derived group $U_3(3)$ \cite{Atlas}. A seven-element acts nontrivially on the six, else trivially on $W_0$ by the radical filtration of the free module and coprimality. The perfect pairing therefore gives distinct dual triples and centralizer of order $49$ on the six-space.

An odd normalizing element acts on the joint centralizer quotient by an inner automorphism. Remove an odd representative. The residual operator on currents commutes with the joint image and its cube belongs to that image since odd automorphisms of $Q$ have order dividing three. By the order $49$ bound it belongs to the image itself. The currents generate, so centralizing twists suffice. Use \S\ref{sec:normal} for proper inductions.
\end{proof}

\subsection{The common sign projector.}\label{sec:compareC}
In $ACC$ use $t=j$, the involution $x$ over position $2$ of \S\ref{sec:four} and
\[
 S=\T_x\mathcal A,\quad\mathcal A=\T_t(L/2L),\quad
 U=(1+\bar x)W_0,\quad Y=W_0^{\bar x}/U .
\]
Over each fourth root $v$ of $t$ above $\bar x$, let $D_v$ on $S$ project onto the types with negative trace at $v$.
\begin{lem}\label{lem:projectC}
On every grade of $S$, all these projectors coincide.
\end{lem}
\begin{proof}
The projector is canonical. In even grades use the two lines, in odd grades tensor by the augmentation ideal to reach the lines up to free terms and a common reversal of sign. Maps between opposite parities vanish on the first Tate space by signs at $t$. Cyclic periodicity and tensoriality show that signs multiply, so $D_v$ is a self-adjoint derivation.

The binary $24$ consists of four single and four exchanged pairs of anisotropic planes under $\bar x$. Indeed the $E^j$-characters of Lemma~\ref{lem:signed} give inverse pairs of lines by odd reduction and an individually fixed line has trivial action of $x$. The group $2^{1+8}_+.O=C_{\mathrm{Co}_1}(\bar x)$ acts through $O=\Omega_8^+(2)$ on both $Y$ and $U$. In either the normal two-group has nonzero fixed space with nontrivial, hence faithful, $O$-action since $(E^j)^x$ fixes no vector there by the single and repeated coordinates. The factor $5^2$ requires dimension eight. On $Y$ the image is the full connected orthogonal group by order and perfection.

At $t$ the centralizer of $x$ has order $2^{17}|C_{\mathrm{Co}_1}(\bar x)|$ by position $6$, so covers that group and contains the preimage of $W_0^{\bar x}$ in $Q_t$. Hence $v=xc$ with $c$ in this preimage and nonsingular image $a\in Y$. Conjugation by $Q_t$ changes the vector by $U$ and $tv=v^{-1}$ has the same projector. Thus $D_v$ depends equivariantly just on $a$ by \S\ref{sec:eight}.

Use the lattice $D$ of \S\ref{sec:quaternion}. Fixed momenta have singles $r$ and repeated entries $p$ of weight $r^2+2p^2$. The integral part has even single sum, the half-integral part odd. In weight two there are four toral states, $24$ single-coordinate roots and eight repeated-coordinate roots. The $128$ half-integral lines of weight three complete a generating set. Indeed their momenta with the roots generate $D^x$. Leading products give all exponentials, then ordered products give their creation series. In the permuted local basis obtained by reflection $F$, the series for a singleton is unchanged and on $a+xa$ only products of equal coefficients survive. These give every fixed oscillator label. Local coefficients follow by integer approximation in bounded degrees.

Put $a$ in the first single plane. The fixed ternary code projects bijectively to the four singles by the eleven indicators. Rotate at one of the other three singles alone among the singles. The support is odd, divisible by three and at least six, hence nine. Lift to order three centralizing $v$ by the preceding adjustment, removing any sign by a vector pairing to one with $a$. On $S$ use the code phases in the reflected coordinates. The rotation and its product with $\bar x$ give natural traces $-3,5$ and exterior-square traces $6,14$, placing its product with $v$ at $89$ above $t$, hence $\cl{12H}$. The unsigned trace in weight two is $4+6-4=6$, the signed trace $14$. Thus the negative space has trace $-4$ on dimension $(36-20)/2=8$, with no fixed vector. Every toral or single root vector is fixed for some choice. By self-adjointness $D_v$ projects onto the eight repeated roots.

On integral momenta the sign is therefore $(-1)^{\sum p_i}$ by generation, including degree zero on oscillators. On the half coset this formula is determined up to a common sign. Indeed the opposite-root mode products separate all weight-three lines by their signs at two singles or one repeated site, and the flips at inner product $-1$ connect them. The ambiguity is resolved by the same rotation. With one positive code entry on the singles the repeated entries permute $(1,-1,-1,-1)$. For the stated formula the single contribution is $4(\omega+\omega^{-1})=-4$, the repeated contribution $-(\omega-\omega^{-1})^4=-9$, giving precisely $[q^2]T_{\cl{12H}}=36$ (\texttt{qsigns.py}). All other cyclic terms have trace zero. Hence this is the sign.

Any two nonsingular vectors pairing to one can be put in the same single plane by Witt extension with component adjustment on its complement. This proves agreement along every edge. Distinct perpendicular nonsingular vectors have a common neighbour by solving the two pairing equations, since the polar form on the common perpendicular has positive rank. Thus every projector agrees.
\end{proof}

\subsection{The mixed quaternion signs.}
Take $w=gv$ and let $\lambda$ be positive on $g$ and negative on $v$.
\begin{lem}\label{lem:qglue}
For the configuration $ACC$, with $g$ the first root, only the following terms are needed on the full group over the unramified quadratic ring, apart from proper inductions:
\[
\begin{array}{c|l}
 n\text{ even}& 1,E,\lambda,\lambda E\\
 n\text{ odd}& F_1,F_2,\lambda F_1,\lambda F_2.
\end{array}
\]
On $S$ they give a functorial $\Z/4\times\Z/2$ grading compatible with all products, using the earlier degree and the exponent of $\lambda$.
\end{lem}
\begin{proof}
On $C=\T_t\bar D$, $g$ is trivial and $v,w$ agree. Split off exchanged pairs by lifting generators and duals at $\langle g\rangle$ as in Lemma~\ref{lem:ac}, taking a syzygy first in odd weight. These inductions give zero on $S$. Now $C$ is trivial for the quotient. At $v,w$ the projections on $S$ are identical by Lemma~\ref{lem:projectC} since $g$ lies in $Q_t$. Taking a syzygy reverses all three signs simultaneously, tensoring the first Tate space by a trivial binary line. Thus the sum of the three projections after this adjustment equals the one at $g$, zero for even weights and one for odd weights by \S\ref{sec:four}. Lemma~\ref{lem:simq} gives the lists on undoing the adjustment, with twists trivial at $g$. The $v$-projector distinguishes the two possible twists. For each fixed twist use the tensor and functoriality argument following Lemma~\ref{lem:qplus}. The removed terms vanish on the full quotient.
\end{proof}

\subsection{Changing the answer by a three-element.}\label{sec:acc}
\begin{thm}\label{thm:acc}
A quaternion group $Q$ of type $ACC$ passes. For a commuting cyclic group of odd order, in addition to the cyclic tests there is exactly the following exclusion. An element $h$ of this cyclic group must not give $vh$ of class $\cl{12I}$ for a fourth root $v$ in $Q$ of class $\cl{4C}$. This failure occurs already for some $Q\times C_3$ with all proper subgroups passing.
\end{thm}
\begin{proof}
Keep $U,Y,S$ from \S\ref{sec:compareC}. The vectors for $v,w$ in $Y$ span an anisotropic plane $\Pi$ since their sum represents $g$ and is nonsingular. Conversely lifting such a pair gives $Q$ by the three squares.

\lead{The stabilizer.}
The extraspecial kernel $J$ at $\bar x$ acts trivially on $Y,U$ by Lemma~\ref{lem:projectC}. Its translations $Y\to U$ are nonzero collectively. Otherwise $J$ fixes $U^\perp$ pointwise and acts by an abelian group of maps $W_0/U^\perp\to U$. At each nonsingular $y$ their values fill $U$. Indeed put $y$ in the first single plane. The rotations at the other three give the eight distinct nontrivial characters $(\pm1,\pm1,\pm1)$ on $U$ by the code. Permutations, even sign changes and field conjugation are transitive there. Thus the stabilizer acts irreducibly, and transitivity and spanning by $y$ exclude zero.

Consequently the centralizer of $Q$ gives the full pointwise stabilizer of $\Pi$ in $O$ on $S$. Adjust a lift by $J$ to fix the vector for $g$, lift through the centralizer of $x$ at $t$, adjust $v$ by $Q_t$ since its image in $Y$ is fixed, and remove central signs by quaternion conjugation. The adjustments act trivially on $S$ and the kernels are binary.

\lead{The grading.}
Place $\Pi$ on the first single coordinate. These coordinates agree with those of the torus by inverse character pairs in \eqref{eq:natLie}, normalizing swapped lines by transport. Let $\Delta$ on even weights project onto degree two modulo four in Lemma~\ref{lem:qglue}. It is a binary self-adjoint idempotent derivation commuting with $D_v$. On the eight repeated roots, the image of $D_v$ in weight two, it is scalar by the same eight characters (doubled). Add $D_v$ if needed to make this zero, a change of labelling.

Among the remaining roots, the twelve on the last three singles are one orbit of distinct characters, with scalar zero by a nonzero root sum. Those through the first site are six doublets distinguished by the other signed label. In each order by the first sign. The six matrices agree by bracketing with the preceding roots to change the other label. Opposite labels pair by the off-diagonal plane form, so the common matrix has equal diagonal entries and scalar square. Hence it too is scalar.

On the toral part the norm lattice in single and repeated coordinates is
\[
    (2a,b),\quad a\in(\Z+\varepsilon/2)^4,\quad b\in\Z^4,
       \qquad \sum a_i+\sum b_i\equiv\varepsilon\pmod 2,\qquad
                       \varepsilon\in\{0,1\}.
\]
by summing each pair in $D$. Hence each repeated unit has the class of $(2e_1,0)$ and is nonzero. The single roots span a hyperplane in $D^x/(1+x)D$ since they generate the integral part there. Its annihilator by Tate duality is the line of $(2e_1,0)$, contained in the hyperplane. Opposite-root brackets kill the hyperplane under $\Delta$, and bracketing with roots puts its toral image in the annihilator, hence zero by idempotence.

Spin lines are homogeneous by the degree-zero projections of Lemma~\ref{lem:projectC}. Thus degrees add on momenta and ignore oscillators. Twice a half momentum has degree two and all coordinates odd, forcing scalar one on the six doublets. A character primitive on the four-grading is therefore, on integral momenta,
\begin{equation}\label{eq:accsign}
                (-1)^{r_1}\epsilon^{\,\sum p_i},\qquad
                         \epsilon=\pm1 .
\end{equation}
with the same exponentials up to a common sign on the half coset. Nonprimitive characters give the ordinary or $v$-signed traces and half translations.

\lead{Twists.}
In $\Omega^-_6(2)$ fixing $\Pi$ the odd orders are $1,3,5,9$. For example a five-element leaves a split plane outside its irreducible minus four-space, precluding order fifteen. Nine fails the cyclic order-$36$ test of \S\ref{sec:mixed}. At three use the multiplicity $k=1,2,3$ of the nontrivial binary pair. These exhaust conjugacy up to orthogonal change of basis by uniqueness of the hermitian form and the complementary type. Correct the component on $\Pi$ if necessary, choosing plane coordinates before labelling the grading. The ternary rotations give respectively $4,2,3$ moved repeated sites, and product classes $\cl{12H},\cl{12E},\cl{12I}$ by exterior squares as in Lemma~\ref{lem:projectC}.

For five we need the action on $U$ as well as $Y$. Its symplectic form pairs a preimage under $1+\bar x$ with an image. We claim $O$ preserves the split refinement given by the four repeated planes. Indeed $O$ acts on the $136=2^7+2^3$ split refinements (translate one by the polar form against a singular vector). Any orbit of size $n>1$ has $n\mid174182400$, and $n-1$ is a sum of $28,35,50,84$ by the character degrees through $135$ \cite{CT}. Hence $n=36,64,120,135$. At $36$ the permutation character is impossible as each $35$ takes value $-5$. The remaining lengths cannot sum to $136$ (\texttt{refinement.py}). Thus a refinement is fixed. It must be the indicated one since the ternary rotations preserve it and have no common fixed vector on $U$.

Over the algebraic closure act independently by special orthogonal transformations on the singles and simultaneously on the two copies of the repeated coordinates. They lift by \S\ref{sec:restore}. The kernel on $U,Y$ is invisible on $S$. Indeed in the radical at $U$ the generators $1+sR_{a,b}$ for isotropic coordinate vectors $a$ in $U$, $b$ on the singles, supply every rectangular entry and by commutators the remaining alternating translations $U^*\to U$. They centralize $\bar x$. Their parameter weights $\pm e_i\pm f_j$ mix one single and one repeated coordinate. No difference of distinct weights in either $S_2$ or $S_3$ is proportional to such a weight. Those in $S_2$ are zero, the single roots and $\pm2f_j$, and in $S_3$ the single half signs of odd sum with repeated signs. Hence the subtorus killing the parameter still separates weight spaces. On each, scaling $s$ by conjugation has no effect, so additivity forces triviality. Weights two and three generate the algebra.

Diagonalize the five-element on the last three singles and the repeated space. The lifts preserve the grading, since the first changes momenta by roots on those singles and the paired root groups on repeats leave only equal shifts with even total. On $Y$ one primitive list of fifth roots occurs, on $U$ two since the total trace on the $24$ is $-1$ at position $169$ and $U$ counts twice. Squaring phases on repeats preserves these lists. On half momenta use the unique odd-order square roots.

\lead{The series.}
Modulo proper inductions the eight stable classes in Lemma~\ref{lem:qglue} retain their group algebra. They are distinct by sign and slope also after unramified extension. No odd-rank indecomposable is a summand of a proper induction since its identity would be a relative trace of even trace. Thus use the countable extension in \S\ref{sec:primary} and odd idempotents in \S\ref{sec:mixed}. For exhaustion adjoin proper inductions by the finite lists. Odd-local tests are cyclic.
Here is an exact eta calculation for~\eqref{eq:accsign}. Let $m$ be the order of the image of $h$ on $Y$ and $k,l$ the numbers of moved single and repeated sites in the diagonal coordinates. Half momenta cancel if any single other than the first is fixed, by changing the signs at that site and the first together. They cancel also when $\epsilon=-1$ and any repeated coordinate is fixed, by changing its sign.

Put
\[
 R_+(q)=\prod_{i>0\ {\rm odd}}(1+q^i),\quad
 R_-(q)=\prod_{i>0\ {\rm odd}}(1-q^i),
\]\[
 B_s(d,a;q)=R_s(q)^{2(d-a)-b}R_s(q^m)^b,
 \quad b=\frac{2a}{m-1}
\]
with $b=0$ for the identity. The two terms of the integral-momentum calculation are
\[
       A_s=q^{-1}R_{-s}(q)^2 B_s(3,k;q)B_\epsilon(4,l;q^2)
            \qquad(s=+,-).
\]
Indeed, impose even single-coordinate sum by averaging. The theta products cancel the oscillator denominators and each full primitive list gives the indicated cyclotomic product. The table gives the result on both momentum cosets. A star denotes normalized quarter translation. Only in the fourth row of the positive column does the half coset contribute.
\[
\begin{array}{rrr|cc}
 m&k&l&+&-\\\hline
 1&0&0&T_{\cl{8B}}&T_{\cl{8D}}\\
 3&1&4&T_{\cl{12F}}^*&T_{\cl{24H}}\\
 3&2&2&T_{\cl{24A}}&T_{\cl{24D}}\\
 3&3&3&\text{fails}&\text{fails}\\
 5&2&4&T_{\cl{20E}}^*&T_{\cl{40C}}
\end{array}
\]
For each identification apply the eta criterion at level $16m$ to both terms. The comparison series have this level by \cite[Appendix A]{DGO} and the translation calculation of Section~\ref{sec:two}. The maximum polar degree of the difference in the three levels $16,48,80$ is bounded by $28,104,152$, respectively. The coefficient checks in \texttt{acccheck.py} exceed these bounds.

For $(m,k,l)=(3,3,3)$ and $\epsilon=-1$ invert by $\tau\mapsto-1/(16\tau)$. Eta inversion gives
\[
    A_+/2\mapsto 2q(1+O(q^{4/3})),\qquad
    A_-/2\mapsto q^{-1}(1+3q^{4/3}+O(q^{8/3})).
\]
Indeed the exponents of $A_-$ at $1,2,3,4,12$ are $-5,6,3,-1,-3$. The pole puts zero over infinity for a Hauptmodul, so the leading rate forces a translate in $\tau$, impossible with term $3q^{1/3}$.

\lead{The other sign.}
For $\epsilon=+1$ at the same twist it is important to include the spin terms. In sums over odd $u$, put $\omega=e^{2\pi i/3}$ and $\eta_j=\eta(j\tau)$. The one-coordinate sums are
\[
 \begin{aligned}
 S(q)&=\sum_u q^{u^2/4}=2\eta_4^2/\eta_2,\\
 J(q)&=\sum_u i^u\omega^{2u}q^{u^2/4}=\sqrt3\,\eta_6,\\
 P(q)&=\sum_u\omega^u q^{u^2/2}
               =-\eta_4^2\eta_{24}/(\eta_8\eta_{12}).
 \end{aligned}
\]
The first and last follow by the triple product. For $J$, pair opposite terms. After division by $\sqrt3$ the coefficients on $1,5,7,11$ modulo twelve are $1,-1,-1,1$, and multiples of three vanish, giving Euler's pentagonal expansion.

Use $u$ twice the momentum at each site. On the four singles insert $(1-i^{\sum u})/2$. The first summand vanishes by reflection of the first single with its factor $i^u$. In the second the two factors there give $-1$. Reversing a moving single changes the sign of $J$, reversing a repeated site fixes $P$. The half contribution, up to sign, is therefore
\[
 \frac{S(q)J(q)^3 S(q^2)P(q)^3}{2\eta_2^4\eta_4^4}
      =-6\sqrt3\,\frac{\eta_4^3\eta_6^3\eta_{24}^3}
                         {\eta_2^5\eta_8\eta_{12}^3}.
\]
Under the same inversion put $z=q^{2/3}$. The integral term $A_+/2$ is $O(q)$, while $A_-/2$ and the spin term become, respectively,
\[
 \tfrac12 q^{-1}(1+3z+3z^2+O(z^3)),\qquad
 \pm\tfrac12 q^{-1}(1-3z+3z^2+O(z^3)).
\]
For instance the eta exponents at $24,12$ are $-3,6$ and $3,-3$. Addition gives a forbidden $3q^{1/3}$ after the simple pole, or a leading $3q^{-1/3}$ of absolute coefficient three. A real affine change at infinity has leading coefficient of absolute value one. Thus every primitive choice fails at this twist. The calculation in \texttt{quarticsign.py} checks the two cosets directly through weight $32$ and the transformed coefficients.
\end{proof}

\subsection{A fourth direction for the exterior test.}
\begin{thm}\label{thm:d8d12}
In configuration $DDD$ goodness holds exactly for $d=6$. At $d=8,12$ respectively there are species with reciprocal growth at zero equal to $128/7,128/17$.
\end{thm}
\begin{proof}
On $W_0$ put $X=1+\bar g,Y=1+\bar v$ and $P=Q/\langle t\rangle$. Each of $X,Y,X+Y+XY$ has image equal to kernel, totally singular, with alternating difference pairing. Indeed the lattice lifts square to $-1$, are skew-adjoint and give Gaussian freeness. A difference doubles the norm.

The product $XY$ has rank $12-d$. Split off regulars in hyperbolic pairs. Choose $B(a,XYb)=1$ for the polar form $B$. Each orbit is internally orthogonal by alternation, the cross pairing perfect by augmentation one in the group algebra. Add multiples of $XYb,XYa$ to make $a,b$ singular and repeat on the complement.

In the remainder all images agree, say with $U$. On the quotient by $U$, $B(-,X-)$ is nonsingular alternating and $Y=XT$ gives a second alternating form with self-adjoint $T$ and no eigenvalues zero or one. If $d=8$, this quotient has dimension four. Each cyclic span for $T$ is isotropic by the two alternating conditions on even and odd powers. Thus $T^2+T+1=0$. If $d=12$, the joint centralizer contains a thirteen-element in $G_2(4)$ by the orbit of length two in Proposition~\ref{prop:qfree}. It acts nontrivially here by faithfulness and coprimality, hence irreducibly since $\operatorname{ord}_{13}(2)=12$. So $T$ lies in a finite field. Every permutation of the three directions occurs by uniqueness of that orbit for each first point \cite[Table 3]{Bates}. The induced field automorphisms sending $T$ to $T^{-1}$ and $1+T$ commute, giving the same quadratic.

Over $k=\overline\F_2$ take symplectic pairs on the orthogonal, equidimensional eigenspaces for $\xi,\xi^2$. Lift each pair to singular perpendicular vectors by adding elements of $U$, using perfect duality with $U$. With their images these give hyperbolic doubles of the length-one blocks of \S\ref{sec:finite}. Thus $W=V\oplus V^*$ with block counts on $V$ as follows.
\[
\begin{array}{c|rrr}
 d& kP & B(1,\xi)&B(1,\xi^2)\\\hline
 8&2&1&1\\
 12&0&3&3 .
\end{array}
\]
Realize $\bar g$ by six transpositions. The half coset must have odd sum in these coordinates. The other component changes the parity by one sign, making the all-$1/2$ exponential survive individually at weight three under $\bar g$, contrary to $K_8$. Here coordinate permutations act as lattice permutations by \S\ref{sec:restore}.

\lead{An integral change of alphabets.}
Fix the momentum sums in the even-length blocks. Their total parity selects integral or half momenta. Subtract $0$ or $\frac12\mathbf1$ accordingly to compare with $\Z^{12}$ at the corresponding charges, changing weight by a constant. On oscillators
\[
          u\longmapsto u+\tfrac12\Big(\sum u_i\Big)\mathbf1
\]
takes $D$ into $\Z^{12}$ with index seven by its determinant. It is invertible locally at two, fixes roots $e_i-e_j$ in the blocks and preserves their pairings with every vector. Thus the comparison intertwines the special linear groups. Indeed ordered products of equal roots use just these pairings, the root creation series and Vandermonde factors, also after factorial division as in \S\ref{sec:quaternion}. Cocycle signs disappear and the momentum shift is constant within blocks.

At each block $V_i$ of the integer lattice model we have
\[
        \bigotimes_{j>0\ {\rm odd}}
          \big(\bigwedge V_i[j,+1]\otimes
                        \bigwedge V_i^*[j,-1]\big).
\]
with weights and charges in brackets. Unit exponentials have only simple contractions against their opposites and square-zero creation operators. Negative mode $-a-1$ has degree $2a+1$. Dual annihilation gives independence, the triple product gives spanning in every charge, and the root groups act by elementary matrices and inverse transposes by the single-root formula.

Let $B=B(1,\xi)$, $B'=B(1,\xi^2)$. Modulo free terms we have
\[
                    BB'=0,\qquad B^2=B(2,\xi),\qquad B^3=2B .
\]
Indeed in the row and column calculation of \S\ref{sec:finite} the torsion correction vanishes for lengths one and two, and for equal simple blocks $t+\xi^2$ is a unit at $t=\xi$, joining the two torsions. Thus sending $B\mapsto\sqrt2$, $B'\mapsto0$ and free terms to zero gives a species by independence, extending by \S\ref{sec:primary}. Compose with $\T_t$ after reduction. Exterior polynomials are diagonal traces with these angles in turns.
\[
\begin{array}{c|c|c}
       &\text{polynomial}&\text{angles}\\\hline
 kP&1+z^4&\pm1/8,\ \pm3/8\\
 B&1+\sqrt2 z+z^2&\pm1/8\\
 B'&1+z^2&\pm1/4 .
\end{array}
\]
The regular degree-two subset orbits are killed since they tensor to free modules with $B$ by restriction to their stabilizers. Use determinants otherwise and inverse angles on duals. Returning to $D$ introduces no phase since each block has angle sum zero. The series is
\[
           \eta(2\tau)^{-12}\sum_{\lambda\in D}
                          e^{2\pi i(\theta,\lambda)}q^{(\lambda,\lambda)} .
\]
For $d=8,12$ respectively the squared distances to the integral and unrestricted half cosets are $(50,66)/64,(30,78)/64$. Poisson summation gives rate $(1-\operatorname{dist}(\theta,D)^2)/4$, proving the exclusions by \S\ref{sec:joint}. Apply Proposition~\ref{prop:qfree} for $d=6$.
\end{proof}

\begin{thm}\label{thm:qccc}
Every group of type $CCC$ fails.
\end{thm}
\begin{proof}
All projected positions are $2$. The two orbits of a second relative to the first have lengths $12600,270$ \cite[Table 2]{Bates}. The first gives position $2$ on $S$ by row $22$ of \S\ref{sec:eight}, hence the failing three-step series $f_{\phi_3}$ of Theorem~\ref{thm:8E}.

In the second, membership in $J$ gives trivial action on both the first image and first Tate quotient by \S\ref{sec:acc}. Thus $XY=0$ and $Y\ker X\subset\im X$, also with roles reversed. The differences have rank eight with singular images and alternating pairings. For their common kernel $K$ of dimension twelve, $\im X+\im Y=K^\perp\subset K$, giving equality and total singularity. On $W_0/K$ the two alternating forms have disjoint four-dimensional radicals whose sum is isotropic for both by the inclusions.

A four-dimensional complement pairs perfectly with the opposite radical in each form. Add vectors from that radical to cancel entries above the diagonal independently. Lift to a singular complement of $K$. Each basis vector $u$ in the four-space now gives a triple $u,Xu,Yu$ paired with the dual radical lifts and the vector dual to $u$ in $K$. Thus $W$ is the hyperbolic double of four copies of the regular module modulo socle, $\Omega^{-1} k$. In weight two the exterior square of the first triple is a direct summand by taking the three root lines with coordinate sum two there and zero elsewhere. Root operators of differences give the exterior action. Neither component has half momenta here. The exterior square is $\Omega k$ by determinant one. Hence after $\T_t$ the Laurent coefficient in Lemma~\ref{lem:syz} is nonconstant with nonnegative coefficients. Large positive evaluations violate Lemma~\ref{lem:area}.
\end{proof}

\begin{cor}\label{cor:qall}
The results here give a criterion on all Monster subgroups with Sylow two-subgroup of order at most eight. Use the odd-primary tests of Theorem~\ref{thm:oddcriterion} and exclude $\cl{8E}$. In the abelian case use Theorem~\ref{thm:abelsyl}. In the two other cases apply the dihedral or quaternion tests above, with the indicated tests on proper subgroups. For the quaternion group with centre of class $\cl{2B}$ precisely $ACC$ and $DDD$ with $d=6$ survive the untwisted tests. Among these only $ACC$ has the extra odd exclusion of Theorem~\ref{thm:acc}.
\end{cor}
\begin{proof}
Apply Proposition~\ref{prop:induction}. Odd action in $ACC$ is trivial since one cyclic direction is distinguished. In $DDD$ use Proposition~\ref{prop:qfree}.
\end{proof}

\section{Two reductions for larger two-groups}\label{sec:larger}
\begin{prop}\label{prop:extraspecial}
No extraspecial two-group of order at least $32$ passes. No central product $C_4\circ D_8$ passes. In particular a nonabelian passing two-group $P$ of order at least sixteen has some central involution $u$ for which $P/\langle u\rangle$ is not elementary abelian.
\end{prop}
\begin{proof}
Only the tests through order sixteen will be used. Modulo the common square $t$ take the quadratic form $q$ given by squaring, polar form given by commutation. It suffices by splitting symplectic pairs to exclude a nonsingular four-space and a three-space with nonsingular radical vector. Both lifts of any nonzero singular point have type $B$ by conjugacy and the plane test.

Fix a noncentral fourth root $g$ with vector $x$. On $(x,y)=1$ the value $q(y)$ distinguishes the quaternion and dihedral groups. We will realize it there by a linear character. This is impossible in dimension four since the polar form is nonzero on $x^\perp$. In dimension three the radical vector $r$ changes $q$, so the character must be nontrivial on $r$.

For $t$ of type $A$ take the outer character at $\bar g$ in $(2^2\times F_4(2)):2$. The quaternion case gives position $220$, the dihedral case $128,129$. The radical centralizes $g$ upstairs, excluding the only outer involution class $220$.

For type $B$ each nonsingular point is perpendicular to a nonzero singular one. In dimension four lift a nonzero vector in the symplectic quotient of its perpendicular with square zero. In dimension three use $x+r$ and, for $r$, any singular point. Thus all roots have class $\cl{4D}$ by Theorem~\ref{thm:fourtwo}, giving Conway positions $3,4$ for nonsingular and nonzero singular points respectively. Use the outer character of $(2^2\times G_2(4)):2$ at the image of $g$. The $20800$ outer involutions in $G_2(4).2$ (position $25$ in \cite{CT}) have at most two involution lifts apiece by the swap on the elementary factor. The $41600$ at location $O$ in \cite[Table 3]{Bates} exhaust them. Thus all are at $3$, and the quaternion directions must lie there by Theorem~\ref{thm:d8d12}. Again the character agrees with $q$ on the hyperplane, yet vanishes on $r$ since it vanishes on $x,x+r$.

Two different central involutions with elementary quotients force an elementary group. With unique central involution the radical has dimension at most one since the square is injective on it. This proves the final assertion.
\end{proof}

\begin{lem}\label{lem:liftbig}
Let $P$ be a finite two-group with central involution $u$ such that $P/\langle u\rangle$ is not elementary abelian. Let $D$ be a finite binary module whose proper restrictions are permutation. If $\T_t D$ is permutation for $P/\langle t\rangle$ for every central involution $t$, then $D$ is permutation. This works also for a lattice over an unramified ring at two with signed permutation on proper restrictions, testing on its reduction, provided the stabilizer signs for each element are prescribed independently of the orbit. In this case the conclusion is signed permutation.
\end{lem}
\begin{proof}
For $1<J<P$ the Brauer quotient $M(J)$ of the reduction is permutation on $N_P(J)/J$ by restriction when this normalizer is proper. Otherwise choose a central involution $t\in J$ and take $(\T_t M)(J/\langle t\rangle)$ by stages, as seen on a permuted basis over $J$.

Split off induced lines whenever $M(J)$ has a free orbit. Lift its generator and dual from the singleton labels on $J$, using their common prescribed sign in the lattice case. By adjunction the composite on the induced module has top scalar one. Indeed the scalar sums the pairings against the first dual over $P/J$. Nonnormalizing cosets occur in even $J$-orbits and the others give the dual pairing against the norm. Use Nakayama. Signed transitive terms have indecomposable reductions, so the hypotheses persist.

After removal each $M(J)$ is trivial by descent on $|J|$. Otherwise a nonsingleton orbit has stabilizer $H/J$ with $J<H<P$. Its $H/J$-fixed labels include a free orbit for the nontrivial $N_{N_P(J)}(H)/H$ and survive in $M(H)$ by stages, a contradiction. Thus proper restrictions have only free and singleton terms, since any intermediate stabilizer has larger normalizer acting nontrivially on its labels.

Now $(1-u)M$ is free on proper subgroups of the nonelementary quotient and hence free by \S\ref{sec:free}. Lift a generator. The full norm is nonzero, splitting a regular summand also integrally. After removal $u$ acts trivially, so $M=\T_u M$ is trivial. A finite matrix group trivial modulo two is elementary abelian since its squares are trivial modulo four, whose congruence kernel is torsion-free by successive squaring. The integral sign projections finish the proof.
\end{proof}

\begin{lem}\label{lem:central16}
Lemma~\ref{lem:liftbig} holds also for $Q=C_4\circ D_8$, with the nonelementary quotient hypothesis omitted.
\end{lem}
\begin{proof}
Write $a,b$ for two generating involutions of $H=D_8$, and $y$ for the central fourth root of $c=[a,b]$. Use the removals in that proof, including all full free terms. Over the residue field $k$ of characteristic two we have a right $H$-module $M=(kH)^d\oplus k^s$. In the free block the difference of $y$ acts by left multiplication by a matrix $T$ over $kH$. It has zero constant matrix modulo the augmentation ideal, since otherwise the full norm is nonzero. In $T^2$ the omitted path through trivial terms has image in the socle. Thus $T^2=(1+c)I$ modulo that socle.

Put $X=1+a$, $Y=1+b$, $C=1+c$. The basis $1,X,Y,XY,C,CX,CY,CXY$ is triangular over the group basis in normal order, with socle spanned by $CXY$. In this basis
\[
 YX=XY+C(1+X+Y+XY),\qquad
 T=XA+YB+XYD+CE+CXF+CYG+CXYJ .
\]
Comparison at $XY,C,CX,CY$ gives
\[
 AB=BA=I,\qquad I+DA+[A,E]=I+BD+[B,E]=0 .
\]
Multiplying the first vanishing expression on both sides by $B$ and adding the second gives $B^2=I$. On the other hand $CM$ is free on the plane generated by $ya,b$ modulo $c$, by the description on proper subgroups. On taking $b$-coinvariants in $CM$ we have $d$ copies of $k[X]/(X^2)$ with difference of $ya$ given by $X(A+I)$. Freeness requires $A+I$ invertible, impossible for $d>0$ since $A=B$. This leaves only trivial reduction, and the integral conclusion follows as in Lemma~\ref{lem:liftbig}. The multiplication table and the small matrix exclusion are reproduced by \texttt{central16.py}.
\end{proof}

\section{Rotations of order eight}\label{sec:semiA}
\begin{thm}\label{thm:semiA}
Among dihedral, semidihedral and generalized quaternion subgroups of order sixteen with central involution in $\cl{2A}$, precisely one conjugacy class passes. It is semidihedral. The tests on proper two-subgroups suffice even in the presence of a normalizing cyclic odd group.
\end{thm}
\begin{proof}
Write $g=a^2,t=g^2$ for a rotation $a$ of order eight. In the Baby Monster group $T$ of \S\ref{sec:diaA}, $\bar a$ is outside $2^2\times F_4(2)$ since it squares to $\bar g$. For $v$ outside $\langle a\rangle$ exactly one of $\bar v,\overline{va}$ is also outside. Both invert $g$, so in a passing group one must be quaternionic and the other dihedral by the orbit table. This forces the semidihedral group. Choose $v$ involutory.

In $F_4(2):2$ we have a graph involution and a commuting involution in $F_4(2)$ at position $5$ since $\bar v$ has position $129$ in $T$, half-length $350859600$. The two involution classes of the Ree centralizer have centralizer orders $20480,3072$ and fuse to $4,5$ \cite{CT}. Thus there is at most one orbit and the centralizer has odd part dividing three. Indeed the two elementary components lie outside $\langle\bar g\rangle$ by the square and inversion, and their choices differ only by $\bar g$, immaterial for the full inverse image.

In \S\ref{sec:quatA} take $a=j\sigma,v=ju$. Then $va=w,vav=a^3$ and the reflections have type $\cl{2B}$ (\texttt{semid.py}). The exchanged rotation spaces induce from the quaternion kernel with permutation on both sides of the comparison by Theorem~\ref{thm:quatA}. Thus the full group has permutation action and the full quotient is read on the lattice. The dihedral calculation of \S\ref{sec:diaA} applies since $u$ preserves $\pi$-cycles. The $24$ letters give orbits $8,16$. Fixed momenta are $j$-fixed, constant on the two $\sigma$-cycles with no half coset by parity. The numerator $\theta_3(q^4)\theta_3(q^8)$ gives $A(4\tau)^2$ and the all-ones twist gives $A(12\tau)/A(4\tau)$. These are fourth roots of $L_m(4\tau)$ for $m=1,3$ respectively. Apply Lemma~\ref{lem:genmixed} with quarter translations and level $128m$. Every odd action centralizes by the characteristic rotation group, so this exhausts the tests.
\end{proof}

\section{Parity and maximal class}\label{sec:genquat}
\begin{thm}\label{thm:ledger85zzzy}
No generalized quaternion group of order sixteen in the Monster passes. For a semidihedral group with a rotation in $\cl{8F}$ the two-local tests on the proper two-subgroups suffice, also with an odd normalizing action.
\end{thm}
\begin{proof}
Now $t$ has type $B$. Assume proper two-subgroups pass. In the central quotient \texttt{2\^{}24.Co1} use positions $4,6,11$ for roots and $14$ for reflections by the pure-plane requirement. At the image of $a$ the nonzero products for $v,va$ up to reversal are as follows by the character sum (\texttt{semid.py}).
\[
\begin{array}{c|r|l}
 a&\text{image}&(i,j)\text{ with counts}\\\hline
 \cl{8B}&18&(4,14)\ 2048,\quad(6,14)\ 63360\\
 \cl{8A}&31&(6,6)\ 9216,\quad(14,14)\ 129024\\
 \cl{8D}&42&(6,14)\ 3840\\
 \cl{8F}&52&(11,11)\ 4288,\quad(11,14)\ 4032
\end{array}
\]
A fourth root outside $\langle a\rangle$ pairs with $g$ to give a quaternion group in which the two other directions are conjugate in the larger group. Thus $g$ of type $\cl{4C}$ is impossible with such a root, and types $\cl{4A},\cl{4D}$ require respectively $\cl{4C},\cl{4D}$. This leaves $8F$ alone for generalized quaternion.

In the last row $W_0$ is free on the dihedral quotient $R=P/\langle t\rangle$. Use the $d=6$ quaternion and anticommuting dihedral calculations on the planes, the central involution $c=\bar g$ for the rotation, then \S\ref{sec:free}. Thus $B'(x,y)=B(x,\sum_{r\in R}ry)$ is nonsingular on the three-dimensional coinvariants. In the generalized quaternion case inverse pairs cancel in $B'(x,x)$ and every involution has alternating difference by its skew-adjoint lift. This is impossible in odd dimension.

\lead{Dihedral supplement to Lemma~\ref{lem:liftbig}.}
For binary $R$-modules, permutation on proper subgroups and on the central Tate space suffices. Indeed the removals there leave only regulars and trivial lines on proper restrictions. The binary calculation with $J^2+J=0$ at the end of \S\ref{sec:diaB} completes the argument.

In the semidihedral case all proper restrictions have signed bases with prescribed signs by the reversing $\cl{8F}$ model of \S\ref{sec:two}, the $d=6$ model and the dihedral calculation with $\cl{4D}$ rotation. On taking $t,c$ successively, Lemma~\ref{lem:pairfront} gives an exterior algebra on the Frobenius twist of $(1+c)W_0$ at scale two. This consists of three regular generating orbits for $R/\langle c\rangle$. Apply the supplement on $R$ and Lemma~\ref{lem:liftbig} on $P$. Full labels give
\[
                   q^{-1}\prod_{r>0\ {\rm odd}}(1+q^{8r})^3
\]
with positive signs by divisibility of weights by eight. Odd actions centralize. On three generators the character is rational since on twelve it is rational by cyclic saturation at $\cl{4D}$ and each multiplicity is quadrupled. Only the cubic twist of Theorem~\ref{thm:pairpure} can occur besides the identity.
\end{proof}

\begin{thm}\label{thm:D16}
A dihedral group of order sixteen passes if and only if each reflection with the central involution gives a plane of type $BBB_{16}$. Proper two-subgroup tests suffice also with a normalizing odd element.
\end{thm}
\begin{proof}
Use Theorem~\ref{thm:semiA} at type $A$. Otherwise the necessary plane condition forces $\cl{8A}$ by the products. Work on an odd eigenspace since odd actions centralize. The space $S=\T_g\T_t$ on the rotation reads one dimension per type $A,C_A$ in even weight or $B,C_B$ in odd weight in \S\ref{sec:two}, including the common augmentation factor in odd weight. These types are inversion invariant and indecomposable up to free terms by the single Jordan block after cancelling that factor. The sign at $g$ separates lines and rank-three types and $a$ acts trivially on $S$.

Split exchanged $v$-pairs by induction inside each type as in \S\ref{sec:diaB}. On one copy the endomorphisms give all scalars on the one-dimensional space, hence exactly the quotient modulo the radical. Removals leave $S=\T_v S$, supported only in even weight with positive sign at $g$ by that section. Thus no rank-three type remains. The other nonfree terms on the rotation are inductions from $t$ by the tensor identity. Neither dihedral maximal subgroup has problematic inductions from $g$ since $v,va$ now act trivially on $S$. Proper restrictions are therefore signed permutation with prescribed signs. Use the supplement on $\T_t$ with central test $S$, then Lemma~\ref{lem:liftbig} upstairs. Full labels are exactly the remaining $S$, with all signs positive and twists as in \S\ref{sec:diaB}. Double cosets handle proper inductions.
\end{proof}

\begin{thm}\label{thm:semiB}
In every semidihedral subgroup of order sixteen the two-local tests on proper two-subgroups suffice, also with an odd normalizing element.
\end{thm}
\begin{proof}
Only $a$ at $\cl{8B}$ remains, with $g$ at $\cl{4A}$, reflection $v$ at $\cl{2B}$, $b=va$ at $\cl{4C}$. For $Q=\langle g,b\rangle$ use $S=\T_b\mathcal A$ of \S\ref{sec:compareC}. At $t$ the images of $b,v,a$ commute and have positions $2,4,4$. This is $r=4$ in \S\ref{sec:rankthree} since the nonsingular vector of $g$ is fixed by both. Thus $\mathcal A$ is permutation for $P/\langle g\rangle$ by $E_*$, giving $V$ on $\T_v S$ with only the cubic twist as in \S\ref{sec:diaB}.

In $Y$ the involution $v$ exchanges the vectors of $b,gb$ on $\Pi$, using the lift centralizing $x$ in \S\ref{sec:compareC}. Its difference has rank four by the $E_*$ pair $\bar x,\bar z$, since $z$ inverts each single. On $\Pi^\perp$ the rank is three. This involution is unique up to isometry. Its image equals its kernel and carries the nonsingular symmetric form $\beta((1+v)d,e)=(d,e)$ for $e$ in the image. It is nonalternating by odd dimension, thus unique over $\F_2$, with diagonal the square form. An isometry of images extends by Witt and determines the involution. Put $\Pi$ first and $v$ at $z$, correcting the component by interchange on $\Pi$. On $S$ this negates momenta. Thus only zero momenta survive, all of unit label by \eqref{eq:accsign} and the sign projector, independent of the labelling choices.

On each odd eigenspace split off all exchanged pairs on $S$ by induction from $Q$, including unlike types by independence on their two multiplicity spaces modulo the radical. This uses the functorial grading of Lemma~\ref{lem:qglue}. In even weight only units, free terms and inductions of the trivial line at $g$ remain on $Q$. On the rotation use Lemma~\ref{lem:inflate} with $g$ trivial downstairs and positive singletons by $\cl{8B}$ saturation. The dihedral restriction with $\cl{4A}$ rotation has prescribed signs. Apply Lemma~\ref{lem:liftbig}, giving the surviving units with positive signs.

In odd weight $S=0$ after removals and both $a,v$ have zero Tate space on $\mathcal A$ since $K_8$ has even weights. This permutation space for $P/\langle g\rangle$ is therefore free. Lift each free generator at $g$ to its unique nonfree type $C_A$ and induce, using independence of all four translates. Now $\mathcal A=0$. The quaternion and rotation restrictions are free by their lists. On the dihedral only inductions from reflection signs can remain besides free terms. Lemma~\ref{lem:liftbig} gives signed permutation without full labels.
\end{proof}

Every larger two-group of maximal class fails. Generalized quaternion and semidihedral contain generalized quaternion of order sixteen. In the dihedral case an order-sixteen rotation would have type $\cl{16A}$ above $\cl{8A}$. Its position $107$ in the central quotient has zero coefficient for two reflections at $14$ (\texttt{semid.py}).

\section{An extra involution for a quaternion group}\label{sec:qpair}
\begin{thm}\label{thm:qpair}
For $P\simeq Q_8\times C_2$ all two-local tests reduce to those on proper two-subgroups, including with an odd normalizing action. The passing groups are signed permutation on each grade at two.
\end{thm}
\begin{proof}
The centre is a plane containing the common square $t$ of $Q=\langle g,v\rangle$. Any odd normalizer fixes the plane pointwise, and we can choose $Q$ invariant since the four complements of an extra central involution are acted on through an odd subgroup of $\GL_2(2)$.

For $t$ of type $A$ the extra involution must project to $\cl{2D}$ in the Baby Monster with product at $\cl{2C}$ against $\bar g$. The coefficient of $2D,2C$ there is $350859600$, a single class in $T$ by the lengths after removing $125,128,129,220$ in \S\ref{sec:diaA}. Thus the projection lies at the second Ree involution of Theorem~\ref{thm:semiA}. The adjustment in $T$ is only by $\bar g$, since a quaternion generator lifting the outer involution inverts $g$. Choices above this projection differ by $t$.

Take $Q=\langle\pi,w\rangle$ with extra $j$ in \S\ref{sec:quatA}. The exchanged rotation terms induce from $Q$, giving signed permutation. Doubled orbits on the $4,8$ sites and the same theta factors give $W$ of Proposition~\ref{prop:eighttwo}, with all-ones twist $W_3$. This character and the three-cycle $e$ of \S\ref{sec:quatA} generate a Sylow three-subgroup of order nine in the normalizer of $Q,P$ by Ree centralizer order $3072$ and $|\Aut Q|=24$. Since $e$ preserves the orbits and all full labels this suffices.

\lead{Common square of type $B$.}
All roots have type $\cl{4D}$. For a pure plane use Theorem~\ref{thm:fourtwo}. In a mixed plane a different type would pair $A,C$ on multiplication by the extra type-$A$ involution. Passing quaternion triples then require $ACC$, but changing both $C$ generators gives $AAA$.

Let $R$ be the projected plane of $Q$ at $t$ and $U=N_RW_0$, the six currents up to Frobenius. By Proposition~\ref{prop:qfree} the joint centralizer is $R\times H$ where $H=G_2(2)$ lies in $G_2(4)$ at $\bar g$. For the extra $s$ choose type $A$ if mixed. In this case $\bar s$ lies in $H$, by the $4095$ row at $L$ in \cite[Table 3]{Bates} with $\bar s,\bar s\bar g$ of Conway types $2A,2B$. In the pure case $\bar s\bar g$ has row $65520$ with product $\bar s$ of type $2C$. It lies in $2^2\times G_2(4)$ with elementary component fixed by the outer $\bar v$, hence $1$ or $\bar g$. Location $D$ of $\bar s$ forces $1$. Thus $\bar s\bar g\in H$ in this case. The two involution classes in $H$ have centralizer orders $192,48$ \cite{CT}.

In the model $Q=\langle a,jb'\rangle$ of Proposition~\ref{prop:qfree}, take respectively for pure and mixed
\[
             s=j,\qquad s=\xi'=(0\,3)(2\,\infty)(6\,10)(7\,9).
\]
The unsigned $\xi'$ preserves the code, commutes with both matrices and is conjugate to $x$ in $M_{11}$. Products with $s$ retain type $\cl{4D}$ by the centralizer at $j$ in the pure case and by reversal for $jb'\xi',jab'\xi'$ and the quaternion list in the mixed case.

The ranks on $U$ of $1+s$ are three and two. Read on the two alphabets since $jb'$ exchanges the nontrivial rotation spaces. Each free site orbit gives two regular letter orbits exchanged by $j$. For $\xi'$ the ranks of $1+\xi'$ and $(1+a)(1+b')(1+\xi')$ on sites are four and one (\texttt{qpair.py}). Splitting off the regular eight leaves a regular four fixed by $\xi'$, giving rank two on the letter norm space. This distinguishes the classes in $H$, proving transitivity on the projections.

The two ranks on $W_0$ are twelve and eight, four times the norm ranks. Thus $(1+\bar s)W_0$ is free on $R$ and its invariants equal $(1+\bar s)U$. Choices of lift differ modulo $t$ by a vector in $W_0^R$ also in $(1+\bar s)W_0$, by equality with the kernel in the pure case and vanishing of the commutator on $W_0^{\bar s}$ for mixed lifts by Lemma~\ref{lem:projectC}. Conjugate by a lift from $U$, changing the quaternion generators only by signs. This proves uniqueness.

\lead{Bases and twists.}
In the pure case $W_0$ is free for $\langle R,\bar j\rangle$ by norm rank three. Thus the rotation kernel $\langle a,b'\rangle$ has $d=6$ by restriction. In the mixed case the kernel is $\langle a,\xi'\rangle$, signed by Theorem~\ref{thm:fourtwo}. For the lattice comparison lift the indicated free site generators and use both alphabets. On the fixed four in the mixed case choose a fixed lift since the integral involution has four regular pairs and four positive lines by rank and trace. This gives signed bases on both groups.

Taking $s$ on six scale-four currents gives three of scale eight or two each of scales four and eight. Signs are positive by cyclic restriction. As in Proposition~\ref{prop:qfree} the odd action on the six comes from $H$, commuting here with the indicated involution. Both centralizers have odd part three. For the pure case apply Theorem~\ref{thm:pairpure}. For the mixed case observe that a three-element at position $3$ of $U_3(3).2$ commutes with the involution having centralizer order $192$ by the powers of position $7$. It centralizes a Sylow three-group by centralizer order $216$. This Sylow group is nonabelian since another three-centralizer has order $18$. A faithful module on the six must contain a degree-three constituent with nontrivial central character and its Frobenius mate. Thus the three-element has no fixed points, and any commuting involution has even difference rank. This identifies the rank-two case, giving both primitive cubic eigenvalues on each current pair and hence $W_3$. Signed induction finishes.
\end{proof}

\section{A sharp bound without a type A involution}\label{sec:purebound}
\begin{thm}\label{thm:purebound}
If $P$ contains no $\cl{2A}$ and every subgroup through order sixteen passes, then $|P|\le16$. This is sharp. At order sixteen the two-local tests reduce to those already given or to proper two-subgroups, also with an odd cyclic normalizer action.
\end{thm}
\begin{proof}
Cyclic groups are covered since both order-$32$ classes power to $\cl{8E}$, and \S\ref{sec:genquat} excluded larger groups of maximal class using only small tests. Outside those cases let $|P|\ge16$, $t$ a central involution. Every fourth root $g$ of $t$ has type $\cl{4D}$. Indeed for any other type $A=C_P(g)$ has unique involution by position $63$ of \S\ref{sec:fourtwo}, hence is cyclic by the unique-involution theorem since $g$ is central in it. Then $N_P(A)=N_P(\langle g\rangle)$ has index two over $A$. For $|A|\ge8$ outside elements there act by $-1$ or $|A|/2-1$ and square into $\langle t\rangle$. Thus $A$ is characteristic there and the normalizer condition makes this all of $P$, a maximal class case. At $|A|=4$ the same applies for dihedral normalizer. A quaternion normalizer must be $ACC$. Apply the argument to its unique $\cl{4A}$ subgroup, invariant even under the normalizer of this quaternion group, again impossible.

We prove $W_0$ free for $R=P/\langle t\rangle$. At an involution of $R$ use Conway ranks twelve at $3,4$. Preimages of planes cannot be elementary by the rank-three test. Quaternion preimages give norm rank six by Theorem~\ref{thm:d8d12}, dihedral ones by \S\ref{sec:diaB}. For $C_4\times C_2$ the lift of the fourth root defines Gaussian scalars commuting with the involution lift, since multiplying by the latter preserves square $-1$. Its two Gaussian eigenlattices have rank six each. Binary difference rank twelve gives maximal glue, identifying their projections modulo two, so lift six generators on one side to obtain six exchanged Gaussian pairs. They give six regular four-sets.

A three-space in $R$ has square form with no totally singular plane. Its polar radical is therefore a line, necessarily singular by Proposition~\ref{prop:extraspecial}. This leaves $Q_8\times C_2$ upstairs. The pure case of \S\ref{sec:qpair} gives norm rank three, proving freeness. A four-space is impossible. Polar rank four is excluded by the same proposition, lower rank gives a polar-isotropic three-space with linear square map, hence a totally singular plane. Induct by \S\ref{sec:free} on nonelementary subgroups. Thus $|R|$ divides $24$, as required. Class $\cl{16A}$ attains the bound.

\lead{Two residual groups of order sixteen.}
By the elementary enumeration in \S\ref{sec:through16} the only remaining possibilities are
\[
 I:\ a^4=b^4=1,\quad bab^{-1}=a^{-1},\qquad
 II:\ a^8=b^2=1,\quad bab^{-1}=a^5 .
\]
That enumeration uses only the abstract group. A plane of central involutions already excludes further involutions, leaving the square triples with all entries nontrivial. Here proper tests suffice for the freeness argument just given on any nonelementary $R$ or any $R$ of rank two.

For $I$ take $t=a^2b^2$, so $R=Q_8$ acts faithfully. Its centre changes signs on a dodecad $D_0$ up to sign. The images of $a,b,ab$ give the regular four-group pattern on each dodecad by \S\ref{sec:rk3root} since all have type $\cl{4D}$ with squares in the central plane.

A Conway normalizer rotates these directions. Fix the first unsigned permutation $p$. The second $q$ has two orbits of ten under its centralizer. In each, a permutation in $M_{12}$ takes $(p,q)$ to $(q,pq)$ by testing the $95040$ elements (\texttt{purebound.py}). For code signs $u,v$ the squares and commutator
\[
            (1+p)u,\quad(1+q)v,\quad (1+q)u+(1+p)v
\]
are equal when all are one of the two complementary dodecads. For each common choice $1024$ pairs give $64$ modulo dodecad signs on both generators. The translations $((1+p)w,(1+q)w)$ have $64$ distinct values there. Thus adjust the rotation by code signs. It lifts to a normalizer of $P$ since lifts modulo $t$ are complements to $W_0$ and $H^1(R,W_0)=0$ by freeness. Yet upstairs exactly two squares agree, a contradiction.

For $II$, $t=a^4$ and $a^2$ centralizes $b$, hence has type $\cl{4D}$, so the cyclic maximal subgroups have type $\cl{8F}$. The third is the pure-plane $C_4\times C_2$. All have signed bases with prescribed signs. Odd actions centralize by the characteristic index-two subgroup killed by four and the Frattini quotient.

Here $R=C_4\times C_2$. For $\T_t\bar L_n$ test its three central involutions. Each lifting to a fourth root $g$ gives twelve exterior currents at scale two on the twist of $(1+\bar g)W_0$ by Lemma~\ref{lem:pairfront}, free on the four-element quotient. At $\bar b$ use $K$ with cyclic quotient of order four whose square acts freely on the twelve by the pure-plane calculation at $a^2$. Thus all three further quotients are permutation on exterior monomials. Apply Lemma~\ref{lem:liftbig} on $R$, then on $P$. Using $t,a^2$ gives the same three positive currents of scale eight and at most cubic twist as in \S\ref{sec:genquat}.
\end{proof}

\section{A transverse commutator}\label{sec:transverse}
Let $P$ have order sixteen with central plane $Z=\langle t,u\rangle$ and generators over $Z$ satisfying
\[
 a^2=u,\qquad v^2=1,\qquad [a,v]=t .
\]
Its maximals are obtained by adjoining $a,av,v$ separately to $Z$.

\begin{thm}\label{thm:transverse}
For this group the two-local tests on proper two-subgroups suffice. If those subgroups pass, the grades are signed permutation at two, with full series $W$ of Proposition~\ref{prop:eighttwo}, and the centralizer is a two-group.
\end{thm}
\begin{proof}
We use the following orbit calculation several times. Fix an involution at position $3$ of $O$. For commuting pairs with both second entry and product at $3,5$ or $6$, the orbit lengths under its centralizer are
\[
\begin{array}{c|cccc}
 (\text{second},\text{product}) &(3,3)&(3,6)&(6,3)&(6,6)\\ \hline
 \text{lengths}&12,60&180&180&180,360 .
\end{array}
\]
In particular $3,5$ cannot give $6$. Interchange $3,5$ by triality. To reproduce the table realize $3$ as an alternating translation with matrix $J$ exchanging two disjoint pairs between hyperbolic halves. Its centralizer consists of
\[
 (w,y)\longmapsto(Aw+ABy,A^{-t}y),\qquad A\in\mathrm{Sp}(J),\quad B^t=B,\quad B_{ii}=0 .
\]
Run over $720\cdot64$ choices with $A^2=1$, $ABA^t=B$, using $B+J$ for the product. Over fixed $A$ count $CBC^t+D+ADA^t$ for $C$ centralizing $A$ and alternating $D$, then multiply by the class length of $A$.

For a totally singular difference image of dimension four the parity of its intersection with the initial half distinguishes the two families, even giving the initial class. Each has $135\cdot28$ involutions by the alternating forms. A totally singular plane gives one root element, $1575$ in all. The third class of size $3780$ has nonsingular rank-two image, while rank four with nonsingular image gives $6$. Indeed even four choices per polar-isotropic plane (symmetric matrices with prescribed diagonal) on all $5355$ planes cannot account for the class of size $56700$, and swapping four hyperbolic pairs realizes nonsingular rank four. See \cite{Atlas,CT}, \texttt{osplit.py}, \texttt{swapcases.py}.

A second calculation in \texttt{triality.py} generates the whole centralizer, beginning with symplectic transvections and one alternating translation. It computes the orbits by conjugation. As a check on the choice of family it carries along the two halves of the exterior algebra on the first four coordinates. An upper translation by $e_i e_j^t+e_j e_i^t$ acts by $1+e_i\wedge e_j\wedge(-)$ and the Levi factor by exterior powers. The triples of difference ranks on the vector, even and odd spaces are
\[
 (2,2,2),\ (4,2,4),\ (2,4,4),\ (4,4,2),\ (4,4,4)
\]
at $2$ through $6$ in order. The two orbits in the first column of the table have joint norm ranks $(0,1,0)$ and $(2,0,2)$. The program also checks the labels directly on the vector space by singularity and intersection dimension.

Now $\langle Z,v\rangle=E_*$. Its unique point of type $A$ is central. It cannot be $t$, since at $Z$ the positions of $a,av$ would lie in $\{1,3\},\{1,5\}$ with product at $6$. Thus arrange $x=u$ of type $A$. At $t$ the positions belong to $\{3,5\},\{1,5\}$, hence both equal $5$ and $av$ has type $\cl{4D}$. The orbit table identifies the action on $S$ with the commuting fourth-root extension of $E_*$ of Theorem~\ref{thm:fourthree}. Thus $S$ is permutation with full series $W$.

On $\T_t\bar D$ for a grade $D$ the quotient is $C_4\times C_2$. Its test at $x$ gives $S$. For $v,xv$ use the pure plane calculation of \S\ref{sec:flags}. Although $a$ exchanges lifts of the involution, its Conway action suffices since the Conway centralizer lifts to the plane stabilizer. Both $a,av$ have Conway position $11$, hence square trace $+8$ by the exterior-square character. So the lifts commute with those of $v,xv$, since anticommutation negates that trace. Thus on the twelve currents $a$ gives an inner square root of $\xi$ of shape $1^4 2^4$. All twelve choices in $M_{12}$ have successive difference ranks $8,4,2$, hence blocks $4,4,2,2$, giving permutation on exterior monomials. Apply Lemma~\ref{lem:liftbig}. The other two central quotients are dihedral with central test $S$, so use the dihedral supplement and lift on $P$. Signs are positive on the support of $W$.

The centralizer maps with binary kernel into the centralizer of that square root, of order $32$. Odd automorphisms act trivially modulo $Z$ by the unique singular line, hence on the squares spanning $Z$, and therefore on $P$.
\end{proof}

\section{An extra involution for a dihedral group}\label{sec:dihtimes}
Let $P=D_8\times C_2$ with rotation $g$, reflection $v$, commutator $t=g^2$ and centre $Z$. Odd automorphisms fix $Z$ pointwise and the rotation direction modulo $Z$, hence are trivial. Under the proper tests both elementary maximal subgroups are $E_*$, with type-$A$ point $x$ in $Z$ since reflections come in conjugate pairs.
\begin{prop}\label{prop:dihxB}
For $t$ of type $B$ the two-local tests on the proper two-subgroups suffice, including on adjoining a normalizing odd cyclic group and taking the proper tests with this action. The new untwisted measurement at full support is $V$ or $W$.
\end{prop}
\begin{proof}
Suppose first $g,gx$ have type $\cl{4D}$. At $t$ use the unsigned involution $\xi$ and dodecad sign of \S\ref{sec:rankthree} for $x,v$. The lattice lift of $\bar g$ squares to $-1$, commutes with the lift of $\bar x$ by its trace, and anticommutes with that of $\bar v$ by the square of $\overline{gv}$. In the dodecad pair group the order-$384$ centralizer of $\xi$ is transitive on the $24$ interchanging involutions $p$. The $16$ code signs satisfying $\xi c=c,c+pc=\mathbf1$ are conjugate by $\xi$-fixed signs (\texttt{swapcases.py}). This gives one configuration and only a two-group centralizer. On $W_0$ the norm for the three images has rank two. Remove two regulars. The rank eight of $1+\bar x$ is exhausted, leaving two orbits of length four since the $\bar v,\bar g$ norm had rank six.

Use $j$ for $v$ and lift $p$ through $6.\mathrm{Suz}$ as in \S\ref{sec:diaB}. Lift $\xi$ through the signed site subgroup using its unsigned representative up to $M_{12}$ conjugacy. The commutator lies in $\{\pm1,\pm j\}$ and centralizes the rotation, hence is scalar and trivial by the trace of $\xi$. On the Monster side the anticommuting pair is identified in \S\ref{sec:diaB} and the signed sites give all inner $M_{12}$ in the dodecad quotient by \S\ref{sec:flags}. The triple at $\xi$ gives $E_*$, so uniqueness identifies the projected action. On the lattice side after negation the exterior factors on $W_0$ give permutation and full series $W$ by orbit lengths. The exchanged rotation pieces on the Monster side induce from the rotation group times $x$, permutation after $t$ by \S\ref{sec:fourtwo}. They have no full quotient. Thus $C=\T_t\bar D$ on a grade is permutation with that full series.

In the other case take $g$ of type $\cl{4A}$, $gx$ of type $\cl{4C}$ and allow an odd eigenspace $D$. On $C$ the action of $g$ is trivial and $x,v$ give permutation by $E_*$. Write $S=\T_x C,F=\T_v S$. Then $F$ has the elementary twists of $V$, supported in even weights. The $gx$ sign projector vanishes there. Take $t,x,v$ to $j,x,z$ by the ordered triple calculation. Negation by $z$ leaves only zero momenta, positive by Lemma~\ref{lem:projectC}.

Remove all orbits in $C$ free under $x$. At stabilizer $\langle g\rangle$ lift the unique nonfree cyclic type. At $\langle g,v\rangle$ or $\langle g,xv\rangle$ only even weights occur by the plane test at $t$ with that reflection. These restrictions give permutation by \S\ref{sec:diaB}, since $g$ has only positive lines besides regulars. Lift generators and duals of singleton labels. Now $C=S$. At $\langle g,x\rangle$ the two contributing types of \S\ref{sec:eighttwo} are separated by the sign of $gx$ and preserved by inversion of $g$. Split exchanged pairs by induction as in \S\ref{sec:genquat}. The remaining $C=F$ is trivial as a binary module for $P$, and only units contribute by the sign test.

In both cases the remaining proper restrictions are signed permutation with prescribed signs, by the $\cl{4D}$ comparison or the zero-$C$ column of \S\ref{sec:eighttwo} and the elementary calculation. At the other two central involutions use the dihedral supplement of \S\ref{sec:genquat}, with central test the permutation quotient at $Z$ obtained by stages from $C$. Apply Lemma~\ref{lem:liftbig}. The full labels are positive by support and the signs on $x$ and both reflections. Proper tests control the removed inductions by double cosets.
\end{proof}

\begin{prop}\label{prop:dihxA}
With $t=x$ in $\cl{2A}$ there is exactly one conjugacy class of passing groups $D_8\times C_2$. It is characterized by its two elementary maximal subgroups both being $E_*$. Its full series is $W$ and its centralizer is a two-group.
\end{prop}
\begin{proof}
Use interchange on $Z=\langle x,z\rangle$ to put the image of $g$ at $z$ at position $12$ rather than $11$. With $X,V,A$ lifting the images of $x,v,g$ take $V$ a dodecad sign and $X$ unsigned of trace eight by \S\ref{sec:rankthree}. The pair $X,AV$ must also give $r=4$. By position $12$ and $(AV)^2=1$ at $4$,
\[
           A^2=X,\qquad AVA^{-1}=XV,\qquad
           \Tr A=\Tr(AV)=0 .
\]
Use the masks and zero-based indices of \S\ref{sec:rankthree}.
\[
\begin{split}
 D_0&=\mathrm{333cf0},\\
 X&=(1\,3)(5\,6)(10\,11)(12\,20)(13\,21)(14\,23)(15\,22)(18\,19),\\
 p&=(0\,4)(1\,3)(2\,7)(5\,6)(8\,17)(9\,16)(14\,23)(15\,22).
\end{split}
\]
Form the transformation $H$ by applying $p$, then $I-\frac12\mathbf1\mathbf1^t$ on each tetrad
\[
   \mathrm{c0060},\ \mathrm{c0a},\ \mathrm{509000},\
   \mathrm{a06000},\ \mathrm{30090},\ \mathrm{305},
\]
then negate the last tetrad. This preserves the lattice on generators, commutes with $X$ and sends $V$ to $-XV$. Hence test $H$ times the $384$ dodecad pair permutations commuting with $X$ times $128$ fixed code signs modulo negation. The equations leave $224$ solutions up to sign. The fixed dimension for $X,AV$ is ten in $32$ and eight in $192$ cases. The latter form one orbit and $1+A$ has rank four on the eight-space $W_0^{X,V}$ (\texttt{dihplane.py}). The ordered centralizer is a two-group.

The triple centralizer covers the permutation quotient by \S\ref{sec:rk3root}. For the signs use $B_v$ of Lemma~\ref{lem:tri} at $\langle v,z\rangle$. On $B_v/\langle v\rangle$ the $x$-difference has rank four, between the twelve-space and its ten-space quotient both of rank four. All invariant vectors lift by the $ABB$ kernel order. Thus $256$ commute with kernel of order two at $z$. With projections matched, choices for $g$ differ by a lift from $W_0^{X,V,A}$ by conjugation and square. Rank four removes this modulo $z$ by conjugation from $W_0^{X,V}$, fixing $x$ and changing $v$ at most by $z$.

Take $g=\pi,v=jy,z=-1$ of \S\ref{sec:diaA}. Exchanged rotation terms induce from $\langle g,z\rangle$, signed by \S\ref{sec:fourtwo}, and the lattice has signed labels. The reversing involutions give type $B$ also after multiplication by $z$ or $x$. Thus elementary planes pass by the signs, and permutation excludes the $r=0$ alternative by interchange of Tate operations. Negation forces momentum zero and the lengths $4,4,8,8$ now carry self-conjugate partitions, giving $W$ with positive signs.
\end{proof}

\section{The modular group at a type A involution}\label{sec:modularA}
\begin{prop}\label{prop:modularA}
Suppose $a$ has order eight, $x=a^4$ is of type $A$, and $v$ is an involution conjugating $a$ to $a^5$. The plane $\langle x,v\rangle$ fails.
\end{prop}
\begin{proof}
Otherwise $v,xv$ have type $B$. At $g=a^2$ both images commute in the Baby Monster, $\bar a$ inducing a graph involution as in \S\ref{sec:semiA}, $\bar v$ at position $5$ in the simple factor up to $\bar g$ as in \S\ref{sec:qpair} since $(gv)^2=x$. The Ree fusion gives a unique orbit, choices of elementary components differing only by $\bar g$. The resulting full inverse image is already realized by the abelian group $\langle\sigma,j\rangle$ of Proposition~\ref{prop:eighttwo}, a contradiction.
\end{proof}

\section{Two orbits over the mixed plane}\label{sec:overabb}
Suppose $P$ centralizes a plane $E=\langle x,z\rangle$ of type $ABB$, $x$ of type $A$, and $P/E$ is a plane at $3,3,3$ or $5,5,5$ in $O$. Interchange the two $B$ points to take the first case. For fixed $u$ the orbits of a second $v$ have lengths $12,60$ by \S\ref{sec:transverse}. Call them short and long.

\begin{prop}\label{prop:orbs}
The short orbit gives a failure, with reciprocal cusp rate $256/17$. On the long orbit $S$ is permutation with singleton series $W$. Its twists by odd elements centralizing this four-group in $O$ are $W,W_3$ on the full quotient.
\end{prop}
\begin{proof}
At $z$ set $X=\bar x$, $U=(1+X)W_0$, $Y=W_0^X/U$ as in \S\ref{sec:acc}. These are distinct actions for purposes of the calculation. Realize position $3$ by a $\cl{4D}$ squaring to $z$ (row $47$ is at $5$ when read at the complementary point $zx$, hence at $3$ when read at $z$). Its Conway lift $B$ squares to $-1$ and commutes with the trace-eight lift of $X$. The binary rank eight of $1+X$ means maximal glue on the smaller eigenspace. Over the local Gaussian integers this gives four exchanged pairs and four fixed lines. Thus $1+B$ has rank four on each of $U,Y$ and is alternating against the respective form, by skew adjunction of $B,XB$ on $U$ and the norm calculation of Theorem~\ref{thm:d8d12} on $Y$.

In both actions $C_O(u)$ acts on the difference image through $\mathrm{Sp}_4(2)$. The kernel acts trivially also on the quotient, hence is abelian of two-power order. It is exactly $2^6$ by the order bound $720$ and absence of a normal two-subgroup of the symplectic quotient. Thus $(1+u)(1+v)$ vanishes on the short orbit and has rank two on the long one. Indeed a nonzero norm has rank at most two and even by alternation for $u,v,uv$.

For the short orbit use the split quadratic refinement on $U$ preserved by $O$ in Theorem~\ref{thm:acc}. For each direction $h$, its difference image is totally singular, since the square of $(1+h)y$ equals the polar pairing of $y$ with $hy$, zero by alternation. Thus on \emph{both} spaces the common-kernel calculation of Theorem~\ref{thm:d8d12} applies with its quadratic conditions. Over the algebraic closure each is the hyperbolic double of $B(1,\xi)\oplus B(1,\xi^2)$.

Use the changes of coordinates of \S\ref{sec:acc} independently. The same orthogonal change on both repeated copies commutes with $X$ and belongs to the connected component. On the singles one can keep either choice of half coset when writing the lattice model. Indeed reversal of one coordinate identifies the two lattice descriptions, changing the parity on half momenta and preserving the integral condition. Hence choose the description for which the remaining change is in the connected component. The kernel on $U,Y$ acts trivially on $S$.

Apply the same alphabet calculation on blocks of length two. On the repeated blocks the coordinate change commutes with $X$. Unequal charges disappear. Equal charges give doubled weights and the Frobenius twist by the diagonal tensor map, merely exchanging the two parameters. Thus the species of Theorem~\ref{thm:d8d12} on the quotient by $E$ gives, for $\theta=(1,-1,2,-2)/8$,
\[
 \frac{\sum_{(v,w)\in\Lambda'} e^{2\pi i(\theta,v+w)}q^{(v,v)+2(w,w)}}
      {\eta(2\tau)^4\eta(4\tau)^4},
 \qquad\Lambda'=\{(v,w):(v,w,w)\in D\}.
\]
Here $D$ denotes the chosen extension of $D_{12}$. Block angle sums vanish. Since $\Lambda'$ contains $D_4\oplus\Z^4$, a dual vector has integral second block and integral or half-integral first block. The latter half choice costs at least $26/64$ against $10/64$ at zero. Thus zero is uniquely closest and the Poisson rate is $1/8-(10+5)/256=17/256$.

For the long orbit use the model of Theorem~\ref{thm:qpair} with common square of type $A$. Its directions cannot mix by \S\ref{sec:pair} and the preceding failure excludes the short orbit. Its permutation basis therefore gives the result on $S$. The centralizer has order $46080/60=768$. The all-ones codeword realizes $W_3$ there, exhausting odd twists by Sylow conjugacy and Frobenius.
\end{proof}

\section{The inversion group}\label{sec:inversion}
Suppose $E=\langle t,z\rangle=C_2^2$ is central with
\[
 a^2=t,\qquad b^2=(ab)^2=z,\qquad [a,b]=t .
\]
\begin{thm}\label{thm:inversionD}
Assume the proper tests hold and all fourth roots belong to $\cl{4B}$ or $\cl{4D}$. The additional condition is exactly the long orbit of Proposition~\ref{prop:orbs}. In that case there is signed permutation on every grade, and the full quotient has series $W$, with the possible extra twist $W_3$. This suffices also for odd normalizing actions.
\end{thm}
\begin{proof}
A pure plane fails by \S\ref{sec:purebound}. The point $x$ of type $A$ cannot be $s=tz$, since the equal positions of $b,ab$ would multiply to the other position for $a$, contrary to \S\ref{sec:transverse}. At $s$ all three positions equal $5$ by the fourth-root table for a square of type $B$ and the product test. At the other $B$ point all equal $3$. Take the long orbit.

\lead{The quotients at $s,z$.}
At $s$ the quotient is quaternion with all three directions at position $13$ in $D=C_{\mathrm{Co}_1}(\bar x)$ (\texttt{inversion.py}). Write $N=J/\langle\bar x\rangle$, $J=O_2(D)$. At $5$ in $O$, exactly $32$ of the $512$ lifts have central square, always $\bar x$ (rows $13,14$). They differ by fixed vectors on $N$, giving difference rank four. The image is totally singular since nonsingular rank four has centralizer $3072$ rather than $46080$ in the faithful orthogonal action, full by order. Thus the long pair has norm rank two on $N$ by the preceding centralizer argument.

Match the ordered pair in $O$. Conjugation by $J$ matches the first lift modulo $\bar x$, since the difference image equals the kernel. By the squares and commutator the remaining discrepancy is in the intersection of fixed spaces. This has dimension two and is the second difference on the first fixed space by the norm rank. Thus $J$ matches both lifts up to centre. Use the quaternion model in Proposition~\ref{prop:orbs} at its $5,5,5$ point to get permutation after $s$. At $z$ use the dihedral supplement with central test $S$.

\lead{The quotient at $t$.}
Here the group is $C_4\times C_2$ and the test at $z$ gives $S$. If $z=x$, take $a$ after $t$. On the twelve currents identified with $(1+\bar a)W_0$ up to twist in Lemma~\ref{lem:pairfront}, $b$ has square $X=\bar x$ and
\[
 \rk(1+X)=4,\qquad \rk(1+\bar b)(1+X)=2 .
\]
These are the ranks of $1+\bar a,(1+\bar b)(1+\bar a)$ on $U$ at $3$. Hence there are two blocks of size four, none of size three, giving permutation also on the exterior labels. The same applies to $ax$.

Suppose $t=x$. On $H=\T_a\T_x(L_n/2L_n)$ use the Baby Monster centralizer $T=(2^2\times F_4(2)):2$ at $\bar a$. The lift $d$ of the other elementary direction inverts $a$, is involutory and acts trivially on $H$ by \S\ref{sec:quatA}. By \S\ref{sec:qpair}, $\bar z$ lies at $5$ in the simple factor up to $\bar a$. To resolve the choice, the traces $-53,-493,-493$ in dimension $4371$ give multiplicities $833,1326,1106,1106$ on $\bar a,\bar d$ in sign order $++,+-,-+,--$. At $5$ the trace deficits allowed by the four lowest nontrivial degrees are
\[
 \{0,832\},\quad\{0,832,1088,1344\},\quad
 \{0,832,1088\}
\]
on the first, second and either of the last two spaces, the latter equal by graph symmetry. The two total traces $19,-53$ in some order differ by four times the third trace, forcing that trace to be $18$ and the order as written. Thus $\bar z$ itself lies in the factor. The first deficits are $832,1344$. On square roots in that factor one obtains
\[
\begin{array}{c|rrr}
i & f_i&\bar a f_i&\bar d f_i,\bar d\bar a f_i\\\hline
20&35&-5&3\\22&-5&3&-5\\23&3&-5&3
\end{array}
\qquad (35,3,-5)\longleftrightarrow(12,15,17).
\]

If $\bar b$ is inner its elementary part must invert $a$. Indeed lifts of the simple factor commute with $a$ and $d$ since either commutator defines a character of the perfect factor with values in $\langle x\rangle$. Trace $-5$ at $\bar b$ forces row $22$. Choose $d$ with that elementary component. Then $f=db$ is a lift from the simple factor and commutes with $a,d$. In particular $f^2=b^2=z$. By the table $f$ has type $\cl{4D}$ and $af,xaf$ type $\cl{4C}$. At $z$ the images of $a,f,af$ have positions $3,3,2$ by the fourth-root table, interchanging the two marks when necessary. For product at $2$ the procedure of \S\ref{sec:transverse} gives just fifteen choices of the second element, all with $A=1$ (\texttt{inversion.py}, \texttt{triality.py}). Thus $f$ acts through the translation subgroup at the image $u$ of $a$. So does $d$, since it acts trivially on $\T_u S$ by taking $z$ on $H$ and interchanging the order on the permutation restriction to $\langle a,z\rangle$. Indeed the weight-two action there is nontrivial at five by Proposition~\ref{prop:8D}, so its kernel projects trivially to $S_6$. Hence $b$ gives the short orbit, impossible.

For outer $\bar b$ put $r=db$. Then $r$ centralizes $a,z$ and squares to $za$ up to $x$ by interchange of the two choices of $\bar d$. Thus $r^4=x$, giving $\cl{8C}$ by powering. Use Proposition~\ref{prop:eighttwo} on $\langle r,z\rangle$. On $H$ this gives permutation for $r$ and hence $b$. Repeat for $az$. Now apply Lemma~\ref{lem:liftbig} at the quotient by $t$ and at $P$. The series $W$ has positive signs by its support. Odd automorphisms fix $P/E$ by the distinguished square $t$, hence fix all squares and are trivial. Apply Proposition~\ref{prop:orbs}.
\end{proof}

\section{Two current spaces and a lifting criterion}\label{sec:lifting}
The same argument treats the last two cases of order sixteen and their extensions of orders thirty-two and sixty-four. In the three orders the two spaces have dimensions $4,2,1$ respectively. We first isolate what is needed to lift a basis in these low weights to a statement about every lattice in the grading.

\subsection{Two projectors.}
\begin{lem}\label{lem:binQ}
Let $Q=\langle i,j\rangle$ be quaternion of order eight with centre $\langle c\rangle$. Suppose a finite binary module $M$ restricts to each cyclic subgroup as a sum of trivial and free modules, and that $Q$ acts trivially on $H=\T_c M$. Over $\F_4$ there are two natural idempotents $p_\alpha$ on $H$, indexed by the two roots of $\alpha^2+\alpha=1$. They are interchanged by scalar conjugation for binary $M$, and the maps for $M^\vee$ are the transposes of the maps for $M$. If the two agree, $M$ is stably a sum of trivial modules and copies of $\Omega_Q^2 k$ ($k$ the coefficient field), contributing one dimension each to $H$ with common value zero and one respectively. Conversely those modules have the indicated idempotents. The nontrivial type is self-dual and its tensor square is stably trivial.
\end{lem}
\begin{proof}
Put $X=1+i$, $Y=1+j$, $Z=1+c=X^2=Y^2$. Remove free summands, so $XYZ=0$. Use free $X$-chains on tops $e$ indexed by a space $T$, and trivial lifts of $H$. On $ZM$ the images of $X,Y$ coincide by half rank and zero product. Hence
\[
 Ye=Xe A+B+X^2eD+X^3eF,\qquad Y|_H=X^3eC
\]
for $B:T\to H$, $C:H\to T$. Indeed $YH\subset ZM$ is killed by $X$ by $YX=XY+Z(1+X+Y+XY)$. This relation gives
\[
 YXe=X^2e(1+A)+X^3e(D+1+A),\qquad
 Y^2e=Ze\ \Longrightarrow\ A^2+A=1,\quad CB=1+AD+DA .
\]
Thus $C_\alpha B_\alpha=1$ on each eigenspace $T_\alpha$, giving $p_\alpha=B_\alpha C_\alpha$. Maps on tops intertwine $A$ by restriction to $ZM$. They intertwine $B,C$ with the maps on $H$ by comparing respectively the trivial and bottom components above, since trivial lifts map to trivial lifts plus bottoms killed by $Y$. Free summands have zero $H$. For duality use tops dual to bottoms and transpose the inverse differences $X+Z+XZ,Y+Z+YZ$. This transposes $A$ and exchanges $B,C$ with their transposes.

Changing $e$ by $XeL$ adds $L+AL+LA$ to $D$, killing its diagonal blocks. The others are determined by $CB$. Changing by maps to $H$ then by $X^2eN$ leaves $A,B,C,D$ unchanged and kills the diagonal of $F$ by surjectivity of $C_\alpha$, then its off-diagonal by $AN+NA$. For equal projectors use a common image basis and pull back by both $B_\alpha$. Each image vector gives one nine-dimensional block, each kernel vector one trivial line. The second syzygy has dimension nine by the two-generator presentation of the augmentation ideal, no free term by minimality, and restricts stably to a trivial line on cyclics. Thus $\dim H=1$ and both eigenspaces are lines, identifying the block. Self-duality and the square follow from Lemma~\ref{lem:qplus}. Descend by cancellation. For $\dim T=2$, $\dim H=2$, \texttt{quat9.py} finds $72$ agreements and $168$ disagreements.
\end{proof}

\subsection{Tests on normal quotients.}
For $t$ a central square set $C(D)=\T_t\bar D$ and, when this is permutation, $F_P(D)=C(D)(P/\langle t\rangle)$. Successive Tate operations then respect tensors and duals. A proper induction has zero full labels since an exchanged pair of cosets disappears and no coset survives every step.

\begin{lem}\label{lem:quotlift}
Let $|P|\le64$ with $P/\langle t\rangle$ nonelementary and $t$ a central square as above. Let $D$ be a lattice whose proper restrictions are permutation, with $C(D)$ trivial as a module, of dimension $h$.
\begin{enumerate}
\item If $h=0$, then $D$ is permutation. This part holds even without the hypothesis that $P/\langle t\rangle$ is nonelementary.
\item In general $D$ is permutation if the following binary modules are permutation. For every $1<J\triangleleft P$ missing $t$, test $\bar D(J)$ on $R=P/J$ whenever $R$ is cyclic of order four, quaternion of order eight, or extraspecial of order thirty-two.
\end{enumerate}
Here and below a permutation conclusion for a lattice with known positive stabilizer signs means integral permutation.
\end{lem}
\begin{proof}
Descend on normal $J$ missing $t$, including $J=1$. On the quotient the proper restrictions are permutation and the operation at $t$ gives the trivial $h$-space by stages on $J\langle t\rangle<P$. Quotients by subgroups containing $t$ are already trivial. Thus induction supplies every central test. At $h=0$ the removals of Lemma~\ref{lem:liftbig} leave free proper restrictions, since the remaining proper restrictions have just free and singleton terms and there are no singletons at $t$. Here every proper subgroup lies in a maximal one containing $t$, since $t$ is a square. The quotient is nonelementary since $t$ is a nontrivial square, so use \S\ref{sec:free} and lift generators at the top.

For general $h$, Lemma~\ref{lem:liftbig} leaves just groups with $\langle t\rangle$ the unique central line and Frattini subgroup. The square form has polar radical of dimension at most one since it is injective there. Thus the remaining quotients are $C_4,D_8,Q_8,C_4\circ D_8$ and extraspecial groups of order $32$. Use the dihedral supplement, Lemma~\ref{lem:central16} and the given tests.
\end{proof}

\begin{lem}\label{lem:quotcap}
Suppose instead that $D$ has \emph{signed} permutation proper restrictions with prescribed signs, and $C(D)$ is trivial of positive dimension $h$. For a nontrivial normal $J$ missing $t$ put $N=\bar D(J)$. Assume given a $P$-invariant bilinear pairing of $D$ whose induced pairing on $C(D)$ is nonsingular.
\begin{enumerate}
\item If $h=1$, $N\otimes N^\vee$ is permutation for all three test groups of Lemma~\ref{lem:quotlift}.
\item If $h=2$ with alternating induced pairing, the same holds for the tests at $C_4,Q_8$.
\end{enumerate}
Consequently $D\otimes D^\vee$ is permutation in the first case, and in the second if the extraspecial test is absent.
\end{lem}
\begin{proof}
The pairing on $\T_t N=C(D)$ is inherited by stages. For $C_4$ size two is impossible as it survives with nontrivial action. The projectors for sizes one and three are self-adjoint since maps between the two sizes vanish on $t$-Tate (a line maps into the bottom of a three, and dually), and the sizes are self-dual. For $Q_8$ the cyclic restrictions have just trivial and free terms by the same exclusion of size two. Use Lemma~\ref{lem:binQ}. Each self-adjoint projector is scalar since a nonsingular alternating line is impossible. The two quaternion scalars agree by conjugation. In either case a single stable type gives permutation on tensoring with the dual.

In the extraspecial case all nontrivial normal subgroups contain $t$. Apply the removals of Lemma~\ref{lem:liftbig}. Removed proper orbits miss $t$ since it has trivial quotient action. Thus the remainder has exactly one singleton and otherwise free terms on each nontrivial proper restriction. Its endomorphism space splits off the scalars by trace in odd dimension. The complement is free on proper subgroups so free by \S\ref{sec:free}. Products with removed orbits are permutation by restriction and induction.

Finally the signs cancel on stabilizer intersections for $D\otimes D^\vee$, and the quotient at $J$ there is $N\otimes N^\vee$. Apply Lemma~\ref{lem:quotlift}.
\end{proof}

The same proof works in any dimension in the absence of an extraspecial test if all the displayed projectors are scalar. In using this observation a symmetry need only preserve $J$ and act by an inner automorphism on $Q_8$, or by any automorphism on $C_4$. Indeed twisting by inner automorphisms gives the same action on the trivial $t$-quotient. Inversion preserves cyclic sizes.

\subsection{Removal of the proper orbits.}\label{sec:lastorbits}
Take $P$ of order $8d$, $d=2,4,8$, with central square $t=a^2$, $\langle a\rangle$ normal and $P/\langle t\rangle$ nonelementary. Work over $\Z_2$. Suppose that $C$ of each grade is permutation with $a$ acting trivially. For each proper $H\ge\langle a\rangle$ suppose that every indecomposable giving a singleton in $C$ on restriction gives just that line and maps across different such types vanish on it. These conditions refer to the grades under consideration.
 
For a grade summand $D$ choose a nonsingleton orbit on $C(D)$ and lift its stabilizer to $H$. On taking the Brauer quotient by $H/\langle a\rangle$ we get a free orbit for $N_P(H)/H$. This quotient is intrinsically the direct sum of multiplicity spaces of the singleton types on $H$, since distinct types have zero maps on the lines and each residue field is binary. Thus some vector supported on one type $U$ has nonzero normalizer norm. This norm is supported in the orbit of $U$ and its component at $U$ is nonzero by invariance. Lift the vector and a functional on its type pairing to one with this norm to maps from and to $U$.

By adjunction their composite on $\Ind_H^P U$ induces a unit on $C(\Ind_H^P U)=k[P/H]$. Indeed its top scalar is the stated pairing, since nonnormalizing cosets occur in even $H$-orbits, as in Lemma~\ref{lem:liftbig}. The induced lattice is indecomposable. Ascending by index-two steps, every nonzero summand has nonzero $C$ by restriction to the two conjugates at the previous step, and its entire $C$ is transitive permutation. A nonunit endomorphism of an indecomposable lattice lies in the radical and is nilpotent modulo two. Thus the composite is a unit and this induction splits off. Repeat until $C(D)$ is trivial, canonically representing the full labels by inclusion.

\subsection{Lifting the two spaces.}\label{sec:capfields}
Assume $F_P$ is exterior in the sense of Lemma~\ref{lem:fields}, on two intrinsic spaces at scales $d,2d$ of dimension $m=8/d$ with nonsingular vacuum pairings. Assume also the following.
\begin{enumerate}
\item For a grade summand with zero $C$ the tensor square is permutation.
\item After the removals in each grade with nonzero $F_P$, all proper restrictions of the remainder are signed permutation with prescribed signs.
\item For each generating space the projectors of the preceding test are scalar on the corresponding remainder. In grade $2d$ first remove the lower products as below. At $m=1$ no condition is needed. At $m=2$ it suffices to have alternating pairings when the tests at $C_4$ or $Q_8$ occur.
\end{enumerate}

Then each indecomposable contributing a singleton gives just one line in $C$, is self-dual, and maps between different contributing types vanish on these lines. Each generating space has a single such type, of square the unit up to proper inductions. On any exterior basis the types multiply by counting the parity of the factors from each space.

\begin{proof}
Apply the removal at grade $d$. On the remainder $D$ the vacuum product gives a pairing nonsingular on $C(D)$ of dimension $m$. The hypotheses and Lemma~\ref{lem:quotcap} give permutation on $\operatorname{End}(D)$, the extraspecial test being absent for $m>1$. Consequently
\[
 \operatorname{End}_P(D)\longrightarrow\operatorname{End}_{\F_2}(C(D))
\]
is onto. Indeed $\T_t$ of the reduced endomorphism lattice is trivial, hence each label fixed by $t$ is fixed by $P$ and lifts integrally. The same holds for each corner. A local ring cannot surject onto a matrix ring of size greater than one, so each contributing indecomposable gives one line. By the corner assertion any two have maps composing to a unit, hence one type $U_d$ suffices. Its residue field is binary. Duality of the original grade and the absence of singletons in the removed inductions give self-duality.

At grade $2d$ the earlier products give the exterior square of the first space. Split off all $\binom m2$ labels at once. For each pair of lifts from $U_d$ take the product map on the unit summand of $U_d^{\otimes 2}$. There is exactly one such summand since this tensor is permutation with one $t$-fixed label. Project to the remainder. Contract in reverse order with the dual pair by tensor adjunction, projecting back to the dual unit. The composite matrix reduces to the identity by the vacuum contractions. Their common kernel on full labels is the second current space. Thus we can apply the same endomorphism argument to the complement realizing that space. Cancel the $\binom m2$ self-dual units in the duality calculation to obtain $U_{2d}$.

Each tensor product $T$ of these types has one-dimensional $C$ and permutation endomorphism lattice. Its single contributing indecomposable $T_0$ is self-dual. For each other summand the endomorphism lattice is permutation without $t$-fixed labels. The identity is thus a sum of orbit sums, relative traces factoring through proper inductions. This proves relative projectivity. The squares of both generating types contribute the unit, so only the two multiplicity parities matter.

Lift any bases by the corner assertion. For each exterior monomial compose their creation modes and restrict to $T_0$. The reverse map uses the dual contractions and tensor adjunction followed by projection to the contributing dual. On full labels this is exactly the coordinate functional, since the vacuum remains at equal weight only for matching monomials. Project into and restrict from the remainder after removals. The composite on the sum of the $T_0$ induces the identity on $C$, hence is invertible modulo the radical by the binary residue fields. Indeed any map between distinct types visible on $C$ would compose with its dual to a unit, an impossibility. The monomials exhaust $C$.
\end{proof}

A symmetry stabilizing $t$ that preserves a given current space need not preserve any chosen integral summand realizing it. Compose inclusion of that summand with the symmetry and projection back. On $F_P$ this gives precisely the original action, since the removed terms have zero full labels, and at $2d$ the subspace is intrinsically the kernel of the contractions. Thus naturality on the summand suffices for testing scalarity, also for maps intertwining a normalizer automorphism as above.

\subsection{Odd complements.}\label{sec:capodd}
In $D=P\rtimes A$ assume $A$ fixes $t$, hence preserves $F_P$ and each of its intrinsic current spaces. Thus both types are invariant. They extend over $\Z_2$ with trivial action on the contributing line by the intertwiner argument of Lemma~\ref{lem:cliff}, since the residue is binary. Their squares give the unit on the full idempotent by permutation with a single $t$-fixed label. Products likewise give the preferred extensions there, since all other terms are relatively projective by \S\ref{sec:capfields}.

Indeed each indecomposable above $P$ restricts to one orbit of types by the argument of Lemma~\ref{lem:cliff}. Proper inductions on restriction disappear. Terms with zero $C$ give only nilpotents since their tensor squares are permutation without $t$-fixed labels. For contributing terms the characters twisting the preferred extensions are read exactly on $F_P$ by reducing odd roots. Thus modulo nilpotents the grades on this idempotent belong to the image of a finite group algebra. Each character gives a power of a generator of $A$ and two signs, subject to the relations of the two types. In particular a unit type forces its sign to be positive. Writing $B_i$ for its lifted spectra, the series is
\[
 q^{-1}\prod_{r>0\ \mathrm{odd}}\left(\prod_{\lambda\in B_d}
 (1+\epsilon_1\lambda q^{dr})\prod_{\mu\in B_{2d}}(1+\epsilon_2\mu q^{2dr})\right),
\]
since every mode has its field's eigenvalue. For the other idempotents restrict to proper subgroups. A common power of a polynomial vanishing on their lists vanishes on each restriction and hence after multiplication by one minus the full idempotent by the tensor identity. Thus we have the separation of Proposition~\ref{prop:induction}.

\subsection{The two signs.}
In our applications $B_d$ and $B_{2d}$ agree. At $d=8$ we will prove that both signs are positive by Lemma~\ref{lem:diagcap}. In the following calculation let $d=2,4$. Changing just $\epsilon_1$ makes a normalized translation by $1/(2d)$. Besides the unsigned functions it suffices to check equal negative signs. Write $\prod_{\lambda\in B_d}(1-\lambda u)=\prod_i(1-u^i)^{m_i}$. The negative function is
\[
             \prod_i (\eta_{di}/\eta_{4di})^{m_i}
\]
by cancelling the even factors. At $d=2$ the possible nonzero multiplicities are
\[
 m_1=4,\quad (m_1,m_3)=(1,1),\ (-2,2),\quad (m_1,m_5)=(-1,1).
\]
For $d=4$ use half the first or third list. Proposition~\ref{prop:returns} gives $2,4,4,4,4,8$ returns at $16,48,48,80,64,192$ in order (\texttt{returnmap}).

\subsection{A single full label forces the unit.}\label{sec:onecap}

\begin{lem}\label{lem:diagcap}
Let $P$ be a noncyclic finite two-group and $t$ a central involution in $\Phi(P)$. Suppose a $\Z_2 P$-lattice $D$ has permutation proper restrictions, $C(D)=\T_t\bar D$ has dimension one, $D$ is self-dual, and $D$ has an invariant symmetric pairing nonsingular on $C(D)$. Then $D$ is permutation. In particular an indecomposable $D$ as above is the unit.
\end{lem}
\begin{proof}
Over $\F_2$ the diagonal $\lambda(v)=(v,v)$ is linear by symmetry. Its map on $C(D)$ is nonzero. Transpose it and use any self-duality of $D$. The resulting map from the unit to $\bar D$ is again nonzero on $t$-Tate, by duality. The composite on the unit is therefore the identity. Thus $\bar D=\F_2\oplus Y$ with $\T_tY=0$ and $Y$ permutation on proper subgroups.

Here is a direct removal argument. If $Y\ne0$, choose a proper subgroup $J<P$ maximal with nonzero Brauer quotient $Y(J)$, allowing $J=1$. Then $t\notin J$, since on a proper subgroup containing $t$ a permuted basis has no $t$-fixed point. If $N_P(J)<P$, $Y(J)$ is permutation on $N_P(J)/J$ and is free by maximality, using stages. Otherwise $Y(J)$ is free on every proper subgroup of $P/J$ by the same argument on proper preimages. The image of $t$ is nontrivial in $\Phi(P/J)$, so the quotient is nonelementary and $Y(J)$ is free by \S\ref{sec:free}.

A free orbit in $Y(J)$ splits off $\Z_2[P/J]$ in $D$ by the generator and dual argument of Lemma~\ref{lem:liftbig}, since $J$ is proper. Repeat on the binary complement by cancellation. The final integral line is trivial since $P$ is noncyclic and its proper restrictions are permutation.
\end{proof}

\section{Commuting and inverting fourth roots}\label{sec:turn}

\begin{thm}\label{thm:turn}
For the presentation of Section~\ref{sec:inversion}, suppose one fourth root is in $\cl{4A}$ or $\cl{4C}$. The tests on proper two-subgroups suffice, including their tests with the centralizing cyclic odd action if present. There is no extra test from an odd action normalizing the group.
\end{thm}

\begin{proof}[Proof of Theorems~\ref{thm:pair} and \ref{thm:turn}]
Use a common notation for both groups of order sixteen:
\[
  a^2=t,\qquad g^2=z\in\{x,tx\},\qquad
  [a,g]=t^\delta,\qquad E=\langle t,x\rangle\le Z(P).
\]
Here $x$ has type $A$, $a$ type $\cl{4A}$ and $ax$ type $\cl{4C}$. For $\delta=0$ take $z=x$ as in \S\ref{sec:pair}, renaming its $z$ as $t$. For $\delta=1$ purity is excluded and only the direction of $a$ in \S\ref{sec:inversion} can contain a $\cl{4A}$ root. Indeed such a root over $z$ would put the commutator $t$ in $Q_z$ contrary to the mixed plane test. Use Theorem~\ref{thm:fourtwo}. Thus $g$ has type $\cl{4B}$ or $\cl{4D}$ according as $z=x$ or $tx$. An odd normalizer fixes the distinguished direction in $P/E$, hence the quotient and its squares, so centralizes $P$.

\lead{The fields.}
At $t$ put $B=\bar g$, $X=\bar x$, and use $W_0,U,Y$ of \S\ref{sec:acc}. The nonsingular vector of $a$ gives a nonsingular fixed vector on $Y$, ruling out row $54$ at $g$ by Proposition~\ref{prop:orbs}. Rows $47,48$ both give position $11$ in $\mathrm{Co}_1$. Identify $B$ with the image of the signed element $d_0$ below, $d_0^2=x$. Row $47$ will require a different lift. At this stage the two choices of $x$ up to $t$ are distinguished by class.

On $C=\T_t(M_\Z/2)$ the action factors through $\langle g\rangle$ since $Q_t$ acts trivially. It is permutation by restriction to $\langle g,t\rangle$. The full quotient $H=\T_g\T_x C$ has series $V$ by position $5$ on $S$. In the $D_{12}^+$ coordinates of \S\ref{sec:compareC}, $d_0$ has cycles $(2\,4\,8\,3),(5\,10\,9\,6)$ and negative set $\{1,5,6,7,9,10\}$. Take the four opposite pairs
\[
 \pm(e_0+e_\infty),\quad \pm(e_0-e_\infty),\qquad
 \pm(e_2+e_4+e_8+e_3),\quad \pm(e_5-e_{10}+e_9-e_6).
\]
The fixed exponentials give exterior fields at scales two and four, respectively. Indeed vacuum coefficients descend unchanged. They vanish for nonzero total momentum and otherwise expand in order as
\[
           \prod_{i<j}(X_i^2-X_j^2)^{(\lambda_i,\lambda_j)} .
\]
For each of the four orthogonal axes of norm $e=2,4$ this is the Cauchy determinant on the two signs with entries $(X_i^{2e}-X_j^{2e})^{-1}$ by Frobenius. These are exactly the exterior contractions. Words on the vacuum span the exterior model and dual words separate its labels. Thus the rank of the vacuum tests reaches the full dimension given by $V$. Insertion of one more field identifies its modes. In particular both four-spaces are intrinsic by Lemma~\ref{lem:fields}.

\lead{Restrictions.}
The only proper stabilizers containing $a$ are $\langle a\rangle$ and $K=\langle a,x\rangle$. They have the required singleton and map properties by the list in Theorem~\ref{thm:eighttwo}. After \S\ref{sec:lastorbits} the remainder has trivial $C$, realizing $H$ in that grade. In even weights the projector $D_{ax}$ of Lemma~\ref{lem:projectC} excludes the rank-nine term on $K$. Indeed it commutes with $g$ since $ax$ goes to itself or its inverse. On $H$ it is zero. The first four exponentials have degree zero, and each remaining momentum is the sum of two repeated-site roots of degree one. Use their leading products and the derivation rule. Yet a rank-nine term gives a negative line for $ax$ on this quotient. This leaves permutation on $K$. The other two maximals are signed permutation with prescribed signs by Theorem~\ref{thm:fourtwo}. When $C=0$ the square is permutation by the last column of the list on $K$, cancellation of signs on the other maximals, and Lemma~\ref{lem:quotlift}. This covers odd weights since $V$ vanishes there.

\lead{Symmetries of the two four-spaces.}
It remains to rule out a proper self-adjoint projector from \S\ref{sec:lifting}. We construct the symmetries on the original lattice. Write
\[
   W_0^B=L_0\oplus\langle s_1,s_7\rangle\oplus U^B
\]
by the signed planes of Lemma~\ref{lem:projectC}. The positive singles $0,\infty$ give the two anisotropic planes of $L_0$. The negative singles contribute their fixed lines, and the two four-cycles have positive sign product. Write $\lambda(f)$ for the commutator exponent against $d_0$ on lifting $f$ to $Q_t$. Then
\[
          \lambda((1+B)v)=(v,Bv)\qquad(v\in W_0^X)
\]
by interchanging the two lifted factors, since $x$ centralizes the lifts. Thus $\lambda(s_i)=1$, and $\lambda(U^B)=0$ since $U^B=(1+B)U$ is obtained from the totally singular $U$. On $L_0$ it vanishes by the independent rotations centralizing $d_0$ with ternary coordinates
\[
      (c_0,c_\infty,c_2,c_5)=(l,m,-l-m,l-m),
\]
zero on negative singles and propagated along cycles.

Use $g=cd_0$ for $c$ lifting $u\in L_0$, zero for $z=x$ and nonzero in the first plane otherwise. This realizes the required class at $t$ since $g^2=xt^{q(u)}$. For the vector $v=v_L+r s_1+s s_7+v_U$ of $a$ we have
\[
 q(v_L)+r+s=1,\qquad(u,v_L)+r+s=\delta,\qquad
                    q(u+v_L)=q(u)+1+\delta .
\]
We may remove $v_U$. Indeed evaluation of the translations $J/\langle X\rangle$ of \S\ref{sec:acc} at the nonsingular image of $v$ in $Y$ is a $B$-equivariant bijection onto $U$. Lift the translation giving $v_U$ through $C_\M(t,x)$. The new $g'$ lies over $B$ or $BX=B^{-1}$, with unchanged commutator functional $\lambda+(u,\cdot)$ since the translation is trivial on $W_0^B/U^B$. Its discrepancy from the corresponding $g^{\pm1}$ has vector in $(W_0^B)^\perp=(1+B)W_0$. Conjugation by $Q_t$ removes it, changing $a$ at most by $t$. The remaining central sign of $g$ is immaterial.

Use the signed permutations
\[
      (2\,5\,8\,9)(3\,10\,4\,6),\qquad
      \{2,5,7,8,9,\infty\}\ \text{or its complement}.
\]
They square to $x$ and invert $d_0$, reversing one positive site each and fixing the negative fixed lines (\texttt{turnpairs.py}, Lemma~\ref{lem:signed}). On either current space the four line characters of the rotations are $(\pm1,\pm1)$, with opposites paired. Each reversal changes one sign. They commute on $H$ and square to one there. Adjusting each by its own rotation retains these properties and gives all transpositions on the three nonzero vectors of the corresponding anisotropic plane. The other plane is fixed pointwise, by commutation with its rotation and the square.

We use the adjustments fixing $u$ and $w=u+v_L$. These preserve $v$ and carry $g$ to $g^{\pm1}$ modulo $t$, hence normalize $P$. Check the relevant normal quotients separately.
\begin{itemize}
\item If $\delta=0$ only $C_4$ occurs, with kernel one of
$\langle g\rangle,\langle gt\rangle,\langle ag\rangle,\langle agt\rangle$.
Here $u=0$ and $v_L$ is nonsingular. We can take $g=d_0$ and the reversals send $g$ precisely to $g^{-1}$ by the signed lift. To preserve either of the last two kernels, adjust the image of $a$ by $t$ if needed. A lift of a vector of $L_0$ pairing to one with $v_L$ does this while centralizing $g$, and is invisible on $C$. Thus both reversals act in every cyclic projector test.
\item If $\delta=1$ no cyclic quotient retains $t$ since $t$ is a commutator. The only test is $Q_8$ modulo $\langle tz\rangle$. The adjustments act by independent signs on the generators there, hence by inner automorphisms. Both projectors of Lemma~\ref{lem:binQ} commute with them.
\end{itemize}

If $u,w$ have no distinct nonzero entries at the same site, adjust both reversals to fix both vectors. On each four-space a line and its translates give the regular module of a four-group, indecomposable even after scalar extension. Otherwise $q(w)=q(u)=1$ and both vanish at the other site. That site supplies $S_3$ by rotation and reversal. An invariant proper nonsingular summand would have a line in each rotation eigenspace, interchanged by reversal. But $(v',\sigma v')=0$ for a vector in one eigenspace and the reversal $\sigma$. Indeed no single line goes to its opposite and the cross terms cancel by involutory isometry. Such a summand would be totally isotropic. This proves scalarity. As a check, \texttt{fourproject.py} gives $12$ commuting and $20+8+4$ inverting choices modulo $U^B$. It tests the four cyclic kernels and the quaternion kernel, and finds only zero and identity in both projector calculations over $\F_4$.

\lead{Evaluation.}
Apply \S\S\ref{sec:capfields}, \ref{sec:capodd} with scales $2,4$. The possible spectra on the two spaces agree. Indeed the unsigned traces at positions $5,26,33,43$ are those of \S\ref{sec:fourtwo} and Proposition~\ref{prop:8D}, namely $\prod_i A(2i\tau)^{m_i}$ for the four lists above (in order first, third, second, fourth). These are the exterior series on two equal spectra. For each power of the twisting element the same comparison holds by the prime orders of nontrivial images. Fourier inversion in weight two recovers the first spectrum and in weight four after removing its exterior square recovers the second. This proves both assertions.
\end{proof}

\subsection{Assembly through order sixteen.}\label{sec:through16}
\begin{thm}\label{thm:through16}
If a Sylow two-subgroup of $G\le\M$ has order at most sixteen, goodness is equivalent to the following tests, always including the specified odd elements of $G$.
\begin{enumerate}
\item Apply the three conditions of Theorem~\ref{thm:abelsyl} on its listed subgroups.
\item For dihedral groups of order eight use Theorems~\ref{thm:diaA} and \ref{thm:diaB}. Quaternion groups with square $\cl{2A}$ pass. At $\cl{2B}$ require $DDD$ with $d=6$ or $ACC$ with the odd test of Theorem~\ref{thm:acc}.
\item At sixteen exclude $C_4\circ D_8$, generalized quaternion groups and the modular case with central $\cl{2A}$. For dihedral and semidihedral groups use \S\S\ref{sec:semiA}, \ref{sec:genquat}. For $D_8\times C_2$ use Propositions~\ref{prop:dihxB}, \ref{prop:dihxA}. In \S\ref{sec:inversion} with roots only of types $\cl{4B},\cl{4D}$ require the long orbit of Theorem~\ref{thm:inversionD}.
\end{enumerate}
\end{thm}
\begin{proof}
By Proposition~\ref{prop:induction} only nonabelian two-groups with odd cyclic action remain. Through eight apply the cited dihedral and quaternion tests. An automorphism of order three of $Q_8$ cycles its three directions, which is impossible for $ACC$.

At sixteen an index-two cyclic subgroup admits exponents $-1,3,5$. The first gives the dihedral and quaternion alternatives. The others admit an involutory generator outside the subgroup by multiplying by a rotation, giving the semidihedral and modular cases. In the latter the two noncentral involutions are conjugate with central product, so apply Theorem~\ref{thm:purebound} or Proposition~\ref{prop:modularA} according to that product.

In exponent four the centre has order four. Indeed if it had order two, the centralizer of a noncentral lift of a central point modulo the centre would have order eight, with centre of order at least four, hence would be abelian. Outside conjugation $f$ on this group of type $C_2^3$ or $C_4\times C_2$ fixes all doubles. Thus $(f-1)^2=-2(f-1)=0$, so $f-1$ has image of order at most two and at least four elements are central in the original group. With cyclic centre adjust two lifts by a central generator to make both involutions, giving the excluded central product. With centre a plane the three squares over its nonidentity cosets multiply to the commutator $t$, giving
\[
 (1,1,t),\quad(t,t,t),\quad(1,u,tu),\quad(t,u,u)
 \qquad(u\notin\langle t\rangle).
\]
These are the dihedral and quaternion products with a line, the transverse case and inversion. Use Theorems~\ref{thm:qpair}, \ref{thm:transverse}, \ref{thm:turn} and the listed tests. Odd automorphisms in the transverse and dihedral product cases fix the commutator and the distinguished direction modulo the centre and hence are trivial. All exclusions use full-ring witnesses, hence pass upwards.
\end{proof}
\parttop{XI}{The cutoff at sixteen}{Why testing through order sixteen suffices at two}{We show that larger two-groups contribute no new minimal failure. The delicate cases occur when a central plane survives the small tests. We bound the quotient and kernel separately and recover the required free actions from the small restrictions.}

\section{The image of a two-group at a mixed plane}\label{sec:bound64}
We now assume only that every subgroup of a given two-group $P$ of order at most sixteen passes. All bounds in this section hold under this assumption. In particular we shall obtain the following restriction.

\begin{thm}\label{thm:bound64}
If the integral property holds on $G\le\M$ then its Sylow two-subgroups have order at most $64$. More precisely, for a two-subgroup centralizing a mixed plane contained in it, the image in $O=\Omega_8^+(2)$ at that plane has order at most eight. Its kernel has order at most eight, and at most four if a member of $G$ normalizes the two-subgroup while interchanging the two points of type $B$ in the plane.
\end{thm}

\subsection{The kernel.}
Suppose $E=\langle t,x\rangle$ of type $ABB$, with $x$ of type $A$, is central in $P$. Write $K,L$ for kernel and image in $O$ at $E$. Up to interchanging $t,tx$ the possibilities for $g\in P-E$ are
\[
\begin{array}{r|l|l}
 |g| &\text{condition}&O\\\hline
 2 & \langle E,g\rangle=E_* \text{ up to conjugacy}&6\\
 4 &g^2\in E,\ \text{one of }g,gx\text{ in }\cl{4A}&1\\
 4 &g^2\in E,\ \text{remaining}&3,5\\
 4 &g^2\notin E&17\\
 8 &g^2\in\cl{4A}&6\\
 8 &g^2\in\cl{4C}&3,5\\
 8 &\text{remaining}&14,16
\end{array}
\]
Indeed an involution outside $E$ gives the four-pair action of $E_*$. For fourth roots use \S\ref{sec:fourtwo}. If $|g|=4$ and $g^2\notin E$, then $\langle E,g^2\rangle$ has just one point $x$ of type $A$. Thus $\langle t,g^2\rangle$ is pure and $g$ has class $\cl{4D}$ by Theorem~\ref{thm:fourthree}. This gives Conway position $14$ at $t$ with square at $15$ in $D$ of \S\ref{sec:mixed}, forcing $40$ in $D$ and $17$ in $O$. An element of order eight has fourth power in $E$, since otherwise it would give a forbidden $C_8\times C_2$ with pure plane. Now apply \S\ref{sec:eighttwo}. Higher orders are excluded by the fourth-root test with $x$.

Every nontrivial coset in $K/E$ has a $\cl{4A}$ representative with square $s=t$ or $tx$. Two independent ones with the same square lie in $Q_s$ and give either an involution outside $E$ in $K$ by multiplication or the excluded quaternion of Theorem~\ref{thm:recover}. For different squares the commutator belongs to $E$ (the quotient has exponent two) and to both $Q_t,Q_{tx}$, hence is trivial. The product would square to $x$, impossible. Thus $|K/E|\le2$. In equality the square distinguishes one point, ruling out interchange by a normalizer.

No plane of $L$ has all positions $6$. Otherwise $K>E$ since an elementary four-space is forbidden. Write $K=\langle a,x\rangle$ with $a$ of class $\cl{4A}$, $a^2=t$. The cyclic subgroup is normal since its two generators are the only such elements of $K$. A lift over $6$ either has order eight and square $a^{\pm1}$ or is an involution inverting $a$ (otherwise multiply by $a$). Two independent centralizing directions are impossible. Their commutator is central of order at most two since their squares are central, so their product has square in $E$ and would be a centralizing involution. Thus two inverting involutions generate a dihedral group of order sixteen. By Theorem~\ref{thm:D16} each gives a pure plane with $t$. The product count of \S\ref{sec:genquat} forces a rotation in $\cl{8A}$, whose square has type $\cl{4C}$.

\begin{lem}\label{lem:shortlift}
Suppose every subgroup of order at most sixteen of a two-group $P\le\M$ is good. For each central mixed plane $E$ the image in $O$ has neither a short plane at $3$ nor a short plane at $5$.
\end{lem}
\begin{proof}
If the preimage contains no element of order eight then any two independent lifts have squares and product square in $E$ by the table, giving an order-sixteen obstruction by Proposition~\ref{prop:orbs}. Otherwise take $g$ of order eight. Its square has type $\cl{4C}$, $a=g^2x$ has type $\cl{4A}$, and we take $a^2=t$. At $t$ the image cannot be $3$ since it fixes the nonsingular vector of $a$ on $Y$ (\S\ref{sec:turn}). Switch to $tx$, so the plane is short at $3$.

In this second projection put $X=\bar x$, $J=O_2(C_{\mathrm{Co}_1}(X))$, $N=J/\langle X\rangle$. The class $b$ of $\bar a=\bar g^2X$ in $N$ is nonsingular since $\bar a^2=X$, and is fixed by the plane by normality of $\langle a\rangle$. For $u$ the image of $g$ we have $b\in(1+u)N$, since $u$ has a lift squaring into $\langle X\rangle$ and varying the lift adds a difference. Indeed the five classes over $3$ have squares at $2,3,3,1,4$ and sizes per fibre $80,120,8,48,256$. Thus $2|\ker(1+u)|=128$.

The image plane of $1+u$ is isotropic for the polar form with two nonsingular vectors $e,f$. Self-adjointness and preservation of the quadratic form give $u=\sigma_e\sigma_f$ for $\sigma_e(z)=z+(z,e)e$. Indeed the symmetric matrix of the difference on the two polar coordinates has off-diagonal zero by $Q((1+u)z)=(z,(1+u)z)$, and has full rank. Set $d=e+f$. Precisely the short orbit exchanges $e,f$. To see this take $v=\sigma_c\sigma_{c+d}$ with $Q(c)=1$, $(c,e)=(c,f)=1$. Then $uv=\sigma_{e+c}\sigma_{e+c+d}$, of the same type by Witt extension (the stabilizer contains a symmetry). These exhaust the interchanges since the image pair must sum to $d$. In the plus six-space $d^\perp/\langle d\rangle$ take $e$ to be the sum of the first hyperbolic pair. The two coordinates of $c$ there must differ, leaving six nonsingular choices in the other four coordinates. Thus the invariant set has length twelve, among orbit lengths $12,60$ (\texttt{shortlift.py}). This contradicts the fixed vector $b$.
\end{proof}

\subsection{Freeness in dimensions four and eight.}
\begin{lem}\label{lem:eightdim}
A binary module of dimension eight over a group of order eight is free if it is free on all proper subgroups.
\end{lem}
\begin{proof}
Only the elementary case matters by \S\ref{sec:free}. Over the first plane write the module as two free copies of $\F_2[X,Y]/(X^2,Y^2)$ with $X,Y$ the differences. A nonzero constant matrix for the third difference gives nonzero full norm by multiplying by $XY$. Otherwise write it as $XA+YB+XYD$. Taking coinvariants by the line of $Y$ gives invertibility of $A,A+1$ by freeness on both planes with that line and the third generator or its product with the first. The other lines give the same for $B,A+B$. Evaluation on a nonzero vector would inject a binary three-space into a plane.
\end{proof}

We also use the following observation. An elementary group of order eight cannot act on a binary four-space freely on every plane. On the regular module for one plane the third generator is a unit of the commuting regular algebra. Modulo $XY$ it agrees with a group element. Thus some nonidentity difference has rank at most one.

\section{Permutation on the mixed quotient}\label{sec:thirdflip}
For an involution $u$ in $L$ the algebra $H(u)=\T_u S$ has exterior generators of dimensions four at scales two and four, with series $V$. For $3,5$ use \S\ref{sec:turn} and interchange. At $6$ reduce on the pure plane of $E_*$ first and use Lemma~\ref{lem:fields} on the twelve-space for the four-pair involution. A second operation gives $W$ exactly when both four-spaces are free for that involution. Indeed the vanishing in weight two and dimension two in weight four force two pairs on each. Cyclic groups of order four in $L$ already act by permutation on $S$, with full series $W$, by taking the quotient at $E$ of the signed permutation basis of Proposition~\ref{prop:eighttwo} or Theorem~\ref{thm:fourthree} at positions $14,16$ or $17$.

\begin{lem}\label{lem:thirdflip}
Keep $E=\langle t,x\rangle$ of type $ABB$, $O$, $U,Y$ and $S$ as in Section~\ref{sec:bound64}. Take $h\in O$ at position $7$. For every two-subgroup $L\le N_O(\langle h\rangle)$ the graded space $S^h$ is isomorphic, as an $L$-module, to
\[
 \left(\bigwedge\left(\bigoplus_{r>0\ {\rm odd}}
             \big( Y[r]\oplus U^{(1)}[2r]\big)\right)\right)^h .
\]
Here $(1)$ denotes one Frobenius twist, as in Lemma~\ref{lem:fields}. If $L$ inverts $h$ nontrivially, and $U,Y$ are free for $L$, then $S$ is permutation on $L$ provided it is permutation on $C_L(h)$. Its full series is
\[
             q^{-1}\prod_{r>0\ {\rm odd}}
                  (1+q^{r|L|})^{8/|L|}(1+q^{2r|L|})^{8/|L|}.
\]
\end{lem}
\begin{proof}
Lift $h$ to order three centralizing $E$, say $b$. Its normalizer there maps onto $N_O(\langle h\rangle)$ by conjugacy of complements in the binary kernel. Positions in $D,\mathrm{Co}_1,C_\M(t)$ are $62,5,21$, with $tb$ of class $\cl{6B}$ at $22$ (\texttt{thirdflip.py}). Thus $b$ has class $\cl{3B}$ with fixed-point-free Leech rotation, of trace $-12$ as in \S\ref{sec:quatA}. The normalizer in $C_\M(t)$ maps onto the corresponding $3.\mathrm{Suz}.2$ by the same complement argument with kernel $\langle t\rangle$ by odd averaging. In Theorem~\ref{thm:field} at three take $t$ to be negation. It inverts the extra ternary characters, so its centralizer on the lattice invariant algebra is the signed complement. Modulo $t,b$ the two identifications with $\mathrm{Suz}.2$ match after conjugation. Indeed match the rotations first, then use that $\mathrm{Suz}.2=\Aut(\mathrm{Suz})$ is complete, by restricting to the simple derived subgroup with trivial centralizer \cite{Atlas,CT}. Thus the actions agree modulo rotation on the invariant space. In particular the binary involution $X$ of $x$ agrees since the other two choices have order six.

Take rotation invariants through the two Tate operations. After negation the exterior generators are $W_0$ at odd frequencies. After $X$ they are $Y$ and the squares of pairs. Explicitly $w+Xw\mapsto[w\wedge Xw]$ is well-defined and semilinear since all cross terms and changes by fixed vectors are norms. A permutation basis for $X$ proves bijectivity on exterior algebras. Descend isomorphism types by restriction of scalars and cancellation. When $L$ inverts the rotation, the nontrivial eigenspaces together are induced from $C_L(h)$, hence contain no trivial summand by relative trace. On the exterior side the full module is permutation, with only the empty and full sets fixed on each regular orbit. Its invariant summand is permutation by indecomposability of transitive permutation modules. On the Monster side the induced part is permutation by the hypothesis on $C_L(h)$. This proves the formula and the assertion on $S$.
\end{proof}

\subsection{The plane calculation.}
Choose $u$ at $3$ in a plane, interchanging points if needed. This is possible by the exclusions above. Both $U,Y$ are free on $u$ by Proposition~\ref{prop:orbs}. Their difference images and both current spaces of $H(u)$ afford equivalent representations of the symplectic quotient of $C_O(u)$. Indeed each latter action preserves the alternating opposite-pair form. The normal group of order $64$ fixes a nonzero space stable under a fixed-point-free element of order five, hence the whole space by \S\ref{sec:turn}. Thus the actions factor faithfully through $\mathrm{Sp}_4(2)\simeq S_6$ (use the even-sum space modulo constants). The long monochromatic plane gives $W$ and norm rank two on both eight-spaces by Proposition~\ref{prop:orbs}. Hence the class of fifteen alternating rank-two involutions is preserved, and length $45$ distinguishes the nonalternating rank-two class. An automorphism preserving transpositions is inner by the six stars of five pairwise noncommuting transpositions.

For the remaining plane orbits the second involution has rank two on these images by \S\ref{sec:transverse}. Thus the norm test gives freeness on both eight-spaces. To lift the conclusion to $S$, in the same centralizer model count the rotations at $7$ centralized by $u$ and inverted by the second involution. Use
\[
 A^3=1,\qquad\rk(A-1)=4,\qquad B+ABA^t+A^{-1}BA^{-t}=0
\]
with $A$ symplectic and $B$ alternating. There are forty linear choices and four lifts each. They form one orbit by uniqueness of the hermitian plane and averaging, hence the orbit of length $160$ rather than $640$ by the centralizer orders $288,72$. With other positions and nonalternating flag $(3,3,0),(3,6,1),(6,6,0),(6,6,1)$ the plane counts are $30,180,90,180$. Each inverts sixteen rotations by the multiplication $(A,B)(C,D)=(AC,D+C^{-1}BC^{-t})$ (\texttt{thirdflip.py}). Lemma~\ref{lem:thirdflip} proves permutation with series $W$, so either order of the operations works.

\subsection{Excluding order sixteen in the image.}
\begin{prop}\label{prop:automatic}
The lift table and the small tests force $|L|\le8$. For every $L_0\le L$ and central involution $u$ of $L_0$, both current spaces of $H(u)$ are free over $L_0/\langle u\rangle$.
\end{prop}
\begin{proof}
Suppose first that $L_0$ has a central involution at $3$ after interchange. Every involution has position $3$ or $6$ by the product test, so every plane has a point at $3$. Thus $U,Y$ are free on all involutions and planes by the preceding proof. They are free on elementary groups of order eight by Lemma~\ref{lem:eightdim}. An elementary group of order sixteen is impossible since the image of one difference would be free on every plane of the quotient, contradicting the four-dimensional observation. By \S\ref{sec:free} the eight-spaces are free on $L_0$. This rules out order sixteen. The difference images for the central involution are free on the quotient and so are both current spaces by the symplectic identification. This proves the assertion for a specified $u$ at $3$ or $5$.

Suppose instead that $u$ is at $6$. A cyclic quotient needs only the involution test by Jordan form, already proved by the cyclic and plane calculations. At order eight with elementary quotient and $L_0$ nonabelian, or $C_4\times C_2$, choose $y^2=u$. To exclude order sixteen we need only consider a unique central involution at $6$ since no plane is all $6$. By the exponent bound and the order-sixteen list in \S\ref{sec:through16}, this forces $C_4\circ D_8$. Take $y$ to be the central fourth root.

In these cases $y$ is at $17$. A lift $g$ squares to $w$ outside $E$. Necessarily $K=E$, since otherwise $w$ centralizes $a$ (it is a square), contradicting the pure plane test on $\langle t,w\rangle$. Conjugates of $g$ are $g^{\pm1}$ modulo $E$. Hence $F=\langle E,w\rangle$ is a central $E_*$ in the preimage of $L_0$. All elements outside $F$ have order four since their squares lie in $F$ and an elementary four-space is impossible.

Use the twelve currents at the pure plane $T=\langle t,w\rangle$ and the four-pair involution $\xi$ of $x$. By stages on $F$ the desired four-spaces are the single and doubled currents of $\xi$. All elements act on the twelve-space through $M_{12}$. For fourth roots of $x$ this is \S\ref{sec:rk3root}. For $h^2=b x^\epsilon$ with $1\ne b\in T$ project at another point of $T$. A Conway lift of $h$ commutes with the lift of its square and with that of $x$ by nonzero trace. Hence it commutes with the lift of $b$, the index-two condition at $T$.

Among the $192$ elements centralizing $\xi$ in $M_{12}$, $56$ square to $1$ or $\xi$, and $24$ of these give $W$ on successive reduction at $\xi$ and that element, by the occupation counts $(0,2,2,0)$ of \S\ref{sec:flags}. Take ordered $p,q$ in the list with $pq$ also there, as forced for each plane in the quotient. With $0,1,2,3$ square roots among the three entries the counts are $48,144,144,48$. In every case $(1+p)(1+q)$ has rank one both on $\T_\xi$ and on $\im(1+\xi)$ (\texttt{fours.py}). This proves regularity for a plane and excludes a quotient of order eight.

It remains to handle $u$ at $6$ in an elementary group of order eight. For this we use the permutation assertion proved just below, which in that case uses only the first paragraph. Then $H(u)$ is permutation by stages. The two current spaces are direct summands in their grades by Lemma~\ref{lem:fields}, hence permutation and therefore regular by the involution tests.
\end{proof}

\begin{prop}\label{prop:Seight}
For the image $L$ of Section~\ref{sec:bound64}, $S$ is permutation in every grade if $|L|\le 8$ and $L$ is not quaternion. If $|L|=8$ the full fixed-label series is
\[
              Z_8=q^{-1}\prod_{r>0\ {\rm odd}}(1+q^{8r})(1+q^{16r}).
\]
Every odd normalizing element of $O$ acts trivially on these full labels.
\end{prop}
\begin{proof}
Only order eight remains. In the elementary case choose a point at $3$ after interchange. The points have colours $3,6$. There is a long plane $H$ of type $3,3,3$, since four points with no line form a plane coset and leave a line of the other colour. By the first paragraph of Proposition~\ref{prop:automatic}, $U,Y$ are regular. Take a regular generator $e$ of $U$, with quadratic form $Q$ and polar form $(\ ,\ )$. The $H$-orbit is pairwise orthogonal by Proposition~\ref{prop:orbs}. Thus $\sum_{v\in L-H}(e,ve)=1$, since the full orbit sum cannot be perpendicular to its basis. In particular some point is at $6$. Among the four terms choose $v$ with $(e,ve)=Q(e)$.

On each pair $he,hve$ for $h\in H$ cycle these vectors and their sum in that order. This preserves $Q$, since the three values agree and the polar Gram matrix has zero diagonal blocks and equal off-diagonal blocks by invariance and exponent two. The rotation belongs to $O$ by odd order ($O$ has index two in the orthogonal group on $U$), commutes with $H$ and is inverted by $v$. It has position $7$ by the plane calculation above, acting without fixed vectors on the difference image of any nonidentity member of $H$. Apply Lemma~\ref{lem:thirdflip} with the permutation action on $H$.

For $C_4\times C_2$ and $D_8$ the current spaces are now regular for every central involution's quotient. Thus $H(u)$ is permutation. Apply Lemma~\ref{lem:liftbig} choosing a nonsquare central involution in the abelian case and the binary dihedral argument of \S\ref{sec:genquat} otherwise. An odd normalizing element fixes some central involution. Choose a regular generator of each four-space fixed by this element by averaging, which preserves augmentation. The fixed exterior labels are the empty and whole orbits, giving $Z_8$ with trivial action. Its square is $W(2\tau)$, giving genus zero by the same eta and sign-kernel argument as for $W$.
\end{proof}

\begin{lem}\label{lem:fourgap}
Freeness on the involutions of a central quotient of an image subgroup suffices here for freeness of both current spaces on that quotient.
\end{lem}
\begin{proof}
This follows directly from Proposition~\ref{prop:automatic}. For comparison, an abstract binary four-space free on all three lines of a plane but not free on the plane would have zero norm. Its two differences then have a common kernel and image, with relative matrix of order three on the top. This gives $B(1,\xi)\oplus B(1,\xi^2)$ of Theorem~\ref{thm:d8d12}. Evaluating by $\sqrt2,0$ gives $(1+\sqrt2 Z+Z^2)(1+Z^2)$ in place of $1+Z^4$. At scales two and four the reciprocal rates for the four choices are $512,256/3,1024/7,1024/17$ by the angle formula there. The preceding proof excludes the last three using only small subgroups.
\end{proof}

\subsection{A quaternion image.}
\begin{lem}\label{lem:qreg}
Let $L$ be quaternion of order eight with involution $u$. Over an algebraically closed field of characteristic two let $D$ be a regular $L$-module with invariant nondegenerate alternating pairing. There is a regular basis with Gram matrix the permutation of $u$. If an invariant quadratic refinement is prescribed the basis may consist of singular vectors.
\end{lem}
\begin{proof}
For a regular generator $d$, the element $f=\sum_g(d,gd)g$ is symmetric on inverse pairs, with identity coefficient zero and augmentation nonzero. Thus it is central and, after scaling, equals $u+\sum_{a=i,j,ij}c_a(a+a^{-1})$. Products of two parenthesized factors vanish. Changing $d$ by $1+s+sa$ multiplies $f$ by $1+(s+s^2)(a+a^{-1})$, killing the chosen coefficient. Once $f=u$, using $a=u$ preserves $f$ and adds $s+s^2$ to the quadratic value.
\end{proof}

\begin{prop}\label{prop:SQ}
The conclusion of Proposition~\ref{prop:Seight} holds also for quaternion $L$. In fact it holds on every $Q_8$ in $O$ whose central involution is at $6$.
\end{prop}
\begin{proof}
For central position $6$ the involution is free on $Y$ by the orthogonal calculation and on $U$ by the rank-four product of the four-pair and dodecad differences of \S\ref{sec:rankthree}. Thus both are regular by \S\ref{sec:free}. At position $3$ after interchange the same argument contradicts total singularity of $(1+u)Y$, since $(d,ud)\ne0$ for a regular generator.

By Lemma~\ref{lem:qreg} all such actions match on $Y,U$ over the algebraic closure up to a common relabelling. Switching $i,j$ changes the Dickson invariant by three transpositions, allowing the change on $Y$ to be special orthogonal. The changes lift independently by the connected centralizer of \S\ref{sec:acc} on the singles and repeated pairs, with kernel trivial on $S$. Thus conjugacy on $S$ suffices and permutation descends by cancellation.

For a model use both extra involutions of Theorem~\ref{thm:qpair} at once:
\[
 \langle a,b',j,\xi'\rangle=Q_8\times C_2^2,\qquad a^2=z,\qquad
 \langle z,j,\xi'\rangle=E_* .
\]
They commute by the signed construction. In every quaternion obtained by multiplying either generator by $\xi'$ the roots commute with $j$ over the pure plane $\langle j,z\rangle$, hence lie at $63$ in the table of \S\ref{sec:fourtwo} over square $16$. The permuted site basis has a regular eight-set and a regular four-set on which $\xi'$ is trivial. Every graph over the rotation plane is free on both. Multiplying the second generator also by $j$ pairs off the nontrivial rotation eigenspaces on successive reduction at $z$ and this generator, giving $d=6$ as in Proposition~\ref{prop:qfree}. Adjoining $j$ now gives the pure case of Theorem~\ref{thm:qpair}, hence by restriction $d=6$ for the original graph. So the kernel $\langle a,b',\xi'\rangle$ passes the mixed quaternion test and is signed permutation. Use the same lifted signed basis on both lattice alphabets interchanged by $j$. The three-rotation comparison gives signed permutation on the full model. Reduce at $\langle j,\xi'\rangle$. The image of $z$ at $6$ guarantees faithfulness. The centre quotient has permutation current spaces, free on each involution by the cyclic calculation at $17$. This gives the series and odd action as above.
\end{proof}

\subsection{Consequences for the group.}
\begin{proof}[Proof of Theorem~\ref{thm:bound64}]
The image and kernel bounds were proved using only small tests. For $|P|>16$ there is a point $x$ of type $A$ by Theorem~\ref{thm:purebound}. Here the pure exclusion needs only the small tests. In order thirty-two the abelian cases violate the cyclic, pure plane or elementary tests. Maximal class uses the order-sixteen exclusions and product count of \S\ref{sec:genquat}. In the other cases the centralizer argument uses plane and quaternion tests, freeness on quotient planes uses groups of order eight, and three-spaces use order sixteen. The nonsingular commutator case of Proposition~\ref{prop:extraspecial} uses only its incompatible plane characters. Thus the same divisibility by $24$ results.

Two points of type $A$ generate a forbidden plane or a dihedral group with a reflection commuting with a distinct conjugate. So $x$ is unique and central. A maximal normal abelian subgroup $D$ contains $x$ and is self-centralizing, since otherwise $C_P(D)/D$ meets the centre nontrivially. If cyclic it has order at most eight by powering, so $|P|\le8\cdot4$. Otherwise a fixed line modulo $x$ in its involutions gives a normal mixed plane. Its centralizer has order at most $8\cdot8$ by the bounds on $K,L$, or at most $4\cdot8$ if of index two.
\end{proof}

\section{A central mixed plane at order thirty-two}\label{sec:cent32}

Let $|P|=32$, $E=\langle x,t\rangle$ central of type $ABB$, with $x$ of type $A$.
Assume the tests of Theorem~\ref{thm:through16} on proper subgroups, with odd actions as there. Exclude for now $\cl{4A},\cl{4C}$. Thus $K=E$ and $|L|=8$. For the binary reduction $M$ of a grade we write $M(J)$ for its Brauer quotient. Proper restrictions are permutation, with prescribed signs upstairs. Indeed the possible roots of order four are $\cl{4B},\cl{4D}$ and those of order eight $\cl{8C},\cl{8F}$. An element of order sixteen would have involution of type $B$ and centralize $x$, contrary to the power test of \S\ref{sec:fourtwo}.

\subsection{Two quaternion models.}
\begin{lem}\label{lem:q32}
If $P$ has a central involution $t$ of type $B$ with elementary quotient, the grades are signed permutation under the above tests.
\end{lem}
\begin{proof}
On the elementary quotient the commutator form has rank two. Rank four fails Proposition~\ref{prop:extraspecial}, rank zero gives elementary rank four in $P$. The square vanishes on the radical by the central product exclusion, and is anisotropic on a complement by the rank bound. Thus $P=Q_8\times\langle s,x\rangle$ with $s,st$ of type $B$.

Match $P_0=Q_8\times\langle s\rangle$ to the model of Proposition~\ref{prop:SQ} by Theorem~\ref{thm:qpair}. At $t$, the dodecad sign of $s$ commutes with the two anticommuting Conway lifts (multiplication by $s$ preserves their square $-1$). They induce fixed-point-free permutations $p,q,pq$ on the dodecads. The trace-eight lift of $x$ commutes with both and preserves the dodecads with eight fixed letters by $E_*$.

Here are the orbit counts (\texttt{pair32.py}). Write $F$ for the all-ones word, $\Delta_p=1+p$. For fixed $p$ among $396$ choices the centralizer of order $240$ has two orbits of ten on $q$. In each, the $256$ code sign pairs modulo scalar with
\[
 \Delta_p c=\Delta_q d=\Delta_p d+\Delta_q c=F
\]
are equivalent by sign conjugation and multiplication by the dodecad sign. For an involution $u$ commuting with $p,q$ with eight fixed letters the conditions
\[
 \Delta_u r=0,\quad\Delta_p r=\Delta_u c,\quad\Delta_q r=\Delta_u d,\quad
 |\operatorname{tr}(r,u)|=8
\]
give six pairs $(r,u)$ modulo scalar, transitive under the $192$ signed elements preserving the dodecads and centralizing the projections. Thus we can match the projection $X$ of $x$ in either orbit.

Here the orbit of the ordered pair $p,q$ can be fixed first, since the pure subgroup $P_0$ has already been matched and generators may be chosen in it. The projected $T$ of $P_0$ has order eight and norm ranks three and one on $W_0$ and $(1+X)W_0$ of dimensions $24,8$. Both are free. The two subgroups $P_0/\langle t\rangle$ give sections over $T$ in the extension by $W_0$. Their difference cocycle is inner by freeness. After this adjustment both choices of the remaining lift commute with the same section modulo $t$. The remaining difference of lifts of $X$ lies by Theorem~\ref{thm:qpair} in $W_0^T\cap(1+X)W_0=(1+X)W_0^T$ by splitting. Thus conjugation removes it too.
\end{proof}

\begin{lem}\label{lem:QA32}
With the tests of Section~\ref{sec:cent32}, suppose $P$ is $Q_8\times C_2^2$ with common square $x$ of type $A$. Then $P$ is conjugate to the site model
\[
                         \langle \pi,w,j,z\rangle
\]
of Sections~\ref{sec:quatA} and \ref{sec:rk3root}. It has signed permutation grades.
\end{lem}
\begin{proof}
In the model $\pi,w$ permute sites, $j$ interchanges the two alphabets and $z$ negates simultaneously. The signed Schur basis of Theorem~\ref{thm:fourthree} still applies. The kernel on the ternary rotation is quaternion times $\langle z\rangle$, signed permutation by Theorem~\ref{thm:qpair} on the Monster side. Apply the three-rotation comparison.

Align the centres $E_*$ as in \S\ref{sec:rk3root}. For quaternion generators $g,h$, all of $g,h,gh$ can be put at Conway position $12$ at both $j,z$. Indeed the three positions in $O$ are uniformly $3$ or uniformly $5$ by \S\ref{sec:pair}. Interchange independently at each point. With the notation of Lemma~\ref{lem:tri}, the permutations satisfy $p^2=q^2=(pq)^2=\xi$. The $12\cdot4$ ordered choices are transitive under the centralizer of order $384$ in $M_{12}:2$.

Realize $x$ unsigned at $j$. Require the signs of $(c,p),(d,q),(c+pd,pq)$ to be invariant under their own permutations and each trace zero, as the squares lift $\bar x$ with positive trace. The $128$ solutions in \texttt{double32.py} have eight images modulo the two dodecad signs in $V_0^2$, one translate of
\[
              \{(\Delta_p e,\Delta_q e):e\in\mathcal G^\xi\}.
\]
Both orientations occur so the calculation applies also at $z$. The two independent coordinates of Lemma~\ref{lem:tri} remove these differences modulo $\langle j,z\rangle H$. Finally $\dim V_0^{p,q}=3$, whereas the joint fixed dimension in $W_0^{\bar z}$ at $j$ is two for each solution. Thus the four-dimensional preimage in $B_j/\langle j\rangle$ maps onto both commutator coordinates in $H^2$. The conjugating element centralizes $g^2=x$ since $g$ fixes $\langle j\rangle H$ pointwise.
\end{proof}

\subsection{Quotients by normal subgroups.}
\begin{lem}\label{lem:B32}
Under the tests in this section, for every central $t$ of type $B$ the binary $\T_t$ of each grade is permutation on $P/\langle t\rangle$.
\end{lem}
\begin{proof}
For elementary quotient use Lemma~\ref{lem:q32}. Otherwise Lemmas~\ref{lem:liftbig} and \ref{lem:central16} reduce us to $M(F)$ for normal $F$ of order four containing $t$. Indeed at order sixteen a nonelementary group with only elementary central quotients is $C_4\circ D_8$, by the radical argument of Proposition~\ref{prop:extraspecial}. If $x\in F$, use $S$ and Propositions~\ref{prop:Seight}, \ref{prop:SQ}.

Otherwise $F$ is a pure plane or cyclic of type $\cl{4D}$. In either case $M(F)$ is exterior on twelve currents of scale two by \S\ref{sec:flags} and Lemma~\ref{lem:pairfront}. On this twelve-space $N$ for $R=P/F$, the space $\T_x N$ is the first current space for $F$ modulo $\langle x,t\rangle$ on $S$, by stages. It is regular for $R/\langle xF\rangle$ by Proposition~\ref{prop:automatic}. Split off its inflation by lifting a generator and its dual to $x$-invariants. On the regular module the composite has nonzero augmentation by the norm pairing, as in Lemma~\ref{lem:liftbig}. The remaining eight-space is free on $x$. Each involution other than $xF$ has pure preimage of order eight, hence no weight-two labels. Indeed an elementary preimage would contain $x$. For a cyclic one use the $\cl{8F}$ calculation in \S\ref{sec:two}, for $C_4\times C_2$ use row $63$, and for dihedral or quaternion use the $\cl{4D}$ models of \S\S\ref{sec:diaB}, \ref{sec:quatB} with six norm directions. Thus all involutions act freely on the remainder. On every proper subgroup of $R$ the weight-two space $N$ is permutation by restriction to the preimage and passage to $F$. Its direct summand is permutation by cancellation and hence free there. Use Lemmas~\ref{lem:eightdim} and \ref{lem:fields}.
\end{proof}

\begin{lem}\label{lem:outersquare}
Let $g^2=x$, with $\langle g\rangle$ normal, and let $t$ be central of type $B$. Every element $r$ with $r^2\in t\langle g\rangle$ has outer image in $(2^2\times F_4(2)):2$ at $\bar g$ in the Baby Monster quotient at $x$.
\end{lem}
\begin{proof}
If $r$ inverts $g$ its square is $t$ or $tx$, so $r$ has type $\cl{4D}$. Apply the long orbit in \S\ref{sec:inversion} to $\langle g,r\rangle$. If $r$ commutes with $g$, these squares fail the independent root test of \S\ref{sec:pair}. Thus $r^2=tg$ up to $x$. But $\bar t$ lies in the simple factor by \S\ref{sec:inversion}, so $\bar r^2$ has nontrivial elementary component, impossible for a square in the direct product.
\end{proof}

\begin{lem}\label{lem:C32}
Suppose $t$ is central of type $B$, $x\in J\triangleleft P$, $t\notin J$, and $P/J$ is cyclic of order four or eight. Then $M(J)$ is permutation for $P/J$.
\end{lem}
\begin{proof}
If $J$ contains any central point of type $B$ of $P$, take stages through it by Lemma~\ref{lem:B32}. Henceforth exclude this and lift a generator to $r$. At index four, $r^2\in tJ$. If $J$ is cyclic or quaternion choose $\langle g\rangle$ of order four normal in $P$ by the odd number of choices. Then $r^2\in t\langle g\rangle$, by the exponent bound or because $r^2$ centralizes $g$. The same holds for $rh$, $h\in J-\langle g\rangle$. Thus both are outer by Lemma~\ref{lem:outersquare}, impossible since $h$ is outer too by $\bar h^2=\bar g$ or position $220$ of \S\ref{sec:quatA}.

Elementary $J$ gives rank four with $t$. This leaves $C_4\times C_2$ or dihedral with centre $\langle x\rangle$. In both, $M(J)$ is exterior on four currents at each of scales two and four. Use $H(u)$ in the first case and the larger orbit in \S\ref{sec:diaA} in the second. There the two-letter swap preserves the fixed exponentials for $\pi,j$ cycle by cycle. Their vacuum products are unchanged, so the determinant calculation of \S\ref{sec:turn} gives the intrinsic fields, exhausting $V$. At $t$ we get $W$ by Theorem~\ref{thm:fourthree} or Proposition~\ref{prop:dihxA}, hence both spaces are free for $t$ and therefore regular for $r$.

At index eight $J$ cannot be cyclic. Its generator would commute with $r^2$, giving independent squares $x,r^4$ since $r^4\in tJ$ and $t\notin J$, impossible by \S\ref{sec:pair}. Thus $J$ is a mixed plane and $J\langle t\rangle=E_*$. Its two four-spaces give $W$ under $r^2$ since $r^2$ centralizes $J$ and $r^4\in tJ$, giving $C_4\times C_2^2$. Thus $r$ acts by permutation after $t$. Before $t$ the action of $r^2$ is permutation by restriction, allowing Jordan sizes only $1,2,3,4,8$ for $r$. Size three survives $r^4$-Tate and so is excluded.
\end{proof}

\begin{thm}\label{thm:phi32}
In the setting of Section~\ref{sec:cent32}, suppose some central involution $t$ of type $B$ belongs to the Frattini group $\Phi(P)$. The stated tests suffice, including in the presence of an odd cyclic normalizing action.
\end{thm}
\begin{proof}
Prove permutation of $M(J)$ for normal $J$ containing $x$, in descending order of size. A central point of type $B$ in $J$ suffices by Lemma~\ref{lem:B32} and stages. Otherwise $P/J$ is nonelementary since $t$ survives in its Frattini subgroup. Induction supplies the central quotients. Lemmas~\ref{lem:liftbig}, \ref{lem:central16}, \ref{lem:C32} and the dihedral supplement of \S\ref{sec:genquat} leave only $P/J=Q_8$.

For cyclic $J$ all three order-four directions would be outer by Lemma~\ref{lem:outersquare}. Otherwise $J=\langle x,y\rangle$ with $y$ of type $B$. Take $r$ exchanging $y,xy$. It maps to order four as $tJ$ is the unique involution. Thus $r^2=t$ or $tx$ by invariance, and $(ry)^2=xr^2$. At $\langle x,t\rangle$ the fourth-root table gives positions $3,5$ with product at $6$ by $E_*$, contradicting \S\ref{sec:transverse}.

Now lift at $P$ by Lemma~\ref{lem:liftbig}. The full labels have series $Z_8$ by the central plane quotient and positive signs by divisibility of their weights by eight. The algebra $M(P)$ has one intrinsic generator at each scale eight and sixteen, by taking the two regular current spaces at a central involution of $L$. Lemma~\ref{lem:fields} thus gives trivial odd action, even if the plane changes. Apply the signed induction of \S\ref{sec:abelsyl} and Proposition~\ref{prop:induction}.
\end{proof}

\subsection{A change of reflection.}
\begin{lem}\label{lem:SD32}
Suppose $P$ in Section~\ref{sec:cent32} is the direct product of the semidihedral group of Theorem~\ref{thm:semiA} with a central involution $t$ of type $B$. Its grades are signed permutation under the stated tests.
\end{lem}
\begin{proof}
Write $vav=a^3$, $a^2=g$, $g^2=x$, $v^2=1$. In $P/\langle x\rangle=D_8\times C_2$ we must test $t,gt,g$ on $M(\langle x\rangle)$. The first gives $S$, the second a dihedral quotient with central test again given by stages through $t$. Use the dihedral supplement. For the elementary quotient at $g$, write $\bar v=\bar d\bar f$ at $\bar g$ as in \S\ref{sec:semiA}, with $\bar d$ in the elementary factor and $\bar f$ at $5$ in $F_4(2)$. Here $\bar t$ is in the simple factor and $\bar f$ has Baby Monster type $\cl{2D}$, so both lifts are involutions of type $B$. A lift of $\bar d$ centralizes the preimage of the simple factor by perfection. Thus $f=dv$ commutes with $g,t$. It commutes with $a$ modulo $x$ by uniqueness of the simple component, hence upstairs by Proposition~\ref{prop:modularA} applied to the passing plane $\langle x,f\rangle$.

Choose $t$ modulo $x$ to give $g$ position $u=3$. On both four-spaces of $H(u)$ the difference of $v$ has rank two by Proposition~\ref{prop:dihxA}. The element $d$ acts trivially by \S\ref{sec:quatA} on $\T_g\T_x$ and stages with $t$, so $f$ has those same ranks. Its product with $u$ is at $3$ or $5$ by the $\cl{4B}$ table. The pairs in \S\ref{sec:transverse} at symplectic rank two lie in $\{3,6\}^2$. For $f$ position $3$ would give Conway position $3$ (row $8$), impossible for an involution lifting at $t$. Thus $f$ gives $6$. Row $15$ gives Conway position $4$ for $f,xf$ at $t$ and by interchange at $tx$. These give the required pure planes and position $6$ excludes the rank-zero alternative of \S\ref{sec:rankthree} (\texttt{double32.py}). Hence $\langle x,t,f\rangle=E_*$.

Now $\langle a,t,f\rangle=C_8\times C_2^2$ is signed permutation by Theorem~\ref{thm:rkthreefull}. On $M(\langle g\rangle)$ the actions of $v,f$ coincide. This finishes the elementary test. Apply Lemma~\ref{lem:liftbig} on the quotient by $x$, then on $P$ using Lemma~\ref{lem:B32}.
\end{proof}

\begin{thm}\label{thm:cent32}
For the groups of Section~\ref{sec:cent32} the tests there are necessary and sufficient, including the tests with odd cyclic normalizing groups.
\end{thm}
\begin{proof}
An abelian case must have rank three by \S\ref{sec:pair} and the exponent bound. Use Theorem~\ref{thm:rkthreefull} and the rank-three odd actions of \S\ref{sec:abelsyl}. Thus by Theorem~\ref{thm:phi32} we may assume $P$ nonabelian with no central $B$ in $\Phi(P)$. Then $x\in\Phi(P)$ by normality. Split off $t$ along a maximal subgroup missing it. At exponent four, transverse and inversion groups have a central plane of squares and the dihedral product gives elementary rank four with $t$, leaving Lemma~\ref{lem:QA32}. At exponent eight Theorem~\ref{thm:semiA} and Proposition~\ref{prop:modularA} leave Lemma~\ref{lem:SD32}. Use the full labels and odd actions of Theorem~\ref{thm:phi32}.
\end{proof}

\begin{prop}\label{prop:outerorder}
In the situation of Section~\ref{sec:cent32}, let $g^2=x$ and $N=N_P(\langle g\rangle)$. On $N$ the function
\[
 \epsilon_g(r)=
 \begin{cases}
 1& |r|=8,\text{ or } |r|=4\text{ and }rgr^{-1}=g^{-1},\\
 0&\text{otherwise}
 \end{cases}
\]
is a homomorphism to $\F_2$. Every element of order eight in $N$ centralizes $g$.
\end{prop}
\begin{proof}
Take the outer character at $\bar g$ in $T=(2^2\times F_4(2)):2$ of Section~\ref{sec:diaA}. In the dihedral quotient $T/F_4(2)$ of order eight, $\bar g$ gives the central involution. The action upstairs on $\langle g\rangle$ factors through this quotient since $x$ acts trivially and $F_4(2)$ is perfect. Its kernel there is the cyclic subgroup of order four. Indeed $\bar d$ of Section~\ref{sec:inversion} inverts $g$, while an eighth root of $x$ squaring to $g$ in the Monster exists by the power map from $\cl{8C}$. Its image is a rotation of order four.

Involutions inverting $g$ give dihedral groups and are inner. Involutions centralizing $g$ project trivially to the dihedral quotient. For the independent ones this is the position-$5$ calculation in Section~\ref{sec:inversion}, applied just to the pair with $g$. In fact $\bar r,\bar g\bar r$ have Baby Monster classes $\cl{2D},\cl{2C}$ by the plane test and $(gr)^2=x$, the precise input of that calculation. For $r$ of order four commuting with $g$, the square must be $x$ by Section~\ref{sec:pair} and the exclusion of $\cl{4A},\cl{4C}$. Thus $rg$ is trivial or involutory. For $r$ of order four inverting $g$ use the quaternion case at $x$ if $r^2=x$, and otherwise the long inversion orbit as in Lemma~\ref{lem:outersquare}. Both give outer elements.

Finally, if $|r|=8$, the element $r^2$ of order four commutes with $g$ and hence $r^4=x$. Now $r^2g$ is trivial or an involution centralizing $g$. Thus $r$ has image squaring to the central involution in the dihedral quotient. This proves both assertions, since both generators of the cyclic four-group are outer.
\end{proof}

\paragraph{Coverage check at order thirty-two.}
As an independent check of the abstract cases, mark a central involution $x$ up to automorphism. Among the $51$ groups there are $76$ such markings with central involution rank two or three. The following are necessary tests only.
\begin{enumerate}
\item Require exponent at most eight and $x$ in every elementary eight. Exclude $D_{16}$ (a passing one needs $\cl{8A}$), $Q_{16}$, $C_4\circ D_8$, the modular and transverse cases over $x$, the mixed $C_4^2$ and a pure-plane $C_8\times C_2$. Every fourth power is in each central plane through $x$.
\item In the quotient by any $E=\langle x,t\rangle$, colour involutions by $O$-position at $t$. For lift squares $1,x,t,tx$ allow respectively $6,\{3,5\},3,5$. Require conjugacy invariance, and no plane containing both $3,5$ or only $6$.
\item Apply Proposition~\ref{prop:outerorder} at every root.
\end{enumerate}
After the first two tests $26$ markings remain. The character leaves $23$ on $13$ abstract groups. Two are abelian, two are quaternion times an elementary plane with the two choices of square type, and one is semidihedral times a line. The other $18$ have a central $B$ in $\Phi(P)$. In all surviving markings having such a $B$, enumerate normal $J$ of order four or eight containing $x$ and no central $B$ of $P$. A quotient with unique involution occurs only for
\[
 (J,P/J)=(D_8,C_4),\ (C_2^2,C_8),
\]
twice each counting the actual kernels in one representative per marking. This verifies the residual cases of the cyclic argument without asserting that each abstract candidate embeds. The enumeration in \texttt{mix32.py} uses the index-two extensions of \texttt{growing.py}, with both the action and the square of a lift varied. It also tests all $182$ choices of $t,F$ with $t$ central of type $B$, $F$ normal of order four containing $t$ but missing $x$, for the pure order-eight preimages required above.

\section{A central plane is necessary}\label{sec:cb}
\begin{thm}\label{thm:cb}
If $|P|>16$ and the two-subgroups through order sixteen pass, then $P$ contains a central $ABB$ plane.
\end{thm}
\begin{proof}
Suppose the unique point $x$ of type $A$ is the only central involution. The exponent is at most eight by the argument of \S\ref{sec:cent32}. Theorem~\ref{thm:bound64} gives a normal plane $\langle x,t\rangle$ unless a self-centralizing cyclic group of order eight admits its full automorphism group. But a lift of exponent five has square an even power of the generator. Multiplying by a power makes it involutory since $1+5=6$, contradicting Proposition~\ref{prop:modularA}.

For $r$ outside $C=C_P(t)$ we have $trt=xr$. If $r^4=x$ this again violates Proposition~\ref{prop:modularA}. Otherwise at order eight $\langle r,x,t\rangle$ has order thirty-two, normal by the size bound, with fourth powers $\langle r^4\rangle$ giving a second central involution. At order four with $r^2\ne x$ we have $r^2\notin\langle x,t\rangle$ by commutation, the excluded transverse case of \S\ref{sec:transverse}.

Thus every such $r$ inverts $C$ modulo $x$, so $C/\langle x\rangle$ is abelian. Squares of elements of order four in $C$ are fixed upstairs by $C$ and by $r$, hence these roots square to $x$. For $a\in C$ of order eight every such $r$ inverts $g=a^2$. Choose $r$ involutory by multiplying by $t$ if necessary. With $g$, the elements $r,rt$ generate dihedral and quaternion groups respectively, so are inner and outer at $\bar g$ by \S\S\ref{sec:diaA}, \ref{sec:quatA}. Yet $\bar t$ is inner by \S\ref{sec:inversion}. All squares now lie in $\langle x\rangle$, impossible by Proposition~\ref{prop:extraspecial}.
\end{proof}

\paragraph{Check by abstract groups.}
The independent enumeration \texttt{centralB.py} imposes no rank filter on triples of involutions. Three basis elements can all be different from $x$ while spanning a group containing $x$. At order $32$ the conditions of exponent at most eight, unique central involution $x$ and no dihedral or modular subgroup of order sixteen over $x$ leave three of the $51$ groups. Excluding the transverse case with commutator $x$ leaves both extraspecial groups. For order $64$ any maximal subgroup contains $x$ (otherwise the group splits off $x$) and, by the order-$32$ case, has between three and seven central involutions. Extending the $32$ possible abstract maximals and applying the same tests leaves one candidate with cyclic centre of order four. In all three residual groups $\Phi=\langle x\rangle$. For each noncentral $a$ with $a^2=x$ the code tests all linear characters to $\F_2$, including zero. None takes value $0$ for every involution inverting $a$ and $1$ for every fourth root of $x$ doing so, as required by Proposition~\ref{prop:extraspecial}. The respective numbers of $a$ tested are $12,20,30$.

\begin{cor}\label{cor:lastkernel}
The only remaining two-groups above order sixteen have orders $32,64$, central plane $E=\langle t,x\rangle$, and normal subgroup
\[
 K=\langle a,x\rangle,\quad a^2=t,\quad a\in\cl{4A},\quad ax\in\cl{4C}.
\]
The central involutions are precisely $E-\{1\}$ and $L=P/K$ embeds in $O$ with order four or eight. This includes the abelian groups deferred in \S\ref{sec:eightfour}.
\end{cor}
\begin{proof}
A $\cl{4A}$ or $\cl{4C}$ root squares in $E$, as otherwise it would centralize a pure plane through its square. Thus it belongs to $K$, and the same test excludes any further central involution. Without such a root use Theorem~\ref{thm:cent32} since $|K|=4$. Otherwise use the kernel bound, interchanging $t,tx$ if necessary.
\end{proof}

\section{Lifting through the last kernel}\label{sec:lastC}
Retain $a,x,t,K,L$ of Corollary~\ref{cor:lastkernel}, with the tests through sixteen. We treat orders $32,64$ together.

\begin{prop}\label{prop:lastC}
At $t$ the kernel of the projection of $P$ to $\mathrm{Co}_1$ is $\langle a\rangle$. The action of $R=P/\langle a\rangle$ on $C=\T_t(M_\Z/2)$ is permutation on each grade. Its full fixed-label series is $W$ for $|P|=32$ and $Z_8$ for $|P|=64$.
\end{prop}
\begin{proof}
At $t$ we lose $a$ but retain $X=\bar x$, proving the kernel assertion by projection to $L$. The nonsingular vector of $a$ on $Y$ is fixed, excluding position $3$ and its roots. An involution outside $E$ inverts $a$, since otherwise $a$ centralizes a pure plane through $t$. Thus no such involution is a square, excluding $17$. No fourth root of $t$ lies outside $K$. If it commuted with $a$ their product would be a forbidden involution centralizing $a$, and otherwise they would form an excluded quaternion.

By the lift table the involutions of $R$ outside $\langle X\rangle$ are exactly the lifts of $6$, including those coming from eighth roots squaring to $a^{\pm1}$. No fourth root in $L$ squares at $6$. Hence every element of order four in $R$ squares to $X$, and subgroups missing $X$ have order at most two by the exclusion of $6,6,6$.

Induct on $X\in R_0\le R$. At order four a generator with square $X$ has position $13$ in $D$ (of the $512$ lifts over $5$, only the $32$ at $13$ square to $X$), as in the $\cl{4B}$ model with independent $t$. In the plane case the other two involutions are dodecad signs as in $E_*$, by the same calculation for involutory lifts or position $122$ of \S\ref{sec:eighttwo} for eighth roots. These cases give permutation.

At higher order the test at $X$ follows from Propositions~\ref{prop:Seight}, \ref{prop:SQ}. For another central involution $y$ the group $R_0/\langle y\rangle$ has unique involution $X$, since nothing squares to $y$ and any further involution gives a forbidden plane in $L$. At $y$ we have the twelve exterior currents at scale two from the dodecad calculation. On them $X$ exchanges four pairs. By stages through $S$ and Proposition~\ref{prop:automatic} the four singles are free of rank $16/|R_0|$ for $R_0/\langle X,y\rangle$. Lift a free basis and its dual as in Lemma~\ref{lem:B32}, splitting off that entire inflated module. The remaining eight-space is free on $X$, hence free by \S\ref{sec:free}. Apply Lemma~\ref{lem:fields}.

Lemma~\ref{lem:liftbig} now leaves only a unique central involution with elementary quotient. At order eight use the dihedral supplement or the long $5,5,5$ quaternion model of \S\ref{sec:inversion}, and at sixteen apply Lemma~\ref{lem:central16}. The series follow by stages through $S$.
\end{proof}

\subsection{Doubling.}
\begin{thm}\label{thm:lastK}
With the kernel of Corollary~\ref{cor:lastkernel}, the tests through sixteen suffice also with a cyclic odd normalizing action.
\end{thm}
\begin{proof}
We apply \S\ref{sec:lifting} for $d=4$, then for $d=8$, allowing abelian groups in both steps. The quotient by $t$ is nonelementary since $X$ is a square in $R$, as otherwise every direction of $L$ would have position $6$. The hypotheses on $C$ follow from Proposition~\ref{prop:lastC}.

First $E\le\Phi(P)$. Otherwise split off $x$ along a maximal $P_0$. In $P_0$ every element of order four squares to $t$, since all squares centralize $a$, and these roots belong to $P_0\cap K$ of order four. Its centralizer in $P_0$ has a unique involution and central element of order four, so is cyclic of order at most eight. Its index is at most two. Thus $|P_0|=16$ with all elements outside the cyclic eight-group involutory. The dihedral product count forces class $\cl{8A}$, impossible with $x$ by \S\ref{sec:eighttwo}. Maximal subgroups missing $a$ therefore contain $E$ and have no $\cl{4A},\cl{4C}$. Their signed permutation bases have prescribed signs by the proofs through order sixteen and \S\ref{sec:cent32}. At $4\mid n$ only $\cl{8F}$ can require $(-1)^{n/4}$.

\lead{Proper stabilizers containing $a$.}
We need the singleton and map assertions on such subgroups. For $\langle a\rangle$ there is just one contributing cyclic type. At order eight use $K$, the cyclic $\cl{8B}$ or the dihedral case (\S\S\ref{sec:eighttwo}, \ref{sec:dihtimes}). Indeed outside $K$ we get a root of $a^{\pm1}$ or an inverting reflection, the latter giving positive singletons only in even weights by the plane through $t$. From order sixteen on these subgroups contain $K$ by the bound on subgroups of $R$ missing $X$. At order thirty-two use induction. At sixteen the preimage $H_u$ of an involution of $L$ has the following possibilities:
\[
\begin{array}{c|l|l}
u& H_u &\text{types on the singletons}\\ \hline
6 & C_8\times C_2\ (\cl{8B}),\ D_8\times C_2 & \text{positive unit}\\
5 & C_8\times C_2\ (\cl{8D}) &\text{sign lines}\\
5 & C_4^2,\ \text{inversion group} &\text{products of the two current types}
\end{array}
\]
Indeed lifts squaring to $a^{\pm1}$ or $a^{\pm1}x$ centralize $a$. Involutions invert it. Roots of $x,tx$ give the last row according to their action on $a$. Use \S\ref{sec:eighttwo}, Proposition~\ref{prop:dihxB} and \S\ref{sec:turn}. Thus the removals of \S\ref{sec:lastorbits} apply.

\lead{Zero terms.}
On any summand with $C=0$ the tensor square is permutation, and the summand itself is permutation for $4\mid n$ on $H_u$, $8\mid n$ at orders $32,64$. Indeed in order eight with $t$ a square the cyclic maximal subgroups through such a root are free by the test at $t$ and elementary maximals have prescribed signs. This covers the $\cl{8B},\cl{8D}$ and dihedral restrictions as well as $K$. The other maximals in $H_u$ missing $a$ use the signed bases through order eight. Apply the zero case of Lemma~\ref{lem:quotlift} successively after squaring to cancel signs, or directly at the stated weights. In the larger groups, maximals containing $a$ use the preceding stage and the others the sign prescription above.

For $H$ maximal containing $K$, $F_P=\T_v F_H$ by stages, with $v$ the involution of $P/H$. If $|P|=32$, $F_H=H(u)$ and both four-spaces are free for $v$ by Proposition~\ref{prop:automatic}. At $64$ the induction gives two planes on $F_H$ of scales four and eight, each an exchanged pair for $v$. Indeed $Z_8$ leaves nothing at four and only the lower product at eight.

In either case we can take the pairs homogeneous in type. For the last row of the table and at $64$, each current space has a single intrinsic type by \S\ref{sec:capfields}, whose square contributes the unit. For the $\cl{8D}$ row use the sign at the generating eighth root. In all even weights the lines are positive at $a,x$ by Theorem~\ref{thm:eighttwo}, so this grading is intrinsic and preserved by $v$. Products respect it since opposite characters have no maps between them and proper inductions disappear under $F_H$. Thus both current spaces are graded by weight and contractions, and each homogeneous summand is free. The first row needs no grading.

At every frequency only empty and double occupancies survive $v$-Tate, both of unit type. Thus the sum of the other types has zero $v$-Tate. For the remainder $D$ after removal the projection onto $F_H(D)$ preserves types by the map property, and $v$ acts trivially there. So only units occur. Since $d\mid n$ the zero terms on $H$ are permutation, and the other maximals already have prescribed signs. At $32$ any negative sign there occurs at $\cl{8F}$, absent from every $H_u$, so the prescriptions agree on intersections. At $64$ all are positive. This proves the restriction hypotheses.

By Proposition~\ref{prop:lastC} and Lemma~\ref{lem:fields}, $F_P$ is exterior with current spaces of dimension $m=8/d$ at $d,2d$, by taking exchanged pairs or regular orbits in $H(u)$. All products and contractions come from integral equivariant maps on the original grades.

For $m=2$ we need alternating planes only when $P/J=C_4$ or $Q_8$ in Lemma~\ref{lem:quotcap}. Such $J$ centralizes $a$ since its commutators there lie in $\langle t\rangle$, so has a unique involution $z=x$ or $tx$. For the cyclic quotient $P=J\times\langle a\rangle$, giving $J=C_8$ or $Q_8$. For the quaternion quotient $J=\langle g\rangle$ of order four. A lift $r$ outside the cyclic group on $aJ$ inverts $a$ and has $r^2=tg^b$. Odd $b$ gives cyclic $L$. For even $b$, $r,rg$ square into $t\langle z\rangle$ but neither squares to $t$ by Proposition~\ref{prop:lastC}. Thus in all cases $L$ is cyclic or a long $5,5,5$ plane. In the latter case the second difference pairing on both four-spaces is alternating by the long orbit calculation, hence so are the doubled planes. A cyclic generator is at $16$ since $14,16,17$ square at $3,5,6$ respectively. Thus the two opposite momentum pairs of the $\cl{8C}$ model at $140$ in \S\ref{sec:eightfour} give alternating planes on $S(L)$ by stages, independently of the lift upstairs.

Now \S\ref{sec:capfields} proves the induction assertions. Odd normalizers preserve $x$ and the distinguished square $t$, so it remains only to identify the spectra of \S\ref{sec:capodd}.

\lead{The signs at sixty-four.}
Here $d=8$. The full quotient has dimension one in each of grades $8,16$, since the lower current cannot occur twice at the same frequency and there is no frequency two. After removal in either grade, the unique indecomposable $D$ with nonzero $C$ is self-dual by the perfect invariant pairing on the grade and Krull--Schmidt. Indeed duality preserves the full quotient and the removed orbits have zero full quotient. All proper restrictions of $D$ are permutation as proved above.

Use also the vacuum pairing on $D$ in weight $n$, namely the coefficient of $\vac$ in $u_{2n-1}v$. This pairing is symmetric by skew symmetry, since higher modes have negative weight. On $C(D)$ it is the nonsingular contraction of the single current by Lemma~\ref{lem:fields}. Hence Lemma~\ref{lem:diagcap} makes both types the unit. The odd actions on both binary lines are trivial. Thus only the unsigned $Z_8$ occurs at full support, and it passes by Theorem~\ref{thm:fourranks}.

This sign restriction is essential. A single minus sign in $Z_8$ would replace one factor with eta exponents $(-1,2,-1)$ at $e,2e,4e$ by $(1,-1,0)$, where $e=8$ or $16$. The resulting index product $1/2$ gives the nontrivial character $(2/\cdot)$ on $\Gamma_0(512)$ by the eta criterion. It remains nontrivial at every multiple of that level, by taking lower right entry $3$ modulo eight coprime to the level. Thus neither mixed sign gives a finite-level Hauptmodul. The check \texttt{onesign.py} also tests the diagonal argument on the cyclic block of length three and the second quaternion syzygy. In both, invariant pairings can be nonzero on the Tate line, but symmetric ones vanish on it.

\lead{The spectra at thirty-two.}
At $d=4$ both spectra are trivial or both primitive cubic pairs. Indeed for an action fixing $L$ pointwise, take an involution at $5$ and interchange to $3$. Its four-spaces carry isomorphic centralizer actions by \S\ref{sec:thirdflip}, hence so do the doubled spaces. Otherwise we have a long $5,5,5$ plane. Its normalizer has odd part at most nine since its centralizer has order $768$. The model of Theorem~\ref{thm:qpair} realizes nine by the commuting rotation and site cycle, independent since the kernel at the plane is binary. The latter fixes both sets of full labels. Apply Sylow conjugacy on the simultaneous quotient $S(L)$.

This gives $W,W_3$, with the sign variants of \S\ref{sec:capodd}. This proves the theorem and the deferred abelian cases in \S\ref{sec:eightfour}.
\end{proof}

\section{Detection through order sixteen}\label{sec:reduction16}
\begin{thm}[Small witnesses at two]\label{thm:smallwitness}
For every $G\le\M$ the three tests of Theorem~\ref{thm:through16} suffice, without any bound on the order of the Sylow two-subgroup. They are necessary. In particular a two-subgroup of the Monster is good if and only if each of its subgroups of order at most sixteen is good.
\end{thm}
\begin{proof}
Necessity follows by restriction of the full-ring witnesses. Conversely each two-subgroup of order at most sixteen passes by the small tests. The proofs of Theorems~\ref{thm:bound64} and \ref{thm:cb} therefore give the size bound and central mixed plane for every larger two-subgroup. At each such plane the lift table and Lemma~\ref{lem:shortlift} exclude the short orbits, and Proposition~\ref{prop:automatic} supplies both free current spaces. Take a test subgroup of Proposition~\ref{prop:induction}. At odd primes use Theorem~\ref{thm:oddcriterion}. At two take the tests in increasing order of the normal two-group, then of the extension. Through sixteen the proof of Theorem~\ref{thm:through16} applies with its specified odd actions. Beyond sixteen use Theorem~\ref{thm:cent32} when the kernel is the plane, and Theorem~\ref{thm:lastK} otherwise.
\end{proof}

\subsection{Equivalent local tests.}\label{sec:classification}
\begin{thm}\label{thm:allgroups}
One obtains the same criterion on adding the following requirements for two-subgroups in a chosen Sylow group. The Sylow order is at most $64$. Each two-subgroup of order $32$ or $64$ has a central mixed plane. At every such plane $|K|,|L|\le8$, the lift table holds, and neither a short monochromatic plane nor a plane all at $6$ occurs. For every $L_0\le L$ of order four or eight with central involution $u$, the norm of $L_0/\langle u\rangle$ on either current space in $H(u)$ has rank $4/[L_0:\langle u\rangle]$.
\end{thm}
\begin{proof}
These were the consequences of the small tests just used. The norm rank counts free summands by splitting off regular modules. The current spaces are intrinsic in weights two and four, the second obtained by killing the first contractions.
\end{proof}

\subsection{Sharpness with conjugate proper restrictions.}\label{sec:sharp16}
\begin{thm}\label{thm:sharp16}
Sixteen in Theorem~\ref{thm:smallwitness} is optimal. There are two copies of
\[
                 \langle a,b\mid a^4=b^4=1,\ bab^{-1}=a^{-1}\rangle
\]
in the Monster, with identical elementwise fusion under this identification. Every proper subgroup of either is good. One whole group is good and the other fails with reciprocal rate $256/17$.
\end{thm}
\begin{proof}
We realize both orbits in \S\ref{sec:inversion}. Put $x=a^2$ of type $A$, $z=b^2$, $E=\langle x,z\rangle$. In both examples $z,xz$ have type $B$, $aE$ type $\cl{4B}$ and $bE,abE$ type $\cl{4D}$, so all three maximals pass Theorem~\ref{thm:fourtwo}. At $\bar a$ in the Baby Monster take the involutory lift $d$ of the second elementary direction, inverting $a$. Both $a,d$ centralize the preimage of $F_4(2)$ by perfection.

Take $b=df$ for $f$ over position $22$ of this factor. Then $z=f^2$ projects to $5$, giving the mixed plane. Both $\bar b,\bar a\bar b$ have trace $-5$ in dimension $4371$, giving the asserted types. At $z$, $f,d$ act by translations at the image of $a$ by \S\ref{sec:inversion}. Apply Proposition~\ref{prop:orbs}.

Alternatively take $r=\sigma$, $\pi=r^2$, $a=\pi j$ as in Proposition~\ref{prop:eighttwo}. The classes $\cl{2D},\cl{2C}$ of $\bar j,\bar a\bar j$ put $\bar j$ in the simple factor. Hence $\bar r^2=\bar a\bar j$ forces $\bar r$ outer, interchanging the two choices of $\bar d$. Set $b=dr$. It inverts $a$ with $b^2=j$ modulo $x$. Conjugation by $\bar d$ exchanges $\bar b,\bar a\bar b$, so both cosets give the same class sets. Neither can contain a $\cl{4A}$ since its commutator $x$ with $a$ is outside $Q_z$.

At $j$, $a$ has image $u$ at $3$ and $d$ acts trivially on $H(u)$ by stages at $x,a,j$ and \S\ref{sec:quatA}. Thus $b$ acts as $r$, freely on both four-spaces by $W$ for $\langle r,j\rangle$. Two all-$\cl{4C}$ cosets would give positions $2,2$, impossible since all twenty such pairs at $u$ have trivial linear part (\texttt{witness16.py}). Thus both are $\cl{4D}$. Freeness excludes the short orbit, so apply Theorem~\ref{thm:inversionD}.
\end{proof}

\begin{cor}\label{cor:locallysame}
The two marked embeddings in Theorem~\ref{thm:sharp16} restrict to conjugate embeddings on \emph{each proper subgroup}. Thus for every form in the theorem even the integral graded algebras with any proper subgroup action are pairwise isomorphic, with the prescribed generator identifications. Yet the binary representations of the full group are already nonisomorphic in weight two. In particular the difference of the two weight-two classes is a nontorsion element of the common kernel of all proper restrictions in the integral split ring.
\end{cor}
\begin{proof}
Align $s=xz$. In $C_\M(s)$ the positions of $a,b,ab$ are $48,47,47$ respectively, since all three images in $O$ are at $5$ by \S\ref{sec:inversion}. Each class separately gives a marked conjugator for the corresponding maximal generated with $s$. At weight two take successive Tate operations at $z,x,a,b$. The first pair leaves $S_2$ of dimension $36$, then position $3$ gives a four-space. On it $b$ acts trivially in the short case and freely in the long case. The final dimensions $4,0$ distinguish the classes by an additive integer-valued function.
\end{proof}
\parttop{XII}{The obstruction list}{The obstruction list and its least modulus}{We count the minimal failures up to conjugacy, then restore the prime labels needed when coefficients change. Finally we recover the answer from a single graded piece and prove the modulus bound is optimal.}

\section{The sharp bound for all subgroups}\label{sec:sharp280}

An obstruction coming from such a large group as the Monster might conceivably need a large configuration of elements. In fact the following two absolute bounds work simultaneously. We use the word \emph{minimal} for a failure all of whose proper subgroups pass.

\begin{thm}[Sharp detection]\label{thm:sharp280}
A Monster subgroup satisfies the integral conjecture if and only if it does so on each subgroup $H$ of the following description:
\begin{enumerate}
\item $H$ has a normal Sylow subgroup with cyclic quotient, or is a prime-power group.
\item $H$ can be generated by at most three elements.
\item $|H|\le280$.
\end{enumerate}
All minimal failures have this description. Neither numerical bound can be decreased, even upon dropping the other conditions. The largest minimal failures are precisely the groups generated by a $\cl{5B}$ element and a normalizer element of order $56$. They are isomorphic to $C_5\rtimes C_{56}$ with action of image order four.
\end{thm}

\begin{proof}
Goodness passes to subgroups by the full-ring witnesses. By Theorems~\ref{thm:smallwitness}, \ref{thm:through16} and \ref{thm:oddcriterion}, a minimal failure is already a prime-power group or an extension of one by one normalizing element of coprime order. In the latter case the tests give the following upper bounds on the \emph{whole} order:
\[
\begin{array}{c|ccccc}
\text{normal Sylow group}&C_p\ (p\text{ odd})&C_9&C_3^2&C_2^2&Q_8\\\hline
\max |H| &280&90&72&36&24
\end{array}
\]
Indeed the columns are respectively Proposition~\ref{prop:linecount}, Theorems~\ref{thm:v9} and~\ref{thm:plane6}, and the centralizing tests of Theorems~\ref{thm:cross} and~\ref{thm:acc}. Each needs at most two generators for the Sylow group and one for the complement.

For prime powers use Theorem~\ref{thm:allcyc} in the cyclic case and Theorem~\ref{thm:oddrestriction} at $p\ge5$ in the noncyclic case. There one already fails on an elementary plane and $p\le13$ by the Monster order. At three Proposition~\ref{prop:four27} gives $27$. At two the bound is $16$, so by Frattini reduction four generators could be needed only for an elementary four-space. If all its planes pass there is at most one A point, leaving a pure three-space. Theorem~\ref{thm:elementary} excludes it and also exhibits a bad three-space with all planes good. Thus three generators are best possible.

The unique entry of order $280$ in Proposition~\ref{prop:linecount} comes from the whole set of order-$56$ columns at $\cl{5B}$. One can see the extremal mechanism directly.
Only $\cl{5B}$ with $m=56$ can attain equality: the other normalizers at five and seven have no required order. The four positions $157$--$160$ in the table of $5^{1+6}{:}2.J_2.4$ give classes $\cl{56B},\cl{56C}$ with seventh power $\cl{8F}$. The linear character of order four has values $-i,i,i,-i$ in order, so the multiplier has order four as in Corollary~\ref{cor:normal}. The cyclic complement passes. On the six-space the seventh part needs all six dimensions, so the faithful action has a single orbit of primitive fifty-sixth roots. Relative to one eigenvalue as generator their exponents are
\[
                       1,\ 5,\ 25,\ 13,\ 9,\ 45\pmod {56}.
\]
The missing $29$ proves failure of evenness. For $h^7$ the exponents modulo eight are $1,5$ three times each, giving evenness. For $h^2$ the multiplier is square. These checks persist on all further powers of the two elements.
This also checks the power test at this endpoint independently of column splitting.
\end{proof}

\section{Counting the minimal failures}\label{sec:counting}
We give counts up to Monster conjugacy. The group is always counted without a chosen generator or a marked flag.

\begin{thm}\label{thm:99}
Exactly $99$ classes of minimal failures have order divisible by an odd prime. They are distributed as follows:
\[
\begin{array}{l|r}
\text{description}&\text{classes}\\\hline
\text{three-groups}&12\\
\text{five-groups}&8\\
\text{seven-groups}&5\\
\text{eleven-groups}&1\\
\text{thirteen-groups}&2\\
\text{nonabelian, normal odd prime line, cyclic coprime quotient}&58\\
\text{reversed cyclic nine with cyclic coprime quotient}&3\\
\text{normal elementary nine with cyclic coprime quotient}&6\\
\text{mixed four-group times an odd cyclic group}&3\\
\text{quaternions times a three-group of order three}&1
\end{array}
\]
In particular the obstruction of largest order in Theorem~\ref{thm:sharp280} forms a single conjugacy class.
\end{thm}
\begin{proof}
At three use Proposition~\ref{prop:four27}. For the larger primes the only cyclic minimal failure is $\cl{25A}$ and every noncyclic group of prime-power order contains a plane. Every such plane is minimal by Theorem~\ref{thm:oddrestriction}, so Lemma~\ref{lem:markedplanes} counts them all.

For mixed orders use the five columns in the proof of Theorem~\ref{thm:sharp280}. Proposition~\ref{prop:linecount}, Corollary~\ref{cor:three9} and Theorem~\ref{thm:plane6} leave the two columns at two. For $ABB$ fix one $B$ point $j$. The product $xh$ of the A point with an odd generator is at position $83,163,263$ of $C_\M(j)$, respectively, by projecting to Conway positions $20,41,70$ with two-part at position $6$ upstairs. Each column is unique, so each order gives one class.

For $ACC$ put $t=g^2=v^2$, with $g,v$ of types $A,C$ at order four. The ordered anisotropic pair in \S\ref{sec:acc} is unique up to $O$ by Witt extension with a component adjustment on the complement. The adjustments there give conjugacy upstairs. The odd action that fails has three nontrivial pairs in $\Pi^\perp$. In $O^-_6(2)$ this is one conjugacy class by the hermitian description. Its centralizer $U_3(2)$ lies in $\Omega^-_6(2)$, as is also checked below. Inversion by simultaneous conjugation on three anisotropic planes has odd Dickson invariant. The two classes in $\Omega^-_6(2)$ therefore give one class of cyclic groups and the lift is unique by coprime conjugacy.

As a check, the normalizer orders for these last four answers are
\[
             79626240,\quad153600,\quad5184,\quad82944.
\]
For the first three multiply $|C_{C_\M(j)}(xh)|$ by twice the number of generators. For the last fix $t$ and take $vh$ at position $99$ in its centralizer. There are $16$ choices of $g$. Indeed in $Y^h=\Pi$ there are two other directions, each with four lifts through $U^h$ and two central signs. This uses the three moved singles and three moved pairs in \S\ref{sec:acc}. Every lift gives a quaternion group by the squares test and is fixed by $h$ since its order is odd. Conversely the subgroup has four choices for $v$, two for $h$ and two for $g$, so these factors cancel. The order is the table entry $|C_{C_\M(t)}(vh)|$. For the orientation count generate the isometries of three anisotropic planes by all $36$ nonsingular symmetries. Among the $51840$ matrices exactly $80$ have order three and no nonzero fixed vector. Exactly $648$ commute with one of these, all in the even component, and $648$ invert it, all odd (\texttt{mixmass.py}).
\end{proof}

\subsection{Anisotropic planes.}

\begin{prop}\label{prop:AAA}
There are exactly two conjugacy classes of $AAA$ quaternion groups with central square of type $\cl{2B}$.
\end{prop}
\begin{proof}
Fix the central square. Such groups are exactly the inverse images in the extraspecial group of anisotropic planes in $W_0$. The nonsingular points correspond to the $8386560$ norm-six lines in the Leech lattice with stabilizer $\mathrm{Co}_3$ in $\mathrm{Co}_1$ \cite{CS}. Distinct lines can have absolute inner product $0$ through $4$, by the minimum. Their multiplicities about one line are
\[
         2646150,\quad3934656,\quad1536975,\quad257600,\quad11178.
\]
Indeed the shell is a spherical eleven-design (\href{https://www.unige.ch/~laharpe/articles/10HaPaVe2006.pdf\#page=16}{de la Harpe--Pache--Venkov, p.~16}). Thus the five even moments of orders $2i$, $0\le i\le4$, after removing the given line, are
\[
        8386560\cdot36^i\prod_{j=0}^{i-1}\frac{2j+1}{24+2j}-36^i .
\]
The action has rank seven. One check is to sum $|C_{\mathrm{Co}_1}(s)|(\sum_{r\to s}1/|C_{\mathrm{Co}_3}(r)|)^2$ over the class fusion, the norm of the permutation character. Now $2646150$ does not divide $495766656000$, so inner product zero must split. The rank is exhausted. See \texttt{anisotropic.py}.

An anisotropic plane requires odd inner product. If its absolute value is three then the signed difference of the norm-six representatives is a norm-six representative of the third point. Every pair then has absolute inner product three. Hence no change of ordered basis identifies the two orbits at one and three. Both give minimal failures by Theorem~\ref{thm:recover} and the cyclic tests for their proper subgroups.
\end{proof}

\subsection{The quaternion count and a quadratic invariant.}
\begin{prop}\label{prop:fourquat}
The minimal quaternion failures with nontrivial plane projection consist of two $CCC$ classes and four $DDD$ classes.
\end{prop}
\begin{proof}
Fix the central square $t$ and work on $W=W_0$ with polar form $(\, ,\,)$. The action of $C_\M(t)/\langle t\rangle$ on $Q_t$ identifies it with the full preimage of $\mathrm{Co}_1$ in $\Aut Q_t$, since the kernel over $W$ consists of the inner automorphisms by nonsingularity. Thus a marked quaternion group is specified by commuting involutory lifts $a,b$ of $g,h$ with the three prescribed types. Write
\[
    A=1+g,\quad B=1+h,\quad D=\ker A\cap\ker B,\quad F=ABW,
    \qquad d=\dim D,\quad e=\dim F.
\]
The two spaces are independent of the ordering of the three directions. The lengths $s$ below count second images for a fixed first image. The last column counts orbits on lifts after dividing out inner conjugation, under the joint Conway centralizer.
\[
\begin{array}{c|r|cc|l}
 &s&d&e&\text{orbit lengths}\\\hline
 CCC&270&12&0&7680\\
 CCC&12600&12&2&768\\
 DDD&2&12&0&2016,2080\\
 DDD&8190&8&4&6,10
\end{array}
\]
In particular changes of basis can identify no entries, since they must preserve $d,e$ and the orbit length. The other $DDD$ orbit passes by Proposition~\ref{prop:qfree}.

\lead{An intrinsic distinction in $DDD$.}
Each of $A,B,1+gh$ has equal kernel and image, totally singular of dimension twelve. We claim that lifts modulo inner conjugation correspond to the quadratic refinements of a nonsingular alternating form on $D/F$.

For $u=Ax$ put $s_a(u)=a(\hat x)\hat x^{-1}$, over $u$ in $Q_t$, using any lift $\hat x$ of $x$. Indeed $a$ fixes the preimage of $AW$ pointwise, since $a$ sends this difference to its inverse and $u$ is singular. Hence $s_a$ is well defined. Its polar exponent is
\[
        s_a(u+v)=s_a(u)s_a(v)t^{b_A(u,v)},\qquad
        b_A(Ax,v)=(x,v)\quad(v\in AW).
\]
On $D$ compare the two sections by $t^{q(u)}=s_a(u)s_b(u)$. They agree on $F$. At $ABx$ the two double differences agree by commutativity of $a,b$ and $(Ax,Bx)=0$, the latter by singularity of $(A+B+AB)x$. Both polar forms kill $F$ on $D$, by self-adjointness. So $q$ descends.

In fact $A,B$ and $1+gh$ each map $F^\perp$ onto $D$ with kernel of dimension twelve. For $A$ use $F^\perp=\ker AB$ and $12-e=d$. Moreover
\[
                A^{-1}(F)=\ker A+BW=AW+BW=D^\perp ,
\]
since $F=ABW$. The same identities hold for the other two
differences by symmetry. Each therefore gives an isomorphism
$F^\perp/D^\perp\longrightarrow D/F$. The source is the dual of
the target by the polar form on $W$. The inverses of the induced
maps $A',B'$ give the two polar forms under this duality. Their sum is nonsingular since
\[
             A'^{-1}+B'^{-1}=A'^{-1}(A'+B')B'^{-1}
\]
and $A'+B'$ comes from $1+gh$.

Start with any pair, which exists by Proposition~\ref{prop:qfree}. For $a$ the ambiguity in an involutory lift is an inner factor in $\ker A=AW$, all achieved by conjugation. Fix $a$. Conjugate $b$ by $w\in W$ in the same way. Commutativity requires $ABw=0$, and one can further change $w$ by $\ker A+\ker B=D^\perp$. This gives precisely $F^\perp/D^\perp$ acting by addition of $(w,-)$ to $q$, proving the claim.

There is also a direct check that the quadratic type is independent
of the generators. Interchanging them leaves the form unchanged.
For the other elementary change write $q_{a,b}$ for the form above.
If $w\in F^\perp$ then $Aw,Bw\in D$, and $a$ fixes every lift of
$Bw$. Consequently
\[
 s_{ab}((A+B)w)=s_a(Aw)s_b(Bw),\qquad
 q_{a,ab}((A+B)w)=q_{a,b}(Bw),
\]
since $b_A(Aw,Bw)=(w,Bw)=0$. This is an isometry on $D/F$ since
both maps from the dual space are invertible. The check
\texttt{arfdual.py} computes the two quotient dimensions and tests
both changes on the refinements starting from actual lifts.

To verify transitivity within each type, act on $D/F$ by the joint generators below. Start with the strictly upper triangle of the polar matrix as quadratic polynomial and add every linear functional. Closing under substitution gives orbits of sizes $2016,2080$ and $6,10$ respectively (\texttt{liftforms.py}). Each size is also the number of zeros of each refinement in that orbit. Thus the orbits remain distinct even for the full stabilizer. The distinction is the Arf invariant.

\lead{Counting $CCC$ by a lower bound.}
Use a triangular presentation $R$ of the square form on $W$ with the polar entries above the diagonal. The product in $Q_t$ has central term $x^tRy$. A lift $[g,l]$ of $g$ adds $f_g(x)+l(x)$ to the central coordinate, where $f_g$ has zero linear part and polar matrix $g^tRg+R$. Solve $a^2=b^2=(ab)^2=1$ on a basis for the two linear parts, dividing out the changes $(lA,lB)$ from inner conjugation. This gives $16,14$ parameters respectively. Require in each direction that the lift's character on $\ker A$ represent a nonsingular vector of $\ker A/AW$. Indeed the $ABB$ lift commutes with the preimage of $\ker A$ and a change by a vector there changes the square by its norm. Close the surviving pairs under the joint generators by conjugation with zero linear part. The two orbit lengths in the table already exhaust the product coefficient, since the inner orbit size is $2^{24-d}$ and the first lift has $120\cdot256$ choices:
\[
        (270\cdot7680+12600\cdot768)\,\frac{2^{12}}{120\cdot256}
                    =1566720.
\]

\lead{Reproduction.}
Use the six Leech isometries of \texttt{qplanes.py} reduced modulo two. For involutions, rank eight of the difference identifies position $2$ and rank twelve with singular image identifies $3$. For words $w$ with $gwgw^{-1}$ of odd order $k$, use $(gwgw^{-1})^{(k+1)/2}w$ to centralize $g$. Take involutory powers and check the three positions. Close the second image under the resulting generators. The projected counts are exact since the distinct $d,e$ and the lengths (including $41600$ for $d=6$) exhaust the ordinary Conway product coefficients $12870,49792$. For the joint generators follow a path to a visited vertex, take an edge and return by the inverse chosen path. Only lower bounds from these words were needed. See \texttt{pairbasis.py} and the direct verification of both columns of lifts in \texttt{pairfiber.py}.
\end{proof}

\subsection{Three minimal obstructions of order sixteen.}\label{sec:shortcount}

\begin{prop}\label{prop:inversion3}
Exactly three conjugacy classes of minimal failures occur at order sixteen. All have the inversion presentation of Section~\ref{sec:inversion}. In two of them the derived group has type $B$, in one it has type $A$.
\end{prop}

\begin{proof}
First reduce to the case to be counted. In the abelian case Theorem~\ref{thm:abelsyl} leaves no minimal failure of order sixteen, since a four-space has a bad proper subgroup. Use the nonabelian list in Theorem~\ref{thm:through16}. The exclusions of $C_4\circ D_8$ and $Q_{16}$ use only proper tests: respectively the incompatible involution characters in Proposition~\ref{prop:extraspecial} and the alternating form of odd dimension in Section~\ref{sec:genquat}, together with Theorem~\ref{thm:semiA}. The modular group at type $A$ has a bad plane, and at type $B$ the pure case suffices by conjugacy of its two noncentral involutions. The argument excluding case I in Theorem~\ref{thm:purebound} likewise uses only proper tests. For every remaining entry other than the inversion presentation the proper tests suffice by the results invoked in Theorem~\ref{thm:through16}.

Use Theorems~\ref{thm:turn} and~\ref{thm:inversionD}. Thus we have to count exactly the short case of the latter, with $E$ mixed and $s=tz$ of type $B$. This $s$ is intrinsic: it is the product of the two distinct nonidentity squares. The quotient by $s$ is quaternion, with central point represented by the type $A$ involution $x\in E$. At $s$ the three directions of the projection have position $5$ in $O$, each lifting to position $13$ in $D=C_{\mathrm{Co}_1}(X)$ with $X=\bar x$, and to position $11$ of $\mathrm{Co}_1$. We count twice over the short pair, first in $D$ and then in the central quotient of $C_\M(s)$.

\lead{First choose the images in $D$.}
Fix an ordered short pair $u,v$ in $O$. Its stabilizer has order $46080/12=3840$ and all six changes of basis occur. For each direction there are $32$ lifts to $D$ squaring to $X$, by position $13$ of $D$. In all $1024$ pairs $(g,h)$ so obtained the product squares to $X$ too. The marked stabilizer upstairs has two orbits of lengths $384,640$, distinguished by $\dim W_0^{g,h}=5,7$ respectively. Thus they stay distinct on forgetting the marking.

\lead{A four-dimensional form reads the square.}
Use $a=[g,l]$ as in Proposition~\ref{prop:fourquat} at $s$. Write $N=1+g$. Require $a^2$ to fix the preimage in $Q_s$ of $\ker N^2=W_0^X$. This is exactly the mixed condition at $X$, by comparison with the $ABB$ lift. It implies $a^4=1$ since differences under $a^2$ lie above the totally singular $N^2W_0$. Let $\chi_a$ be the sign exponent of $a$ over $\ker N$. Then
\[
            q+\chi_a\quad\text{descends to}\quad
            \ker N/N\ker N^2 ,
\]
where $q$ is the square form. Indeed for $w\in\ker N^2$ the lift of $Nw$ given by $a(\hat w)\hat w^{-1}$ is inverted by $a$, so the two exponents agree there. This subspace equals $\im N\cap\ker N$, the radical. Its dimension is $16-10=6$ by the two ranks $14,8$ of $N,N^2$. Thus we have a nonsingular four-space.

Every linear change on that four-space occurs, since it extends to $W_0$ vanishing on $N\ker N^2$. Changes vanishing on $\ker N$ are inner conjugations. Thus the six minus and ten plus refinements each account for $2^{14}$ lifts per refinement. The two class sizes over $g$ in \texttt{2\^{}24.Co1}, positions $39,40$, are exactly $98304,163840$ by \cite{CT}, using $|C_{\mathrm{Co}_1}(g)|=737280$. Since the type is invariant, positions $47,48$ upstairs identify the squares as $sx,x$ for minus and plus respectively. Record them as bits $0,1$.

\lead{Apply the rule in three directions.}
Solve $a^2=b^2=(ab)^2$ and the mixed condition above for $a=[g,l], b=[h,m]$. Divide out inner conjugations. The counts for each placement of the three bits are
\[
\begin{array}{r|r|r|rrrr}
 \text{length in }D&\dim W_0^{g,h}&\text{parameters}&000&001&011&111\\\hline
384&5&4&1&0&5&0\\
640&7&6&28&8&4&0
\end{array}
\]
Each nonempty mixed entry is one orbit. Constant bits give $Q_8\times C_2$. Otherwise the exceptional square equals the commutator, the product of the three squares. This is the inversion presentation, and the maximals are all $C_4\times C_2$ on $ABB$ with roots of types $\cl{4B},\cl{4D}$. They pass. Forgetting the ordering therefore gives three classes as asserted.

\lead{Finite checks.}
At $X$ generate the kernel of size $512$ from the orbit of length $270$. Find an involution in $O$ with $32$ of its lifts squaring to $X$, identifying position $5$ by fusion. Close its orbit of length $3780$. Of the $72$ commuting partners with product in this orbit, take one from the length-$12$ orbit. Check interchange and addition by words, then close on the $32^2$ lifted pairs. In the last stage each linear system in $48$ unknowns has dimension $23$, with translation ranks $19,17$. Act as in Proposition~\ref{prop:fourquat} on the resulting $16,64$ points. In the second row each triple of refinements occurs four times, so act on the lifts themselves. Lower bounds suffice since both rows are distinguished by fixed dimension and each mixed column is filled. See \texttt{markedfour.py} and, for direct conjugacy without the quadratic test, \texttt{invfiber.py}.

As a check, with $s$ fixed the number of marked pairs in a mixed entry of size $r$ and first length $s_0$, including the three placements, is
\[
  [\mathrm{Co}_1:D]\,3780\cdot12\cdot s_0\,2^{24-\dim W_0^{g,h}}\,3r .
\]
There are $24$ markings of the quaternion quotient. The three normalizer orders are consequently $524288,786432,1572864$ in reading order.
\end{proof}

\begin{thm}[The obstruction list]\label{thm:118}
There are exactly $118$ Monster conjugacy classes of minimal failures. Thus the integral conjecture on any Monster subgroup is equivalent to avoiding the conjugates of the $118$ groups. No entry can be omitted.
\end{thm}
\begin{proof}
Add to Theorem~\ref{thm:99} the following list at two:
\[
\begin{array}{l|r}
\text{group}&\text{classes}\\\hline
 C_2^2&4\\
 C_8&1\\
 C_4\times C_2&1\\
 C_2^3&1\\
 D_8&1\\
 Q_8&8\\
 \text{inversion group of order sixteen}&3
\end{array}
\]
The first two rows are Theorems~\ref{thm:v4} and~\ref{thm:allcyc}. The third is position $40$ at the complementary type $B$ involution in Theorem~\ref{thm:fourtwo}, a single marked class, and the fourth is Proposition~\ref{prop:one8}. The dihedral row follows from Theorems~\ref{thm:diaA} and~\ref{thm:diaB}. The quaternion row is the sum of Propositions~\ref{prop:AAA} and~\ref{prop:fourquat}, using the positive cases of Theorem~\ref{thm:through16}. Proposition~\ref{prop:inversion3} supplies the last entry. Theorem~\ref{thm:smallwitness} excludes any further two-group and the full-ring obstructions give inheritance. Finally each entry passes all other tests of avoidance by minimality and nonconjugacy.
\end{proof}
\subsection{A group attaining the bound.}

\begin{thm}\label{thm:sixtyfour}
The maximum order of a good two-subgroup is $64$. It is attained by $Q_8\times D_8$. More precisely, let
\[
       H=\langle\pi,w,j,z\rangle\simeq Q_8\times C_2^2
\]
be the model of Lemma~\ref{lem:QA32}, with $\pi^2=w^2=x$. For a suitable $t\in\{j,jx\}$ there are precisely sixteen overgroups obtained by adjoining to $H$ a fourth root of $t$ in $Q_t$ whose cyclic subgroup is normal in the overgroup. All sixteen are good.
\end{thm}
\begin{proof}
The upper bound is Theorem~\ref{thm:bound64}. Put $s=z$. The centre $\langle x,j,s\rangle$ of $H$ is $E_*$. With $E=\langle x,t\rangle$, choose $t$ so that $\pi$ has image at $5$ in $O$. This is possible by interchange. The images of $w,\pi w$ are also at $5$, by the product table in \S\ref{sec:transverse} since all three square to $x$. In the Conway group at $t$ these are at position $11$. Their lattice lifts have absolute trace four and square of trace eight, by the exterior and traceless symmetric squares.

\lead{The fixed vectors.}
Write $S,X$ for the Conway images of $s,x$ and $W_0=Q_t/\langle t\rangle$. The first image is a dodecad sign and the second can be taken unsigned, with four pairs on each half, by the $r=4$ calculation in \S\ref{sec:rankthree}. In detail the sixteen possible signs of the trace-eight lift are the differences under $X$ of code signs. As the lifts of $\pi,w$ have nonzero trace, they cannot exchange the dodecads. In the notation of Lemma~\ref{lem:QA32} their permutations $p,r$ satisfy $p^2=r^2=(pr)^2=X$. For the three signs $c,d,c+pd$, require invariance under the respective permutations and absolute trace four. Here the trace is the sum of the signs at the fixed letters. For each of the $48$ ordered pairs the $128$ solutions all give
\[
       \dim W_0^H=5,\qquad \#\{v\in W_0^H:q(v)=1\}=16 .
\]
To reproduce this calculation use the same code basis as in \S\ref{sec:rk3root}, take the joint kernel of $1+S,1+(c,p),1+(d,r)$ on the binary Leech space, and evaluate half the squared norm modulo two. With the trace-zero condition of Lemma~\ref{lem:QA32} one gets instead dimension two and no nonsingular vector (\texttt{top64.py}).

Lift a nonsingular $v$ to $a\in Q_t$. Thus $a^2=t$ and $[a,H]\le\langle t\rangle$. As $H\cap Q_t=\langle t\rangle$, the two lifts give the same overgroup $P$, of order $64$, and $P\cap Q_t=\langle a\rangle$. This proves the count, including the converse by normality.

On $W_0^X$ the kernel of $1+S$ has dimension eight by \S\ref{sec:rankthree}, half the dimension. Thus $v=(1+S)y$ for some $y$ fixed by $X$. A lift of $y$ in $Q_t$ centralizes $x$ since $x,xt$ have different classes, and conjugates $s$ to $as$ up to $t$. Consequently $as$ is involutory, $s$ inverts $a$, and
\[
             \langle E,as\rangle\sim\langle E,s\rangle=E_*.
\]
Multiply each of $\pi,w$ by $s$ if necessary to make it commute with $a$. Their squares and commutator remain $x$. They give a quaternion factor commuting with $\langle a,s\rangle$, and the two factors intersect trivially since their central involutions differ.

\lead{Avoiding the obstructions.}
Use the two-group list of Theorem~\ref{thm:118}. The exponent is four. Every elementary subgroup lies in one of the two displayed three-spaces, by projection onto $D_8$. A dihedral subgroup of order eight has common square $t$, since involutions project centrally in $Q_8$. A quaternion subgroup has common square $x$, since a nontrivial map on its centre into $D_8$ would be injective. All these groups pass.

The roots of $t$ lie in $K=\langle a,x\rangle$ and have types $\cl{4A},\cl{4C}$ there. Indeed $a$ has position $5$ in $C_\M(t)$ and $ax$ position $8$. The only involutions commuting with $a$ lie in $E$. The roots of $x$ have type $\cl{4B}$. A root of $tx$ has the same Conway image at $t$ as an element of $H$ squaring to $x$, by projection onto the two factors. It therefore has type $\cl{4D}$ by Theorem~\ref{thm:fourtwo}, since positions $11,12$ exclude $\cl{4C}$. This excludes the remaining obstruction of order eight.

An inversion subgroup has square subgroup $E$. A root of $t$ puts it under Theorem~\ref{thm:turn}. Otherwise it meets $K$ in just $E$ and its image modulo $K$ is a plane. The preimage of this plane in $H$ has order sixteen, since $H\cap K=E$. In all three directions the projection to the quaternion factor is noncentral since the squares are $x,tx$. Multiplication by $K$ does not change this. Thus every lift of those directions in $H$ squares to $x$. This preimage is $Q_8\times C_2$ and passes by Theorem~\ref{thm:qpair}. But $K$ acts trivially on the simultaneous quotient at $E$, so a short plane obstructing the inversion subgroup would obstruct this preimage as well by Proposition~\ref{prop:orbs}.
\end{proof}

\subsection{Counting the two configurations at the bound.}

\begin{prop}\label{prop:qmass}
Among the good subgroups $P\simeq Q_8\times D_8$ there are
$|\M|/6144$ for which the central involution of the quaternion factor
has type $A$, and $|\M|/6144$ for which it has type $B$.
These are counts of subgroups.
\end{prop}
\begin{proof}
Denote the two central involutions by $b,t$ in factor order.
They are intrinsic. The commutator of any quaternion subgroup of
order eight is $b$, since the homomorphism to $D_8$ kills its centre.
The commutator of any dihedral subgroup of order eight is $t$, by
projection of its involutory generators. There are exactly two
elementary eights, obtained by adjoining to $E=\langle b,t\rangle$
one or other reflection line modulo $t$. Their centralizers in $P$
are $H\simeq Q_8\times C_2^2$, with centre the indicated eight.
Every quaternion subgroup lies in one of these centralizers, since
its dihedral projection has exponent at most two.

In a good $P$ either eight can be identified with $E_*$. The unique
point $x$ of type $A$ is central. The kernel $K$ at $E$ has order
eight by Theorem~\ref{thm:bound64}. The normal cyclic subgroup
of order four in it has a generator $a$ of type $\cl{4A}$. An element
noncentral in both factors has commutators generating $E$, so cannot
generate this cyclic subgroup. A quaternion generator times a central
element would commute with an involution outside $E$. This is
impossible for $a$, by row $63$ of Theorem~\ref{thm:fourtwo} applied
to $a$ and that involution. Thus $a$ projects to a rotation in
$D_8$ and $a^2=t$, so $x=b$ or $bt$. Also $a\in Q_t$ by its class at
the square. We count over one fixed $E_*$, starting with $H$.

\lead{When $b=x$.}
For each of the $24$ ordered pairs $j,z$ independent modulo
$\langle x\rangle$, count ordered quaternion generators $g,h$ for
which $g,h,gh$ all project at both points to Conway position $12$.
By Lemma~\ref{lem:QA32} the number is
\[
                      48\cdot8^2\cdot8^2=196608.
\]
Here is the lift count. Align permutation coordinates at $j,z$ as
in Proposition~\ref{prop:squarefiber}. There are $48$ ordered pairs
of permutations, all attained by conjugation. For each pair the
eight possible pairs of sign classes at each projection are filled
independently by the two translation spaces of Lemma~\ref{lem:tri}.
The joint kernel has order eight. For each generator the four
multiples by $\langle j,z\rangle$ remain admissible since the sign
sets are closed under adding either dodecad. The last two changes,
one bit per generator, are obtained simultaneously by the final
commutator calculation of Lemma~\ref{lem:QA32}. Start with the site
model there. Conversely any such pair in an $H$ with centre $E_*$
has these restrictions by the square and trace test.

There are $6\cdot8^2$ ordered bases with lifts modulo $E_*$ per
group. Each pair of generators admits six markings, since in
each nonzero coset modulo $\langle x\rangle$ just one point gives
position $12$, simultaneously for all three directions by the
product test in \S\ref{sec:pair}. Thus there are $2048$ choices of
$H$. Each passes by Theorems~\ref{thm:118} and~\ref{thm:quatA},
since its only nonidentity square is $x$.

\lead{When $b\ne x$.}
Fix one of the six choices of $b$, and take $s\in E_*-\langle b,x\rangle$.
At $b$ let $S$ be the dodecad sign of $s$, $X$ the unsigned
permutation lifting the image of $x$, and $W=W_0^{S,X}$.
Here $W$ has dimension eight and the square form restricts to a
nonzero linear functional. The image of $C_\M(E_*)$ in
$\mathrm{Co}_1$ is the full signed centralizer of $S,X$. Indeed
its order before projection is $2^{22}\cdot3$ by
\S\ref{sec:rankthree}. In $Q_b$ the lifts of $W$ commute with $x$
since $x,bx$ have different types. Commuting also with $s$ imposes
the square functional by \S\ref{sec:flags}, leaving kernel of order
$256$. This gives exactly the $384\cdot128$ signed choices modulo
scalars, since the nonzero trace of $X$ forces actual commutation.

The three quaternion directions, including all multiples by $E_*$,
have type $\cl{4D}$ by row $63$ at $s$. As in Lemma~\ref{lem:q32},
in the projection at $b$ their lifts square to $-1$ and preserve
both dodecads, since multiplication by $s$ keeps the same square
upstairs on the lattice. In particular their permutations have no
fixed letter. For an ordered pair of these directions there are
$48$ ordered choices $p,r$ of permutations and $32$ pairs of signs
$c,d$ modulo scalars per choice. They form one orbit under the signed
centralizer. All therefore occur, starting with the model of
Proposition~\ref{prop:SQ}. The product of the two differences has
rank six on $W_0$ and two on $W$. The first rank gives $d=6$ in
Theorem~\ref{thm:d8d12} for every quaternion subgroup. As there
is only one nonidentity square, Theorem~\ref{thm:118} again gives
goodness of $H$.

For clarity, the sign test of Lemma~\ref{lem:q32} here uses just
$c,d\in\mathcal G^X$. In the centralizer of $X$ on the dodecads,
take any of the twelve fixed-point-free involutions $p$ preserving
each half, then one of the four $r$ for which $r,pr$ have the same
property. The permutation centralizer of order $384$ acts transitively
on these pairs, and at one pair the eight remaining permutations
and $128$ signs act transitively on the solutions. The ranks and
the square test above can be checked by the Gram calculation of
Theorem~\ref{thm:sixtyfour}. See \texttt{qmass.py}, which also checks
the two sign counts when $b=x$.

For each of the $1536$ projected pairs, compare the lifts modulo $b$.
They give sections over an elementary plane. Their differences
lie in $W$, since both sections commute with the fixed lifts of
$S,X$. The norm rank two makes $W$ free over the plane. Hence
the difference cocycle is inner, with exactly $2^{8-2}$ choices.
All occur by conjugating with lifts of $W$, which normalize $E_*$
and fix $b$. The two remaining central signs are independent.
The total number of groups for the six choices of $b$ is therefore
\[
              \frac{6\cdot1536\cdot 64\cdot4}{6\cdot8^2}=6144 .
\]

\lead{Extending both configurations.}
When $b=x$ there are three choices for $t$, the points at which
the three directions have Conway position $11$. The others have
none of the required nonsingular vectors. When $b\ne x$ the only
choice is $t=bx$. The directions again have position $11$ at $t$,
by row $47$ of Theorem~\ref{thm:fourtwo} since their square is
$b=tx$ and they have type $\cl{4D}$. In either case the fixed-vector
calculation of Theorem~\ref{thm:sixtyfour} applies verbatim. For each
$t$ there are sixteen choices of the cyclic subgroup $\langle a\rangle$.
That argument uses just $x,s$ and the three projected directions
at $t$. Multiplication by $s$ still makes the quaternion generators
commute with $a$, preserving their common square $b$. Thus both
elementary eights are good and the two factors again commute.

We verify goodness also for the second configuration. Dihedral
subgroups have pure planes since each reflection lies outside $E$,
and pass by Theorem~\ref{thm:diaB}. Any quaternion subgroup lies
in a reflection centralizer and passes by the calculation at $b$.
Only roots of $t$ can have class $\cl{4A}$ or $\cl{4C}$, and these
lie in $K$, with precisely the same centralizing involutions as in
Theorem~\ref{thm:sixtyfour}. Indeed roots of $b$ lie in reflection
centralizers and roots of $bt=x$ have type $\cl{4B}$. For the
inversion test a subgroup avoiding the roots of $t$ again has the
same plane image as a $Q_8\times C_2$ in $H$, now with common
square $b$. The argument of that theorem applies unchanged.

For fixed $E_*$ the construction recovers $H=C_P(E_*)$, then
$t$ and $\langle a\rangle=P\cap Q_t$. The count is consequently
$2048\cdot3\cdot16=6144\cdot16=98304$ in each case. There are
$|\M|/(24\cdot 2^{22}\cdot3)$ choices of $E_*$, since the $24$
markings are conjugate. Division by two for the two eights in
each $P$ proves the proposition.
\end{proof}

\section{A test using only the binary weight-two module}\label{sec:weighttwo}

We can now dispense with Monster class labels and lattice models in applying the pure two-group criterion. This also locates the small amount of extra data missing from the ordinary character. Write $D=L_2/2L_2$. For a sequence $s_1,\ldots,s_j$ generating a group through a series of central order-two factors set
\[
        d(s_1,\ldots,s_j)=\dim\T_{s_j}\cdots\T_{s_1}D .
\]
Each step uses the image in the current quotient. Thus it involves just the kernel and image of a square-zero binary matrix.

\begin{thm}[Four successive dimensions suffice]\label{thm:binarytest}
For a Monster two-subgroup the abstract group and the values of $d$ for $j\le4$ determine whether every integral species gives a finite-level Hauptmodul. Length four is best possible. Even replacing all shorter flags by all the marked integral graded algebras on groups of order at most eight does not suffice.
\end{thm}
\begin{proof}
Here are the instructions. Test the indicated subgroups in order of increasing size, returning failure as soon as an exclusion occurs. No order greater than sixteen need be examined.

First identify the involutions and fourth roots by their dimensions. For an element $g$ of order four use $t=g^2$.
\[
\begin{array}{c|rr}
t&A&B\\\hline
d(t)&4372&276
\end{array}
\qquad
\begin{array}{c|rrrr}
 g&\cl{4A}&\cl{4B}&\cl{4C}&\cl{4D}\\\hline
 d(t,g)&276&52&36&12
\end{array}
\]
These are the involution rule and Theorem~\ref{thm:four}. Now use the following tests.
\begin{enumerate}
\item A four-group passes precisely for $ABB$ or for $BBB$ with $d(t,u)=12$ on a basis. Indeed at a distinguished $B$ the three pure rows $4,9,16$ of Theorem~\ref{thm:v4} give $276,36,12$ respectively. The first projects to the identity in the Conway group and the second to the same position as $\cl{4C}$, so use Corollary~\ref{cor:coone}. The third gives $K_8$ directly from $\langle j,z\rangle$ in Theorem~\ref{thm:v4}.
\item For a cyclic group of order eight exclude exactly $g$ with $g^2$ of type $\cl{4C}$ and $d(g^4,g^2,g)=12$. For the three possible classes $\cl{8A},\cl{8D},\cl{8E}$ these numbers are respectively $36,4,12$. The first two follow from the positive cyclic calculations. For the last use Theorem~\ref{thm:8E}. In the reflected lattice coordinates of Section~\ref{sec:four} the site orbits have lengths $1,1,2,2,2,4$. There are four norm-two coordinate vectors supported on the two single sites together and six on the three pairs. The half coset has minimum three. Two oscillator labels complete the count.
\item On $C_4\times C_2$ exclude the case with all order-four elements of type $\cl{4C}$ by Theorem~\ref{thm:fourtwo}. On an elementary group of order eight require $d=4$ on every ordered basis. For the passing group this follows from signed permutation and the series $V$. The remaining case with all planes passing has a flag giving $K_8$, hence dimension twelve, by Theorem~\ref{thm:elementary}.
\item On a dihedral group of order eight with central involution $t$ of type $A$, require $d(t,g,v)=d(t,v,g)$ for a rotation $g$ of order four and reflection $v$. The plane test has already forced the reflections to be of type $B$. In the excluded orbit the answers are four and twenty by Theorem~\ref{thm:dperiod}. In the other orbit the module is permutation after reduction. If $t$ is of type $B$ no further test is needed, by Theorem~\ref{thm:diaB}.
\item On a quaternion group of order eight with central involution $t$ of type $B$, read the three order-four labels. Allow $ACC$ and allow $DDD$ precisely for $d(t,g,v)=0$, where $g,v$ generate. Indeed in the latter case the twelve currents after $t,g$ are the Frobenius twist of $(1+\bar g)W_0$ by the calculation of Lemma~\ref{lem:pairfront}. The rank of $1+\bar v$ on them is $12-d_0$ for the joint fixed dimension $d_0$ in Proposition~\ref{prop:qfree}. Thus the answers are $2d_0-12=0,4,12$. Use Theorem~\ref{thm:d8d12}. When the square has type $A$ no further condition occurs.
\item At sixteen only the presentation of Section~\ref{sec:inversion} with all order-four elements of types $\cl{4B},\cl{4D}$ needs a further test, by Proposition~\ref{prop:inversion3} and its proof. For its central plane $E$ let $x$ be the point of type $A$ and let $y$ be the point of type $B$ which is a square. These are well-defined by Theorem~\ref{thm:inversionD}. For generators $a,b$ require
\[
                             d(y,x,a,b)=0 .
\]
Indeed at $y$ the three positions are $3,3,3$. The third operation leaves a four-space and the fourth leaves zero on the long orbit and four on the short orbit, as in Corollary~\ref{cor:locallysame}. This uses only the action on $S$ and applies to either type of commutator.
\end{enumerate}
The list is exhaustive by Theorem~\ref{thm:118}. Sharpness is Corollary~\ref{cor:locallysame}. In fact the two embeddings there also have the same ordinary character in every weight.
\end{proof}

Thus in this criterion neither multiplication on the weight-two algebra nor any higher graded piece is needed as input. The proof of the criterion uses both.

\section{Changing the coefficient ring}\label{sec:change}
We return to the coefficient quantifier in \cite[Conjecture 1.1]{CU}. A list minimal for $\Z$ need not just be shortened on inverting primes. For instance, a cyclic subgroup can cease to be a counterexample while its normalizing action on a different prime group remains obstructed. We first give the general algebra, then handle the twists invisible in the integral count.
Use Section~\ref{sec:base} and Proposition~\ref{prop:induction} at the retained primes. For necessity first restrict the full local ring to the witness subgroup, then apply Lemma~\ref{lem:valuation}.

\subsection{A two-local calculation hidden by the cyclic nine.}
\begin{lem}\label{lem:hidden}
The two positions $38,40$ in Section~\ref{sec:cross} give the same finite-level Hauptmodul on $S$.
\end{lem}
\begin{proof}
In the order $38,39,40$ the projections of the odd element to $\mathrm{Co}_1$ are $35,37,36$. For $h$ such an odd element, the three products $hj,hx,hjx$ have the following Monster labels in the power-table convention of \cite{CT}:
\[
\begin{array}{c|ccc|rr}
 &hj&hx&hjx&\Tr_{24}h&\Tr_{24}h^3\\\hline
38&18\mathrm E&18\mathrm A&18\mathrm D&-3&-3\\
39&18\mathrm C&18\mathrm B&18\mathrm C&3&-3\\
40&18\mathrm D&18\mathrm A&18\mathrm E&0&-3
\end{array}
\]
Here the last columns use the odd Conway lifts $55,59,57$. Thus interchange of the two $B$ points exchanges $38,40$, and preserves the module by the Brauer quotient argument in Section~\ref{sec:mixed}.

Use $40$. On the binary $24$ we have $Y+2U$ as odd characters in the notation of Section~\ref{sec:overabb}. The two faithful eight-dimensional spaces each need the full primitive ninth roots (a single Frobenius orbit), leaving two ones or two primitive cubic roots. The trace zero puts the ones on $Y$. Use the diagonalization of Section~\ref{sec:acc} on the singles and the repeated pairs, with the exchange calculation of Proposition~\ref{prop:orbs}. In each nonsingular pair of inverse eigenlines the two eigenvalues are inverse, and the unique trivial plane on $Y$ may be split over the algebraic closure. The angle numerators modulo nine can be taken as $0,1,2,4$ on $Y$ and $3,1,2,4$ on $U$. The latter are doubled on the fixed charges and paired oscillator labels. Thus the trace is exactly
\[
  \mathcal F\big((1,1,1,1,2,2,2,2),(9,1,2,4,6,2,4,8),9\big).
\]
Indeed the even sum chooses the odd-order lift on the half-integral charges. A reversal on the zero-angle coordinate exchanges the two half-coset conventions without changing the trace. Integer charges have the same condition in both.

Here is a small certificate for this function. Write $\eta_L=\prod_d\eta(d\tau)^{m_d}$ for a spectrum with determinant polynomial $\prod_d(1-X^d)^{m_d}$. Use $Y=1^2 3^{-1}9$, $U=1^{-1}9$ in this frame notation, and put
\[
 P_L(\tau)=\frac{\eta_L(2\tau)^2}{\eta_L(\tau)\eta_L(4\tau)},\quad
 N_L(\tau)=\frac{\eta_L(\tau)}{\eta_L(2\tau)},\quad
 Z_L(\tau)=\frac{\eta_L(4\tau)}{\eta_L(2\tau)} .
\]
The Jacobi triple product gives $F=(A+B)/2-Z$, where
\[
 A=P_Y(\tau)P_U(2\tau),\qquad
 B=N_Y(\tau)P_U(2\tau),\qquad
 Z=Z_Y(\tau)Z_U(2\tau).
\]
Indeed the parity filter is on the singles alone. For the half coset the term with a parity sign vanishes at the zero angle by reflection. The products of $2\cos(\pi c_i/9)$ on the two blocks are $-2,1$, giving the indicated coefficient after halving. This also follows by multiplying $1+\zeta_9^i$ over the primitive roots.

All three quotients have trivial character at level $72$. The cusp orders that can give a pole, and the surviving initial data in the conventions of Section~\ref{sec:boundary}, are
\[
\begin{array}{r|rrr|rr}
 c&A&B&Z&1/\rho&w\\\hline
1&-1&3&-1&-&-\\
2&3&-1&-1&72&-1\\
4&-2&-2&2&144&-i\\
9&-1&1&-1&648& e^{-2\pi i/9}\\
18&1&-1&-1&-&-\\
72&-1&-1&2&1&1
\end{array}
\]
Each denominator here has one cusp. In particular all four remaining poles are simple. Use the three matrices
\[
 \begin{pmatrix}36&17\\72&36\end{pmatrix},\qquad
 \begin{pmatrix}18&-5\\72&-18\end{pmatrix},\qquad
 \begin{pmatrix}8&-1\\72&-8\end{pmatrix}
\]
projectively. They normalize $\Gamma_0(72)$: conjugate $24E_{11},E_{12},72E_{21}$, since the two diagonal entries of a group element agree modulo $24$. The resulting inclusion is equality by covolume. Each substitution sends infinity to the corresponding cusp $1/c$ above for $c=2,4,9$. Its expansion for $F$ through $q^8$ is in each case
\[
                    q^{-1}-q^2+2q^3-2q^4+q^5-2q^6+4q^7-3q^8 .
\]
To reproduce the equality, use the eta expansion of Section~\ref{sec:boundary} to exponent $8\rho$. At $- \rho$ the phase is $w=\exp(2\pi i d/72)$ with $d$ the lower right entry, and at $k\rho$ multiply the coefficient by $w^k$ to make the substitution. See \texttt{shidden.py}. The difference from $F$ has polar degree at most eight and vanishes to order at least nine, so is zero. The group generated preserves $F$ and is finite modulo $\Gamma_0(72)$, for instance by its action as deck transformations on the finite map to the $F$-line. It is transitive on the four simple poles, proving the lemma.
\end{proof}

\subsection{The obstruction primes.}
Give a failure the label $p$ when it is detected at $p$. Count minimality for each label separately, so a smaller obstruction at another prime does not yet discard a group.

\begin{thm}[The coefficient criterion]\label{thm:121}
For $G\le \M$ let $d(G)$ be the product, without repetition, of the prime labels of the following groups contained up to conjugacy in $G$.
\begin{enumerate}
\item Take the $118$ groups of Theorem~\ref{thm:118}. Label each prime-power group by its prime. For mixed orders use the prime of the nontrivial normal Sylow subgroup with cyclic coprime quotient used in the test.
\item At a normal $17$-line add the two classes of extensions by $C_{16}$ with projection of order eight in $\Aut\GL_3(2)$. Label them $17$.
\item At a normal $19$-line add the class of extensions by $C_{18}$ with projection of order six in $S_5$. Label it $19$.
\end{enumerate}
For every unital subring $R\subset\C$, with the conventions in Section~\ref{sec:base}, all species give finite-level Hauptmoduls on $G$ over $R$ if and only if $d(G)$ is a unit of $R$. The counts and maximum orders before suppressing any labels are
\[
\begin{array}{r|rrrrrrrr}
p&2&3&5&7&11&13&17&19\\\hline
\text{classes}&23&36&21&20&6&10&2&3\\
\max |H|&36&168&280&168&132&169&272&342 .
\end{array}
\]
In particular $d(\M)=9699690$. The bound $342$ for all coefficient rings is sharp.
\end{thm}

\begin{proof}
The reduction above allows us to work at one prime at a time. Within a $p$-test group every $q$-test subgroup at $q\ne p$ is cyclic. Its normal Sylow group embeds in the cyclic quotient, so is central, with cyclic quotient of coprime order. Hence an additional minimal failure at $p$ must have a cyclic complement containing $\cl{8E},\cl{9B}$ or $\cl{25A}$. We check these cases locally.

\lead{Odd primes.}
The Sylow restrictions in Theorem~\ref{thm:oddcriterion} are already local at the relevant prime. The normalizer tests apply independently at that prime, with the following precision at $\cl{3A}$. Position $117$ of $\mathrm{Fi}_{24}'.2$ now \emph{passes} at three by Proposition~\ref{prop:twoouter}. The sole outer prime-to-three position with this two-part is $117$ itself, by the power maps. Thus the extra possibility adds no further twist to Theorem~\ref{thm:threeend}.

For a normal prime line at $p\le13$ perform the calculation of Proposition~\ref{prop:linecount} without testing the cyclic complement. At $\cl{3A}$ put $117$ on the positive list. For clarity the check is to take each failed position $i$ in the displayed normalizers of that proposition, using its covering normalizer at $\cl{3B}$, retain $i$ only if every power by a divisor $>1$ of its order passes the line test, then ask which retained $i$ have an excluded cyclic power. The answer is empty in all nine rows. Before adding $117$ on the positive list the sole apparent addition would be position $191$ over $\cl{3A}$, projecting to exactly $117$.

For a reversed nine the power calculation of Theorem~\ref{thm:v9} already forces class $\cl{8B}$ in order eight. No other cyclic exclusion is possible for the complement. For the noncyclic three-groups the elimination in Lemma~\ref{lem:omit} uses only the tests at three. The six-class calculation in Section~\ref{sec:plane6} is unchanged: in $Q$ the only prime-to-three orders divisible by eight with nontrivial action are $8,56$, and their eight-parts are in $\cl{8B},\cl{8C},\cl{8D},\cl{8F}$. No prime-to-three element there has order divisible by $25$. This proves the needed assertions through thirteen. In particular the cyclic exclusions at two are unnecessary for these local tests once the eighth position at $\cl{3A}$ is included.

For $p\ge17$ use the simultaneous projections of Proposition~\ref{prop:linecount}. At seventeen fix a generator of the multiplier. Both classes of order eight in $\Aut\GL_3(2)$ occur and cannot fuse on forgetting generators, since the fixed multiplier singles out one generator per complement. At nineteen in $S_5\times C_9$ combine a disjoint three-cycle and transposition with a generator of $C_9$, giving one class by powering and conjugacy. All proper divisor powers pass the projection test. Complements exist and are conjugate over each cyclic image by coprime splitting. The hidden squares are $\cl{8E}$ and $\cl{9B}$ respectively.

\lead{The prime two.}
Write $P$ for the normal two-group of a putative additional minimal example and $h$ for an odd complement generator. We need only consider $h$ of types $\cl{9B},\cl{27A},\cl{27B},\cl{25A}$, by the ordinary power maps. We may assume $P$ passes. For cyclic $P$ the two-local arguments of Section~\ref{sec:mixed} with Lemma~\ref{lem:hidden} suffice. Indeed the only order-four parts with a commuting $\cl{9B}$ are $\cl{4A},\cl{4C}$, and larger two-parts do not occur. At the other three types the centralizer has two-part at most two.

No pure good plane is normalized by $h$. On its quotient $K$ of Section~\ref{sec:flags} the odd action comes from $M_{12}$ by Section~\ref{sec:normal}, and the pointwise centralizer of the plane acts with two-group kernel since its quotient $M_{12}.2$ restricts faithfully to the simple factor. If $h$ centralizes the plane this contradicts the element orders in $M_{12}$. In the rotation case $h^3$ centralizes the plane. Its action on $K$ is trivial, since the three-elements of $M_{12}$ have order at most three. This is again impossible.

The involutions of the centre of $P$ together with the identity form a characteristic subgroup. At rank three it contains four pure planes and at least one is preserved by $h$ (the four choices are complements to the unique point of type $A$). At rank two only the mixed plane $E$ remains, necessarily centralized by $h$. Thus $h$ injects on its cyclic group into $O$ and must have order nine. In $O$ its cube has position $10$. It centralizes the image $L$ of $P$ because $|L|\le8$ by Theorem~\ref{thm:bound64} and no two-group of that size admits an automorphism of order nine. The only order-six position in $O$ with odd part at $10$ is $27$, with involution at $2$. This is excluded by the lift table of Section~\ref{sec:bound64}. Hence $L=1$ and $P$ equals $E$ or the kernel of order eight described there. In the first case Lemma~\ref{lem:hidden} supplies the two-local calculation. In the second $P=C_4\times C_2$ and $h$ centralizes it. Corollary~\ref{cor:ac} reduces its two-local calculations to the same one and the cyclic tests.

At central rank one, Theorem~\ref{thm:cb} leaves $|P|\le16$. In the nonabelian case at sixteen, exponent four with cyclic centre is excluded by Section~\ref{sec:through16}. For exponent eight the automorphism group is a two-group: there are at most two cyclic subgroups of order eight, by the presentations there. An odd automorphism thus fixes such a subgroup pointwise and is trivial on the quotient, hence trivial. This is impossible by the commuting element orders. To see the number directly, for conjugating exponent $-1$ or $3$ every outside element has order at most four, and for exponent $5$ exactly four outside elements have order eight.

In the dihedral group of order eight the action is again trivial. A rotation with square of type $A$ cannot commute with $h$ by the power maps. With square of type $B$ both planes would be pure. For quaternion centre of type $A$ the proof of Theorem~\ref{thm:quatA} splits off a rotating element of order three commuting with the centralizer, whose Sylow three-group has exponent three. Thus an odd normalizer element cannot have order nine or twenty-seven, and an order-$25$ element would centralize the group. With centre of type $B$ the $DDD$ case at $d=6$ was proved locally for all odd normalizing elements in Proposition~\ref{prop:qfree}. In $ACC$ necessarily $h$ centralizes the group and is of type $\cl{9B}$. Its product with a fourth root in $\cl{4C}$ has class $\cl{36D}$. The cube has class $\cl{12I}$, a smaller two-local failure by Theorem~\ref{thm:acc}. This finishes the two-local verification.

\lead{Minimality and bounds.}
Each of the integral witnesses was proved by its labelled test and has no smaller failure even before separating primes. At seventeen and nineteen the new groups have no proper failure at the indicated prime by the divisor-power tests just given. This proves minimality separately at each prime. Adding the entries of Theorem~\ref{thm:99} by label, together with Theorem~\ref{thm:118} and the three additional classes, gives the table. See \texttt{hidden.py} for the supplementary checks. Over $\Z[1/3]$ the added order-$342$ example is minimal without any prime qualification because the only smaller obstruction in it comes from $\cl{9B}$. This proves sharpness.
\end{proof}

\roomforstatement
\begin{cor}\label{cor:ledger85zzzz33}
Put $u_p=1$ if $p$ is a nonunit of $R$, and $u_p=0$ otherwise. The number of minimal conjugacy classes over $R$ is
\[
 23u_2+36u_3+21u_5+20u_7+6u_{11}+10u_{13}
                   +2u_{17}(1-u_2)+(3-u_3)u_{19}.
\]
In particular the $256$ choices for which of these eight primes to invert give exactly $192$ distinct answers as predicates on \emph{all} subgroups.
\end{cor}
\begin{proof}
The only containments to suppress are the two $17$-labelled examples above the cyclic eight and the $19$-labelled example above the cyclic nine. For separation of choices, first use any integral minimal example at a differing prime other than seventeen. If only seventeen differs and two is retained, any failure there contains the cyclic eight, so this distinction is invisible. When two is a unit the new groups of order $272$ distinguish the two choices at seventeen. Hence there are three distinguishable choices on the pair of primes $2,17$ and independent binary choices at the other six primes.
\end{proof}

\subsection{Checking the count by the sizes of the orbits.}\label{sec:orbitsizes}

The number of conjugacy classes is sensitive to the choice of markings.
We give a further check on forgetting them. Each entry in
\texttt{Obstructions.tsv} gives the normalizer order and the number of
subgroups \emph{per class}. The two classes over $17$ have a common row.

\begin{prop}\label{prop:orbitmass}
The $118$ classes of Theorem~\ref{thm:118} have $38$ orders and $61$
abstract isomorphism types. The number of individual minimal failures
in $\M$ over $\Z$ is
\[
  32\,132\,772\,540\,494\,105\,948\,932\,385\,058\,976\,735\,775\,086\,388\,095\,845\,931.
\]
\end{prop}
\begin{proof}
There are seven types at two, eight at odd prime powers, $34$ from
Proposition~\ref{prop:linecount}, three over a reversed nine, five over
an elementary nine and four mixed types with normal Sylow two-group.
In the elementary nine row use the order of the complement and that of
its action. The two quarter-turn classes give the same action up to
conjugacy, by the irreducible polynomial $X^2+1$. At complement order
four the interchange and $-I$ are distinguished by the fixed subgroups.
The Sylow groups and orders separate the remaining rows.

Write $n(H)=|N_\M(H)|$. To reproduce the calculation sum
$|\M|/n(H)$ once for each unmarked class, using the following rules.
The two supplementary checks are \texttt{markedmass.py} and
\texttt{orbitmass.py}.

\lead{Lines.}
For any of the three minimal cyclic failures multiply its centralizer
order by the number of generators, by the power maps. For a nonabelian
extension of a line $P$ by a cyclic group of order $m$ put $B=N_\M(P)$.
For a complement generator $h$ write
\[
 c=|C_B(h)|,\qquad
 e=\#\{u\in(\Z/m)^\times:h^u\sim_B h\}.
\]
Then $n(H)=pce$. Indeed $P$ is characteristic, the $p$ complements are
conjugate, and the normalizer of one of them has order $ce$.
Alternatively each qualifying column gives $|\M|/c$ marks $(P,h)$,
to be divided by $p\varphi(m)$ and summed, without choosing generator
representatives. We performed this sum using the weight-two tests of
\S\ref{sec:onemodule} for the A lines, with the splitting test of
Theorem~\ref{thm:mirror} on the B lines. Use the actual normalizer at
$\cl{3B}$, or observe that on the relevant outer columns the cover has
one column above each and the same centralizer order. In the two large
fiber products of Proposition~\ref{prop:linecount} with nontrivial
multiplier one uses the projected centralizer, since $C_P(h)=1$.
It has order $(p-1)|C_S(\bar h)|/2$ by the matching signs. For
$\cl{19A}$ at $m=6$ the two values of $n(H)$ are $2052,1026$
in increasing multiplier order. For the extra local cases at $m=16,18$
the orders are $1088,1026$ respectively. The integral sum over the
$58$ classes agrees in both calculations, separately at every line type
and every pair $(m,a)$ of Proposition~\ref{prop:linecount}.

\lead{Planes and groups over a central three.}
For each elementary plane multiply the marked stabilizer of
Lemma~\ref{lem:markedplanes} by the number of lines of the marked
color. The only case requiring care at a repeated color in a nonpure
pattern is $BCCC$, where the unique B line suffices. For the four
extraspecial groups of Proposition~\ref{prop:four27} put
$K=2.\mathrm{Suz}.2$. Through a fixed nonzero $V$ vector there is one
central plane and there are $10\cdot8$ other all-$V$ planes. Indeed in
each of ten root groups choose the nonzero value of the graph on a
second basis vector. Its projection singles out the root group.
Consequently the stabilizers of the two projected planes in $K$ have
orders
\[
 s=8\cdot12960/w,\qquad w=1,80,
\]
by counting their eight nonzero vectors, since $|C_K(v)|=12960$.
In the two cases the common fixed dimension in the label space and
the cohomology dimension are both $d=4,2$ respectively. Thus the two
normalizer orders per case are
\[
             3^{1+d}s,\qquad 3^{1+d}s/(3^d-1).
\]
Indeed the centre is characteristic, there are $3^{12-d}$ coboundaries
and the two cohomology orbits have sizes $1,3^d-1$.

\lead{Reversing a nine.}
In \S\ref{sec:v9} let $P=\langle g\rangle$. In $N_\M(P)/P$ the kernel
below $\mathrm{SO}_5(3)$ is the six-space $V^s$. In fact in $E$ exactly
the fixed labels normalize $P$, since the error when conjugating $g$
may be any element of $\langle b\rangle$. The remaining kernel over
$\langle s\rangle$ is covered by $P$ itself. The map $s-1$ from the top
of $V$ to $V^s$ twists the action by $\epsilon$, by $(s-1)^2=0$.
Hence on the kernel the action is one trivial line plus the natural
five-space. The three exceptional elements fix dimensions $f=4,2,2$
in the kernel, respectively. For their class sizes $l=540,6480,5184$
we get
\[
          n(H)=9\cdot 3^f\cdot 51840\,\varphi(m)/l .
\]
Here all generator powers are conjugate in the quotient, and all
complements above a cyclic image are conjugate by the kernel.

\lead{The elementary nine and a sign.}
Take $P,Q,R,\Xi$ from Theorem~\ref{thm:plane6}. Put
$D=R/P$, normalized by $Q/P$. We need the sign of the action on $D$,
although the two evaluated functions only see $\Xi$ up to sign.

For the perfect pointwise group $U=2.\mathrm U_4(3)$ modulo $P$,
\[
 D\simeq (E_b/\langle b\rangle)^t\simeq
              (A_b/(t-1)A_b)^*\simeq\Xi .
\]
Use $R=P C_{E_b}(t)$ and the duality up to sign of \S\ref{sec:v9}.
The possible character is trivial on $U$ and on $t$. The form on
$\Xi$ is perfect and invariant under $U$. Its commuting algebra for
$U$ consists of scalars. Indeed $U$ contains the derived group of the
isometries, since the isometry group here maps into the kernel of the
multiplier in $D_8$, of order four. For perpendicular nonsingular
vectors of equal norm the product of their reflections belongs to
that derived group by conjugacy. Its negative eigenspace is their plane.
Intersecting two such planes shows that a commuting operator preserves
each nonsingular line. The choices exist in the five-dimensional
perpendicular space by orthogonal decomposition. In an orthogonal
basis, testing sums of two vectors of equal norm, then of two such
vectors and one of the opposite norm, gives a scalar.

It follows that $D$ differs from $\Xi$ by a linear character of the
signed permutation group of the B lines. It is trivial at $-I$, a
commutator. At an interchange it is negative. To see this take the
minimal involutory interchange of trace $+4$ on $\Xi$. If the sign
were positive then $D$ would have five fixed dimensions. Coprime
conjugacy gives
\[
 |C_{N_\M(P)}(h)|=3^5 |C_Q(h)|=3^5\cdot622080 .
\]
But this group preserves the reversed A line and so its order must
divide $441447874560$, the centralizer order at position $173$ of
$3.\mathrm{Fi}_{24}'.2$ by \S\ref{sec:threeend} and the fusion of
Theorem~\ref{thm:plane6}. Divisibility fails. At a quarter turn neither
sign fixes a vector. Thus the six fixed dimensions on $D$, in the order
of Theorem~\ref{thm:plane6}, are
\[
                         1,1,0,2,0,0 .
\]
For $f$ in this list the order is
\[
 n(H)=9\cdot3^f\, |N_Q(\langle h\rangle)|/|C_P(h)| .
\]
Indeed first normalize the cyclic image in $Q/P$, then lift through
$D$ and through $P$. The denominator is three for the interchanges
and one otherwise. Multiply the centralizer in $Q$ by the number of
generator powers conjugate to $h$ there, respectively $1,2,2,4,2,2$.

\lead{The remaining counts at two.}
For $C_4\times C_2$ there is one complementary B involution and four
choices of the long generator. Multiply the centralizer at position
$40$ of $C_\M(j_0)$ in Theorem~\ref{thm:fourtwo} by four. For the
elementary eight multiply the pointwise centralizer $2^{26}$ by
$4\cdot6$ by Proposition~\ref{prop:one8}. For the dihedral group
multiply the centralizer at position $128$ of $T$ in \S\ref{sec:diaA}
by four. Indeed at the fixed square one chooses the projected rotation
and one of two projected reflections. The central cover contributes
another factor two.

For $AAA$ quaternions with centre a fixed B point the number of groups
is $8386560\,l/6$, using the multiplicity $l$ at one or three in
Proposition~\ref{prop:AAA}. For $CCC,DDD$ it is
\[
            |\mathrm{Co}_1:C_{\mathrm{Co}_1}(g)|\,s\,2^{24-d}r/6,
\]
where $r$ is the final orbit length in Proposition~\ref{prop:fourquat}.
In both formulas the six ordered bases count a group six times. Divide
the order of the B centralizer by these numbers. The three normalizers
at sixteen and the four mixed normalizers at two were computed in
Proposition~\ref{prop:inversion3} and Theorem~\ref{thm:99}. This
accounts for every entry.
\end{proof}

\begin{cor}\label{cor:individuals}
Let $z(R)$ be the number of individual subgroups of $\M$ which are
minimal failures over $R$. Even its residue modulo $9\,699\,690$
determines the genus zero predicate on all subgroups. There are exactly
$192$ possible residues.
\end{cor}
\begin{proof}
Use $u_p$ as in Corollary~\ref{cor:ledger85zzzz33}. The preceding
normalizers give
\[
\begin{aligned}
 z(R)&\equiv u_p &&\pmod p\qquad(p=2,3,5,7,11,13),\\
 z(R)&\equiv-3u_2-6u_3-u_{17}(1-u_2)&&\pmod {17},\\
 z(R)&\equiv5u_2+(12-u_3)u_{19}&&\pmod {19}.
\end{aligned}
\]
For the first six reductions discard every row whose normalizer
misses a Sylow $p$-subgroup. This leaves respectively the $BBB_4$
plane, $BBBB(\mathrm i)$, the pure B planes inside the extraspecial
groups at five and seven, the plane at eleven, and at thirteen the
planes with zero and thirteen A lines. The last two indices are $6,8$
modulo thirteen. At seventeen the terms come from the $AAA$ four,
a reversed $\cl{3A}$ line with complement $\cl{2A}$ at position $172$,
and the two additional classes of order $272$ combined. At nineteen
the $AAA$ four contributes $5$, the two classes of order $114$ give
$10,1$, and the additional class of order $342$ gives $1$.
These computations are reproduced in \texttt{supportrank.py}.
The residues recover $u_p$ for $p\ne17$ and $u_{17}(1-u_2)$.
Conversely the predicate determines the set being counted, so the
claim follows from Corollary~\ref{cor:ledger85zzzz33}.
\end{proof}

\section{Recognition from the first nontrivial grade}\label{sec:onemodule}

The obstruction list can be used without testing conjugacy in the Monster. In fact one small part of the representation determines the answer simultaneously over all the coefficient rings. Put
\[
             \mathcal P=\{2,3,5,7,11,13,17,19\},
       \qquad M_p=L_2/pL_2 .
\]

\begin{thm}[Weight-two recognition]\label{thm:onemodule}
Let an abstract finite group $G$ be given with an embedding in the Monster. For $p\in\mathcal P$ the single $\F_pG$-module $M_p$ determines whether $p\mid d(G)$. Thus the action on
\[
                          L_2/9699690 L_2
\]
determines the answer to the integral genus-zero question with every change of coefficients of Theorem~\ref{thm:121}. Isomorphism of modules suffices. No product, pairing, conjugacy labels, ordinary characters or identifications between the reductions at different primes are necessary. The test uses restrictions to groups of order at most $342$, or $280$ for the question over $\Z$.
\end{thm}

The promise that the module is a restriction of Moonshine matters. The conclusion concerns the truth of the universal assertion on a subgroup, without saying that a single coefficient determines the function of an individual species.

\subsection{The three mixed binary tests and the quaternion test.}

Use Theorem~\ref{thm:binarytest} for the pure subgroups. For an $ABB$ plane choose generators $t,x$ of types $B,A$, respectively. For each $h$ of odd order $m=3,5,9$ commuting with the plane take the Brauer trace $c$ on $\T_x\T_t M_2$. Reject exactly
\[
                        (m,c)=(3,15),\ (5,6),\ (9,3).
\]
For an $ACC$ quaternion group with central involution $t$ take instead $v$ of class $\cl{4C}$ in the group and $h$ of order three centralizing the group. Reject exactly trace zero on $\T_v\T_t M_2$.

Here are the details verifying the translation. In both cases the module on which the trace is taken is the $36$-space $S_2$, with the second operation given by the same Conway position $2$. Let $a$ be the odd lift's trace on the Leech space and $c'$ the Conway character of degree $276$ at the product of the projected second involution with the odd element. Write $y,u$ for the Brauer traces on the eight-spaces $Y,U$ of Proposition~\ref{prop:orbs}. Then
\[
                  y+2u=a,\qquad y^2=2c'+a,\qquad
                  c=(y^2-y)/2+u.
\]
Indeed the trace of the lift of the projected involution times the odd element is $y$ when the involution lift has trace eight. The lifts commute since negation would reverse the trace eight. In the integral involution decomposition the negative eigenspace has dimension eight, equal to the binary rank of the difference. Thus there are no separate negative lines. On each eigenspace of the odd element after unramified extension the involution trace equals the dimension of its binary Tate quotient, giving the equality. Take the exterior square to obtain $c'$. The trace of the odd element squared equals $a$, also by Frobenius. Finally diagonalize on $Y,U$ as in Section~\ref{sec:acc}. In degree two the weights are those of $\bigwedge^2Y$ and the Frobenius twist of $U$, including the four zero weights. This proves the last formula.

In position order in $O$ the calculations are as follows.
\[
\begin{array}{c|rrrrr|rrr|rrr}
 &7&8&9&10&11&18&19&20&38&39&40\\\hline
 a&-12&6&-3&-3&6&-6&4&-1&-3&3&0\\
 c'&14&5&14&2&-1&5&0&5&2&-1&2\\
 y&-4&-4&5&-1&2&-2&-2&3&-1&-1&2\\
 c&6&15&6&0&3&1&6&1&0&3&0
\end{array}
\]
For $y$ the possible values are $5,2,-1,-4$ at three, $3,-2$ at five and $2,-1$ at nine, using the Frobenius orbits on the faithful binary eight-space. In each column the square resolves the sign. The first two rows follow by projecting from $D$ to the Conway group and using its double cover for the odd lift. For a $\cl{4C}$ root the three possibilities at order three are $9,10,11$, giving $\cl{12H},\cl{12I},\cl{12E}$ on multiplication, respectively. This proves the claims by Theorems~\ref{thm:cross}, \ref{thm:acc} and \ref{thm:121}.

\subsection{The two modules on an odd prime line.}

Fix a generator $b$ of an order-$p$ subgroup and write $n=b-1$ on $M_p$, for $p$ odd. Retain two normalizer modules
\[
       W=\frac{\ker n}{\ker n\cap n M_p},
        \qquad A=\frac{\ker n^{p-1}}{n M_p+\ker n^{p-2}} .
\]
These are the multiplicity modules at lengths $1,p-1$. With the action on representatives they are canonically $H^0(b,L_2)$ and $H^-(b,L_2)$, respectively. To see this, reduce representatives from the fixed lattice and from the integral norm kernel. The norm reduces to $n^{p-1}$. Both maps are well-defined, including on changing representatives by norms and differences, respectively. They are isomorphisms on the three prime-order lattices (trivial, augmentation and free), hence on their sum. This verifies equivariance without choosing a normalizer-stable splitting. In particular $A$ uses degree $-1$, with no inverse multiplier applied to the action.

The difference $\dim W-\dim A$ is the ordinary trace of $b$. Thus the columns below identify the prime lines using only the input module:
\[
\begin{array}{c|rrr}
p&\mathrm A&\mathrm B&\mathrm C\\\hline
3&783&54&0\\
5&134&9&\\
7&51&2&\\
13&12&-1&
\end{array}
\]
At $11,17,19$ there is a single type. This use of trace differences does not require an integral lift as part of the data.

\subsection{Pure odd subgroups and normalizers of lines.}

For $p\ge5$ the prime-power requirements are cyclicity of a Sylow subgroup and absence of order $25$ when $p=5$. Equivalently one may test for elementary planes and a cyclic group of order $25$ by Theorem~\ref{thm:oddrestriction}. At three apply Theorem~\ref{thm:3class}. The two identifications not immediate from line types are as follows.
\begin{itemize}
\item At order nine cyclic take $b=g^3$. On $A$ the good case is $J_2^6$ and the bad one $J_3^2\oplus J_2^2\oplus J_1^2$, for the action of $g$.
\item On a $BCCC$ plane take $b$ of type $B$. A complementary generator must act on $A$ as $J_3^4$.
\end{itemize}
Indeed Proposition~\ref{prop:ext} in weight two gives precisely the twelve-dimensional generator module in degree $-1$ on the centralizing three-group. Use Lemma~\ref{lem:jordan} and the Thompson calculation of Section~\ref{sec:accc}. The pure-group tests may be stopped at $27$ by Theorem~\ref{thm:sharp280} and its proof.

For the normalizing elements $h$ of order prime to $p$ use the action on $b$ and on these same two modules. A centralizing element needs no further test at the line. At a $B$ line the spectrum of $h$ on $A$ is precisely that on the space denoted $A$ in Theorem~\ref{thm:normalizer}. This follows either from the action on the lowest odd term, or by taking the weight-two coefficient there for every power of $h$. Divide the spectrum by a square root of the lifted multiplier as in that theorem and test rationality. At $3\mathrm C$ there is no additional test.

At $3\mathrm A$ let $m=|h|$ and let $c$ be the trace on $W$ of its two-part. The allowed pairs for a reversing element at this prime are
\[
 (2,21),\ (4,5),\ (4,-3),\ (8,1),\ (14,21),\ (20,5).
\]
Indeed for two-elements use Proposition~\ref{prop:twoouter}, retaining also position $117$ at this prime. The only successes at other orders are positions $136,149$ by Theorem~\ref{thm:threeend}. At fourteen the two positions power to $98,99$ and at twenty to $100,101$, respectively.

At the remaining $A$ lines put $r=\operatorname{ord}(h|W)$ and $c=\Tr(h|W)$ on Brauer lifts. At $5,7,11,13$ a square multiplier passes. For a nonsquare multiplier the allowed rows are
\[
\begin{array}{c|l}
p&\text{conditions}\\\hline
5&(r,c)\in\{(2,8),(4,4),(4,0),(6,2),(6,-1),(8,0),(14,1),(24,0)\}\\
7&(r,c)\in\{(2,5),(4,1),(6,2),(8,1),(20,1)\}\\
11&r\in\{2,4,6\}\\
13&r\in\{2,4\}.
\end{array}
\]
In the row $(p,r,c)=(7,6,2)$ impose also $\Tr(h^2|W)=6$. At $17$ exclude $r=8$ and at $19$ exclude $r=6$ for any multiplier.

To justify these replacements, the actions on $W$ in Theorems~\ref{thm:smallnormal}, \ref{thm:medium} and \ref{thm:pf} factor through the projections used there and are faithful on the projected groups. Indeed the nonabelian simple socle acts nontrivially by the weight-two character, and its centralizer in the automorphism group is trivial. Thus $r$ is the projected order. The small-prime rows follow by evaluating the first primary character plus one. Only positions $30,31$ at seven require the square to separate a passing and a failing entry with the same pair, giving six and zero respectively. The finite conversions in this section are checked in \texttt{weighttwo.py}.

\subsection{Reading the common six-space when the two lines are exchanged.}

Only two tests with nontrivial action and a larger normal three-subgroup remain. For a reversed nine use $A/(g-1)A$ at $b=g^3$. The actions of $g$ and $h$ here must be taken on a single space. The identification follows as in Section~\ref{sec:v9}, since the ground line has been included in $A$ with the same sign convention. A simultaneous sign on the complement spectrum has no effect.

Now take a plane $P$ of type $AABB$ with $B$ generators $b,t$. We give a linear test valid even for a complementary element $h$ interchanging the two $B$ lines. Form, over $k=\F_3$,
\[
              B_0=k[P]/\big((b-1)^2,(t-1)^2\big).
\]
Let $h$ act on the group algebra by conjugation on labels. This preserves the ideal and is the choice of extension made in Section~\ref{sec:3ext}. Take the left kernel of the pairing
\[
 \Hom_{kP}(B_0,M_3)\times\Hom_{kP}(M_3,B_0)
             \ \longrightarrow\ k,\qquad (f,g)\longmapsto\Tr(gf)
\]
and divide the first space by this kernel. The answer, with $h$ acting by conjugation on maps, has dimension six. Use the spectrum of $h$ there for the $\lambda_i$ of row I in Proposition~\ref{prop:complement}, including the indicated correction by a square root of $\nu(h)$. Apply Theorem~\ref{thm:multitest}.

To prove the assertion about this quotient note that $\operatorname{End}_{kP}(B_0)$ is the local algebra $B_0$, and trace on it is augmentation times four. The pairing therefore retains precisely the multiplicity space of $B_0$. In fact a composite through a different indecomposable cannot be a unit, while on a single copy the identity has nonzero trace. Relative terms are harmless even after reduction: a summand induced from a proper subgroup has every indecomposable dimension divisible by three by the complement argument of Lemma~\ref{lem:fullmark}, also over $k$. The unit is one-dimensional. Finally the other integral type reduces to $B_0$ with the specified $h$-action. In the untwisted sector at weight two it does not occur, since negation requires even parity and the pair of degree-one terms gives the unit modulo relative terms. The twisted sector consists in that weight of a single half-frequency letter on the ground space. Its multiplicity is thus exactly the generator action $\Xi$ of dimension six with the ground sign normalized as in Proposition~\ref{prop:complement}. This proves the claim, including the action in the interchange case.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:onemodule}]
This gives all local tests. At three the remaining plane and three-space normalizers reduce to the ones just given by Theorem~\ref{thm:oddcriterion} with the local qualification in Theorem~\ref{thm:121}. All calculations use just the abstract group operations and linear algebra on a single residual module at each prime. The bounds on the test groups follow by applying the tests only on possible minimal failures from Theorems~\ref{thm:sharp280} and \ref{thm:121}. The Chinese remainder theorem gives the assertion for one modulus.
\end{proof}

\begin{cor}\label{cor:leastmodulus}
Among positive integers $N$ such that the abstract group and $L_2/NL_2$ always determine the answer for \emph{every} allowed coefficient ring, $N$ must be even. In particular no collection of residual modules in odd characteristics, even in all weights, can replace the binary measurement.
\end{cor}
\begin{proof}
Take the marked pair of Theorem~\ref{thm:sharp16}. Away from two, the ordinary character determines the lattice locally. Indeed the group has invertible order, reduction is semisimple, and an isomorphism after reduction lifts by averaging. The character identifies the reductions by Brauer characters. This gives isomorphisms for every odd modulus, while the integral answers differ.
\end{proof}

\section{The least modulus is 2730}\label{sec:2730}

There are two different roles for a prime in this problem. Inverting a prime can remove an obstruction. Detecting that obstruction can sometimes be done in a different characteristic.

\begin{thm}[Least modulus]\label{thm:2730}
For a positive integer $N$ the following are equivalent.
\begin{enumerate}
\item The abstract finite group and the isomorphism class of $L_2/NL_2$ determine $d(G)$ for every embedding $G\hookrightarrow\M$.
\item The same data determine whether all integral species of $G$ give finite-level Hauptmoduln over $\Z$.
\item Even allowing the modules $L_n/NL_n$ in \emph{all} grades, the answer in (2) is determined.
\item $2730=2\cdot3\cdot5\cdot7\cdot13$ divides $N$.
\end{enumerate}
The modules in (3) are given up to graded module isomorphism. The claim does not require any of the omitted primes to act invertibly in the ring of coefficients under study.
\end{thm}

\subsection{Exactly which reductions are necessary after localization.}

\begin{cor}\label{cor:localizedmodulus}
Let $U$ be the subset of $\mathcal P$ consisting of the nonunits in the chosen coefficient ring $R$. Set
\[
                   N_U=\prod_{\substack{p\in U\\p\mid2730}}p.
\]
The positive integers $N$ for which the abstract group and the weight-two module modulo $N$ decide the universal genus-zero assertion over $R$ are precisely
\[
           N_U\mid N,\qquad \text{and}\quad N>1\ \text{if }U\ne\varnothing .
\]
The list remains the same with all graded modules allowed as input. When $U$ is a nonempty subset of $\{11,17,19\}$ \emph{any} single residue characteristic works.
\end{cor}

\begin{proof}[Proof of both assertions]
Apply Theorem~\ref{thm:onemodule} at the available primes dividing $2730$. At the other three primes even one arbitrary residue characteristic suffices. Besides intrinsic Sylow tests inspect every normal line with a cyclic complement $\langle h\rangle$ of order $m$ and multiplier order $a$. At eleven reject $(m,a)=(10,2),(12,2)$. The only further rejections are given by the last column here:
\[
\begin{array}{c|c|c|c}
p&(m,a)&h^2\text{ passing}&h^2\text{ failing}\\\hline
11&(10,10)&\cl{5A}&\cl{5B}\\
17&(16,16)&\cl{8A}&\cl{8E}\\
19&(6,\text{even})&\cl{3A},\cl{3B}&\cl{3C}\\
19&(18,\text{even})&\cl{9A}&\cl{9B}
\end{array}
\]
At eleven the failing projection to $M_{12}.2$ has order ten or twelve. Since $m$ is the least common multiple of the projected order and $a$, the case $m=60$ reduces to the fifth power. For $(10,2),(12,2)$ the projection necessarily has order $m$. In $(10,10)$ the passing columns project to position $13$ and the failing ones to $17,18$ (\texttt{modulus.py}, \texttt{residues.py}).

At seventeen and nineteen use the two overgroups in Proposition~\ref{prop:linecount}. Each has one class of elements of the prime order in question and gives the full centralizer, of order $2856,1140$ respectively. Thus each contains the full normalizer, by conjugating a generator back within the overgroup. Read the projections by conjugation on the simple centralizer factor. For the indicated orders the outer columns partition according to the square types in the table. The failing projections have orders eight and six, respectively. All other cases pass by Theorem~\ref{thm:pf} and the simultaneous projections of Theorem~\ref{thm:121}.

These square types separate by the Brauer trace on weight two away from the prime dividing $|h^2|$. At that prime use the prime line test, the cyclic eight test of Theorem~\ref{thm:binarytest} or the cyclic nine test of Theorem~\ref{thm:onemodule}, as appropriate. This proves sufficiency for both assertions, including the vacuous case $U=\varnothing$ in the corollary.

\lead{Pairs agreeing at every other prime.}
Here is the comparison for the converse. Suppose
$H=\langle b\rangle\rtimes\langle h\rangle$ with $|b|=p$ prime, $(p,|h|)=1$, and $h$ acting with order $a>1$. Two lattices which agree up to isomorphism on
\[
               \langle h\rangle,\qquad
               \langle b,h^a\rangle
\]
at a prime $\ell\ne p$ agree on $H$ over $\Z_\ell$. Indeed extend by unramified scalars to split the $p$th roots of unity. The nontrivial eigenspaces for $b$ occur in orbits of size $a$. Each orbit sum is induced from the corresponding eigenspace on the second subgroup. Hence these sums agree. On restricting to the first subgroup, cancellation now shows that the trivial eigenspaces agree as well. They are inflated from the first subgroup, proving the assertion after extension. Restrict scalars and cancel equal multiplicities by Krull--Schmidt. This works also when $\ell$ divides $a$ or the order of $h^a$.

For each of the five primes we give two embeddings of the same group with opposite answers in (2), agreeing in every grade over every $\Z_\ell$ for $\ell\ne p$. At two take $BBB_{16}$ and $BBB_4$. At three take the two $BCCC$ planes matching the marked $B$ line. In each case the marked elements are pairwise conjugate. Use semisimplicity and lifting as in Corollary~\ref{cor:leastmodulus}. For the other three primes use the following ordinary positions in the indicated normalizer of Proposition~\ref{prop:linecount}:
\[
\begin{array}{c|rr|rr|c}
 b&m&a& h\text{ passing}&h\text{ failing}&\text{Monster class of both}\\\hline
 \cl{5A}&8&4&151&150&\cl{8D}\\
 \cl{7B}&6&6&66&69&\cl{6F}\\
 \cl{13A}&12&12&68&72&\cl{12I}
\end{array}
\]
In each row all proper divisor powers pass the line test and the complements pass the cyclic test. The failing positions are on the list of that proposition. For the passing positions the projections at five and thirteen are $53$ in $\mathrm{HN}.2$ and $11$ in $L_3(3).2$, respectively. At seven use the even polynomial test of Theorem~\ref{thm:normalizer}. This proves the two opposite answers by the line calculation.

For clarity, these data can be reproduced without choosing generators of the multiplier groups. In each normalizer the marked $p$-class has size $p-1$ and is unique of that size at order $p$. A prime-to-$p$ element $u$ centralizes the line if and only if the class of $u^p$ occurs as the $p$th power of a class with $p$-part in this marked class. Indeed in the forward direction multiply $u$ by $b$, and conversely a prime-to-$p$ element is a power of its $p$th power. Test this for each divisor power of $h$ to obtain $a$. The fusions, positions and power checks for both parts of the theorem are in \texttt{modulus.py}.

Adjust the complement generator by a unit power to match the multipliers. This is possible since $\F_p^\times$ is cyclic and units modulo $m$ surject onto units modulo $a$. Each displayed Monster class of $h$ is rational, so the actions still agree on the marked complement. At seven and thirteen the second subgroup in the comparison is the original line. At five it is cyclic of order ten, with generator $bh^4$ of type $\cl{10B}$ in both cases, since $b$ has type $\cl{5A}$ and $h^4$ has type $\cl{2B}$. The two actions on this subgroup are again conjugate with the given markings. Thus the comparison applies in every grade.

When $p\nmid N$, reducing at the prime powers in $N$ and using the Chinese remainder theorem therefore gives identical graded modules modulo $N$. Each pair differs at the indicated prime alone, even with localization allowed. Hence (3) forces (4), proving the theorem, and the corollary requires $N_U\mid N$.

When $N_U=1$ and $U$ is nonempty, exclude $N=1$ by two embeddings of the same group with opposite answers.
\begin{itemize}
\item At eleven use positions $76$ and $80$ of its line normalizer. Both have $m=a=10$ and their squares have the two types in the table.
\item At seventeen fix a generator of the multiplier and choose an outer involution or an element of order eight in $\Aut\GL_3(2)$. Both complements have $m=a=16$.
\item At nineteen choose in $S_5\times C_9$ a transposition or its product with a disjoint three-cycle, and use in either case a second component of order three. Both have $m=a=6$.
\end{itemize}
Use the row corresponding to any prime in $U$. Existence and the stated multiplier orders follow from the simultaneous projections in Theorem~\ref{thm:121}. Other retained primes cannot change the answer because they do not divide these group orders. If $U$ is empty the assertion always holds. This proves the corollary.
\end{proof}

\subsection{Where each residue characteristic becomes necessary.}

We can sharpen the modulus test if the group orders are restricted.
For example, one may impose a bound on the order or allow only
subgroups whose orders divide a given integer. In the latter case
the second entry in a row of the following table can matter even
when the first does not.

\begin{thm}\label{thm:threshold}
Let $\mathcal D$ be any set of positive integers closed under divisors,
and use the coefficient ring and set $U$ of Corollary~\ref{cor:localizedmodulus}.
For each $p$ let $A_p,B_p$ be the following sets of orders.
\[
\begin{array}{r|l|l}
p&A_p&B_p\\\hline
2&4&4\\
3&6,9&9,12\\
5&20&40,60\\
7&42,56,140&42,56\\
11&110&\varnothing\\
13&52&156\\
17&272&\varnothing\\
19&114&\varnothing
\end{array}
\]
For all $G\le\M$ of order in $\mathcal D$, the abstract group and
$L_2/NL_2$ decide the universal genus-zero assertion over the chosen
ring exactly under the following conditions, for each $p\in U$:
\[
      A_p\cap\mathcal D\ne\varnothing\ \Longrightarrow\ N>1,
 \qquad
      B_p\cap\mathcal D\ne\varnothing\ \Longrightarrow\ p\mid N .
\]
The same conditions apply with all graded modules allowed.
In particular for the integral question and $|G|\le L$ the least
modulus is
\[
\begin{array}{c|rrrrrr}
 L&1\text{--}3&4\text{--}8&9\text{--}39&40\text{--}41&42\text{--}155&156\text{ and above}\\\hline
 N&1&2&6&30&210&2730 .
\end{array}
\]
\end{thm}

\begin{proof}
We first prove the necessity of the prime divisibilities. In addition
to the two elementary planes used in the proof of
Theorem~\ref{thm:2730}, use the following six comparisons, including
the three already used there. Keep its notation $b,h,m,a$.
\[
\begin{array}{c|rr|rr|cc}
 b&m&a&\text{pass}&\text{fail}&h&bh^a\\\hline
 \cl{3A}&4&2&175&174&\cl{4B}&\cl{6A}\\
 \cl{5A}&8&4&151&150&\cl{8D}&\cl{10B}\\
 \cl{5A}&12&4&148&147&\cl{12C}&\cl{15A}\\
 \cl{7B}&6&6&66&69&\cl{6F}&\cl{7B}\\
 \cl{7A}&8&2&138&136&\cl{8B}&\cl{28B}\\
 \cl{13A}&12&12&68&72&\cl{12I}&\cl{13A}
\end{array}
\]
The numerical positions are in the line normalizers. For the last
column take the classes with $p$-part in the marked line class and
$p$th power in the class of $h^{ap}$. In each instance they give
one rational Monster class. The class of $h$ is rational as well.
All proper divisor powers pass the line test, and the complements
pass the cyclic test. Thus the two actions give identical modules
in every grade away from $p$, as proved above. Only the indicated
label differs. This accounts for every entry of $B_p$.

\lead{The orders left when $B_p$ is avoided.}
Work at one $p\in U$ with $B_p\cap\mathcal D=\varnothing$. For
$p=2$ all local failures have order divisible by four. For $p=3$
the only remaining minimal failures have a normal line, by
Theorem~\ref{thm:121}. For $p\ge5$ the nonlinear Sylow tests are
intrinsic to the abstract group by Theorem~\ref{thm:oddrestriction}.
At $11,17,19$ the preceding proof gives the line test in any
residue characteristic. At the remaining odd primes the following
table lists all further rejections. Test the lines with each cyclic
complement, in increasing order of $m$, after passing the tests
on the proper divisor powers.
\[
\begin{array}{r|rr|l}
p&m&a&\text{reject when}\\\hline
3&2&2& b\in\cl{3A},\ h\in\cl{2A}\\
3&10&2& b\in\cl{3A}\\
3&22&2& b\in\cl{3A}\text{ or }\cl{3B}\\
5&4&4& b\in\cl{5B}\text{ or }h\in\cl{4A}\\
7&10&2&\text{always}\\
7&20&2& b\in\cl{7B}\\
13&4&4& b\in\cl{13B}\\
13&8&4& b\in\cl{13A}
\end{array}
\]
To reproduce the table, keep the prime-to-$p$ columns of the
normalizers of Proposition~\ref{prop:linecount}, with the correction
at position $117$ of $\mathrm{Fi}_{24}'.2$ for the local question.
Discard $m$ if $pm$ is divisible by an order in $B_p$. For each
remaining column test the proper divisor powers first, then use
the normalizer test at the column itself. At $\cl{3C}$ nothing
is rejected. The check \texttt{threshold.py} verifies the table
also on all the passing columns in the other rows. The labels in
the last column are available from any one residue field by the
prime tests, the distinct weight-two traces for order four and the
binary test at that order. This proves sufficiency when $N>1$,
using Theorem~\ref{thm:onemodule} at the primes dividing $N$.

\lead{When the abstract group suffices.}
If $A_p$ is avoided then $B_p$ is avoided too. For $3,5,13$ all the
orders in the last table are now excluded. At seven only $(10,2)$
can remain, and it always fails. At eleven only $(12,2)$ can remain
among minimal line failures, again automatic. At seventeen and
nineteen none remains. This proves sufficiency at $N=1$.

For the converse it remains to separate the entries of $A_p$ not
already in $B_p$. At order six use positions $173,172$ over
$\cl{3A}$. At twenty use $143,144$ over $\cl{5A}$. At $140$ take
position $144$ over $\cl{7A}$ and $46$ over $\cl{7B}$, both with
$m=20,a=2$. At $52$ take $73$ over $\cl{13A}$ and $43$ over
$\cl{13B}$, with $m=a=4$. The first passes and the second fails
in each pair. The complements pass and all proper divisor powers
pass the line test. At $11,17,19$ use the comparisons proving
Corollary~\ref{cor:localizedmodulus}. In the order-$272$ comparison
a binary obstruction is also present on the failing side. The
passing side has no obstruction at any prime. Thus simultaneous
requirements from other primes cannot invalidate the comparisons.
\end{proof}
\parttop{XIII}{Adams operations and generation}{Adams operations and generation}{The universal genus-zero question is settled in the preceding parts subject to the local proofs. A further question concerns the ring itself. We study how the Adams operations on the grades detect failure of finite generation, and where they do not.}

\section{Periodicity despite failure at order eight}\label{sec:adams}

The fourth power of an order-eight element controls the possible lattices rather more tightly than a bound on the number of values of a species would suggest. The following addresses two questions from \cite[\S7]{CU}.

\begin{thm}\label{thm:period}
For each of the six types of cyclic subgroup of order eight the Adams operations on the grades, over either $\Z$ or $\Z_2$, have least common period $16$. This includes $\cl{8E}$. The period $16$ remains a period after any scalar extension. For each type other than $\cl{8A},\cl{8E}$ the Moonshine subring over $\Z$ or $\Z_2$ is finitely generated as an abelian group.
\end{thm}

\subsection{A finite list for the grades.}
For $G=C_8$ and $H=\langle g^2\rangle$ work first over $\Z_2$. Write $[I]$ for the cyclic lattice defined by the polynomial $\prod_{i\in I}\Phi_{2^i}$, writing subsets of $\{0,1,2,3\}$ as strings. Thus the unit and the sign are $[0]$ and $[1]$. We usually omit the brackets in tables. The seven lattices of the smaller list at order four are
\[
   0,\ 1,\ 2,\ 01,\ 012,\ 02,\ 12
       \qquad(A,B,C,E,D,C_A,C_B).
\]
Write $u$ for the subgroup of $[01]\oplus[2]$ obtained by equating the two augmentations modulo two, and $v$ for its dual. They are the other two indecomposables of \cite[\S6]{CU}. For example, the projection of $u$ to each factor is onto. Any rational equivariant idempotent acts by $0,1$ on each rational character component. Its action on $[01]$ must be integral, so its two line values agree, and the gluing forces equality with the remaining value. The dual is different, as one sees by the two ranks on the character components of the gluing to $[2]$, or by the converse description of the dual as an overlattice of $[01]\oplus[2]$ obtained by adjoining half the sum of the two socle lifts. Indeed its projection to the first factor now splits as two lines, whereas that of $u$ is indecomposable. Both reduce to blocks $1+3$ for $g-1$.

Consider the following two lists of $\Z_2[G]$-lattices:
\[
\begin{array}{ll}
\mathcal I &\text{all nine inflations from }G/\langle g^4\rangle,\\
\mathcal J &\text{inductions from }H\text{ of the seven smaller types, namely}\\
           &01,\ 2,\ 3,\ 012,\ 0123,\ 013,\ 23.
\end{array}
\]
Induction here substitutes $x^2$ for $x$. All the cyclic lattices are indecomposable already by their reduction. The two lists span a ring. Indeed, restriction to $H$ of an inflation is an involution lattice, while restriction of an induction gives two copies. Use the projection formula and the seven-type tensor table of \cite[\S6]{CU}.

Every grade is a sum of lattices from these lists, with possible additions at $\cl{8A},\cl{8E}$. To see this, use Lemma~\ref{lem:inflate} at $t=g^4$. In a positive grade nothing further is needed. In a negative grade the lattices are the kernels of minimal free covers of the inflations, together with free summands. Indeed the kernel of a free cover of a direct sum is stably the sum of the kernels, and Krull--Schmidt applies. For a cyclic lattice the kernel of its one-generator cover is the complementary string. If the final iterated Tate dimension is zero, the inflation reduces to blocks of lengths two and four only. In fact for a binary cyclic group of order four, the indecomposable blocks of lengths $1,2,3,4$ contribute $1,0,1,0$ to this dimension. The only possibilities are then $01,2,012$, whose complements belong to $\mathcal J$. This covers the odd weights of $\cl{8B},\cl{8D},\cl{8F}$ by the product formulas for $K_8,V$ and the unsigned series for $\cl{8F}$, respectively. The case $\cl{8C}$ has no negative grades. At $\cl{8A}$ the negative grades allow $B,C_B,D$ before taking the kernel. Thus allowing
\[
                    123,\quad 023,\quad 03,\quad 13
\]
suffices for this case, even with sign twists included. Each pair consists of two twists of one lattice. At $\cl{8E}$ this argument alone must allow all four extra strings and also
\[
                  U=\Omega_G u,\qquad U^*=\Omega_G v ,
\]
where $\Omega_G$ takes a minimal free kernel. Indeed $f_{\phi_3}$ has coefficient $32$ in weight three. In particular a vanishing argument for odd weights would be incorrect here. Duality on kernels follows from the two-periodic resolution of the unit and cancellation. The two new types are indecomposable, since the syzygy equivalence on nonfree modules preserves indecomposability. They have equal multiplicities on the grades, as do $u,v$. We give a separate argument excluding these pairs entirely at $\cl{8E}$ in Section~\ref{sec:8osc}. The period calculation below is valid even before that additional restriction.

\subsection{The exterior calculation.}
Put $B=[1]$, $c=[12]$, $I=[123]$, $X=[03]$, $Z=\bigwedge^2 X$. Put $W$ equal to the congruence gluing of $[01]$ and $[3]$ by their two augmentations modulo two, as for $u$. All cyclic lattices in the lists are self-dual. For instance, the top-coefficient functional, applied to the product in the monic quotient, gives a perfect pairing and the involution $x\mapsto x^{-1}$ changes one argument to its contragredient. Here are the computations needed beyond \cite{CU}:
\[
\begin{array}{c|cc}
 U&\bigwedge^2 U & \bigwedge^3 U\\\hline
u & [02]+[12]&v\\
{[013]}&B+[013]+[0123]&2[01]+2[0123]\\
{[23]}&1+[013]+[0123]&2[2]+2[0123]\\
I& X+2[0123]&c+4[0123]
\end{array}
\]
The determinants in this order are $B,B,1,B$. Also
\[
\begin{aligned}
 Bu=u,\quad cu&=v+2[012],\quad u^2=uv=u+v+2[012],\\
 XZ&= Z+2[3]+4[0123],\\
 Z^2&=W+W^\vee+2[012]+10[0123],\\
 WZ&=2Z+2[3]+4[0123].
\end{aligned}
\]
We include a small reproducible check in \texttt{adams8.py}. It uses integral companion matrices and minors. For each claimed decomposition it constructs an intertwiner modulo $16$ from the indicated direct sum, then checks every matrix entry and full rank modulo two. For any integral lift of such a matrix, sum its eight translates and divide by eight. This gives an integral equivariant matrix over $\Z_2$ congruent to the original one modulo two, proving the isomorphism. This check uses no criterion based solely on reduction modulo two.

It follows at once that the span of $\mathcal I,\mathcal J$ is closed under exterior powers of its actual sums. For $[3]$ and $[0123]$ this follows from the signed or ordinary permutation basis by forming subsets. The stabilizer of a proper nonempty subset is proper in each transitive permutation action on the underlying lines. In degree four on $[3]$ and degree eight on $[0123]$ use the determinant. The other induced types use the table or belong to $\mathcal I$. Hence the span is closed under all Adams operations by Newton's formulas and additivity. This proves the finite-rank assertion locally for the four types claimed. For integral coefficients use the finite kernel of Lemma~\ref{lem:Reiner}. Any direct summand over $\Z$ maps to a sum of local summands, as required.

\subsection{Keeping nilpotents in the period calculation.}
We write $\lambda_U(t)=\sum(-t)^i[\bigwedge^i U]$. The coefficients of $-t\lambda'_U/\lambda_U$ in positive degrees are the Adams operations. To prove periodicity for $C_{2^r}$ in its local split ring, work over $\Q$ and check restriction to the index-two subgroup and the quotient by the additive span of inductions from it. These two tests together are faithful: multiplication by half the induced trivial module is the identity on the induced ideal and factors through restriction. The local additive group is torsion-free.

The smaller seven types on $C_4$ have period dividing eight by \cite[Proposition~6.6]{CU}. The sum $u+v$ has the same property. On restriction this follows from the involution calculation. Modulo inductions from $C_2$ we have $B^2=c^2=1$ and
\[
      u^2=uv=v^2=u+v,\quad cu=v,\quad Bu=u.
\]
Split by the two signs. With $u+v=4$ one has $u=v=2$, $B=c=1$, and $\lambda_u=\lambda_v=(1-t)^2(1+t^2)$. On the complementary component $u+v=0$ (these are the two idempotent pieces since $(u+v)^2=4(u+v)$), and $u^2=0$. Here
\[
                 \lambda_u\lambda_v=(1+(1+B)c\,t^2+B t^4)^2.
\]
The expression inside the square is $1-t^4$ or $(1\pm t^2)^2$. Thus the possible nilpotent cancels on a self-dual grade. Indeed $u,v$ have equal multiplicities by Krull--Schmidt. This proves the required period on every inflation contribution.

Now compute modulo inductions from $H$ in $G$. The restrictions of the actual grades have period dividing eight by the order-four result. The two size-six induced types have exterior polynomials $(1+B t^2)(1+t^4)$ and $(1+t^2)(1+t^4)$, respectively. The signed four-cycle gives $1+t^4$ and the regular gives $1+B t^8$. For the latter, among subsets in intermediate degrees only proper stabilizers occur. The inflations are covered by the preceding paragraph, using the entire inflation algebra before passage to this quotient.

For the two extra tests and their sign twists observe that $I^2=c^2=1$, $X=Ic$ in this quotient, because tensoring with the augmentation ideal gives the kernel up to free summands. The table and duality give
\[
                      XZ=Z,\qquad Z^3=4Z.
\]
Hence split by $I,c,B=\pm1$ and $Z=0,\pm2$, using polynomial idempotents. We get
\[
\begin{aligned}
\lambda_I &= (1-It)(1+Xt^2)(1+Bc\,t^4),\\
\lambda_X &= 1-Xt+Zt^2-Zt^3+Xt^4-t^5.
\end{aligned}
\]
For $Z=0$ the second polynomial is $(1-Xt)(1+Xt^4)$. For $Z=\pm2$ we have $X=1$ and it is $(1-t)(1\pm t^2)^2$. Sign twists substitute $Bt$ for $t$. All factors have roots of order dividing sixteen, and only the regular module here needs the full sixteen. The calculation for $U+U^*$ in Section~\ref{sec:closure} gives period dividing eight. The regular contribution actually needs period sixteen on every grade with free summands: the full iterated Tate dimension kills inductions (the last involution permutes the two cosets) and sends $B$ to one, so $1+t^8$ contributes $-8$ and $8$ in degrees eight and sixteen. All other terms have period dividing eight. A grade with a free summand exists, for instance by the sign and dimension test at weight two. This proves the period statement locally.

For completeness the genus kernel vanishes at $C_8$ over $\Z$. The argument of Lemma~\ref{lem:Reiner} reduces it to rank-one locally free lattices over $\Z[C_8]$. Use the pullback of $\Z[C_4]$ and $\Z[\zeta_8]$ over $\F_2[C_4]$. Both projections onto the common finite ring are surjective, and the pullback assertion follows by taking the quotient by the two factors $x^4-1,x^4+1$. The cyclotomic ring has class number one by Minkowski's bound (at most $2.44$, with the unique prime above two principal). Its units map onto all eight units of $\F_2[C_4]$: use $x$ and $1+x+x^2$, the latter lifting to $(1-\zeta_8^3)/(1-\zeta_8)$. Similarly for the preceding two doublings use the Gaussian units and the trivial binary unit group, respectively. Inductively a projective line is free on each side, and its two generators can therefore be made to agree on the intersection. This proves freeness by tensoring the pullback sequence with the projective line. The integral equalities follow, and base change gives period dividing sixteen. This proves Theorem~\ref{thm:period}.

\section{The oscillator restriction at the bad cyclic eight}\label{sec:8osc}

We now remove the unknown kernels in the one case where they could intervene. A feature of this calculation is that we can use the threefold comparison even though there is no such normalizing rotation needed in the obstruction itself.

\begin{thm}\label{thm:8strings}
For a generator of Monster class $\cl{8E}$, all indecomposable summands of all the grades over $\Z_2$ are polynomial strings. In particular we may apply the finite closure calculation of the following section at this class as well.
\end{thm}

Work over $\Z_2$ or an unramified extension, and write $P=\langle g\rangle$ of order eight, $t=g^4$, $a$ the image of $g$ modulo $t$. Call an individual lattice pure when its restriction at $t$ consists of regular summands and at most one of the two kinds of lines. By Lemma~\ref{lem:inflate}, for a pure lattice $Y$ we can take a lattice $X$ over $C_4$ with
\[
                 \T_t(\bar Y)=\bar X .
\]
Here bars on lattices denote reduction. We use the following elementary rules.
\begin{itemize}
\item If $\bar X$ does not have Jordan blocks of \emph{both} lengths one and three, $Y$ is a sum of strings. Indeed this excludes $u,v$. If $\dim\bar X<8$ and $Y$ is self-dual the same conclusion holds even in the presence of both lengths. The two exceptional types or their kernels would have to occur in dual pairs by cancellation.
\item A tensor product of sums of strings is a sum of strings. To see this without a closure computation, use the pure pieces separately. The seven string types at four are closed up to sums under tensor product, by the projection formula and the augmentation identity. At eight take inflations, then the augmentation factor when needed. Its square is trivial up to regulars and its product with an inflated string is the complementary string up to regulars.
\end{itemize}

\begin{lem}\label{lem:osctate}
Let $B$ be an integral two-adic lattice with only negative lines and regulars at $t$, and $B^t$ its fixed lattice. For the typical oscillator $W$ of Section~\ref{sec:threefold}, there is an isomorphism over $\F_2$ with residual $a$-action
\[
      \T_t(\overline{W(B)})\simeq
      \bigwedge\nolimits^\bullet\T_t(\bar B)
                     \otimes \overline{W(B^t)}[2],
\]
where the first generators have degree one and $[2]$ doubles all degrees. Each degree of $W(B)$ is pure at $t$.
\end{lem}
\begin{proof}
Take a basis for the negative lines and permuted pairs for the regulars. The algebra on a negative line has Tate basis $1,Y_0$ by the two-alphabet calculation in Lemma~\ref{lem:Wsyz}. More explicitly, present it by imposing zero sum of two exchanged alphabets. The higher sum coordinates on Tate set the individual pair products equal to zero, successively and regularly, and the first sum coordinate then gives the shifted unit. The degree-one class is the negative line itself. Trivial and negative multiplicities at $t$ are therefore zero above degree one. For each exchanged pair the surviving classes are the equal monomials in the two alphabets, in doubled degrees, with positive sign. Tensoring proves purity, with sign given by the parity of the total degree.

The maps to Tate are canonical. Use degree one on the first factor, whose squares vanish by the negative-line calculation. For $z\in B^t$ take the even coefficients of its typical generating series from Section~\ref{sec:threefold}, in their original degrees. For a norm $z=y+ty$ of a basis vector in a permuted pair this series is the product of the series on $y,ty$. Only matching powers survive, so the resulting series in doubled degrees has the usual typical coordinates, now the products of the corresponding paired variables. One can also recover the coordinates recursively from the coefficients of powers of two. The norms form a basis of $B^t$. All changes of this basis respect the assignment by the product and binomial laws for the generating series, since its odd terms vanish in Tate. This proves equivariance, including for an action mixing the original line and pair coordinates. We use this calculation for $B$ defined over $\Z_2$, extending coefficients afterwards.
\end{proof}

\begin{lem}\label{lem:typical8}
For any of the strings
\[
                      123,\quad 023,\quad 03,\quad 13,\quad 23,\quad 013
\]
all degrees of $W(B)$ are sums of strings.
\end{lem}
\begin{proof}
These strings are the respective complements of $0,1,12,02,01,2$ in $0123$. Hence they are negative at $t$ and the first factor in Lemma~\ref{lem:osctate} is the exterior algebra of one block of length $1,1,3,3,2,2$ respectively. The fixed lattice $B^t$ is the string obtained by deleting the last digit, since multiplication by $\Phi_8$ on the polynomial presentation gives this kernel.

For the first two strings $B^t$ has length three and is negative at $a^2$. Thus each degree of $W(B^t)$ is pure at $a^2$ by the same argument. On reduction a positive such lattice has only blocks of sizes $1,2,4$ and a negative one only $2,3,4$. There is only one possible degree in this factor for each total degree, giving the assertion.

For $013$ both factors in the formula factor through $C_2$, excluding all blocks of length three. For $23$, the fixed lattice is the Gaussian module. Its typical algebra after Tate at $a^2$ is exterior on the binary block of size two, since both lines are negative and there are no regulars. Taking Tate at $a$ leaves dimensions $1,0,1$ in degrees zero to two. The first factor of Lemma~\ref{lem:osctate} gives the same final counts. Thus the final two Tate operations on the right of that lemma give $(1+z^2)(1+z^4)$ in the degree variable $z$. Each odd Jordan block would contribute one, so the two odd lengths cannot occur together.

For $03$, put $Q(z)=\prod_{i\ge0}(1-z^{2^i})^{-1}$. Taking just the $a^2$ Tate dimension on the right of Lemma~\ref{lem:osctate} gives
\[
                    (1+z+z^2+z^3)Q(z^2).
\]
Indeed the exterior powers of the block of length three have lengths $1,3,3,1$. The trace of $g$ on $W(B)$ is the very same series: it is $Q(z)(1-z^4)$ by the primitive coordinates and $\prod_{i\ge0}(1+x^{2^i})=(1-x)^{-1}$. Thus in each degree the absolute trace at $a$ on $X$ is already the Tate dimension at $a^2$. The first inequality in Lemma~\ref{lem:trace8} excludes the two exceptional types (each has trace zero and contributes two to this dimension).

For $13$ the second factor now comes from a negative line on which $a$ acts as a sign. Its degrees $j\ge2$ are free for that involution, so give only even blocks after tensoring: tensoring an induced module stays induced, and induction to $C_4$ doubles binary block lengths. Only $j=0,1$ remain. An overlap between the two odd block lengths therefore requires total degree $2$ or $3$, and in each of these the entire space on the right has dimension four. The polynomial string is self-dual and the perfect oscillator pairing in Section~\ref{sec:threefold} gives self-duality in each degree. The small-dimension rule proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:8strings}]
Take the two-part of $\cl{24I}$. This is our $\cl{8E}$, commuting with $b$ of type $\cl{3B}$. Use the lattice and twisted models at three from Section~\ref{sec:threefold}, over the unramified ring containing the cube roots of unity.

Here is the required power check on the isometry of $\La$. In the table $3^{1+12}:6.\mathrm{Suz}.2$ position $195$ lies over position $112$ of the three-normalizer, fusing to $\cl{24I}$. Its three-part projects to position $2$ and its two-part to $111$ of the normalizer, with image $32$ in $2.\mathrm{Suz}.2$. This last position belongs to $2.\mathrm{Suz}$ and has centralizer order $256$ in the extension by the outer automorphism. We need no choice between possible identifications of this quotient. Among inner positions of order eight only $31,32$ have this centralizer order. Their order-eight lifts to $6.\mathrm{Suz}.2$ have positions $60,63$, with natural traces on $\La$ at powers $1,2,4$ equal to
\[
                            (\pm4,0,-8).
\]
These assertions follow from the fusions to $2.\mathrm{Co}_1$ and the natural character \cite{CT}, with a replay in \texttt{eightosc.py}.

The fourth power on $\La$ is conjugate to $-x$ by its class, hence has only negative lines and regulars locally at two. Recall that $x$ permutes the site basis and has trace eight. In Lemma~\ref{lem:inflate} the residual lattice for $\La$ therefore has rank eight, trace $\mp4$ at $a$ and trace zero at $a^2$. Its rational $a^2$-fixed space has dimension four, on which $a$ is scalar. This excludes $u,v$, each having both signs on this space. Taking complements in $0123$ leaves precisely the possibilities of Lemma~\ref{lem:typical8}, the signed four-cycle $3$ and regulars. The latter two also work for $W$: regulars give permutation monomials, and for $3$ the Tate formula has just the exterior factor on a regular block of length four, again giving permutation modules. By Krull--Schmidt these same lists suffice on the rotation eigenlattices, since the strings remain indecomposable. Direct sums turn into tensor products for the oscillator algebra.

In the untwisted sector take the tensor product with the momentum module and then the required direct summand by averaging at three. Each momentum orbit is monomial with stabilizer character of order at most two (there are no higher two-power roots of unity in the coefficient ring). Such a lattice is a sum of strings. In the twisted sectors we must also check $S_r$. Its endomorphism lattice is permutation: the Heisenberg operators form a basis and conjugation permutes their labels up to cube roots of unity, which can be removed on each orbit since the stabilizer is a two-group. It follows first that $S_r$ is pure at $t$, since opposite signs would produce negative lines in its endomorphism lattice. Moreover $\T_t(\bar S_r)$ cannot have blocks of both lengths one and three. Otherwise tensoring with its dual gives a block of length three in the endomorphism Tate space, whereas a permutation module gives a permutation Tate space. Here the Tate tensor isomorphism commutes with residual actions. Thus $S_r$ is a sum of strings as well. Apply Proposition~\ref{prop:tw3} and the tensor rule. Descending to $\Z_2$ gives the conclusion, since restricting scalars gives copies and the strings are defined there.
\end{proof}

\section{A finite exterior calculation at order eight}\label{sec:closure}

\begin{thm}\label{thm:c8finite}
For every cyclic Monster subgroup of order eight the integral Moonshine ring is finitely generated as an abelian group, of rank at most $45$. The bound holds also at two. More generally, suppose every Sylow subgroup of $G\le\M$ at an odd prime $p$ is cyclic of order dividing $p^2$, and a Sylow two-subgroup is one of
\begin{itemize}
\item a cyclic group of order at most eight, including $\cl{8E}$,
\item a four-group of type $AAA,ABB$ or $BBB_{16}$, or
\item the group $E_*$ of Theorem~\ref{thm:elementary}.
\end{itemize}
Then $\Rep^\natural_\Z(G)$ is finitely generated as an abelian group.
\end{thm}

The ambient order-eight ring has infinite rank \cite{HR}. Thus one needs to control actual constituents and the operations, including the effect of applying the operations to products.

\subsection{Certificate for the bound.}
Reduction modulo $16$ embeds the local split ring of finite lattices of $C_8$ in the split ring of finite modules free over $\Z/16$. Indeed if the images of two lattices agree there, they are isomorphic there by Krull--Schmidt. Averaging a lift as in Section~\ref{sec:adams} gives the isomorphism over $\Z_2$. Exterior powers and hence the Adams operations commute with reduction.

In $\cl{8A}$ all local grade summands are among the fifteen nonempty strings in the four symbols. In particular equality in the $\cl{8A}$ test excludes $u,v$ also in the positive grades. The same containment holds at $\cl{8E}$ by Theorem~\ref{thm:8strings}. The other four cases already have a smaller bound from the lists $\mathcal I,\mathcal J$ in Section~\ref{sec:adams}. We give a finite list of matrices modulo $16$ containing these strings and closed under tensor products and exterior powers up to direct sum. No lifting assertion for auxiliary matrices is needed. In \texttt{eightclosure.py}, \texttt{ORBITS} and \texttt{HEX} give the full data. The strings use the companions in \texttt{adams8.py}. The remaining representatives are matrices with one hexadecimal digit per entry. They have dimensions
\[
    6,\ 10,\ 6,\ 10,\ 8,\ 13,\ 11,\ 15,\ 9,\ 8,\ 16,\ 16.
\]
Including signs and contragredients gives $45$ entries with sum of dimensions $400$. We check the eighth powers, the identifications under sign and dual, and determinants in $\{1,-1\}$. The following counts summarize the certificate.
\[
\begin{array}{lrr}
       &\text{direct computations}&\text{cases covered}\\\hline
  U\otimes V &297&2025\\
  \bigwedge^r U,\quad 2\le r\le\lfloor\dim U/2\rfloor&62&149
\end{array}
\]
In the first row use symmetry, sign, and simultaneous duality. In the second, a sign twist contributes the $r$-th power of the sign, and duality commutes with exterior powers. Upper degrees follow by tensoring the dual exterior power in complementary degree with the determinant. The file \texttt{eightclosure.txt} records every direct decomposition.

Here is the verification method. All matrices act on columns.
\begin{enumerate}
\item For a proposed summand $U$ of $W$ find matrices of equivariant maps in both directions by solving the commutation equations modulo $16$. One can use generators lifting binary Jordan generators for $T=g-1$, with their $T$-strings as a basis. Impose the relation given by $T$ on the last member of each string. The program selects batches $U^k$ and verifies the maps by multiplication. The composite on $U^k$ must be nonsingular modulo two. The quotient by the image can therefore replace $W$. A search heuristic using a line in the binary socle merely chooses maps for this test.
\item For a summand with relation $g^d=\pm1$, $d=2,4,8$, use vectors and linear forms obeying the relation. The former give maps from the cyclic module. A form gives a map back by recording its translates with the prescribed sign. Testing the pairing of the forms with $T^{d-1}$ of the vectors modulo two tests invertibility on the socles of the cyclic blocks. Indeed on a block the binary socle is the constant vector in the cyclic basis and a translate of the form has the same value there. Injectivity on the socle suffices since the modules have finite length. For $d=8$ all vectors and forms are eligible.
\item For the large exterior powers first remove regular modules. In a Jordan basis modulo two, split the subsets by the number selected in each block. Within each such space choose standard vectors $e_a$ for which $T^7 e_a$ form a basis of the image of $T^7$. Their eight-term strings are independent and give split regulars by the preceding test. Complete the strings by standard vectors $e_b$. Lift the generators and use their \emph{actual} strings modulo $16$. Their basis matrix is invertible by reduction. To compute the quotient, express each $g e_b$ in this basis, solving for four successive binary digits by subtracting the lift of each digit before dividing by two. Keep the $e_b$ coordinates. Matrix action on the exterior power is by elementary shears and scalings on subsets, including the reordering sign. Thus even $\binom{16}{8}=12870$ requires no table of minors.
\end{enumerate}
At each division into summands one checks that the dimension is accounted for, with zero final remainder. The semiring of sums of these matrices is therefore closed under tensor and exterior powers, by the exterior formula for a sum. Its additive span is closed under Adams operations by Newton's identities and additivity. This proves the local assertion. The integral one follows by restriction to the local ring and Lemma~\ref{lem:Reiner}.

\subsection{A period check without the oscillator restriction.}
For the periodicity calculation we extend the list by ten matrices, in five pairs interchanged by duality. The modules in the first two pairs are $u,v,U,U^*$. In particular $I\otimes u$ gives $U$ after removing two regular copies (there are two binary Jordan tops on $u$, so its minimal kernel has rank $12$). With $W$ as in Section~\ref{sec:adams}, the third and fourth pairs are represented by the rank-$16$ remainders in $u\otimes W$ and $u\otimes W^*$ after removing terms on the original list. The fifth is given by the rank-$16$ remainder in $\bigwedge^3 U$ after removing terms from the original list and first two pairs. These choices are made explicitly in \texttt{extensionperiod.py}, with $U^*$ denoted by \texttt{V}. The script checks that sign fixes each of the additional terms and verifies the $1000$ further ordered products by the same method as above, as well as the exterior powers needed for $u$ and $U$.

For clarity, \texttt{recur8.py} expands the two decomposition tables under the stated symmetries. It computes each Adams coefficient $a_i$ by
\[
    a_i=(-1)^{i+1}i\lambda_i+
       \sum_{j=1}^{i-1}(-1)^{j+1}\lambda_j a_{i-j},\qquad
       \lambda_j=[\bigwedge^j U]
\]
with $\lambda_j=0$ beyond the rank. It tests
$a_i+a_i^*=a_{i+8}+a_{i+8}^*$ for $1\le i\le24$, coefficient by coefficient in the list. These $24$ successive equalities suffice for the sum with the dual, by the logarithmic derivative with denominator $\lambda_U(t)\lambda_{U^*}(t)$ of degree $24$. This proves the assertion used in Theorem~\ref{thm:period}. No linear independence of the list is required. This calculation closes the list under tensor products and covers the required exterior powers on the actual grade summands. It does not assert closure under arbitrary iterated exterior powers of the ten additional entries.

\subsection{Passing to other groups.}
For each $p\mid |G|$ let $P$ be a Sylow $p$-subgroup. It suffices to bound the set of local indecomposable $P$-summands obtained from the restrictions of grade summands by taking sums, tensor products and exterior powers. In fact the corresponding operations before restriction generate an additive span containing the Moonshine subring. Each resulting $G$-lattice over $\Z_p$ is a summand of induction of its restriction, since the index is a unit. Induce the finite list and use Krull--Schmidt. Apply the finite-kernel assertion of Lemma~\ref{lem:Reiner} at all bad primes together.

At two for cyclic groups use the $45$-entry calculation above and the smaller lists in Section~\ref{sec:adams}, or finite type below order eight. A finite list after reduction modulo $16$ suffices since the split injection distinguishes the original classes. For the other listed Sylow two-groups the grades are signed permutation lattices by Sections~\ref{sec:V4} and \ref{sec:rankthree}. Their transitive summands are indecomposable, and signed permutation lattices are preserved by both operations by taking products of basis sets and oriented subsets. At odd primes use finite type at $p,p^2$ \cite{HR}. The restriction on the order matters here, since the Monster has elements of order $27$ \cite{CT}. The local statement follows also from the integral one. All rational $p$-adic representations of these cyclic $p$-groups arise over $\Q$, by total ramification. In a rational model take a basis of rational vectors sufficiently close to a basis of a given local lattice, and span their finite orbits over $\Z$. This realizes the lattice locally. The local indecomposable types thus occur on decomposing a finite list. This proves Theorem~\ref{thm:c8finite}.

\section{What a torsion-sensitive evaluation recovers}\label{sec:torsion}

We give a concrete answer to one aspect of \cite[\S7(6)]{CU}. There are two different questions. Does the Moonshine ring contain all the arithmetic ambiguity of a genus? Does that ambiguity actually appear in the sum of the constituents of a grade? For prime-order subgroups the second question is much more restrictive.

Let $\mathcal R(G)$ be the split ring of \emph{finitely generated} integral lattices, and $\mathcal I(G)$ its additive torsion. The natural map from this ring to the convention of Definition~2.1 of \cite{CU} is split injective. Indeed for a torsion-free abelian group of finite rank the dual into $\Z$ embeds into a finite free abelian group by evaluation at a rational basis chosen inside the group. Double dualization therefore gives an additive retraction. This suffices for injectivity, and all the operations on the generators of the Moonshine subring use finite lattices.

\begin{thm}\label{thm:torsion}
For every $G\le\M$ all of $\mathcal I(G)$ lies in $\Rep^\natural_\Z(G)$, already in the additive span of direct summands of any sufficiently large single grade. This finite ideal has square zero. Its module structure over $\mathcal R(G)$ factors through rational representation classes. For the full Monster it contains elements of orders $3$ and $5$, detected by explicit maps to dual numbers in these characteristics.
\end{thm}
\begin{proof}[Occurrence and multiplication]
By Lemma~\ref{lem:Reiner} every element of the genus kernel is $[K]-[F]$ with $F$ free and $K$ a sublattice of finite index prime to $|G|$, locally free. Conversely the genus kernel contains the torsion by local Krull--Schmidt. The lattice $K$ is projective, since a free presentation splits locally at every prime, hence globally by the integral linear equations for a retraction. Both terms are therefore summands of a sufficiently large free module. Use finiteness and Theorem~\ref{thm:uniform}.

For lattices $X,X'$ of the same rational character the finite modules
\[
                 (F/K)\otimes X,\qquad (F/K)\otimes X'
\]
are isomorphic. Indeed at a prime $\ell$ of the index the lattices are isomorphic locally. For instance reduce the ordinary characters on $\ell$-regular elements as Brauer characters and use semisimplicity, then lift an isomorphism by averaging. Alternatively the orders at these primes are products of matrix algebras over unramified rings. Since $F\otimes X$ and $F\otimes X'$ are free, Schanuel's lemma gives
\[
                   ([K]-[F])([X]-[X'])=0.
\]
In particular the ideal has square zero. We return to the two examples below.
\end{proof}

\subsection{An explicit evaluation and its Adams operations.}
Let $P=\langle g\rangle$ have odd prime order $p$. Put $K=\Q(\zeta_p)$, $\mathcal O=\Z[\zeta_p]$, $\mathcal C_p=\operatorname{Cl}(\mathcal O)$, written additively. For $X$ use the action of $\zeta_p$ by $g$ on $X/X^P$. Let
\[
       s_g(X)=[\det_{\mathcal O}(X/X^P)]\in\mathcal C_p.
\]
This is the class of the top exterior power as a projective $\mathcal O$-module. In the ring $\Z\ltimes\mathcal C_p$ multiply $(a,c)(b,d)=(ab,ad+bc)$.

\begin{prop}\label{prop:classmap}
The map $X\mapsto(\Tr(g\mid X),s_g(X))$ is a ring homomorphism, surjective even on the Moonshine ring, and $s_g$ identifies $\mathcal I(P)$ with $\mathcal C_p$. For $m\ge1$, with $\sigma_i(\zeta_p)=\zeta_p^i$,
\[
 s_g(\psi^m X)=
  \begin{cases}m\,\sigma_{m^{-1}}s_g(X)&p\nmid m,\\0&p\mid m.\end{cases}
\]
The inverse in the subscript is modulo $p$.
\end{prop}
\begin{proof}
Put $D=\Z[P]$, $I=\mathcal O$ with its cyclotomic action, so that $I$ is the augmentation ideal. As an additive group $\mathcal R(P)$ is the direct sum on $1,I,D$ and the ideal classes, with a fractional ideal $J$ representing the class $[J]-[I]$ for this last summand. Here are details. Project $X$ to the two rational summands, obtaining a free abelian group $U$ and a projective $\mathcal O$-module $Y\simeq X/X^P$. The original lattice is the fiber product over a common quotient of $U/pU$ and $Y/(1-\zeta_p)Y$ by the two conductor maps (use the norm and $1-g$). The common dimension, together with the two ranks and the ideal class of $Y$, suffices. To see this, split $Y$ into ideals by the Steinitz theorem. Modulo $1-\zeta_p$ we have arbitrary elementary operations on their residue lines, since the homomorphism ideals reduce onto the homomorphisms. Determinants lift by the units $(1-\zeta_p^a)/(1-\zeta_p)$, $1\le a<p$. On the integer side determinant-one operations suffice to move the kernel subspace. This gives the asserted normal form. Adding an extra copy of $I$ lets us put the ideal class on an unpaired component, the matched free pairs being copies of $D$. The invariants are additive, proving the direct sum claim. In particular the local genus kernel is exactly $\mathcal C_p$.

The three untwisted generators span a subring since $DX=(\rk X)D$ and $I^2=1+(p-2)D$ by the two-periodic free presentation. Their action on the ideal is the ordinary trace at $g$ by the multiplication argument above and $I_\Q=D_\Q-1$. This proves the assertions on the ring map.

For the Adams formula take a representative ideal $J\subset\mathcal O$ prime to $p$. Compare $\psi^m J$ and $\psi^m I$ by the inclusion and its induced rational identifications on every tensor or exterior construction in the Newton polynomial. At a prime $\ell\ne p$ split into eigenlines after unramified extension, identifying the roots via a prime of $K$ over $\ell$. The line of character $\zeta_p^a$ has relative valuation that of $\sigma_a J$ there. On a tensor of lines add the valuations and multiply the characters. On direct sums take the formal sum of these labelled lines. The exterior polynomial is the product of the linear factors of the labelled lines, since the two lattices are simultaneously diagonal. Its negative logarithmic derivative times the variable therefore replaces each character by its $m$th power and multiplies its valuation by $m$. In particular at the character $\zeta_p$ the total valuation change is zero for $p\mid m$, otherwise that of $(\sigma_{m^{-1}}J)^m$. These computations determine the quotient of the determinant ideals away from the principal prime above $p$. They use relative determinants of the same rational representations, so do not require a global eigenbasis over an integral ring.

Finally $\psi^m I$, $\psi^m D$ and $\psi^m 1$ have trivial ideal class. They are invariant under every change of generator, and $\mathcal C_p$ has trivial full Galois invariants, as verified in the next paragraph. Additivity gives the formula.
\end{proof}

\subsection{The ambiguity in an entire grade.}
For a cyclic subgroup $H$ of the Galois group fixing $F=\Q$ or $F=\Q(\sqrt{-p})$ in the cases below, each $H$-invariant ideal class of $K$ comes from $F$. Indeed write $\sigma J=(z)J$ for a generator $\sigma$ of $H$. Then $N_{K/F}z$ is a unit of $F$. For $F=\Q$ it is positive, hence one. In the imaginary quadratic cases here $[K:F]$ is odd and the only units are $\pm1$, so choose the sign of $z$ to give norm one. By Hilbert 90 rescale $J$ to an invariant ideal. Its prime factors away from $p$ descend in orbits, and the unique ramified prime is principal. This proves the claim, including the full Galois assertion.

The ordinary power maps \cite{CT} show that all prime-order classes are rational except at
\[
 \begin{array}{c|ccccc}
      p&23&31&47&59&71\\\hline
      [K:F]&11&15&23&29&35\\
      h_F&3&3&5&3&7\\
      |C_\M(P)/P|&24&6&2&1&1
 \end{array}
\]
There the normalizer induces exactly the squares and $F=\Q(\sqrt{-p})$ by the quadratic Gauss sum. For example, to verify the class numbers take $\theta=(1+\sqrt{-p})/2$. Minkowski gives an integral ideal in each class of norm at most $2\sqrt p/\pi$. Counting the two primes over each split prime and their possible powers within the bound, including the unit class, gives at most $5,3,7,3,9$ classes respectively. The elements $\theta+1,\theta,\theta+4,\theta+3,\theta+10$ have norms $2^3,2^3,2^5,3^3,2^7$ and are primitive, so give powers of a single prime. The primes are nonprincipal by the norm form. This proves the table.

Consequently the whole-grade correction $s_g(L_n)$ vanishes identically outside the table, and inside it is contained in the extended class group of $F$. In particular this is a group killed by $h_F$, independently of the often much larger class group of $K$. We have not presumed a nonzero class in any \emph{whole} grade.

\begin{cor}\label{cor:primeperiod}
For a prime-order group the Adams operations on the integral grades are periodic. For an odd rational class a common period is $p$ if the restrictions are permutation locally at $p$, and $2p$ in general. In the five remaining cases a common period is $ph_F$. At two a common period is four. These periods persist on scalar extension.
\end{cor}
\begin{proof}
On $1,I,D$ there is no ideal correction. For odd $p$ the three separating tests are rank, ordinary trace at $g$, and the sum of the Tate dimensions. For the last test $\lambda_{-t}$ gives $1-t$, $(1+t^p)/(1+t)$ and $1-t^p$, respectively. Indeed the intermediate exterior powers of the regular have no nonfree terms by the subset basis. The augmentation sequence therefore gives successive syzygies for the exterior powers of $I$ up to the top. Logarithmic differentiation proves the bounds on these three generators. In the five exceptional cases the local module is permutation by the prime-order vanishing theorem, so the coefficient of $I$ is zero. Apply Proposition~\ref{prop:classmap} and the class number bound to the remaining torsion component. At two the unit and sign give period dividing two, and the regular gives $1+t^2$ under total Tate, giving period four. These are equalities in the split ring before base change.
\end{proof}

\begin{proof}[The two examples in Theorem~\ref{thm:torsion}]
For $p=47,59$, put $l=h_F=5,3$ respectively. Extension from $F$ to $K$ followed by norm is multiplication by $[K:F]$, invertible modulo $l$. Thus choose $\tau\in\mathcal I(P)$ of order $l$ from a generator of the quadratic class group. Induce to $\M$ and restrict back. Double cosets outside the normalizer contribute zero by restriction to the trivial group. The rest give
\[
             \Res_P^\M \Ind_P^\M \tau
                =[N_\M(P):P]\,\tau,
\]
since every normalizer conjugation fixes the extended class. The multiplier is $46$ or $29$, prime to $l$. Induction here is additive and preserves torsion. By the first part of the theorem these classes belong to the Moonshine ring. To detect them take the map of Proposition~\ref{prop:classmap} after restriction, reduce the first component modulo $l$ and apply the ideal norm to the second, identifying $\operatorname{Cl}(F)$ with the additive group of $\F_l$ times $\varepsilon$ where $\varepsilon^2=0$. This is the required homomorphism.
\end{proof}

Thus retaining torsion can distinguish actual summands even of Monster grades. This assertion does not require a theory of Hauptmoduls over nonreduced coefficient rings, and leaves that issue in \cite[\S7(6)]{CU} open.

\section{A period theorem for self-dual lattices}\label{sec:squareadams}

The integral Green ring at order $p^2$ need not be reduced. This prevents a direct application of the argument for representations over fields in \cite[Theorem 3.2]{BJ}. The next result gives a way around this issue. We use the residue field twice, once on the morphisms of lattices and once on the objects themselves.

\begin{thm}\label{thm:squareperiod}
Let $p$ be any prime, $P=C_{p^2}$ and $R$ an unramified finite extension of $\Z_p$. In the split ring of finite $RP$-lattices the subring fixed by contragredience is reduced. There is a common period for all exterior Adams sequences on this subring, including in the integral split ring. In particular every self-dual integral $C_{p^2}$-lattice over $\Z$ has periodic Adams operations, with a period depending only on $p$.
\end{thm}

\subsection{Two detectors for the radical.}
Write $k$ for the residue field, $g$ for a generator and $t=g-1$. First we give a general test in any such finite split basis. Work over the reals, with $*$ the linear extension of duality. On the split ring use the symmetric bilinear form
\[
                      (X,Y)=[1](X\otimes Y^*),
\]
where $[1]$ extracts the multiplicity of the unit. Distinct indecomposables are orthogonal. Indeed a copy of the unit would give maps both ways whose composite has unit trace. A noninvertible endomorphism of an indecomposable belongs to the radical of its endomorphism ring, hence is nilpotent modulo the maximal ideal of the coefficient ring. It cannot have unit trace. The same proof applies over $k$. The diagonal entries are nonnegative and are positive if the dimension is prime to $p$, using the identity. Multiplication on the quotient by the null space has adjoint multiplication by the dual, so the quotient is reduced by simultaneous diagonalization over $\C$. Here the null space is an ideal by the same adjunction, and the quotient representation is faithful by the unit. Thus any nilpotent has zero coefficients at every indecomposable of dimension prime to $p$.

For the second use of this test we detail the relevant part of the classical list of $4p+1$ indecomposables over $\Z_p$ \cite[\S5.2]{Proc}. See also \cite{Jones,JMR} for the lattices and the radical. Put
\[
   e=p(p-1),\qquad R,\quad R[\zeta_p],
    \quad R[C_p],\quad W=R[\zeta_{p^2}],
\]
with the natural actions. At two the first two entries are the trivial and sign lattices. Write $J_i=k[t]/t^i$. Start with the four individual lattices above. Adjoin the pullbacks
\[
                  U\times_{J_l} W
\]
for the following choices. Use the natural quotient on $W$ and on the first summand of $U$ (send the cyclic generator to $1$), and send the additional trivial generator, when present, to $t^{l-1}$.
\[
\begin{array}{c|ccccc}
 U& R &R[\zeta_p]&R[C_p]& R[\zeta_p]\oplus R & R[C_p]\oplus R\\\hline
 l&1&1,\ldots,p-1&1,\ldots,p&1,\ldots,p-1&2,\ldots,p-1
\end{array}
\]
To check the list by the count, project rationally off the faithful character. This recovers $U$ as a lattice and also recovers the length $l$ from the common quotient. Any decomposition would detach a summand of $U$ on which the quotient is zero, since $W$ is rationally irreducible. No such summand occurs. For $R[\zeta_p]\oplus R$ this follows by the two distinct rational components. In $R[C_p]\oplus R$ an embedded trivial summand must have unit second coordinate, since maps from $R$ to $R[C_p]$ have image in the norm line and returning gives a multiple of $p$. The norm maps to zero as $l<p$. A regular summand has unit first projection as an endomorphism of $R[C_p]$, and its image cannot be cancelled by the extra line as $l>1$. This proves indecomposability even after unramified extension. The displayed count exhausts the list over $\Z_p$. Over $R$ any lattice is a summand of extension after restriction of scalars, by the separability idempotent, so the same list suffices.

After the first radical test the only terms left are $R[C_p],W,R[P]$ and the pairs
\[
      M_l=R[C_p]\times_{J_l}W,\qquad
      N_l=(R[\zeta_p]\oplus R)\times_{J_l}W,
                         \qquad 1\le l<p .
\]
Here $R[P]$ is the matched pullback at $l=p$ by the two polynomial factors. The indicated pairs are dual. Indeed the fixed lattice for $g^p$ in $M_l$ is $(p,t^l)R[C_p]$. The idempotent given by the norm divided by $p$ preserves it, since $t^l$ has augmentation zero and the norm reduces to $t^{p-1}$. Thus it splits as the trivial and the cyclotomic summand. Projection of the dual is the dual of this primitive fixed lattice and the glue length is unchanged, by dualizing the two projections and inclusions. This identifies $M_l^*$ with $N_l$.

Reduce the entire lattice modulo $p$ and apply the first test again in the modular split ring. In $\bar M_l$, the image of $t^e$ is exactly $J_l$. In fact $t^e$ on the two projections is divisible by $p$. Dividing by $p$ gives an element in the maximal ideal of $R[C_p]$ on the first and a unit on $W$ on the second, by total ramification. Thus modulo $pM_l$ the image is identified with the full difference quotient $J_l$, using multiplication by $p$ to identify $(R[C_p]\oplus W)/M_l$ with $p(R[C_p]\oplus W)/pM_l$. There is exactly one block longer than $e$, of length $e+l$, prime to $p$. Duality gives the same for $N_l$. None of the three remaining individual lattices has such a block of length $e+l$. The nilpotent test therefore kills the sum of the two coefficients for each $l$, and dual invariance makes the two coefficients equal. Finally restriction to the subgroup of order $p$ distinguishes the other three classes by the three prime-order tests. Explicitly the ranks are $p,e,p^2$, the traces are $p,-p,0$ and the total Tate dimensions are $p,p,0$. Hence the fixed ring over $\R$ is reduced, proving also the claim for its integral form.

\subsection{Cyclic traces and periods.}
For clarity we supply the Adams identities needed for lattices. If $p\nmid r$, over a further unramified extension decompose $X^{\otimes r}$ into eigenspaces for the cyclic permutation $c$. Let $B_r(X)$ be their weighted sum, reading the eigenvalues through an identification with the complex $r$-th roots of unity. This operation is multiplicative and additive, the latter because the mixed terms come from orbits of words of length greater than one and their eigenvalues cancel. More precisely an orbit of size $d>1$ contributes eigenspaces for each eigenvalue of $c^d$ on the first summand, once for every $d$-th root of that eigenvalue, with isomorphic group actions. Compute the same weighted sum on the exterior series of $X^{\oplus r}$ with cyclic permutation of the summands. Diagonalization and the direct-sum decomposition, respectively, give
\[
 \prod_{\xi^r=1}\lambda_X(\xi z)
               =\sum_{j\ge0}(-z^r)^j B_r(\bigwedge^j X),\qquad
 \lambda_X(z)=\sum_j(-z)^j[\bigwedge^j X].
\]
Indeed only equal degrees contribute on the right, and the permutation sign is $(-1)^{(r-1)j}$. Take logarithmic derivatives. At degree $r$ this identifies $B_r=\psi^r$ and at degree $rm$ it gives
\[
                           \psi^{rm}=\psi^r\circ\psi^m .
\]
These identities descend, since extension followed by scalar restriction multiplies classes by the extension degree and the local split groups are torsion-free. Duality commutes with the operations. In particular $\psi^r$ is an endomorphism of the dual-fixed ring for $p\nmid r$.

We apply the recurrence argument of Bryant and Johnson \cite[Theorem~3.2]{BJ}. The fixed ring after complexification is a finite product of copies of $\C$, so has only finitely many $\C$-algebra endomorphisms. Choose actual generators additively by taking one sum for each duality orbit. Take $p^d$ at least their maximal rank. Each block of $p^d$ consecutive Adams operations starting at $a p^d$ for $p\nmid a$ uses only compositions of our finite set with $\psi^{p^i}$ for $0\le i\le d$. Two such blocks agree. For a generator $X$ of rank $s$, the coefficients of $-z\lambda'_X/\lambda_X$ satisfy the recurrence
\[
             \sum_{j=0}^s(-1)^j[\bigwedge^j X]\psi^{m+s-j}(X)=0
                    \qquad(m\ge0)
\]
with $\psi^0(X)=s[1]$. Both end coefficients are units. Thus equality propagates in both directions, proving periodicity on all the generators. This convention at zero supplies the endpoint in \cite[\S7(2)]{CU}, whose Definition~5.1 defines the operations only in positive degrees. It also applies to all the positive-degree periodicity assertions above.

For use with other groups, suppose an integral family of lattices generates a finitely generated additive subgroup, and the operations on this family are periodic at each group prime. The integral sequences of a finite selection of additive generators from the family take just finitely many values, by the finite kernel of Lemma~\ref{lem:Reiner}. The same reversible recurrence gives a period on each, hence a common period on the whole family. This applies here over $\Z$, since the local ring has finite rank and contragredience commutes with localization. This completes the proof of Theorem~\ref{thm:squareperiod}.

\begin{cor}\label{cor:cyclicperiod}
All cyclic Monster groups of order divisible by neither $16$ nor $27$ have periodic Adams operations on the grades, with a period valid for every change of coefficients. There are $163$ such cyclic types up to conjugacy. This includes every minimal cyclic failure of genus zero.
\end{cor}
\begin{proof}
At a group prime $p$, extend unramifiedly so that the prime-to-$p$ part of order $m$ acts by scalars on its eigenlattices. Twisting a lattice by a line multiplies $\psi^j$ by the $j$-th power of the line, by the defining polynomial. For Sylow order $p$, the three types give a common period by the local calculation of Corollary~\ref{cor:primeperiod}. For odd $p$ with Sylow order $p^2$ the order list gives $m\mid4$ or $m=5$ at three, and $m\mid2$ at five. There is no other odd prime square. Some power of $p$ acts by inversion on the $m$-th roots in each case. The perfect pairing of the grade makes opposite eigenlattices dual, and Frobenius makes them isomorphic as Sylow lattices since every indecomposable is defined over $\Z_p$ by the preceding list. Thus Theorem~\ref{thm:squareperiod} applies.

At two for a Sylow group of order four the seven individual types of Section~\ref{sec:four} suffice. At eight use the proof of Theorem~\ref{thm:period}. Every cyclic polynomial type stays indecomposable under unramified extension since its reduction has just one block. The two exceptional inflated types $u,v$ stay indecomposable by the same argument on projections as in Section~\ref{sec:adams}. The only issue is whether their multiplicities remain equal on the individual eigenlattices. For $\cl{8A},\cl{8B},\cl{8C},\cl{8D},\cl{8F}$ the lists in Section~\ref{sec:two} already exclude both in a positive grade. At $\cl{8D}$ use that a permutation module modulo two has no length-three block. For these five classes negative grades require only the complementary strings as shown in Section~\ref{sec:adams}. At $\cl{8E}$ one has $m=1,3$, so the Frobenius argument again applies to both exceptional pairs $u,v$ and $U,U^*$. The latter pair stays indecomposable by the kernel equivalence, and the isomorphism checks over $\Z_2$ persist upon extension. This gives the local periods on all the grades.

The local types in every case are from finite lists, so the finite-kernel lemma and the integral period argument just given apply. The trivial group is immediate. The omitted generator positions are $54,55,56,91,92,107,108,141,146$, each a rational class by itself.
\end{proof}

\subsection{Two more cyclic types by tensor induction.}
\begin{lem}\label{lem:indadams}
Let $H$ have index two in a cyclic two-group $P$, and suppose that $X$ is a local $H$-lattice whose Adams sequence has period dividing an even number $N$. Then the Adams sequence for $\Ind_H^P X$ has period dividing $2N$.
\end{lem}
\begin{proof}
On restriction the lattice becomes $2X$. Work also modulo the additive span of inductions from $H$, an ideal. On this quotient tensor induction is an additive and multiplicative map $D$ from the split ring of $H$: on $X\otimes X$ let the generator switch the factors, applying its square to one of them. For a sum the mixed terms form an induction. In exterior degree $2i$ on the induced module the terms of bidegrees other than $(i,i)$ also form inductions, as do all odd degrees. The equal term is $B^iD(\bigwedge^i X)$, with $B$ the sign line of the quotient, by the exterior sign. Thus
\[
                \lambda_{\Ind X}(z)=D(\lambda_X)(-Bz^2)
\]
in this quotient, with $D$ acting coefficientwise. The even Adams terms are $2(-B)^iD(\psi^i X)$, the odd terms zero. Together the two tests detect equality as in Section~\ref{sec:adams}.
\end{proof}

\begin{cor}\label{cor:165}
The Adams sequences on the grades are also periodic for the two groups generated by $\cl{16A},\cl{48A}$. This brings the total covered to $165$ cyclic types.
\end{cor}
\begin{proof}
Use the polynomial strings of Section~\ref{sec:adams}, now up to $4$. In even weights the order-eight quotient calculation in Lemma~\ref{lem:cut} and its application give only
\[
                 0,\ 1,\ 01,\ 013,\ 0123
\]
besides the regular lattice upstairs. Here $013$ is induction of $02$. In odd weights the series $V$ there has zero coefficient, so $U_0$ consists only of copies of $01$ since reduction of an integral involution lattice detects its regular summands. Passing from $Y$ back to $X$ takes complements in $0123$ up to regulars, leaving $23,2,0123$. Taking complements again in $01234$ leaves
\[
                          014,\ 0134,\ 4 .
\]
These are induced from $03,023,3$ on the subgroup of order eight. Both the positive list upstairs and the inducing modules have periods dividing sixteen by the individual computations in Section~\ref{sec:adams}. The lemma gives a period dividing $32$ locally at two. All strings stay indecomposable under unramified extension, so the argument applies also to the individual eigenspaces at order forty-eight. The prime-three test, the line twists and the passage back to $\Z$ are as before.
\end{proof}

\section{Normalizers and an extension of the Adams criterion}\label{sec:normalperiod}

The positive period results apply well beyond the cyclic cases. We give a criterion needing no commutation assumption on the complements of the odd Sylow subgroups. We retain the convention on exterior Adams operations from Section~\ref{sec:squareadams}.

\begin{thm}\label{thm:syperiod}
Suppose $G\le\M$ satisfies the following conditions.
\begin{enumerate}
\item Every odd Sylow group is cyclic, of order dividing $p^2$ at the prime $p$.
\item A Sylow two-group either is cyclic of order at most eight, has type $\cl{16A}$, or acts by signed permutation on each grade locally at two.
\end{enumerate}
The sequence of Adams operations on the grades has a common period over $\Z$, hence also over any coefficient extension. The Moonshine ring is of finite additive rank under these hypotheses if the option $\cl{16A}$ is omitted.
\end{thm}

Here and below a signed permutation action means that a basis can be chosen on which every group element acts by a permutation and changes of sign. The result covers the families in Theorem~\ref{thm:c8finite}. The obstruction of Corollary~\ref{cor:CU} shows why the action of a noncyclic Sylow group matters, even for a four-group.

\subsection{Two block lengths seen by the normalizer.}
Let $p$ be odd, $D=P\rtimes C$ with $P=\langle g\rangle$ of order $p^2$ and $C$ cyclic of order prime to $p$. Put $C_0=C_C(P)$ and write $\alpha$ for the prime-to-$p$ lift of the character on $P/P^p$. Work over a finite unramified ring $R$ containing all roots of order $|C|$. In what follows the local split algebras are complexified. We shall use the following fact.
\begin{lem}\label{lem:twotops}
Restriction to $P\times C_0$ is injective on the nilradical of the split algebra of $D$.
\end{lem}
\begin{proof}
Each indecomposable for $P$ in Section~\ref{sec:squareadams} extends to $D$. Indeed use substitution by the power defining conjugation on all the cyclic components and on $J_l$, twisting the additional trivial line in the pullbacks by $\alpha^{l-1}$ to make its map equivariant. We take the dual extension for $N_l=M_l^*$ instead. All indecomposables for $D$ are obtained by twisting the chosen extensions by the characters of $C$, since induction after restriction contains the original module and induction of a term already extended gives exactly these twists. They are distinct. The endomorphism ring over $P$ of each term has residue field $k$ since it stays local on all finite unramified extensions. Conjugation by $C$ acts trivially on this field, so an intertwining unit cannot conjugate two different twists.

The same argument over the residue field works for the Jordan blocks $J_s$, with the possible extensions distinguished by the character of $C$ on the top, that is, on the quotient by $g-1$. For order $p$ in place of $p^2$ the entire integral lattice algebra after complexification is reduced. Indeed the unit test of Section~\ref{sec:squareadams} leaves only twists of the regular $P$-module. Restriction of the canonical extension to $C$ has character the permutation character $\beta$ of $C$ on the $p$ elements of $P$. Its values are either $1$ or $p$, so multiplication by $\beta$ is invertible in the complex character algebra of $C$. Restriction annihilates nilpotents and therefore kills all their coefficients.

Now take $P$ of order $p^2$. Apply the same unit test to a nilpotent $w$. Apart from twists of the three modules $R[C_p],W,R[P]$, this leaves just the coefficients $u_{l,\chi},v_{l,\chi}$ of $M_l\chi,N_l\chi$ for $1\le l<p$. As before, $e=p(p-1)$. The two blocks in $\bar M_l$ are
\[
         \begin{array}{c|cc}
              \text{length}&e+l&p-l\\ \hline
              \text{top}&1&\alpha^l.
         \end{array}
\]
Indeed with $t=g-1$ the pullback is generated by $(1,1)$ and $(t^l,0)$. To see this, project to $W$. In the first component the kernel is $(p,t^l)$, and applying $\Phi_{p^2}(g)$ to $(1,1)$ provides $(p,0)$. We already know the long block by the $t^e$ test. Its top is detected by applying $t^{e+l-1}$, which is nonzero on the first generator and kills the second. The other generator transforms on the top by $\alpha^l$. On taking duals the two top characters become $\alpha^{1-l}$ and $1$ respectively, since the last layer of a block of length $s$ has the top character times $\alpha^{s-1}$.

The unit test after reduction now sees \emph{both} lengths and every twist. No other surviving modules supply these lengths. Consequently for each $\chi$ and fixed $l$, omitting $l$ from the subscripts,
\[
        u_\chi+v_{\chi\alpha^{l-1}}=0,\qquad
        u_\chi+v_{\chi\alpha^l}=0.
\]
Both vectors are therefore constant on the cosets of $\langle\alpha\rangle$. These cosets are exactly the fibers of character restriction to $C_0$. Our chosen extensions are trivial on $C_0$, so restriction of $w$ to $P\times C_0$ recovers each coefficient by division by $|C:C_0|$.

If the restriction vanishes, only the three remaining families can occur. Restrict further from $D$ to $P^p\rtimes C$, whose algebra is reduced by the order-$p$ case. Our three canonical extensions restrict to the trivial, cyclotomic and regular extensions there, each tensored with $\beta$ on the quotient $P/P^p$. For $W=R[\zeta_{p^2}]$ choose as basis over $R[\zeta_p]$ the powers whose exponents are zero and the roots of $x^{p-1}=1$ modulo $p^2$. The same transversal works for the regular lattice. Thus in each of the three independent families multiplication by $\beta$ annihilates the coefficient vector. This proves the lemma.
\end{proof}

\begin{cor}\label{cor:normalodd}
Suppose $P\rtimes C$ above is in the Monster. The exterior Adams operations on the grades have a common period locally at $p$.
\end{cor}
\begin{proof}
In the split algebra of $D$ take the inverse image of the subalgebra at $P\times C_0$ fixed by duality on the $P$-factor alone. The latter subalgebra is reduced by Theorem~\ref{thm:squareperiod}, since the complement line algebra is a product of fields. The inverse image is reduced by Lemma~\ref{lem:twotops}. It is stable under every Adams operation by restriction, commutation with duality and the twist rule. It contains every grade, by the same Frobenius and pairing argument for $C_0$ as in Corollary~\ref{cor:cyclicperiod}. The order restrictions there apply to $P\times C_0$, which is cyclic.

By Section~\ref{sec:squareadams} the prime-to-$p$ Adams operations on this finite-dimensional reduced algebra form a finite set of endomorphisms. The same block recurrence gives a period on any finite list of grades. A finite list suffices since their classes lie in the finite-rank free group on the local indecomposables. Restriction of scalars gives descent. The same conclusion at Sylow order $p$ follows from the reduced algebra proved in Lemma~\ref{lem:twotops}.
\end{proof}

\subsection{The sign case and the assembly.}
\begin{lem}\label{lem:monoper}
Let $D$ be finite and let a characteristic-zero lattice have a basis permuted up to multiplication by roots of unity. Its Adams operations have a period dividing $|D|^2$ in the split lattice ring.
\end{lem}
\begin{proof}
Keep the set of lines as part of the data. Isomorphisms must permute these lines, and the ring before forgetting them is the monomial Burnside ring, with basis the transitive systems described by a subgroup and its one-dimensional character up to conjugacy. For each $H\le D$ and $x\in H$, sum the $x$-values on the lines stabilized by $H$. These marks are additive, multiplicative and jointly injective, after choosing compatible complex roots of unity. This is the character version of the fibered marks \cite[\S2]{Garcia}. Indeed, in a nonzero difference take a largest stabilizer $H$ still occurring. The sum reads off the characters of $H$ with multiplicities given by normalizer orbit sums. Their linear independence detects the difference.

Take the induced lines in exterior powers. Under each mark the polynomial $\lambda_X(z)$ is
\[
              \prod_{\mathcal O}\big(1+(-z)^{|\mathcal O|}
                   \det(x\mid \langle\mathcal O\rangle)\big),
\]
where $\mathcal O$ runs over $H$-orbits of the lines. Indeed a stable subset is a union of orbits, with the exterior sign precisely the determinant sign. All factors have roots of unity as zeros. For odd orbit size their orders divide $|\mathcal O|\,|x|$. For even orbit size a factor two may be needed, but $|\mathcal O|$ even implies $|D|$ even. To see divisibility by $|D|^2$ also here, if $x$ is of even order the sign already lies in the $|x|$th roots. If $x$ is of odd order then $2|x|$ divides $|D|$. Logarithmic differentiation gives the claim before and hence after forgetting the lines.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:syperiod}]
We use the restriction injection of Proposition~\ref{prop:induction}. There are only finitely many test groups. At odd primes use Corollary~\ref{cor:normalodd} and its order-$p$ case. A test with trivial normal $p$-group only needs ordinary characters. At two, for a cyclic normal two-subgroup the complement centralizes it, so Corollaries~\ref{cor:cyclicperiod} and~\ref{cor:165} apply.

Otherwise let the test be $D=P\rtimes C$ with $C$ odd. Extend unramifiedly to include all $|C|$th roots. Each graded lattice restricts to a signed permutation lattice on $P$. We justify that it is monomial on $D$, including when $P$ is nonabelian. The transitive signed summands on $P$ are indecomposable since reduction has one-dimensional invariants and any nonzero binary module for a two-group has nonzero invariants. Two of these summands are isomorphic only if their stabilizer-sign pairs $(B,\chi)$ are conjugate. In fact restriction to $B$ detects its line $\chi$. On the second summand such a line in the restriction requires a fixed point with that character, by transitive indecomposability on $B$ and Krull--Schmidt, and the orders of the stabilizers agree.

Let $C'$ be the stabilizer in $C$ of the $P$-conjugacy class of this pair. The normalizer of the pair in $D$ maps onto $C'$ with two-group kernel. Take a complement $U$ by coprime splitting. Then the induction of the transitive term from $P$ to $D$ is the sum of the inductions of $\chi\eta$ from $B\rtimes U$, as $\eta$ runs over all characters of $U$. Each restricts to a transitive orbit of pairwise distinct $P$-indecomposables with multiplicity one, so is indecomposable over $D$. Every grade is a summand of induction of its restriction to $P$. Thus Lemma~\ref{lem:monoper} applies. This gives a period at two.

Finally the grades generate a finitely generated additive group locally at each prime of the order. This follows from the finite lists on the Sylow groups by induction and splitting as in Theorem~\ref{thm:c8finite}, including the grade list of Corollary~\ref{cor:165}. Thus we may use the finite genus kernel and reversible recurrence as in Section~\ref{sec:squareadams}. For the rank assertion apply the proof of Theorem~\ref{thm:c8finite} verbatim, since signed permutation on the Sylow group suffices there.
\end{proof}

\section{Nonperiodicity invisible in every ordinary grade}\label{sec:hiddenadams}

A good subgroup need not satisfy the periodicity asked for in \cite[\S7(2)]{CU}. Even the size of the Moonshine ring can be invisible in the set of series. The following separates these questions on a group with just eight elements.

\begin{thm}\label{thm:hiddenadams}
Let $P=\langle g,v\rangle=C_4\times C_2$ be the mixed pair of Corollary~\ref{cor:ac}, with $g$ of class $\cl{4A}$, $t=g^2$, $v$ of class $\cl{2A}$, $tv$ of class $\cl{2B}$ and $gv$ of class $\cl{4C}$. All the series from $P$ are finite-level Hauptmoduln. Nevertheless:
\begin{enumerate}
\item the integral Moonshine subring has infinite additive rank, and the Adams sequence of $L_2$ is not even eventually periodic,
\item there are continuum many distinct species of that subring giving the \emph{same} series $H_8$.
\end{enumerate}
More precisely a homomorphism $\Phi$ from the full ring to $\Z[Z,Z^{-1}]$ has constant values on the grades and satisfies
\[
            \Phi(\psi^4 L_2)=-4268-32(Z+Z^{-1}).
\]
The same holds at two. This order is smallest for such a good subgroup.
\end{thm}

\begin{proof}
The group exists by the first pair of rows in Theorem~\ref{thm:fourtwo}, taking $v=tj_0$. Its goodness follows from Corollary~\ref{cor:ac}. Use the binary Tate space at $t$ followed by the Laurent character of Lemma~\ref{lem:syz} for $\bar P=P/\langle t\rangle$. This defines $\Phi$. On each grade $g$ acts trivially after this first Tate operation by the $\cl{4A}$ equality. The two-point orbits for $v$ are killed by the Laurent character, leaving exactly the double Tate dimension, namely $H_8$ by the $ABB$ plane test.

Here is the extra information in the exterior powers. For any binary $P$-module $D$ put $C=\T_t D$ and $F=(1+t)D$. Naturally for the residual group one has
\[
             \T_t(\bigwedge\nolimits^\bullet D)=
                 \bigwedge\nolimits^\bullet C\ \otimes\
                 (\bigwedge\nolimits^\bullet F^{(1)})[2],
\]
where the second factor has doubled degrees and the superscript denotes the Frobenius twist. Indeed send a norm $d+td$ to the class of $d\wedge td$. Changing $d$ by a fixed vector adds a norm, and cross terms in addition are norms. This gives a map together with the degree-one classes. Both sets of generators square to zero. On a basis of fixed and exchanged labels the surviving subsets are exactly the products indicated. All the matrices below are binary.

Apply this to the reduction of $L_2$. The space $C$ has dimension $276$ with $36$ singletons and $120$ exchanged pairs under $v$. For $F$ we claim the following decomposition, with $X=1+g$, $Y=1+v$ on $\bar P$:
\[
         F \simeq (k\bar P)^{24000}\oplus J^{8}
                            \oplus k[\bar P/\langle v\rangle]^{1136}.
\]
Here $J$ has basis $u,q,r,s$, with
\[
              Xu=r,\quad Xq=s,\quad Yu=s
\]
and all other images under $X,Y$ zero.

To verify the count, use the proof of Lemma~\ref{lem:ac} with $D$ there equal to the integral grade locally at two. Its restriction to $\langle g\rangle$ is trivial plus free, and on $\langle t,v\rangle$ it is permutation. On the fixed lattice $A$ of $t$ the traces of $1,g,v,gv$ are
\[
        98580,\quad276,\quad2324,\quad20
\]
by averaging. Each removed free $P$-term contributes one to the simultaneous negative multiplicity and the pairs removed from $C$ contribute zero. There is no such character left by the joint negative projection argument of that lemma. Thus the free multiplicity is $(98580-276-2324+20)/4=24000$. This contributes the regular part of $F$ and the removed pairs give no part of $F$. On what remains, $F$ identifies with the reduction of $B=(1-t)D$ in the notation of the lemma. There $\ker X=\im X$, $Y=NX$ with $N^2=0$ on $\im X$, and $\rk N=(36-20)/2=8$. A Jordan basis of $N$ and lifts by $X$ give one $J$ per two-block and one two-point permutation module per singleton. Since $\dim F=(196884-276)/2$, the remaining multiplicity is $1136$ as asserted.

The Laurent character kills $J$ and its dual. Indeed any odd indecomposable in them would be nonfree on $\langle g\rangle$ in the quotient. In $\bigwedge^2 J$, writing products for wedges, the two invariant triples
\[
                (uq,\;us+qr+rs,\;qs),\qquad
                (ur,\;us,\;rs)
\]
give the quotient of the regular module by its socle and the augmentation ideal respectively. To check, $X,Y$ send the first vector of the first triple to the other two and annihilate them. On the second triple $Y$ sends the first vector and $X$ the second to the last, with all other images zero. Thus its value is $Z+Z^{-1}$. For a transitive permutation module only the empty and full subsets survive the Laurent character on exterior powers.

Consequently $\lambda=\sum_i(-z)^i[\bigwedge^i L_2]$ satisfies
\[
 \begin{split}
 \Phi(\lambda)={}&(1-z)^{36}(1+z^2)^{120}(1+z^8)^{24000}\\
        &{}\cdot(1+(Z+Z^{-1})z^4+z^8)^8(1+z^4)^{1136}.
 \end{split}
\]
The fourth coefficient of its negative logarithmic derivative times $z$ is the claimed expression. Since $\psi^4 L_2$ belongs to the stated ring, even this single element gives infinite additive rank and distinguishes a continuum of specializations. At $Z=2$ the factor $1+Zz^4$ already excludes eventual periodicity by the power-sum argument of Corollary~\ref{cor:CU}.

For smaller subgroups the good four-groups are signed permutation, and the other orders have cyclic Sylow subgroups of prime or prime-square size. Theorem~\ref{thm:syperiod} supplies both finiteness and periodicity. This proves minimality.
\end{proof}

The elementary matrix and coefficient checks are in \texttt{hiddenadams.py}. By restriction the infinite additive rank and the failure of periodicity also hold for every overgroup. The calculation illustrates the distinction between the series and the arithmetic operations on the classes giving that series.

\subsection{Reading the obstruction from two sign projections.}\label{sec:ccadams}
The fourth operation can be computed also for the pair of two $\cl{4C}$ roots. Here one must compare two projections on the \emph{same} space. Their individual ranks are identical.

\begin{thm}\label{thm:42period}
For a Monster group $P=C_4\times C_2$ the following three conditions are equivalent:
\begin{enumerate}
\item its integral Moonshine subring has finite additive rank,
\item its integral grades have periodic Adams operations,
\item its plane of involutions is $ABB$ or $BBB_{16}$, and no element belongs to $\cl{4C}$.
\end{enumerate}
The equivalence holds locally at two. If the plane is $ABB$ and both cyclic subgroups of order four have type $\cl{4C}$, then the map $\Phi$ of Theorem~\ref{thm:hiddenadams} satisfies
\[
                      \Phi(\psi^4 L_2)=-4668-16(Z+Z^{-1}).
\]
\end{thm}

\begin{proof}
An $AAA$ plane cannot occur here: in $2.\mathrm B$ there is no square root of the involution at position $3$, by the square map. For the three other planes excluded in (3) use Corollary~\ref{cor:CU}. When (3) holds use the signed permutations in Theorem~\ref{thm:fourtwo} and Theorem~\ref{thm:syperiod}. Failure of (3) with a remaining plane requires the mixed pair just treated or position $40$ in Theorem~\ref{thm:fourtwo}. We treat this last case.

\lead{The two projections.}
Use $t=j$, $v=y$, $g=xc$ where $c$ belongs to the extraspecial kernel at $t$ and has a nonsingular label on one of the two sites fixed by $x,y$ in the binary $24$ of Lemma~\ref{lem:projectC}. Indeed the decomposition into anisotropic pairs of lines in that lemma works simultaneously for $x,y$, using the same group $E^j$ and the action by site permutations. The label is fixed by both involutions and $c$ commutes with both, by the centralizer argument of that lemma. Hence $g^2=t$, and $g,w=gv$ are both in $\cl{4C}$, since $x,xy$ both project to Conway position $2$. This gives the required type, unique by the centralizer table at $tv$.

Write $D=L_2\otimes\Z_2$ and $C=\T_t\bar D$. It is permutation for $\bar P=P/\langle t\rangle$, since $g,v$ act like $x,y$ on the lattice comparison. Its fixed-label quotient for the full $\bar P$ has dimension $12$. Indeed weight two has the two toral singletons and ten roots, four supported on the two singleton sites and two on each of the three site pairs. Each of the three involutions fixes $36$ labels by the $ABB$ calculation. Thus there are $12$ singletons, $36$ two-point orbits and $48$ regular orbits. The quotient by stages using either $g$ or $w$ first identifies canonically with the full fixed-label quotient: on a permuted basis both maps from the invariants retain just those labels.

On this common space compare the sign projectors $D_g,D_w$ of Lemma~\ref{lem:projectC}, descended through the remaining involution. On the weight-two roots each projects onto the lines on those site pairs exchanged by the corresponding involution, killing the toral part. For $xy$ this follows by the same calculation as for $x$, or use the code permutation
\[
       (0\,\infty)(1\,9\,7\,5)(2\,4\,3\,8)(6\,10)
\]
sending $x$ to $xy$ by conjugation and fixing $y$ by conjugation. The three two-point site orbits have three different stabilizers. Thus the sum of the two projectors has rank four: the two root lines on each of two orbits.

\lead{The rank in the norm space.}
Split off the nonsingleton orbits of $C$ as integral inductions from their stabilizers. For a free orbit lift a generator and a dual at $t$. For an orbit of length two first take the fixed-label quotient of $C$ by its order-two stabilizer. An exchanged pair remains there. If its inverse image is the plane of involutions, lift from the singleton labels on this permutation restriction. For a cyclic inverse image, the positive and negative line spaces are preserved on this quotient by the other generator, by functoriality of the sign test. Thus an exchanged pair can be chosen on one sign space, with a dual pair, and lifted from that sign on the cyclic restriction. In each case unimodularity on the two translates (four for a free orbit) splits off the induction. Iterate by Krull--Schmidt. All removed modules have trivial $t$-action, hence give no part of $F=(1+t)\bar D$. Remove also free $P$-modules. These give free $\bar P$-modules in $F$. We keep $D$ for the remainder and $C$ for its now trivial Tate space. Both sign tests on $C$ are exactly the ones just computed by naturality.

Use $A=D^t$, $B=D^{-t}$ as in Lemma~\ref{lem:ac}. We have the injection $\bar B\hookrightarrow\bar A$ of the glue, with quotient $C$ and $F=\bar B$ on this remainder. Once again
\[
 U=X\bar B=\ker(X|_{\bar B})=X\bar A,\quad
 W=Y\bar B=Y\bar A\subset U,\qquad
 Y|_{\bar B}=NX|_{\bar B},\qquad N^2=0.
\]
Indeed the Gaussian structure on $B$ gives the first two expressions for $U$, and $XC=0$ gives the third. The plane permutation restriction gives the equality of the images for $Y$, since $\bar B$ is split for $v$ and $YC=0$. The inclusion and square-zero identity follow from the norm and Gaussian argument of Lemma~\ref{lem:ac}, which does not need positivity at $g$ on $A$ for these steps.

The map
\[
                        \delta:C\to W,\qquad
                [a]\longmapsto Ya+NXa
\]
is onto, with kernel exactly $\ker(D_g+D_w)$. We give the details. The lattice $A^{-v}=(1-v)A$ reduces to $W$ by the permutation restriction, and splits into its $g$-signs since $XW=0$. For $y$ of either sign $\epsilon$ there, choose $\bar b\in\bar B$ with $X\bar b=\bar y$. Then $Y\bar b=0$, so for any lift $b\in A$ both $v$-projections belong to $A$. Denote the positive projection by $b_+$. We still have $X\bar b_+=\bar y$ by the splitting on $A^{-v}$. Thus
\[
                  a=\big(y-(1+\epsilon g)b_+\big)/2\in A
\]
has sign $\epsilon$ at $g$ and satisfies $(1-v)a=y$. This proves surjectivity.

For an element of $\ker\delta$ subtract a member of $\bar B$ from its representative so that both $X,Y$ kill it. On an integral lift $a$ the two negative projections $(1-g)a/2,(1-w)a/2$ are now integral and give $D_g,D_w$ on the chosen class, as seen on the cyclic restriction. Their difference lies in $A^{-v}$ and hence reduces into $\bar B$. Conversely if the projections agree on a class, it is the sum of classes having the same sign at $g$ and $w$, since the projections are idempotent. Lift a class of either common sign to $a,a'\in A$ with that sign at $g,w$ respectively. Such lifts exist by the cyclic lists, as $C$ is trivial. Then $b=\bar a+\bar a'$ is in $\bar B$ and $Xb=Y\bar a'\in W$. Thus $Yb=0$ and $Y\bar a=Y\bar a'$. These equal vectors lie in the reductions of the two \emph{opposite} $g$-sign lattices in $A^{-v}$, so vanish. This proves the kernel assertion.

It follows that $N$ has rank four. This gives four copies of $J$ as in Theorem~\ref{thm:hiddenadams}. On the original norm space the rank of $Y$ equals the number of free orbits of the plane acting on $\bar L_2$, namely
\[
                    (196884-276-4372-276+2\cdot36)/4=48008.
\]
Each free $\bar P$-module contributes two, each $J$ gives one, and the two-point terms for $g$ give zero. Hence $F$ has $24002$ free modules, four $J$ and $1140$ of those two-point terms. Applying the exterior calculation above gives
\[
 \Phi(\psi^4 L_2)=12+2\cdot36-4\cdot48-4\cdot1140-4\cdot4(Z+Z^{-1}),
\]
as required. As before this proves nonperiodicity and infinite additive rank.
\end{proof}

\subsection{A change of order forces nonperiodicity.}\label{sec:lasttwo}
We give a general reason that the two flags in Theorem~\ref{thm:elementary} detect an infinite-rank phenomenon. This also gives a criterion for periodicity on a \emph{single} modular representation, complementary to the whole-ring problem in \cite{BJ}.

\begin{lem}\label{lem:wedgeband}
Let $k=\overline{\F}_2$, $P=C_2^2$. For a nonprojective even indecomposable $B$ of dimension $2d$, the exterior square has exactly $d$ odd-dimensional summands, counted with multiplicity. More precisely, putting $m=\lfloor d/2\rfloor$,
\[
 \bigwedge\nolimits^2 B\simeq
 (kP)^{\binom d2-m}\oplus(\Omega k\oplus\Omega^{-1}k)^m
                 \oplus k^{d-2m}.
\]
\end{lem}
\begin{proof}
Use the top and socle of Lemma~\ref{lem:pencil}, writing $B=U\oplus V$ as spaces with $V$ the socle. For a generic pencil $D=rX+sY$ the map $D:U\to V$ is invertible. On the exterior square the component from $\bigwedge^2 U$ to $U\otimes V$ is therefore injective, and the component from $U\otimes V$ to $\bigwedge^2 V$ is onto. These assertions follow on identifying $U,V$ by the invertible map, when the components are alternating inclusion and exterior multiplication respectively. The extra term of the diagonal action goes directly from the first to the third space. Thus the rank is $2\binom d2$ and the homology has dimension $d$. This counts the odd summands by Lemma~\ref{lem:pencil}.

The multiplicity of $k$ equals the rank of contraction between invariant alternating forms $A:B\to B^*$ and invariant bivectors $C:B^*\to B$. For a nonzero contraction, $CA$ is a unit in the local endomorphism ring. Indeed
\[
 \det(1+zCA)=
 \operatorname{Pf}\begin{pmatrix}zC&I\\I&A\end{pmatrix}^{\!2},
\]
and the linear coefficient of the Pfaffian is exactly the contraction, by pairing a single pair of indices in the first block. A nonunit would be nilpotent and give determinant one. If some contraction is nonzero fix one such $C_0$. Matrices $CA$ with the same image modulo the radical as zero have zero contraction. In particular the kernel of $A\mapsto C_0 A\bmod\operatorname{rad}$ pairs to zero with every $C$, as $C_0$ is an isomorphism. This proves the rank bound since the residue field is $k$. When $d$ is even the determinant for a unit is $(1+z\alpha)^{2d}$ for a scalar $\alpha$, so the linear coefficient of its unique square root vanishes as well.

It remains to count free summands, equivalently the rank of $XY$. Choose $X$ invertible from top to socle by interchanging generators if needed. With this identification $Y$ is one Jordan block, with nilpotent part $N$. On the exterior square $XY$ has only the component from $\bigwedge^2 U$ to $\bigwedge^2 V$, namely $u\wedge v\mapsto Nu\wedge v+u\wedge Nv$. In $U\otimes U$, with $Ne_i=e_{i+1}$ and $Ne_d=0$, the kernel of $N\otimes1+1\otimes N$ has basis the sums over $i+j=s$, $d+1\le s\le2d$: adjoining entries on each such diagonal must agree, and an earlier diagonal meets a zero boundary condition. Under the alternating inclusion, exactly the diagonals of even length occur in $\bigwedge^2 U$, giving nullity $m$. Removing the free terms leaves dimension $d+4m$. This is the least possible dimension of the $d$ odd summands with the just proved bound on trivial multiplicity. Thus every remaining nontrivial term has dimension three. The two signs occur equally since $B$ is self-dual by transposing the Jordan block. See \texttt{squareband.py} for direct binary controls through $d=12$.
\end{proof}

\begin{thm}\label{thm:kperiod}
For a finite-dimensional binary four-group module $M$ over $k$, the exterior Adams operations on $[M]$ are eventually periodic if and only if every indecomposable is trivial, regular or two-dimensional. In that case eight is a period starting with the first operation. The smallest Adams-stable subring containing $[M]$ has finite additive rank if and only if $M$ is permutation.
\end{thm}
\begin{proof}
Apply the Laurent character of Lemma~\ref{lem:syz} to the exterior polynomial. If $M$ contains a nontrivial odd indecomposable, its linear coefficient is nonconstant in $Z$. Otherwise a block with $d\ge2$ gives a nonconstant quadratic coefficient by Lemma~\ref{lem:wedgeband}. Multiplicities have one sign in each degree. A transcendental specialization excludes eventual periodicity by Corollary~\ref{cor:CU}, and gives infinite additive rank since one of the first two Adams operations then has transcendental value.

The permutation cases have period dividing eight by the signed permutation argument, or by evaluating the exterior polynomial on fixed-point counts of subgroups: each orbit of size $a$ contributes $1+(-z)^a$. The marks separate permutation modules by triangularity. A two-dimensional indecomposable $B$ outside that list has $X,Y$ given by $1,\xi$ from top to socle for $\xi\notin\F_2$. Its square is $B(2,\xi)$ in the notation of Section~\ref{sec:finite}. Indeed on the tensor square with $Xu=v$, $Yu=\xi v$, we have $XY=0$, $\rk X=2$, and $Y+\xi X$ sends $u\otimes u$ to $(\xi^2+\xi)v\otimes v$ and kills the other basis vectors. Further $B^{\otimes3}$ is twice $B$ stably: the column and row calculation of~\eqref{eq:bands} applies with lengths one and two since $1+2-2\ge1$. Hence the class $b=[B]$ satisfies $(b-2)b(b^2-2)=0$, using $b[kP]=2[kP]$. Its exterior polynomial $1-bz+z^2$ at each of the four roots has reciprocal roots of order dividing eight. The four scalar checks suffice by square-freeness over $\Q$ and torsion-freeness of the split ring. This gives the period by additivity. But $M^{\otimes2}$ now contains $B(2,\xi)$, giving infinite additive rank as above. For permutation $M$ the permutation span itself has finite rank and is closed under exterior powers, proving the converse.
\end{proof}

\begin{cor}\label{cor:lasttwo}
Suppose a finite group has a subgroup $Q$ with a succession of central binary Tate operations ending in a quotient $C_2^2$. Apply these operations to an integral grade $D$ restricted to $Q$ and reduced modulo two. If the two final operations, on this four-group, give different dimensions in two different orders, then the Adams operations on $D$ are not eventually periodic. Its Adams-stable subring has infinite additive rank. For the exceptional elementary abelian subgroup of Theorem~\ref{thm:elementary} one can take $D=L_3$.
\end{cor}
\begin{proof}
Changing the last two operations can only affect an even block of length at least two, by the double Tate calculation of Lemma~\ref{lem:pencil}. Use the ring map given by the initial operations followed by the Laurent character, stopping just before the two that change order. The exterior square of the module at this stopping point occurs as a summand of the image of the exterior square, by repeated use of the exterior Tate formula in Theorem~\ref{thm:hiddenadams}. Its nonconstant contribution cannot cancel. Hence the first or second Adams operation already has nonconstant image. The preceding specialization proves both conclusions. In the indicated example the first operation uses $j$, and the coefficients at $q^2$ in $K_8$ and $f_{\phi_3}$ are $0$ and $32$. Here $\T_j(L_3/2L_3)$ has no odd summands since its first double dimension is zero. It has sixteen blocks of length at least two at the second direction. Consequently the coefficient of $Z$ on the image of $\psi^2 L_3$ is at most $-32$, by the formula of Lemma~\ref{lem:wedgeband} and Newton's identity.
\end{proof}

In particular among elementary abelian two-subgroups all of whose planes are good, periodicity, finite additive rank and goodness coincide. Indeed the only negative case without a bad plane is the one just treated, by the proof of Theorem~\ref{thm:elementary}. The positive cases have signed permutation lattices.

\section{The elementary abelian Adams test}\label{sec:elementaryadams}

We can now answer the periodicity question of \cite[\S7(2)]{CU} for \emph{every} elementary abelian two-subgroup. The two original counterexamples occur exactly at the top of the positive list for periodicity.

\begin{thm}\label{thm:elementaryadams}
For an elementary abelian two-subgroup $E\le\M$ the following conditions are equivalent:
\begin{enumerate}
\item Each of the integral grades has eventually periodic Adams operations.
\item The Moonshine subring has finite additive rank.
\item The grades are signed permutation lattices locally at two.
\item $E$ is conjugate to a subgroup of $P_4=\langle j,z,x,y\rangle$ of Section~\ref{sec:joint}.
\end{enumerate}
The first two tests give the same answers over $\Z$ and $\Z_2$. In the positive cases there is a common period. Up to conjugacy the list, including the trivial group, is
\[
     1,\ \cl{2A},\ \cl{2B},\ AAA,\ ABB,\ BBB_{16},\ P_3,\ E_*,\ P_4.
\]
The only failures of genus zero in this list are $AAA,P_3,P_4$. Outside the list, already one of weights two and three has nonperiodic Adams operations and a transcendental evaluation on the ring generated by that grade and its first two Adams operations.
\end{thm}

\begin{proof}
The implication (4) to (3) is Theorem~\ref{thm:sharp} and restriction. Theorem~\ref{thm:syperiod} gives (1) and (2) from (3). The list is read off from the mark table in Section~\ref{sec:sharp} and Theorem~\ref{thm:elementary}; in particular any subgroup of order eight meeting $\langle x,y\rangle$ in a line has a signed permutation action. It has good planes and hence is conjugate to $E_*$ by Corollary~\ref{cor:lasttwo}. We prove the stated obstruction in every remaining case.

\lead{First reductions.}
Excluding $AAB,BBB_4,BBB_9$ by Corollary~\ref{cor:CU}, the involutions of type $A$ together with the identity form a subspace $W$ of $E$. A complement has rank at most two by the pure plane argument of Theorem~\ref{thm:elementary}. Each rank-three subgroup meeting $W$ in a line has good planes and must be $E_*$ or have the stated weight-three obstruction by Corollary~\ref{cor:lasttwo}.

Suppose $W$ contains a plane $A_0$. Its centralizer is $2^2.{}^2 E_6(2)$ with centre $A_0$ \cite{Atlas,CT}. Over the three involution positions $2,3,4$ in the simple quotient, the types of the four lifts in a fibre are respectively
\[
                      AAAB,\quad ABBB,\quad BBBB.
\]
Indeed the involution positions outside the centre are $5$--$8$, $9$--$12$ and $13$ in the library table \texttt{2\^{}2.2E6(2)}. Compute the fusion either via its extension by two and \texttt{2.B} or via the full normalizer with outer group $S_3$. For each position the multiplicity in a fibre is four times the centralizer order below divided by the centralizer order above. Thus $W=A_0$. Every extension by a point outside $W$ must use the single last class, giving exactly $P_3$. This covers all groups except rank four with $\dim W=2$.

\lead{Two permutation orbits.}
Take a complement $P=\langle j,z\rangle$ to $W$. Use $C,R_0,H,V_0$ from Lemma~\ref{lem:tri}. We may assume that $P$ together with any point of $W$ gives $E_*$. Thus $W$ maps injectively into $M_{12}$ with every nonidentity image of cycle type $1^4 2^4$. In fact the alternative $r=0$ at any one point was excluded by Corollary~\ref{cor:lasttwo}. Fix the first image $\xi$ of an ordered basis. The $30$ possibilities for the second $\eta$ fall into two orbits under $C_{M_{12}}(\xi)$:
\[
\begin{array}{c|c|c|c}
 \text{length}&\text{common fixed sites}&
      K_2\text{ odd summands}&\text{free multiplicity on }K_2\\\hline
 24&2&2k&1\\
 6&0&2\Omega k\oplus2\Omega^{-1} k&0
\end{array}
\]
Here $K_2$ denotes weight two on the quotient by the two Tate operations at $j,z$. Use the twelve signed sites of Section~\ref{sec:flags} for the second column. In the first orbit use $x,y$. In the second use $x$ and $(0\,\infty)(1\,7)(2\,8)(3\,4)$. For the latter, on substituting the reduced matrices $FP'F$ one finds that the product of the two differences $X,Y$ vanishes and their images sum to the common kernel of dimension six. The equations $Xu=Yv=Xv+Yu=0$ on pairs have nullity $14$, also for the transposed matrices. After subtracting $12$ for constant kernel vectors times linear polynomials, this gives two summands of index one in each direction by the pencil argument in Section~\ref{sec:families}. These exhaust the dimension. See \texttt{period2rank.py}. The second orbit therefore gives $2Z+2Z^{-1}$ on the grade itself. As in Corollary~\ref{cor:CU} this suffices for both obstructions, regardless of lifting.

\lead{Lifting the first orbit.}
The ordered pair in this orbit is conjugate to the images of $x,y$. The same orbit length $24$ holds in the dodecad description since the two orbit lengths are distinct. Use $\delta_u=1+u$ on $V_0$. We need just
\[
       (\ker\delta_\xi)\cap\im\delta_\eta
                 \cap\im\delta_{\xi\eta}
               =\delta_\eta(\ker\delta_\xi).
\]
In the dodecad model both spaces have size four. The inclusion from right to left is immediate. For the count take the binary even subsets modulo complement from Section~\ref{sec:rankthree}, retain the differences with $\eta$, filter by invariance under $\xi$ and membership in the differences with $\xi\eta$. Separately take the $\eta$ differences of the $\xi$-invariants. The same script includes both counts and verifies the two orbit lengths in both models by listing the commuting choices and acting with the order-$192$ centralizer.

Modulo $PH$, the two copies of $V_0$ describe changes to the lifts. Each of the three nontrivial elements of $W$ individually differs from $x,y,xy$ respectively by an element of $(1+u)(V_0\oplus V_0)$ at its image $u$. This follows from the three $AC$ projections in the $r=4$ argument of Theorem~\ref{thm:elementary}. Conjugating by $R_0$ we can match the first. Commutation and the condition at the product now place the second difference in the left side of the displayed equality on each copy. So a second conjugation preserving the first modulo $PH$ matches both. Over $PH$ there is just one lift of type $A$ for each of these images by the $H$-twist exclusion and the plane types in the same argument. Consequently $E$ is conjugate to $P_4$. This proves the theorem.
\end{proof}

This explains the need for the arithmetic operation in the negative test. For the two original groups every grade has periodic operations even though the scalar series fail. In the exceptional rank-three example with all planes good, interchanging two scalar tests forces nonperiodicity.

\section{Periodicity for all noncyclic abelian two-groups in the Monster}\label{sec:abelianadams}

The restriction to elementary groups can be removed at the price of just two explicit conditions. In the next statement \emph{rank} of an abelian two-group is its minimal number of generators.

\begin{thm}\label{thm:abelianadams}
Let $P\le\M$ be a noncyclic abelian two-group, $E=P[2]$. The following are equivalent:
\begin{enumerate}
\item Every integral grade has eventually periodic Adams operations.
\item The integral Moonshine subring has finite additive rank.
\item Every grade is signed permutation locally at two.
\item $E$ is conjugate into $P_4$, $P$ contains no $\cl{4C}$, and if $E$ contains an $AAA$ plane then $P=E$.
\end{enumerate}
The answers agree over $\Z$ and $\Z_2$. In the positive case the period can be taken uniform from the start at positive indices. In the negative case one of weights two and three witnesses nonperiodicity and yields a transcendental value by an operation of index at most four.
\end{thm}

\subsection{The square root over a plane of Fricke involutions.}

\begin{lem}\label{lem:AAAroot}
Take $K$ of type $AAA$. Let $g\in C_\M(K)$ have type $\cl{4D}$, $t=g^2$, and suppose $Kt$ consists of $\cl{2B}$ elements. There is exactly one such case up to conjugacy of $K,g$. At weight two, applying $\T_t$ and then $\T_g$ to the binary reduction gives, as $K$-module,
\[
                           2\Omega k+2\Omega^{-1} k .
\]
Here the plus denotes direct sum and $\Omega$ is the syzygy at $K$.
\end{lem}
\begin{proof}
Use the table of $C_\M(K)=2^2.{}^2 E_6(2)$ in Section~\ref{sec:elementaryadams}. The square is at position $13$. The only position squaring there and fusing to $\cl{4D}$ is $54$. Thus it suffices to calculate in any one model. We give exact binary instructions to certify that the model lifts. Merely matching the three separate Jordan forms on $K$ would not give the answer.

Project at $t$. In $\mathrm{Co}_1$ the three elements of $K$ have position $2$, and the product of the differences for a generating pair has rank two on the binary Leech space $W_0$. Indeed $\langle K,t\rangle$ is the $P_3$ configuration by the fibre at $13$. In the realization of Section~\ref{sec:comparison} we can take $t$ to be the swap $j$. On the binary space the plane permutes twelve pairs of lines by the site permutations $x,y$, as in Lemma~\ref{lem:projectC} and Section~\ref{sec:ccadams}. The stable planes have trivial stabilizer action on each line, since $x,y$ centralize the order-three eigenvalues on a fixed site. Thus the module consists of two copies of the permutation on the twelve sites, with one regular orbit in each. This suffices over a splitting field, or by descent for permutation modules. By the two rank counts in Proposition~\ref{prop:fourquat}, these data determine the ordered pair up to Conway conjugacy.

Here are representatives, giving lists of images of $0,\ldots,23$ on the Golay coordinates of Section~\ref{sec:rankthree}. Use unsigned permutations $X,Y$ for the plane, and permutation $G$ with signs changed on the hexadecimal dodecad $\mathrm{333cf0}$ for the root. The three rows are respectively
\[
\begin{array}{rrrrrrrrrrrr}
0&3&2&1&4&6&5&7&8&9&11&10\\
20&21&23&22&16&17&19&18&12&13&15&14\\ \hline
9&3&8&1&16&5&6&17&2&0&11&10\\
20&13&14&22&4&7&18&19&12&21&15&23\\ \hline
4&12&17&20&0&18&19&8&7&16&15&22\\
1&14&13&10&9&2&5&6&3&23&11&21
\end{array}
\]
Each list runs across two successive rows. Use the same letters for the binary matrices. They are commuting involutions. The three differences at $X,Y,XY$ have rank eight, with product rank two for the first pair. The four elements of $G\langle X,Y\rangle$ have difference of rank twelve with totally singular image, hence position $3$.

Use the lift algebra of Proposition~\ref{prop:fourquat} to impose that all seven products square to one modulo $\langle t\rangle$. Further impose that the three lifts on the plane have zero sign on their fixed spaces in $W_0$. A solution on the three lists, using the ordered basis of \texttt{qplanes.py} with low bit first, is the concatenation
\[
                  l_X+2^{24}l_Y+2^{48}l_G
                    =\mathrm{0x40000001c060000}.
\]
There are $18$ free bits in this linear system. Each position-$3$ lift with this square in the central quotient squares to $t$ upstairs, by positions $13,14$ in the involution centralizer.

We justify in full the compatibility of the three signs on the plane. Individually each position-$2$ lift with zero sign on its fixed vectors is kernel-conjugate modulo $\langle t\rangle$ to the corresponding projected $ABB$ lift. Indeed the difference of the linear functionals vanishes on the kernel of the difference from identity, hence is a coboundary. The same statement holds simultaneously. The difference from the plane already known to lift is a cocycle in $W_0^*$ which restricts to coboundaries on all cyclic subgroups. For a permutation module every such cocycle is a coboundary: on a transitive orbit, evaluation at one point on its stabilizer determines the class by induction adjunction, and is a homomorphism to the additive field, detected on cyclic subgroups. Thus after kernel conjugacy we can use the actual $AAA$ lifts. The root commutes with them upstairs since it and all its translates by them square to $t$. This gives the required configuration.

Finally by the current-space argument in Lemma~\ref{lem:pairfront} the weight-two quotient in the statement is the Frobenius twist of $(1+G)W_0$. On this twelve-space put $U=1+X,V=1+Y$. We find $UV=0$, common kernel of dimension six and sum of images of dimension six. For this pair and its transpose the system
\[
             Uu=Vv=Vu+Uv=0
\]
has nullity fourteen. As in Section~\ref{sec:elementaryadams}, this gives two syzygies of index one on each side and accounts for all twelve dimensions. The finite steps, including the actual lift, are in \texttt{aaa4.py}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:abelianadams}]
Suppose first (4) fails. For the elementary obstruction use Theorem~\ref{thm:elementaryadams}. If $P$ contains a $\cl{4C}$ it contains an order-eight group as in Theorem~\ref{thm:42period}, by adjoining an involution outside that cyclic group. We may therefore assume $E$ conjugate into $P_4$ and take an $AAA$ plane $K$ and an element $g$ of order four. Its square cannot belong to $K$, by the absence of square roots at position $3$ in $2.\mathrm B$ applied at another involution of $K$. Thus $Kg^2$ consists of $\cl{2B}$ elements. The order-four table at a second involution of type $B$, and the exclusion of $\cl{4C}$ also among the translates, force type $\cl{4D}$. Lemma~\ref{lem:AAAroot} now gives the nonconstant value $2Z+2Z^{-1}$ on weight two itself under the Laurent test. As in Corollary~\ref{cor:CU} this suffices. Every obstruction transfers to $P$ by composition with restriction.

Conversely assume (4). The elementary case is done. At rank two the plane is $ABB$ or $BBB_{16}$. With just one factor larger than two use the signed bases for $C_4\times C_2$ and the positions $140,141,145$ for $C_8\times C_2$. At all higher exponents or other positions a fourth power direction of type $\cl{4C}$ occurs by the power tables of Sections~\ref{sec:fourtwo} and~\ref{sec:eighttwo}. With two factors larger than two the plane must be pure, by the forced mixed $\cl{4A},\cl{4C}$ direction of Section~\ref{sec:pair}. There is no eighth root there, and Theorem~\ref{thm:pairpure} applies. At larger ranks the only remaining $E$ is $E_*$, so use Theorem~\ref{thm:rkthreefull} and the signed bases in its proof. This proves (3), which implies both (1) and (2) by Theorem~\ref{thm:syperiod}.
\end{proof}

\begin{cor}\label{cor:ledger89zzzranks}
If $G\le \M$ has a noncyclic abelian Sylow two-subgroup and all its odd Sylow subgroups are cyclic of order at most $p^2$ at $p$, both integral periodicity and finite additive rank are decided by condition (4) on that Sylow two-subgroup.
\end{cor}
\begin{proof}
Apply Theorem~\ref{thm:syperiod} in the positive case and restriction in the other direction.
\end{proof}

\section{Adams operations on the dihedral groups of order eight}\label{sec:dperiod}

The dihedral subgroups with identical ordinary trace data in Section~\ref{sec:diaA} are also distinguished by Adams operations. The discrepancy between the two flags already occurs in weight two.

\begin{thm}\label{thm:dperiod}
Let $P=\langle g,v\rangle\le \M$ be dihedral of order eight, $g^2=t$ central. The integral grades have eventually periodic Adams operations if and only if the integral Moonshine subring has finite additive rank. Either holds precisely when
\begin{enumerate}
\item each reflection plane is $AAA,ABB$ or $BBB_{16}$, and
\item the group is not the smaller orbit of Theorem~\ref{thm:diaA}, with central element of type $A$, reflections of type $B$, and centralizer order divisible by five.
\end{enumerate}
For the excluded orbit the dimensions in weight two after $\T_t$, then the final two operations, are $4$ with rotation first and $20$ with either reflection first. These answers on periodicity and rank hold over $\Z$ or $\Z_2$. More generally the test applies to a Sylow two-subgroup of this type when the odd Sylow groups are cyclic of order at most $p^2$ at $p$. In the positive cases the period is uniform from the start.
\end{thm}

\subsection{The two orders of reduction.}
The necessity of the plane test follows from Theorem~\ref{thm:elementaryadams}. Take $t$ of type $A$. In the two orbits of Theorem~\ref{thm:diaA} the case at $129$ acts by signed permutation. Consider the case at $128$. Use $H=\T_g\T_t(L_2/2L_2)$ from Section~\ref{sec:quatA}. In $C_{\mathrm B}(\bar g)$ write $D=\langle\bar g\rangle\times F_4(2)$ and choose $\bar u$ at $125$ in the elementary factor of order four. The involutions at $128$ are precisely
\[
           \bar u a,\quad \bar g\bar u a,
         \qquad a\in F_4(2)\text{ in the class of length }4385745 .
\]
Indeed this class is stable under the outer action, which exchanges the two choices in the elementary factor. This gives the unique orbit of length $8771490$.

Of $a,\bar g a$ one has Baby Monster type $\cl{2B}$. To see this, the structure coefficient of $\cl{2B},\cl{2C}$ at $\bar g$ is $4524975=4385745+139230$. Every such pair lifts to commuting elements since the lifts of $\cl{2B}$ square to one and those of $\cl{2C}$ square to $t$. The sum of the class lengths forces one of the two classes of length $4385745$. These two come from $D$ and are interchanged by $\bar g$. Choose the member of type $\cl{2B}$ and its lift $w$ of Monster type $\cl{2B}$, the other lift having type $\cl{2A}$. Thus $\langle w,g\rangle$ is at position $48$ or $54$ in Section~\ref{sec:fourtwo}. On $H$ the lift of $\bar u$ is trivial by Section~\ref{sec:quatA}, and so is $g$. Hence
\[
                \dim\T_v H=\dim\T_w H=[q]V=4.
\]

In the other order the plane quotient sees the outer element $41$ of Section~\ref{sec:diaA}. In that calculation the two orbits of length two contribute two labels. The fixed momentum calculation of Section~\ref{sec:four}, imposing the unsigned site operator $\pi y$ and the interchanged operator $jy$, contributes six short vectors in each of the three glue classes, see \texttt{dperiod.py}. This gives $20$ for each reflection. Corollary~\ref{cor:lasttwo} proves both negative assertions. In fact there are at least eight long even blocks in each of the two reflection directions, since each contributes two to the corresponding excess in the pencil calculation. The coefficient of $Z$ for the second Adams operation under the Laurent test after $\T_t$ is at most $-32$.

There are two further possibilities with this centre. With all reflections of type $A$, the two projections at $125$ in Section~\ref{sec:quatA} give a single group over a fixed $g$. Use its site model there. The plane of order nine centralizes $g$ and both reflections. Its nonidentity elements are conjugate under the centralizer of $g$, which preserves this dihedral subgroup. Hence the summand fixed by each line is permutation by the three-rotation comparison and conjugation. This proves permutation by Lemma~\ref{lem:plane}. With one pair of reflections of each type, the structure coefficient $\cl{2A},\cl{2D}$ at $\bar g$ in the Baby Monster is $139230$. The lengths in Section~\ref{sec:diaA} force one orbit, as the plane of projections has a unique member of type $\cl{2A}$. Use the two reflections $\pi y,jy$ there. The fixed rotation part is signed permutation on the lattice model, and the nontrivial rotation pieces on the Monster side are induced from the plane $\langle x,\pi y\rangle$ of type $AAA$. Thus this action too is signed permutation.

\subsection{The index-two induction and its exterior powers.}
Suppose now $t$ has type $B$. Opposite reflections are conjugate, so by the plane test both planes must be $BBB_{16}$. The lifting proof in Section~\ref{sec:diaB} gives signed permutation terms and possibly inductions of signed augmentations from $J=\langle g\rangle$. For periodicity use Lemma~\ref{lem:indadams}. Its proof works for any index two subgroup, using the two conjugate copies on restriction and allowing the other coset to exchange them. In fact $\Ind\Res\Ind=2\Ind$, so the two tests detect equality by torsion freeness. This gives a common period.

For the additive rank assertion take all signed permutation terms and the inductions of the two signed augmentations of $J$. They span a subring by the tensor identity and the cyclic order-four calculation. To see closure under exterior powers only the inductions require work. Terms of distinct bidegrees on the two copies in the exterior formula are paired inductions of terms in the same cyclic list. Those of equal bidegree are tensor inductions up to the sign of $P/J$. For a rank-three signed augmentation $A$, the only relevant exterior powers are itself and its dual up to sign. These are again signed augmentations. We show their tensor inductions are signed permutation.

Let $D=A\otimes A$ with $g$ acting by $g\otimes g^{-1}$ and $v$ switching the factors. For a sign twist the result is unchanged. On $J$, $D$ is the trivial line and two free modules. On either reflection plane it is signed permutation, since the restriction of $A$ at $t$ has a signed basis and for $gv$ one can change the basis in the first copy by $g$. To split the trivial line on $P$, identify the untwisted $A$ with $R[X]/(1+X+X^2+X^3)$ where $g$ acts by $X$. The coefficient of $X^2$ in a product defines a symmetric unimodular form for which $g$ is self-adjoint, by the antidiagonal in the power basis. Thus $D$ has an invariant contraction and inverse tensor with composite $3$, a unit. The complement is free on $J$. On the two planes it has no fixed labels or terms induced from $\langle t\rangle$. The proof at the end of Section~\ref{sec:diaB} applies verbatim: the two proper reflection types on a plane split off in conjugate pairs, free terms can be removed, and the Gaussian argument kills the remaining negative space. Freeness at $t$ forces the remainder to vanish. This proves closure.

Finally the automorphism group of this dihedral group is a two-group. The odd cyclic actions on a two-local test with this normal subgroup therefore centralize it. All previous calculations apply to the individual odd eigenmodules by restriction and summand closure. The proper two-subgroups use signed permutation or the cyclic calculation. The passage from local to integral and to the stated ambient groups now follows as in Theorem~\ref{thm:syperiod}.

\section{What hereditary vanishing would force on an odd plane}\label{sec:coflasque}

The cyclic implications of Section~\ref{sec:urano} cannot simply be imposed one line at a time. Here is a further connection between the integral vanishing question of \cite{Urano} and the generation question of \cite{CU}. Write $R=\Z_p$ and $k=\F_p$. Call a lattice coflasque if $H^1$ vanishes on every subgroup. We only use the definition. The key point is that, for Moonshine at $p\ge5$, coflasqueness on all grades would already imply coflasqueness on their tensor products, with no bound on the number of factors.

\begin{lem}\label{lem:allobjects}
If $p\ge5$, every product of two grades is a direct summand of a single grade over $R[\M]$.
\end{lem}
\begin{proof}
The claim is clear for the vacuum and the zero module. Write the grades as $X_i,X_j$, $i,j>0$, as in Section~\ref{sec:denom}. Choose a positive integer $r>i+j+2$ such that
\[
             r(i+r^2)(i+j+r)\not\equiv0\pmod p .
\]
At most four residues are excluded. Since $L_r X_i=0$, the Virasoro commutator $[L_r,L_{-r}]$ acts by $2r(i+r^2)$ on $X_i$ and gives a splitting of $X_i$ into $X_{i+r}$. Set $b=i+j+r$. The coefficient of $u^2v^b$ in Theorem~\ref{thm:splitden} gives
\[
 X_{2b}\ \cong\ X_{b+1}\ \oplus
 \bigoplus_{\substack{a+c=b\\0<a<c}} X_a\otimes X_c
 \ \oplus\
 \begin{cases}\bigwedge^2 X_{b/2}& 2\mid b,\\0&2\nmid b.\end{cases}
\]
The desired product occurs since $i+r>j$.
\end{proof}

\begin{thm}\label{thm:coflasque}
Let $P$ have type $C_p^2$ with $p\ge5$. Suppose all Moonshine grades are coflasque over $R[P]$. Then in the tensor category of all their sums and summands there are at most
\[
                  p+3+(p-3)/2
\]
isomorphism types of indecomposables. Apart from the transitive permutation lattices every one has rank $p^2+d$, with $3\le d\le p-2$ odd, and there is at most one per $d$. On \emph{each} line $A$ its degree-zero Tate quotient, acted on by $P/A$, is a single block $J_d$. Consequently the integral ring generated by the grade summands using just sums, differences and products has finite additive rank. The genus-zero test always fails here.
\end{thm}

\begin{proof}
By Lemma~\ref{lem:allobjects} and self-duality of the grades, for all objects $X,Y$ both $\operatorname{Hom}_R(X,Y)$ and its dual are coflasque. For a chosen line $A$, set $C=P/A$ and write $W(X)=\widehat H^0(A,X)$. All restrictions to $A$ are permutation. The map
\[
      \operatorname{Hom}_{RP}(X,Y)\longrightarrow
                  \operatorname{Hom}_{kC}(W(X),W(Y))
\]
is onto. Indeed for $U=\operatorname{Hom}_R(X,Y)$ its target is $W(U)^C$ by the Tate tensor formula on permutation modules. In
\[
           0\longrightarrow N_A U\longrightarrow U^A
                    \longrightarrow W(U)\longrightarrow 0
\]
the kernel is the dual of $(U^\vee)^A$ as a $C$-lattice, by the norm on coinvariants with its zero torsion kernel. The latter fixed lattice has vanishing first cohomology for $C$ by inflation and hence is permutation. So is its dual. Taking $C$-invariants proves surjectivity.

Thus if $X$ is indecomposable then $W(X)$ is zero or indecomposable, since its endomorphism ring is a quotient of a local ring. Two indecomposables with isomorphic nonzero images are isomorphic, by lifting an isomorphism and its inverse and using locality on their composites. The argument applies also with permutation lattices adjoined since Shapiro's lemma gives the required vanishing for the additional Hom spaces. In particular $J_1$ and $J_p$ identify $R$ and $R[P/A]$. If $W(X)=0$ for all lines, all nonidentity character values vanish, so $X^A$ has regular rational character up to multiplicity. It is permutation by inflation, hence free for $C$. As $X$ is free on $A$, lift the free generators of $X^A$ along $N_A$. They generate $X$ by Nakayama's lemma applied along $A$, and rank gives freeness.

We are left with $W(X)=J_d$, $2\le d<p$. Its dimension is the ordinary trace on a generator of $A$, and is congruent to $\rk X$ modulo $p$. Hence this same $d$ occurs at every line. We have $X\cong X^\vee$ by lifting, since the block is self-dual. We can moreover lift a perfect invariant form on $J_d$ of sign $(-1)^{d-1}$ to one of the same sign on $X$, by symmetrizing the lift with that sign and using locality. For the block form take the $(d-1)$st symmetric power of the natural two-dimensional unipotent block with its alternating form. Since $d-1<p$ this symmetric power has perfect induced form and a single Jordan block, for example by successive finite differences.

Let $D=X^P$ and use this perfect form. It pairs $D$ with itself into $pR$, since a unit pairing would split off the trivial lattice. Also $p^2D^\vee=N_P X\subset pD$, since a norm surviving modulo $p$ would split off the regular lattice. For the latter, the map from the regular lattice is injective modulo $p$ by the socle test and splits there by self-injectivity. A retraction lifts by reading its identity coordinate and translating, then inverting the composite. Here and below the dual of a fixed sublattice in its rational span is the orthogonal projection of the whole lattice by primitivity. Thus $pD^\vee=D$.

Write $U=X^A$, a permutation lattice for $C$. Its rational trace off the identity is $d$ by averaging over $A$. Hence it consists of $d$ trivial and $m$ regular terms. In particular $\rk D=d+m$ and $\rk X=d+p^2m$. Now
\[
          W(X)^C=D/(D\cap pU^\vee)
\]
by the same exact sequence. Under the perfect pairing on $D$ divided by $p$, the denominator modulo $pD$ is precisely the annihilator of $N_CU/pD$. Indeed $\langle z,N_Cu\rangle=p\langle z,u\rangle$ for $z\in D$. The latter image has dimension $m$ by the permutation decomposition. Thus $m=\dim W(X)^C=1$. If $d$ were even, the perfect form on $X$ would be alternating in odd rank, which is impossible.

This proves the bound. Apply the finite-kernel assertion of Lemma~\ref{lem:Reiner} to this tensor span and Theorem~\ref{thm:oddrestriction} for the genus-zero assertion.
\end{proof}

\subsection{The exterior power where the argument changes.}
Adjoin all permutation lattices to this category, allowing sums and summands. Tensoring with $R[P/A]$ just induces the restriction to $A$, so this does not introduce new nonpermutation types. Denote the resulting category by $\mathcal C$ and write $X_d$ for a nonpermutation type of rank $p^2+d$.

\begin{prop}\label{prop:oddclosure}
Under the hypothesis of Theorem~\ref{thm:coflasque}, either no $X_d$ occurs or they all occur. Write $e=p+1-d$ and $M_d=\bigwedge^p X_d$. The following conditions are equivalent.
\begin{enumerate}
\item The additive span of $\mathcal C$ is closed under all Adams operations.
\item For every occurring $d$,
\[
 M_d \simeq X_e\oplus R^{d-1}\oplus
 R[P]^{a_d},\qquad
 a_d=\frac{1}{p^2}\left(\binom{p^2+d}{p}-p^2-p\right).
\]
\item For every occurring $d$,
\[
 H^1(P,M_d)=H^1(P,M_d\otimes X_e)=0.
\]
\end{enumerate}
In particular the last test suffices for finite additive rank of the full integral Moonshine ring at $P$.
\end{prop}
\begin{proof}
Use $W$ at one line. The block $J_d$ is the restriction of the symmetric power of degree $d-1$ of the natural two-space to a cyclic unipotent subgroup of $\mathrm{SL}_2(k)$. Its endomorphisms contain $J_3$ as a summand. Indeed the image of $\mathfrak{sl}_2$ acting by differentiation has nondegenerate trace pairing. On the diagonal generator the trace of the square is
$\sum_{i=0}^{d-1}(d-1-2i)^2=d(d^2-1)/3$, a unit, and the two off-diagonal generators pair to half this value by invariance. The adjoint action of the unipotent generator is a single three-block. Thus the tensor category contains $X_3$ by the description of the images of its indecomposables. Likewise $J_3\otimes J_d$ has summand $J_{d+2}$ if $d+2<p$, by multiplication of symmetric powers and the bidegree $(2,d-1)$ part of comultiplication. Their composite on the larger symmetric power multiplies by the unit $\binom{d+1}2$. This proves the first assertion.

We compute the Tate module at \emph{every} line. Put $U=X_d^A$, so $U\simeq R^d\oplus R[C]$, $C=P/A$, and $U/N_A X_d=J_d$. We have
\[
 W(M_d)\simeq N_A X_d/pU
        =\ker\big(k^d\oplus k[C]\longrightarrow J_d\big).
\]
To verify the first isomorphism, choose a generator $a$ of $A$ and send $N_A x$ to the Tate class of $x\wedge ax\wedge\cdots\wedge a^{p-1}x$. On a permuted basis of $X_d$ only whole regular orbits contribute, since there are just $d<p$ singletons. On each such orbit the determinant modulo $p$ of the translates of $x$ is the $p$-th power of the sum of its coordinates on that orbit, by the augmentation filtration. This equals the sum in $k=\F_p$. This proves well-definedness, linearity and bijectivity, and the formula gives equivariance. The displayed kernel is
\[
                         k^{d-1}\oplus J_{p+1-d}.
\]
Indeed $k[C]$ must surject onto the block. The invariant vectors of $U$ also surject onto its socle by the exact sequence in the preceding proof. The norm of the regular term maps to zero, so a trivial generator maps to the socle. Subtracting a suitable multiple of that generator from the $(d-1)$st radical power of a regular generator starts the indicated longer kernel block.

Condition (2) implies (3) by tensor closure. Conversely assume (3) and let $L=X_e\oplus R^{d-1}$. The lifting argument for morphisms applies to $L,M_d$ in both directions. Indeed both are self-dual, the Hom lattices have vanishing first cohomology on $P$ by (3), and restrictions to each line are permutation by taking subsets, since $p$ is odd. Lift the isomorphism $W(L)\simeq W(M_d)$ and its inverse at one line. Their composite on $L$ is a unit. To see this, the kernel in $\operatorname{End}(L)$ is in its radical. Reduction to the semisimple quotient tests each diagonal isomorphism type separately and an entry killed by $W$ cannot be invertible on either type. Thus $L$ splits off. On every line the remainder has zero Tate module by the dimension count. It is coflasque by (3), hence free by the free-generator argument above. Ranks give (2).

Finally exterior powers of degrees below $p$ split off tensor powers by antisymmetrization. The Newton identities then show that (1) puts $p[M_d]$ in the span of $\mathcal C$. This span is saturated by Krull--Schmidt, so $M_d$ belongs to $\mathcal C$ and (3) follows. Conversely suppose (2). For $r<p^2$ write $r=ip+j$ with $0\le i,j<p$. The exterior power of degree $r$ is a summand of $M_d^{\otimes i}\otimes\bigwedge^j X_d$. The wedge product after comultiplication multiplies by $r!/((p!)^i j!)$, a unit. The higher degrees follow by duality and the trivial determinant. Exterior powers of permutation lattices are permutation here. Exterior addition and Newton's identities give (1). Pass back to $\Z$ as before.
\end{proof}

The hypotheses on the grades in Theorem~\ref{thm:coflasque} do not supply the two vanishings by the same tensor argument. At degree $p$ the antisymmetrizer no longer splits by division by the factorial. The test isolates exactly this additional question for closure of the indicated span. Failure of closure would still allow a larger ring of finite rank. For the four primes occurring in the Monster, \texttt{foldexterior.py} checks the modular calculations and also drops the surjectivity on invariant vectors as a control. With that map zero, the kernel would instead be $k^d\oplus J_{p-d}$.

\section{Periodic grades generating infinite additive rank}\label{sec:qperiod}

The two properties separated by the next result are the grade-wise periodicity in \cite[\S7(2)]{CU} and the optimistic finite-rank condition in \cite[\S7(4)]{CU}. This separation occurs even on a group for which every species gives a Hauptmodul.

\begin{thm}\label{thm:qperiod}
Let $Q\simeq Q_8$ in the Monster, with the notation of Sections~\ref{sec:quatA} and~\ref{sec:quatB}. The following is the integral classification for quaternion groups of order eight. Period refers to the exterior Adams sequences of the individual integral grades, and rank to the additive rank of the whole Moonshine subring.
\[
\begin{array}{c|ccc}
\text{type}&\text{good}&\text{period}&\text{rank}\\\hline
 t\in\cl{2A}&\text{yes}&\text{yes}&\text{finite}\\
 AAA&\text{no}&\text{yes}&\text{infinite}\\
 ACC&\text{yes}&\text{yes}&\text{infinite}\\
 CCC,\ e=2&\text{no}&\text{yes}&\text{infinite}\\
 CCC,\ e=0&\text{no}&\text{no}&\text{infinite}\\
 DDD,\ d=6&\text{yes}&\text{yes}&\text{finite}\\
 DDD,\ d=8,12&\text{no}&\text{no}&\text{infinite}
\end{array}
\]
Here $e$ is the rank of the product of the two differences on $W_0$ at $t$, as in Proposition~\ref{prop:fourquat}. Periods are common to all grades, with no preperiod. A negative answer excludes even eventual periodicity. In each of the three rows with periodicity and infinite rank there are continuum many species which agree on \emph{all} the individual Adams operations of all grades. The period and rank answers apply over both $\Z$ and $\Z_2$. Order eight in the separation of these two properties is minimal.
\end{thm}

\subsection{The simultaneous sign.}
For $CCC$ at $e=2$ use $t=j$ and projected $x,y$ by Proposition~\ref{prop:fourquat} and Lemma~\ref{lem:AAAroot}. The module $C$ is permutation by the $P_3$ computation. The argument of Lemma~\ref{lem:projectC}, including the weight-three trace $36$, gives $(-1)^{\sum p_i}$ on the fixed labels for each of $x,y,xy$ (\texttt{qsigns.py}).
Consequently on the common fixed labels the three projectors commute and sum to zero. Each site orbit of length two contributes twice its coordinate to the sum of exponents and the orbit of length four contributes six times its coordinate. On the half coset the three length-two orbits and the one length-four orbit therefore give even total parity as well.

Here is the splitting detail for the use of these signs. For any of the three directions on $C$, the sign decomposition of its Tate space is preserved by the normalizer in $Q$, since inversion changes neither sign. Its remaining binary involution interchanges any free pairs inside the two sign pieces separately. A regular orbit of $C$ splits by lifting a generator and its dual from $t$. For each orbit of length two lift an exchanged pair in the Tate space of its stabilizing direction to a cyclic term and its translate. In even weight these are lines. In odd weight the two signed augmentations are used, exactly as in Section~\ref{sec:diaB}. The translates split by independence modulo the endomorphism radical and induction adjunction. All these removals leave the full quotient unchanged with its three projectors, since the induced terms have zero full quotient. Now $C$ is trivial. In odd weight take one syzygy, tensoring the first Tate space with a trivial binary line. The three signs all reverse by the cyclic calculation and the sign at $t$ becomes positive. In even weight no change is needed. Lemma~\ref{lem:simq} applies with $\delta$ the weight modulo two.

Thus for all of $AAA,ACC,CCC$ with $e=2$ in the last case, apart from inductions the even grades have terms $1,E$ with possible linear sign twists, and the odd grades have $F_1,F_2$ with possible linear sign twists over the unramified quadratic ring. Here the first two cases use Lemmas~\ref{lem:qplus} and~\ref{lem:qglue}. The actual induced terms in this description come from signed lines or the signed augmentations of the cyclic subgroups, allowing the regular modules as well.

\subsection{Exterior calculation on the quaternion blocks.}

Work up to inductions from proper subgroups, retaining the three cyclic restrictions as separate checks. These tests detect equality over $\Q$ after extending the split group by scalars. Indeed a class restricting to zero annihilates each induction. The identity on their sum is obtained by combining the three elements $\tfrac12\Ind_J^Q1$ for the three cyclic $J$ of order four by $u+v-uv$. Each is idempotent and acts as identity on inductions from its own $J$ by the tensor identity. For the latter assertion, restriction of $\Ind_J^Q1$ to $J$ is two copies of the unit. Thus a class in this sum restricting to zero vanishes.

First, the $F_i$ have representatives of rank three with determinant one. Let $W=\mathcal O$ be the rank-four Hurwitz lattice and $W_1,W_2$ the rank-two summands over the unramified quadratic ring, indexed by the slopes in the $H_i$. Form the lattice obtained from $1\oplus W_i$ by adjoining half the sum of the unit generator and a vector representing the unique nonzero socle direction in $\bar W_i$ (choose any nonzero vector there). This is stable and has the asserted determinant. On each cyclic group of order four it is the nonsplit signed augmentation of trace $1$, since its two constituents are glued on a nonzero socle vector and $W_i$ is free over the local Gaussian extension. Its syzygy restricts to regulars and one negative line. The two constructions taken together descend by using conjugate choices, or by gluing the trivial plane to the whole socle of $\bar W$. Lemma~\ref{lem:qplus} gives the two $H_i$ stably, distinguished after extension by their slopes. This proves the claim up to exchanging indices.

For either rank-three class $f$ we have $f^4=1$ and the exterior polynomial with alternating signs is
\[
                         1-fz+f^{-1}z^2-z^3.
\]
Here the dual is the stable inverse. At $f=1,-1$ the factorization uses $1\pm z$, and for $f^2=-1$ it is $(1-fz)(1-fz^2)$. The reciprocal roots all have order dividing eight.

We next compute for $E$. Denote the class of $H_1+H_2$ by $h$. The polynomial in the indicated quotient is
\begin{equation}\label{eq:qpoly}
       1-Ez+EWz^2-Wz^3+h(z^4-z^5)+Wz^6-EWz^7+Ez^8-z^9 .
\end{equation}
Here and below we use the same letter $W$ for the class of that lattice. To verify the calculation, take a basis of the binary kernel of the map
\[
       k[Q]^2\longrightarrow k[Q],\qquad
                      (a,b)\longmapsto a(i-1)+b(j-1)
\]
with $k=\F_2$. This is $\bar E$. Use left multiplication on the two copies. The following ranks have a short replay in \texttt{qadams.py}. The last column is the rank of $(1+i)(1+j)(1+t)$, hence the number of free terms.
\[
\begin{array}{c|rrr}
     &\dim&\rk(1+t)&\rk(\text{norm})\\\hline
       E&9&4&0\\
       \bigwedge^2 E&36&16&2\\
       \bigwedge^3 E&84&40&10\\
       \bigwedge^4 E&126&60&14\\
       E\otimes\bigwedge^2 E&324&160&40
\end{array}
\]
For explicit instructions order the group by $i^a j^b$ at index $a+4b$ with $0\le a<4,0\le b<2$. Take the column minors of the two generator matrices at the indicated exterior degree, then multiply the three binary differences. Every rank is a rank over the prime field.

On $E$ the restriction at $t$ has one trivial line and four regular terms. Put $B_i=\bar W_i=B(1,\xi_i)$ where $\xi_1,\xi_2$ are the two cube roots different from one. The image of $1+t$ on $\bar E$ is $B_1+B_2$ after extension by the negative lattice calculation of Lemma~\ref{lem:qplus}. In the third and last rows involving respectively $\bigwedge^3 E$ and $E\otimes\bigwedge^2 E$, removal of the free summands leaves rank four and negative scalar action by $t$. Indeed all fixed exterior labels in degrees two and three use one exchanged pair and have negative sign there. The binary actions remaining are $B_1+B_2$ by the exterior Tate formula of Section~\ref{sec:hiddenadams}. Thus $(1+i)(1+j)$ vanishes on the reductions, so these are both $W$ by the Hurwitz calculation. Since $E^2=1$ in the quotient, this proves the two claimed coefficients.

For $\bigwedge^4 E$ the surviving sign at $t$ is positive. The Tate module is $\bigwedge^2(B_1+B_2)=2+kP$ over the splitting field, using the distinct slopes. Split off the regular $P$-orbit integrally by lifting at $t$. Each cyclic restriction of $E$ is the unit and two regulars. The two invariant four-subsets in its fourth exterior power are just the two four-cycles, each with negative sign. After the removal there are only these negative lines and regular terms, so Lemma~\ref{lem:qplus} gives $h$ modulo free terms. The remaining coefficients follow by duality, since $E$ is self-dual with trivial determinant, $h$ is self-dual, and $W$ is self-dual after extension by the determinant forms on $W_1,W_2$. This proves~\eqref{eq:qpoly}.

We need just three further identities:
\[
        W^3=2W,\qquad h^2=2+2E,\qquad hW=(1+E)W .
\]
For the first, $t$ acts as negative scalar on the cube. On reduction the products between different slopes are free over $P$, and $B_i^3$ gives $2B_i$ stably by Section~\ref{sec:lasttwo}. Lift each free $P$-term as an induction of the sign from $\langle t\rangle$, using a generator and dual. Again the remaining lattice is Hurwitz, giving $2W$. The second identity follows from the stable products. For the last one take $i\ne j$. On $H_i\otimes W_j$ the image of $1+t$ modulo two is $B_i B_j$, free of rank one over $P$, since $W_j$ reduces to a module for $P$. Thus one free $Q$-term splits, leaving a rank-two lattice with $t$ negative scalar and reduction $B_j$ by the Tate calculation. It is $W_j$: the Hurwitz order acts by the same norm argument, and over the unramified extension the two possible rank-two lattices are distinguished by slope. Indeed in the presentation of $\mathcal O$ in Lemma~\ref{lem:qplus} the two eigenspaces of left multiplication by the cubic generator have rank one, and $\pi$ exchanges them with the product of the two multipliers $-2$. Up to units the valuations are $0,1$ in either order. Multiplication by $E$ gives the other product as $EH_i=H_j$. Adding proves the last identity.

The three commuting elements $E,h,W$ each satisfy a square-free polynomial over $\Q$, using $E^2=1$, $Eh=h$ and the displayed identities. Consequently we can check the reciprocal roots in their complex character values. The factorizations of~\eqref{eq:qpoly} are
\[
\begin{array}{c|l}
 E=-1 &(1+z)(1-z^4)(1-Wz^2+z^4)\\
 E=1,\ h=-2 &(1-z)(1-z^4)^2\\
 E=1,\ h=2 &(1-z)(1+z^4)(1+Wz^2+z^4).
\end{array}
\]
As $W=0,\pm\sqrt2$, the reciprocal roots have order dividing sixteen. This gives the period by logarithmic differentiation. Linear sign twists preserve it by substitution. For the cyclic restrictions and the induction terms use Section~\ref{sec:dperiod} and the cyclic result, giving a period dividing sixteen there as well. Descend along the unramified quadratic extension by restriction of scalars and torsion-freeness of the local split group. For the global assertion use the finite genus kernel and reversible recurrence as in Section~\ref{sec:squareadams}. The grades generate a finite-rank additive group before adjoining products and operations, since only a finite list occurs locally.

\subsection{A further operation detects infinite rank.}
\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:qperiod}]
For $AAA,ACC$ and the $e=2$ case of $CCC$, the preceding calculation proves periodicity on every grade. In all three cases $L_3$ contains at least one of the $F_i$ up to linear twist over the unramified quadratic ring. Indeed after taking $\T_t$ and then the full quotient at $P$ the respective dimensions are
\[
                     2048,\quad 128,\quad 32 .
\]
The first is the absolute trace at $t$. The second comes from $[q^2]H_8$ since the first root is trivial after $\T_t$ in the $ACC$ test. The third is $[q^2]f_{\phi_3}$, also given by the common half-integral sign enumeration. All removed terms have zero full quotient.

Pass to the rational span of the integral Moonshine ring, in which all exterior powers are available by Newton's identities. Take the actual lattices
\[
              U=L_3^{\otimes 2},\qquad
              D=(\bigwedge\nolimits^2 U)^{\otimes2}.
\]
The first contains $E$ locally after extension, by $F_i^2=E$ stably. Hence $\T_t\overline{\bigwedge^2 U}$ contains $B_1+B_2$ by the exterior calculation. By tensoriality $\T_t\bar D$ contains $B_1^2=B(2,\xi_1)$. Thus
\[
                         \T_t\overline{\bigwedge^2 D}
\]
contains $\Omega k+\Omega^{-1}k$ by Lemma~\ref{lem:wedgeband} and the exterior Tate formula. The Laurent character after $\T_t$ takes a nonconstant value on this element, since multiplicities in an actual module are nonnegative. This proves infinite additive rank. In contrast, the same character on all individual Adams operations of grades is constant in the variable $Z$. Indeed at each specialization the exterior polynomial of a grade has reciprocal roots of unity of bounded order by periodicity and the power-sum criterion. Thus each individual value varies over a finite set and must be constant. The nonconstant value on the further operation gives continuum many distinct restrictions of the character already on the integral ring, since it does so on the rational span. In fact periodicity fails on at least one actual lattice in this rational span, by the same argument applied to $D$.

For $CCC$ with $e=0$ the Laurent obstruction in weight two was proved in Theorem~\ref{thm:qccc}. For $DDD$ with $d=8,12$ use the block decomposition of Theorem~\ref{thm:d8d12}. In the integral-momentum part of weight two the product of a positive and a negative degree-one generator from the same size-two block gives a direct summand $B_i\otimes B_i^*=B(2,\xi_i)$ for at least one $i$. The charge is zero and these terms form an entire fixed exterior bidegree in the integer-alphabet description. Lemma~\ref{lem:wedgeband} therefore gives a nonconstant Laurent value at the latest on the second exterior power after $\T_t$. As in Corollary~\ref{cor:lasttwo}, this proves both negative assertions.

The two finite cases are signed permutation by Theorem~\ref{thm:quatA} and Proposition~\ref{prop:qfree}, so Theorem~\ref{thm:syperiod} applies. The goodness column follows from the corresponding subgroup results. Finally at smaller orders one only has cyclic Sylow subgroups of order at most the prime square, or the four-group, where the equivalence follows from Theorem~\ref{thm:elementaryadams}. This proves minimality.
\end{proof}

\begin{cor}\label{cor:ledger89zzzzzq}
For every subgroup of the Monster of order at most eight the periodicity of the integral grades and the finite additive rank of their Moonshine ring are both decided. Each property can fail when the other is replaced by the genus-zero condition, even at this size.
\end{cor}
\begin{proof}
Use Theorems~\ref{thm:qperiod}, \ref{thm:dperiod}, \ref{thm:abelianadams} and~\ref{thm:syperiod}. For the two directions of the comparison use the mixed pair in Theorem~\ref{thm:hiddenadams} and the $AAA$ plane of involutions in Theorem~\ref{thm:elementaryadams}.
\end{proof}

\section{The smallest infinitely generated Moonshine ring}\label{sec:smallest}

There is a distinction between producing an infinite list of linearly independent elements and proving that no finite set generates a ring. To bridge it, we use the odd Adams operations to move an exponent without moving its coefficient. Throughout, generation as a ring means ordinary ring generation, with the input ring defined by Adams closure as in \cite[Definition~2.1]{CU}.

\begin{thm}\label{thm:smallest}
The minimum order in the specific question of \cite[\S7(4)]{CU} is eight. More precisely:
\begin{enumerate}
\item Over $\Z$ the least order for infinite additive rank is four. The least order for failure of finite generation as a ring is eight.
\item The mixed $C_4\times C_2$ of Theorem~\ref{thm:hiddenadams} is a witness for the second minimum, even though every species gives a finite-level Hauptmodul. A second witness with this property is the quaternion configuration $ACC$ of Theorem~\ref{thm:acc}, whose grades moreover have a common Adams period.
\item For either witness and every Monster subgroup containing a conjugate of it, including $\M$, the Moonshine ring has a maximal ideal of residue field $\F_2$ with infinite-dimensional cotangent space. In particular it is not Noetherian.
\end{enumerate}
These statements hold also over $\Z_2$.
\end{thm}

\subsection{The Laurent polynomial test.}

Let $G$ be a finite group with a subgroup $H$ and a sequence of central involution quotients starting at $H$ and ending at a four-group $P=C_2^2$. The sequence may be empty. Define $\Phi$ by restriction, reduction to $k=\overline{\F}_2$, the corresponding sequence of binary Tate operations, and the Laurent character of Lemma~\ref{lem:syz}. It is a ring homomorphism to $\Z[Z,Z^{-1}]$.

\begin{lem}\label{lem:dilate}
For any split class $u$ of lattices and $r$ odd positive,
\[
 \Phi(\psi^r u)(Z)=\Phi(u)(Z^r).
\]
For \emph{every} $m\ge1$ we have
\[
 \Phi(\psi^m u)(Z)\equiv\Phi(u)(Z^m)\pmod{2}.
\]
The first equality takes place over the integers, even though the final module is in characteristic two.
\end{lem}
\begin{proof}
Restriction and reduction preserve exterior powers. For the Tate steps take the negative logarithmic derivative times the variable in the exterior formula of Section~\ref{sec:hiddenadams}. The doubled-degree factor contributes only even powers. Hence odd Adams operations commute with each step, also on virtual classes by additivity.

For the final map write $\rho$ for the Laurent character on $kP$. By \cite[Proposition~2.1]{BJ} the odd operation $\psi^r$ is a ring endomorphism on the modular split ring and sends a module to an integral linear combination of direct summands of its $r$-fold tensor power. On an even indecomposable the image under $\rho$ is therefore zero, by the partial trace argument of Lemma~\ref{lem:syz}. For the augmentation $\Omega k$ the alternating exterior polynomial maps to
\[
       1-Zz+Z^{-1}z^2-z^3=(1-Zz)(1+Z^{-1}z^2),
\]
since the determinant is trivial and the second exterior power is dual. Thus the odd values are $Z^r$. The dual and the stable tensor law give $Z^{ir}$ on all $\Omega^i k$. This proves the integer equality on an additive basis.

Finally $\psi^{2a}u\equiv(\psi^a u)^2$ modulo two in the split ring, by the universal Newton polynomials. Indeed for the formal roots of an exterior polynomial the congruence is the squaring of a sum in characteristic two. It descends to the elementary symmetric functions over $\F_2$ and holds for virtual differences too. Iteration proves the second assertion.
\end{proof}

\begin{prop}\label{prop:notherian}
Let $\mathcal R$ be the smallest Adams-stable subring generated by a family of lattice classes, containing the unit. Suppose each member of the generating family has constant $\Phi$ modulo two, but some member of $\mathcal R$ has nonconstant $\Phi$ over $\Z$. Then $\mathcal R$ has a maximal ideal $\mathfrak m$ with $\mathcal R/\mathfrak m=\F_2$ and
\[
                       \dim_{\F_2}\mathfrak m/\mathfrak m^2=\infty .
\]
\end{prop}
\begin{proof}
Put $B=\Phi(\mathcal R)$. Having constant image modulo two is preserved by the ring operations and, by Lemma~\ref{lem:dilate}, by every Adams operation. Hence $B\subset\Z+2\Z[Z,Z^{-1}]$. There is a least finite valuation $s\ge1$ among its nonzero coefficients of nonzero exponent. Take $f\in B$ attaining that valuation, with its constant coefficient subtracted. All $f(Z^r)$, $r$ odd positive, lie in $B$. Put $\mathfrak n=B\cap 2\Z[Z,Z^{-1}]$, a maximal ideal with residue field $\F_2$. Every nonconstant coefficient of $\mathfrak n^2$ is divisible by $2^{s+1}$, since at least one factor uses a nonzero exponent. But the nonconstant parts of $2^{-s}f(Z^r)$ reduced modulo two span an infinite-dimensional vector space. For example take a subsequence whose finite nonzero exponent supports are pairwise disjoint, by increasing $r$ sufficiently rapidly. Thus $\mathfrak n/\mathfrak n^2$ has infinite dimension. Take its preimage ideal under $\Phi$ and use the surjection on the indicated quotients.
\end{proof}

Equivalently, for a direct finite-generation test suppose $B$ had generators of absolute exponents at most $d>0$. The coefficient at $Z^a$ in any polynomial in those generators would be divisible by $2^{\lceil |a|/d\rceil}$, by counting factors taking nonconstant terms. The odd substitutions contradict this for every $d$.

\subsection{Application to the Monster.}
\begin{proof}[Proof of Theorem~\ref{thm:smallest}]
First take $H$ the mixed pair with cyclic classes $\cl{4A},\cl{4C}$ and plane $ABB$. Use the quotient by the central square $t$. On each full grade the $\cl{4A}$ generator acts trivially after this operation, as in Theorem~\ref{thm:hiddenadams}. Thus any direct summand, even one obtained by restricting a summand for a larger $G$, gives a module for a group of order at most two. Its Laurent value is constant, since it splits into trivial and two-point permutation terms. Yet
\[
       \Phi(\psi^{4r}L_2)=-4268-32(Z^r+Z^{-r})
                 \qquad(r\text{ odd positive}).
\]
Indeed at degree $4r$ the factors of steps $1,2,4$ with constant coefficients contribute $36+240-4544=-4268$, and the step-eight factor contributes nothing. Split the remaining polynomial into $(1+Zz^4)^8(1+Z^{-1}z^4)^8$ and take the same logarithmic derivative. This proof uses no composition rule for even operations. In particular $s\le5$ in Proposition~\ref{prop:notherian}. As a separate check, \texttt{dilations.py} multiplies the exterior polynomials and runs the integer Newton recurrence through degree $124$.

For $ACC$ the first root is again in $\cl{4A}$, so the same constancy holds on the entire generating family. The final exterior calculation in Theorem~\ref{thm:qperiod} gives a nonconstant value in the rational span, hence also on an integral ring element by clearing integer denominators. The operations used there start with the grade $L_3$ itself. Thus this argument too works on every overgroup, without requiring surjectivity of restriction from that overgroup. Apply Proposition~\ref{prop:notherian}. A finitely generated ring over $\Z$ is Noetherian, proving the required impossibility.

Conversely for $|G|<8$ all cases except the four-group have finite additive rank as a finitely generated abelian group by Theorem~\ref{thm:syperiod} and its proof. Every four-group has finite ring generation by Theorem~\ref{thm:V4finite}. A four-group of type $AAB$ gives infinite additive rank by Corollary~\ref{cor:CU}, whereas the smaller groups have finite additive rank. This proves both minima.
\end{proof}

The same conclusion on cotangent spaces holds with either the double $\cl{4C}$ pair at position $40$ or the quaternion groups $AAA$ and $CCC$ with $e=2$ as witnesses. In the first case the action on every $\T_t$ is permutation by the same $x,y$ realization as in Section~\ref{sec:ccadams}, and the fourth operation has coefficient $-16$ at $Z$. In the other two cases the first Tate action is trivial or permutation, and the further operation in Theorem~\ref{thm:qperiod} applies. These uses of constant initial values need all direct summands of all grades, not just the ordinary graded trace.

\begin{cor}\label{cor:dddgrowth}
Each of the quaternion rows $DDD$ with $d=8,12$ gives the same non-Noetherian conclusion for all its overgroups.
\end{cor}
\begin{proof}
The alphabet decomposition in Theorem~\ref{thm:d8d12} gives a direct sum on each full $\T_t\bar L_n$ of tensor products of exterior powers of regular modules and the two nonbinary modules $B,B'$, together with their duals. Selecting total charge affects only which such direct terms to take. Thus the only possible indecomposables are the transitive permutation terms and $B,B',B^2,(B')^2$. Indeed restriction of either slope to each binary line is free, and the other tensor rules are in that theorem. All give constant Laurent values. By Theorem~\ref{thm:qperiod} the second exterior power already gives a nonconstant value, hence so does $\psi^2 L_2$ by the second Newton identity. Apply Proposition~\ref{prop:notherian}.
\end{proof}

\subsection{The first difference can be genuinely simultaneous.}

\begin{cor}\label{cor:simultaneous}
In Corollary~\ref{cor:locallysame}, the long embedding has finite additive rank and periodic Adams operations. For the short embedding the Adams sequence of $L_2$ is not even eventually periodic. The Moonshine ring of this embedding, or of any overgroup, has an infinite-dimensional cotangent space over $\F_2$. In fact the latter assertion already holds for the Adams-stable unital ring generated by the single class of $L_2$. These conclusions hold over $\Z$ or $\Z_2$.
\end{cor}
\begin{proof}
Apply Theorems~\ref{thm:inversionD} and \ref{thm:syperiod} on the long side. On the short side take $\Phi$ at $z,x$ in the notation of Corollary~\ref{cor:locallysame}, with residual plane $P$. The same argument works in every short case of Proposition~\ref{prop:orbs}, starting at the $B$ point giving $3,3,3$.

As in Corollary~\ref{cor:dddgrowth}, the block description in that proposition implies constancy of $\Phi$ on every direct summand of every grade. In detail, each alphabet is $B$ or $B'$ and each exterior power is trivial or one of these two modules. The exchange on equal blocks replaces coefficients by their squares, which only interchanges the two slopes. Therefore one only obtains the trivial module, the regular module, $B,B',B^2,(B')^2$ as indecomposables. In weight two the half sector cannot contribute, since its minimum is three. In the integral sector one may choose either two single letters or a repeated letter. Both choices automatically satisfy total parity. With $D=2B+2B'$ including the dual letters, this gives
\[
         S_2=\bigwedge\nolimits^2D\oplus D^{(1)}
          \simeq 4k\oplus B^2\oplus (B')^2\oplus4kP\oplus D .
\]
Here $D^{(1)}$ denotes the Frobenius twist. A direct binary control in \texttt{simultaneous.py} starts with two identity and companion blocks for $1+a,1+b$ from top to socle and uses their duals. On $S_2$ the norm has rank four, the joint kernel has dimension sixteen and each difference has rank sixteen. In particular the last two Tate operations leave dimension four. On the long side $S_2$ is permutation, with no singletons and four labels fixed by each nonidentity element. Hence there are six regulars and six two-point orbits, giving norm rank six and joint kernel dimension twelve.

The two length-two bands in this actual sum each contribute $Z+Z^{-1}$ on taking the exterior square, by Lemma~\ref{lem:wedgeband}. The twice iterated exterior Tate formula in Section~\ref{sec:hiddenadams} includes $\bigwedge^2 S_2$ as a direct summand in the image of the exterior square of the grade. There is no cancellation of these Laurent coefficients on actual modules. Thus
\[
                [Z^{\pm1}]\Phi(\psi^2 L_2)\ \le\ -4
\]
for either exponent. Apply Proposition~\ref{prop:notherian} and the transcendental specialization argument of Corollary~\ref{cor:CU}.
\end{proof}

Consequently the marked restrictions to all proper subgroups, even with the integral multiplication in every grade, decide neither genus zero nor finite generation nor Adams periodicity. The individual isomorphisms of restrictions are allowed to differ. No assertion here identifies the restriction diagrams with coherent transition maps.

\firstpage{Scope and open questions}{back:scope}{CONCLUSIONS}
\section{Scope, checks and open questions}\label{sec:outlook}
The exceptional summand has two different measures of size. Its rank controls how accurately the original representation is approximated by a free integral lattice. Its cohomology controls some of the species invisible on the free lattice. In the nested examples the first measure tends to zero relative to the full rank, while the second has sufficient growth at a cusp to exclude every finite-level Hauptmodul. This is compatible with classical Moonshine because an integral species can distinguish lattices with the same ordinary character.

The sharper distinction is between single elements and joint actions. The two embeddings in Theorem~\ref{thm:sharp16} have the same elementwise fusion and give opposite answers. Theorem~\ref{thm:binarytest} exhibits exactly where the binary calculation separates them. Conversely the small-prime reductions of a single graded piece retain enough of the joint action to decide the universal question. That is the content of the modulus in Theorem~\ref{thm:frontmodulus}.

\subsection{What is decided.}
The following conclusions use the ring and the coefficient conventions of Sections~\ref{sec:intro} and~\ref{sec:base}. They depend on the mathematical proofs, including the local classifications. The numbers in the last column link to the detailed arguments.

\begingroup\small
\begin{center}
\setlength{\tabcolsep}{3.5pt}
\renewcommand\arraystretch{1.22}
\begin{tabular}{@{}p{125bp}p{232bp}p{74bp}@{}}
\toprule
Question & Conclusion & Proof\\\midrule
Universal genus zero & Avoidance of the minimal obstructions, with a prime label when coefficients vary & \ref{thm:118}, \ref{thm:121}\\
Cyclic first cohomology & One grade decides vanishing. Hereditary vanishing is stronger. & \ref{thm:detect3}, \ref{thm:inherited}\\
Standard integral forms & For the signed lift the field must contain the indicated roots of unity. & \ref{thm:field}\\
Integrality of species & Negative in general, with explicit families and optimal initial tests & \ref{cor:CU}, \ref{thm:coeffline}\\
Generation over $\Z$ & First infinite additive rank at order four. First failure of finite ring generation at order eight. & \ref{thm:V4finite}, \ref{thm:smallest}\\
Asymptotic freeness & A simultaneous integral splitting for all subgroups & \ref{thm:global}\\
Quasi-replicability & The even-exponent condition admits a counterexample to the proposed dichotomy. & \ref{prop:qodd}\\
Grading & Preserving the conformal vector alone need not preserve the integer grading. & \ref{cor:ck}\\
\bottomrule
\end{tabular}
\end{center}\endgroup

In particular the integrality, generation and regularity statements address questions (3), (4) and (5) of \cite[\S7]{CU}. The conclusions distinguish ordinary generation of the ring from generation with specified extra operations. The quasi-replicability assertion uses precisely Definition 5.8 of that paper and does not extend to complete replicability.

\subsection{What remains open.}
The following questions are separate from deciding whether every species is successful.

\lead{Adams operations.}
Theorems~\ref{thm:squareperiod} and~\ref{thm:syperiod}, with Corollary~\ref{cor:165}, cover $165$ cyclic types for periodicity on the grades. The unresolved generator classes in the conventions of our tables are
\[
 \cl{16B},\ \cl{16C},\ \cl{27A},\ \cl{27B},\ \cl{32A},\ \cl{32B},\ \cl{54A}.
\]
These seven cases have a settled genus-zero answer within the classification. The common-period question requires additional information about the integral exterior powers. Finite additive rank over $\Z$ for the cyclic groups generated by $\cl{16A}$ and $\cl{48A}$ is also left open here. A period on the grades alone cannot settle that question, as the quaternion example of Theorem~\ref{thm:qperiod} illustrates.

For an odd plane with vanishing first cohomology in every grade, Theorem~\ref{thm:coflasque} controls the subring generated by tensor products. Proposition~\ref{prop:oddclosure} reduces stability of the specified additive span under the Adams operations to cohomology in exterior degree $p$. We leave that test open when exceptional summands occur.

\lead{Individual species.}
The local criterion identifies a failing species when a subgroup fails. A description of every series arising on such a subgroup would require more. Even the case $BBB_4$ leaves a finite question concerning which nonbinary pencil parameters actually occur in weight three. Theorems~\ref{thm:V4finite} and~\ref{thm:frameall} explain why deciding their occurrence is unnecessary for the assertions proved here.

\lead{Sharpness of regularity.}
We have sharp asymptotics for $P_3,P_4$ and a weaker general estimate for the full Monster. It remains to determine the optimal decay rate of the exceptional fraction for $\M$ itself. There is a related issue for tensors. The criterion of Corollary~\ref{cor:price} uses a specified family of reductions and an asymptotic cost. The large diagonal restriction of Theorem~\ref{thm:bigindex} is a measurement of a particular product. Its existence by itself gives no universal genus-zero criterion.

\subsection{Verification boundary.}
The proofs use the named lattice and orbifold identifications, ordinary character tables, fusion and power maps and the explicit finite tests in the text. In particular the obstruction count requires both existence and completeness in the local orbit calculations. Matching an initial segment of a Fourier series would establish neither. When finite coefficient agreement is used to prove a functional identity we give the additional modular, pole or dimension bound.

This manuscript is a proposed mathematical proof. The computations have been checked in the course of preparing it. The integral comparison maps, the exhaustion of the local actions, and the lifting from those actions to all weights require independent mathematical scrutiny. The negative examples on subgroups and the positive assertion for arbitrary species are logically separate. In particular the smaller counterexamples and the simultaneous splittings can be checked without relying on the final census.
\section{Finite checks and table conventions}\label{sec:counts}
Positions in the ordinary tables of \cite{CT} are one-based. Our calculations use the tables themselves, including the recorded fusions. For independent work on verification of the Monster table and the centralizer fusions see \cite{BMW}.

For the short-vector counts write a site of $3\lambda$ as $(A_i,B_i)$ in the simple-root basis. For $k=-1,0,1$ and $c\in\mathcal C$ the conditions are
\begin{align*}
 A_i&\equiv 2c_i+k,\qquad B_i\equiv c_i+k\pmod 3,\\
 \sum_i(A_i+B_i-2k)/3+k&\equiv0\pmod3,\qquad
 \sum_i (A_i^2-A_iB_i+B_i^2)=18 .
\end{align*}
It suffices to use $|A_i|,|B_i|\le 4$ by completing the square. To reproduce the enumeration, choose a pair on one representative of each site orbit, transport it under the indicated swaps and signs, and discard inconsistent or out-of-residue pairs. Multiply the resulting sums of $X^{\text{norm contribution}}Y^{\text{residue contribution}}$ for the orbits modulo $(X^{19},Y^3-1)$. Read the coefficient of $X^{18}Y^{-k}$ and sum over codewords. The three columns correspond to the three values of $k$.
\[
\begin{array}{c|rrr|r}
 &-1&0&1&\text{total}\\\hline
 x,y,xy&1458&1404&1458&4320\\
 j&66&132&66&264\\
 jx,jy,jxy&90&84&90&264\\
 j\pi&18&12&18&48\\
 \langle j,x\rangle&10&12&10&32
\end{array}
\]
The last two totals give the independent leading checks $48+4=52$ and $32+4=36$.
\clearpage\phantomsection\label{endrefs}\pdfbookmark[1]{References}{bibliography}

\end{document}